\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[ngerman,french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{array}
\usepackage{graphicx}
\usepackage{newunicodechar}
\usepackage{needspace}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\makeatletter\g@addto@macro\UrlBreaks{\do\-}\makeatother
\input{glyphtounicode}\pdfgentounicode=1

\newunicodechar{§}{\S{}}
\usepackage{bookmark}
\usepackage{etoolbox}
\usepackage{multicol}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\newcommand{\BookAuthor}{Erich Hecke}
\newcommand{\DestPrefix}{Hecke-1923-}
\newcommand{\PdfTitle}{Erich Hecke, Vorlesungen über die Theorie der algebraischen Zahlen, 1923. Original text with an AI translation into English}
\newcommand{\PdfSubject}{Hecke's lectures on algebraic numbers, in German and English. Generated under the coordination of Floris Alderliefste.}
\newcommand{\OrigCode}{de}
\newcommand{\OrigName}{German}
\newcommand{\OrigBabel}{ngerman}

\hypersetup{pdflinkmargin=0pt,pdftitle={\PdfTitle},pdfsubject={\PdfSubject},pdfauthor={\BookAuthor},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\DestPrefix#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\Here}{\OrigCode}\newcommand{\Other}{en}
\newcommand{\HereName}{\OrigName}\newcommand{\OtherName}{English}
\newcommand{\EnterOriginal}{\edef\Here{\OrigCode}\def\Other{en}\let\HereName\OrigName\def\OtherName{English}\expandafter\selectlanguage\expandafter{\OrigBabel}}
\newcommand{\EnterEnglish}{\def\Here{en}\edef\Other{\OrigCode}\def\HereName{English}\let\OtherName\OrigName\selectlanguage{english}}
\newmarks\PaperMarks
\newcommand{\TopID}{\firstmarks\PaperMarks}
\newcommand{\Code}[1]{\uppercase\expandafter{#1}}
\newcommand{\LangCodes}{\ifnum\pdfstrcmp{\Here}{en}=0 \Go{\OrigCode-\Current}{\Code\OrigCode}\hskip.5em{\bfseries EN}\else{\bfseries\Code\OrigCode}\hskip.5em\Go{en-\Current}{EN}\fi}
\newcommand{\UnitName}[3]{\@namedef{U@#1@#2}{#3}}
\newcommand{\UName}[1]{\@nameuse{U@\Here @#1}}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries \BookAuthor}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries \BookAuthor}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}\newlength{\TitleCol}
\AtBeginDocument{\setlength{\TitleCol}{\dimexpr\linewidth-20mm-2\PageCol\relax}}
\newcommand{\PagePair}[1]{\makebox[\PageCol][r]{\sffamily\small\Go{\OrigCode-#1}{\PageFor{\OrigCode-#1}}}\makebox[\PageCol][r]{\sffamily\small\Go{en-#1}{\PageFor{en-#1}}}}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\makebox[\PageCol][r]{\Code\OrigCode}\makebox[\PageCol][r]{EN}}\par\vskip 6pt\Rule}
\newcommand{\URow}[5]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\color{Ochre}\bfseries \if\relax\detokenize{#2}\relax\else\strut#2\par\vskip 1pt\fi{\normalfont\sffamily\footnotesize\color{Ink}\strut#3\par}}%
\parbox[t]{\TitleCol}{\raggedright\Go{\OrigCode-#1}{\foreignlanguage{\OrigBabel}{\strut#4}}\par\vskip 1pt\Go{en-#1}{\itshape\strut#5\strut}}%
\hfil\PagePair{#1}}\par\vfil\Rule}
\newcommand{\SRow}[4]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\small\color{Ink}\strut\enspace#2\par}%
\parbox[t]{\TitleCol}{\small\raggedright\Go{\OrigCode-s-#1}{\foreignlanguage{\OrigBabel}{\strut#3}}\par\Go{en-s-#1}{\itshape\strut#4\strut}}%
\hfil\PagePair{s-#1}}\par\vfil\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PaperStart}[2]{%
 \ifnum#1=1 \else\par\addvspace{24pt plus 2pt minus 3pt}\Needspace{17\baselineskip}\fi
 \marks\PaperMarks{#1}\nobreak
 \Drop{\Here-#1}{1}{#2}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries \UName{#1}\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\newif\ifAfterTitle
\newcommand{\PartTitle}[2]{\par\nobreak\vskip 14pt{\centering\normalfont\large\color{Ink}#1\par}\nobreak
 \if\relax\detokenize{#2}\relax\else\vskip 7pt\nobreak{\centering\LARGE\color{Ink}\interlinepenalty=10000 #2\par}\nobreak\fi\vskip 7pt\nobreak\global\AfterTitletrue}
\newcommand{\Sect}[4]{\par\ifAfterTitle\global\AfterTitlefalse\nobreak\vskip 11pt\nobreak\else\addvspace{17pt plus 3pt minus 2pt}\needspace{5\baselineskip}\fi
 {\centering\AtKey{\Here-s-#1}\bookmark[dest=\DestPrefix\Here-s-#1,level=2]{#4}\normalfont\large\bfseries\color{Ink}\interlinepenalty=10000 #2\if\relax\detokenize{#3}\relax\else\par\nobreak\vskip 2pt \normalsize #3\fi\par}\nobreak\vskip 6pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\SmallHead}[1]{\par\addvspace{11pt plus 2pt}\needspace{4\baselineskip}{\centering\normalfont\bfseries\color{Ink}#1\par}\nobreak\vskip 4pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\HEAD}[1]{\par\addvspace{16pt plus 3pt}\needspace{5\baselineskip}{\centering\normalfont\Large\color{Ink}#1\par}\nobreak\vskip 8pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\TocLine}[4]{\par{\noindent\hangindent=#1\hangafter=1\rightskip=4.2em plus 1fil\parfillskip=-\rightskip\relax#2#3\nobreak\enspace\leaders\hbox to .6em{\hss.\hss}\hfill\nobreak\makebox[4em][r]{#4}\par}}

\newcommand{\PlacePrint}[4]{\csgappto{Side@#3}{\put(192mm,\dimexpr#4sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-p-#2}{#2}}}}}
\AddToHook{shipout/foreground}{\csname Side@\number\c@page\endcsname}
\newcommand{\Pg}[1]{\AtKey{\Here-p-#1}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X\ignorespaces}
\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\newcommand{\Sic}[1]{\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}}
\newcommand{\Mis}[5]{\par\noindent\begin{minipage}{\linewidth}\vskip 2.5pt\small\AtKey{sic-#1}\parbox[t]{.085\linewidth}{\sffamily\Go{\OrigCode-p-#2}{p.~#2}}\parbox[t]{.30\linewidth}{\raggedright\strut #3\strut}\hspace{.01\linewidth}\parbox[t]{.30\linewidth}{\raggedright\strut #4\strut}\hfill\parbox[t]{.29\linewidth}{\raggedright\footnotesize\strut #5\strut}\vskip 2.5pt\end{minipage}\par\nointerlineskip\Rule}
\newcommand{\MisHead}{\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.085\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.29\linewidth][l]{Note}}\par\smallskip\Rule}
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.056\linewidth][l]{No.}\makebox[.378\linewidth][l]{\OrigName\ term}English\hfill
\makebox[.082\linewidth][r]{\OrigName}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\newcommand{\TermRow}[4]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{3.2pt}%
\noindent\AtKey{g-#1}\makebox[.056\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.362\linewidth}{\raggedright\foreignlanguage{\OrigBabel}{\Go{\OrigCode-example-#1}{\bfseries\strut#2}}}%
\hspace{.016\linewidth}\parbox[t]{.376\linewidth}{\raggedright\Go{en-example-#1}{\itshape\strut#3}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{\OrigCode-example-#1}{\PageFor{\OrigCode-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-example-#1}{\PageFor{en-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.056\linewidth\small\color{Ink}\noindent #4\strut\par\endgroup
\vskip 3pt\Rule\end{minipage}\par\penalty0}
\newcommand{\GRef}[3]{\par\addvspace{5pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 5pt\Rule\end{minipage}\par}
\newcommand{\Sym}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #2}\hfill{\sffamily\small p.~#1\quad\Go{\OrigCode-p-#1}{\OrigName}\quad\Go{en-p-#1}{English}}\par\smallskip #3\par\vskip 6pt\Rule\end{minipage}\par}

\makeatother
\allowdisplaybreaks
\newunicodechar{–}{--}
\newunicodechar{—}{---}
\providecommand{\Alpha}{\mathrm{A}}
\providecommand{\Beta}{\mathrm{B}}

\providecommand{\Eta}{\mathrm{H}}
\providecommand{\Mu}{\mathrm{M}}

\newcommand{\FA}[1]{\AtKey{\Here-f-#1}}
\newcommand{\FR}[2]{\Go{\Here-f-#1}{#2}}
\AtBeginDocument{\setlength{\lineskip}{2.4pt}\setlength{\lineskiplimit}{1.6pt}}
\let\NoteText\footnotetext \renewcommand{\footnotetext}[1]{\NoteText{#1}\ignorespaces}
\makeatletter
\newcommand{\UnitLevelIs}[2]{\@namedef{UL@#1}{#2}}
\UnitLevelIs{1}{1}
\UnitLevelIs{2}{2}
\UnitLevelIs{3}{2}
\UnitLevelIs{4}{2}
\UnitLevelIs{5}{2}
\UnitLevelIs{6}{2}
\UnitLevelIs{7}{2}
\UnitLevelIs{8}{2}
\UnitLevelIs{9}{2}
\UnitLevelIs{10}{2}
\UnitLevelIs{11}{2}
\UnitLevelIs{12}{2}
\UnitLevelIs{13}{2}
\UnitLevelIs{14}{2}
\UnitLevelIs{15}{2}
\UnitLevelIs{16}{2}
\UnitLevelIs{17}{2}
\UnitLevelIs{18}{2}
\UnitLevelIs{19}{2}
\UnitLevelIs{20}{2}
\UnitLevelIs{21}{2}
\UnitLevelIs{22}{2}
\UnitLevelIs{23}{2}
\UnitLevelIs{24}{2}
\UnitLevelIs{25}{2}
\UnitLevelIs{26}{2}
\UnitLevelIs{27}{2}
\UnitLevelIs{28}{2}
\UnitLevelIs{29}{2}
\UnitLevelIs{30}{2}
\UnitLevelIs{31}{2}
\UnitLevelIs{32}{2}
\UnitLevelIs{33}{2}
\UnitLevelIs{34}{2}
\UnitLevelIs{35}{2}
\UnitLevelIs{36}{2}
\UnitLevelIs{37}{2}
\UnitLevelIs{38}{2}
\UnitLevelIs{39}{2}
\UnitLevelIs{40}{2}
\UnitLevelIs{41}{2}
\UnitLevelIs{42}{2}
\UnitLevelIs{43}{2}
\UnitLevelIs{44}{2}
\UnitLevelIs{45}{2}
\UnitLevelIs{46}{2}
\UnitLevelIs{47}{2}
\UnitLevelIs{48}{2}
\UnitLevelIs{49}{2}
\UnitLevelIs{50}{2}
\UnitLevelIs{51}{2}
\UnitLevelIs{52}{2}
\UnitLevelIs{53}{2}
\UnitLevelIs{54}{2}
\UnitLevelIs{55}{2}
\UnitLevelIs{56}{2}
\UnitLevelIs{57}{2}
\UnitLevelIs{58}{2}
\UnitLevelIs{59}{2}
\UnitLevelIs{60}{2}
\UnitLevelIs{61}{2}
\UnitLevelIs{62}{2}
\UnitLevelIs{63}{2}
\UnitLevelIs{64}{2}
\UnitLevelIs{65}{1}
\UnitLevelIs{66}{1}

\newif\ifAfterOpening
\newcommand{\KOpening}[5]{\par\ifAfterOpening\nobreak\vskip 11mm\nobreak\else\clearpage\vspace*{10mm}\fi\Drop{\Here-#1}{#2}{#5}%
 {\centering\color{Ink}\interlinepenalty=10000 {\large #3\par}\nobreak\vskip 9pt\nobreak{\LARGE #4\par}}\nobreak\vskip 9mm\nobreak\global\AfterOpeningtrue\@afterindentfalse\@afterheading}
\renewcommand{\PaperStart}[2]{%
 \ifnum#1=1 \else\par\ifAfterOpening\if@nobreak\else\global\AfterOpeningfalse\fi\fi % text between the opening of a chapter and its first section
 \ifAfterOpening\nobreak\vskip 4pt\nobreak\else\addvspace{26pt plus 4pt minus 3pt}\Needspace{13\baselineskip}\fi\fi\global\AfterOpeningfalse
 \marks\PaperMarks{#1}\nobreak
 \begingroup\edef\X{\endgroup\noexpand\Drop{\Here-#1}{\@nameuse{UL@#1}}}\X{#2}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries \UName{#1}\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\newcommand{\SecTitle}[2]{\par\nobreak\vskip 11pt\nobreak{\centering\normalfont\large\bfseries\color{Ink}\interlinepenalty=10000 #1\enspace#2\par}\nobreak\vskip 8pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\FrontTitle}[1]{\par\nobreak\vskip 14pt\nobreak{\centering\normalfont\LARGE\color{Ink}\interlinepenalty=10000 #1\par}\nobreak\vskip 11pt\nobreak\@afterindentfalse\@afterheading}

\newif\ifRowAfterRow
\newcommand{\ORow}[4]{\par\ifRowAfterRow\nobreak\vskip 7pt\nobreak\else\@ifundefined{JoinRow@#2}{\vskip 0pt plus 1fil\penalty-300\vskip 13pt\Needspace{9\baselineskip}}{\nobreak\vskip 13pt}\fi\global\RowAfterRowtrue\noindent
 \hbox to\linewidth{\parbox[t]{\dimexpr\linewidth-2\PageCol-4mm\relax}{\raggedright\ifnum\pdfstrcmp{#1}{B}=0 \large\bfseries\else\normalsize\bfseries\fi\Go{\OrigCode-#2}{\foreignlanguage{\OrigBabel}{\strut#3}}\par\vskip 1pt\Go{en-#2}{\mdseries\itshape\strut#4\strut}}\hfil\PagePair{#2}}\par\nobreak\vskip 3pt\nobreak\Rule\nobreak}
\renewcommand{\URow}[5]{\global\RowAfterRowfalse\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\small\color{Ochre}\bfseries \if\relax\detokenize{#2}\relax\else\strut#2\par\fi{\normalfont\sffamily\scriptsize\color{Ink}\strut p.~#3\par}}%
\parbox[t]{\TitleCol}{\small\raggedright\Go{\OrigCode-#1}{\foreignlanguage{\OrigBabel}{\strut#4}}\par\Go{en-#1}{\itshape\strut#5\strut}}%
\hfil\PagePair{#1}}\par\vfil\Rule}
\makeatother
\makeatletter\@namedef{JoinRow@C5}{}\makeatother
\newenvironment{KNames}{\setlength{\columnsep}{8mm}\begin{multicols}{2}\raggedright\setlength{\parindent}{0pt}}{\end{multicols}}
\newenvironment{KBooks}{\par\setlength{\leftskip}{1.8em}\setlength{\parindent}{-1.8em}}{\par}
\renewcommand{\Mis}[5]{\par\noindent\begin{minipage}{\linewidth}\vskip 1.75pt\small\AtKey{sic-#1}\parbox[t]{.085\linewidth}{\sffamily\Go{\OrigCode-p-#2}{p.~#2}}\parbox[t]{.30\linewidth}{\raggedright\strut #3\strut}\hspace{.01\linewidth}\parbox[t]{.30\linewidth}{\raggedright\strut #4\strut}\hfill\parbox[t]{.29\linewidth}{\raggedright\footnotesize\strut #5\strut}\vskip 1.75pt\end{minipage}\par\nointerlineskip\Rule}

\UnitName{de}{1}{Vorwort}
\UnitName{de}{2}{Kapitel I, §~1}
\UnitName{de}{3}{Kapitel I, §~2}
\UnitName{de}{4}{Kapitel I, §~3}
\UnitName{de}{5}{Kapitel I, §~4}
\UnitName{de}{6}{Kapitel II, §~5}
\UnitName{de}{7}{Kapitel II, §~6}
\UnitName{de}{8}{Kapitel II, §~7}
\UnitName{de}{9}{Kapitel II, §~8}
\UnitName{de}{10}{Kapitel II, §~9}
\UnitName{de}{11}{Kapitel II, §~10}
\UnitName{de}{12}{Kapitel II, §~11}
\UnitName{de}{13}{Kapitel III, §~12}
\UnitName{de}{14}{Kapitel III, §~13}
\UnitName{de}{15}{Kapitel III, §~14}
\UnitName{de}{16}{Kapitel III, §~15}
\UnitName{de}{17}{Kapitel III, §~16}
\UnitName{de}{18}{Kapitel IV, §~17}
\UnitName{de}{19}{Kapitel IV, §~18}
\UnitName{de}{20}{Kapitel IV, §~19}
\UnitName{de}{21}{Kapitel IV, §~20}
\UnitName{de}{22}{Kapitel V, §~21}
\UnitName{de}{23}{Kapitel V, §~22}
\UnitName{de}{24}{Kapitel V, §~23}
\UnitName{de}{25}{Kapitel V, §~24}
\UnitName{de}{26}{Kapitel V, §~25}
\UnitName{de}{27}{Kapitel V, §~26}
\UnitName{de}{28}{Kapitel V, §~27}
\UnitName{de}{29}{Kapitel V, §~28}
\UnitName{de}{30}{Kapitel V, §~29}
\UnitName{de}{31}{Kapitel V, §~30}
\UnitName{de}{32}{Kapitel V, §~31}
\UnitName{de}{33}{Kapitel V, §~32}
\UnitName{de}{34}{Kapitel V, §~33}
\UnitName{de}{35}{Kapitel V, §~34}
\UnitName{de}{36}{Kapitel V, §~35}
\UnitName{de}{37}{Kapitel V, §~36}
\UnitName{de}{38}{Kapitel V, §~37}
\UnitName{de}{39}{Kapitel V, §~38}
\UnitName{de}{40}{Kapitel V, §~39}
\UnitName{de}{41}{Kapitel VI, §~40}
\UnitName{de}{42}{Kapitel VI, §~41}
\UnitName{de}{43}{Kapitel VI, §~42}
\UnitName{de}{44}{Kapitel VI, §~43}
\UnitName{de}{45}{Kapitel VII, §~44}
\UnitName{de}{46}{Kapitel VII, §~45}
\UnitName{de}{47}{Kapitel VII, §~46}
\UnitName{de}{48}{Kapitel VII, §~47}
\UnitName{de}{49}{Kapitel VII, §~48}
\UnitName{de}{50}{Kapitel VII, §~49}
\UnitName{de}{51}{Kapitel VII, §~50}
\UnitName{de}{52}{Kapitel VII, §~51}
\UnitName{de}{53}{Kapitel VII, §~52}
\UnitName{de}{54}{Kapitel VII, §~53}
\UnitName{de}{55}{Kapitel VIII, §~54}
\UnitName{de}{56}{Kapitel VIII, §~55}
\UnitName{de}{57}{Kapitel VIII, §~56}
\UnitName{de}{58}{Kapitel VIII, §~57}
\UnitName{de}{59}{Kapitel VIII, §~58}
\UnitName{de}{60}{Kapitel VIII, §~59}
\UnitName{de}{61}{Kapitel VIII, §~60}
\UnitName{de}{62}{Kapitel VIII, §~61}
\UnitName{de}{63}{Kapitel VIII, §~62}
\UnitName{de}{64}{Kapitel VIII, §~63}
\UnitName{de}{65}{Zeittafel}
\UnitName{de}{66}{Literaturangaben}
\UnitName{en}{1}{Preface}
\UnitName{en}{2}{Chapter I, §~1}
\UnitName{en}{3}{Chapter I, §~2}
\UnitName{en}{4}{Chapter I, §~3}
\UnitName{en}{5}{Chapter I, §~4}
\UnitName{en}{6}{Chapter II, §~5}
\UnitName{en}{7}{Chapter II, §~6}
\UnitName{en}{8}{Chapter II, §~7}
\UnitName{en}{9}{Chapter II, §~8}
\UnitName{en}{10}{Chapter II, §~9}
\UnitName{en}{11}{Chapter II, §~10}
\UnitName{en}{12}{Chapter II, §~11}
\UnitName{en}{13}{Chapter III, §~12}
\UnitName{en}{14}{Chapter III, §~13}
\UnitName{en}{15}{Chapter III, §~14}
\UnitName{en}{16}{Chapter III, §~15}
\UnitName{en}{17}{Chapter III, §~16}
\UnitName{en}{18}{Chapter IV, §~17}
\UnitName{en}{19}{Chapter IV, §~18}
\UnitName{en}{20}{Chapter IV, §~19}
\UnitName{en}{21}{Chapter IV, §~20}
\UnitName{en}{22}{Chapter V, §~21}
\UnitName{en}{23}{Chapter V, §~22}
\UnitName{en}{24}{Chapter V, §~23}
\UnitName{en}{25}{Chapter V, §~24}
\UnitName{en}{26}{Chapter V, §~25}
\UnitName{en}{27}{Chapter V, §~26}
\UnitName{en}{28}{Chapter V, §~27}
\UnitName{en}{29}{Chapter V, §~28}
\UnitName{en}{30}{Chapter V, §~29}
\UnitName{en}{31}{Chapter V, §~30}
\UnitName{en}{32}{Chapter V, §~31}
\UnitName{en}{33}{Chapter V, §~32}
\UnitName{en}{34}{Chapter V, §~33}
\UnitName{en}{35}{Chapter V, §~34}
\UnitName{en}{36}{Chapter V, §~35}
\UnitName{en}{37}{Chapter V, §~36}
\UnitName{en}{38}{Chapter V, §~37}
\UnitName{en}{39}{Chapter V, §~38}
\UnitName{en}{40}{Chapter V, §~39}
\UnitName{en}{41}{Chapter VI, §~40}
\UnitName{en}{42}{Chapter VI, §~41}
\UnitName{en}{43}{Chapter VI, §~42}
\UnitName{en}{44}{Chapter VI, §~43}
\UnitName{en}{45}{Chapter VII, §~44}
\UnitName{en}{46}{Chapter VII, §~45}
\UnitName{en}{47}{Chapter VII, §~46}
\UnitName{en}{48}{Chapter VII, §~47}
\UnitName{en}{49}{Chapter VII, §~48}
\UnitName{en}{50}{Chapter VII, §~49}
\UnitName{en}{51}{Chapter VII, §~50}
\UnitName{en}{52}{Chapter VII, §~51}
\UnitName{en}{53}{Chapter VII, §~52}
\UnitName{en}{54}{Chapter VII, §~53}
\UnitName{en}{55}{Chapter VIII, §~54}
\UnitName{en}{56}{Chapter VIII, §~55}
\UnitName{en}{57}{Chapter VIII, §~56}
\UnitName{en}{58}{Chapter VIII, §~57}
\UnitName{en}{59}{Chapter VIII, §~58}
\UnitName{en}{60}{Chapter VIII, §~59}
\UnitName{en}{61}{Chapter VIII, §~60}
\UnitName{en}{62}{Chapter VIII, §~61}
\UnitName{en}{63}{Chapter VIII, §~62}
\UnitName{en}{64}{Chapter VIII, §~63}
\UnitName{en}{65}{Chronological table}
\UnitName{en}{66}{References}

\begin{document}
\Drop{cover}{0}{Erich Hecke}
\noindent\Series{READING EDITION IN TWO LANGUAGES}\hfill{\sffamily\small\color{Sea}1923}\par
\vspace*{12mm}
\noindent{\LARGE\color{Ink}Erich Hecke}\par
\vskip 6mm
\noindent{\fontsize{26}{31}\selectfont\color{Ink}\raggedright Vorlesungen über die Theorie der algebraischen Zahlen\par}
\vskip 5mm
\noindent{\Large\color{Ink}\raggedright Lectures on the Theory of Algebraic Numbers\par}
\vskip 8mm\Rule\vskip 7mm
\noindent{\large Hecke's lectures in Basel, Göttingen and Hamburg. They ask for no knowledge of number theory and lead up to the questions that were then at the summit of the theory of algebraic number fields. Finite and infinite Abelian groups come first and are used from then on. After the general theory of ideals and units follow the analytic methods and the quadratic fields. The last chapter has a new proof, with theta functions, of the quadratic reciprocity law in any algebraic number field, and ends with the class fields of relative degree~2.\par}
\vskip 10mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 9pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 9pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 7pt\Rule
\ReadingChoice{de-1}{Original text}{German, Leipzig 1923}
\ReadingChoice{en-1}{English translation}{AI translation of the whole book}
\endgroup
\vskip 10mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{The book in German and English}\par\smallskip
\Go{en-25}{Ideals}\par\smallskip
\Go{en-55}{Reciprocity in any number field}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{German--English glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The letters at the top of a page lead to the same section in the other language. The numbers in the margin are the page numbers of the print; each leads to the same page in the other language.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The book in German and English}
\THead
\URow{1}{}{III--IV}{Vorwort}{Preface}
\ORow{B}{C1}{Kapitel I. Elemente der rationalen Zahlentheorie}{Chapter I. Elements of rational number theory}
\URow{2}{§~1}{1--7}{Teilbarkeit. Größter gemeinsamer Teiler. Moduln. Primzahlen. Fundamentalsatz der Zahlentheorie}{Divisibility. Greatest common divisor. Modules. Prime numbers. Fundamental theorem of number theory}
\URow{3}{§~2}{7--11}{Kongruenzen und Restklassen}{Congruences and residue classes}
\URow{4}{§~3}{11--14}{Ganzzahlige Polynome. Funktionenkongruenzen. Teilbarkeit mod. $p$}{Integral polynomials. Congruences between functions. Divisibility mod. $p$}
\URow{5}{§~4}{14--16}{Kongruenzen ersten Grades}{Congruences of the first degree}
\ORow{B}{C2}{Kapitel II. Abelsche Gruppen}{Chapter II. Abelian groups}
\URow{6}{§~5}{17--21}{Der allgemeine Gruppenbegriff. Das Rechnen mit den Elementen der Gruppe}{The general concept of a group. Calculating with the elements of the group}
\URow{7}{§~6}{21--23}{Untergruppen. Einteilung der Gruppe nach einer Untergruppe}{Subgroups. Division of the group according to a subgroup}
\URow{8}{§~7}{24--27}{Abelsche Gruppen. Produkt zweier Abelscher Gruppen}{Abelian groups. Product of two Abelian groups}
\URow{9}{§~8}{27--31}{Basis einer Abelschen Gruppe}{Basis of an Abelian group}
\URow{10}{§~9}{31--33}{Komposition der Nebengruppen. Die Faktorgruppe}{Composition of cosets. The factor group}
\URow{11}{§~10}{33--38}{Charaktere Abelscher Gruppen}{Characters of Abelian groups}
\URow{12}{§~11}{38--44}{Unendliche Abelsche Gruppen}{Infinite Abelian groups}
\ORow{B}{C3}{Kapitel III. Abelsche Gruppen in der rationalen Zahlentheorie}{Chapter III. Abelian groups in rational number theory}
\URow{13}{§~12}{45--47}{Gruppen ganzer Zahlen bei Addition und bei Multiplikation}{Groups of integers under addition and under multiplication}
\URow{14}{§~13}{47--50}{Struktur der Gruppe $\mathfrak{R}(n)$ der zu $n$ teilerfremden Restklassen mod. $n$}{Structure of the group $\mathfrak{R}(n)$ of residue classes mod. $n$ coprime to $n$}
\URow{15}{§~14}{51--54}{Potenzreste}{Power residues}
\URow{16}{§~15}{54--56}{Restcharaktere der Zahlen mod. $n$}{Residue characters of numbers mod. $n$}
\URow{17}{§~16}{56--60}{Quadratische Restcharaktere mod. $n$}{Quadratic residue characters mod. $n$}
\ORow{B}{C4}{Kapitel IV. Algebra der Zahlkörper}{Chapter IV. Algebra of number fields}
\URow{18}{§~17}{61--64}{Zahlkörper. Polynome in Zahlkörpern. Irreduzibilität}{Number fields. Polynomials in number fields. Irreducibility}
\URow{19}{§~18}{64--66}{Algebraische Zahlen über $\mathbf{k}$}{Algebraic numbers over $\mathbf{k}$}
\URow{20}{§~19}{66--71}{Algebraische Zahlkörper über $k$}{Algebraic number fields over $k$}
\URow{21}{§~20}{71--76}{Erzeugende Körperzahlen. Fundamentalsysteme. Unterkörper von $\mathbf{K}(\boldsymbol{\vartheta})$}{Generating numbers of the field. Fundamental systems. Subfields of $\mathbf{K}(\boldsymbol{\vartheta})$}
\ORow{B}{C5}{Kapitel V. Allgemeine Arithmetik der algebraischen Zahlkörper}{Chapter V. General arithmetic of algebraic number fields}
\URow{22}{§~21}{77--80}{Definition der ganzen algebraischen Zahlen. Teilbarkeit. Einheiten}{Definition of algebraic integers. Divisibility. Units}
\URow{23}{§~22}{80--83}{Die ganzen Zahlen eines Körpers als Abelsche Gruppe. Basis und Diskriminante des Körpers}{The integers of a field as an Abelian group. Basis and discriminant of the field}
\URow{24}{§~23}{83--88}{Faktorenzerlegung ganzer Zahlen in $K(\sqrt{-5})$. Größte gemeinsame Teiler, welche nicht dem Körper angehören}{Decomposition of integers into factors in $K(\sqrt{-5})$. Greatest common divisors that do not belong to the field}
\URow{25}{§~24}{88--94}{Definition und Grundeigenschaften der Ideale}{Definition and basic properties of ideals}
\URow{26}{§~25}{94--96}{Fundamentalsatz der Idealtheorie}{Fundamental theorem of ideal theory}
\URow{27}{§~26}{96--98}{Erste Anwendungen des Fundamentalsatzes}{First applications of the fundamental theorem}
\URow{28}{§~27}{98--103}{Kongruenzen und Restklassen nach Idealen. Die Gruppe der Restklassen bei Addition und bei Multiplikation}{Congruences and residue classes modulo ideals. The group of residue classes under addition and under multiplication}
\URow{29}{§~28}{103--106}{Polynome mit ganzen algebraischen Koeffizienten}{Polynomials with algebraic integers as coefficients}
\URow{30}{§~29}{106--110}{Erster Typus von Zerlegungsgesetzen für rationale Primzahlen: Zerlegung im quadratischen Zahlkörper}{First type of decomposition laws for rational primes: Decomposition in a quadratic number field}
\URow{31}{§~30}{110--113}{Zweiter Typus von Zerlegungsgesetzen für rationale Primzahlen: Zerlegung im Körper $K\left(e^{\frac{2\pi i}{m}}\right)$}{Second type of decomposition laws for rational primes: Decomposition in the field $K\left(e^{\frac{2\pi i}{m}}\right)$}
\URow{32}{§~31}{113--115}{Gebrochene Ideale}{Fractional ideals}
\URow{33}{§~32}{116--118}{Der Minkowskische Satz über lineare Formen}{Minkowski's theorem on linear forms}
\URow{34}{§~33}{119--122}{Idealklassen und die Klassengruppe. Ideale Zahlen}{Ideal classes and the class group. Ideal numbers}
\URow{35}{§~34}{122--128}{Einheiten. Obere Grenze für die Anzahl der Grundeinheiten}{Units. Upper bound for the number of fundamental units}
\URow{36}{§~35}{128--131}{Dirichlets Satz über die genaue Anzahl der Grundeinheiten}{Dirichlet's theorem on the exact number of fundamental units}
\URow{37}{§~36}{131--136}{Differente und Diskriminante}{Different and discriminant}
\URow{38}{§~37}{137--140}{Relativkörper. Beziehungen zwischen Idealen in verschiedenen Körpern}{Relative fields. Relations between ideals in different fields}
\URow{39}{§~38}{141--147}{Relativnormen von Zahlen und Idealen. Relativdifferente und Relativdiskriminante}{Relative norms of numbers and ideals. Relative different and relative discriminant}
\URow{40}{§~39}{148--154}{Zerlegungsgesetze in den Relativkörpern $K(\sqrt[l]{\mu})$}{Decomposition laws in the relative fields $K(\sqrt[l]{\mu})$}
\ORow{B}{C6}{Kapitel VI. Einführung transzendenter Hilfsmittel in die Arithmetik der Zahlkörper}{Chapter VI. Introduction of transcendental tools into the arithmetic of number fields}
\URow{41}{§~40}{155--159}{Die Dichtigkeit der Ideale in einer Klasse}{The density of the ideals in a class}
\URow{42}{§~41}{160--161}{Die Dichtigkeit der Ideale und die Klassenzahl}{The density of the ideals and the class number}
\URow{43}{§~42}{161--165}{Die Dedekindsche Zetafunktion}{The Dedekind zeta function}
\URow{44}{§~43}{165--172}{Die Verteilung der Primideale 1. Grades, insbesondere der rationalen Primzahlen in arithmetischen Reihen}{The distribution of prime ideals of degree one, in particular of rational primes in arithmetic progressions}
\ORow{B}{C7}{Kapitel VII. Der quadratische Zahlkörper}{Chapter VII. The quadratic number field}
\URow{45}{§~44}{173--178}{Zusammenstellung. Das System der Idealklassen}{Review. The system of ideal classes}
\URow{46}{§~45}{178--182}{Der engere Äquivalenzbegriff. Die Struktur der Klassengruppe}{The narrow notion of equivalence. The structure of the class group}
\URow{47}{§~46}{182--188}{Das quadratische Reziprozitätsgesetz. Neue Formulierung der Zerlegungsgesetze in quadratischen Körpern}{The quadratic reciprocity law. A new formulation of the decomposition laws in quadratic fields}
\URow{48}{§~47}{189--193}{Normenreste. Die Gruppe der Zahlnormen}{Norm residues. The group of norms of numbers}
\URow{49}{§~48}{193--197}{Die Gruppe der Idealnormen und die Gruppe der Geschlechter. Bestimmung der Anzahl der Geschlechter}{The group of norms of ideals and the group of genera. Determining the number of genera}
\URow{50}{§~49}{197--200}{Die Zetafunktion von $k(\sqrt{d})$ und die Existenz von Primzahlen mit vorgeschriebenen quadratischen Restcharakteren}{The zeta function of $k(\sqrt{d})$ and the existence of primes with prescribed quadratic residue characters}
\URow{51}{§~50}{200--202}{Bestimmung der Klassenzahl von $k(\sqrt{d})$ ohne Benutzung der Zetafunktion}{Determining the class number of $k(\sqrt{d})$ without using the zeta function}
\URow{52}{§~51}{202--206}{Bestimmung der Klassenzahl mit Hilfe der Zetafunktion}{Finding the class number with the zeta function}
\URow{53}{§~52}{206--209}{Die Gaußschen Summen und die endgültige Formel für die Klassenzahl}{Gauss sums and the final formula for the class number}
\URow{54}{§~53}{210--217}{Zusammenhang zwischen Idealen in $k(\sqrt{d})$ und binären quadratischen Formen}{The connection between ideals in $k(\sqrt{d})$ and binary quadratic forms}
\ORow{B}{C8}{Kapitel VIII. Das quadratische Reziprozitätsgesetz in beliebigen Zahlkörpern}{Chapter VIII. The quadratic reciprocity law in arbitrary number fields}
\URow{55}{§~54}{218--223}{Quadratische Restcharaktere und Gaußsche Summen in beliebigen Zahlkörpern}{Quadratic residue characters and Gauss sums in arbitrary number fields}
\URow{56}{§~55}{224--229}{Thetafunktionen und ihre Fourierentwicklung}{Theta functions and their Fourier expansion}
\URow{57}{§~56}{229--234}{Die Reziprozität zwischen Gaußschen Summen in total reellen Körpern}{Reciprocity between Gauss sums in totally real fields}
\URow{58}{§~57}{234--240}{Reziprozität zwischen Gaußschen Summen in beliebigen algebraischen Zahlkörpern}{Reciprocity between Gauss sums in arbitrary algebraic number fields}
\URow{59}{§~58}{240--242}{Die Vorzeichenbestimmung der Gaußschen Summen im rationalen Zahlkörper}{Determining the sign of Gauss sums in the rational number field}
\URow{60}{§~59}{242--249}{Das quadratische Reziprozitätsgesetz und der erste Teil der Ergänzungssätze}{The quadratic reciprocity law and the first part of the supplementary theorems}
\URow{61}{§~60}{249--252}{Relativquadratische Körper und Anwendungen auf die Theorie der quadratischen Reste}{Relatively quadratic fields and applications to the theory of quadratic residues}
\URow{62}{§~61}{252--256}{Zahlgruppen und Idealgruppen. Singuläre Primärzahlen}{Number groups and ideal groups. Singular primary numbers}
\URow{63}{§~62}{256--260}{Die Existenz der singulären Primärzahlen und die Ergänzungssätze zum Reziprozitätsgesetz}{The existence of singular primary numbers and the supplementary theorems to the reciprocity law}
\URow{64}{§~63}{261--264}{Eine Eigenschaft der Körperdifferente. Die Hilbertschen Klassenkörper vom Relativgrad 2}{A property of the different of a field. The Hilbert class fields of relative degree 2}
\URow{65}{}{265}{Zeittafel}{Chronological table}
\URow{66}{}{266}{Literaturangaben}{References}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterOriginal
\bookmark[dest=\DestPrefix\OrigCode-1,level=0]{\OrigName: the original text}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{Vorwort}
\FrontTitle{\Pg{III}Vorwort.}

Das vorliegende Buch, aus Vorlesungen entstanden, die ich mehrfach in Basel, Göttingen, Hamburg gehalten habe, setzt sich zum Ziel, den Leser, ohne irgendwelche zahlentheoretische Kenntnisse vorauszusetzen, in das Verständnis der Fragen einzuführen, welche gegenwärtig den Gipfel der Theorie der algebraischen \Example{115}Zahlkörper bilden. Die ersten sieben Kapitel enthalten sachlich nichts Neues was\Sic{1} die Form angeht, so habe ich die Konsequenz aus der Entwickelung der Mathematik und insbesondere der Arithmetik gezogen und von vornherein überall die Ausdrucksweise und die Methoden der Gruppentheorie benutzt, dazu im \Go{\Here-C2}{II. Kapitel} die nötigen Sätze über endliche und unendliche \Example{1}\Example{89}Abelsche Gruppen entwickelt. Das bringt erhebliche formale und begriffliche Vereinfachungen mit sich. Für den Kenner der Theorie werden immerhin vielleicht einige Einzelheiten von Interesse sein, wie der Beweis des Fundamentalsatzes über Abelsche Gruppen (\Go{\Here-9}{§ 8}), die Theorie der \Example{91}Relativdiskriminanten (\Go{\Here-37}{§ 36}, \Go{\Here-39}{38}), die ich mit dem ursprünglichen Ansatz von Dedekind behandele, und die \Example{58}Klassenzahlbestimmung ohne die Zetafunktion (\Go{\Here-51}{§ 50}).

Das letzte, \Go{\Here-C8}{VIII. Kapitel} führt den Leser auf den Gipfel der modernen Theorie. Es bringt einen neuen Beweis des allgemeinsten \Example{81}quadratischen Reziprozitätsgesetzes in beliebigen algebraischen Zahlkörpern, der, mit \Example{103}Thetafunktionen operierend, wesentlich kürzer als die bisher bekannten Beweise ist. Wenn diese Methode auch nicht verallgemeinerungsfähig ist, so hat sie doch den Vorzug, dem Anfänger sehr rasch einen Überblick über die neuartigen Begriffe zu geben, welche bei \Example{76}Potenzresten in algebraischen Zahlkörpern auftreten, und ihm von hier aus auch die \Example{48}höheren Reziprozitätsgesetze leichter zugänglich zu machen. Mit dem Nachweis der Existenz der \Example{57}Klassenkörper vom Relativgrade 2, die sich hier als eine Folge des Reziprozitätsgesetzes ergibt, schließt das Buch ab.

\Pg{IV}An Vorkenntnissen werden nur die Elemente der \Example{10}Differential- und Integralrechnung und der Algebra, für das letzte Kapitel auch die Elemente der komplexen Funktionentheorie vorausgesetzt.

Für Hilfe bei den Korrekturen und mannigfache Ratschläge bin ich den Herren Behnke, Hamburger, Ostrowski verpflichtet. Der Verlag hat mit dankenswerter Beharrlichkeit an dem schon vor dem Kriege gefaßten Plan des Buches festgehalten und trotz der ungünstigen Verhältnisse jetzt das Erscheinen des Buches ermöglicht. Ihm gebührt für seine Mühe mein besonderer Dank.

Hamburg, Mathematisches Seminar, März 1923.

{\raggedleft E. Hecke.\par}

\KOpening{C1}{1}{\Pg{1}Kapitel I.}{Elemente der \Example{82}rationalen Zahlentheorie.}{Kapitel I. Elemente der rationalen Zahlentheorie}

\setcounter{footnote}{0}\PaperStart{2}{§ 1. Teilbarkeit. Größter gemeinsamer Teiler. Moduln. Primzahlen. Fundamentalsatz der Zahlentheorie}
\SecTitle{§~1.}{Teilbarkeit. Größter gemeinsamer Teiler. \Example{65}Moduln. Primzahlen. Fundamentalsatz der Zahlentheorie.}

Gegenstand der Arithmetik sind zunächst die \Example{31}ganzen Zahlen, $0, \pm 1, \pm 2, \ldots$ die man durch die Addition, Subtraktion, Multiplikation und (nicht immer) Division wieder zu ganzen Zahlen verknüpfen kann. Die höhere Arithmetik unterwirft auch noch andere reelle oder komplexe Zahlen ähnlichen Untersuchungsmethoden, auch benutzt sie zur Ableitung ihrer Sätze analytische Hilfsmittel, welche anderen Gebieten der Mathematik wie Infinitesimalrechnung und komplexer Funktionentheorie angehören, und da auch hiervon in den letzten Teilen dieses Buches die Rede sein soll, so setzen wir als bekannt die Gesamtheit der reellen und der (gemeinen) komplexen Zahlen voraus, ein Zahlgebiet, in welchem die vier Spezies (außer der Division durch $0$) unbeschränkt ausführbar sind, wie es genauer in den Elementen der Algebra oder der Differentialrechnung dargestellt zu werden pflegt. In diesem umfassenden Bereich von Zahlen ist eine Zahl, die Einheit $1$, als diejenige ausgezeichnet, welche die Gleichung
\[1 \cdot a = a\]
für jede Zahl $a$ erfüllt. Aus der Zahl $1$ entstehen durch den Prozeß der Addition und Subtraktion sukzessive sämtliche \emph{ganzen Zahlen}, und übt man hierauf noch den Prozeß der Division aus, so entsteht die Menge der \emph{rationalen Zahlen} als die Gesamtheit von Quotienten ganzer Zahlen. Später erst, von \Go{\Here-22}{§ 21} ab, wird der Begriff „ganze Zahl“ eine wesentliche Erweiterung erfahren.

In diesem einleitenden Teil sollen kurz die Grundtatsachen der rationalen Arithmetik zur Darstellung kommen, soweit sie die Teilbarkeitseigenschaften ganzer Zahlen betreffen.

\Pg{2}Während aus zwei \Example{30}ganzen rationalen Zahlen $a, b$ in der Form $a + b$, $a - b$, $a \cdot b$ immer wieder ganze Zahlen entstehen, braucht $\frac{a}{b}$ nicht ganz zu sein. Ist dies doch der Fall, so liegt eine besondere Eigenschaft von $a$ und $b$ vor, welche wir durch das Zeichen $\mathbf{b/a}$ ausdrücken wollen, in Worten: $b$ teilt $a$ oder $b$ geht in $a$ auf, $b$ ist ein \textbf{Teiler} von $a$ oder $a$ ist ein Vielfaches von $b$. Jede ganze Zahl $a (\neq 0)$ hat die trivialen Teiler $\pm a$, $\pm 1$; $a$ und $-a$ haben dieselben Teiler; die einzigen Zahlen, welche in jeder Zahl aufgehen, sind die beiden „Einheiten“ $1$ und $-1$. Eine von Null verschiedene ganze Zahl $a$ hat stets nur endlich viele Teiler, da diese ja dem Betrage nach nicht größer als $|a|$ sein können; dagegen geht in $0$ jede andere ganze Zahl auf.

Ist $b \neq 0$ und ganz, so gibt es unter den Vielfachen von $b$, welche nicht größer als eine gegebene Zahl $a$ sind, genau ein größtes, etwa $q \cdot b$, und dafür ist dann $a - qb = r$ eine nicht-negative ganze Zahl, welche kleiner als $|b|$ ist. Diese eindeutig zu $a$ und $b$ durch die Forderung
\[a = qb + r, \quad q \text{ ganz}, \quad 0 \leq r < |b|\]
bestimmte ganze Zahl $r$ heißt der Rest der Division von $a$ durch $b$, oder \textbf{Rest von $\mathbf{a}$ modulo $\mathbf{b}$.} Die Aussage $b/a$ ist also gleichbedeutend mit $r = 0$.

Richten wir unser Augenmerk jetzt auf die gemeinsamen Teiler $c$ von zwei ganzen Zahlen $a, b$, wofür also $c/a$ und $c/b$ gilt, so ist zunächst wieder ein eindeutig bestimmter größter gemeinsamer Teiler (abgekürzt: \textbf{gr. gem. T.}) vorhanden, wir bezeichnen ihn mit $(\mathbf{a}, \mathbf{b}) = d$. Nach dieser Definition ist stets $d \geq 1$. Um die Eigenschaften dieses $(a, b)$ zu finden, bedenken wir, daß stets auch $d/ax + by$ für alle ganzen $x, y$. Betrachten wir nun die Gesamtheit der Zahlen $L(x, y) = ax + by$, wenn $x, y$ alle ganzen Zahlen durchlaufen, so ist $d$ offenbar auch gr. gem. T. aller $L(x, y)$; denn er geht in allen $L(x, y)$ auf, und es gibt keine größere Zahl mit dieser Eigenschaft, da es ja keine größere geben soll, welche gleichzeitig in $a = L(1, 0)$ und $b = L(0, 1)$ aufgeht. Unter den positiven der Zahlen $L(x, y)$ sei nun etwa $d_0 = L(x_0, y_0)$ die kleinste, so daß aus
\FA{0-1}\[L(x, y) > 0 \quad \text{sogleich} \quad L(x, y) \geq d_0 \tag{1}\]
folgt.

Wir zeigen nun, daß jedes $n = L(x, y)$ ein Multiplum von $d_0$ ist und daß $d = d_0$. Man bestimme nämlich den Rest $r$ von $n$ mod. $d_0$, \Pg{3}
\[r = n - q \cdot d_0 = L(x - qx_0, y - qy_0).\]
Hierbei ist $0 \leq r < d_0$; aus $r > 0$ würde aber nach \FR{0-1}{(1)} $r \geq d_0$ folgen, also kann nur $r = 0$, d. h. $n = qd_0$ sein. Darnach sind also die Zahlen $L(x, y)$ identisch mit allen Vielfachen von $d_0$, denn jedes Vielfache $qd_0 = L(qx_0, qy_0)$ kommt ja auch unter den $L(x, y)$ vor. Mithin ist $d_0$ ebenfalls gr. gem. T. aller $L(x, y)$, ist daher mit $d$ identisch. Insbesondere folgt daraus:

\AtKey{\Here-th-t-1}\emph{Satz 1. Wenn $(a, b) = d$, so ist die Gleichung}
\[n = ax + by\]
\emph{in ganzen $x, y$ dann und nur dann lösbar, wenn $d/n$.}

Und hieraus folgt weiter, daß jeder gemeinsame Teiler von $a$ und $b$ in dem gr. gem. T. von $a, b$ aufgeht.

Zur Ermittelung des gr. gem. T. benutzt man bekanntlich ein auf Euclid zurückgehendes Verfahren, den sog. \emph{Euclidischen Algorithmus}. Der Sinn desselben besteht darin, die Berechnung von $(a, b)$ auf die des gr. gem. T. zweier kleinerer Zahlen zurückzuführen. Aus $a = qb + r$ folgt nämlich, daß die gemeinsamen Teiler von $a$ und $b$ identisch mit denjenigen von $b$ und $r$ sind, also auch $(a, b) = (b, r)$. Nehmen wir der Bequemlichkeit halber $a > 0$, $b > 0$ an und setzen der Symmetrie wegen $a = a_1$, $b = a_2$, so sei der Rest von $a_1$ mod. $a_2$ gleich $a_3$, allgemein
\[a_{i+2} \text{ der Rest von } a_i \text{ mod. } a_{i+1}, \quad \text{für } i = 1, 2, \ldots\]
solange der Rest bestimmbar, d. h. $a_{i+1} > 0$ ist, und zwar sei
\[a_i = q_i a_{i+1} + a_{i+2}, \quad 0 \leq a_{i+2} < a_{i+1}.\]
Da die $a_i$ für $i \geq 2$ hiernach eine monoton abnehmende Folge ganzer Zahlen bilden, muß das Verfahren nach endlich vielen Schritten sein Ende erreichen, was nur dadurch eintreten kann, daß der Rest Null wird. Es sei etwa $a_{k+2} = 0$. Wegen
\[(a_1, a_2) = (a_2, a_3) = \cdots (a_i, a_{i+1})\Sic{2} = (a_{k+1}, a_{k+2}) = (a_{k+1}, 0) = a_{k+1}\]
ist der letzte nicht verschwindende Rest $a_{k+1}$ der gesuchte gr. gem. T.

Beim Beweise von Satz \Go{\Here-th-t-1}{1} haben wir von der Zahlmenge $L(x, y)$ nur eine Eigenschaft gebraucht, nämlich die, daß sie ein Modul ist. Dabei definieren wir:

\emph{Definition: Ein System $S$ von ganzen Zahlen heißt ein \textbf{Modul}, wenn es mindestens eine von $0$ verschiedene Zahl enthält, und wenn mit $m, n$ stets auch $m + n$, $m - n$ zu $S$ gehören.}

\Pg{4}Gehört also $m$ zu $S$, so auch $m + m = 2m$, $m + 2m = 3m$ usw.; aber auch $m - m = 0$, $m - 2m = -m$, $m - 3m = -2m$ usf., also allgemein gehört auch $mx$ für jedes ganze $x$ zu $S$, sofern $m$ zu $S$ gehört, und folglich gehört $mx + ny$ auch zu $S$ mit jedem ganzen $x, y$, wenn dies für $m, n$ gilt.

Über Moduln können wir dann unter Anlehnung an den Beweis von Satz \Go{\Here-th-t-1}{1} folgenden, sehr allgemeinen Satz beweisen:

\AtKey{\Here-th-t-2}\emph{Satz 2. Die Zahlen eines Moduls $S$ sind mit allen Vielfachen einer gewissen Zahl $d$ identisch. $d$ ist durch $S$ bis auf den Faktor $\pm 1$ festgelegt.}

Zum Beweise bedenken wir, daß $S$ jedenfalls auch positive Zahlen enthält. Sei $d$ die kleinste in $S$ vorkommende positive Zahl. Gehört $n$ zu $S$, so gehört nach dem Vorangehenden auch $n - qd$ für jedes ganze $q$ zu $S$, insbesondere auch der Rest von $n$ mod. $d$, welcher $< d$, aber $\geq 0$ ist, also $= 0$ sein muß. Mithin ist jedes $n$ aus $S$ ein Vielfaches von $d$, und da $d$ zu $S$ gehört, so tun dies auch alle Vielfachen von $d$. Ist $d'$ eine zweite Zahl, welche auch die Eigenschaft hat: Die Zahlen von $S$ sind mit den Vielfachen von $d'$ identisch --- so muß $d$ ein Vielfaches von $d'$ sein und auch umgekehrt, d. h. $d' = \pm d$.

Läßt man in einer beliebigen linearen Form $a_1 x_1 + a_2 x_2 + \cdots + a_n x_n$ mit ganzen Koeffizienten $a_1, \ldots a_n$ die $x_1, \ldots x_n$ alle ganzen Zahlen durchlaufen, so ist der so definierte Wertevorrat der Form offenbar ein Modul. Daher gilt insbesondere

\AtKey{\Here-th-t-3}\emph{Satz 3. Der \Example{113}Wertevorrat einer linearen Form von $n$ Variabeln mit ganzen nicht sämtlich verschwindenden Koeffizienten ist identisch mit dem Wertevorrat einer gewissen Form \emph{einer} Variabeln, $d \cdot x$. Hierbei ist $d$ der gr. gem. T. der Koeffizienten der ursprünglichen Form.}

Damit die Gleichung (eine sog. Diophantische Gleichung)
\[k = a_1 x_1 + a_2 x_2 + \cdots + a_n x_n\]
in ganzen Zahlen $x_1, \ldots x_n$ lösbar ist, ist also notwendig und hinreichend, daß der gr. gem. T. von $a_1, \ldots a_n$ in $k$ aufgeht.

Ist $(a, b) = 1$, so nennen wir $a$ und $b$ \textbf{\Example{102}teilerfremd} oder \textbf{\Example{95}relativ prim}. Nach Satz \Go{\Here-th-t-1}{1} ist notwendig und hinreichend, damit $(a, b) = 1$, die Lösbarkeit von
\[ax + by = 1\]
in ganzen Zahlen $x, y$.

Als wichtigste Rechenregel für das Symbol $(a, b)$ sprechen wir aus:

\AtKey{\Here-th-t-4}\Pg{5}\emph{Satz 4. Für drei ganze Zahlen $a, b, c$, wo $c > 0$, gilt stets}
\FA{0-2}\[(a, b)c = (ac, bc). \tag{2}\]
In der Tat, ist $(a, b) = d$, so folgt aus der nach Satz \Go{\Here-th-t-1}{1} gewiß lösbaren Gleichung $ax + by = d$ die Gleichung $acx + bcy = cd$, mithin ist $cd$ ein Vielfaches von $(ac, bc)$, wieder nach Satz \Go{\Here-th-t-1}{1}; andrerseits ist aber offenbar $cd$ gemeinschaftlicher Teiler von $ac, bc$ und muß daher $= (ac, bc)$ sein.

Wir merken noch den Begriff des \emph{kleinsten gemeinschaftlichen Vielfachen} zweier Zahlen $a, b$ an. Es ist dies die kleinste positive Zahl $v$, welche sowohl durch $a$ als auch durch $b$ teilbar ist. Hierfür gilt
\FA{0-3}\[v = \frac{|a \cdot b|}{d}, \text{ wenn } (a, b) = d. \tag{3}\]
Denn nach \FR{0-2}{(2)} ist
\[\left(\frac{a}{d}, \frac{b}{d}\right) = 1, \quad v = \left(\frac{a}{d} v, \frac{b}{d} v\right).\]
$\frac{ab}{d}$ ist aber gemeinsamer Teiler von $\frac{a}{d} v$ und $\frac{b}{d} v$, geht also in $v$ auf, d. h. $v \geq \frac{|ab|}{d}$; andrerseits ist $\frac{ab}{d}$ eine sowohl durch $a$ als auch durch $b$ teilbare Zahl und mithin dem Betrage nach $\geq v$. Also kann nur $\frac{ab}{d} = \pm v$ sein.

Da die durch $a$ und $b$ teilbaren Zahlen einen Modul bilden und $v$ die kleinste positive darin vorkommende Zahl ist, so muß jede durch $a$ und $b$ teilbare Zahl ein Vielfaches von $v$ sein.

Nunmehr wenden wir uns zur \emph{multiplikativen Zerfällung} einer Zahl $a$. Wenn es außer der trivialen Zerfällung in ganzzahlige Faktoren, bei der ein Faktor $\pm 1$ und der andere $\pm a$ ist, keine andere gibt, so nennen wir $a$ eine \textbf{Primzahl}. Solche gibt es, wie $\pm 2, \pm 3, \pm 5 \ldots$. Die Einheiten $\pm 1$ wollen wir nicht zu den Primzahlen rechnen. Beschränken wir uns der Einfachheit halber auf die \Example{119}Zerlegung positiver Zahlen $a$ in positive Faktoren, so erkennen wir zunächst, daß jedes $a > 1$ durch mindestens eine positive Primzahl teilbar ist, da der kleinste positive Teiler von $a$, welcher $> 1$ ist, offenbar nur eine Primzahl sein kann. Indem wir von der positiven Zahl $a$ durch eine Zerlegung $a = p_1 \cdot a_1$ eine Primzahl $p_1$, von $a_1$, wenn es $> 1$, wieder durch $a_1 = p_2 a_2$ eine weitere $p_2$ abspalten usf., müssen wir nach endlich vielen Schritten, da die $a_1, a_2 \ldots$ eine abnehmende Reihe ganzer positiver Zahlen bilden, zu einem Abschluß des Verfahrens gelangen, d. h. ein $a_k$ muß \Pg{6}$= 1$ werden. Damit ist $a$ als Produkt von Primzahlen $p_1 \cdot p_2 \ldots p_k$ dargestellt. Hiernach sind also Primzahlen die Bausteine, aus denen man jede ganze Zahl durch Multiplikation aufbauen kann. Es gilt nun

\AtKey{\Here-th-t-5}\emph{Satz 5. \textbf{(\Example{22}Fundamentalsatz der Arithmetik.)} Jede positive ganze Zahl $> 1$ läßt sich auf eine und --- von der Reihenfolge der Faktoren abgesehen --- nur eine Art als Produkt von positiven Primzahlen darstellen.}

Hierzu genügt es, zu zeigen, daß eine Primzahl $p$ nur dann in einem Produkt von zwei ganzen Zahlen $a \cdot b$ aufgehen kann, wenn sie in mindestens einem Faktor aufgeht. Das folgt aber aus Satz \Go{\Here-th-t-4}{4}. Geht nämlich die Primzahl $p$ nicht in $a$ auf, so kann sie als Primzahl mit $a$ überhaupt keinen Teiler gemein haben, also $(a, p) = 1$. Für jedes positive ganze $b$ ist dann nach Satz \Go{\Here-th-t-4}{4}
\[(ab, pb) = b.\]
Wenn nun $p/ab$, so ist hiernach auch $p/b$, die Primzahl $p$ muß also in dem andern Faktor $b$ des Produktes $ab$ aufgehen. Dieser Satz überträgt sich sogleich auf Produkte von mehreren Faktoren.

Um den Satz \Go{\Here-th-t-5}{5} zu beweisen, betrachten wir zwei Darstellungen einer positiven Zahl $a$ als Produkt von Potenzen verschiedener positiver Primzahlen $p_i, q_i$:
\[p_1^{a_1} p_2^{a_2} \ldots p_r^{a_r} = q_1^{b_1} q_2^{b_2} \ldots q_k^{b_k}.\]
Nach dem eben Bewiesenen geht jede Primzahl $q$ in mindestens einem Primfaktor der linken Seite auf, ist also mit einem $p_i$ identisch. Die $q_1, \ldots q_k$ stimmen daher mit $p_1, \ldots p_r$, eventuell von der Reihenfolge abgesehen, überein, also auch $k = r$. Die Numerierung wählen wir so, daß $p_i = q_i$. Wären nun entsprechende Exponenten nicht gleich, etwa $a_1 > b_1$, so folgt nach Division der Gleichung durch $q_1^{b_1}$, daß die linke Seite noch den Faktor $p_1 = q_1$ besitzt, die rechte aber nicht mehr; also ist $a_1 = b_1$ und allgemein $a_i = b_i$.

Mit diesem Satz über die \emph{eindeutige} Zerlegbarkeit jeder Zahl in Primfaktoren ist eine wesentlich andere Methode gegeben, um die oben behandelten Fragen zu entscheiden, z. B. ob eine gegebene Zahl $b$ in einer andern $a$ aufgeht, wie man $(a, b)$ oder das kleinste gem. Vielfache von $a$ und $b$ findet usw. Denken wir uns nämlich $a$ und $b$ in ihre Primfaktoren $p_1 \ldots p_r$ zerlegt,
\[a = p_1^{a_1} p_2^{a_2} \ldots p_r^{a_r}, \quad b = p_1^{b_1} p_2^{b_2} \ldots p_r^{b_r},\]
\Pg{7}wobei als Exponenten $a_i, b_i$ auch Nullen zugelassen werden sollen, so gilt offenbar $b/a$ dann und nur dann, wenn stets $a_i \geq b_i$. Ferner ist
\[\begin{aligned} (a, b) &= p_1^{d_1} p_2^{d_2} \ldots p_r^{d_r} & \qquad d_i &= \operatorname{Min}(a_i, b_i) \quad i = 1, 2 \ldots r. \\ v &= p_1^{c_1} p_2^{c_2} \ldots p_r^{c_r} & \qquad c_i &= \operatorname{Max}(a_i, b_i) \quad i = 1, 2 \ldots r. \end{aligned}\]
Daß es \emph{unendlich viele Primzahlen} gibt, geht sofort daraus hervor, daß
\[z = p_1 \cdot p_2 \ldots p_n + 1\]
eine durch keine der Primzahlen $p_1, \ldots p_n$ teilbare Zahl ist. Also ist $z$ durch mindestens eine von $p_1, \ldots p_n$ verschiedene Primzahl teilbar und folglich gibt es auch $n + 1$ Primzahlen, wenn es $n$ Primzahlen gibt.

\setcounter{footnote}{0}\PaperStart{3}{§ 2. Kongruenzen und Restklassen}
\SecTitle{§~2.}{Kongruenzen und \Example{98}Restklassen.}

Durch eine ganze Zahl $n \neq 0$ ist nach dem Vorangehenden sogleich eine Einteilung aller ganzen Zahlen bestimmt, je nach dem Rest, den sie mod. $n$ ergeben. Wir rechnen zwei ganze Zahlen $a, b$, welche mod. $n$ denselben Rest haben, zu derselben \textbf{„Restklasse mod. $n$“} oder einfacher „Klasse mod. $n$“ und schreiben
\[a \equiv b \pmod{n}, \quad (a \text{ kongruent } b \text{ modulo } n),\]
was also gleichbedeutend mit $n/a - b$ ist. Ist $a$ nicht mit $b$ kongruent nach dem Modul $n$, so schreiben wir $a \not\equiv b \pmod{n}$. $a \equiv 0 \pmod{n}$ besagt, daß $a$ durch $n$ teilbar ist. Jede Zahl heißt ein \emph{Repräsentant} ihrer Klasse. Da die verschiedenen Reste mod. $n$ die Zahlen $0, 1, 2 \ldots |n| - 1$ sind, so ist die Anzahl der verschiedenen Restklassen mod. $n = |n|$. Für das Rechnen mit Kongruenzen gelten folgende leicht verifizierbare Regeln: Sind $a, b, c, d, n$ ganze Zahlen, $n \neq 0$, so ist
\FA{0-I}\[a \equiv a \pmod{n} \tag{I.}\]
\FA{0-II}\[\text{Aus } a \equiv b \pmod{n} \text{ folgt } b \equiv a \pmod{n} \tag{II.}\]
\FA{0-III}\[\text{Aus } a \equiv b \pmod{n} \text{ und } b \equiv c \pmod{n} \text{ folgt } a \equiv c \pmod{n} \tag{III.}\]
\FA{0-IV}\[\text{Aus } a \equiv b \pmod{n} \text{ und } c \equiv d \pmod{n} \text{ folgt } a \pm c \equiv b \pm d \pmod{n} \tag{IV.}\]
\FA{0-V}\[\text{Aus } a \equiv b \pmod{n} \text{ folgt } ac \equiv bc \pmod{n}. \tag{V.}\]
Allgemein folgt aus $a \equiv b \pmod{n}$ und $c \equiv d \pmod{n}$ auch $ac \equiv bd \pmod{n}$. Insbesondere ist $a^k \equiv b^k \pmod{n}$ für jedes positive ganze $k$, sobald $a \equiv b \pmod{n}$. Und durch wiederholte Anwendung von IV und V ergibt sich: Wenn $a \equiv b \pmod{n}$, so ist $f(a) \equiv f(b)$ \Pg{8}$\pmod{n}$, falls $f(x)$ eine \Example{29}ganze rationale Funktion von $x$ (\Example{75}Polynom in $x$) mit ganzen Zahlkoeffizienten ist.

Man kann also, kurz gesagt, mit Kongruenzen nach demselben Modul ebenso wie mit Gleichungen rechnen, was die ganzen rationalen Operationen (Addition, Subtraktion, Multiplikation) anlangt. Anders bei Division. Aus $ca \equiv cb \pmod{n}$ folgt nicht $a \equiv b \pmod{n}$, denn die Voraussetzung bedeutet: $n/c(a - b)$. Ist nun $(n, c) = d$ so gilt weiter
\[\left(\frac{n}{d}, \frac{c}{d}\right) = 1, \quad \frac{n}{d} \Big/ \frac{c}{d} \cdot (a - b),\]
also nach Satz \Go{\Here-th-t-4}{4}
\[\frac{n}{d} \Big/ a - b, \text{ d. h. } a \equiv b \left(\text{mod. } \frac{n}{d}\right).\]
Z. B.: Aus $5 \cdot 4 \equiv 5 \cdot 1 \pmod{15}$ folgt nicht $4 \equiv 1 \pmod{15}$, sondern nur mod. $\frac{15}{5} = 3$. Also gilt

\AtKey{\Here-th-t-6}\emph{Satz 6. Aus $ca \equiv cb \pmod{n}$ folgt $a \equiv b \left(\text{mod. } \frac{n}{d}\right)$, wenn $(c, n) = d$, und umgekehrt.}

Im Zusammenhang damit steht die Tatsache:

\emph{Ein Produkt zweier ganzer Zahlen kann der Null kongruent sein mod. $n$, obwohl keiner der Faktoren diese Eigenschaft hat.}

Z. B. ist $2 \cdot 3 \equiv 0 \pmod{6}$, aber weder 2 noch 3 ist $\equiv 0 \pmod{6}$. In Betreff des Zusammenhanges von Kongruenzen nach \emph{verschiedenen Moduln} sehen wir unmittelbar aus der Definition: Gilt eine Kongruenz mod. $n$, so gilt sie auch nach jedem Teiler von $n$, insbesondere auch nach $-n$. Wenn ferner
\[a \equiv b \pmod{n_1} \text{ und } a \equiv b \pmod{n_2},\]
so ist auch
\[a \equiv b \pmod{v},\]
wo $v$ das kleinste gemeinschaftliche Vielfache von $n_1$ und $n_2$ ist.

Da die Restklassen nach $n$ und nach $-n$ zusammenfallen, reicht es aus, die Restklassen nach einem positiven $n$ zu untersuchen.

Ein System von ganzen Zahlen, welches aus jeder Restklasse mod. $n$ genau einen Repräsentanten enthält, nennen wir ein \textbf{\Example{111}vollständiges Restsystem mod. $n$}. Da es aus $|n|$ verschiedenen Zahlen besteht, so bilden $|n|$ nach dem Modul $n$ inkongruente Zahlen stets ein vollständiges Restsystem mod. $n$, z. B. die Zahlen $0, 1, 2 \ldots |n| - 1$. Allgemeiner:

\AtKey{\Here-th-t-7}\emph{Satz 7. Wenn $x_1, x_2, \ldots x_n$ ein vollständiges Restsystem mod. $n$} \Pg{9}\emph{($n > 0$) bilden, so sind auch $ax_1 + b, \ldots ax_n + b$ ein solches, sofern $a, b$ ganze Zahlen und $(a, n) = 1$.}

Denn die $n$ Zahlen $ax_i + b$ $(i = 1, 2, \ldots n)$ sind nach Satz \Go{\Here-th-t-6}{6} ebenfalls nach dem Modul $n$ inkongruente Zahlen.

Eine sehr oft brauchbare Darstellung eines Restsystems nach einem zusammengesetzten Modul gibt folgender

\AtKey{\Here-th-t-8}\emph{Satz 8. Wenn $a_1, a_2, \ldots a_n$ ganze zu je zweien teilerfremde Zahlen sind, so erhält man ein vollständiges Restsystem mod. $A$, wo $A = a_1 \cdot a_2 \ldots a_n$, in der Form}
\[L(x_1, \ldots x_n) = \frac{A}{a_1} c_1 x_1 + \frac{A}{a_2} c_2 x_2 + \cdots + \frac{A}{a_n} c_n x_n,\]
\emph{wenn die $x_i$ unabhängig voneinander je ein vollständiges Restsystem mod. $a_i$ $(i = 1, 2, \ldots n)$ durchlaufen. Hierbei dürfen $c_i$ beliebige, zu $a_i$ teilerfremde ganze Zahlen sein.}

Die Anzahl dieser Zahlen $L$ ist nämlich $|A|$, und sie sind inkongruent mod. $A$. Denn aus der Kongruenz mod. $A$
\[L(x_1, \ldots x_n) \equiv L(x_1', \ldots x_n') \pmod{A}\]
folgt diese Kongruenz auch nach jedem $a_i$. Wegen
\[\frac{A}{a_k} \equiv 0 \pmod{a_i} \text{ für } k \neq i,\]
ist also dann für $i = 1, 2, \ldots n$
\[c_i \frac{A}{a_i} x_i \equiv c_i \frac{A}{a_i} x_i' \pmod{a_i}\]
und wegen $(c_i, a_i) = 1$ und $\left(\frac{A_i}{a_i}, a_i\right)\Sic{3} = 1$ nach Satz \Go{\Here-th-t-6}{6} $x_i \equiv x_i' \pmod{a_i}$. Zwei Zahlen $L$, wie sie in Satz \Go{\Here-th-t-8}{8} vorkommen, sind also stets inkongruent mod. $A$.

Ebenso beweist man, daß man ein vollständiges Restsystem mod. $a \cdot b$ erhält, wenn man in $x + by$ die Größe $x$ ein vollständiges Restsystem mod. $b$ und darnach $y$ ein vollständiges Restsystem mod. $a$ durchlaufen läßt.

Ein Charakteristikum jeder Restklasse mod. $n$ ist der gr. gem. Teiler, den eine beliebige Zahl aus der Klasse mit $n$ gemein hat. Dieser hängt wirklich nur von der Klasse ab, da aus
\[a \equiv b \pmod{n} \text{ folgt } a = b + qn\]
mit ganzem $q$ und daher jeder gemeinsame Teiler von $a$ und $n$ auch ein solcher von $b$ und $n$ ist und umgekehrt. Es hat also einen Sinn, von dem \emph{gr. gem. T. einer Restklasse mod. $n$ mit $n$} zu reden.

\Pg{10}Wir fragen insbesondere nach der \emph{Anzahl der zu $n$ teilerfremden Restklassen} mod. $n$. Ihre Anzahl ist die Eulersche Funktion $\boldsymbol{\varphi}\mathbf{(n)}$. Zunächst bestimmt sich $\varphi(n)$ leicht für den Fall, daß $n = p^k$ Potenz einer positiven Primzahl $p$ ist. Denn $\varphi(p^k)$ ist die Anzahl derjenigen unter den Zahlen $1, \ldots p^k$, welche durch $p$ nicht teilbar sind. Die Anzahl der durch $p$ teilbaren darunter ist die Zahl der Vielfachen von $p$ zwischen 1 und $p^k$, also $p^{k-1}$, und daher
\[\varphi(p^k) = p^k - p^{k-1} = p^k \left(1 - \frac{1}{p}\right).\]
Um $\varphi(n)$ für zusammengesetztes $n$ zu bestimmen, beweisen wir den

\emph{Hilfssatz}: $\varphi(ab) = \varphi(a) \cdot \varphi(b)$, wenn $(a, b) = 1$.

Ein volles Restsystem mod. $ab$ erhält man nämlich nach Satz \Go{\Here-th-t-8}{8} in der Gestalt $ax + by$, wenn $x$ mod. $b$ und $y$ mod. $a$ je ein vollständiges Restsystem durchlaufen. Damit eine solche Zahl aber zu $ab$, d. h. sowohl zu $a$ als auch zu $b$ teilerfremd ist, ist notwendig und hinreichend, daß $(ax, b) = 1$ und $(by, a) = 1$, d. h. wegen $(a, b) = 1$: $(x, b) = 1$ und $(y, a) = 1$. Man erhält also die zu $ab$ teilerfremden Zahlen $ax + by$, wenn man $x$ die zu $b$ und $y$ die zu $a$ teilerfremden Restklassen mod. $b$ resp. mod. $a$ durchlaufen läßt, womit der Hilfssatz bewiesen ist. Durch mehrmalige Anwendung ergibt sich, wenn $n$ in seine positiven Primfaktoren zerlegt wird: Für $n = p_1^{a_1} p_2^{a_2} \ldots p_r^{a_r}$ ist
\FA{0-4}\[\varphi(n) = \varphi(p_1^{a_1}) \cdot \varphi(p_2^{a_2}) \ldots \varphi(p_r^{a_r}) = n \prod\limits_{p/n} \left(1 - \frac{1}{p}\right). \tag{4}\]
In dem Produkt hat $p$ alle verschiedenen in $n$ aufgehenden positiven Primzahlen zu durchlaufen.

Das vollständige System zu $n$ teilerfremder Restklassen mod. $n$ heißt ein \textbf{reduziertes Restklassensystem} mod. $n$. Es enthält $\varphi(n)$ Klassen, und ein System von je einem Repräsentanten aus diesen Klassen heißt ein \textbf{vollständiges \Example{85}reduziertes Restsystem mod. $\mathbf{n}$}. Wie bei Satz \Go{\Here-th-t-7}{7} beweist man:

Wenn $x_1, x_2, \ldots x_h$ ein vollständiges reduziertes Restsystem mod. $n$ ist, so ist auch $ax_1, ax_2, \ldots ax_h$ ein solches, sofern $(a, n) = 1$.

Hieraus ergibt sich nun eine höchst wichtige Aussage über jede zu $n$ teilerfremde Zahl $a$. Da nämlich jede der Zahlen $ax_1, \ldots ax_h$ mit genau einer der Zahlen $x_1, \ldots x_h$ nach dem Obigen kongruent mod. $n$ ist, so ist das Produkt der Zahlen $ax_1, \ldots ax_h$ kongruent dem Produkt $x_1 \ldots x_h$, d. h.
\[a^h x_1 x_2 \ldots x_h \equiv x_1 x_2 \ldots x_h \pmod{n}\]
\Pg{11}und da jedes $x$ zu $n$ teilerfremd, ergibt sich
\[a^h \equiv 1 \pmod{n},\]
und damit wegen $h = \varphi(n)$

\AtKey{\Here-th-t-9}\emph{Satz 9. (Fermatscher Satz.) Für jede zu $n$ teilerfremde Zahl $a$ ist}
\[a^{\varphi(n)} \equiv 1 \pmod{n}.\]
Ist speziell $n$ eine Primzahl $p$ $(> 0)$, so ist $\varphi(p) = p - 1$, und durch Multiplikation mit $a$ folgt die nun für jede ganze Zahl $a$ gültige Kongruenz
\FA{0-5}\[a^p \equiv a \pmod{p}. \tag{5}\]

Die Bedeutung dieses Satzes und der Kern seines Beweises wird erst richtig verständlich werden im \Go{\Here-C2}{II. Kapitel}, wenn wir den allgemeinen Gruppenbegriff in diese Untersuchungen hineinziehen. Der Satz enthält eine Aussage über die Lösungen der Kongruenz $x^p - x \equiv 0 \pmod{p}$ und bildet die Grundlage der Theorie der höheren Kongruenzen.

\setcounter{footnote}{0}\PaperStart{4}{§ 3. Ganzzahlige Polynome. Funktionenkongruenzen. Teilbarkeit mod. p}
\SecTitle{§~3.}{\Example{32}Ganzzahlige Polynome. \Example{25}Funktionenkongruenzen. Teilbarkeit mod. $p$.}

Lassen wir uns bei der Weiterentwicklung der bisher dargestellten Ideen von Analogieen aus der Algebra leiten, so ist das nächste Ziel die Untersuchung von Polynomen $f(x)$ mit ganzen Zahlkoeffizienten hinsichtlich ihres Verhaltens nach einem Modul $n$ und sodann die Frage nach der Lösbarkeit einer Kongruenz $f(x) \equiv 0 \pmod{n}$ zunächst in ganzen Zahlen $x$.

Unter einem \emph{ganzzahligen Polynom} $f(x) = c_0 + c_1 x + \cdots + c_k x^k$ verstehen wir ein solches, wo $c_0, c_1, \ldots c_k$ ganze Zahlen sind. Zwei ganzzahlige \textbf{Polynome} $f(x)$ und $g(x)$, wo $g(x) = a_0 + a_1 x + \cdots + a_k x^k$ \textbf{heißen kongruent nach dem Modul} $n$ oder
\[f(x) \equiv g(x) \pmod{n},\]
wenn
\[c_i \equiv a_i \pmod{n} \text{ für } i = 0, 1, 2, \ldots k.\]
(Für Konstante, d. h. Polynome 0\textsuperscript{ten} Grades, deckt sich dieser Kongruenzbegriff mit dem bisherigen). Diese Definition betrifft also das Verhalten von $f(x)$ und $g(x)$ identisch in der Variabeln $x$, nicht etwa nur für spezielle Zahlwerte von $x$. Auch wenn für alle ganzzahligen Werte $x_0$ stets
\[f(x_0) \equiv g(x_0) \pmod{n},\]
\Pg{12}brauchen deshalb die Polynome $f(x)$ und $g(x)$ noch nicht kongruent zu sein, wie das Beispiel ($p$ eine Primzahl $> 0$)
\[x^p \equiv x \pmod{p}\]
zeigt. Nach dem Fermatschen Satz ist das eine richtige \emph{Zahlkongruenz} für jede ganze Zahl $x$; aber die \emph{Polynome} $x^p$ und $x$ sind einander nicht kongruent.

Für diese Funktionenkongruenzen gelten genau dieselben Rechenregeln I--V auf \Go{\Here-p-7}{Seite 7} wie für Zahlkongruenzen, und der Beweis ist ebenso einfach, weshalb wir nicht darauf eingehen.

\emph{Definition: Von zwei ganzzahligen Polynomen $f(x)$ und $g(x)$ heißt $f(x)$ durch $g(x)$ \textbf{teilbar mod. $\mathbf{n}$}, wenn es ein ebensolches Polynom $g_1(x)$ gibt, so daß}
\[f(x) \equiv g(x) \cdot g_1(x) \pmod{n}.\]
\emph{Wenn ferner $a$ eine solche ganze Zahl ist, daß}
\[f(a) \equiv 0 \pmod{n},\]
\emph{so heiße $a$ eine \textbf{Wurzel von $\mathbf{f(x)}$ mod. $\mathbf{n}$}.}

Ist $a$ eine Wurzel von $f(x)$ mod. $n$ und $a \equiv b \pmod{n}$, so ist offenbar auch $b$ eine Wurzel von $f(x)$ mod. $n$.

Der Zusammenhang von Wurzeln mod. $n$ und Teilbarkeit mod. $n$ wird durch folgende Tatsache hergestellt:

\AtKey{\Here-th-t-10}\emph{Satz 10. Wenn $a$ eine Wurzel des ganzzahligen Polynoms $f(x)$ mod. $n$ ist, so ist $f(x)$ durch $x - a$ teilbar mod. $n$ und umgekehrt.}

Denn wegen $f(a) \equiv 0 \pmod{n}$ ist
\[f(x) \equiv f(x) - f(a) \pmod{n},\]
$\frac{f(x) - f(a)}{x - a}$ ist aber ein ganzzahliges Polynom $g(x)$, weil für jedes positive $m$
\[\frac{x^m - a^m}{x - a} = x^{m-1} + ax^{m-2} + a^2 x^{m-3} + \cdots + a^{m-2} x + a^{m-1}\]
ein ganzzahliges Polynom ist und $f(x) - f(a)$ eine ganzzahlige Kombination von Ausdrücken $x^m - a^m$ ist. Daher
\[f(x) \equiv (x - a)\, g(x) \pmod{n}.\]
Die Umkehrung ist trivial.

Sind $f, g, g_1$ ganzzahlige Polynome und $f(x) \equiv g(x) g_1(x) \pmod{n}$, so braucht aber \emph{nicht}, wie man nach Analogie mit der Algebra vermuten könnte, eine Wurzel $a$ von $f(x)$ mod. $n$ auch Wurzel von $g(x)$ oder $g_1(x)$ mod. $n$ zu sein. Es ist z. B.
\[x^2 \equiv (x - 2)(x - 2) \pmod{4}.\]
\Pg{13}4 ist Wurzel von $x^2$ mod. 4, aber nicht Wurzel von $x - 2$ mod. 4. Nur für Primzahlmoduln gilt

\AtKey{\Here-th-t-11}\emph{Satz 11. Ist $f(x) \equiv g(x) g_1(x) \pmod{p}$, wo $p$ eine Primzahl, dann ist jede Wurzel von $f(x)$ mod. $p$ Wurzel von mindestens einem der beiden Polynome $g(x)$, $g_1(x)$ mod. $p$.}

Wenn für die ganze Zahl $a$: $f(a) \equiv 0 \pmod{p}$, so ist
\[g(a) \cdot g_1(a) \equiv f(a) \equiv 0 \pmod{p};\]
geht die Primzahl $p$ in dem Produkt $g(a) \cdot g_1(a)$ auf, so geht sie auch in einem der beiden Faktoren auf.

\AtKey{\Here-th-t-12}\emph{Satz 12. Ein ganzzahliges Polynom $k$-ten Grades $f(x)$ hat nach einem Primzahlmodul $p$ nicht mehr als $k$ inkongruente Wurzeln, außer wenn $f(x) \equiv 0 \pmod{p}$, also alle Koeffizienten durch $p$ teilbar sind.}

Der Satz ist richtig für die Polynome vom Grade 0, die Konstanten. Denn wenn $f(x) = c_0$ von $x$ unabhängig ist, so hat $f(x) \equiv 0 \pmod{p}$ entweder 0 Lösungen --- wenn nämlich $p$ nicht in $c_0$ aufgeht --- oder es hat mehr als 0 Lösungen --- nämlich jede ganze Zahl --- wenn $c_0$ durch $p$ teilbar, d. h. das Polynom $f(x) \equiv 0 \pmod{p}$. Unser Satz sei nun bewiesen für alle Polynome vom Grade $\leq k - 1$. Dann zeigen wir seine Richtigkeit auch für die Polynome vom Grade $k$. Ist $a$ eine Wurzel von $f(x)$ mod. $p$, so können wir nach dem Beweise von Satz \Go{\Here-th-t-10}{10} setzen
\[f(x) \equiv (x - a) f_1(x) \pmod{p},\]
wo $f_1(x)$ höchstens vom Grade $k - 1$. Nach Satz \Go{\Here-th-t-11}{11} ist jede Wurzel von $f(x)$ mod. $p$ entweder Wurzel von $f_1(x)$ oder Wurzel von $x - a \;\mathrm{mod}\;p$ (oder beides), $x - a \equiv 0 \pmod{p}$ hat aber nur eine inkongruente Lösung, und $f_1(x) \equiv 0 \pmod{p}$ hat nach Annahme entweder höchstens $k - 1$ inkongruente Lösungen --- alsdann hat $f(x)$ höchstens $k - 1 + 1 = k$ Lösungen, oder es ist das Polynom $f_1(x) \equiv 0 \pmod{p}$, dann ist aber auch das Polynom $f(x) \equiv 0 \pmod{p}$. Damit ist durch vollständige Induktion der Satz bewiesen.

Der Satz ist nicht richtig für zusammengesetzte Moduln, wie das Beispiel $x^2 - 1$ nach dem Modul 8 zeigt. Dieses Polynom 2. Grades hat vier inkongruente Wurzeln mod. 8, nämlich $x = 1, 3, 5, 7$.

\AtKey{\Here-th-t-13}\emph{Satz 13. Wenn für zwei ganzzahlige Polynome $f(x)$ und $g(x)$}
\[f(x) \cdot g(x) \equiv 0 \pmod{p}, \quad p \text{ \emph{eine Primzahl},}\]
\emph{dann ist entweder $f(x) \equiv 0 \pmod{p}$ oder $g(x) \equiv 0 \pmod{p}$ oder beides.}

Wäre der Satz falsch, wäre also weder $f(x)$ noch $g(x) \equiv 0 \pmod{p}$, so lasse man in $f(x)$ und $g(x)$ alle durch $p$ teilbaren Glieder weg \Pg{14}und erhält zwei nicht verschwindende Polynome $f_1(x)$, $g_1(x)$, deren sämtliche Koeffizienten durch $p$ nicht teilbar sind, während gleichzeitig
\[f(x) \equiv f_1(x), \quad g(x) \equiv g_1(x), \quad \text{also } f_1(x) \cdot g_1(x) \equiv 0 \pmod{p}.\]
Das höchste Glied in $f_1(x) \cdot g_1(x)$ muß also einerseits $\equiv 0 \pmod{p}$ sein, ist aber andrerseits gleich dem Produkt der höchsten Glieder von $f_1(x)$ und $g_1(x)$. Da $p$ eine Primzahl und sämtliche Glieder von $f_1(x)$ und $g_1(x)$ durch $p$ nicht teilbar sind, kann auch das Produkt zweier solcher Glieder nicht durch $p$ teilbar sein. Mithin ist die Annahme falsch, der Satz also bewiesen.

\emph{Definition: Ein ganzzahliges Polynom $f(x)$ heiße \textbf{primitiv}, wenn seine Koeffizienten teilerfremd sind, wenn also für jede Primzahl $p$ stets $f(x) \not\equiv 0 \pmod{p}$.}

Dann gestattet offenbar Satz \Go{\Here-th-t-13}{13} auch folgende Formulierung:

\AtKey{\Here-th-t-13a}\emph{Satz 13a. Das Produkt zweier primitiver Polynome ist wieder ein primitives Polynom. (Satz von Gauß.)}

\setcounter{footnote}{0}\PaperStart{5}{§ 4. Kongruenzen ersten Grades}
\SecTitle{§~4.}{Kongruenzen ersten Grades.}

Die Polynome 1. Grades und ihre Wurzeln mod. $n$ lassen sich noch leicht erledigen. Das führt zur Theorie der linearen Kongruenzen mit einer oder mehreren Unbekannten.

Gegeben seien die ganzen Zahlen $a$, $b$, $n$ $(n > 0)$. Was läßt sich über die Lösungen $x$ in ganzen Zahlen von
\FA{0-6}\[ax + b \equiv 0 \pmod{n} \tag{6}\]
aussagen? Da als Lösungen, wenn es solche gibt, stets gleich sämtliche Zahlen einer Restklasse $\;\mathrm{mod}\;n$ auftreten, so fragen wir nur nach den mod. $n$ inkongruenten Lösungen. Die Antwort gibt

\AtKey{\Here-th-t-14}\emph{Satz 14. Die Kongruenz \FR{0-6}{(6)} hat eine und zwar mod. $n$ völlig bestimmte Lösung, wenn $(a, n) = 1$.}

Denn nach Satz \Go{\Here-th-t-7}{7} fällt $ax + b$ genau einmal in die Restklasse 0, wenn $x$ ein vollständiges Restsystem mod. $n$ durchläuft.

Ist aber $(a, n) = d$ und \FR{0-6}{(6)} lösbar, so ist die Kongruenz auch mod. $d$ richtig und ergibt für $b$ die Bedingung
\[b \equiv 0 \pmod{d}.\]

Nach Satz \Go{\Here-th-t-6}{6} ist dann \FR{0-6}{(6)} gleichwertig mit
\[\frac{a}{d} x + \frac{b}{d} \equiv 0 \left(\text{mod. } \frac{n}{d}\right)\]
und diese hat nach Satz \Go{\Here-th-t-14}{14} genau eine mod. $\frac{n}{d}$ völlig bestimmte \Pg{15}Lösung $x_0$. Alle Lösungen von \FR{0-6}{(6)} sind also die Zahlen
\[x = x_0 + \frac{n}{d} \cdot y\]
mit ganzem $y$, und unter diesen gibt es genau $d$ mod. $n$ verschiedene. Man erhält sie, wenn man $y$ ein volles Restsystem mod. $d$ durchlaufen läßt.

\emph{Im Falle $(a, n) = d > 1$ ist also \FR{0-6}{(6)} nur lösbar, wenn $d/b$. Dann aber ist die Anzahl der mod. $n$ verschiedenen Lösungen gleich $d$.}

Die Kongruenz \FR{0-6}{(6)} ist gleichbedeutend mit einer Gleichung $ax + b = nz$, wo $z$ ganz, d. h. ihre Auflösung ist äquivalent mit der linearen Diophantischen Gleichung $ax - nz = -b$; die Anwendung von Satz \Go{\Here-th-t-1}{1} auf diese führt natürlich auch auf obiges Resultat. Insbesondere hat, wenn $(a, n) = 1$, die Kongruenz
\[aa' \equiv 1 \pmod{n}\]
immer genau eine mod. $n$ bestimmte Lösung $a'$, und die Lösung der allgemeineren Kongruenz $ax + b \equiv 0 \pmod{n}$ erhält man durch Multiplikation mit $a'$ in der Form
\[x \equiv -a'b \pmod{n}.\]
Nach Satz \Go{\Here-th-t-9}{9} können wir übrigens für $a'$ die Zahl $a^{\varphi(n)-1}$ nehmen.

Mehrere lineare Kongruenzen mit einer Unbekannten $x$, aber nach verschiedenen Moduln, können wir uns auf die Form gebracht denken
\FA{0-7}\[x \equiv a_1 \pmod{n_1}, \quad x \equiv a_2 \pmod{n_2}, \ldots \quad x \equiv a_k \pmod{n_k}. \tag{7}\]

Sind $x$, $y$ zwei Zahlen, welche dieses System befriedigen, so ist $x - y$ durch jedes der $n_i$ teilbar, also auch durch das kleinste gemeinschaftliche Vielfache $v$ von $n_1, \ldots n_k$, d. h. $x \equiv y \pmod{v}$; und ist umgekehrt $x$ eine Lösung von \FR{0-7}{(7)}, und $x \equiv y \pmod{v}$, so ist auch $y$ eine Lösung. Die Lösungen von \FR{0-7}{(7)} sind also, falls es solche gibt, eindeutig mod. $v$ bestimmt. Wir interessieren uns nur für den wichtigsten Fall:

\AtKey{\Here-th-t-15}\emph{Satz 15. Die $k$ Kongruenzen \FR{0-7}{(7)} besitzen genau eine mod. $n_1 \cdot n_2 \ldots n_k$ bestimmte Lösung, wenn die Moduln zu je zweien teilerfremd sind.}

Mit Rücksicht auf Satz \Go{\Here-th-t-8}{8} setze man nämlich
\[x = \frac{v}{n_1} x_1 + \frac{v}{n_2} x_2 + \cdots + \frac{v}{n_k} x_k \qquad (v = n_1 \cdot n_2 \ldots n_k)\]
und bestimme die $x_i$ aus den Kongruenzen
\[\frac{v}{n_i} x_i \equiv a_i \pmod{n_i}, \qquad (i = 1, 2 \ldots k)\]
\Pg{16}was infolge der Voraussetzung nach Satz \Go{\Here-th-t-14}{14} immer möglich ist. Ein so sich ergebendes $x$ ist Lösung von \FR{0-7}{(7)}.

Die Untersuchung der Wurzeln von Polynomen höheren Grades mod. $n$ führt dann zu den Kongruenzen höheren Grades mit einer Unbekannten. Um auch nur die Elemente dieser viel komplizierteren Theorie angreifen zu können, müssen wir das Rechnen mit Restklassen genauer durchdenken. Das Wesentliche an den da vorliegenden Verhältnissen wird uns vielfach in der Folge noch in anderen Formen begegnen, so daß es zweckmäßig ist, den Begriff, welcher so verschiedenartiger Realisierungen fähig ist, herauszuschälen und ihn für sich zum Objekt der Untersuchung zu machen. Es ist dies der \emph{Gruppenbegriff}. Ihm ist das folgende Kapitel gewidmet.

\KOpening{C2}{1}{\Pg{17}Kapitel II.}{Abelsche Gruppen.}{Kapitel II. Abelsche Gruppen}

\setcounter{footnote}{0}\PaperStart{6}{§ 5. Der allgemeine Gruppenbegriff. Das Rechnen mit den Elementen der Gruppe}
\SecTitle{§~5.}{Der allgemeine Gruppenbegriff. Das Rechnen mit den Elementen der Gruppe.}

\emph{Definition der Gruppe:} Ein System $S$ von irgend welchen Elementen $A, B, C \ldots$ heißt eine \textbf{Gruppe}, wenn folgende Bedingungen erfüllt sind:

I. \emph{Es ist eine Vorschrift (\Example{59}Kompositionsregel) gegeben, vermöge der aus einem Elemente $A$ und einem Elemente $B$ stets eindeutig wieder ein Element von $S$, etwa $C$, abgeleitet wird.}

Symbolisch schreiben wir diese Beziehung
\[AB = C \quad \text{und} \quad C = AB \quad \text{oder} \quad (AB) = C.\]
Diese Komposition braucht nicht kommutativ hinsichtlich der Elemente $A$ und $B$ zu sein, d. h. es darf $AB$ von $BA$ verschieden sein.

II. \emph{Für die Komposition soll das assoziative Gesetz gelten:} Für je drei Elemente $A, B, C$ ist also stets
\[A(BC) = (AB)C.\]

III. \emph{Sind $A, A', B$ irgend drei Elemente aus $S$, so soll gelten:}
\[\begin{aligned}{}&\textit{Aus} \quad AB = A'B \quad \textit{folgt} \quad A = A'. \\ &\textit{Aus} \quad BA = BA' \quad \textit{folgt} \quad A = A'. \end{aligned}\]

IV. \emph{Zu je zwei Elementen $A, B$ aus $S$ gibt es ein Element $X$ aus $S$, so daß $AX = B$, und ein Element $Y$ aus $S$, so daß $YA = B$.}

Enthält das System $S$ nur endlich viele verschiedene Elemente --- ihre Anzahl sei $h$ --- so ist IV als Folge von I und III von selbst erfüllt. Denn es durchlaufe in $AX$ das $X$ die $h$ verschiedenen Elemente $X_1, \ldots X_h$ der Gruppe. Dann stellt $AX$ nach I stets wieder ein Element der Gruppe dar, und die so erhaltenen $h$ Elemente sind nach III alle voneinander verschieden, folglich erscheint auf diese Art jedes Gruppenelement genau einmal, insbesondere auch das Ele\Pg{18}ment $B$, es gibt also ein $X$, so daß $AX = B$. Analog schließt man für den zweiten Teil von IV.

Enthält eine Gruppe unendlich viele verschiedene Elemente, so heißt sie \textbf{unendliche Gruppe}; andernfalls eine \textbf{endliche \Example{37}Gruppe vom \Example{38}Grade $\boldsymbol{h}$}, wenn $h$ die Anzahl ihrer Elemente ist.

Die Gruppeneigenschaft kommt einem System $S$ nicht absolut zu, sondern erst im Hinblick auf eine bestimmte Art der Komposition. Bei der einen Art der Komposition kann $S$ eine Gruppe sein, während dieselben Elemente bei einer anderen Verknüpfungsart keine Gruppe zu bilden brauchen.

Beispiele für Gruppen sind:

Das System aller ganzen Zahlen bei Komposition durch Addition. Das System aller positiven (ganzen und gebrochenen) Zahlen bei Komposition durch Multiplikation.

Dagegen bildet das System der positiven ganzen Zahlen allein bei Komposition durch Multiplikation keine Gruppe, weil die Forderung IV nicht erfüllt ist.

Wenn wir ferner zwei ganze Zahlen als gleich betrachten, falls sie nach einem bestimmten Modul $n$ einander kongruent sind, so bildet das System der Reste mod. $n$ bei Komposition durch Addition eine endliche Gruppe vom Grade $n$.

Ebenso bildet das System der zu $n$ teilerfremden Reste mod. $n$ bei Komposition durch Multiplikation eine endliche Gruppe vom Grade $\varphi(n)$. In allen diesen Beispielen ist die Verknüpfungsregel kommutativ. Ein Beispiel für eine nicht-kommutative Gruppe ist etwa das System aller Drehungen um den Mittelpunkt eines regulären Körpers, z. B. eines Würfels, welche den Körper mit sich selbst zur Deckung bringen. Dabei soll die Verknüpfung zweier solcher Drehungen $A$ und $B$, welche $AB$ heißt, diejenige Drehung sein, welche entsteht, wenn man erst $B$ und dann $A$ ausführt.

Auch die Gesamtheit der Permutationen von $n$ Ziffern bildet eine endliche Gruppe. Komposition der Permutation $A$ mit $B$ bedeutet die Permutation $AB$, welche durch Ausübung von $B$ und darauffolgende Ausübung von $A$ entsteht.

Sind zwei Gruppen $\mathfrak{G}_1$ und $\mathfrak{G}_2$ gegeben, deren Elemente resp. durch die Indizes 1 und 2 markiert werden sollen, und läßt sich zwischen den Elementen von $\mathfrak{G}_1$ und $\mathfrak{G}_2$ eine derartige umkehrbar eindeutige Zuordnung (durch $\rightarrow$ bezeichnet) herstellen, daß stets
\[\begin{array}{ll} \text{aus} & A_1 \rightarrow A_2 \quad \text{und} \quad B_1 \rightarrow B_2 \\ \text{folgt} & \qquad A_1 B_1 \rightarrow A_2 B_2, \end{array}\]
\Pg{19}dann nennen wir die beiden Gruppen $\mathfrak{G}_1$ und $\mathfrak{G}_2$ \textbf{isomorph}. Zwei isomorphe Gruppen unterscheiden sich also nur in der Bezeichnung der Elemente und der Bezeichnung der Verknüpfungsoperation. Alle Eigenschaften, welche allein unter Benutzung der Gruppenaxiome I--IV sich aussprechen lassen, kommen daher, wenn sie einer Gruppe zukommen, stets auch jeder zu ihr isomorphen Gruppe zu. Für gruppentheoretische Untersuchungen sind also isomorphe Gruppen als nicht verschieden anzusehen.

Sei nun $\mathfrak{G}$ eine Gruppe. Ihre Elemente sollen im folgenden durch große lateinische Buchstaben bezeichnet sein. Durch das Vorhandensein der Verknüpfung nach I ist das „Produkt“ von zwei Elementen aus $\mathfrak{G}$ definiert. Wir definieren jetzt durch vollständige Induktion das Produkt von $k$ Elementen:

\emph{Definition: Es sei bereits definiert, welches Element von $S$ ein Produkt $A_1 \cdot A_2 \cdot \ldots \cdot A_n$ aus $n$ beliebigen Elementen $A_1, A_2, \ldots A_n$ von $S$ bedeuten soll. Dann definieren wir das Produkt von $n + 1$ beliebigen Elementen $A_1, \ldots A_{n+1}$ von $\mathfrak{G}$ durch die Gleichung}
\[A_1 \cdot A_2 \ldots A_{n+1} = (A_1 \cdot A_2 \ldots A_n) \cdot A_{n+1}.\]
Wir beweisen nun den

\emph{Hilfssatz}: Es ist für beliebiges ganzes $k \geq 3$ auch
\[A_1 \cdot A_2 \ldots A_k = A_1 \cdot (A_2 \cdot A_3 \ldots A_k).\]
Für $k = 3$ ist das offenbar richtig, vermöge des assoziativen Gesetzes II. Ist der Satz aber richtig für $k = n$, dann auch für $k = n + 1$, wie sich aus
\[\begin{aligned} A_1 \cdot A_2 \ldots A_{n+1} &= (A_1 \cdot A_2 \ldots A_n) \cdot A_{n+1} = A_1 (A_2 A_3 \ldots A_n) \cdot A_{n+1} \\ &= A_1 \cdot (A_2 A_3 \ldots A_{n+1}) \end{aligned}\]
ergibt; also ist der Hilfssatz allgemein bewiesen.

Weiter folgt für $1 < l < k$
\[\begin{aligned} (A_1 \cdot A_2 \ldots A_l)(A_{l+1} \ldots A_k) &= [(A_1 \cdot A_2 \ldots A_{l-1}) \cdot A_l](A_{l+1} \ldots A_k) \\ &= (A_1 \cdot A_2 \ldots A_{l-1}) \cdot [A_l \cdot (A_{l+1} \ldots A_k)] \\ &= (A_1 A_2 \ldots A_{l-1})(A_l A_{l+1} \ldots A_k) \end{aligned}\]
d. h. in dem ursprünglichen Produkte dürfen die beiden inneren Klammern, ohne daß das Resultat sich ändert, um eine Stelle nach links verschoben werden. Folglich können sie auch um beliebig viele Stelle nach rechts oder links verschoben werden und folglich ist
\[(A_1 \cdot A_2 \ldots A_l)(A_{l+1} \ldots A_k) = A_1 \cdot A_2 \ldots A_k\]
\Pg{20}ganz unabhängig von der Stelle, wo die Klammern stehen. In einem Produkt von zwei Klammerausdrücken dürfen also, ohne daß dadurch das Resultat geändert wird, die Klammern weggelassen werden, und durch vollständige Induktion beweist man wieder leicht den Satz für mehrere Klammerausdrücke:

\AtKey{\Here-th-t-16}\emph{Satz 16. Ein Produkt von $r + 1$ Klammerausdrücken}
\[(A_1 \ldots A_{n_1}) \cdot (A_{n_1+1} \ldots A_{n_2}) \cdot (A_{n_2+1} \ldots A_{n_3}) \ldots (A_{n_r+1} \ldots A_k)\]
\emph{ändert sich nicht, wenn man die Klammern fortläßt, und ist also unabhängig davon, an welcher Stelle die Klammern stehen,}
\[= A_1 \cdot A_2 \ldots A_k.\]

\AtKey{\Here-th-t-17}\emph{Satz 17. In jeder Gruppe gibt es genau ein Element $E$, so daß}
\[AE = EA = A\]
\emph{für jedes Element $A$ der Gruppe ist. $E$ heißt das \textbf{\Example{12}Einheitselement}.}

Denn es gibt zu $A$ ein $E$ nach IV., so daß
\[AE = A, \quad \text{also auch} \quad YAE = YA.\]
Durchläuft $Y$ alle Gruppenelemente, so gilt dies nach IV auch für $YA = B$, also ist $BE = B$ für jedes $B$, und $E$ von $B$ unabhängig.

Ferner existiert ebenso ein $E'$, so daß für jedes $A$
\[E'A = A.\]
Für $A = E$ folgt
\[E'E = E,\]
und aus $AE = A$ folgt für $A = E'$
\[E'E = E', \quad \text{also} \quad E = E',\]
womit der Satz bewiesen ist. Dieses Einheitselement darf daher als Komponente eines Produktes weggelassen werden, spielt also die Rolle der Zahl 1 in der gewöhnlichen Multiplikation und wird auch mit 1 bezeichnet.

Endlich gibt es wieder nach IV zu jedem $A$ ein $X$ und $Y$, so daß
\[AX = E, \qquad YA = E.\]
Hieraus folgt durch Komposition mit $Y$
\[\begin{gathered} YAX = YE, \quad \text{also} \quad EX = YE, \\ X = Y. \end{gathered}\]
Das so eindeutig zu $A$ definierte Element $X$ nennen wir das \textbf{rezi\Pg{21}proke Element} zu $A$ und bezeichnen es durch $A^{-1}$. Es ist definiert durch
\[A \cdot A^{-1} = A^{-1} \cdot A = E.\]
Jetzt können wir Potenzen eines Elementes $A$ einführen:

Unter $A^m$ verstehen wir für positive ganze $m$ ein „Produkt“ von $m$ Elementen, deren jedes $= A$ ist. Nach Satz \Go{\Here-th-t-16}{16} gilt dann für jedes positive ganze $m, n$
\[A^{m+n} = A^m \cdot A^n = A^n \cdot A^m.\]
Ferner ist nach Satz \Go{\Here-th-t-16}{16}
\[A^m \cdot (A^{-1})^m = E,\]
d. h. $(A^{-1})^m$ das Reziproke zu $A^m$, also $= (A^m)^{-1}$, wir bezeichnen dieses Element durch
\[A^{-m} = (A^{-1})^m = (A^m)^{-1}.\]
Endlich setzen wir für jedes $A$
\[A^0 = E.\]
Genau wie in der elementaren Algebra beweist man für diese Potenzen mit beliebigen ganzen Exponenten:

\AtKey{\Here-th-t-18}\emph{Satz 18. Es ist für alle ganzen Zahlen $m, n$}
\[\begin{gathered} A^m \cdot A^n = A^n \cdot A^m = A^{m+n} \\ (A^m)^n = (A^n)^m = A^{nm}. \end{gathered}\]
Mit Hilfe der Reziproken läßt sich eine Gleichung zwischen Gruppenelementen mit einer Unbekannten auflösen: Durch Multiplikation mit $A^{-1}$ folgt aus
\[AX = B: \quad X = A^{-1}B\]
und aus
\[YA = B: \quad Y = BA^{-1}.\]

\setcounter{footnote}{0}\PaperStart{7}{§ 6. Untergruppen. Einteilung der Gruppe nach einer Untergruppe}
\SecTitle{§~6.}{Untergruppen. Einteilung der Gruppe nach einer Untergruppe.}

Es möge nun ein Teil der Elemente von $\mathfrak{G}$ in bezug auf dieselbe Kompositionsregel für sich bereits eine Gruppe bilden. Ein solcher Teil heißt ein \emph{Teiler} von $\mathfrak{G}$ oder eine \textbf{Untergruppe von $\mathfrak{G}$}. Eine bestimmte Untergruppe sei etwa durch $\mathfrak{U}$ bezeichnet; die verschiedenen zu $\mathfrak{U}$ gehörigen Elemente (endlich oder unendlich viele) seien $U_1, U_2, \ldots$. Ist $A$ ein beliebiges Element aus $\mathfrak{G}$, so wollen wir mit
\[A\mathfrak{U} = (AU_1, AU_2, \ldots)\]
\Pg{22}die Gesamtheit der Elemente $AU_i (i = 1, 2, \ldots)$ bezeichnen. Die Elemente von $\mathfrak{G}$ lassen sich nun in \textbf{\Example{87}Reihen}\footnote{Diese „Reihen“ werden auch „Nebengruppen“ genannt, obwohl nur bei der Reihe $\mathfrak{U}$ die Elemente eine Gruppe bilden.} von der Form $A\mathfrak{U}$ anordnen; dabei gilt

\emph{Hilfssatz}: Haben zwei Reihen $A\mathfrak{U}$ und $B\mathfrak{U}$ ein Element gemein, so haben sie alle Elemente gemein, stimmen also, von der Reihenfolge derselben abgesehen, überhaupt überein.

Ist nämlich $AU_a = BU_b$ ein gemeinsames Element, so folgt $B = AU_a U_b^{-1}$, also
\[B\mathfrak{U} = (AU_a U_b^{-1} U_1, \quad AU_a U_b^{-1} U_2, \ldots).\]
Nun durchläuft aber $U_a U_b^{-1} U_i$ für $i = 1, 2 \ldots$ wegen der Gruppeneigenschaft IV von $\mathfrak{U}$ sämtliche Elemente von $\mathfrak{U}$, es stimmen also in der Tat $A\mathfrak{U}$ und $B\mathfrak{U}$ überein.

Die Anzahl der verschiedenen in einer Reihe $A\mathfrak{U}$ vorkommenden Elemente ist offenbar von der Wahl von $A$ unabhängig, nämlich gleich dem Grad von $\mathfrak{U}$. Dieser Grad heiße $N$, wobei also auch $N = \infty$ sein darf. Jedes Element $A$ von $\mathfrak{G}$ kommt auch wirklich in einer solchen Reihe vor, z. B. $A$ kommt in $A\mathfrak{U}$ vor, weil zu $\mathfrak{U}$ als einer Gruppe jedenfalls das Einheitselement $E$ gehören muß und $AE = A$. Wir erhalten also jedes Element von $\mathfrak{G}$ genau einmal, wenn wir alle Elemente in den verschiedenen vorhandenen Reihen $A\mathfrak{U}$ durchlaufen. Das drücken wir symbolisch durch die Gleichung aus
\[\mathfrak{G} = A_1\mathfrak{U} + A_2\mathfrak{U} + \cdots,\]
worin $A_1\mathfrak{U}, A_2\mathfrak{U}, \ldots$ die verschiedenen existierenden Reihen dieser Art bezeichnen.

Falls nun $\mathfrak{G}$ eine \emph{endliche} Gruppe vom Grade $h$, dann ist auch der Grad $N$ von $\mathfrak{U}$ endlich, und die Zahl der verschiedenen Reihen ist dann auch endlich, etwa $= j$. Da jedes Element von $\mathfrak{G}$ in genau einer Reihe vorkommt und in jeder Reihe genau $N$ verschiedene Elemente enthalten sind, so ist
\[h = j \cdot N\]
und damit ist gezeigt

\AtKey{\Here-th-t-19}\emph{Satz 19. Bei einer endlichen Gruppe vom Grade $h$ ist der Grad $N$ jeder Untergruppe ein Teiler von $h$.}

Der Quotient $\frac{h}{N} = j$ heißt \textbf{Index} der Untergruppe bezüglich $\mathfrak{G}$.

Falls $\mathfrak{G}$ eine \emph{unendliche} Gruppe, so kann sowohl der Grad \Pg{23}von $\mathfrak{U}$ als auch die Anzahl der verschiedenen Reihen unendlich groß sein, und mindestens eines davon muß offenbar auch eintreten. Die Anzahl der verschiedenen Reihen heißt auch hier der \textbf{Index} von $\mathfrak{U}$ bezüglich $\mathfrak{G}$, mag er nun endlich sein oder nicht.

\emph{Unsere weiteren Untersuchungen beziehen sich zunächst auf endliche Gruppen.}

Ein System $S = (U_1, U_2, \ldots)$ von Elementen, die einer endlichen Gruppe $\mathfrak{G}$ angehören, bildet eine Untergruppe von $\mathfrak{G}$, wenn man nur weiß, daß jedes Produkt von zwei Elementen $U$ wieder zu $S$ gehört. Die Gruppenaxiome II und III sind nämlich von selbst erfüllt, I gilt nach Voraussetzung, und IV ist bei endlichen Gruppen eine Folge der übrigen.

Z. B. bilden also die sämtlichen Potenzen eines Elementes $A$ von $\mathfrak{G}$ mit positiven Exponenten stets eine Untergruppe von $\mathfrak{G}$. Diese Potenzen können nicht alle verschieden sein, da $\mathfrak{G}$ nur endlich viele Elemente enthält. Aus $A^m = A^n$ folgt aber $A^{m-n} = E$. Eine gewisse Potenz von $A$ mit von Null verschiedenem Exponenten ist daher stets $= E$.

Um einen Überblick über die Exponenten $q$ zu gewinnen, für die $A^q = E$, bedenken wir, daß diese Exponenten offenbar einen \emph{Modul} bilden. Denn aus $A^q = E$ und $A^r = E$ folgt $A^{q \pm r} = E$. Also sind nach Satz \Go{\Here-th-t-2}{1}\Sic{4} diese $q$ identisch mit allen Vielfachen einer ganzen Zahl $a (> 0)$. Dieser eindeutig durch $A$ bestimmte Exponent $a$ heißt der \textbf{Grad von $A$}. Er hat die Eigenschaft:

$A^r = E$ dann und nur dann, wenn $r \equiv 0 \pmod{a}$.

Das einzige Element vom Grade 1 ist $E$.

Allgemeiner gilt

\AtKey{\Here-th-t-20}\emph{Satz 20. Ist $a$ der Grad von $A$, so ist dann und nur dann}
\[A^m = A^n, \text{ wenn } m \equiv n \pmod{a}.\]
Folglich sind unter den Potenzen von $A$ nur $a$ untereinander verschiedene vorhanden, etwa $A^0 = E, A^1, \ldots A^{a-1}$, und diese bilden nach dem Vorstehenden eine Untergruppe von $\mathfrak{G}$ vom Grade $a$. Aus Satz \Go{\Here-th-t-19}{19} folgt daher weiter

\AtKey{\Here-th-t-21}\emph{Satz 21. Der Grad $a$ jedes Elementes von $\mathfrak{G}$ ist ein Teiler des Grades $h$ von $\mathfrak{G}$ und daher ist}
\[A^h = E\]
\emph{für jedes Element $A$.}

\setcounter{footnote}{0}\PaperStart{8}{§ 7. Abelsche Gruppen. Produkt zweier Abelscher Gruppen}
\SecTitle{\Pg{24}§~7.}{Abelsche Gruppen. Produkt zweier Abelscher Gruppen.}

Diejenigen Gruppen, welche in der Zahlentheorie vorkommen, sind fast ausschließlich solche, deren Kompositionsgesetz \emph{kommutativ} ist: $AB = BA$ für alle ihre Elemente. Gruppen dieser Art heißen \textbf{Abelsche Gruppen}. Wir werden in diesem und dem nächsten Paragraphen eine genauere Untersuchung der Struktur einer beliebigen endlichen Abelschen Gruppe vornehmen. $\mathfrak{G}$ bedeute im Folgenden eine endliche Abelsche Gruppe vom Grade $h$.

\AtKey{\Here-th-t-22}\emph{Satz 22. Geht eine Primzahl $p$ im Grade $h$ von $\mathfrak{G}$ auf, so gibt es in $\mathfrak{G}$ ein Element vom Grade $p$.}

Dann seien $C_1, C_2, \ldots C_h$ die $h$ Elemente von $\mathfrak{G}$, ihre Grade resp. $c_1, c_2, \ldots c_h$. Wir bilden alle Produkte
\FA{0-8}\[C_1^{x_1} \cdot C_2^{x_2} \ldots C_h^{x_h}, \tag{8}\]
worin jedes $x_i$ je ein vollständiges Restsystem mod. $c_i$ durchläuft. Dann erhalten wir $c_1 \cdot c_2 \ldots c_h$ formal verschiedene Produkte, unter ihnen alle Elemente von $\mathfrak{G}$, und da aus zwei verschiedenen Darstellungen desselben Elementes sofort eine Darstellung des Einheitselementes entsteht, so kommen in der Gestalt \FR{0-8}{(8)} alle Elemente gleich oft, etwa $Q$mal vor. Also ist
\[c_1 c_2 \ldots c_h = h \cdot Q.\]
Die in $h$ aufgehende Primzahl $p$ muß daher in mindestens einem $c_i$, etwa $c_1$ aufgehen. Dann ist
\[A = C_1^{\frac{c_1}{p}}\]
nach Satz \Go{\Here-th-t-20}{20} ein Element vom Grade $p$.

\AtKey{\Here-th-t-23}\emph{Satz 23. Sei $h = a_1 \cdot a_2 \ldots a_r$ und die ganzen Zahlen $a_1, \ldots a_r$ zu je zweien teilerfremd. Dann läßt sich jedes Element $C$ von $\mathfrak{G}$ auf eine und nur eine Art in der Form darstellen}
\[C = A_1 \cdot A_2 \ldots A_r\]
\emph{mit den Bedingungen}
\[A_1^{a_1} = A_2^{a_2} \cdots = A_r^{a_r} = E.\]

Man bestimme nämlich $r$ ganze Zahlen $n_1, \ldots n_r$, so daß
\[\frac{h}{a_1} n_1 + \frac{h}{a_2} n_2 + \cdots + \frac{h}{a_r} n_r = 1,\]
was wegen der Voraussetzung über die $a_i$ stets möglich ist nach Satz \Go{\Here-th-t-3}{3}. Setzen wir dann
\[A_i = C^{\frac{h}{a_i} n_i}, \qquad (i = 1, 2 \ldots r)\]
so ist nach Satz \Go{\Here-th-t-21}{21} \Pg{25}
\[A_i^{a_i} = C^{h n_i} = E\]
und damit
\[C = A_1 \cdot A_2 \ldots A_r\]
in der verlangten Form dargestellt. Um die Eindeutigkeit der Darstellung zu erkennen, sei $C = B_1 \cdot B_2 \ldots B_r$ noch eine Darstellung dieser Art. Dann ist
\FA{0-9}\[(B_1 \cdot B_2 \ldots B_r)^{\frac{h}{a_1}} = (A_1 \cdot A_2 \ldots A_r)^{\frac{h}{a_1}}. \tag{9}\]
Weil aber die Komposition kommutativ ist, wovon erst an dieser Stelle Gebrauch gemacht wird, folgt aus \FR{0-9}{(9)}
\[B_1^{\frac{h}{a_1}} \cdot B_2^{\frac{h}{a_1}} \ldots B_r^{\frac{h}{a_1}} = A_1^{\frac{h}{a_1}} \cdot A_2^{\frac{h}{a_1}} \ldots A_r^{\frac{h}{a_1}}.\]
Da nun $\frac{h}{a_1}$ ein Vielfaches von jedem $a_2, a_3 \ldots a_r$ ist, müssen wegen der Voraussetzung über die $A_i$, $B_i$ die Faktoren mit den Indizes $2, 3 \ldots r$ gleich $E$ sein, also
\[B_1^{\frac{h}{a_1}} = A_1^{\frac{h}{a_1}}.\]
Wegen $\left(a_1, \frac{h}{a_1}\right) = 1$ gibt es ganze $x$, $y$ mit $a_1 x + \frac{h}{a_1} y = 1$, und mit Rücksicht auf
\[E = B_1^{a_1} = A_1^{a_1}\]
ist daher
\[B_1 = B_1^{a_1 x + \frac{h}{a_1} y} = A_1^{a_1 x + \frac{h}{a_1} y} = A_1.\]
Allgemein folgt auf diese Art $A_i = B_i$ und damit die Eindeutigkeit der Darstellung von $C$.

Ist $a_i'$ die Anzahl der verschiedenen Elemente $A$ mit der Eigenschaft
\[A^{a_i} = E,\]
so bildet offenbar die Gesamtheit derselben eine Untergruppe von $\mathfrak{G}$ vom Grade $a_i'$ weil das Produkt zweier Elemente dieser Art wieder die gleiche Eigenschaft hat. Nach Satz \Go{\Here-th-t-23}{23} ist jedenfalls
\FA{0-10}\[h = a_1' \cdot a_2' \ldots a_r' = a_1 \cdot a_2 \ldots a_r. \tag{10}\]
Man erkennt nun, daß $a_i' = a_i$ sein muß.

Denn ist $p$ eine Primzahl und $p/a_i'$, so existiert nach Satz \Go{\Here-th-t-22}{22} unter den Elementen $A$ mit $A^{a_i} = E$ eines vom Grade $p$, also gilt $p/a_i$. Daher enthält $a_i'$ keine anderen Primfaktoren als $a_i$. Wegen der Gl. \FR{0-10}{(10)} und weil die $a_i$ zu je zweien teilerfremd sind, muß also $a_i' = a_i$ sein.

\Pg{26}Wir haben damit bewiesen:

\AtKey{\Here-th-t-24}\emph{Satz 24. Ist $c/h$, $\left(\frac{h}{c}, c\right) = 1$ $(c > 0)$, so bildet die Gesamtheit der Elemente von $\mathfrak{G}$ mit der Eigenschaft}
\[A^c = 1\]
\emph{eine Untergruppe vom Grade $c$.}

Der Satz \Go{\Here-th-t-23}{23} legt es nahe, eine besondere Bezeichnung für das Verhalten der Gruppe $\mathfrak{G}$ zu den $r$ Untergruppen der $A_1, \ldots A_r$ einzuführen, aus denen die Gruppe $\mathfrak{G}$ nach jenem Satz aufgebaut werden kann. Man kann $\mathfrak{G}$ einfach als das „Produkt“ dieser Untergruppen definieren. Will man aber, von zwei Gruppen $\mathfrak{G}_1$ und $\mathfrak{G}_2$ ausgehend, erst die Gruppe $\mathfrak{G}$ definieren, welche $\mathfrak{G}_1$ und $\mathfrak{G}_2$ als Untergruppen enthält und welche dann das Produkt dieser Untergruppen genannt werden soll, so hat man zu berücksichtigen, daß von vornherein ein „Produkt“ eines Elementes aus $\mathfrak{G}_1$ mit einem aus $\mathfrak{G}_2$ noch gar keinen Sinn hat.

Wir gehen deshalb so vor: Die Elemente der Abelschen Gruppe $\mathfrak{G}_i$ $(i = 1, 2)$ bezeichnen wir durch den Index $i$. Wir definieren nun eine neue Gruppe, deren Elemente die \emph{Paare} $(A_1, A_2)$ sind, und setzen fest:

1. $(A_1, A_2) = (B_1, B_2)$ bedeutet $A_1 = B_1$ und $A_2 = B_2$.

2. Kompositionsregel für diese Paare soll sein:
\[(A_1, A_2) \cdot (B_1, B_2) = (A_1 B_1, A_2 B_2).\]
Auf diese Art sind die $h_1 \cdot h_2$ neuen Elemente ($h_i$ der Grad von $\mathfrak{G}_i$) zu einer Abelschen Gruppe $\mathfrak{G}$ vereinigt. Das Einheitselement derselben ist $(E_1, E_2)$, wenn $E_i$ das Einheitselement aus $\mathfrak{G}_i$ ist. Die $h_1$ Elemente $(A_1, E_2)$, wobei $A_1$ die Gruppe $\mathfrak{G}_1$ durchläuft, bilden offenbar eine Untergruppe von $\mathfrak{G}$, und diese ist mit $\mathfrak{G}_1$ isomorph, ebenso ist die Gruppe der Elemente $(E_1, A_2)$ mit $\mathfrak{G}_2$ isomorph. Die beiden Untergruppen haben nur das eine Element $(E_1, E_2)$ gemeinsam. Jedes Element aus $\mathfrak{G}$ läßt sich auf genau eine Art als Produkt von zwei Elementen der beiden Untergruppen darstellen:
\[(A_1, A_2) = (A_1, E_2) \cdot (E_1, A_2).\]
Wir definieren endlich

3. $(A_1, E_2) = A_1$, $(E_1, A_2) = A_2$, insbesondere also $E_1 = E_2$.
Diese Festsetzungen „$=$“ sind erlaubt, weil zwischen den Elementen von $\mathfrak{G}$, $\mathfrak{G}_1$ und $\mathfrak{G}_2$ die Relation „$=$“ noch nicht definiert ist, und die Komposition als gleich erklärter Elemente wieder gleiche Re\Pg{27}sultate gibt. Die so durch 1), 2), 3) definierte Gruppe $\mathfrak{G}$ mit den $h_1 \cdot h_2$ Elementen $A_1 \cdot A_2$ nennen wir das \textbf{Produkt der beiden Gruppen} $\mathfrak{G}_1$ und $\mathfrak{G}_2$ und schreiben
\[\mathfrak{G} = \mathfrak{G}_1 \cdot \mathfrak{G}_2 = \mathfrak{G}_2 \cdot \mathfrak{G}_1.\]

Mit Benutzung dieser Terminologie folgt dann sofort aus Satz \Go{\Here-th-t-23}{23}, da diese Produktbildung assoziativ ist:

\AtKey{\Here-th-t-25}\emph{Satz 25. Jede endliche Abelsche Gruppe läßt sich als Produkt von Abelschen Gruppen darstellen, deren Grade \Example{79}Primzahlpotenzen sind.}

\setcounter{footnote}{0}\PaperStart{9}{§ 8. Basis einer Abelschen Gruppe}
\SecTitle{§~8.}{Basis einer Abelschen Gruppe.}

Und nun können wir folgenden Satz beweisen, der uns völligen Aufschluß über die Struktur der allgemeinsten endlichen Abelschen Gruppe gibt:

\AtKey{\Here-th-t-26}\emph{Satz 26. (Fundamentalsatz über Abelsche Gruppen.) In jeder Abelschen Gruppe $\mathfrak{G}$ vom Grade $h$ $(> 1)$ gibt es gewisse Elemente $B_1, \ldots B_r$ resp. von den Graden $h_1, \ldots h_r$ $(h_i > 1)$ derart, daß man jedes Element von $\mathfrak{G}$ genau einmal in der Form erhält}
\[C = B_1^{x_1} B_2^{x_2} \ldots B_r^{x_r},\]
\emph{wo die ganzen Zahlen $x_i$ unabhängig voneinander je ein vollständiges Restsystem mod. $h_i$ durchlaufen. Überdies sind die $h_i = p_i^{k_i}$ Primzahlpotenzen und $h = h_1 \cdot h_2 \ldots h_r$.}

$r$ derartige Elemente heißen eine \textbf{Basis von $\mathfrak{G}$.}

Nach dem Vorangehenden ergibt sich die Richtigkeit dieses Satzes sofort für beliebiges $h$, wenn er nur bewiesen ist für alle Abelschen Gruppen vom Primzahlpotenzgrad.

Es sei also jetzt der Grad $h$ von $\mathfrak{G} = p^k$, wo $p$ eine Primzahl, $k$ ganz, $\geq 1$. Der Grad jedes Elementes von $\mathfrak{G}$ hat dann einen Wert $p^\alpha$, wo $0 \leq \alpha \leq k$, $\alpha$ ganz.

Ein System von $m$ Elementen $A_1, \ldots A_m$ resp. von den Graden $a_1, \ldots a_m$ heiße \textbf{unabhängig,} wenn
\[\begin{gathered} \text{aus } A_1^{x_1} \cdot A_2^{x_2} \ldots A_m^{x_m} = E \text{ folgt} \\ x_i \equiv 0 \pmod{a_i} \text{ für } i = 1, 2, \ldots m. \end{gathered}\]
Z. B. ist jedes Element $A$ für sich ein unabhängiges Element. Die Potenzprodukte von $m$ unabhängigen Elementen bilden offenbar eine Gruppe, welche genau $a_1 \cdot a_2 \ldots a_m$ verschiedene Elemente enthält. Mit $A_1, \ldots A_m$ sind auch stets die $m + 1$ Elemente $A_1, \ldots A_m, E$ unabhängig und umgekehrt. Wir verabreden jetzt stets eine solche \Pg{28}Numerierung der unabhängigen Elemente, daß die Gradzahlen eine abnehmende Reihe bilden:
\[a_1 \geq a_2 \geq a_3 \ldots \geq a_m \geq 1.\]
Dieses Zahlsystem: $a_1, a_2, \ldots a_m$ heiße das System von Rangzahlen von $A_1, \ldots A_m$, oder der \emph{Rang $R$ von $A_1, \ldots A_m$.} Nun treffen wir eine bestimmte Anordnung unter den Systemen $R$. Es seien zwei unabhängige Systeme
\[\begin{aligned}{}& A_i \text{ vom Grade } a_i = p^{\alpha_i} \qquad (i = 1, 2, \ldots m) \\ & B_q \text{ vom Grade } b_q = p^{\beta_q} \qquad (q = 1, 2, \ldots n) \end{aligned}\]
vorgelegt. Falls $m \neq n$ und etwa $m > n$, definieren wir $\beta_{n+1} = \beta_{n+2} \cdots = \beta_m = 0$. Beide Systeme heißen von \emph{gleichem Rang,} wenn $\alpha_i = \beta_i$ für alle $i = 1, \ldots m$. Im andern Falle heiße der Rang von $(A_1, \ldots A_m)$ \emph{höher} oder \emph{niedriger} als der Rang von $(B_1, \ldots B_n)$, je nachdem, ob die erste nichtverschwindende Differenz $\alpha_i - \beta_i > 0$ oder $< 0$ ist. Fortlassung oder Hinzufügung von Elementen $E$ ändert also den Rang nicht. Ist der Rang von $(A_1, \ldots)$ höher als der von $(B_1, \ldots)$ und dieser höher als der von $(C_1, \ldots)$, so ist auch der Rang von $(A_1, \ldots)$ höher als der von $(C_1, \ldots)$. Für den Rang von Systemen unabhängiger unter einander und von $E$ verschiedener Elemente bestehen offenbar höchstens $h^h$ Möglichkeiten, folglich gibt es Systeme unabhängiger Elemente von höchstmöglichem Rang, solche wollen wir kurz \emph{Maximalsysteme} nennen. Es sei $B_1, \ldots B_r$ ein Maximalsystem, in welchem kein Element $= E$ ist. \emph{Wir zeigen, daß} $B_1, \ldots B_r$ \emph{ein System von \Example{6}Basiselementen ist.} Dazu brauchen wir nur nachzuweisen, daß jedes Element von $\mathfrak{G}$ als Potenzprodukt der $B_i$ darstellbar ist --- und dazu dienen folgende Hilfssätze:

\emph{Hilfssatz} a). Unter den Elementen $B_1, \ldots B_r$ kann keines die $p$\textsuperscript{te} Potenz eines Elementes aus $\mathfrak{G}$ sein.

Wäre nämlich etwa $B_m = C^p$, so wäre auch das aus den $B_1, \ldots B_r$ durch Ersetzung von $B_m$ durch $C$ und eventuelle Änderung der Numerierung entstehende System unabhängig, aber offenbar von höherem Rang als das Maximalsystem $B_1, \ldots B_r$, was nicht möglich ist.

\emph{Hilfssatz} b). Ersetzen wir in dem System $B_1, \ldots B_r$ eines der $B$, etwa $B_m$, durch
\[A = B_m^u B_{m+1}^{x_{m+1}} \ldots B_r^{x_r},\]
wo $u \not\equiv 0 \pmod{p}$, die $x_i$ aber beliebige ganze Zahlen, so ändert \Pg{29}sich der Rang nicht, und auch das neue System ist wieder ein Maximalsystem.

Denn $A$ hat denselben Grad wie $B_m$, weil die Grade von $B_{m+1}, \ldots B_r$ nicht größer als der von $B_m$, also Teiler von diesem sind, ferner ist jedes Potenzprodukt aus $A, B_{m+1}, \ldots B_r$ auch als Potenzprodukt von $B_m, B_{m+1}, \ldots B_r$ darstellbar und umgekehrt. Mithin ist auch das neue System unabhängig, also ein Maximalsystem.

\emph{Hilfssatz} c). Falls ein Element $C^p$ als Potenzprodukt der $B_i$ darstellbar ist, so gilt dasselbe von $C$.

Ist nämlich
\FA{0-11}\[C^p = B_1^{x_1} \ldots B_r^{x_r}, \tag{11}\]
so sind alle $x_i \equiv 0 \pmod{p}$. Denn wäre $x_m = u$ der erste durch $p$ nicht teilbare Exponent, so ersetze man $B_m$ im System der $B_i$ durch
\[A = B_m^{u} B_{m+1}^{x_{m+1}} \ldots B_r^{x_r} = C^p B_1^{-x_1} \ldots B_{m-1}^{-x_{m-1}}.\]
Dieses neue System wäre nach b) wieder ein Maximalsystem, enthielte aber die $p$\textsuperscript{te} Potenz eines Elementes, nämlich $A$, im Widerspruch zu a). Mithin kann man in \FR{0-11}{(11)} $x_i = p y_i$ setzen mit ganzen $y_i$ und daher
\[(C^{-1} B_1^{y_1} \ldots B_r^{y_r})^p = 1.\]
Wäre nun $C$ nicht als Potenzprodukt der $B_i$ darstellbar, so würde das auch für alle $C^n$ mit $n \not\equiv 0 \pmod{p}$ gelten, und es wäre auch obige Klammer
\[C' = C^{-1} B_1^{y_1} \ldots B_r^{y_r} \neq 1,\]
also ein Element vom Grade $p$. Mithin wären auch die $r + 1$ Elemente
\[B_1, B_2, \ldots B_r, C'\]
unabhängig, richtig angeordnet nach abnehmenden Gradzahlen (weil der Grad von $B_r$ größer als 1 und daher $\geq p$ ist), hätten aber einen höheren Rang als das Maximalsystem $B_1, \ldots B_r$, was unmöglich ist. Also ist die Annahme falsch und c) bewiesen.

Durch wiederholte Anwendung von c) ergibt sich aber die Darstellbarkeit jedes Elementes $A$ von $\mathfrak{G}$ durch die $B_i$. Denn ist $A$ vom Grade $p^m$, so ist
\[A^{p^m} = 1\]
sicher durch die $B_i$ darstellbar, also nach c) auch $A^{p^{m-1}}$, und also auch $A^{p^{m-2}}$, wenn $m > 1$, usf. bis wir zu $A^{p^0} = A$ selbst gelangen.

\Pg{30}Die Elemente einer Basis von $\mathfrak{G}$ sind durch $\mathfrak{G}$ nicht eindeutig bestimmt. Gewisse Eigenschaften der Basis sind aber doch charakteristisch für $\mathfrak{G}$ selbst. Als wichtigste durch $\mathfrak{G}$ allein bestimmte Konstante kommt in Betracht die Anzahl $e = e(p)$ derjenigen Basiselemente, deren Grad durch die Primzahl $p$ teilbar ist; wir nennen $e$ \textbf{die zu $p$ gehörige \Example{9}Basiszahl}. Ihre Unabhängigkeit von der Auswahl der Basiselemente wird gezeigt durch

\AtKey{\Here-th-t-27}\emph{Satz 27. Ist $p$ eine Primzahl, so ist die Anzahl der verschiedenen Elemente von $\mathfrak{G}$ mit der Eigenschaft}
\[A^p = 1\]
\emph{gleich $p^e$, wo $e$ die zu $p$ gehörige Basiszahl.}

Denn wenn $B_1, B_2, \ldots B_e$ diejenigen Basiselemente sind, deren Grade Potenzen von $p$ sind, so folgt aus
\[A = B_1^{x_1} B_2^{x_2} \ldots B_e^{x_e} B_{e+1}^{x_{e+1}} \ldots B_r^{x_r} \text{ und } A^p = 1\]
die Reihe der Kongruenzen
\[p x_i \equiv 0 \pmod{h_i} \qquad i = 1, 2, \ldots r,\]
also für $i = e + 1, \ldots r$ wegen $(h_i, p) = 1 : x_i \equiv 0 \pmod{h_i}$ und für $i = 1, 2, \ldots e$ wegen $h_i = p^{k_i}$
\[x_i \equiv 0 \left(\text{mod. } \frac{h_i}{p}\right);\]
und auch umgekehrt haben diese Kongruenzen die Gleichung $A^p = 1$ zur Folge. Die Anzahl der mod. $h_i$ inkongruenten Lösungen jeder dieser Kongruenzen ist 1 für $i = e + 1, \ldots r$ und $p$ für $i = 1, 2, \ldots e$. Mithin ist die Anzahl der inkongruenten Lösungssysteme $p^e$.

Die Aussage ist auch richtig, wenn $p$ nicht im Gruppengrade $h$ aufgeht, weil dann $e = 0$ ist.

Die einfachsten Abelschen Gruppen entstehen durch Potenzieren eines Elementes: $A^0 = 1, A, A^2, \ldots$ und $A^{-1}, A^{-2}, \ldots$. Wenn alle Elemente einer Abelschen Gruppe Potenzen eines einzigen von ihnen sind, so heißt die Gruppe \textbf{zyklisch} und $A$ ein \textbf{\Example{17}erzeugendes Element} der Gruppe. Hier gilt

\AtKey{\Here-th-t-28}\emph{Satz 28. Eine Abelsche Gruppe $\mathfrak{G}$ vom Grade $h$ ist dann und nur dann zyklisch, wenn für jede in $h$ aufgehende Primzahl $p$ die Anzahl der Elemente $A$ mit $A^p = 1$ gleich $p$ ist.}

Nach dem vorhergehenden Satz ist diese Bedingung gleichbedeutend mit der: Es soll die zu $p$ gehörige Basiszahl $= 1$ sein.

Die Bedingung ist notwendig. Denn wenn
\[C, C^2, \ldots C^{h-1}, C^h = 1\]
\Pg{31}die $h$ Elemente von $\mathfrak{G}$ sind, so folgt aus $A^p = 1$ für $A = C^x$
\[\begin{aligned} px &\equiv 0 \pmod{h} \\ x &\equiv 0 \left(\text{mod. } \frac{h}{p}\right) \end{aligned}\]
d. h. $x$ hat mod. $h$ einen der $p$ Werte $\frac{h}{p}, 2\frac{h}{p}, \ldots p \cdot \frac{h}{p}$, und umgekehrt erhält man so auch $p$ verschiedene Elemente $A$ mit $A^p = 1$.

Die Bedingung ist aber auch hinreichend; denn wenn die Zerlegung von $h$ in verschiedene Primfaktoren $h = p_1^{k_1} \ldots p_r^{k_r}$ ist, so gehört zu jedem $p_i$ nach Voraussetzung nur ein Basiselement; es sind also alle Elemente von $\mathfrak{G}$ von der Form
\[A = B_1^{x_1} \ldots B_r^{x_r},\]
wo
\[B_i^{h_i} = 1 \quad \text{mit} \quad h_i = p_i^{k_i}.\]
Dann erhält man aber $h$ verschiedene Elemente, also alle Elemente von $\mathfrak{G}$, wenn man etwa die sukzessiven Potenzen von
\[C = B_1 \cdot B_2 \ldots B_r\]
bildet. Ist $u$ der Grad von $C$, so folgt nämlich wegen der Basiseigenschaft der $B$
\[u \equiv 0 \pmod{h_i} \quad \text{für} \quad i = 1, 2, \ldots r,\]
und da die $h_i$ zu je zweien teilerfremd sind, ist also $u$ durch $h_1 \ldots h_r = h$ teilbar, also $= h$, da es nicht größer sein kann.

\setcounter{footnote}{0}\PaperStart{10}{§ 9. Komposition der Nebengruppen. Die Faktorgruppe}
\SecTitle{§~9.}{Komposition der \Example{66}Nebengruppen. Die \Example{19}Faktorgruppe.}

Ist $\mathfrak{U}$ eine Untergruppe der Abelschen Gruppe $\mathfrak{G}$, also selbst auch Abelsch, so gibt $\mathfrak{U}$ zur Entstehung einer weiteren Gruppe Anlaß. Mit $\mathfrak{U}$ sind nämlich eindeutig nach \Go{\Here-7}{§ 6} die Reihen oder Nebengruppen $A\mathfrak{U}$ bestimmt. Ihre Anzahl ist $\frac{h}{N}$, wo $N$ der Grad von $\mathfrak{U}$; wir bezeichnen sie mit $R_1, R_2, \ldots$ Zwischen den $R$ setzen wir jetzt ein Verknüpfungsgesetz fest durch folgende Überlegung. Sind $A_1$ und $A_1'$ Elemente aus $R_1$, $A_2$ und $A_2'$ aus $R_2$, so gehören $A_1 A_2$ und $A_1' A_2'$ derselben Reihe $R_3$ an. Denn
\[\begin{aligned} A_1' &= A_1 U_1 \\ A_2' &= A_2 U_2 \end{aligned}\]
wo $U_1, U_2$ Elemente von $\mathfrak{U}$ sind, also $A_1' A_2' = A_1 A_2 U_1 U_2$ (Hierbei benutzen wir, daß die Verknüpfung der Elemente von $\mathfrak{G}$ kommu\Pg{32}tativ ist.) Da $A_1 A_2$ und $A_1' A_2'$ sich also nur um einen Faktor aus $\mathfrak{U}$ unterscheiden, so gehören sie zu derselben Reihe $R_3$ und daher ist $R_3$ eindeutig durch $R_1$ und $R_2$ bestimmt. Wir schreiben
\[R_1 \cdot R_2 = R_3.\]
Bei dieser Art von Komposition der $R$ sind die Gruppenaxiome I--III erfüllt. Überdies ist offenbar diese Komposition kommutativ. Mithin bilden die Reihen $R$ eine Abelsche Gruppe $\mathfrak{R}$ vom Grade $\frac{h}{N}$.

\emph{Definition: Die so definierte Gruppe $\mathfrak{R}$ heißt die \textbf{Faktorgruppe} von $\mathfrak{U}$. Ihr Grad ist gleich dem Index von $\mathfrak{U}$. Man schreibt}
\[\mathfrak{R} = \mathfrak{G}/\mathfrak{U}.\]
Wir können sie auch so beschreiben: Sie entsteht aus $\mathfrak{G}$, wenn man zwei Elemente von $\mathfrak{G}$ als nicht verschieden ansieht, sobald sie sich nur um ein Element von $\mathfrak{U}$ als Faktor voneinander unterscheiden, und wenn man im übrigen die Kompositionsregel von $\mathfrak{G}$ beibehält.

Wir werden späterhin diese Begriffsbildungen vorzugsweise auf den Fall anzuwenden haben, daß $\mathfrak{U}$ die Gruppe derjenigen Elemente aus $\mathfrak{G}$ ist, welche sich als $p$\textsuperscript{te} Potenzen von Elementen aus $\mathfrak{G}$ darstellen lassen, wobei $p$ eine in $h$ aufgehende Primzahl ist. Diese Untergruppe $\mathfrak{U}$ mag insbesondere jetzt mit $\mathfrak{U}_p$ bezeichnet werden. Es gilt

\AtKey{\Here-th-t-29}\emph{Satz 29. Der Grad von $\mathfrak{G}/\mathfrak{U}_p$ ist $p^e$, wenn $e$ die zu $p$ gehörige Basiszahl von $\mathfrak{G}$ ist. Die Gruppe $\mathfrak{G}/\mathfrak{U}_p$ ist isomorph mit der Gruppe der Elemente $C$ von $\mathfrak{G}$, wofür $C^p = 1$.}

In der Tat erkennen wir aus Satz \Go{\Here-th-t-26}{26}, daß sich jedes Element $X$ von $\mathfrak{G}$ in der Form
\[X = B_1^{x_1} B_2^{x_2} \ldots B_e^{x_e} A^p\]
darstellen läßt, wo die $B_1, \ldots B_e$ die $e$ zur Primzahl $p$ gehörigen Basiselemente sind, und die $e$ Zahlen $x_1, \ldots x_e$ mod. $p$ eindeutig bestimmt durch $X$ sind, während $A^p$ eine geeignet gewählte $p$\textsuperscript{te} Potenz d. h. ein Element aus $\mathfrak{U}_p$ ist. Ein solches Element $X$ ist dann und nur dann eine $p$\textsuperscript{te} Potenz, wenn alle $x_i \equiv 0 \pmod{p}$ sind. Folglich ist die Anzahl der durch $\mathfrak{U}_p$ bestimmten Reihen oder Nebengruppen gleich der Anzahl der mod. $p$ verschiedenen Systeme $x_i$, d. h. $= p^e$. Die $p$\textsuperscript{te} Potenz jeder Nebengruppe ist mit dem System $\mathfrak{U}_p$ selbst identisch, d. h. in der Gruppe $\mathfrak{G}/\mathfrak{R}_p$\Sic{5} vom Grade $p^e$ hat jedes Element den Grad $p$, wenn es nicht das Einheitselement ist. $\mathfrak{G}/\mathfrak{U}_p$ muß also genau $e$ Basiselemente enthalten, jedes vom Grade \Pg{33}$p$. Dieselbe Struktur hat nach Satz \Go{\Here-th-t-27}{27} die Gruppe der $C$ mit $C^p = 1$. Im übrigen sieht man, daß in der Faktorgruppe die $e$ Reihen
\[B_i \mathfrak{U} \qquad i = 1, 2, \ldots e\]
ein System von Basiselementen bilden, und in der Gruppe der $C$ mit $C^p = 1$ sind die $e$ Elemente
\[B_i^{\frac{h_i}{p}} \qquad i = 1, 2, \ldots e\]
Basiselemente. Beide Gruppen sind daher isomorph.

\setcounter{footnote}{0}\PaperStart{11}{§ 10. Charaktere Abelscher Gruppen}
\SecTitle{§~10.}{Charaktere Abelscher Gruppen.}

Da das Kompositionsgesetz einer Abelschen Gruppe kommutativ ist wie die gewöhnliche Multiplikation, so verhalten sich ihre Elemente wegen der symbolischen Gleichung $A^h = 1$ formal ähnlich wie $h$-te \Example{13}Einheitswurzeln, also wie gewisse Zahlen, und es liegt die Frage nahe, ob es nicht möglich ist, die Untersuchung Abelscher Gruppen überhaupt in eine Frage über Zahlen zu transformieren, etwa in folgender Art:

Es soll jedem Element $A$ einer bestimmten Abelschen Gruppe $\mathfrak{G}$ eine Zahl, etwa mit $\chi(A)$ bezeichnet, zugeordnet werden, so daß für je zwei Elemente $A$, $B$ aus $\mathfrak{G}$ stets
\FA{0-12}\[\chi(A) \cdot \chi(B) = \chi(AB) \tag{12}\]
ist, der Komposition der Elemente also die Multiplikation der zugeordneten Zahlen entspricht.

Die Aufstellung aller dieser „Funktionen“ $\chi(A)$ ergibt sich vermöge des Fundamentalsatzes in folgender Weise.

Die triviale Lösung „$\chi(A) = 0$ für alle $A$“ bleibe bei Seite.

Zunächst muß für das Einheitselement
\[\chi(E) = 1\]
sein. Denn für jedes $A$ ist
\[\chi(A)\, \chi(E) = \chi(A \cdot E) = \chi(A).\]

Ist weiter $B_1, \ldots B_r$ eine Basis von $\mathfrak{G}$, so folgt durch wiederholte Anwendung von \FR{0-12}{(12)} für
\FA{0-13}\[\begin{gathered} A = B_1^{x_1} \cdot B_2^{x_2} \ldots B_r^{x_r} \\ \chi(A) = \chi(B_1)^{x_1} \ldots \chi(B_r)^{x_r}, \end{gathered} \tag{13}\]
folglich ist $\chi(A)$ für jedes Element $A$ bekannt, wenn es für die $r$ Basiselemente $B_i$ bekannt ist. Diese Werte $\chi(B_i)$ sind aber nicht \Pg{34}willkürlich, sondern müssen so gewählt werden, daß alle Exponentensysteme $x_i$, welche zu demselben $A$ führen, auch in \FR{0-13}{(13)} denselben Wert für $\chi(A)$ ergeben. D. h. es muß $\chi(B_i)$ eine solche Zahl sein, daß
\[\chi(B_i)^{x_i}\]
nur von dem Werte von $x_i$ mod. $h_i$ abhängt. Wegen $1 = \chi(E) = \chi(B_i^{h_i}) = \chi(B_i)^{h_i}$ ist $\chi(B_i) \neq 0$ und also eine $h_i$-te Einheitswurzel.

Diese Bedingung ist aber auch hinreichend. Denn seien
\[\chi(B_m) = \zeta_m\]
für $m = 1, \ldots r$ irgend welche $h_m$-ten Einheitswurzeln,
\[\zeta_m = e^{\frac{2\pi i}{h_m} \cdot a_m}, \qquad (a_m \text{ beliebig ganz})\]
so definieren wir
\FA{0-14}\[\chi(A) = \zeta_1^{x_1} \ldots \zeta_r^{x_r}, \quad \text{wenn } A = B_1^{x_1} \ldots B_r^{x_r}. \tag{14}\]
Da der Ausdruck $\chi(A)$ in der Tat nur davon abhängt, welcher Restklasse die $x_m$ mod. $h_m$ angehören, und da diese durch das Element $A$ eindeutig bestimmt ist, so ist $\chi(A)$ damit eindeutig erklärt und genügt auch der Forderung \FR{0-12}{(12)}. Nun gibt es genau $h_m$ verschiedene Einheitswurzeln des Grades $h_m$, entsprechend den Werten $a_m = 1, 2, \ldots h_m$. Folglich existieren genau $h = h_1 \cdot h_2 \ldots h_r$ formal verschiedene Funktionen $\chi(A)$, von denen auch keine zwei für alle Elemente identisch sind, da sie ja für mindestens ein Basiselement differieren. Damit ist bewiesen:

\AtKey{\Here-th-t-30}\emph{Satz 30. Es gibt genau $h$ verschiedene Funktionen $\chi(A)$, welche die Eigenschaft haben: $\chi(AB) = \chi(A) \cdot \chi(B)$ und $\chi(A)$ nicht $= 0$ für alle Elemente $A$ von $\mathfrak{G}$. Jedes $\chi$ ist eine $h$-te Einheitswurzel.}

Eine jede solche Funktion $\chi(A)$ heißt ein \textbf{\Example{42}Gruppencharakter} oder \textbf{Charakter von $\mathfrak{G}$}.

Unter den Charakteren $\chi(A)$ ist einer für alle $A = 1$, er heißt der \emph{\Example{43}Hauptcharakter.} Umgekehrt ist genau ein Element, nämlich $E$, vorhanden, so daß $\chi(E) = 1$ für jeden Charakter.

Die Charaktere lassen sich selbst wieder zu einer Abelschen Gruppe vom Grade $h$ vereinigen. Denn sind $\chi_1(A)$ und $\chi_2(A)$ Charaktere, so erfüllt auch $f(A) = \chi_1(A) \cdot \chi_2(A)$ die Definitionsgleichungen eines $\chi$, ist also auch ein Charakter von $\mathfrak{G}$. Durchläuft $\chi(A)$ alle Charaktere und ist $\chi_1(A)$ ein bestimmter, so durchläuft auch $\chi(A) \chi_1(A)$ alle Charaktere von $\mathfrak{G}$. Verstehen wir unter $\sum\limits_{A}$ eine Summe, er\Pg{35}streckt über alle $h$ Elemente $A$ von $\mathfrak{G}$, unter $\sum\limits_{\chi}$ eine Summe, erstreckt über alle $h$ Charaktere $\chi$, so gilt

\AtKey{\Here-th-t-31}\emph{Satz 31. Es ist}
\[\begin{aligned} \sum\limits_{A} \chi(A) &= \left\{ \begin{array}{ll} h, & \textit{wenn } \chi \textit{ der Hauptcharakter.} \\ 0, & \textit{wenn } \chi \textit{ nicht der Hauptcharakter.} \end{array} \right. \\ \sum\limits_{\chi} \chi(A) &= \left\{ \begin{array}{ll} h, & \textit{wenn } A = E. \\ 0, & \textit{wenn } A \neq E. \end{array} \right. \end{aligned}\]
Die erste Hälfte jeder Aussage ist trivial, da jeder Summand dann $= 1$ ist. Ist $B$ ein beliebiges Element, so durchläuft mit $A$ auch $AB$ alle Elemente von $\mathfrak{G}$, also ist
\[\begin{gathered} \sum\limits_{A} \chi(A) = \sum\limits_{A} \chi(AB) = \chi(B) \sum\limits_{A} \chi(A), \text{ also} \\ (1 - \chi(B)) \sum\limits_{A} \chi(A) = 0. \end{gathered}\]
Ist nun $\chi$ nicht der Hauptcharakter, so ist $\chi(B) \neq 1$ für mindestens ein $B$, also ist die $\sum\limits_{A}$ gleich 0.

Ebenso sei $\chi_1$ ein beliebiger Charakter, dann ist
\[\begin{gathered} \sum\limits_{\chi} \chi(A) = \sum\limits_{\chi} \chi_1(A)\, \chi(A) = \chi_1(A) \sum\limits_{\chi} \chi(A) \\ (1 - \chi_1(A)) \sum\limits_{\chi} \chi(A) = 0 \end{gathered}\]
Ist $A \neq E$, so ist für mindestens einen Charakter $\chi_1(A) \neq 1$, also ist $\sum\limits_{\chi}$ gleich 0.

Das Element $A$ ist durch die $h$ Zahlen $\chi_n(A)$, wenn $\chi_n$ für $n = 1, 2 \ldots h$ die $h$ Charaktere sind, eindeutig bestimmt. Denn hätte ein zweites Element $B$ dieselben Werte $\chi_n(B)$, so wäre $\chi_n(AB^{-1}) = 1$ für alle $n$, und $AB^{-1}$ das Einheitselement, also $A = B$.

Die $h$ Zahlen $\chi_n(A)$ sind aber nicht beliebig. Vielmehr gilt folgender

\AtKey{\Here-th-t-32}\emph{Satz 32. Ist $A$ ein Element vom Grade $f$, so ist $\chi_n(A)$ eine $f$-te Einheitswurzel. Unter den $h$ Zahlen $\chi_n(A)$ für $n = 1, \ldots h$ kommen alle $f$-ten Einheitswurzeln gleich oft, nämlich $\frac{h}{f}$ mal vor.}

Zunächst ist nämlich wegen $A^f = 1$ : $\chi_n(A)^f = \chi_n(A^f) = \chi_n(1) = 1$, also der 1. Teil des Satzes richtig. Sei nun $\zeta$ eine beliebige $f$-te Einheitswurzel, so betrachte man die Summe \Pg{36}
\[\sum\limits_{n=1}^{h} (\zeta^{-1} \chi_n(A) + \zeta^{-2} \chi_n(A^2) + \cdots + \zeta^{-f} \chi_n(A^f)) = S.\]
Da nach Voraussetzung $A^m$ für $1 < m < f$ nicht das Einheitselement ist --- wenn wir den trivialen Fall $f = 1$, d. h. $A = E$ ausschließen ---, so folgt nach Satz \Go{\Here-th-t-31}{31}, wenn wir die Summe in $f$ einzelne Summen spalten, $S = h$.

Andrerseits ist jede Klammer gleich $\varepsilon + \varepsilon^2 + \cdots + \varepsilon^f$, wo
\[\varepsilon = \zeta^{-1} \chi_n(A), \quad \varepsilon^f = 1,\]
also gleich 0 oder $f$, je nachdem ob $\varepsilon \neq 1$ oder $= 1$ ist, d. h. ob $\chi_n(A) \neq \zeta$ oder $= \zeta$ ist. Bezeichnet $k$ die Anzahl der Charaktere $\chi_n(A)$, wofür $\chi_n(A) = \zeta$, so folgt also $S = kf$, in Verbindung mit dem ersten Resultat daher
\[kf = h, \quad k = \frac{h}{f},\]
unabhängig von $\zeta$, was zu beweisen war.

\emph{Die Gruppe der Charaktere ist übrigens isomorph mit der Gruppe $\mathfrak{G}$ selbst.} Man ordne etwa den Basiselementen $B_q$ je eine primitive $h_q$-te Einheitswurzel, etwa
\[\zeta_q = e^{\frac{2\pi i}{h_q}}\]
zu. Dann ist jeder Charakter $\chi(A)$ durch die $r$ Basischaraktere
\[\chi_q(A) = \zeta_q^{x_q} \qquad (q = 1, 2 \ldots r)\]
eindeutig in der Form
\[\chi(A) = \chi_1^{y_1}(A) \cdot \chi_2^{y_2}(A) \ldots \chi_r^{y_r}(A),\]
wenn
\[A = B_1^{x_1} \ldots B_r^{x_r},\]
darstellen, wobei die $y_q$ eindeutig mod. $h_q$ bestimmte ganze Zahlen sind. Ordnen wir jetzt dem Charakter
\[\chi = \chi_1^{y_1} \chi_2^{y_2} \ldots \chi_r^{y_r}\]
das Element
\[B_1^{y_1} B_2^{y_2} \ldots B_r^{y_r}\]
zu, so ist damit offenbar eine isomorphe Beziehung zwischen der Gruppe der Charaktere und der Gruppe $\mathfrak{G}$ hergestellt.

Mit Hilfe der Charaktere einer Abelschen Gruppe läßt sich jede Untergruppe festlegen. Nimmt man irgend welche verschiedene Charaktere $\chi_1, \chi_2, \ldots \chi_k$ von $\mathfrak{G}$, so bildet die Gesamtheit der Elemente $U$, wofür $\chi_1(U) = \chi_2(U) = \cdots \chi_k(U) = 1$ offenbar eine Unter\Pg{37}gruppe $\mathfrak{U}$ von $\mathfrak{G}$, da mit zwei Elementen $U_1$, $U_2$ auch das Produkt $U_1 \cdot U_2$ jene Eigenschaft hat.

Daß man aber auch jede Untergruppe $\mathfrak{U}$ von $\mathfrak{G}$ auf diese Art erhält, erkennt man folgendermaßen: Sei $\mathfrak{U}$ eine beliebige Untergruppe von $\mathfrak{G}$; die Faktorgruppe $\mathfrak{G}/\mathfrak{U}$, deren Elemente die verschiedenen Nebengruppen $A\mathfrak{U}$ sind, ist auch eine Abelsche Gruppe und besitzt demgemäß genau $j$ Charaktere, die etwa mit $\lambda_1(A\mathfrak{U})$, $\lambda_2(A\mathfrak{U}) \ldots \lambda_j(A\mathfrak{U})$ bezeichnet seien. Mit ihrer Hilfe definieren wir einen Charakter $\chi_k(A)$ durch die Festsetzung
\[\chi_k(A) = \lambda_k(A\mathfrak{U}) \quad \text{für } k = 1, 2 \ldots j.\]
Für jedes $k$ ist diese Festsetzung eindeutig, da jedes Element $A$ nur einer einzigen Nebengruppe angehört. Ferner ist für irgend zwei Elemente $A$, $B$ von $\mathfrak{G}$ stets
\[\chi_k(A) \cdot \chi_k(B) = \lambda_k(A\mathfrak{U}) \cdot \lambda_k(B\mathfrak{U}) = \lambda_k(AB\mathfrak{U}) = \chi_k(AB),\]
mithin ist wirklich $\chi_k(A)$ ein Charakter der Gruppe $\mathfrak{G}$. Die sämtlichen Charaktere $\lambda_k(A\mathfrak{U})$ für $k = 1, 2 \ldots j$ haben den Wert 1 nur für das Einheitselement der Gruppe $\mathfrak{G}/\mathfrak{U}$, d. h. für diejenige Nebengruppe, die mit $\mathfrak{U}$ selbst identisch ist. Also sind alle $j$ Charaktere $\chi_k(A)$ nur genau für diejenigen Elemente $A$ sämtlich gleich 1, die zu $\mathfrak{U}$ gehören. D. h. die Untergruppe $\mathfrak{U}$ ist zu definieren als die Gesamtheit derjenigen Elemente $A$, wofür die $j$ Bedingungen
\FA{0-15}\[\chi_k(A) = 1 \quad \text{für } k = 1, 2 \ldots j \tag{15}\]
erfüllt sind.

Diese $j$ Bedingungen, denen jedes einzelne Element $A$ aus $\mathfrak{U}$ zu genügen hat, sind aber nicht unabhängig voneinander, da mit $\chi_1$ und $\chi_2$ auch $\chi_1 \cdot \chi_2 = \chi_3$ unter den $\chi_k$ vorkommt, also die Bedingung $\chi_3(A) = 1$ aus den beiden $\chi_1(A) = \chi_2(A) = 1$ schon folgt. Um die Anzahl der voneinander unabhängigen unter den $j$ Bedingungen \FR{0-15}{(15)} zu ermitteln, bedenken wir, daß die $\lambda_k$, welche die $\chi_k$ eindeutig definieren, als die Gesamtheit der Charaktere der Gruppe $\mathfrak{G}/\mathfrak{U}$ eine mit dieser isomorphe Gruppe bilden und daher durch eine Basis darstellbar sind, etwa $\lambda_1, \ldots \lambda_{r_0}$, wenn $r_0$ die Anzahl der Basiselemente von $\mathfrak{G}/\mathfrak{U}$ ist. D. h. jeder Charakter $\lambda_k$ ist ein Potenzprodukt dieser $r_0$ Charaktere. Aus den $r_0$ Bedingungen
\[\chi_1(A) = \chi_2(A) = \cdots = \chi_{r_0}(A) = 1\]
folgt also bereits das Erfülltsein aller $j$ Bedingungen \FR{0-15}{(15)} für $A$ und damit die Zugehörigkeit von $A$ zu $\mathfrak{U}$. Ist $h_i$ der Grad des Basischarakters $\lambda_i$, und sind $\zeta_i$ $(i = 1, 2 \ldots r_0)$ beliebig gegebene \Pg{38}$h_i$-te Einheitswurzeln, so gibt es aber stets eine Nebengruppe $A\mathfrak{U}$, so daß $\lambda_i(A\mathfrak{U}) = \zeta_i$ für $i = 1, 2 \ldots r_0$. Damit ist also bewiesen:

\AtKey{\Here-th-t-33}\emph{Satz 33. Ist $\mathfrak{U}$ eine Untergruppe von $\mathfrak{G}$ und hat die Faktorgruppe $\mathfrak{G}/\mathfrak{U}$ $r_0$ Basiselemente, so gibt es unter den $h$ Charakteren zu $\mathfrak{G}$ $r_0$ Charaktere $\chi_i$ von Primzahlpotenzgrad $h_i$ $(i = 1, 2 \ldots r_0)$, derart daß die $r_0$ Bedingungen}
\[\chi_i(A) = 1 \qquad (i = 1, 2 \ldots r_0)\]
\emph{für alle und nur die Elemente $A$ aus $\mathfrak{U}$ erfüllt sind, während andrerseits stets Elemente $B$ in $\mathfrak{G}$ existieren, wofür jene $r_0$ Charaktere $\chi_i(B)$ beliebig vorgegebene $h_i$-te Einheitswurzeln sind.}

\setcounter{footnote}{0}\PaperStart{12}{§ 11. Unendliche Abelsche Gruppen}
\SecTitle{§~11.}{Unendliche Abelsche Gruppen.}

Die Theorie der unendlichen Abelschen Gruppen ist gegenwärtig noch in keiner Richtung von ähnlicher Abgeschlossenheit, wie die vorstehend entwickelte Theorie der endlichen Abelschen Gruppen. Die wenigen Sätze, welche darüber existieren, beziehen sich auf Gruppen, welche noch weiter spezialisiert sind. Die Begriffe und Tatsachen, welche im weiteren Verlauf dieser Darstellung innerhalb der Arithmetik eine Anwendung finden, sollen in diesem Paragraphen auseinandergesetzt werden. Übrigens wird die Theorie der unendlichen Abelschen Gruppen erst später, von \Go{\Here-C4}{Kap. IV} ab in der Theorie der Körper Verwendung finden.

In einer unendlichen Gruppe $\mathfrak{G}$ unterscheiden wir Elemente endlichen Grades und solche von \textbf{unendlichem Grade}, je nachdem, ob eine Potenz des Elementes einmal gleich $E$ ist oder nicht --- die nullte Potenz natürlich ausgenommen. Wie sich später an Beispielen zeigen wird, kann es vorkommen, daß eine unendliche Abelsche Gruppe nur Elemente von unendlichem Grade enthält ($E$ ausgenommen) oder auch nur solche von endlichem Grade.

Wir nennen ein System von endlich vielen Elementen aus $\mathfrak{G}$ $A_1, A_2, \ldots A_r$, $T_1, T_2, \ldots T_q$, wobei jedes $A$ unendlichen Grad, jedes $T_i$ einen endlichen Grad $h_i$ habe, voneinander \textbf{unabhängig}, wenn eine Relation
\[A_1^{x_1} A_2^{x_2} \ldots A_r^{x_r} T^{y_1}\Sic{6} \ldots T_q^{y_q} = 1\]
mit ganzen $x$, $y$ nur dann besteht, wenn alle $x_i = 0$ und jedes $y_i \equiv 0 \pmod{h_i}$ ist. In diesem Falle stellt der Ausdruck auf der linken Seite offenbar lauter verschiedene Elemente dar, wenn jedes $x$ alle ganzen (positiven und negativen) Zahlen, jedes $y_i$ ein vollständiges Restsystem mod. $h_i$ durchläuft.

\Pg{39}Ein System von endlich oder unendlich vielen Elementen aus $\mathfrak{G}$: $A_i$ $(i = 1, 2, \ldots)$, $T_k$ $(k = 1, 2 \ldots)$ ($A_i$ von unendlicher Ordnung, $T_k$ von endlicher Ordnung), heiße eine \textbf{Basis von $\mathfrak{G}$}, wenn jedes Element von $\mathfrak{G}$ sich in der Form
\[A_1^{x_1} A_2^{x_2} \ldots T_1^{y_1} T_2^{y_2} \ldots = C\]
darstellen läßt, wobei

1. die Exponenten $x_i$ und $y_k$ ganze Zahlen und nur endlich viele $\neq 0$,

2. durch $C$ die Exponenten $x_i$ eindeutig, die Exponenten $y_k$ eindeutig mod. $h_k$ bestimmt sein sollen.

Die Elemente einer Basis müssen offenbar zu je endlich vielen unabhängig sein. --- Die Forderung, daß die Grade $h_k$ Primzahlpotenzen sein sollen, stellen wir der Einfachheit halber hier nicht.

Eine Basis heiße endlich, wenn sie nur aus endlich vielen Elementen besteht.

\AtKey{\Here-th-t-34}\emph{Satz 34. Wenn eine unendliche Abelsche Gruppe $\mathfrak{G}$ eine endliche Basis besitzt, so hat auch jede Untergruppe von $\mathfrak{G}$ eine endliche Basis.}

Es sei etwa $B_1, B_2, \ldots B_m$ eine Basis von $\mathfrak{G}$, worin $B_1, \ldots B_r$ die Elemente von unendlich hohem Grade, $B_{r+1}, \ldots B_m$ diejenigen der endlichen Grade $h_1, \ldots h_{m-r}$ sein mögen. Wir betrachten die Exponentensysteme aller Potenzprodukte
\[U = B_1^{u_1} \ldots B_m^{u_m},\]
welche zu $\mathfrak{U}$ gehören; auch die letzten $u_{r+1}, \ldots u_m$ sollen alle, nicht nur die mod. $h_i$ verschiedenen Zahlen durchlaufen, soweit das Produkt zu $\mathfrak{U}$ gehört. Wegen der Gruppeneigenschaft von $\mathfrak{U}$ gilt aber offenbar: Mit den Exponentensystemen $(u_1, \ldots u_m)$ und $(u_1', \ldots u_m')$ treten bei Elementen $U$ stets auch die Systeme $(u_1 + u_1', \ldots u_m + u_m')$ und $(u_1 - u_1', \ldots u_m - u_m')$ auf. Fassen wir insbesondere für ein bestimmtes $k$ die zu $\mathfrak{U}$ gehörigen Elemente
\FA{0-16}\[U = B_k^{z_k} B_{k+1}^{z_{k+1}} \ldots B_m^{z_m} \qquad (1 \leq k \leq m) \tag{16}\]
ins Auge, bei denen also $u_1 = \cdots u_{k-1} = 0$ ist --- solche gibt es, da ja, wenn alle $u_t = 0$ sind, das zu $\mathfrak{U}$ gehörige Einheitselement herauskommt --- so bildet die Gesamtheit der in \FR{0-16}{(16)} möglichen ersten Exponenten $z_k$ einen Modul von ganzen Zahlen im Sinne von \Go{\Here-2}{§ 1}, falls nicht etwa immer $z_k = 0$. Alle Zahlen eines Moduls sind aber identisch mit den Vielfachen einer gewissen ganzen Zahl; mithin gibt es, wenn nicht immer $z_k = 0$, ein Element $U_k$ in $\mathfrak{U}$ mit einem solchen $r_k \neq 0$, \Pg{40}
\[U_k = B_k^{r_k} B_{k+1}^{r'_{k+1}} \ldots,\]
daß in \FR{0-16}{(16)} $z_k$ ein Vielfaches dieses $r_k$ ist. Unter den --- eventuell in unendlicher Zahl vorhandenen --- $U_k$ mit diesem $r_k$ wählen wir für jedes $k = 1, \ldots m$ ein bestimmtes aus, wobei $U_k = E$, $r_k = 0$ gesetzt werden soll, falls in \FR{0-16}{(16)} für dieses $k$ immer $z_k = 0$ ist.

Wir zeigen, daß als Produkt dieser Elemente $U_1, \ldots U_m$ jedes Element aus $\mathfrak{U}$ darstellbar ist. Sei nämlich
\[U = B_1^{u_1} \ldots B_m^{u_m}\]
ein Element aus $\mathfrak{U}$. Nach dem Vorangehenden ist $u_1$ ein Vielfaches von $r_1$, $u_1 = v_1 r_1$, und daher
\FA{0-17}\[U U_1^{-v_1} = B_2^{u_2'} B_3^{u_3'} \ldots B_m^{u'_m} \tag{17}\]
ein Potenzprodukt nur noch der $B_2, \ldots B_m$, das wegen der Gruppeneigenschaft auch noch zu $\mathfrak{U}$ gehört. Sollte $r_1 = 0$, $U_1 = E$ sein, so ist $v_1 = 0$ zu nehmen. In \FR{0-17}{(17)} muß ebenso $u_2'$ ein Vielfaches von $r_2$, falls dieses $\neq 0$, sein, $u_2' = v_2 r_2$. Wenn aber $r_2 = 0$, so muß ja auch $u_2' = 0$ sein, und wir nehmen $v_2 = 0$. Jedenfalls ist dann $U U_1^{-v_1} U_2^{-v_2}$ ein Element aus $\mathfrak{U}$ und als Potenzprodukt nur noch der $B_3 \ldots B_m$ darstellbar usf., bis wir in dieser Art auf das Einheitselement kommen und eine Darstellung
\[U = U_1^{v_1} U_2^{v_2} \ldots U_m^{v_m}\]
erhalten.

Die $U_1, \ldots U_r$ sind von unendlichem Grade, soweit sie $\neq E$ sind, die übrigen von endlichem.

Die Potenzprodukte der $U_{r+1} \ldots U_m$ bilden eine endliche Abelsche Gruppe und lassen sich daher nach Satz \Go{\Here-th-t-26}{26} durch eine Basis $C_1, \ldots C_q$ darstellen. Wir behaupten nun, daß $U_1, \ldots U_r$, $C_1, \ldots C_q$, wenn wir die Elemente $U_i = E$ weglassen, eine Basis von $\mathfrak{U}$ bilden. Jedes Element aus $U$\Sic{7} läßt sich zunächst durch die $U_1, \ldots U_m$, also auch durch $U_1, \ldots U_r$, $C_1, \ldots C_q$ darstellen. Ist nun
\FA{0-18}\[U_1^{v_1} U_2^{v_2} \ldots U_r^{v_r} C_1^{c_1} \ldots C_q^{c_q} = 1 \tag{18}\]
eine Darstellung des Einheitselementes, wobei $v_i = 0$ für $U_i = E$ (d. h. $r_i = 0$) angenommen ist, so folgt durch Einsetzen der $B_i$ an Stelle der $U_i$ und $C_k$, zunächst
\[v_1 r_1 = 0,\]
also entweder $v_1 = 0$ oder $r_1 = 0$, in letzterem Falle aber auch $v_1 = 0$ infolge der Verabredung. Ebenso darauf $v_2 = 0$ usf. $v_r = 0$. Da weiter die $C_k$ eine Basis der endlichen Gruppe bilden, so muß alsdann in \FR{0-18}{(18)} jedes $c_k$ ein Vielfaches des Grades von $C_k$ sein. Da nun jedes \Pg{41}Element durch die $U_i$ und $C_k$ gleich oft, also so oft wie das Einheitselement dargestellt wird, so bilden in der Tat jene Elemente eine Basis von $\mathfrak{U}$, was zu beweisen war.

Das Hauptinteresse nehmen diejenigen unendlichen Abelschen Gruppen in Anspruch, in denen außer $E$ kein Element von endlichem Grade auftritt. Solche Gruppen mögen \textbf{\Example{88}reine unendliche Gruppen} heißen, die andern \textbf{\Example{35}gemischte} Gruppen.

Mit $\mathfrak{G}$ ist gleichzeitig auch jede Untergruppe von $\mathfrak{G}$ eine reine Gruppe. Sei $\mathfrak{U}$ insbesondere eine Untergruppe von $\mathfrak{G}$ von endlichem Index (\Go{\Here-7}{§ 6}). Dann muß eine gewisse Potenz jedes Elementes von $\mathfrak{G}$ mit von Null verschiedenem Exponenten stets zu $\mathfrak{U}$ gehören. Denn ist $A$ ein Element aus $\mathfrak{G}$, so sind die Reihen oder Nebengruppen
\[A\mathfrak{U}, A^2\mathfrak{U}, \ldots A^m\mathfrak{U} \ldots\]
nicht alle untereinander verschieden, da ja der Index endlich sein soll. Also muß einmal $A^m\mathfrak{U} = A^n\mathfrak{U}$ sein, d. h. $A^{m-n}$ zu $\mathfrak{U}$ gehören, wobei $m - n \neq 0$. Bei dem obigen Beweise, angewandt auf $\mathfrak{G}$ und $\mathfrak{U}$, kann daher offenbar nie der Fall $r_k = 0$, $U_k = E$ eintreten, da ja stets ein Wertsystem $z_k \neq 0, z_{k+1} = \ldots z_m = 0$ existiert, so daß
\[U_k = B_k^{z_k} \text{ zu } \mathfrak{U} \text{ gehört.}\]
Daraus ergibt sich unmittelbar

\AtKey{\Here-th-t-35}\emph{Satz 35. Ist $\mathfrak{G}$ eine reine unendliche Gruppe mit der endlichen Basis $B_1, \ldots B_n$, so hat jede Untergruppe $\mathfrak{U}$ von $\mathfrak{G}$ von endlichem Index eine Basis $U_1, \ldots U_n$ von der Form}
\[\begin{array}{llll} U_1 = & B_1^{r_{11}} & B_2^{r_{12}} \ldots & B_n^{r_{1n}}, \\ U_2 = & & B_2^{r_{22}} \ldots & B_n^{r_{2n}}, \\ \vdots & & & \\ U_n = & & & B_n^{r_{nn}} \end{array}\]
\emph{mit $r_{ii} \neq 0$ für $i = 1, 2, \ldots n$.}

\AtKey{\Here-th-t-36}\emph{Satz 36. Der Index von $\mathfrak{U}$ innerhalb $\mathfrak{G}$ ist $j = |r_{11} \cdot r_{22} \ldots r_{nn}|$.}

Zum Beweise haben wir festzustellen, wieviel Elemente in $\mathfrak{G}$ existieren, die sich nicht nur um einen Faktor aus $\mathfrak{U}$ unterscheiden. Wir zeigen zunächst, daß ein Element
\[B_1^{x_1} B_2^{x_2} \ldots B_n^{x_n},\]
wo alle $|x_i| < r_{ii}$, nur dann zu $\mathfrak{U}$ gehört, wenn alle $x_i = 0$ sind. Es muß nämlich nach der Definition der $U_i$ bei dem vorigen Beweise $x_1$ durch $r_{11}$ teilbar und, da $|x_1| < r_{11}$, also $= 0$ sein. Dann aber muß $x_2$ durch $r_{22}$ teilbar und folglich auch $= 0$ sein usf.

\Pg{42}Daraus folgt dann weiter, daß unter den $j = |r_{11} \cdot r_{22} \ldots r_{nn}|$ Elementen
\FA{0-19}\[\left. \begin{array}{l} B_1^{z_1} \cdot B_2^{z_2} \ldots B_n^{z_n}, \\ 0 \leq z_i < r_{ii} \end{array} \right\} \tag{19}\]
sich keine zwei um einen Faktor aus $\mathfrak{U}$ unterscheiden; es gibt daher mindestens $j$ verschiedene Nebengruppen --- repräsentiert durch je eines dieser Elemente. Andererseits erhalten wir aber aus diesen durch Multiplikation mit allen Elementen aus $\mathfrak{U}$ sämtliche Elemente aus $\mathfrak{G}$, und $j$ ist daher der genaue Wert des Index. Denn zu einem beliebigen Produkte der $B_k, B_{k+1} \ldots B_n$
\[P = B_k^{x_k} B_{k+1}^{x_{k+1}} \ldots B_n^{x_n}\]
läßt sich stets eine ganze Zahl $b_k$ so bestimmen, daß
\[P U_k^{-b_k} = B_k^{z_k} B_{k+1}^{z'_{k+1}} \ldots\]
und hierin der erste Exponent $z_k$ die Bedingung $0 \leq z_k < r_{kk}$ erfüllt. Offenbar ist $z_k$ der kleinste positive Rest von $x_k$ mod. $r_{kk}$. Durch mehrmalige Anwendung dieses Schlusses erkennen wir, daß zu jedem $A$ aus $\mathfrak{G}$ eine Exponentenfolge $b_1, \ldots b_n$ gefunden werden kann, so daß
\[A U_1^{-b_1} U_2^{-b_2} \ldots U_n^{-b_n}\]
ein Element aus dem System \FR{0-19}{(19)} ist; mithin unterscheidet sich $A$ von einem dieser Elemente nur um einen Faktor aus $\mathfrak{U}$.

Wir untersuchen jetzt den Zusammenhang zwischen verschiedenen Basissystemen einer Gruppe $\mathfrak{G}$, um die allein durch $\mathfrak{G}$ bestimmten Eigenschaften einer Basis zu finden.

\AtKey{\Here-th-t-37}\emph{Satz 37. Besitzt die reine unendliche Gruppe $\mathfrak{G}$ eine endliche Basis aus $n$ Elementen $B_1, \ldots B_n$, so ist $n$ die von der Auswahl der Basis unabhängige Maximalzahl unabhängiger Elemente in $\mathfrak{G}$.}

Da die $B_1, \ldots B_n$ jedenfalls unabhängig sind, so gibt es $n$ unabhängige Elemente in $\mathfrak{G}$ und wir brauchen also nur noch zu zeigen, daß $n + 1$ Elemente in $\mathfrak{G}$ nicht unabhängig sind. In der Tat besteht zwischen $n + 1$ beliebigen Elementen
\[A_i = B_1^{c_{i1}} \cdot B_2^{c_{i2}} \ldots B_n^{c_{in}} \qquad (i = 1, 2 \ldots n + 1)\]
die Relation
\[A_1^{x_1} A_2^{x_2} \ldots A_{n+1}^{x_{n+1}} = 1,\]
wenn wir die $n + 1$ ganzen Zahlen $x_i$ so wählen, daß sie den $n$ linearen homogenen Gleichungen
\[\sum\limits_{i=1}^{n+1} x_i c_{ik} = 0 \qquad (k = 1, 2 \ldots n)\]
\Pg{43}genügen. Das ist bekanntlich stets möglich, da die Koeffizienten $c_{ik}$ ganze Zahlen sind.

\AtKey{\Here-th-t-38}\emph{Satz 38. Aus einer Basis $B_1, \ldots B_n$ einer reinen unendlichen Gruppe $\mathfrak{G}$ erhält man sämtliche Basissysteme $B_1', \ldots B_n'$} von $\mathfrak{G}$ in der Form
\[B_i' = B_1^{a_{i1}} \cdot B_2^{a_{i2}} \ldots B_n^{a_{in}}, \qquad (i = 1, 2 \ldots n)\]
\emph{wo das Exponentensystem $a_{ik}$ aus beliebigen ganzen Zahlen mit der Determinante $\pm 1$ besteht.}

Erstens bilden die $B_i'$ stets eine Basis. Dazu braucht man nur zu zeigen, daß man die $B_i$ durch die $B_i'$ darstellen kann. Die Gleichung
\[B_m = B_1'^{x_1} \cdot B_2'^{x_2} \ldots B_n'^{x_n}\]
ist erfüllt, wenn man die ganzen Zahlen $x$ so wählt, daß die $n$ Gleichungen
\[x_1 a_{1i} + x_2 a_{2i} + \cdots x_n a_{ni} = \left\{ \begin{array}{l} 0, \text{ wenn } i \neq m \\ 1, \text{ wenn } \mathrm{i} = m \end{array} \right.\]
gelten. Da die Determinante der (ganzen) Koeffizienten $= \pm 1$ ist und die rechten Seiten auch ganz sind, sind die $x$ eindeutig bestimmte ganze Zahlen.

Sollen zweitens $n$ Elemente
\[B_i' = B_1^{c_{i1}} \ldots B_n^{c_{in}} \qquad (i = 1, 2 \ldots n)\]
eine Basis bilden, so muß $B_q$ durch die $B_i'$ darstellbar sein,
\[B_q = B_1'^{b_{q1}} \cdot B_2'^{b_{q2}} \ldots B_n'^{b_{qn}}, \qquad (q = 1, \ldots n)\]
und wenn man hier für die $B'$ wieder die $B$ einträgt, erhält man wegen der Basiseigenschaft der $B$ die $n^2$ Gleichungen
\[\sum\limits_{i=1}^{n} b_{qi} c_{ik} = \left\{ \begin{array}{l} 0, \text{ wenn } q \neq k, \\ 1, \text{ wenn } q = k. \end{array} \right.\]
Die Determinante dieses Schemas ist daher $= 1$, andererseits aber nach dem Multiplikationssatz der Determinantentheorie gleich dem Produkt der beiden Determinanten $|b_{ik}|$ und $|c_{ik}|$. Jede von diesen ganzen Zahlen muß also in 1 aufgehen, ist daher selbst $= \pm 1$; also $|c_{ik}| = \pm 1$.

Durch Kombination der letzten drei Sätze ergibt sich endlich

\AtKey{\Here-th-t-39}\emph{Satz 39. Ist $\mathfrak{G}$ eine reine unendliche Gruppe mit endlicher Basis $B_1, \ldots B_n$, $\mathfrak{U}$ eine Untergruppe von endlichem Index $j$, so hat auch $\mathfrak{U}$ eine endliche Basis $U_1 \ldots U_n$, und in den $n$ Gleichungen}
\[U_i = B_1^{a_{i1}} B_2^{a_{i2}} \ldots B_n^{a_{in}}. \qquad (i = 1, 2 \ldots n)\]
\emph{ist stets die Determinante $|a_{ik}|$ dem Betrage nach gleich $j$.}

\Pg{44}Die letzte Behauptung trifft zu für die spezielle in Satz \Go{\Here-th-t-36}{36} erwähnte Basis. Der Übergang von dieser speziellen Basis $U'$ zu einer beliebigen Basis $U$ findet nach Satz \Go{\Here-th-t-38}{38} durch ein Exponentenschema mit der Determinante $\pm 1$ statt. Beim Übergang von $B$ zu $U$ erhält man aber offenbar ein Exponentenschema, dessen Determinante gleich dem Produkt der Determinanten ist, welche beim Übergang von $B$ zu $U'$ und von $U'$ zu $U$ auftreten, also gleich $\pm j$ ist.

Wir formulieren schließlich noch ein einfaches Kriterium dafür, daß $\mathfrak{U}$ von endlichem Index ist:

\AtKey{\Here-th-t-40}\emph{Satz 40. Ist $\mathfrak{G}$ eine Gruppe mit endlicher Basis $B_1, \ldots B_m$, so ist eine Untergruppe $\mathfrak{U}$ dann und nur dann von endlichem Index, wenn von jedem Element von $\mathfrak{G}$ eine Potenz zu $\mathfrak{U}$ gehört.}

Ist die $N_h$\textsuperscript{te} Potenz $(N_h > 0)$ von $B_h$ zu $\mathfrak{U}$ gehörig, und setzt man
\[N = N_1 \cdot N_2 \ldots N_m,\]
so gehört auch $B_h^N$ zu $\mathfrak{U}$ und folglich die $N$\textsuperscript{te} Potenz jedes Elementes ebenfalls zu $\mathfrak{U}$. Daher unterscheidet jedes Element aus $\mathfrak{G}$ sich von einem
\[B_1^{x_1} \ldots B_m^{x_m} \qquad (0 \leq x_i < N)\]
um einen Faktor aus $\mathfrak{U}$, es gibt daher höchstens $N^m$ verschiedene Nebengruppen, repräsentiert durch obige Elemente. Der Index von $U$\Sic{8} ist also endlich.

Umgekehrt können im Falle eines endlichen Index die unendlich vielen Reihen
\[A\mathfrak{U}, A^2\mathfrak{U}, A^3\mathfrak{U} \ldots\]
nicht alle voneinander verschieden sein, es muß also eine Potenz von $A$ zu $\mathfrak{U}$ gehören.

Wir erkennen auch, daß die Definition der Faktorgruppe $\mathfrak{G}/\mathfrak{U}$ sich unverändert von den endlichen Gruppen auf unendliche Abelsche Gruppen überträgt, wobei es nicht in Betracht kommt, ob die Gruppe $\mathfrak{G}$ eine Basis besitzt.

\KOpening{C3}{1}{\Pg{45}Kapitel III.}{Abelsche Gruppen in der rationalen Zahlentheorie.}{Kapitel III. Abelsche Gruppen in der rationalen Zahlentheorie}

\setcounter{footnote}{0}\PaperStart{13}{§ 12. Gruppen ganzer Zahlen bei Addition und bei Multiplikation}
\SecTitle{§~12.}{Gruppen ganzer Zahlen bei Addition und bei Multiplikation.}

In den Elementen der rationalen Zahlentheorie haben wir es beständig mit Abelschen Gruppen zu tun. Die Gesamtheit der ganzen Zahlen hat die Eigenschaften:

I) $a+b$ ist eine ganze Zahl, wenn $a$ und $b$ es sind; $a+b=b+a$

II) $a+(b+c)=(a+b)+c$

III) Aus $a+b=a'+b$ folgt $a=a'$

IV) Zu $a$ und $b$ gibt es eine ganze Zahl $x$, so daß $a+x=b$.
Bei Komposition durch Addition bildet also die Gesamtheit der (positiven und negativen!) ganzen Zahlen eine unendliche Abelsche Gruppe $\mathfrak{G}$. Das Einheitselement ist die Zahl Null: $a+0=a$. Diese Gruppe entsteht durch Komposition des Elementes 1 mit sich selbst. Wir haben es also mit einer \emph{reinen Gruppe} mit \emph{einem} Basiselement, also einer \emph{zyklischen Gruppe} zu tun. Auch die ganzen Zahlen eines Moduls bilden offenbar eine Abelsche Gruppe, und zwar eine Untergruppe von $\mathfrak{G}$. Was wir früher über einen Modul im Satz \Go{\Here-th-t-2}{2} bewiesen haben, drückt sich in der Terminologie der Gruppentheorie so aus: \emph{Jede Untergruppe einer unendlichen zyklischen Gruppe ist wieder eine zyklische Gruppe.}

Der Modul der durch eine feste Zahl $k$ teilbaren Zahlen bildet eine Untergruppe $\mathfrak{U}_k$ von $\mathfrak{G}$. Der Index von $\mathfrak{U}_k$ ist die Anzahl der verschiedenen ganzen Zahlen, die sich nicht um ein Element aus $\mathfrak{U}_k$, d. h. um ein Vielfaches von $k$ additiv unterscheiden; es ist also der Index von $\mathfrak{U}_k$ gleich der Anzahl der mod. $k$ inkongruenten Zahlen, d. h. $=k$ ($k>0$ angenommen). Was wir in der Gruppentheorie Reihen oder Nebengruppen $A\mathfrak{U}_k$ nannten, ist in diesem Fall das System der Zahlen, die aus einer bestimmten $a$ durch Komposition \Pg{46}mit allen Elementen aus $\mathfrak{U}_k$, also durch Hinzufügen aller Vielfachen von $k$ entstehen; \emph{die Nebengruppen sind also einfach die verschiedenen Restklassen mod. $k$.} Die Komposition der Nebengruppen, welche uns zur Faktorgruppe $\mathfrak{G}/\mathfrak{U}_k$ führte, erscheint hier als eine Komposition der Restklassen mod. $k$, die man als Addition der Restklassen bezeichnen wird.

Die $k$ Restklassen mod. $k$ bilden also bei Komposition durch Addition eine Abelsche Gruppe, welche mit der Faktorgruppe $\mathfrak{G}/\mathfrak{U}_k$ isomorph ist.

In allen diesen Fällen handelt es sich um zyklische, also sehr einfache Gruppen. Wichtiger und schwieriger ist die Untersuchung der andern Art von Komposition der Zahlen, der Multiplikation.

Wir stellen zunächst fest, daß die positiven ganzen Zahlen bei Komposition durch Multiplikation \emph{keine Gruppe} bilden, da wohl die Gruppenaxiome I--III, nicht aber IV gelten: Es gibt zu ganzen $a$, $b$ nicht immer ein ganzes $x$ mit $ax=b$. Ziehen wir aber die gebrochenen Zahlen mit hinzu, so sehen wir:

\emph{Bei Komposition durch Multiplikation bilden die positiven rationalen Zahlen eine unendliche Abelsche Gruppe, und zwar eine reine Gruppe $\mathfrak{M}$.} Das Einheitselement ist die Zahl 1. Der Satz über die eindeutige Zerlegbarkeit der ganzen Zahlen in Primfaktoren besagt offenbar:

\emph{In der Gruppe $\mathfrak{M}$ bilden die positiven Primzahlen eine unendliche Basis.}

Die einfachsten Untergruppen von $\mathfrak{M}$ erhält man etwa in Gestalt aller rationalen Zahlen, zu deren Darstellung nur bestimmte (endlich oder unendlich viele) Primzahlen gebraucht werden.

Durch Hinzunahme der negativen rationalen Zahlen (exkl. 0) erhalten wir eine erweiterte Gruppe, in der ein Element endlichen Grades, nämlich $-1$, vorkommt.

Wir wollen jetzt die Restklassen mod. $n$ durch eine Art Multiplikation komponieren. Seien $A$ und $B$ zwei Restklassen mod. $n$ und $a_1\equiv a_2 \pmod{n}$, $b_1\equiv b_2 \pmod{n}$ je zwei Repräsentanten von $A$ und $B$, so ist $a_1b_1\equiv a_2b_2 \pmod{n}$; d. h. die Restklasse, welcher $a_1\cdot b_1$ angehört, ist allein durch die Klassen $A$, $B$ bestimmt, nicht abhängig von der Wahl der Repräsentanten. Die so durch $A$, $B$ definierte Klasse schreiben wir $A\cdot B$ oder kürzer $AB$. Offenbar ist $AB=BA$ und $A(BC)=(AB)C$. Die Restklassen mod. $n$ bilden aber keine Gruppe, da $R_0A=R_0B$ für jedes $A$, $B$, wenn $R_0$ die Restklasse der Null bedeutet, also Axiom III nicht erfüllt ist.

\Pg{47}Sind aber $A$ und $B$ zu $n$ teilerfremde Restklassen mod. $n$, so gilt das auch für $AB$. Und aus $ab\equiv a'b \pmod{n}$ folgt $a\equiv a' \pmod{n}$, wenn $b$ und $n$ teilerfremd sind. Damit ist bewiesen:

\AtKey{\Here-th-t-41}\emph{Satz 41. Bei Komposition durch Multiplikation bildet das System aller Restklassen mod. $n$ keine Gruppe. Wohl aber bilden die $\varphi(n)$ zu $n$ teilerfremden Restklassen bei Komposition durch Multiplikation eine Abelsche Gruppe. Diese heiße schlechtweg die \textbf{„Gruppe der Restklassen mod. $n$“} und werde mit $\mathfrak{R}(n)$ bezeichnet. Das Einheitselement ist die Klasse, welche $1$ enthält.}

Aus dieser Tatsache entnehmen wir als Folge des Gruppensatzes \Go{\Here-th-t-21}{21} sofort den \emph{Fermatschen Satz}: $A^{\varphi(n)}=E$ oder $a^{\varphi(n)}\equiv 1 \pmod{n}$, wenn $(a,n)=1$.

Wir stellen uns die Aufgabe, die Struktur dieser endlichen Abelschen Gruppe anzugeben.

\setcounter{footnote}{0}\PaperStart{14}{§ 13. Struktur der Gruppe R(n) der zu n teilerfremden Restklassen mod. n}
\SecTitle{§~13.}{Struktur der Gruppe $\mathfrak{R}(n)$ der zu $n$ teilerfremden Restklassen mod. $n$.}

Zunächst reduzieren wir die Untersuchung von $\mathfrak{R}(n)$ auf den Fall, daß $n$ eine Primzahlpotenz ist, durch

\AtKey{\Here-th-t-42}\emph{Satz 42. Sei $(n_1,n_2)=1$, $n=n_1\cdot n_2$. Dann ist}
\[\mathfrak{R}(n)=\mathfrak{R}(n_1)\cdot\mathfrak{R}(n_2).\]

Man ordne nämlich jedem Element $A$ von $\mathfrak{R}(n)$ ein Paar von Elementen $C_1$ aus $\mathfrak{R}(n_1)$ und $C_2$ aus $\mathfrak{R}(n_2)$ folgendermaßen zu: Ist $a$ eine Zahl aus $A$, so wähle man irgend zwei Zahlen $c_1$, $c_2$ gemäß den Bedingungen
\FA{0-20}\[\begin{aligned} c_1&\equiv a \pmod{n_1}\\ c_2&\equiv a \pmod{n_2}. \end{aligned}\tag{20}\]
Die Restklasse $C_1$ mod. $n_1$ von $c_1$ ist eindeutig durch $A$ bestimmt, ebenso die Restklasse $C_2$ mod. $n_2$ von $c_2$. Wir setzen
\[A=(C_1,C_2).\]
$C_1$ gehört zu $\mathfrak{R}(n_1)$ und $C_2$ zu $\mathfrak{R}(n_2)$ Sind\Sic{9} umgekehrt $c_1$ und $c_2$ zwei zu $n_1$ resp. $n_2$ teilerfremde Zahlen, so gibt es nach Satz \Go{\Here-th-t-15}{15} wegen $(n_1,n_2)=1$ ein eindeutig nach dem Modul $n=n_1\cdot n_2$ bestimmtes $a$, welches \FR{0-20}{(20)} erfüllt. Offenbar folgt weiter aus
\[A=(C_1,C_2),\quad A'=(C_1',C_2')\]
auch
\[AA'=(C_1C_1',C_2C_2').\]

\Pg{48}Die Gruppe $\mathfrak{R}(n)$ ist damit in der Tat als Produkt der Gruppen $\mathfrak{R}(n_1)$ und $\mathfrak{R}(n_2)$ dargestellt.

Durch wiederholte Anwendung des Satzes für ein Produkt aus verschiedenen Primzahlen $p_1,p_2,\ldots p_k$ folgt
\[\mathfrak{R}(p_1^{\alpha_1}p_2^{\alpha_2}\ldots p_k^{\alpha_k})=\mathfrak{R}(p_1^{\alpha_1})\cdot\mathfrak{R}(p_2^{\alpha_2})\ldotp\quad\mathfrak{R}(p_k^{\alpha_k}).\]
Die Untersuchung von $\mathfrak{R}(n)$ ist damit auf den Fall einer Primzahlpotenz $n$ zurückgeführt.

\AtKey{\Here-th-t-43}\emph{Satz 43. Ist $p$ eine Primzahl, so ist die Gruppe $\mathfrak{R}(p)$ der Restklassen mod. $p$ eine zyklische Gruppe vom Grade $p-1$.}

Nach Satz \Go{\Here-th-t-28}{27}\Sic{10} brauchen wir nur zu zeigen, daß, wenn $q$ eine in $p-1$ aufgehende Primzahl ist, die Anzahl der Klassen $A$ mit $A^q=1$ gleich $q$ ist. (Nach Satz \Go{\Here-th-t-22}{22} muß sie ja mindestens $q$ sein). Die Anzahl dieser Klassen $A$ ist aber identisch mit der Anzahl der mod. $p$ inkongruenten Zahlen $a$ mit $a^q\equiv 1 \pmod{p}$, d. h. mit der Anzahl der mod. $p$ verschiedenen Wurzeln von $x^q-1\equiv 0 \pmod{p}$. Nach Satz \Go{\Here-th-t-12}{12} ist diese höchstens gleich dem Grade $q$, weil der Modul eine Primzahl ist. Mithin ist sie genau gleich $q$.

Es gibt daher eine erzeugende Klasse mod. $p$. Jede Zahl $g$ aus dieser Klasse heißt eine \textbf{\Example{78}Primitivzahl} mod. $p$. $g$ ist darnach eine Primitivzahl mod. $p$, wenn $q,g^2,g^3\Sic{11},\ldots g^{p-1}$ lauter inkongruente Zahlen mod. $p$ sind. Die Potenzen $g^u$, wo $(u,p-1)=1$, und nur diese, sind wieder Primitivzahlen. Es gibt also $\varphi(p-1)$ verschiedene Primitivzahlen mod. $p$.

\AtKey{\Here-th-t-44}\emph{Satz 44. Ist $p$ eine ungrade Primzahl, so ist auch die Restklassengruppe nach jeder Potenz $p^\alpha$ zyklisch.}

Der Grad dieser Gruppe ist nämlich $h=\varphi(p^\alpha)=p^{\alpha-1}(p-1)$. Hierin dürfen wir $\alpha\geq 2$ annehmen. Die in $h$ aufgehenden Primzahlen sind $p$ und die Primteiler $q$ von $p-1$. Die Basiszahl $e$, die in $\mathfrak{R}(p^\alpha)$ zu $p$ gehört, ist die Anzahl der mod. $p^\alpha$ inkongruenten Lösungen $a$ von
\FA{0-21}\[a^p\equiv 1 \pmod{p^\alpha}.\tag{21}\]
Nach dem Fermatschen Satz ist jedes solche $a\equiv 1 \pmod{p}$. Wir setzen $a\neq 1$ voraus und $a=1+up^m$, wo $p^m$ die höchste in $a-1$ aufgehende Potenz von $p$ ist, also
\FA{0-22}\[m\geq 1,\ (u,p)=1.\tag{22}\]
Aus \FR{0-21}{(21)} folgt
\FA{0-23}\[(1+up^m)^p\equiv 1 \pmod{p^\alpha}.\tag{23}\]
Wir entwickeln nun die $p^{\text{te}}$ Potenz nach dem binomischen Satze und bedenken, daß für eine Primzahl $p$ alle Binomialkoeffizienten \Pg{49}
\[\binom{p}{k} = \frac{p(p-1)(p-2)\ldots(p-k+1)}{1 \cdot 2 \cdot 3 \ldots k} \qquad (\text{für } k = 1, 2, \ldots p-1)\]
durch $p$ teilbar sind, da der Zähler durch $p$ teilbar, während der Nenner durch die Primzahl $p$ nicht teilbar ist. Für $m$ in \FR{0-23}{(23)} wollen wir jetzt zeigen: $m \geq \alpha - 1$. Wäre nämlich $m \leq \alpha - 2$, so folgte aus \FR{0-23}{(23)}
\FA{0-24}\[(1 + up^m)^p \equiv 1 \pmod{p^{m+2}} \tag{24}\]
\[(1 + up^m)^p = 1 + \binom{p}{1} up^m + \cdots + \binom{p}{p-1} u^{p-1} p^{m(p-1)} + u^p p^{mp};\]
wegen $p > 2$, $m \geq 1$ sind die Glieder vom 3. ab durch $p^{m+2}$ teilbar. d. h.\Sic{12}
\[(1 + up^m)^p \equiv 1 + up^{m+1} \pmod{p^{m+2}}.\]
Aus \FR{0-24}{(24)} folgt also
\[\begin{gathered} up^{m+1} \equiv 0 \pmod{p^{m+2}} \\ u \equiv 0 \pmod{p} \text{ im Widerspruch zu \FR{0-22}{(22)}.} \end{gathered}\]
Also ist in \FR{0-23}{(23)} $a = 1 + up^m$ mit $m \geq \alpha - 1$. Unter diesen Zahlen sind aber höchstens $p$ nach $p^\alpha$ inkongruente Zahlen.

Die Basiszahl $e$ der Gruppe, welche zu $p$ gehört, ist daher $\leq 1$, also $= 1$. Daß nun auch die Basiszahl für die Primzahlen $q$ gleich 1 ist, erkennt man am einfachsten so: Die Elemente der \Example{56}Klassengruppe mod. $p^\alpha$ lassen sich nach Satz \Go{\Here-th-t-23}{23} und \Go{\Here-th-t-24}{24} in der Form
\[A \cdot B\]
darstellen, wo $B$ die $p-1$ Klassen mit $B^{p-1} = 1$, $A$ die $p^{\alpha-1}$ Klassen mit $A^{p^{\alpha-1}} = 1$ durchläuft. Es braucht also nur noch die Untergruppe der $B$ als zyklisch nachgewiesen zu werden. Ist nun $a$ eine Primitivzahl mod. $p$, so ist wegen $a \equiv a^p \equiv a^{p^2} \ldots \equiv a^{p^{\alpha-1}} = b$ auch $b$ eine solche, daher sind die Zahlen $b, b^2, \ldots b^{p-1}$ mod. $p$, also a fortiori mod. $p^\alpha$ verschieden, während ihre $(p-1)$\textsuperscript{ten} Potenzen $\equiv 1 \pmod{p^\alpha}$ sind. Die Gruppe der Klassen $B$ ist also durch die Potenzen der Klasse von $b$ dargestellt, also zyklisch, womit der Satz \Go{\Here-th-t-44}{44} bewiesen ist.

Die Ausnahmestellung der Primzahl 2 behandelt

\AtKey{\Here-th-t-45}\emph{Satz 45. Die Gruppen $\mathfrak{R}(2)$ und $\mathfrak{R}(4)$ sind zyklisch. Ist $\alpha \geq 3$, so hat die Klassengruppe $\mathfrak{R}(2^\alpha)$ vom Grade $h = \varphi(2^\alpha) = 2^{\alpha-1}$ genau zwei Basisklassen, die eine ist vom Grade 2, die andere vom Grade $\frac{h}{2} = 2^{\alpha-2}$.}

Die Aussagen für die Moduln 2 und 4 sind trivial. Es sei also $\alpha \geq 3$. Die Klassengruppe mod. $2^\alpha$ hat den Grad $h = \varphi(2^\alpha) = 2^{\alpha-1}$,\Sic{13} \Pg{50}Die Anzahl inkongruenter Lösungen von $x^2 \equiv 1 \pmod{2^\alpha}$ ist $2^2$, d. h. $e = 2$, weil jedenfalls $x$ ungrade sein muß, $x = 1 + 2v$ und dann folgt
\[\begin{gathered} 0 \equiv x^2 - 1 \equiv (1 + 2v)^2 - 1 \equiv 4v(v+1) \pmod{2^\alpha} \\ v(v+1) \equiv 0 \pmod{2^{\alpha-2}}. \end{gathered}\]
Hierbei kann offenbar nur einer der Faktoren grade und muß dann durch $2^{\alpha-2}$ teilbar sein, d. h.
\[\begin{gathered} v = 2^{\alpha-2} w \quad \text{oder} \quad v = -1 + 2^{\alpha-2} w \\ x = 1 + 2^{\alpha-1} w \quad \text{oder} \quad x = -1 + 2^{\alpha-1} w \end{gathered}\]
mit ganzem $w$. Jedes solche $x$ ist in der Tat auch Lösung von $x^2 \equiv 1 \pmod{2^\alpha}$. Unter diesen Zahlen sind genau vier nach dem Modul $2^\alpha$ inkongruente, nämlich für $w = 0$ und $1$.

Da aber zwei Basisklassen in dieser Gruppe vom Grade $h = 2^{\alpha-1}$ vorhanden sind, kann eine jede Klasse höchstens vom Grade $\frac{h}{2}$ sein. Existiert eine Klasse vom Grade $\frac{h}{2}$, so muß diese auch eine Basisklasse vom Grade $\frac{h}{2}$ sein, die andere hat dann den Grad 2. Wir zeigen, daß die durch die Zahl 5 repräsentierte Klasse nach $2^\alpha$ den Grad $\frac{h}{2} = 2^{\alpha-2}$ besitzt. Dazu zeigen wir
\[\begin{aligned}{}& 5^{2^k} \not\equiv 1 \pmod{2^\alpha} \quad \text{für} \quad \alpha \geq 3 \quad \text{und} \quad k < \alpha - 2, \\ \text{aber} \quad & 5^{2^{\alpha-2}} \equiv 1 \pmod{2^\alpha}. \end{aligned}\]
Das ist offenbar gleichbedeutend mit
\[5^{2^{\alpha-2}} = 1 + 2^\alpha u, \quad \text{wo } u \text{ ungrade} \qquad (\alpha \geq 3).\]
Wegen $25 = 1 + 8 \cdot 3$ ist die Gleichung richtig für $\alpha = 3$. Ist sie allgemein für $\alpha$ richtig, so folgt durch Quadrieren
\[5^{2^{\alpha-1}} = (1 + 2^\alpha u)^2 = 1 + 2^{\alpha+1} u + 2^{2\alpha} u^2 = 1 + 2^{\alpha+1} u(1 + 2^{\alpha-1} u)\]
also die Richtigkeit der Behauptung auch für $\alpha + 1$.

Wir merken uns noch an, daß für zusammengesetzte Moduln $n$ die Gruppe $\mathfrak{R}(n)$ im allgemeinen nicht zyklisch ist. Denn ist $p$ ein Teiler von $\varphi(n)$, so ist wegen Satz \Go{\Here-th-t-42}{42} die zu $p$ gehörige Basiszahl $e(p)$ von $\mathfrak{R}(n)$ gleich der Summe der zu $p$ gehörigen Basiszahlen $e_i(p)$ in $\mathfrak{R}(p_i^{\alpha_i})$, wenn $n = p_1^{\alpha_1} p_2^{\alpha_2} \ldots$ die Primfaktorenzerlegung von $n$ ist. Für ungrade Primzahlen $p_i$ ist aber 2 ein Teiler von $\varphi(p_i^{\alpha_i})$, mithin $e_i(2) = 1$. Gehen also in $n$ zwei ungerade Primzahlen auf, so ist $e(2)$ für $\mathfrak{R}(n) \geq 2$, die Gruppe also nicht zyklisch.

\setcounter{footnote}{0}\PaperStart{15}{§ 14. Potenzreste}
\SecTitle{\Pg{51}§~14.}{Potenzreste.}

Mit Hilfe vorstehender Sätze lassen sich leicht die Grundlagen der Theorie der Potenzreste, d. h. der Lösbarkeit binomischer Kongruenzen von der Form
\FA{0-25}\[x^q \equiv a \pmod{n} \tag{25}\]
entwickeln. Beschränken wir uns auf die Fälle, wo folgende Voraussetzungen erfüllt sind:
\[\begin{aligned}{}& q \text{ sei eine positive Primzahl,} \\ & n \text{ sei ungrade und eine Primzahlpotenz, } = p^\alpha. \\ & (a, n) = 1, \end{aligned}\]
so sind die Lösungen $x$, falls es solche gibt, ebenfalls zum Modul $p^\alpha$ teilerfremd, und die Frage nach der Lösbarkeit von \FR{0-25}{(25)} in ganzen Zahlen läßt sich dann gruppentheoretisch so formulieren:

In der Restklassengruppe mod. $p^\alpha$ sei eine Klasse $A$ gegeben. Wieviel Elemente $X$ in der Gruppe gibt es, so daß
\[X^q = A.\]
Wir unterscheiden zwei Fälle:

1. Die Primzahl $q$ geht \emph{nicht} im Gruppengrade $h = \varphi(p^\alpha)$ auf. \emph{Dann gibt es genau ein Element $X$ von der verlangten Art.} Man bestimme nämlich die ganzen Zahlen $m, n$, so daß $qm + hn = 1$, was wegen $(q, h) = 1$ möglich ist. Wegen
\[\begin{gathered} X^h = 1 \quad \text{folgt aus} \quad X^q = A, \\ X = X^{qm+hn} = (X^q)^m = A^m, \end{gathered}\]
und dieses Element erfüllt auch wirklich $X^q = A$.

2. $q$ gehe in $h = \varphi(p^\alpha)$ auf. Nach Satz \Go{\Here-th-t-44}{44} gibt es ein Element $C$ (vom Grade $h$), dessen Potenzen alle Gruppenelemente liefern. Wir setzen
\[A = C^{a'}, \quad X = C^x\]
mit ganzen $a', x$, die mod. $h$ völlig bestimmt sind. Aus
\[X^q = A, \quad C^{xq} = C^{a'}\]
folgt nach Satz \Go{\Here-th-t-20}{20}
\[xq \equiv a' \pmod{h}\]
und umgekehrt. Diese Kongruenz ist in ganzen Zahlen $x$ aber wegen $q/h$ nur dann lösbar, falls
\[q/a',\]
\Pg{52}und dann hat sie genau $q$ mod. $h$ verschiedene Lösungen. D. h. \emph{die Gleichung $X^q = A$ hat entweder keine oder genau $q$ verschiedene Lösungen $X$.} Da $C$ eine primitive Klasse ist, so ist die Bedingung $q/a'$ gleichbedeutend mit
\[A^{\frac{h}{q}} = C^{a' \frac{h}{q}} = (C^h)^{\frac{a'}{q}} = 1.\]

Kehren wir von den Restklassen zu den Zahlen selbst zurück, so lauten die bewiesenen Tatsachen so:

\AtKey{\Here-th-t-46}\emph{Satz 46. Die Kongruenz}
\[x^q \equiv a \pmod{p^\alpha},\]
\emph{wo $q, p$ Primzahlen, $p \neq 2$, $(a, p) = 1$, besitzt genau eine Lösung $x$ in ganzen Zahlen, wenn $q$ nicht in $\varphi(p^\alpha)$ aufgeht. Geht aber $q$ in $\varphi(p^\alpha)$ auf, so besitzt sie nur dann solche Lösungen, und zwar genau $q$, wenn}
\FA{0-26}\[a^{\frac{\varphi(p^\alpha)}{q}} \equiv 1 \pmod{p^\alpha}. \tag{26}\]
Ist der Exponent auch zum Modul teilerfremd, d. h. $q \neq p$, so gestattet die Bedingung \FR{0-26}{(26)} noch eine einfachere Formulierung: Aus $q/\varphi(p^\alpha)$, aber $q \neq p$, folgt nämlich, da $q$ Primzahl,
\[q/p - 1, \qquad q' = \frac{p-1}{q} \quad \text{ganz},\]
und \FR{0-26}{(26)} lautet
\FA{0-26a}\[a^{p^{\alpha-1} q'} \equiv 1 \pmod{p^\alpha}, \tag{26a}\]
insbesondere also wegen des Fermatschen Satzes auch
\FA{0-27}\[a^{q'} \equiv 1 \pmod{p}. \tag{27}\]
Diese Kongruenz, welche die Lösbarkeit von $x^q \equiv a \pmod{p}$ zur Folge hat, hat aber auch umgekehrt \FR{0-26}{(26)} zur Folge. Denn für jede Primzahl $p$ folgt aus
\[\begin{gathered} m \equiv n \pmod{p^r}, \qquad m = n + xp^r \text{ mit ganzem } x, \\ m^p = (n + xp^r)^p = n^p + \binom{p}{1} xp^r\Sic{14} + \cdots \equiv n^p \pmod{p^{r+1}} \\ m^p \equiv n^p \pmod{p^{r+1}}, \end{gathered}\]
weil, wie wir schon oben (\Go{\Here-p-49}{S. 49}) einmal benutzt haben, die Binomialkoeffizienten $\binom{p}{k}$ durch $p$ teilbar sind für $k = 1, 2, \ldots p-1$; aus \FR{0-27}{(27)} folgt also \FR{0-26}{(26)}.

Bedingung für die Lösbarkeit von $x^q \equiv a \pmod{p^\alpha}$, wenn $q/p - 1$, ist also auch \FR{0-27}{(27)}, was vom Exponenten $\alpha$ nicht mehr abhängt. Daher

\AtKey{\Here-th-t-46a}\Pg{53}\emph{Satz 46a. Ist $q$ ein Primfaktor von $p-1$, $p$ ungrade Primzahl, $(a,p)=1$, so ist die Kongruenz $x^q\equiv a\pmod{p^\alpha}$ dann und nur dann lösbar, wenn sie mod. $p$ lösbar ist. Notwendig und hinreichend dafür ist}
\[a^{\frac{p-1}{q}}\equiv 1\pmod{p}.\]
\emph{Die Anzahl der mod. $p^\alpha$ inkongruenten Lösungen ist dann $q$.}

Die Potenzen $2^\alpha$ als Modul bedürfen wegen Satz \Go{\Here-th-t-45}{45} einer besonderen Behandlung.

\AtKey{\Here-th-t-47}\emph{Satz 47. Die Kongruenz $x^q\equiv a\pmod{2^\alpha}$ hat bei ungradem $q$ und $a$ stets genau eine Lösung. Für $q=2$ und ungrades $a$ ist $x^2\equiv a\pmod{2^\alpha}$ bei $\alpha\geq 3$ dann und nur dann lösbar, wenn es mod. $8$ lösbar ist, d. h. wenn $a\equiv 1\pmod{8}$, und zwar ist die Anzahl der inkongruenten Lösungen in diesem Falle gleich $4$. $x^2\equiv a\pmod{4}$ hat für $a\equiv 1\pmod{4}$ zwei Lösungen, sonst bei ungradem $a$ keine Lösung, und $x^2\equiv a\pmod{2}$ hat stets eine Lösung.}

Der erste Teil ($q$ ungrade) wird genau wie oben unter 1) bewiesen. Da die Klassen mod. $2^\alpha(\alpha\geq 3)$ sich nach Satz \Go{\Here-th-t-45}{45} in der Form $B_1^{a_1}B_2^{a_2}$ darstellen lassen, wo $B_1^2=B_2^{2^{\alpha-2}}=1$, so erkennen wir wie oben unter 2): Nur solche Klassen $A=B_1^{a_1}B_2^{a_2}$ sind in der Form $X^2$ darstellbar, wo $a_1=0$, $a_2$ grade. Und es gibt dann soviel Klassen $X$ mit $X^2=B_2^{a_2}$, als es Klassen mit $X^2=1$ gibt, d. h. $2^2=4$. Als einfache Form der Lösbarkeitsbedingung von $x^2\equiv a\pmod{2^\alpha}$ für $\alpha\geq 3$ ergibt sich $a\equiv 1\pmod{8}$ auf folgende Art.

Ist $x^2\equiv a\pmod{2^\alpha}$ $(\alpha\geq 3)$ lösbar ($x=x_0$ sei eine Lösung), so ist die Kongruenz auch mod. $2^{\alpha+1}$ lösbar. Denn man bestimme die ganze Zahl $z$ so, daß
\[(x_0+2^{\alpha-1}z)^2-a=x_0^2-a+2^\alpha x_0z+2^{2\alpha-2}z^2\equiv 0\pmod{2^{\alpha+1}},\]
was wegen
\[2\alpha-2=\alpha+(\alpha-2)\geq\alpha+1\]
auf die lösbare Kongruenz
\[\frac{x_0^2-a}{2^\alpha}+x_0z\equiv 0\pmod{2}\]
führt. Ist $x^2\equiv a\pmod{8}$ lösbar, so ist die Kongruenz mithin auch mod. $2^\alpha$ lösbar. Nach dem Modul $8$ ist sie aber, wie das Ausprobieren der Reste zeigt, nur für $a\equiv 1\pmod{8}$ lösbar.

Daraus erhalten wir sofort einen Überblick über die Lösungen von
\FA{0-28}\[x^q\equiv a\pmod{n}\tag{28}\]
für zusammengesetztes $n$. Sei $(a,n)=1$. Damit die Kongruenz mod. $n$ lösbar ist, muß sie nach jeder in $n$ aufgehenden Primzahl\Pg{54}potenz lösbar sein. Ist $n=p_1^{\alpha_1}p_2^{\alpha_2}\ldots p_r^{\alpha_r}$, wo die $p_i$ verschiedene Primzahlen, und ist $N_i$ die Anzahl der mod. $p_i^{\alpha_i}$ verschiedenen Lösungen von
\[z^q\equiv a\pmod{p_i^{\alpha_i}},\]
so ist die Anzahl der mod. $n$ verschiedenen Lösungen von \FR{0-28}{(28)}
\[N=N_1\cdot N_2\cdot\ldots N_r.\]
Denn sind die $r$ Zahlen $z_1,\ldots z_r$ Lösungen von $z_i^q\equiv a\pmod{p_i^{\alpha_i}}$, so bestimme man $z$\Sic{15} aus
\[x\equiv z_i\pmod{p_i^{\alpha_i}}.\qquad(i=1,2\ldots r)\]
Dann ist
\[x^q\equiv z_i^q\equiv a\pmod{p_i^{\alpha_i}},\quad\text{also}\quad x^q\equiv a\pmod{n}.\]
$x$ ist durch die $z_i$ eindeutig mod. $n$ bestimmt. Zwei verschiedene Systeme $z_i$ und $z_i'$ führen dann und nur dann zu demselben $x$ mod. $n$, wenn $z_i\equiv z_i'\pmod{p_i^{\alpha_i}}$ für $i\equiv 1,2\ldots r$\Sic{16}. Andererseits ist auch jede Lösung $x$ von \FR{0-28}{(28)} ein Lösungssystem der $r$ einzelnen Kongruenzen, nämlich $z_i=x$. Mithin ist $N_1N_2\ldots N_r$ die genaue Anzahl der Lösungen von \FR{0-28}{(28)} mod. $n$.

\setcounter{footnote}{0}\PaperStart{16}{§ 15. Restcharaktere der Zahlen mod. n}
\SecTitle{§~15.}{Restcharaktere der Zahlen mod. $n$.}

Zum Abschluß dieser Untersuchungen wollen wir endlich die Zahlen $a$ bei Betrachtung nach einem Modul $n$ mit den in \Go{\Here-11}{§ 10} entwickelten Begriffen der Charaktere Abelscher Gruppen in Verbindung bringen.

Die Elemente der Gruppe $\mathfrak{R}(n)$ sind die verschiedenen zu $n$ teilerfremden Restklassen mod. $n$, und daher ist ihnen als einer endlichen Abelschen Gruppe ein System von $h=\varphi(n)$ Charakteren zugeordnet. Ist $a$ eine ganze Zahl aus einer solchen Klasse $A$, so definieren wir aus jedem Charakter $\chi(A)$ durch
\[\chi(a)=\chi(A)\]
eine zahlentheoretische Funktion, welche für jede ganze Zahl $a$, die zu $n$ teilerfremd ist, erklärt ist und welche folgende Eigenschaften hat:

1. $\chi(a)=\chi(b)$, wenn $a\equiv b\pmod{n}$,

2. $\chi(a)\chi(b)=\chi(ab)$,

3. $\chi(a)$ ist $\neq 0$ für alle zu $n$ primen $a$.
Wir ergänzen diese Definition noch für die übrigen ganzen Zahlen durch die Festsetzung

4. $\chi(a)=0$, wenn $(a,n)>1$. \Pg{55}Auch für dieses umfassendere System von Argumenten, wo also $a$ alle ganzen Zahlen durchlaufen darf, bleiben dann die Aussagen 1. bis 3. bestehen.

Jede Funktion $\chi(a)$ mit den Eigenschaften 1. bis 4. heiße ein \textbf{Restcharakter von $a$ mod. $n$}. Es gibt genau $h=\varphi(n)$ verschiedene Restcharaktere mod. $n$, und nach Satz \Go{\Here-th-t-31}{31} gilt für sie
\FA{0-29}\[\sum\limits_{k\text{ mod. }n}\chi(k)=\left\{\begin{array}{l}0,\text{ wenn }\chi\text{ nicht der Hauptcharakter,}\\ \varphi(n),\text{ wenn }\chi\text{ der Hauptcharakter.}\end{array}\right\}\tag{29}\]
Dabei nennen wir wieder Hauptcharakter denjenigen, der für alle zu $n$ primen $a$ gleich $1$ ist, und der Zusatz: $k$ mod. $n$ an $\sum$ soll bedeuten, daß der Summationsbuchstabe $k$ ein volles Restsystem mod. $n$ durchlaufen soll. Analog gilt
\FA{0-30}\[\sum\limits_{\chi}\chi(k)=\left\{\begin{array}{l}0,\text{ wenn }k\not\equiv 1\pmod{n},\\ \varphi(n),\text{ wenn }k\equiv 1\pmod{n}.\end{array}\right\}\tag{30}\]

Mit Hilfe der Restcharaktere mod. $n$ wollen wir jetzt die Bedingungen für die Lösbarkeit einer Kongruenz
\[x^q\equiv a\pmod{n},\]
welche im Vorangehenden entwickelt worden sind, anders formulieren. Dabei wollen wir die Voraussetzung machen, daß
\[(q,n)=1,\quad q\text{ Primzahl und }(a,n)=1.\]

In der Gruppe $\mathfrak{R}(n)$ soll also die Klasse $A$ von $a$ eine $q$\textsuperscript{te} Potenz sein. Die $q$\textsuperscript{ten} Potenzen aller Klassen bilden nun eine Untergruppe $\mathfrak{U}_q$ von $\mathfrak{R}(n)$. Nach Satz \Go{\Here-th-t-29}{29} ist der Grad der Faktorgruppe $\mathfrak{R}/\mathfrak{U}_q=q^e$, wo $e=e(q)$ die zu $q$ gehörige Basiszahl in $\mathfrak{R}(n)$ ist, und $e$ ist gleichzeitig auch die Anzahl der Basiselemente in $\mathfrak{R}/\mathfrak{U}_q$. Mithin existieren nach Satz \Go{\Here-th-t-33}{33} genau $e$ Charaktere zu $\mathfrak{R}(n)$ und folglich auch genau $e$ Restcharaktere mod. $n$
\[\chi_1(a),\ \chi_2(a)\ldots\chi_e(a)\]
von der Art, daß die $e$ Gleichungen $\chi_i(a)=1$ $(i=1,2\ldots e)$ die notwendigen und hinreichenden Bedingungen dafür sind, daß die Klasse $A$ von $a$ eine $q$\textsuperscript{te} Potenz ist. Diese $e$ Charaktere sind in dem Sinne voneinander unabhängig, daß es stets Zahlen $a$ gibt, wofür diese $e$ Charaktere beliebig gegebene $q$\textsuperscript{te} Einheitswurzeln sind.

Bis hierher wurde nur die Tatsache benutzt, daß $\mathfrak{R}(n)$ eine endliche Abelsche Gruppe ist; die feinere Struktur kommt erst zur Geltung, wenn wir $e$ als Funktion von $q$ und $n$ darzustellen suchen. Ist nun $n$ eine Primzahlpotenz $p^\alpha$, so ist für ungrades $p$ $e(q)=0$, \Pg{56}wenn $q$ nicht in $\varphi(p^\alpha)$ aufgeht, und $e(q)=1$, wenn $q/\varphi(p^\alpha)$, weil ja die Gruppe $\mathfrak{R}(p^\alpha)$ zyklisch ist. Ist $n$ aber zusammengesetzt, $n=p_1^{\alpha_1}\ldots p_r^{\alpha_r}$, ungrade, so ist nach Satz \Go{\Here-th-t-42}{42} $e(q)$ für $\mathfrak{R}(n)$ gleich der Anzahl derjenigen $p_i$, wofür $q/\varphi(p_i^{\alpha_i})$.

Jeder Restcharakter $\chi(a)$, welcher für alle $q$\textsuperscript{ten} Potenzen $a$ gleich $1$ ist, heiße ein $q$\textsuperscript{\emph{ter}} \textbf{Potenzcharakter von $a$ mod. $n$}. Nach Satz \Go{\Here-th-t-33}{33} ist jeder $q$\textsuperscript{te} Potenzcharakter durch die Basischaraktere $\chi_1,\ldots\chi_e$ als Potenzprodukt darstellbar.

Der einfachste Fall, der uns weiterhin ausschließlich beschäftigen soll, ist der mit $q=2$, wo es sich um die Klassen handelt, welche als Quadrate dargestellt werden können, und wo die entsprechenden Potenzcharaktere dann quadratische Charaktere heißen.

\setcounter{footnote}{0}\PaperStart{17}{§ 16. Quadratische Restcharaktere mod. n}
\SecTitle{§~16.}{\Example{80}Quadratische Restcharaktere mod. $n$.}

Eine zu $n$ teilerfremde ganze Zahl $a$ heiße ein \textbf{quadratischer Rest mod. $n$} oder einfacher ein Rest mod. $n$, wenn die Kongruenz
\[x^2\equiv a\pmod{n}\]
in ganzen Zahlen $x$ lösbar ist. Im andern Falle heiße $a$ ein \emph{\Example{67}Nichtrest mod. $n$.} Nach dem \Go{\Here-16}{vorigen Paragraphen} sind die Bedingungen für die Lösbarkeit, daß gewisse $e(2)$ Restcharaktere mod. $n$ für $a$ den Wert $1$ haben. Jeder dieser Charaktere $\chi(a)$ ist eine 2\textsuperscript{te} Einheitswurzel, also nur der beiden Werte $\pm 1$ fähig.

Ist zunächst $n=p$ eine ungrade Primzahl, so ist das zugehörige $e(2)=1$, weil $2$ stets in $p-1$ aufgeht und die Gruppe $\mathfrak{R}(p)$ zyklisch ist. Es gibt also unter den $p-1$ Charakteren mod. $n$ genau einen, der eine 2. Einheitswurzel, aber nicht stets $=+1$ ist, etwa $\chi(a)$, und $\chi(a)=+1$ ist die Bedingung dafür, daß $a$ ein quadratischer Rest mod. $p$ ist. Wir setzen dieses
\[\chi(a)=\left(\frac{a}{p}\right).\]
Nach seiner Definition ist es für jedes durch $p$ nicht teilbare $a$ gleich $\pm 1$. Es ist also

1. $\left(\frac{a}{p}\right)=\left(\frac{a'}{p}\right)$, wenn $a\equiv a'\pmod{p}$,

2. $\left(\frac{ab}{p}\right)=\left(\frac{a}{p}\right)\left(\frac{b}{p}\right)$,

3. $\left(\frac{a^2}{p}\right)=1$,

4. $\left(\frac{a}{p}\right)$ nicht für jedes $a=1$, \Pg{57}wobei $a'$, $a$, $b$ durch $p$ nicht teilbare ganze Zahlen sind. \emph{Allein durch diese Eigenschaften ist das Symbol} $\left(\frac{a}{p}\right)$ für jedes zu $p$ teilerfremde $a$ \emph{definiert}; denn wegen 1., 2. ist es ein Restcharakter mod. $p$; wegen 3. hat dieser Charakter nur die Werte $\pm 1$, wegen 4. ist er nicht stets $= +1$, also bilden die Restklassen $A$, für die er 1 ist, eine Untergruppe von $\mathfrak{R}(p)$, zu der alle Quadrate gehören; ihr Index ist also $\leq 2$, aber $> 1$, mithin genau $= 2$. Also ist $\left(\frac{a}{p}\right) = +1$ nur für die quadratischen Reste $a$ mod. $p$ und gleich $-1$ nur für die Nichtreste mod. $p$.

Bedenken wir, daß wegen
\[\begin{gathered} a^{p-1} - 1 \equiv 0 \pmod{p} \\ \left(a^{\frac{p-1}{2}} + 1\right) \left(a^{\frac{p-1}{2}} - 1\right) \equiv 0 \pmod{p}, \end{gathered}\]
so ist mit Rücksicht auf Satz \Go{\Here-th-t-46}{46}\emph{a}) $\left(\frac{a}{p}\right)$ als diejenige der beiden Zahlen $\pm 1$ zu definieren, wofür
\FA{0-31}\[\left(\frac{a}{p}\right) \equiv a^{\frac{p-1}{2}} \pmod{p} \tag{31}\]
ist. Auf diese Art hat \emph{Legendre} das \Example{99}Restsymbol $\left(\frac{a}{p}\right)$ in die Arithmetik eingeführt.

Die Anzahl der mod. $p$ inkongruenten quadratischen Reste mod. $p$ ist $\frac{p-1}{2}$, also die der Nichtreste $= p - 1 - \frac{p-1}{2} = \frac{p-1}{2}$; es gibt daher ebensoviel Reste wie Nichtreste mod. $p$.

Nach Satz \Go{\Here-th-t-46a}{46a} ist die Bedingung $\left(\frac{a}{p}\right) = +1$ gleichzeitig auch die Bedingung dafür, daß $a$ quadratischer Rest mod. $p^\alpha$ ist. Auch mod. $p^\alpha$ ist die Anzahl der Reste gleich der der Nichtreste mod. $p^\alpha$ nämlich $= \frac{\varphi(p^\alpha)}{2} = p^{\alpha-1} \frac{p-1}{2}$ $(\alpha > 1)$.

Für ein zusammengesetztes, zunächst ungrades $n = p_1^{\alpha_1} p_2^{\alpha_2} \ldots p_r^{\alpha_r}$ ist die Bedingung, daß $a$ Rest mod. $n$ ist, durch $e(2)$ Gleichungen für gewisse $e(2)$ Charaktere mod. $n$ gegeben. Dabei ist $e(2) = r$. Die Anzahl der quadratischen Reste mod. $n$ ist $\frac{\varphi(n)}{2^r}$, also für $r > 1$ \emph{nicht gleich der Anzahl der Nichtreste.} Nach den Ausführungen am Schluß von \Go{\Here-15}{§ 14} sind die Bedingungen, daß $a$ Rest mod. $n$ ist, die, daß $a$ Rest nach jeder in $n$ aufgehenden Primzahl $p_i$ ist, d. h. das Bestehen der $r$ Gleichungen \Pg{58}
\[\left(\frac{a}{p_i}\right) = 1 \qquad (i = 1, 2, \ldots r).\]
Für den Modul $2^\alpha$ ist, wie wir wissen, die Gruppe $\mathfrak{R}(2^\alpha)$ bei $\alpha \geq 3$ nicht mehr zyklisch, sondern hat zwei Basisklassen. Die Entscheidung, ob $a$ quadratischer Rest mod. $2^\alpha$ ist oder nicht, läßt sich daher nicht durch Angabe \emph{eines} Restcharakters mod. $2^\alpha$ treffen, sondern dazu sind zwei Angaben nötig. \emph{Vor der Hand sehen wir von der Einführung eines Restsymbols mod. $2^\alpha$ ab} und werden erst später, in \Go{\Here-47}{§ 46} darauf zurückkommen.

Dagegen definieren wir weiter ein Symbol $\left(\frac{a}{n}\right)$ für zusammengesetzte ungrade $n$. Sei
\[n = p_1^{\alpha_1} \ldots p_r^{\alpha_r}, \; n \text{ ungrade}.\]
Wir setzen
\[\left(\frac{a}{n}\right) = \left(\frac{a}{p_1}\right)^{\alpha_1} \left(\frac{a}{p_2}\right)^{\alpha_2} \ldots \left(\frac{a}{p_r}\right)^{\alpha_r},\]
sofern die einzelnen Symbole rechts bereits einen Sinn haben, d. h. wenn $(a, n) = 1$. Und endlich sei
\[\left(\frac{a}{n}\right) = 0, \text{ wenn } (a, n) > 1.\]
Auch für dieses erweiterte Symbol gilt vermöge der Definition
\[\begin{aligned} \left(\frac{a}{n}\right) &= \left(\frac{a'}{n}\right), \text{ wenn } a \equiv a' \pmod{n}, \\ \left(\frac{ab}{n}\right) &= \left(\frac{a}{n}\right) \cdot \left(\frac{b}{n}\right) \end{aligned}\]
für beliebige ganze $a$, $a'$, $b$, mögen sie zu $n$ teilerfremd sein oder nicht. Dieses Symbol ist daher auch ein Restcharakter mod. $n$. Wir erinnern uns aber noch einmal daran, daß für zusammengesetztes $n$ \emph{aus dem Wert $\left(\frac{a}{n}\right)$ nichts darüber geschlossen werden kann, ob $a$ quadratischer Rest mod. $n$ ist oder nicht.} Wenn $a$ Rest mod. $n$ ist, so ist $\left(\frac{a}{n}\right) = +1$, aber nicht umgekehrt.

Über dieses Restsymbol hat nun Legendre und vor ihm in speziellen Fällen schon Euler eine merkwürdige und für die ganze Arithmetik höchst folgenreiche Entdeckung gemacht, die man als das \emph{quadratische Reziprozitätsgesetz} heute so formuliert:

\emph{Für positive ungrade $a$, $n$ ist}
\[\left(\frac{a}{n}\right) = \left(\frac{n}{a}\right) (-1)^{\frac{a-1}{2} \cdot \frac{n-1}{2}}.\]
\emph{Überdies gelten die sog. \Example{16}Ergänzungssätze} \Pg{59}
\[\begin{gathered} \left(\frac{-1}{n}\right) = (-1)^{\frac{n-1}{2}} \quad n \text{ ungrade}, > 0. \\ \left(\frac{2}{n}\right) = (-1)^{\frac{n^2-1}{8}} \quad n \text{ ungrade}. \end{gathered}\]
Nachdem \emph{Legendre} als erster einen, allerdings in einem wesentlichen Punkte unvollständigen Beweisversuch veröffentlicht hatte, gelang dem neunzehnjährigen \emph{Gauß} (1796) der erste Beweis, den er 1801 in seinem klassischen Werke „Disquisitiones arithmeticae“ publizierte. Seitdem hat man eine große Menge verschiedener Beweise für das Reziprozitätsgesetz geliefert; das Verzeichnis bei Bachmann zählt 45 Nummern, von Gauß allein stammen acht Beweise.

Von der Endeckung\Sic{17} des Reziprozitätsgesetzes kann man die moderne Zahlentheorie datieren. Seiner Form nach gehört es noch der Theorie der rationalen Zahlen an, es läßt sich aussprechen als eine einfache Beziehung lediglich zwischen rationalen Zahlen; jedoch weist es seinem Inhalt nach über den Bereich der rationalen Zahlen hinaus. Schon Gauß selbst erkannte dies. Er versuchte zunächst, die arithmetischen Begriffsbildungen auf die ganzen komplexen Zahlen $a + b\sqrt{-1}$, wo $a$, $b$ ganze rationale Zahlen sind, zu übertragen, und hier gelang ihm die Aufstellung und der Beweis eines ähnlichen Gesetzes für vierte Potenzreste. (Wahrscheinlich war es dieser Erfolg der komplexen Zahlentheorie, der ihn veranlaßte, auch in den übrigen Teilen der Analysis die damals nur mit Mißtrauen und nur gelegentlich benutzten komplexen Zahlen als prinzipiell völlig gleichberechtigt mit den reellen Zahlen einzuführen). Er erkannte, daß jenes Legendresche Reziprozitätsgesetz einen speziellen Fall eines allgemeineren und viel umfassenderen Gesetzes darstellt. Darum haben auch er und viele andere Mathematiker immer wieder neue andere Beweise gesucht, deren wesentliche Gedanken sich auch auf andere Zahlbereiche übertragen ließen, in der Hoffnung, dadurch auch jenem allgemeineren Gesetze näher zu kommen. Den letzten entscheidenden Schritt hat erst \emph{Kummer} durch seine Einführung der idealen Primfaktoren getan. Dann hat \emph{Dedekind} die allgemeine Theorie der Ideale in algebraischen Zahlkörpern begründet, und in der Gegenwart ist endlich durch \emph{Hilbert} und dessen Schüler \emph{Furtwängler} die Aufstellung und der Beweis des allgemeinsten Reziprozitätsgesetzes für $q$\textsuperscript{te} Potenzreste, wo $q$ eine Primzahl, geleistet worden.

Die Entwicklung der algebraischen Zahlentheorie hat nun wirklich gezeigt, daß der Inhalt des quadratischen Reziprozitätsgesetzes \Pg{60}erst verständlich wird, wenn man zu den allgemeinen algebraischen Zahlen übergeht, und daß ein dem Wesen des Problems angemessener Beweis sich auch am besten mit diesen höheren Hilfsmitteln führen läßt, während man von den elementaren Beweisen sagen muß, daß sie mehr den Charakter einer nachträglichen Verifikation besitzen.

Deshalb soll hier auf eine Darstellung eines elementaren Beweises ganz verzichtet werden. Vielmehr stellen wir uns die Aufgabe, die Begriffe der rationalen Zahlentheorie, insbesondere den der ganzen Zahl, auf andere Bereiche von Zahlen zu übertragen, wobei sich dann auch neue Beziehungen zwischen ganzen rationalen Zahlen allein ergeben werden, z. B. auch das quadratische Reziprozitätsgesetz als ein Nebenresultat sich von selbst darbieten wird.

\KOpening{C4}{1}{\Pg{61}Kapitel IV.}{Algebra der Zahlkörper.}{Kapitel IV. Algebra der Zahlkörper}

\setcounter{footnote}{0}\PaperStart{18}{§ 17. Zahlkörper. Polynome in Zahlkörpern. Irreduzibilität}
\SecTitle{§~17.}{Zahlkörper. Polynome in Zahlkörpern. Irreduzibilität.}

\emph{Definition: Ein System von reellen oder komplexen Zahlen heißt ein \textbf{Zahlkörper} (kürzer \textbf{Körper}), wenn es mehr als eine Zahl enthält und wenn es mit den Zahlen $\alpha$, $\beta$ stets auch $\alpha + \beta$, $\alpha - \beta$, $\alpha \cdot \beta$ und, sofern $\beta \neq 0$, auch $\frac{\alpha}{\beta}$ enthält.}

Das bedeutet, daß man innerhalb des Systems alle rationalen Rechenoperationen unbeschränkt ausführen kann. Statt Körper verwendet man daher nach Kronecker auch die Bezeichnung „\emph{\Example{83}Rationalitätsbereich}“. Die Zusatzbedingung, das System solle mehr als eine Zahl enthalten, schließt das nur aus einem Element $0$ bestehende System aus, welches die übrigen Bedingungen der Definition erfüllt.

Der Begriff des Körpers ist verwandt mit dem Gruppenbegriff. Nach der Definition bilden die Zahlen eines Körpers jedenfalls bei Komposition durch Addition eine unendliche Abelsche Gruppe. Und die Zahlen des Körpers exkl. $0$ bilden auch bei Komposition durch Multiplikation eine Abelsche Gruppe.

Beispiele für Zahlkörper sind:

Das System aller rationalen Zahlen.

Das System aller reellen Zahlen.

Das System aller (reellen und komplexen) Zahlen.

Das System aller Zahlen von der Form $R(\omega)$, wo $R(x)$ alle rationalen Funktionen von $x$ mit rationalen Zahlkoeffizienten durchläuft, während $\omega$ eine feste Zahl ist.

Jeder Körper enthält wegen $\frac{\alpha}{\alpha} = 1$ die Zahl $1$, mithin auch $1 + 1 = 2$, $1 - 1 = 0$ usf. also alle ganzen Zahlen, also auch deren Quotienten, d. h. alle rationalen Zahlen. Den Körper der rationalen Zahlen, welchen wir durch $k(1)$ bezeichnen wollen, nennt man da\Pg{62}her den \emph{absoluten Rationalitätsbereich}. Dieser ist in jedem Zahlkörper enthalten.

In diesem Kapitel soll uns die \emph{Algebra der Zahlkörper} beschäftigen, während in den übrigen Kapiteln nach Einführung gewisser Körperzahlen als „ganzer“ Zahlen die Arithmetik der Zahlkörper behandelt werden wird.

Sei also nun $k$ ein beliebiger Zahlkörper. Unter einem \emph{Polynom in $k$} verstehen wir ein Polynom, dessen sämtliche Koeffizienten Zahlen aus $k$ sind. Der Quotient zweier Polynome aus $k$ heiße eine rationale Funktion in $k$. Sind $f(x)$, $g(x)$ Polynome, so lassen sich bekanntlich, wenn $g(x)$ von mindestens 1. Grade, eindeutig zwei Polynome $q(x)$ und $r(x)$ derart bestimmen, daß
\FA{0-32}\[f(x) = q(x)g(x) + r(x) \tag{32}\]
und hierin der Grad von $r(x)$ kleiner als der von $g(x)$ ist. Man nennt $r(x)$ den Rest von $f(x)$ mod. $g(x)$. Die Koeffizienten von $q(x)$, $r(x)$ werden aus denen von $f(x)$ und $g(x)$ lediglich mittels rationaler Operationen berechnet und gehören daher ebenfalls zu $k$, wenn $f(x)$ und $g(x)$ Polynome in $k$ sind. Ist $r(x)$ gleich $0$, so heißt $f(x)$ durch $g(x)$ teilbar, $g(x)$ geht in $f(x)$ auf, in Zeichen
\[g(x)/f(x).\]
Ist in \FR{0-32}{(32)} der Grad $m$ von $f(x)$ kleiner als der Grad $n$ von $g(x)$, so ist $q = 0$ und $r(x) = f(x)$. Ist dagegen $m \geq n$, so ist der Grad von $q(x)$ gleich $m - n$, $q(x)$ ist nicht $0$, und der Grad von $r(x)$ ist $< n$. Ist daher von zwei Polynomen $f(x)$ und $g(x)$ jedes durch das andere teilbar, so unterscheiden sie sich nur um einen konstanten Faktor. Triviale Teiler von jedem Polynom $f(x)$ sind die Konstanten $c$, d. h. die Polynome $0$\textsuperscript{ten} Grades und die Polynome $cf(x)$. Ein Polynom von erstem Grade $a(x - \alpha)$ hat keine andern Teiler als diese trivialen. Nach dem Fundamentalsatz der Algebra läßt sich jedes Polynom $f(x)$ vom Grade $n$ auf genau eine Art in Faktoren 1. Grades $x - \alpha$ derart zerlegen, daß
\[f(x) = c(x - \alpha_1)(x - \alpha_2) \ldots (x - \alpha_n),\]
wo $c$ eine von Null verschiedene Konstante, $\alpha_1, \ldots \alpha_n$ $n$ gleiche oder verschiedene reelle oder komplexe Zahlen sind. Läßt man also bei den Polynomen beliebige Koeffizienten zu, so spielen bei Teilbarkeitsuntersuchungen die Polynome $0$\textsuperscript{ten} Grades die Rolle der Einheiten $\pm 1$ in der Zahlentheorie und die Polynome 1. Grades die Rolle der Primzahlen.

\Pg{63}Wesentlich anders liegen die Verhältnisse, wenn wir uns nur auf Polynome in einem bestimmten Zahlkörper $k$ beschränken. \emph{Wir nennen ein Polynom $f(x)$ in $k$ \textbf{irreduzibel in $\mathbf{k}$} oder unzerlegbar in $k$, falls $f(x)$ nicht als Produkt zweier Polynome in $k$ darstellbar ist, deren keines eine Konstante ist.}

Darnach ist z. B. jedes Polynom 1. Grades in $k$ auch irreduzibel in $k$. Da der Fundamentalsatz der Algebra aber nichts darüber aussagt, ob die Wurzeln $\alpha$ von $f(x)$ ebenfalls zu $k$ gehören, so können auch Polynome höheren Grades noch irreduzibel in $k$ sein. Z. B. ist $x^2 + 1$ offenbar im Körper der reellen Zahlen irreduzibel. Wir müssen indessen hier die Frage nach der genaueren Beschaffenheit der in $k$ irreduziblen Polynome unerörtert lassen und begnügen uns mit der Existenz derselben.

Die wichtigste Tatsache über die Polynome in $k$ spricht sich in folgendem Satze aus:

\AtKey{\Here-th-t-48}\emph{Satz 48. Zwei beliebige nicht verschwindende Polynome $f_1(x)$ und $f_2(x)$ in $k$ besitzen einen eindeutig bestimmten \textbf{größten gemeinsamen Teiler} $d(x)$, d. h. es gibt ein Polynom $d(x)$ mit höchstem Koeffizienten $1$, derart daß}
\[d(x)/f_1(x),\ d(x)/f_2(x)\]
\emph{und jedes sowohl in $f_1(x)$ als auch in $f_2(x)$ aufgehende Polynom auch in $d(x)$ aufgeht.}

\emph{Überdies ist $d(x)$ in der Form darstellbar}
\FA{0-33}\[d(x) = g_1(x)f_1(x) + g_2(x)f_2(x), \tag{33}\]
\emph{wo $g_1(x)$ und $g_2(x)$ Polynome in $k$ sind, und daher ist auch $d(x)$ ein Polynom in $k$.}

Der Beweis ist aus den Elementen der Algebra bekannt, doch wird da auf die Natur der auftretenden Zahlkoeffizienten kein Gewicht gelegt, weshalb wir hier unter Anlehnung an den Beweis analoger Tatsachen der rationalen Zahlentheorie (Satz \Go{\Here-th-t-1}{1} u. \Go{\Here-th-t-2}{2}) noch kurz einen Beweis reproduzieren: Unter den Polynomen
\[L(x) = u_1(x)f_1(x) + u_2(x)f_2(x),\]
wo $u_1(x)$ und $u_2(x)$ sämtliche Polynome in $k$ durchlaufen, betrachten wir ein solches mit höchstem Koeffizienten $1$, dessen Grad möglichst klein ist. Ein solches sei $d(x)$, und es gelte \FR{0-33}{(33)}. Ist $d(x)$ vom Grade $0$, so ist es $= 1$ und geht daher in $f_1(x)$ und $f_2(x)$ auf. Aber auch wenn es von höherem Grade ist, muß es in $f_1(x)$ aufgehen, denn man bestimme den Rest $r(x)$ von $f_1(x)$ mod. $d(x)$ \Pg{64}
\[\begin{gathered} f_1(x) = q(x)d(x) + r(x) \\ r(x) = f_1(x) - q(x)d(x) \\ r = f_1 - qd = f_1 - q(g_1f_1 + g_2f_2) = (1 - qg_1)f_1 - qg_2f_2. \end{gathered}\]
Dieses $r(x)$ gehört also auch zu den Polynomen $L(x)$, während sein Grad (als der eines Restes mod. $d(x)$) kleiner als der Grad von $d(x)$ ist. Mithin darf es keinen von Null verschiedenen Koeffizienten besitzen, ist also $= 0$, also $d(x)/f_1(x)$; ebenso zeigen wir $d(x)/f_2(x)$. Nach \FR{0-33}{(33)} geht aber auch jeder gemeinsame Teiler von $f_1(x)$ und $f_2(x)$ in $d(x)$ auf. Hat ein Polynom $d_0(x)$ die im 1. Teil des Satzes genannten Eigenschaften, so gilt $d(x)/d_0(x)$ als auch $d_0(x)/d(x)$, mithin unterscheiden sich $d_0(x)$ und $d(x)$ nur um einen konstanten Faktor; da ihre höchsten Koeffizienten $1$ sind, ist also $d_0(x) = d(x)$.

Wir schreiben $(f_1(x), f_2(x)) = d(x)$ und nennen $f_1(x)$ und $f_2(x)$ \textbf{teilerfremd}, wenn $d = 1$ ist. Der größte gemeinsame Teiler zweier Polynome ist durch diese allein völlig definiert, nicht erst in bezug auf einen bestimmten Körper $k$, während die Eigenschaft der Unzerlegbarkeit einem Polynom im allgemeinen erst relativ zu einem Körper $k$ zukommt.

Aus Satz \Go{\Here-th-t-48}{48} folgt nun sogleich

\AtKey{\Here-th-t-49}\emph{Satz 49. Hat ein in $k$ irreduzibles Polynom $f(x)$ mit einem Polynom $g(x)$ in $k$ eine Nullstelle $x = \alpha$ gemein, so ist $f(x)$ ein Teiler von $g(x)$ und alle Nullstellen von $f(x)$ sind daher solche von $g(x)$.}

Denn $(f(x), g(x))$ ist mindestens durch $x - \alpha$ teilbar, also nicht $= 1$. Andrerseits hat $f(x)$ außer den Konstanten keine andern Teiler in $k$ als $c \cdot f(x)$. Mithin ist $(f(x), g(x)) = cf(x)$, $f(x)/g(x)$.

Insbesondere hat ein irreduzibles Polynom $f(x)$ in $k$ vom Grade $n$ genau $n$ voneinander verschiedene Wurzeln, da es andernfalls mit der Ableitung $f'(x)$, welche auch ein Polynom in $k$, aber vom Grade $n - 1$ ist, eine Nullstelle gemein hätte, also in $f'(x)$ aufgehen müßte, was nicht der Fall sein kann.

\setcounter{footnote}{0}\PaperStart{19}{§ 18. Algebraische Zahlen über k}
\SecTitle{§~18.}{Algebraische Zahlen über $\mathbf{k}$.}

Eine Zahl $\vartheta$ möge nun Wurzel eines Polynoms $P(x)$ in $k$ sein. Unter allen Polynomen in $k$ mit höchstem Koeffizienten $1$, welche diese Wurzel $\vartheta$ haben, gibt es eines von kleinstem Grade. Dieses ist notwendig irreduzibel in $k$ --- weil sonst $\vartheta$ bereits Wurzel eines Teilers dieses Polynomes wäre --- und daher nach Satz \Go{\Here-th-t-49}{49} völlig durch $\vartheta$ und $k$ bestimmt\Sic{18}

\Pg{65}Der Grad $n$ dieses Polynomes heißt der \textbf{Grad von $\vartheta$ in bezug auf $k$} oder der Relativgrad von $\vartheta$. Die $n$ --- sicher voneinander verschiedenen --- Wurzeln dieses Polynoms, $\vartheta_1, \vartheta_2, \ldots \vartheta_n$ heißen die \textbf{Konjugierten von $\vartheta$} in bezug auf $k$ oder relativ-konjugiert zu $\vartheta$. Jede der Zahlen $\vartheta$ wird eine \textbf{algebraische Zahl über $k$} genannt. Ist $k = k(1)$ der absolute Rationalitätsbereich, so bleibt in diesen Benennungen die Bezugnahme auf $k$ ganz fort, insbesondere heißt also eine Zahl $\vartheta$ eine \textbf{algebraische Zahl}, wenn sie Wurzel eines Polynoms mit rationalen Koeffizienten ist.

Die Zahlen aus $k$ selbst sind offenbar Zahlen vom Relativgrade 1. Zur weiteren Untersuchung bedürfen wir aus der Algebra des \emph{Satzes über symmetrische Funktionen}, den wir in folgender Gestalt aussprechen:

Seien $\alpha_1, \alpha_2, \ldots \alpha_n$ $n$ unabhängig veränderliche Größen, und ihre $n$ elementarsymmetrischen Funktionen, welche die Koeffizienten des Polynoms in $x$: $(x - \alpha_1)(x - \alpha_2) \ldots (x - \alpha_n)$ sind, seien $f_1, f_2, \ldots f_n$. \emph{Dann läßt sich jede ganze rationale in $\alpha_1, \ldots \alpha_n$ symmetrische Funktion $S(\alpha_1, \ldots \alpha_n)$ als ganze rationale Funktion von $f_1, f_2, \ldots f_n$ darstellen:}
\[S(\alpha_1, \ldots \alpha_n) = G(f_1, \ldots f_n).\]
\emph{Die Koeffizienten in $G$ können aus denen in $S$ lediglich durch die Operationen: Addition, Subtraktion und Multiplikation berechnet werden.}

Wendet man den Satz zweimal hintereinander an, so ergibt sich: Sind $\beta_1, \ldots \beta_m$ $m$ weitere unabhängige Variable und ihre elementarsymmetrischen Funktionen $\varphi_1, \ldots \varphi_m$, und bezeichnet $S(\alpha_1, \ldots \alpha_n; \beta_1, \ldots \beta_m)$ eine ganze rationale Funktion der $n + m$ Argumente, die bei jeder Vertauschung der $\alpha$ untereinander und der $\beta$ untereinander ungeändert bleibt, so ist $S$ als ganze rationale Funktion der $f_1, \ldots f_n$ und $\varphi_1, \ldots \varphi_m$ darstellbar:
\[S(\alpha_1, \ldots \alpha_n; \beta_1, \ldots \beta_m) = G(f_1, \ldots f_n, \varphi_1, \ldots \varphi_m).\]
Die Koeffizienten in $G$ können durch Addition, Subtraktion und Multiplikation aus denen von $S$ berechnet werden.

Hieraus erkennen wir zunächst:

\AtKey{\Here-th-t-50}\emph{Satz 50. Sind $\alpha, \beta$ algebraische Zahlen über $k$, so gilt das gleiche für $\alpha + \beta$, $\alpha - \beta$, $\alpha \cdot \beta$, und, wenn $\beta \neq 0$,} für $\frac{\alpha}{\beta}$.

Sind $\alpha_1, \ldots \alpha_n$ die Konjugierten von $\alpha$ und $\beta_1, \ldots \beta_m$ die von $\beta$ in bezug auf $k$, so sind die elementarsymmetrischen Funktionen der $\alpha$ wie der $\beta$ Zahlen aus $k$. Das Produkt \Pg{66}
\[H(x) = \prod\limits_{k=1}^{m} \prod\limits_{i=1}^{n} (x - (\alpha_i + \beta_k))\]
ist dann als symmetrisch in den $\alpha$ und in den $\beta$ auf Grund des eben formulierten Fundamentalsatzes ein Polynom in $k$, und unter seinen Wurzeln findet sich auch $\alpha + \beta$, das darnach eine algebraische Zahl über $k$ ist. Ebenso folgt das für $\alpha - \beta$ und $\alpha \cdot \beta$.

Bei $\frac{\alpha}{\beta}$ versagt die entsprechende Schlußweise, da das analoge Produkt keine ganze Funktion der $\beta$ ist und daher der Fundamentalsatz nicht anwendbar ist. Ist aber $\beta \neq 0$, so setze man in der irreduziblen Gleichung in $k$ für $\beta$
\[x^m + c_{m-1} x^{m-1} + c_{m-2} x^{m-2} + \cdots c_1 x + c_0 = 0\]
$x = \frac{1}{y}$ und multipliziere mit $y^m$. Das so entstehende Polynom in $y$ hat dann die Wurzel $\frac{1}{\beta}$, und diese ist daher ebenfalls eine algebraische Zahl über $k$, mithin nach dem Vorhergehenden auch das Produkt $\alpha \frac{1}{\beta} = \frac{\alpha}{\beta}$.

\AtKey{\Here-th-t-51}\emph{Satz 51. Ist $\omega$ Wurzel eines Polynoms}
\[\varphi(x) = x^m + \alpha x^{m-1} + \beta x^{m-2} + \cdots + \lambda,\]
\emph{dessen Koeffizienten algebraische Zahlen über $k$ sind, so ist auch $\omega$ eine algebraische Zahl über $k$.}

Es möge etwa $\alpha_i$ die Konjugierten von $\alpha$, $\beta_k$ die von $\beta$ usf. durchlaufen, so hat das Polynom
\[F(x) = \prod\limits_{i, k, \ldots s} (x^m + \alpha_i x^{m-1} + \beta_k x^{m-2} + \cdots + \lambda_s)\]
als symmetrischer Ausdruck in den Konjugierten nach dem Satz über symmetrische Funktionen Koeffizienten aus $k$; wegen $F(\omega) = 0$ ist also $\omega$ eine algebraische Zahl über $k$.

\setcounter{footnote}{0}\PaperStart{20}{§ 19. Algebraische Zahlkörper über k}
\SecTitle{§~19.}{Algebraische Zahlkörper über $k$.}

Jede algebraische Zahl $\vartheta$ über $k$ erzeugt in der Gesamtheit aller rationalen Funktionen von $\vartheta$ mit Koeffizienten aus $k$ offenbar einen \emph{Körper}. Dieser Körper werde mit $K(\vartheta; k)$ oder einfacher $K(\vartheta)$ bezeichnet und von ihm gesagt, daß er durch \textbf{\Example{2}Adjunktion} von $\vartheta$ zu $k$ entstehe. Ebenso entsteht durch Adjunktion \emph{mehrerer algebraischer Zahlen} $\alpha, \beta, \gamma \ldots$ über $k$ zu $k$ ein Körper $K(\alpha, \beta, \gamma \ldots; k)$, dessen \Pg{67}Zahlen die rationalen Funktionen von $\alpha, \beta, \gamma \ldots$ mit Koeffizienten aus $k$ sind.

\AtKey{\Here-th-t-52}\emph{Satz 52. Jeder durch Adjunktion mehrerer algebraischer Zahlen über $k$ entstehende Körper kann auch durch Adjunktion einer einzigen algebraischen Zahl über $k$ erzeugt werden.}

Es genügt offenbar, den Satz für die Adjunktion von zwei Zahlen zu beweisen. Seien also $\alpha_1, \ldots \alpha_n$ die $n$ Konjugierten einer Zahl $\alpha_1$ vom Relativgrade $n$ und $\beta_1, \ldots \beta_m$ die $m$ Konjugierten von $\beta_1$ vom Relativgrade $m$. Wir werden zeigen, daß bei geeigneter Wahl von $u$ und $v$ aus $k$ die Zahl $u\alpha_1 + v\beta_1 = \omega_{11}$ eine den Körper $K(\alpha_1, \beta_1; k)$ erzeugende Zahl ist. Hierzu ist zu beweisen: $\alpha_1$ und $\beta_1$ selbst --- folglich auch jede Zahl aus $K(\alpha_1, \beta_1; k)$ --- ist als rationale Funktion\Sic{19} $\omega_{11}$ mit Koeffizienten aus $k$ darstellbar.

Wir wählen zu diesem Zwecke $u, v$ etwa als rationale Zahlen derart, daß die $n \cdot m$ Zahlen
\[\omega_{ik} = u\alpha_i + v\beta_k \qquad (i = 1, 2 \ldots n; k = 1, 2 \ldots m)\]
sämtlich voneinander verschieden sind. Das ist möglich, da damit verlangt wird: für alle Indexpaare $i, k$ und $i', k'$ soll sein
\[u(\alpha_i - \alpha_{i'}) + v(\beta_k - \beta_{k'}) \neq 0,\]
außer wenn gleichzeitig $i = i'$ und $k = k'$. In diesen linearen Funktionen von $u, v$ verschwinden nie beide Koeffizienten gleichzeitig, da die $\alpha_i$ untereinander und die $\beta_k$ untereinander verschieden sind. Man hat daher $\frac{u}{v}$ verschieden von den endlich vielen Zahlen
\[-\frac{\beta_k - \beta_{k'}}{\alpha_i - \alpha_{i'}}, \quad i \neq i', k \neq k'\]
und $u \neq 0$, $v \neq 0$ zu wählen; alsdann sind die $\omega_{ik}$ alle verschieden, und sind Wurzeln des Polynoms in $k$
\[H(x) = \prod\limits_{i,k} (x - (u\alpha_i + v\beta_k)) = \sum\limits_{h=0}^{nm} c_h x^h.\]
Wir suchen uns jetzt eine rationale Funktion von $x$ herzustellen, welche für $x = \omega_{1k}$ $(k = 1, 2 \ldots m)$, die Werte $\beta_k$ annimmt. Betrachten wir dazu in Erinnerung an die Lagrangesche Interpolationsformel den Ausdruck
\[\sum\limits_{i=1}^{n} \sum\limits_{k=1}^{m} \beta_k \frac{H(x)}{x - \omega_{ik}} = \Phi(x).\]
Dieses $\Phi(x)$ ist ein Polynom in $k$. Denn wegen $H(\omega_{ik}) = 0$ ist \Pg{68}
\[\frac{H(x)}{x - \omega_{ik}} = \frac{H(x) - H(\omega_{ik})}{x - \omega_{ik}} = \sum\limits_{h=0}^{nm} c_h \frac{x^h - \omega_{ik}^h}{x - \omega_{ik}} = G(x, \omega_{ik})\]
offenbar ein ganzer rationaler Ausdruck in $x$ und $\omega_{ik}$ mit Koeffizienten aus $k$, und daher ist
\[\Phi(x) = \sum\limits_{i=1}^{n} \sum\limits_{k=1}^{m} \beta_k G(x, u\alpha_i + v\beta_k)\]
ein Polynom in $x$, dessen Koeffizienten ganze rationale Ausdrücke in den $\alpha_i, \beta_k$ mit Koeffizienten aus $k$ sind, welche überdies formal symmetrisch in den Größen $\alpha_1, \ldots \alpha_n$ wie auch $\beta_1, \ldots \beta_m$ sind. Mithin sind sie Zahlen aus $k$, und $\Phi(x)$ ist ein Polynom in $k$. Setzen wir $x = \omega_{11}$, so verschwindet $G(\omega_{11}, \omega_{ik})$, außer wenn $i = 1$ und $k = 1$, da nach Konstruktion $\omega_{11}$ von den übrigen $\omega_{ik}$ verschieden ist. Daraus folgt aber
\[\beta_1 = \frac{\Phi(\omega_{11})}{G(\omega_{11}, \omega_{11})}.\]
Analog zeigen wir, daß auch $\alpha_1$ sich durch $\omega_{11}$ ausdrücken läßt, und damit ist bewiesen
\[K(\alpha_1, \beta_1; k) = K(\omega_{11}; k).\]

Es genügt daher, wenn wir uns auf Körper beschränken, welche durch Adjunktion einer einzigen algebraischen Zahl über $k$ entstehen.

Nun sei $\vartheta$ eine algebraische Zahl von Grade $n$ über $k$. Für die Zahlen aus $K(\vartheta; k)$ gilt dann folgender

\AtKey{\Here-th-t-53}\emph{Satz 53. Man erhält jede Zahl aus $K(\vartheta)$ genau einmal in der Form dargestellt}
\FA{0-34}\[\alpha = c_0 + c_1 \vartheta + c_2 \vartheta^2 + \cdots + c_{n-1} \vartheta^{n-1}, \tag{34}\]
\emph{wenn die $c_0, \ldots c_{n-1}$ sämtliche Zahlen des \Example{40}Grundkörpers $k$ durchlaufen.}

Ist nämlich $\alpha = \frac{P(\vartheta)}{Q(\vartheta)}$, $Q(\vartheta) \neq 0$, so hat $Q(x)$ mit der zu $\vartheta$ gehörigen in $k$ irreduziblen Funktion $f(x)$ nicht die Wurzel $\vartheta$ gemein, ist also nach Satz \Go{\Here-th-t-49}{49} zu $f(x)$ teilerfremd; also gibt es zwei Polynome $R(x)$ und $H(x)$ in $k$, so daß
\[1 = Q(x) R(x) + f(x) H(x),\]
und für $x = \vartheta$ wegen $f(\vartheta) = 0$
\[\begin{aligned} 1 &= Q(\vartheta) \ldotp R(\vartheta), \\ \alpha &= \frac{P(\vartheta)}{Q(\vartheta)} = P(\vartheta) \cdot R(\vartheta) = F(\vartheta), \end{aligned}\]
\Pg{69}worin $F(x) = P(x)R(x)$ wieder ein Polynom in $k$ ist. Endlich sei $g(x)$ der Rest von $F(x)$ mod. $f(x)$, der auch ein Polynom in $k$ ist, vom Grade $\leq n - 1$,
\[\begin{aligned} F(x) &= q(x)f(x) + g(x), \\ F(\vartheta) &= g(\vartheta), \end{aligned}\]
so ist damit in der Tat $\alpha$ in die Form \FR{0-34}{(34)} gebracht. Gäbe es nun zwei Polynome in $k$, von höchstens $(n - 1)$\textsuperscript{tem} Grade, $g(x)$ und $g_1(x)$, so daß $g(\vartheta) = g_1(\vartheta)$, so würde $g(x) - g_1(x)$ ein Polynom in $k$ mit der Wurzel $\vartheta$ sein, dessen Grad $< n$ ist, das also identisch $0$ ist, d. h. $g(x)$ und $g_1(x)$ stimmen in den Koeffizienten überein.

\AtKey{\Here-th-t-54}\emph{Satz 54. Jede Zahl $g(\vartheta)$ des Körpers $K(\vartheta)$ ist ebenfalls eine algebraische Zahl über $k$ von höchstens $n$\textsuperscript{tem} Grade. Die \Example{92}Relativkonjugierten zu einer Zahl $\alpha = g(\vartheta)$ sind die verschiedenen unter den Zahlen $g(\vartheta_i)$ $(i = 1, 2 \ldots n)$. Jede Konjugierte zu $\alpha$ tritt hierbei gleich oft auf.}

Sind nämlich $\vartheta_1, \ldots \vartheta_n$ die Konjugierten zu $\vartheta$ in bezug auf $k$, so bilde man das Produkt
\[F(x) = \prod\limits_{i=1}^{n}(x - g(\vartheta_i)).\]
Die Koeffizienten dieses Polynomes sind ganze rationale Verbindungen von $\vartheta_1, \ldots \vartheta_n$, die überdies symmetrisch in $\vartheta_1, \ldots \vartheta_n$ sind und deren Koeffizienten zu $k$ gehören; mithin ist $F(x)$ ein Polynom in $k$ und daher jede Zahl $g(\vartheta_i)$ eine algebraische Zahl über $k$. Ist weiter $\varphi(x)$ ein Polynom, unter dessen Wurzeln auch nur eine der Zahlen $\alpha_i = g(\vartheta_i)$ vorkommt, so sind alle $\alpha_i$ Wurzeln von $\varphi(x)$. Denn das Polynom in $k$ $\varphi(g(y))$ hat mit $f(y)$ eine Wurzel $y = \vartheta_i$ gemein und verschwindet daher nach Satz \Go{\Here-th-t-49}{49} für alle $y = \vartheta_1, \ldots \vartheta_n$, mithin verschwindet $\varphi(x)$ für jedes $x = \alpha_1, \ldots \alpha_n$.

Ist weiter $\psi(x)$ das irreduzible Polynom in $k$ mit höchstem Koeffizienten $1$, welches $\alpha_1$ zur Wurzel hat, so ist $\psi(x)$ ein Teiler von $F(x)$; sei etwa $\psi(x)^q$ die höchste in $F(x)$ aufgehende Potenz von $\psi$. Wäre jetzt $\frac{F(x)}{\psi(x)^q}$ nicht konstant, so hätte es eine Wurzel $\alpha_i$ von $F$ zur Wurzel, wäre mithin noch durch $\psi(x)$ teilbar, gegen die Annahme über $q$. Also ist für ein gewisses ganzes $q$
\[F(x) = \psi(x)^q.\]
D. h. die $n$ Zahlen $\alpha_i = g(\vartheta_i)$ $(i = 1, 2 \ldots n)$ stellen alle Konjugierten zu jedem $\alpha_i$ dar, jede Konjugierte aber $q$mal. Darnach ist aber $n$ auch der höchste Relativgrad, den eine Zahl $\alpha$ aus $K(\vartheta)$ in bezug \Pg{70}auf $k$ haben kann, und damit ist $n$ als eine durch den Körper $K(\vartheta)$ allein bestimmte Zahl gekennzeichnet, welche unabhängig von der Auswahl der \Example{18}erzeugenden Zahl $\vartheta$ ist. $n$ heißt daher der \textbf{Relativgrad des Körpers} $K(\vartheta)$ in bezug auf $k$. Der Grad jeder Zahl aus $K(\vartheta)$ ist also ein Teiler des Körpergrades.

Wir modifizieren jetzt den Begriff der Konjugierten mit Rücksicht auf obigen Satz durch folgende

\emph{Definition: Ist $n$ der Relativgrad von $K(\vartheta)$ in bezug auf $k$ und $\alpha = g(\vartheta)$ eine Zahl aus $K(\vartheta)$, vom Grade $\frac{n}{q}$, so heiße das System der $n$ Zahlen $\alpha_i = g(\vartheta_i)$ $(i = 1, 2 \ldots n)$ die \textbf{Konjugierten von $\alpha$ im Körper $\mathbf{K}(\boldsymbol{\vartheta})$} in bezug auf $k$. Es sind dies die Konjugierten von $\alpha$ in bezug auf $k$, jede $q$mal gesetzt.}

Das System dieser Konjugierten als Ganzes ist darnach nur abhängig von $\alpha$, dem Grundkörper $k$ und dem Körper $K$, aber unabhängig von der Auswahl des erzeugenden $\vartheta$. Da wir es weiterhin fast ausschließlich mit diesem Begriff der Konjugierten zu tun haben, so soll der Einfachheit halber der Zusatz „im Körper $K(\vartheta)$ in bezug auf $k$“ im allgemeinen fortgelassen werden.

Haben wir die Konjugierten einer erzeugenden Zahl $\vartheta$ durch die Numerierung $\vartheta_1, \vartheta_2, \ldots \vartheta_n$ in eine bestimmte Reihenfolge gebracht, so erhalten hierdurch auch die $n$ Konjugierten einer beliebigen Zahl $\alpha$ aus $K(\vartheta)$ eine bestimmte Numerierung, indem wir $\alpha$ nach Satz \Go{\Here-th-t-53}{53} in der eindeutig bestimmten Form $g(\vartheta)$ darstellen und darauf als die Konjugierte $\alpha_i$ die Zahl $g(\vartheta_i)$ bezeichnen. Wir wollen eine solche Festsetzung uns getroffen denken, dann gilt

\AtKey{\Here-th-t-55}\emph{Satz 55. Jede rationale Gleichung $R(\alpha, \beta, \gamma \ldots) = 0$ zwischen Zahlen $\alpha, \beta, \gamma \ldots$ aus $K(\vartheta)$ mit Koeffizienten aus $k$ bleibt richtig, wenn man $\alpha, \beta, \gamma \ldots$ durch die Konjugierten mit gleichem Index ersetzt.}

Denn $R$ ist als rationale Funktion von $\alpha, \beta, \gamma \ldots$ identisch in $\alpha, \beta, \gamma \ldots$ der Quotient von zwei ganzen rationalen Ausdrücken $P$ und $Q$
\[R(\alpha, \beta, \gamma \ldots) = \frac{P(\alpha, \beta, \gamma \ldots)}{Q(\alpha, \beta, \gamma \ldots)}.\]

Trägt man hier für $\alpha, \beta, \gamma \ldots$ die Darstellung als Polynom von $\vartheta$ ein
\[\alpha = g(\vartheta), \quad \beta = h(\vartheta), \quad \gamma = r(\vartheta), \ldots\]
so wird $Q$ ein Polynom von $\vartheta$, welches für den Zahlwert $\vartheta$ nicht verschwindet, da es ja gleich der Zahl $Q(\alpha, \beta, \gamma, \ldots)$ ist, folglich verschwindet es auch für keine der konjugierten $\vartheta_1, \ldots \vartheta_n$. Im Zähler ist aber wegen $R = 0$ der Zahlwert \Pg{71}
\[P(g(\vartheta), \quad h(\vartheta), \quad r(\vartheta) \ldots) = 0.\]
Daher muß dieses Polynom von $\vartheta$ für alle konjugierten $\vartheta_i$ verschwinden, d. h.
\[\left.\begin{aligned} P(\alpha_i, \beta_i, \gamma_i, \ldots) &= 0, \\ Q(\alpha_i, \beta_i, \gamma_i, \ldots) &\neq 0, \end{aligned}\right\} \qquad (i = 1, 2 \ldots n)\]
also sind auch die $n$ Zahlwerte
\[R(\alpha_i, \beta_i, \gamma_i, \ldots) = 0, \qquad (i = 1, 2 \ldots n)\]
was zu beweisen war.

Insbesondere folgt für je zwei Zahlen $\alpha, \beta$ aus $K(\vartheta)$
\[\alpha_i \pm \beta_i = (\alpha \pm \beta)_i, \quad \alpha_i \beta_i = (\alpha\beta)_i, \quad \frac{\alpha_i}{\beta_i} = \left(\frac{\alpha}{\beta}\right)_i,\]
da z. B. für $\alpha = g(\vartheta), \quad \beta = h(\vartheta)$
\[g(\vartheta)h(\vartheta) = r(\vartheta),\]
wo $g, h, r$ Polynome vom Grade $\leq n - 1$, aus dieser einen Gleichung für den Zahlwert $\vartheta$ nach dem obigen Satz die $n$ Gleichungen
\[g(\vartheta_i) \cdot h(\vartheta_i) = r(\vartheta_i),\]
folgen d. h.
\[\alpha_i \cdot \beta_i = (\alpha\beta)_i \qquad (i = 1, 2 \ldots n)\]

\setcounter{footnote}{0}\PaperStart{21}{§ 20. Erzeugende Körperzahlen. Fundamentalsysteme. Unterkörper von K(ϑ)}
\SecTitle{§~20.}{Erzeugende Körperzahlen. \Example{24}Fundamentalsysteme. \Example{108}Unterkörper von $\mathbf{K}(\boldsymbol{\vartheta})$.}

\AtKey{\Here-th-t-56}\emph{Satz 56. Eine Zahl $\alpha$ aus $K(\vartheta)$ gehört dann und nur dann schon dem Grundkörper $k$ an, wenn sie ihren $n$ Konjugierten gleich ist. Eine Zahl $\alpha$ aus $K(\vartheta)$ hat dann und nur dann den Grad $n$ in bezug auf $k$, wenn sie von ihren sämtlichen Konjugierten verschieden ist. Letzteres ist gleichzeitig notwendig und hinreichend, damit die Zahl $\alpha$ auch den Körper $K(\vartheta)$ erzeugt.}

Die beiden ersten Aussagen folgen sofort aus Satz \Go{\Here-th-t-54}{54} und der nachfolgenden Definition. Soll ferner $\alpha$ aus $K(\vartheta)$ den Körper $K(\vartheta)$ erzeugen, also $K(\vartheta) = K(\alpha)$ sein, so muß der Grad von $\alpha$ gleich dem Grade von $K(\vartheta)$, d. h. $= n$ sein, also die Konjugierten von $\alpha$ alle verschieden sein. Sind aber $\alpha_i = g(\vartheta_i)$ für $i = 1, 2 \ldots n$ sämtlich verschieden, so läßt sich $\vartheta$ auch durch $\alpha$ rational ausdrücken, wie wir sehen werden, und daher sind auch sämtliche Zahlen aus $K(\vartheta)$ in $K(\alpha)$ enthalten.

Um $\vartheta$ durch $\alpha$ auszudrücken, schließen wir wie beim Beweise von Satz \Go{\Here-th-t-52}{52}, daß \Pg{72}
\[H(x) = \prod\limits_{i=1}^{n}(x - \alpha_i) = \prod\limits_{i=1}^{n}(x - g(\vartheta_i))\]
ein Polynom in $k$ ist; ebenso ist
\[\frac{H(x)}{x - \alpha_i} = G(x, \alpha_i)\]
ein Polynom der beiden Größen $x, \alpha_i$ mit Koeffizienten aus $k$, und daher ist
\[\Phi(x) = \sum\limits_{i=1}^{n} \vartheta_i \frac{H(x)}{x - \alpha_i} = \sum\limits_{i=1}^{n} \vartheta_i G(x, g(\vartheta_i))\]
als symmetrischer Ausdruck in $\vartheta_1, \ldots \vartheta_n$ auch ein Polynom in $k$, woraus für $x = \alpha_i$ folgt
\[\vartheta_i = \frac{\Phi(\alpha_i)}{G(\alpha_i, \alpha_i)},\]
weil der Nenner nach der Definition sicher $\neq 0$ ist.

Wir haben bisher jede Zahl aus $K(\vartheta)$ als lineare Kombination von $1, \vartheta, \vartheta^2, \ldots \vartheta^{n-1}$ mit Koeffizienten aus $k$ dargestellt. Für sehr viele Zwecke ist aber eine größere Freiheit in der Wahl dieser Grundelemente erwünscht.

\emph{Wir nennen $n$ Zahlen $\omega^{(1)}, \omega^{(2)} \ldots \omega^{(n)}$ ein \textbf{Fundamentalsystem} von $K(\vartheta)$, wenn sich jede Zahl $\alpha$ aus $K(\vartheta)$ in der Form}
\[\alpha = \sum\limits_{i=1}^{n} x_i \omega^{(i)}\]
\emph{mit Koeffizienten $x_i$ aus $k$ darstellen läßt.}

\AtKey{\Here-th-t-57}\emph{Satz 57. Damit die $n$ Zahlen}
\FA{0-35}\[\omega^{(i)} = \sum\limits_{k=1}^{n} c_{ik} \vartheta^{k-1} \quad (c_{ik} \text{ Zahlen aus } k) \tag{35}\]
\emph{ein Fundamentalsystem von $K(\vartheta)$ bilden, ist notwendig und hinreichend, daß die Determinante $\|c_{ik}\| \neq 0$.}

Offenbar braucht man nur zu untersuchen, wann sich die Zahlen $1, \vartheta, \ldots \vartheta^{n-1}$ durch die $\omega^{(i)}$ darstellen lassen als
\FA{0-36}\[\vartheta^{p-1} = \sum\limits_{i=1}^{n} a_{pi} \omega^{(i)} \quad (p = 1, \ldots n) \quad (a_{pi} \text{ Zahlen in } k). \tag{36}\]
Ist nun erstens in \FR{0-35}{(35)} die Determinante $\neq 0$, so kann man die $n$ Gleichungen nach den $n$ Unbekannten $1, \vartheta, \ldots \vartheta^{n-1}$ auflösen und erhält diese als lineare Kombinationen der $\omega^{(i)}$, mit Koeffizienten, \Pg{73}welche durch rationale Operationen aus den $c_{ik}$ sich herleiten, also zu $k$ gehören.

Ist zweitens eine Darstellung der $\vartheta^{k-1}$ durch die $\omega^{(i)}$ wie \FR{0-36}{(36)} möglich, so setze man hierin für die $\omega^{(i)}$ die Ausdrücke \FR{0-35}{(35)} ein und erhält
\[\vartheta^{p-1} = \sum\limits_{i,k=1}^{n} a_{pi} c_{ik} \vartheta^{k-1}. \qquad (p = 1, \ldots n)\]
Da aber zwischen $1, \vartheta, \ldots \vartheta^{n-1}$ keine lineare homogene Relation mit Koeffizienten aus $k$ besteht, es sei denn, daß alle Koeffizienten $0$ sind, so ist
\[\delta_{kp} = \sum\limits_{i=1}^{n} a_{ki} c_{ip} = \left\{ \begin{array}{l} 0, \text{ wenn } p \neq k, \\ 1, \text{ wenn } p = k. \end{array} \right.\]

Die Determinante $\|\delta_{kp}\|$ ist also $= 1$, andererseits gleich dem Produkt $\|a_{ki}\| \cdot \|c_{ip}\|$; also ist die Determinante der $c_{ip} \neq 0$.

\AtKey{\Here-th-t-58}\emph{Satz 58. Die $n$ Zahlen $\omega^{(1)}, \ldots \omega^{(n)}$ in $K(\vartheta)$ bilden dann und nur dann ein Fundamentalsystem, wenn keine lineare Relation}
\FA{0-37}\[\sum\limits_{i=1}^{n} u_i \omega^{(i)} = 0 \tag{37}\]
\emph{mit Koeffizienten $u_i$ aus $k$ besteht, es sei denn, daß alle $u_i = 0$.}

$n$ derartige Zahlen $\omega^{(i)}$ heißen linear unabhängig.

In der oben benutzten Bezeichnung würde nämlich aus \FR{0-37}{(37)} folgen
\[0 = \sum\limits_{i=1}^{n} u_i \sum\limits_{k=1}^{n} c_{ik} \vartheta^{k-1}\]
und wie vorhin, wenn die $u_i$ zu $k$ gehören und nicht alle $u_i = 0$,
\[\sum\limits_{i=1}^{n} u_i c_{ik} = 0, \qquad (k = 1, \ldots n)\]
also
\[\|c_{ik}\| = 0.\]
Ist aber diese Determinante $= 0$, also das System kein Fundamentalsystem, so sind bekanntlich die $n$ homogenen Gleichungen für $u_i$
\[\sum\limits_{i=1}^{n} u_i c_{ik} = 0 \qquad (k = 1, \ldots n)\]
lösbar, und zwar gibt es unter den nicht verschwindenden Lösungen \Pg{74}sicher solche, welche durch rationale Operationen aus den Koeffizienten $c_{ik}$ entstehen, also auch zu $k$ gehören. Hierfür ist dann
\[\sum\limits_{i=1}^{n} u_i \omega^{(i)} = 0.\]

Die Zahl $\alpha$ bestimmt daher auch die Koeffizienten in
\[\alpha = \sum\limits_{i=1}^{n} x_i \omega^{(i)}\]
eindeutig, wenn sie zu $k$ gehören sollen.

Die aus den $n$ Zahlen $\omega^{(i)}$ und ihren $n$ Konjugierten gebildete Determinante sei durch
\[\|\omega_k^{(i)}\| = \Delta(\omega^{(1)}, \ldots \omega^{(n)})\]
bezeichnet. (Der Index $k$ soll hier die Zeile, $i$ die Kolonne in der Determinante angeben.) Aus \FR{0-35}{(35)} folgt
\[\Delta(\omega^{(1)}, \ldots \omega^{(n)}) = \|c_{ik}\| \cdot \Delta(1, \vartheta, \ldots \vartheta^{n-1}).\]
Nach Satz \Go{\Here-th-t-57}{57} ist daher diese Determinante für jedes Fundamentalsystem und nur für dieses $\neq 0$, da nach einer bekannten Formel
\[\Delta(1, \vartheta, \ldots \vartheta^{n-1}) = \begin{vmatrix} 1 & \vartheta_1 & \vartheta_1^2 & \ldots & \vartheta_1^{n-1} \\ 1 & \vartheta_2 & \vartheta_2^2 & \ldots & \vartheta_2^{n-1} \\ \dots & \dots & \dots & \dots & \dots \\ 1 & \vartheta_n & \vartheta_n^2 & \ldots & \vartheta_n^{n-1} \end{vmatrix} = \prod\limits_{1 \leq i < k \leq n} (\vartheta_i - \vartheta_k), \text{ also } \neq 0\]
Diese Determinante ist eine ganze rationale Funktion von $\vartheta_1, \ldots \vartheta_n$ mit Koeffizienten aus $k$ (sogar aus $k(1)$). Vertauscht man irgendwelche der $\vartheta_i$, so ändert sie sich höchstens um den Faktor $\pm 1$, ihr Quadrat ist also symmetrisch in $\vartheta_1, \ldots \vartheta_n$ und daher eine Zahl des Grundkörpers $k$. Das gleiche gilt also auch von $\Delta^2(\omega_1, \ldots \omega_n)$. Offenbar ist diese Zahl auch unabhängig von der Numerierung der Konjugierten.

Wie in der zweiten Hälfte des Beweises zu Satz \Go{\Here-th-t-58}{58} ergibt sich leicht, daß zwischen $(n + 1)$ Größen des Körpers $K$, etwa $\beta^{(1)}, \beta^{(2)}, \ldots \beta^{(n+1)}$ stets eine lineare Relation
\[\sum\limits_{i=1}^{n+1} u_i \beta^{(i)} = 0\]
besteht, wo die $u_i$ Zahlen aus dem Grundkörper $k$, die nicht alle $0$ sind, bedeuten. \emph{Der Grad $n$ von $K$ ist also auch als die Maximalzahl linear unabhängiger Elemente in $K$ zu definieren.}

\Pg{75}Betrachten wir endlich den Körper $K(\vartheta)$ nicht relativ zu $k$, sondern zu einem anderen Körper $K(\alpha)$, der seinerseits ein algebraischer Körper etwa vom Grade $m$ über $k$ ist, erzeugt durch die Zahl $\alpha$, welche einer in $k$ irreduziblen Gleichung $m$\textsuperscript{ten} Grades genügt. $\alpha$ möge ferner in $K(\vartheta)$ vorkommen. Der Körper $K(\vartheta)$ ist demnach ein algebraischer Körper über $K(\alpha)$ von einem Grade $q \leq n$, da ja die erzeugende Zahl $\vartheta$ schon einer Gleichung $n$\textsuperscript{ten} Grades mit Koeffizienten aus $k$, also a fortiori aus $K(\alpha)$ genügt. $K(\alpha)$ heißt ein \textbf{Unterkörper} von $K(\vartheta)$. Jede Größe aus $K(\vartheta)$ läßt sich, wenn wir als Grundkörper $K(\alpha)$ ansehen, eindeutig in die Form
\[\omega = \gamma_0 + \gamma_1 \vartheta + \cdots + \gamma_{q-1} \vartheta^{q-1}\]
bringen, wo die Größen $\gamma$ Zahlen aus $K(\alpha)$ sind; und jede Zahl aus $K(\alpha)$ gestattet daher ebenso eindeutig eine Darstellung
\[c_0 + c_1 \alpha + \cdots + c_{m-1} \alpha^{m-1},\]
wo die $c$ zu $k$ gehören, mithin gestattet jedes $\omega$ eine eindeutige Darstellung als lineare Kombination der $mq$ Größen $\alpha^i \vartheta^k (i = 0, 1 \ldots m - 1, k = 0, 1 \ldots q - 1)$ mit Koeffizienten aus $k$. Diese $mq$ Zahlen bilden also auch ein Fundamentalsystem von $K(\vartheta)$ (in bezug auf den Grundkörper $k$), also $mq = n$, $q = \frac{n}{m}$. Damit ist folgender Satz bewiesen:

\AtKey{\Here-th-t-59}\emph{Satz 59. Ist $\alpha$ eine Zahl $m$\textsuperscript{ten} Grades über $k$ und $\beta$ eine Zahl $q$\textsuperscript{ten} Grades über $K(\alpha; k)$, so hat der Körper $K(\alpha, \beta; k)$ den Grad $m \cdot q$ über $k$. Sind weiter $\vartheta_1, \ldots \vartheta_n$ $(n = mq)$ die Konjugierten einer erzeugenden Zahl von $K(\alpha, \beta; k)$ in bezug auf $k$, so zerfallen diese in $m$ Reihen von je $q$; dabei sind die $q$ Zahlen einer Reihe stets die Konjugierten in bezug auf $K(\alpha_i)$, wo $\alpha_1, \ldots \alpha_m$ die $m$ Konjugierten von $\alpha$ in bezug auf $k$.}

Ein Körper $K(\beta; k)$, der mit sämtlichen konjugierten Körpern $K(\beta_i; k)$ $(i = 1, \ldots n)$ identisch ist, heißt ein \textbf{Galoisscher Körper} oder \textbf{\Example{68}\Example{69}Normalkörper in bezug auf $\mathbf{k}$.} Ein Zahlkörper $K(\alpha; k)$ ist immer als Unterkörper in einem Galoisschen Körper enthalten. Denn nach dem Beweise von Satz \Go{\Here-th-t-52}{52} ist der Körper, welcher durch Adjunktion aller relativkonjugierten Zahlen $\alpha_1, \ldots \alpha_n$ entsteht, offenbar ein Galoisscher Körper in bezug auf $k$.

Wir werden uns nachher ausschließlich mit solchen Zahlen beschäftigen, welche algebraisch in bezug auf $k(1)$ sind, also algebraisch (ohne weiteren Zusatz) heißen. Über die anderen Arten von Zahlen sei nur erwähnt:

\Pg{76}Zahlen, welche nicht algebraisch sind, heißen \emph{transzendent}. Daß es transzendente Zahlen gibt, hat zuerst \emph{Liouville} (1851)\footnote{\emph{Liouville}, Sur des classes très étendues de quantités dont la valeur n'est ni algébrique, ni même réductible à des irrationnelles algébriques. Journal de Mathématiques pures et appliquées. Sér I. T. 16 (1851).} bewiesen, indem er gleichzeitig eine Methode angab, um beliebig viele solcher Zahlen zu konstruieren. Später hat \emph{Georg Cantor}\footnote{\emph{Cantor}, Über eine Eigenschaft des Inbegriffes aller reellen algebraischen Zahlen. Crelles Journal f. d. reine u. angew. Mathem. Bd. 77 (1874).} (1874) einen ganz anderen Beweis geliefert, welcher zeigt, daß die Menge der transzendenten Zahlen sogar eine höhere „Mächtigkeit“ besitzt als die Menge der algebraischen Zahlen. Von einer bestimmten gegebenen Zahl zu entscheiden, ob sie transzendent ist oder nicht, ist bisher nur selten gelungen. Allgemeine Methoden dafür kennt man nicht. Für die Zahl $e$ hat \emph{Hermite}\footnote{\emph{Hermite}, Sur la fonction exponentielle. Comptes rendus T. 77 (1873).} (1873), für $\pi$ \emph{Lindemann}\footnote{\emph{Lindemann}, Über die Zahl $\pi$. Mathem. Annalen Bd. 20 (1882).} (1882) die Transzendenz bewiesen; die Beweise sind später sehr vereinfacht worden durch \emph{Hilbert}, \emph{Hurwitz} und \emph{Gordan}\footnote{Die drei Arbeiten finden sich in Mathem. Ann. Bd. 43 (1892)\Sic{20}.}.

\KOpening{C5}{1}{\Pg{77}Kapitel V.}{Allgemeine Arithmetik der algebraischen Zahlkörper.}{Kapitel V. Allgemeine Arithmetik der algebraischen Zahlkörper}

\setcounter{footnote}{0}\PaperStart{22}{§ 21. Definition der ganzen algebraischen Zahlen. Teilbarkeit. Einheiten}
\SecTitle{§~21.}{Definition der \Example{28}ganzen algebraischen Zahlen. Teilbarkeit. Einheiten.}

Die im vorangehenden Kapitel mit Bezug auf einen Grundkörper $k$ entwickelten Begriffe sollen jetzt gemeint sein in bezug auf den absoluten Rationalitätsbereich $k = k(1)$. Zur Begründung einer Arithmetik algebraischer Zahlen ist zuerst einmal eine Definition der ganzen algebraischen Zahl notwendig. Folgende Forderungen wird man vernünftigerweise an einen Ganzzahligkeitsbegriff stellen:

1. Sind $\alpha, \beta$ ganze algebraische Zahlen, dann sind es auch $\alpha + \beta$, $\alpha - \beta$, $\alpha \cdot \beta$.

2. Wenn eine ganze algebraische Zahl rational ist, so soll sie eine gewöhnliche ganze Zahl sein.

3. Wenn $\alpha$ ganz algebraisch ist, dann sollen es auch die Konjugierten (in bezug auf $k(1)$) sein.

Nach 1. wäre jede ganze rationale Verbindung von ganzen algebraischen Zahlen mit ganzen rationalen Zahlkoeffizienten eine ganze algebraische Zahl. Insbesondere sind dann nach 3. auch alle elementarsymmetrischen Funktionen einer ganzen algebraischen Zahl und ihrer Konjugierten ganz algebraisch, andererseits rational und daher nach 2. ganz rational. In der irreduziblen Gleichung in $k(1)$ für $\alpha$ mit höchstem Koeffizienten 1 müßten daher die Koeffizienten ganze rationale Zahlen sein, wenn $\alpha$ eine ganze algebraische Zahl ist. Demgemäß definieren wir:

\emph{Definition: Eine algebraische Zahl $\alpha$ vom Grade $n$ heißt eine \textbf{ganze algebraische Zahl,} wenn in der in $k(1)$ irreduziblen Gleichung für $\alpha$ mit höchstem Koeffizienten 1 alle Koeffizienten ganze rationale Zahlen sind.}

Fortan verstehen wir unter „ganze Zahl“ stets „ganze algebraische Zahl“.

\Pg{78}Die Forderungen 2. und 3. sind für diese ganzen Zahlen offenbar erfüllt.

\AtKey{\Here-th-t-60}\emph{Satz 60. Genügt $\alpha$ überhaupt einer Gleichung mit ganzen rationalen Koeffizienten, deren höchster gleich 1 ist, so ist $\alpha$ ganz.}

Sei $\varphi(x) = x^N + a_1 x^{N-1} + \cdots + a_N$ mit ganzen rationalen $a$ und $\varphi(\alpha) = 0$. Ferner sei
\[f(x) = c_0 x^n + c_1 x^{n-1} + \cdots + c_n\]
das irreduzible Polynom in $k(1)$, welches $\alpha$ zur Wurzel hat, und worin die $c_i$ bereits als ganze rationale teilerfremde Zahlen angenommen seien, $c_0 > 0$. Nach Satz \Go{\Here-th-t-49}{49} ist $f(x)/\varphi(x)$. Es ist also
\[\frac{\varphi(x)}{f(x)} = \frac{b' g(x)}{b}\]
ein rationalzahliges Polynom, worin wir bei geeigneter Wahl der positiven ganzen rationalen Zahlen $b$ und $b'$ das Polynom $g(x)$ als ganzzahlig mit teilerfremden Koeffizienten annehmen können. Aus
\[b \varphi(x) = b' f(x) g(x)\]
folgt aber $b = b'$, da $f(x) \cdot g(x)$ nach Satz \Go{\Here-th-t-13a}{13a} als Produkt von zwei primitiven Polynomen wieder primitiv ist, und $\varphi(x)$ auch primitiv ist. Aus $\varphi(x) = f(x) \cdot g(x)$ ergibt sich aber durch Vergleichung der höchsten Koeffizienten, daß $c_0$ in dem höchsten Koeffizienten von $\varphi$, das ist 1, aufgehen muß, also ist $c_0 = 1$, w. z. b. w.

Um von einer algebraischen Zahl die Ganzzahligkeit nachzuweisen, wird man meist von diesem Satz Gebrauch machen, der nicht wie die Definition den Nachweis der Irreduzibilität eines Polynoms erfordert.

\AtKey{\Here-th-t-61}\emph{Satz 61. Summe, Differenz und Produkt von zwei ganzen Zahlen ist wieder ganz; daher ist auch jede ganze rationale Funktion von ganzen Zahlen mit ganzen Zahlkoeffizienten wieder ganz.}

Denn sind $\alpha_1, \ldots \alpha_n$ die Konjugierten einer ganzen Zahl $\alpha$, ebenso $\beta_1, \ldots \beta_m$ die Konjugierten einer ganzen Zahl $\beta$, so ist
\[F(x) = \prod\limits_{i=1}^{n} \prod\limits_{k=1}^{m} (x - (\alpha_i + \beta_k))\]
ein Polynom in $x$, dessen Koeffizienten symmetrisch in $\alpha_1, \ldots \alpha_n$ und symmetrisch in $\beta_1, \ldots \beta_m$ sind. Da die elementarsymmetrischen Funktionen der $\alpha$ wie der $\beta$ nach Voraussetzung aber ganze rationale Zahlen sind, so ist nach dem Fundamentalsatz über symmetrische Funktionen $F(x)$ ein ganzzahliges Polynom in $k(1)$, mithin \Pg{79}seine Wurzeln $\alpha + \beta$ ganze Zahlen. Ebenso beweist man die Aussagen über $\alpha - \beta$, $\alpha \cdot \beta$.

Ganz ähnlich wie oben und bei Satz \Go{\Here-th-t-51}{51} schließt man:

\AtKey{\Here-th-t-62}\emph{Satz 62. Ist $\omega$ Wurzel einer Gleichung}
\[x^m + \alpha x^{m-1} + \beta x^{m-2} + \cdots + \lambda = 0,\]
\emph{wo $\alpha, \beta \ldots \lambda$ ganze Zahlen sind, so ist auch $\omega$ eine ganze Zahl.}

Z. B. ist also die $m$\textsuperscript{te} Wurzel aus einer ganzen Zahl wieder ganz.

\AtKey{\Here-th-t-63}\emph{Satz 63. Jede algebraische Zahl $\alpha$ läßt sich durch Multiplikation mit einer geeigneten ganzen rationalen Zahl $(\neq 0)$ zu einer ganzen Zahl machen.}

Denn ist
\[c_0 x^n + c_1 x^{n-1} + \cdots + c_{n-1} x + c_n = 0\]
eine Gleichung für $\alpha$ mit ganzen rationalen Koeffizienten und $c_0 \neq 0$, so erhält man durch Multiplikation mit $c_0^{n-1}$ eine ganzzahlige Gleichung für $y = c_0 x$ mit höchstem Koeffizienten 1, die die Wurzel $c_0 \alpha$ hat.

Mit dem Begriff der ganzen Zahl ist sogleich auch die Definition der Teilbarkeit gegeben:

Eine ganze Zahl $\alpha$ heißt \textbf{teilbar} durch die ganze Zahl $\beta (\neq 0)$, wenn $\frac{\alpha}{\beta}$ eine ganze Zahl ist; in Zeichen $\beta/\alpha$.

Wenn $\beta/\alpha$ und $\beta/\gamma$, dann $\beta/\lambda\alpha + \mu\gamma$ für beliebige ganze $\lambda, \mu$. Denn
\[\frac{\lambda\alpha + \mu\gamma}{\beta} = \lambda \frac{\alpha}{\beta} + \mu \frac{\gamma}{\beta}\]
ist nach Satz \Go{\Here-th-t-61}{61} ganz.

\emph{Eine ganze Zahl $\varepsilon$ heißt eine \textbf{Einheit,} wenn auch $\frac{1}{\varepsilon}$ eine ganze Zahl ist.}

Geht $\varepsilon$ in 1 auf, so geht $\varepsilon$ auch in $1 \cdot \alpha = \alpha$ d. h. in jedem ganzen $\alpha$ auf. Die Konjugierten jeder Einheit (in bezug auf $k(1)$) sind auch wieder Einheiten, und jeder Teiler einer Einheit und jedes Produkt von Einheiten ist auch eine Einheit.

Wenn sich zwei ganze Zahlen $\alpha, \beta$ nur um einen Faktor unterscheiden, der eine Einheit ist, so heißen $\alpha$ und $\beta$ \textbf{assoziiert.}

\emph{Damit die ganze Zahl $\varepsilon$ eine Einheit ist, ist notwendig und hinreichend, daß das Produkt aller Konjugierten von $\varepsilon$ gleich $\pm 1$ ist.}

Denn dieses Produkt $\varepsilon_1 \cdot \varepsilon_2 \ldots \varepsilon_n$ ist als elementarsymmetrische Funktion eine ganze rationale Zahl $a$ und als Produkt von Einheiten auch eine Einheit, d. h. $a/1$, also $a = \pm 1$. Ist aber \Pg{80}$\varepsilon_1 \cdot \varepsilon_2 \ldots \varepsilon_n = \pm 1$, so ist $\frac{1}{\varepsilon_1} = \pm \varepsilon_2 \ldots \varepsilon_n$ eine ganze Zahl, also $\varepsilon_1$ eine Einheit.

Alle Einheitswurzeln sind offenbar Einheiten, und zwar haben diese den Betrag 1. Es gibt aber unendlich viele andere Einheiten, z. B. $2 \pm \sqrt{3}$, denn
\[\frac{1}{2 + \sqrt{3}} = 2 - \sqrt{3}, \quad \frac{1}{2 - \sqrt{3}} = 2 + \sqrt{3}\]
sind offenbar ganze Zahlen. $\varepsilon = 2 - \sqrt{3}$ ist $< 1$ und $> 0$, und unter den Potenzen $\varepsilon, \varepsilon^2, \varepsilon^3, \ldots$ gibt es daher beliebig kleine Zahlen. Die Vielfachen dieser Zahlen $N\varepsilon^k \left(\begin{array}{c} N = \pm 1, \pm 2, \ldots \\ k = 1, 2 \ldots \end{array}\right)$ liegen daher offenbar überall dicht in der Gesamtheit der reellen Zahlen, und sind überdies sämtlich ganze Zahlen, die dem Körper $K(\sqrt{3})$ angehören. Dieser Umstand, daß, wenn die reellen ganzen algebraischen Zahlen der Größe nach angeordnet werden, \emph{keine nächste ganze Zahl} zu einer gegebenen existiert, hat zur Folge, daß viele Beweismethoden, welche wir in der rationalen Zahlentheorie kennen gelernt haben, sich nicht auf die algebraischen Zahlen übertragen lassen.

Jede ganze Zahl $\alpha (\neq 0)$ hat unendlich viele „triviale“ Teiler, nämlich $\varepsilon$, $\varepsilon\alpha$, wo $\varepsilon$ alle Einheiten durchläuft. Aber auch, wenn man von diesen trivialen Zerlegungen absieht, ist $\alpha$ noch in ganze Faktoren zerlegbar, z. B.
\[\alpha = \sqrt{\alpha} \cdot \sqrt{\alpha},\]
die beide keine Einheiten sind, wenn $\alpha$ es nicht ist. In dem Bereiche aller ganzen algebraischen Zahlen gibt es daher keine unzerlegbaren Zahlen, also sicher kein Analogon zu den rationalen Primzahlen.

Um unzerlegbare Zahlen zu erhalten, muß man vielmehr erst den Bereich der zugelassenen Zahlen dahin einschränken, daß man nur mit den Zahlen eines bestimmten Zahlkörpers $n$\textsuperscript{ten} Grades operiert.

\setcounter{footnote}{0}\PaperStart{23}{§ 22. Die ganzen Zahlen eines Körpers als Abelsche Gruppe. Basis und Diskriminante des Körpers}
\SecTitle{§~22.}{Die ganzen Zahlen eines Körpers als Abelsche Gruppe. Basis und Diskriminante des Körpers.}

Wir legen der weiteren Untersuchung einen bestimmten algebraischen Zahlkörper $K(\vartheta)$ zugrunde, erzeugt durch die algebraische Zahl $n$\textsuperscript{ten} Grades $\vartheta$. Es ist keine Einschränkung über $K$, daß wir $\vartheta$ auch als ganze Zahl voraussetzen, weil wir ja durch Multiplikation mit einer ganzen rationalen Zahl $\vartheta$ stets in eine ganze Zahl ver\Pg{81}wandeln können. Für die Konjugierten von $\vartheta$ setzen wir eine bestimmte Numerierung fest, dadurch ist nach \Go{\Here-20}{§ 19} auch eine bestimmte Numerierung der Konjugierten jeder Zahl in $K$ definiert. \emph{Die Konjugierten sollen von nun ab durch obere Indizes bezeichnet werden.}

Wir setzen ferner für eine jede Körperzahl $\alpha$ aus $K$
\[\begin{aligned}{}&\textbf{Norm}\text{ von }\alpha = N(\alpha) = \alpha^{(1)} \cdot \alpha^{(2)} \cdot \ldots \cdot \alpha^{(n)}, \text{ also } N(\alpha \cdot \beta) = N(\alpha) \cdot N(\beta). \\ &\textbf{Spur}\text{ von }\alpha = S(\alpha) = \alpha^{(1)} + \alpha^{(2)} + \cdots + \alpha^{(n)}, \text{ also } S(\alpha + \beta) = S(\alpha) + S(\beta). \end{aligned}\]
Das sind rationale Zahlen, und ganze rationale, wenn $\alpha$ eine ganze Zahl ist. $N(\alpha) = 0$ nur für $\alpha = 0$.

\AtKey{\Here-th-t-64}\emph{Satz 64. Bei Komposition durch Addition bilden die ganzen Zahlen von $K$ eine (reine) unendliche Abelsche Gruppe. Diese Gruppe besitzt $n$ Basiselemente. Es gibt also $n$ ganze Zahlen $\omega_1, \ldots \omega_n$ in $K$, so daß man alle ganzen Zahlen in $K$ genau einmal erhält, wenn in}
\[\alpha = x_1 \omega_1 + x_2 \omega_2 + \cdots + x_n \omega_n\]
\emph{die $x_i$ alle ganzen rationalen Zahlen durchlaufen. Die Zahlen $\omega$ heißen eine \textbf{\Example{5}Basis des Körpers.}}

Der erste Teil folgt unmittelbar aus Satz \Go{\Here-th-t-61}{61}. Um den zweiten Teil zu beweisen, untersuchen wir erst die Darstellung der ganzen Körperzahlen $\varrho$ in der Form
\[\varrho = c_0 + c_1 \vartheta + \cdots + c_{n-1} \vartheta^{n-1}\]
mit rationalen $c$. Diese $c$ sind eindeutig aus den $n$ konjugierten Gleichungen
\[\varrho^{(i)} = c_0 + c_1 \vartheta^{(i)} + \cdots c_{n-1} \vartheta^{(i)\,n-1} \qquad (i = 1, 2, \ldots n)\]
bestimmbar, da die Determinante $\Delta(1, \vartheta, \vartheta^2, \ldots \vartheta^{n-1}) \neq 0$. Die Auflösung ergibt $\Delta \cdot c_k$ gleich einer Determinante, unter deren Elementen nur die $\varrho^{(i)}$ und die Potenzen der $\vartheta^{(i)}$ vorkommen. Jedenfalls ist diese Determinante eine ganze algebraische Zahl $\Alpha_k$, weil $\varrho$ und $\vartheta$ es sind. Aus
\[c_k = \frac{\Alpha_k}{\Delta} = \frac{\Alpha_k \Delta}{\Delta^2}\]
ergibt sich aber, daß $\Alpha_k \Delta = \Delta^2 c_k$ eine ganze rationale Zahl ist, denn diese Zahl ist ganz, weil $\Alpha_k$ und $\Delta$ es sind, und rational, weil $\Delta^2$ und $c_k$ es sind. Mithin ist $c_k$ eine rationale Zahl,
\[c_k = \frac{x_k}{D},\]
\Pg{82}wo $x_k$ ganz rational, und der Nenner $D = |\Delta^2|$ ist dabei von $\varrho$ unabhängig. Das System aller Zahlen
\[\alpha = x_0 \cdot \frac{1}{D} + x_1 \frac{\vartheta}{D} + x_2 \frac{\vartheta^2}{D} + \cdots + x_{n-1} \frac{\vartheta^{n-1}}{D},\]
wenn die $x_i$ alle ganzen rationalen Zahlen durchlaufen, enthält daher sämtliche ganzen Körperzahlen, überdies vielleicht auch nicht ganze Zahlen, und ist selbst jedenfalls eine (reine) unendliche Abelsche Gruppe (bei Komposition durch Addition) mit einer Basis von $n$ Elementen, nämlich $\frac{1}{D}, \frac{\vartheta}{D}, \ldots \frac{\vartheta^{n-1}}{D}$. Nach Satz \Go{\Here-th-t-34}{34} hat daher die darin enthaltene Untergruppe der ganzen Körperzahlen ebenfalls eine Basis. Diese Untergruppe ist von endlichem Index nach Satz \Go{\Here-th-t-40}{40}, denn $D \cdot \alpha$ (d. h. im Sinne der Gruppentheorie: die $D$\textsuperscript{te} Potenz jedes Elementes) ist offenbar eine ganze Zahl und gehört der Untergruppe an. Mithin besteht nach Satz \Go{\Here-th-t-35}{35} auch die Basis der ganzen Körperzahlen aus $n$ Elementen, etwa $\omega_1, \ldots \omega_n$. Zwei verschiedene Systeme von Basiselementen, etwa $\alpha_i$ und $\omega_i$, hängen nach Satz \Go{\Here-th-t-38}{38} durch eine Beziehung
\[\alpha_i = \sum\limits_{k=1}^{n} c_{ik} \omega_k \qquad (i = 1, 2 \ldots n)\]
mit ganzen rationalen $c_{ik}$, deren Determinante $\pm 1$ ist, zusammen. Mithin ist $\Delta^2(\omega_1, \ldots \omega_n)$ von der Auswahl der Basis unabhängig und nur durch den Körper selbst völlig bestimmt. Da die $\omega_i$ jedenfalls $1, \vartheta, \ldots \vartheta^{n-1}$ durch lineare Kombination darstellen, so bilden sie ein Fundamentalsystem, und mithin ist $\Delta^2 \neq 0$.

\emph{Definition. Die von der Auswahl der Basis $\omega_1, \ldots \omega_n$ unabhängige Zahl $\Delta^2(\omega_1, \ldots \omega_n)$ heißt die \textbf{Diskriminante des Körpers,} und werde mit $d$ bezeichnet. Sie ist eine von Null verschiedene ganze rationale Zahl.}

Man erkennt auch ohne Schwierigkeit, daß $|\Delta^2(\alpha_1, \ldots \alpha_n)|$ für ein Fundamentalsystem aus ganzen $\alpha_i$ stets $\geq |d|$ ist, und $= |d|$ dann und nur dann, wenn das Fundamentalsystem eine Körperbasis bildet, weshalb eine Körperbasis auch \emph{\Example{64}Minimalbasis} genannt wird.

Es liegt nahe, im Anschluß hieran den Begriff des Moduls einzuführen. \emph{Unter einem \textbf{Modul} (von ganzen Zahlen) im Körper $K$ soll ein System von ganzen Zahlen in $K$ verstanden werden, das mit $\alpha$ und $\beta$ stets auch $\alpha + \beta$, $\alpha - \beta$ enthält, und auch eine von $0$ verschiedene Zahl enthält.}

Die Zahlen eines Moduls bilden also bei Komposition durch Addition eine (reine) unendliche Abelsche Gruppe, die eine Unter\Pg{83}gruppe der Gruppe aller ganzen Körperzahlen ist, und daher nach Satz \Go{\Here-th-t-34}{34} auch eine Basis von $k$ Elementen besitzt, wo $0 < k \leq n$. Solche Moduln nennen wir $k$-gliedrige Moduln. Wir werden es nur mit $n$-gliedrigen Moduln zu tun haben. Solche sind offenbar dadurch gekennzeichnet, daß sie $n$ linear unabhängige Zahlen enthalten.

\setcounter{footnote}{0}\PaperStart{24}{§ 23. Faktorenzerlegung ganzer Zahlen in K(√-5). Größte gemeinsame Teiler, welche nicht dem Körper angehören}
\SecTitle{§~23.}{Faktorenzerlegung ganzer Zahlen in $K(\sqrt{-5})$. Größte gemeinsame Teiler, welche nicht dem Körper angehören.}

Wir richten unser Augenmerk jetzt auf die multiplikative Zerfällung der ganzen Zahlen eines Körpers. Eine ganze Zahl $\alpha$ heiße \emph{unzerlegbar in $K$}, wenn $\alpha$ nicht als Produkt von zwei ganzen Zahlen in $K$ dargestellt werden kann, von denen keine eine Einheit ist Die\Sic{21} Eigenschaft, unzerlegbar zu sein, kommt also einer Zahl nicht an sich, sondern erst in bezug auf einen bestimmten Körper zu. Jede rationale Primzahl ist unzerlegbar in $k(1)$, aber z. B. ist $3$ zerlegbar in $\sqrt{3} \cdot \sqrt{3}$ im Körper $K(\sqrt{3})$.

Gibt es nun auch in algebraischen Körpern von höherem als 1. Grade unzerlegbare Zahlen, und kann man als Produkte von solchen jede ganze Zahl des Körpers auf (im wesentlichen) eine einzige Art darstellen?

Wir werden an einigen Zahlbeispielen feststellen, daß die Eindeutigkeit der Zerlegung \emph{nicht} immer stattfindet, und versuchen, den Grund dafür aufzufinden.

Dazu betrachten wir den Zahlkörper $K(\sqrt{-5})$. Die erzeugende Zahl $\vartheta = \sqrt{-5}$ ist Wurzel von $x^2 + 5 = 0$ und genügt als nicht reelle Zahl sicher keiner Gleichung niedrigeren Grades in $k(1)$, ist also vom 2. Grade. Alle Zahlen aus $K(\sqrt{-5})$ haben also die Form
\[\alpha = r_1 + r_2 \sqrt{-5}\]
mit rationalen $r_1, r_2$. Die Konjugierte zu $\alpha$ soll mit $\alpha'$ bezeichnet werden. Es ist
\[\alpha' = r_1 - r_2 \sqrt{-5}, \quad \text{also} \quad (\alpha')' = \alpha.\]
Die ganzen Zahlen in $K(\sqrt{-5})$ sind die Zahlen $m + n\sqrt{-5}$ mit ganzen rationalen $m, n$. Damit $\alpha$ ganz ist, ist ja notwendig und hinreichend, daß $\alpha + \alpha'$ und $\alpha \cdot \alpha'$ ganze (rationale) Zahlen sind, d. h.
\[2r_1 \quad \text{und} \quad r_1^2 + 5r_2^2\]
müssen ganz sein.

\Pg{84}Hiernach dürfen $r_1$ und $r_2$ höchstens den Nenner $2$ haben. Wir setzen $r_1 = \frac{g_1}{2}$, $r_2 = \frac{g_2}{2}$. Es soll also sein
\[\frac{g_1^2 + 5g_2^2}{4} \quad \text{ganz, d. h.} \quad g_1^2 + 5g_2^2 \equiv 0 \pmod{4}.\]
Alle Quadratzahlen sind $\equiv 0$ oder $1 \pmod{4}$, daraus folgt, daß $g_1$ und $g_2$ grade, also $r_1, r_2$ selbst ganz sein müssen.

Im Körper $K(\sqrt{-5})$ gibt es keine anderen Einheiten als $\pm 1$. Denn für eine Einheit $\varepsilon = m + n\sqrt{-5}$ muß sein
\[\pm 1 = N(\varepsilon) = \varepsilon \cdot \varepsilon' = m^2 + 5n^2.\]
Ist $n \neq 0$, so ist die Größe $m^2 + 5n^2 \geq 5$, also muß $n = 0$, $m = \pm 1$ sein.

Folgende ganze Zahlen sind in $K(\sqrt{-5})$ unzerlegbar:
\[\begin{aligned} \alpha &= 1 + 2\sqrt{-5}, \\ \alpha' &= 1 - 2\sqrt{-5}, \\ \beta &= 3, \\ \varrho &= 7. \end{aligned}\]
Wäre $\beta = 3$ in $\gamma \cdot \delta$ zerfällbar und $\gamma, \delta$ keine Einheiten, so wäre
\[9 = N(3) = N(\gamma) \cdot N(\delta).\]
Eine Zerlegung von $9$ in ganze rationale positive Faktoren, von denen keiner $= 1$, ist aber nur in $3 \cdot 3$ möglich, es müßte also
\[N(\gamma) = N(\delta) = 3\]
und für $\gamma = x + y\sqrt{-5}$ mit ganzem, rationalem $x, y$, daher
\[x^2 + 5y^2 = 3, \quad x^2 \leq 3, \quad 5y^2 \leq 3\]
sein, was offenbar nicht möglich ist. Also ist $\beta = 3$ unzerlegbar, und ebenso zeigt sich $\varrho = 7$ unzerlegbar. Wäre endlich $\alpha$ in $\gamma \cdot \delta$ zerfällbar, $N(\gamma) \neq 1$ und $N(\delta) \neq 1$, so wäre
\[N(\gamma) \cdot N(\delta) = N(\alpha) = 21,\]
also entweder $N(\gamma) = 3$, $N(\delta) = 7$ oder umgekehrt. Eben zeigten wir aber, daß es kein ganzes $\gamma$ mit $N(\gamma) = 3$ geben kann. Also ist $\alpha$ und daher auch die Konjugierte $\alpha'$ unzerlegbar.

\emph{Die Zahl $21$ ist damit auf zwei wesentlich verschiedene Arten als Produkt von unzerlegbaren Zahlen in $K(\sqrt{-5})$ dargestellt:}
\[21 = \alpha \cdot \alpha' = 3 \cdot 7.\]
\Pg{85}Zum Verständnis dieser Tatsache, daß die unzerlegbare Zahl 3 zwar in dem Produkt $\alpha \cdot \alpha'$ aufgeht, aber in keinem Faktor $\alpha$ oder $\alpha'$, bemerken wir, daß die beiden in $K(\sqrt{-5})$ unzerlegbaren Zahlen $\alpha$ und 3 zwar keinen Faktor aus $K(\sqrt{-5})$ gemein haben (außer $\pm 1$), daß sie aber einen gemeinsamen Teiler (der keine Einheit) besitzen, welcher einem anderen Körper angehört. Denn die Quadrate
\[\begin{aligned} \alpha^2 &= -19 + 4\sqrt{-5} \\ \beta^2 &= 9 \end{aligned}\]
sind durch die ganze Zahl
\[\lambda = 2 + \sqrt{-5}\]
teilbar, welche keine Einheit ist:
\[\begin{aligned} \alpha^2 &= (2 + \sqrt{-5})(-2 + 3\sqrt{-5}) \\ \beta^2 &= (2 + \sqrt{-5})(2 - \sqrt{-5}). \end{aligned}\]
Also sind $\frac{\alpha^2}{\lambda}$, $\frac{\beta^2}{\lambda}$ ganz und daher nach Satz \Go{\Here-th-t-62}{62} auch die Quadratwurzeln
\[\frac{\alpha}{\sqrt{\lambda}}, \frac{\beta}{\sqrt{\lambda}}\]
ganz. Ebenso sind
\[\begin{aligned} \alpha'^2 &= (-2 + \sqrt{-5})(2 + 3\sqrt{-5}) \\ \varrho^2 &= 7^2 = (2 + 3\sqrt{-5})(2 - 3\sqrt{-5}) \end{aligned}\]
durch
\[\varkappa = 2 + 3\sqrt{-5}\]
teilbar, also
\[\frac{\alpha'}{\sqrt{\varkappa}}, \frac{\varrho}{\sqrt{\varkappa}}\]
ganz. Hier hat weiter die (nicht dem Körper $K(\sqrt{-5})$ angehörige) Zahl $\sqrt{\lambda}$ genau die Eigenschaften eines größten gemeinsamen Teilers von $\alpha$ und $\beta$: Jede ganze Zahl $\omega$ --- aus $K(\sqrt{-5})$ oder nicht --- welche in $\alpha$ und $\beta$ aufgeht, geht auch in $\sqrt{\lambda}$ auf, und jede ganze Zahl, die in $\sqrt{\lambda}$ aufgeht, ist auch Teiler von $\alpha$ und $\beta$. Letzteres ist selbstverständlich, eine unmittelbare Folge der Definition der Teilbarkeit; um die erste Behauptung zu beweisen, ziehen wir die Tatsache heran, daß die Zahl $\sqrt{\lambda}$ in der Form
\FA{0-38}\[\Alpha \cdot \alpha + \Beta \cdot \beta = \sqrt{\lambda} \tag{38}\]
mit ganzen (natürlich nicht zu $K(\sqrt{-5})$ gehörigen) $\Alpha$, $\Beta$ darstellbar ist, z. B. \Pg{86}
\[\Alpha = -\frac{2\alpha}{\sqrt{\lambda}}, \quad \Beta = -\frac{(4 - \sqrt{-5})\beta}{\sqrt{\lambda}}.\]
Wenn also $\omega/\alpha$ und $\omega/\beta$, dann folgt in der Tat aus \FR{0-38}{(38)} $\omega/\sqrt{\lambda}$.

Die doppelte Zerfällung
\[\alpha \cdot \alpha' = \beta \cdot \varrho\]
in unzerlegbare Faktoren aus $K(\sqrt{-5})$ kommt so zustande, daß
\[\begin{aligned} \alpha &= \sqrt{\lambda} \cdot \sqrt{-\varkappa'}, & \beta &= \sqrt{\lambda} \cdot \sqrt{\lambda'}, \\ \alpha' &= \sqrt{\lambda'} \cdot \sqrt{-\varkappa}, & \varrho &= \sqrt{\varkappa} \cdot \sqrt{\varkappa'}. \end{aligned}\]
und in dem Produkt
\[21 = \sqrt{\lambda} \cdot \sqrt{\lambda'} \cdot \sqrt{-\varkappa} \cdot \sqrt{-\varkappa'},\]
die vier nicht dem Körper angehörigen Faktoren auf mehrere Arten so zusammengefaßt werden können, daß sie Zahlen in $K$ ergeben, obwohl je zwei der Faktoren keinen gemeinsamen Teiler besitzen.

Die beiden wichtigsten Resultate formulieren wir so:

I. Es kann vorkommen, daß zwei in $K(\sqrt{-5})$ unzerlegbare Zahlen, welche sich nicht nur um Einheitsfaktoren unterscheiden, einen gemeinsamen Teiler besitzen, der alsdann nicht dem Körper angehört.

II. Die Gesamtheit der ganzen Zahlen aus $K(\sqrt{-5})$, welche durch eine unzerlegbare Zahl $\alpha$ aus $K$ teilbar sind, braucht nicht übereinzustimmen mit der Gesamtheit der ganzen Zahlen aus $K(\sqrt{-5})$, welche durch einen (nicht zu $K$ gehörigen) Teiler von $\alpha$ teilbar ist, der keine Einheit ist.

Z. B. ist $\alpha$ unzerlegbar, $\sqrt{\lambda}$ ist ein Teiler von $\alpha$, die Zahl $\beta = 3$ ist durch $\sqrt{\lambda}$, aber nicht durch $\alpha$ teilbar, obwohl sie dem Körper $K(\sqrt{-5})$ angehört.

Im Körper $k(1)$ kann beides nicht vorkommen. Denn zwei unzerlegbare Zahlen, die sich nicht nur um einen Einheitsfaktor unterscheiden, sind hier immer zwei wesentlich verschiedene, also teilerfremde Primzahlen, etwa $p$, $q$, aus denen sich immer die 1 kombinieren läßt:
\[1 = px + qy\]
mit ganzen rationalen $x$, $y$. Hieraus folgt, daß alle gemeinsamen Teiler von $p$ und $q$ in der 1 aufgehen müssen, also Einheiten sind.

Ist weiter $p$ wieder Primzahl und $\varphi$ eine beliebige ganze in $p$ aufgehende (eventl. nicht rationale) Zahl, aber keine Einheit, so ist die Gesamtheit aller durch $\varphi$ teilbaren ganzen rationalen Zahlen ein \Pg{87}Modul, daher nach Satz \Go{\Here-th-t-2}{2} identisch mit allen Vielfachen einer ganzen rationalen Zahl $n$. $p$ muß in $n$ aufgehen, weil sonst aus $n$ und $p$ die 1 kombiniert werden könnte und $\varphi$ dann in 1 aufginge. Also ist $n = \pm p$, d. h. \emph{jede rationale durch $\varphi$ teilbare Zahl ist durch $p$ teilbar, sofern $\varphi$ keine Einheit und ein Teiler von $p$, $p$ eine Primzahl.}

Wir sind also zu der Einsicht gekommen, daß in höheren algebraischen Körpern die unzerlegbaren Zahlen nicht die letzten Bausteine sind, aus denen sich alle Körperzahlen zusammensetzen lassen, daß sie die eben ausgesprochene Eigenschaft der Primzahlen nicht besitzen.

Es handelt sich nun darum, den Bereich der Zahlen so zu erweitern, daß man auch die Zahlen mit in Betracht zieht, welche wie oben $\sqrt{\lambda}$, $\sqrt{\varkappa}$ als gr. gem. Teiler von Körperzahlen auftreten, ohne selbst dem Körper anzugehören. Und zwar brauchen wir hier nicht genau die Individuen $\sqrt{\lambda}$, $\sqrt{\varkappa}$ selbst zu berücksichtigen, denn für die Untersuchung innerhalb $K$ brauchen wir zwei algebraische Zahlen nicht auseinanderzuhalten, welche die Eigenschaft haben, daß jede durch die eine teilbare Zahl aus $K$ allemal auch durch die andere teilbar ist.

Mithin werden wir einfach eine nicht dem Körper $K$ angehörige Zahl $\Alpha$ dadurch zu charakterisieren suchen, daß wir die Gesamtheit aller durch $\Alpha$ teilbaren Körperzahlen angeben.

Ein solches System von ganzen Zahlen hat die Eigenschaft: Wenn $\alpha$, $\beta$ dazu gehören, dann gehört auch $\lambda\alpha + \mu\beta$ dazu, wenn $\lambda$, $\mu$ beliebige ganze Körperzahlen sind. Ein in unserer Darstellung sehr viel späteres Ergebnis unserer Theorie ist nun, daß auch das Umgekehrte gilt: Wenn eine Menge von ganzen Zahlen aus $K$ jene Eigenschaft hat, so gibt es eine --- vielleicht nicht dem Körper $K$ angehörige --- ganze algebraische Zahl $\Alpha$ derart, daß die Menge aus allen durch $\Alpha$ teilbaren Körperzahlen besteht. Eine solche Menge ist also als Bild einer ganzen Zahl aufzufassen und wird nach Dedekind ein \emph{Ideal} genannt. \emph{Kummer,} welcher vorher diese Verhältnisse im Falle der \Example{62}\Example{63}Kreisteilungskörper als erster untersucht hatte, und als der Schöpfer der Idealtheorie anzusehen ist, nannte solche Zahlen $\Alpha$, die als gr. gem. Teiler von Körperzahlen auftreten, ohne dem Körper anzugehören, \emph{\Example{50}ideale Zahlen des Körpers.}

Bei der im folgenden auseinandergesetzten Theorie der Ideale haben wir uns, wie nach dieser Vorwegnahme der Resultate einleuchten wird, immer vor Augen zu halten, daß die Ideale nur dazu dienen, eine gewisse dem Körper nicht angehörende Zahl durch \Pg{88}Operationen innerhalb des Körpers zu charakterisieren. In dem durch die Ideale erweiterten Bereich wird sich dann der Begriff der Primzahl und die Tatsache der eindeutigen Zerlegbarkeit in Primelemente genau wie in der rationalen Zahlentheorie wiederfinden.

\setcounter{footnote}{0}\PaperStart{25}{§ 24. Definition und Grundeigenschaften der Ideale}
\SecTitle{§~24.}{Definition und Grundeigenschaften der Ideale.}

\emph{Definition: Ein System $S$ von ganzen Zahlen des Körpers $K$ heißt ein \textbf{Ideal in $\mathbf{K}$} (kürzer: ein Ideal), wenn mit $\alpha$ und $\beta$ auch jede Kombination $\lambda\alpha + \mu\beta$ bei beliebigen ganzen Koeffizienten $\lambda$, $\mu$ aus $K$ zu $S$ gehört.}\footnote{Von \Go{\Here-32}{§ 31} ab wird eine etwas allgemeinere Definition des Ideals benutzt, bei der auch nicht ganze Zahlen berücksichtigt werden.}

Die Idealeigenschaft kommt also einem System $S$ nicht absolut, sondern erst im Hinblick auf einen bestimmten Körper $K$ zu. Ideale sollen fortan durch deutsche Buchstaben $\mathfrak{a}, \mathfrak{b}, \mathfrak{c} \ldots$ bezeichnet werden. Das Ideal, welches aus der einzigen Zahl 0 besteht, mag durch $(0)$ bezeichnet sein, es nimmt in mehreren Hinsichten eine Ausnahmestellung ein. Zwei Ideale $\mathfrak{a}$, $\mathfrak{b}$ heißen gleich ($\mathfrak{a} = \mathfrak{b}$), wenn sie genau dieselben Zahlen enthalten. Beispiele für Ideale sind:

I. Die Zahlmenge $S$, welche durch eine bestimmte lineare Form $\xi_1\alpha_1 + \cdots + \xi_r\alpha_r$ mit ganzen $\alpha_1, \ldots \alpha_r$ aus $K$ dargestellt wird, wenn $\xi_1, \ldots \xi_r$ sämtliche ganzen Zahlen aus $K$ durchlaufen. Diese Zahlmenge heiße der \emph{Wertevorrat} der Form. \emph{Dieses Ideal bezeichnen wir durch} $(\alpha_1, \ldots \alpha_r)$.

II. Die Menge der ganzen Zahlen aus $K$, welche durch eine bestimmte ganze Zahl $\Alpha$ teilbar sind, gleichgültig, ob $\Alpha$ dem Körper angehört oder nicht.

Daß jedes Ideal sowohl unter I als auch unter II fällt, wird, wie schon erwähnt, ein Endergebnis unserer Theorie sein (\Go{\Here-34}{§ 33}). Vorläufig zeigen wir:

\AtKey{\Here-th-t-65}\emph{Satz 65. Jedes Ideal $\mathfrak{a}$ läßt sich in der Form $(\alpha_1, \ldots \alpha_r)$ schreiben bei geeignet gewählten ganzen $\alpha$ aus $K$. Überdies kann man sogar $r \leq n$ nehmen.}

Die Zahlen eines Ideals $\mathfrak{a}$, das nicht $(0)$ ist (der Fall $\mathfrak{a} = (0)$ ist trivial), bilden offenbar bei Komposition durch Addition wieder eine unendliche Abelsche Gruppe, welche eine Untergruppe der Gruppe aller ganzen Zahlen aus $K$ ist. Mithin besitzt das Ideal $\mathfrak{a}$ nach Satz \Go{\Here-th-t-34}{34} eine Basis, deren Elementzahl $\leq n$ ist, andererseits nach Satz \Go{\Here-th-t-37}{37} gleich der Anzahl der unabhängigen Zahlen in $\mathfrak{a}$, also $= n$ \Pg{89}ist, da ja, wenn $\alpha \neq 0$ zu $\mathfrak{a}$ gehört, auch die $n$ unabhängigen Zahlen $\alpha, \vartheta\alpha, \vartheta^2\alpha, \ldots \vartheta^{n-1}\alpha$ zu $\mathfrak{a}$ gehören müssen. Es gibt also in jedem Ideal $\mathfrak{a} \neq (0)$ genau $n$ Zahlen $\alpha_1, \ldots \alpha_n$, so daß
\[\alpha = x_1\alpha_1 + \cdots + x_n\alpha_n\]
sämtliche Zahlen des Ideals genau einmal darstellt, wenn $x_1, \ldots x_n$ alle ganzen rationalen Zahlen durchlaufen. Ein solches System $\alpha_1, \ldots \alpha_n$ heißt eine \textbf{Basis des Ideals.} Vermöge der Definition bilden dann die Zahlen aus $\mathfrak{a}$ gleichzeitig den Wertevorrat der Form
\[\xi_1\alpha_1 + \cdots + \xi_n\alpha_n, \quad \text{also} \quad \mathfrak{a} = (\alpha_1, \ldots \alpha_n).\]
Es ist $(\alpha_1, \ldots \alpha_r) = (\beta_1, \ldots \beta_s)$ dann und nur dann, wenn jedes $\alpha$ linear durch die $\beta$ und jedes $\beta$ linear durch die $\alpha$ mit ganzen Koeffizienten aus $K$ dargestellt werden kann. Insbesondere ist also
\FA{0-39}\[\mathfrak{a} = (\alpha_1, \ldots \alpha_r) = (\alpha_1, \ldots \alpha_r, \omega) = (\alpha_1 - \lambda\omega, \alpha_2, \ldots \alpha_r, \omega), \tag{39}\]
wenn $\omega$ eine beliebige Zahl aus $\mathfrak{a}$, $\lambda$ eine ganze Zahl aus $K$ ist.

\emph{Ein Ideal $\mathfrak{a}$ heißt ein \textbf{Hauptideal,} wenn es eine ganze Zahl $\alpha$ gibt, so daß $\mathfrak{a} = (\alpha)$. Es ist $(\alpha) = (\beta)$ dann und nur dann, wenn $\alpha$ und $\beta$ assoziiert sind, sich also nur um einen Einheitsfaktor unterscheiden.}

Im Körper $k(1)$ ist jedes Ideal, da es ein Modul ist, wenn es $\neq (0)$, nach Satz \Go{\Here-th-t-2}{2} ein Hauptideal. Dagegen ist im Körper $K(\sqrt{-5})$ auf Grund des \Go{\Here-24}{vorigen Paragraphen} das Ideal $(1 + 2\sqrt{-5}, 3)$ kein Hauptideal. Es besteht aus sämtlichen durch $\sqrt{\lambda}$ teilbaren Zahlen aus $K$.

Wenn
\[(\alpha_1, \ldots \alpha_r) = (\Alpha_1, \ldots \Alpha_s) \quad \text{und} \quad (\beta_1, \ldots \beta_p) = (\Beta_1, \ldots \Beta_q),\]
so ist
\[(\alpha_1\beta_1, \ldots \alpha_i\beta_k, \ldots \alpha_r\beta_p) = (\Alpha_1\Beta_1, \ldots \Alpha_l\Beta_m, \ldots \Alpha_s\Beta_q).\]

Denn
\[\begin{gathered} \alpha_i = \sum\limits_{l} \lambda_{il}\Alpha_l, \quad \beta_k = \sum\limits_{m} \mu_{km}\Beta_m, \\ \alpha_i\beta_k = \sum\limits_{l, m} \lambda_{il}\mu_{km}\Alpha_l\Beta_m \end{gathered}\]
mit ganzen $\lambda$, $\mu$ und ebenso ist umgekehrt jedes $\Alpha_l\Beta_m$ eine Kombination der $\alpha_i\beta_k$.

\emph{Unter dem \textbf{Produkte $\mathfrak{ab}$} zweier Ideale $\mathfrak{a} = (\alpha_1, \ldots \alpha_r)$ und $\mathfrak{b} = (\beta_1, \ldots \beta_p)$ verstehen wir das hiernach eindeutig durch $\mathfrak{a}$, $\mathfrak{b}$ definierte Ideal}
\[\mathfrak{ab} = (\alpha_1\beta_1, \ldots \alpha_i\beta_k, \ldots \alpha_r\beta_p).\]
\Pg{90}Aus dieser Definition folgt unmittelbar: Die Multiplikation der Ideale ist kommutativ und assoziativ:
\[\mathfrak{ab} = \mathfrak{ba}, \quad \mathfrak{a}(\mathfrak{bc}) = (\mathfrak{ab})\mathfrak{c}.\]

Wir setzen $\mathfrak{a} = \mathfrak{a}^1$ und für jedes positive ganze rationale $m$: $\mathfrak{a}^{m+1} = \mathfrak{a}^m \cdot \mathfrak{a}$, so daß wie bei gewöhnlichen Potenzen $\mathfrak{a}^{p+q} = \mathfrak{a}^p \cdot \mathfrak{a}^q$.

Wir nennen ein Ideal $\mathfrak{a}$ \textbf{teilbar} durch ein Ideal $\mathfrak{c}$ oder $\mathfrak{c}$ einen Teiler von $\mathfrak{a}$, wenn $\mathfrak{c} \neq (0)$ und es ein Ideal $\mathfrak{b}$ gibt, so daß $\mathfrak{a} = \mathfrak{bc}$. In Zeichen $\mathfrak{c}/\mathfrak{a}$.

Der Zusammenhang zwischen der Teilbarkeit von Zahlen und von Idealen wird durch folgende Tatsache hergestellt: \emph{Das Hauptideal $(\alpha)$ ist durch das Hauptideal $(\gamma) \neq (0)$ dann und nur dann teilbar, wenn die Zahl $\alpha$ durch die Zahl $\gamma$ teilbar ist.}

Denn aus $(\alpha) = (\gamma)(\beta_1, \ldots \beta_r) = (\gamma\beta_1, \ldots \gamma\beta_r)$ folgt $\alpha = \sum\limits_{i} \lambda_i\gamma\beta_i = \gamma\sum\limits_{i} \lambda_i\beta_i$ mit ganzen $\lambda_i$, also $\gamma/\alpha$. Ist umgekehrt $\gamma/\alpha$, also mit ganzem $\beta$: $\alpha = \gamma\beta$, so ist auch $(\alpha) = (\gamma) \cdot (\beta)$, und $(\gamma)/(\alpha)$.

Das Einheitsideal $(1)$ besteht aus allen ganzen Körperzahlen; wenn in einem Ideal die Zahl $1$ vorkommt, so enthält es alle ganzen Zahlen, ist also $= (1)$. Es ist für jedes Ideal $\mathfrak{a} \neq (0)$
\[\mathfrak{a} = \mathfrak{a} \cdot (1), \; \mathfrak{a}/\mathfrak{a}, \; (1)/\mathfrak{a}, \; \mathfrak{a}/(0).\]
Jedes Ideal $\mathfrak{a}$ hat die „trivialen“ Teiler $\mathfrak{a}$ und $(1)$.

\emph{Definition: Ein Ideal $\mathfrak{p}$ heiße \textbf{\Example{77}Primideal,} wenn es von $(1)$ verschieden ist und außer $\mathfrak{p}$ und $(1)$ keine anderen Teiler besitzt.}

Ob es Primideale gibt, bleibt vorläufig dahingestellt.

Für die Begründung der Idealtheorie und das Rechnen mit Idealen ist nun die Tatsache von grundlegender Bedeutung, daß die Teilbarkeit der Ideale auf die Teilbarkeit der Zahlen zurückgeführt werden kann, nicht nur umgekehrt, und zwar vermöge folgenden Satzes:

\AtKey{\Here-th-t-66}\emph{Satz 66. Zu jedem Ideal $\mathfrak{a}$ gibt es ein von $(0)$ verschiedenes Ideal $\mathfrak{b}$, so daß $\mathfrak{ab}$ ein Hauptideal ist.}

In dem Beweise dieses Satzes unterscheiden sich die verschiedenen Begründungsarten der Idealtheorie. Wir werden hier eine Methode von Hurwitz benutzen, die neuerdings durch Steinitz sehr vereinfacht worden ist. Sie beruht auf einer Verallgemeinerung des Gaußschen Satzes auf Polynome mit ganzen algebraischen Koeffizienten:

\AtKey{\Here-th-t-67}\emph{Satz 67. Es seien}
\[A(x) = \alpha_p x^p + \alpha_{p-1} x^{p-1} + \cdots + \alpha_0, \; B(x) = \beta_r x^r + \beta_{r-1} x^{r-1} + \cdots + \beta_0\]
\Pg{91}\emph{Polynome mit ganzen Koeffizienten, $\alpha_p$, $\beta_r \neq 0$. Wenn dann eine ganze Zahl $\delta$ in allen Koeffizienten $\gamma$ von}
\[C(x) = A(x) \cdot B(x) = \gamma_s x^s + \gamma_{s-1} x^{s-1} + \cdots + \gamma_0\]
\emph{aufgeht, so geht sie auch in allen Produkten $\alpha_i\beta_k$ auf.}

Um diese Behauptung zu beweisen, brauchen wir folgende beiden Hilfssätze:

\emph{Hilfssatz} a). Ist
\[f(x) = \delta_m x^m + \delta_{m-1} x^{m-1} + \cdots + \delta_1 x + \delta_0 \qquad (\delta_m \neq 0)\]
ein Polynom mit ganzen Koeffizienten und $\varrho$ eine Wurzel, so hat auch $\frac{f(x)}{x - \varrho}$ ganze Koeffizienten.

Zunächst ist $\delta_m\varrho$ jedenfalls eine ganze Zahl, wie man nach Satz \Go{\Here-th-t-62}{62} ähnlich wie beim Beweise von Satz \Go{\Here-th-t-63}{63} sofort erkennt.

Der Hilfssatz ist ferner richtig für $m = 1$, wo $\varrho = -\frac{\delta_0}{\delta_1}$, $\frac{f(x)}{x - \varrho} = \delta_1$ ist.

Er sei bereits bewiesen für alle Polynome vom Grade $\leq m - 1$; da
\[\varphi(x) = f(x) - \delta_m x^{m-1}(x - \varrho)\]
offenbar ein ganzzahliges Polynom vom Grade $\leq m - 1$ mit der Wurzel $\varrho$ ist, so ist also
\[\frac{\varphi(x)}{x - \varrho} = \frac{f(x)}{x - \varrho} - \delta_m x^{m-1}\]
ganzzahlig, daher auch $\frac{f(x)}{x - \varrho}$, womit durch vollständige Induktion der Hilfssatz a) folgt.

\emph{Hilfssatz} b). Ist in den obigen Bezeichnungen
\[f(x) = \delta_m(x - \varrho_1)(x - \varrho_2) \cdots (x - \varrho_m),\]
so ist auch $\delta_m\varrho_1 \cdot \varrho_2 \ldots \varrho_k$ für jedes $k$ mit $1 \leq k \leq m$ ganz.

Denn durch mehrmalige Anwendung von Hilfssatz a) ergibt sich
\[\frac{f(x)}{(x - \varrho_{k+1})(x - \varrho_{k+2}) \ldots (x - \varrho_m)} = \delta_m(x - \varrho_1) \ldots (x - \varrho_k)\]
als ein ganzzahliges Polynom, dessen konstantes Glied $\pm \delta_m\varrho_1 \ldots \varrho_k$ ist.

Nunmehr gelangen wir zum Beweise unseres Satzes \Go{\Here-th-t-67}{67} folgendermaßen: Sei die Zerlegung in Linearfaktoren
\[\begin{aligned} A(x) &= \alpha_p(x - \varrho_1)(x - \varrho_2) \ldots (x - \varrho_p), \\ B(x) &= \beta_r(x - \sigma_1)(x - \sigma_2) \ldots (x - \sigma_r). \end{aligned}\]
\Pg{92}Nach Voraussetzung hat
\[\frac{C(x)}{\delta} = \frac{\alpha_p\beta_r}{\delta}(x - \varrho_1) \ldots (x - \sigma_r)\]
ganze Koeffizienten, also ist nach Hilfssatz b) jedes Produkt
\FA{0-40}\[\frac{\alpha_p\beta_r}{\delta} \cdot \varrho_{n_1}\varrho_{n_2} \ldots \varrho_{n_i} \cdot \sigma_{m_1} \ldots \sigma_{m_k} \tag{40}\]
ganz, wo $n_1, \ldots n_i$ und ebenso $m_1, \ldots m_k$ irgendwelche verschiedenen Indizes ($i \leq p$, $k \leq r$) sind. Da aber $\frac{\alpha_i}{\alpha_p}$ und $\frac{\beta_k}{\beta_r}$ elementarsymmetrische Funktionen der $\varrho$ und $\sigma$ sind, so ist $\frac{\alpha_i\beta_k}{\delta}$ eine Summe von Gliedern der Form \FR{0-40}{(40)} und mithin eine ganze Zahl, was zu beweisen war.

Jetzt endlich sind wir in der Lage, Satz \Go{\Here-th-t-66}{66} über Ideale zu beweisen. Es sei $\mathfrak{a} = (\alpha_1, \ldots \alpha_r)$. Wir bilden das ganzzahlige Polynom
\[g(x) = \alpha_1 x + \alpha_2 x^2 + \cdots + \alpha_r x^r\]
und die konjugierten Polynome
\[g^{(i)}(x) = \alpha_1^{(i)} x + \alpha_2^{(i)} x^2 + \cdots + \alpha_r^{(i)} x^r, \qquad (i = 1, 2 \ldots n)\]
unter denen etwa für $i = 1$ das ursprüngliche Polynom $g(x)$ vorkomme. Das Produkt
\[F(x) = \prod\limits_{i=1}^{n} g^{(i)}(x) = \sum\limits_{p} c_p x^p\]
ist als symmetrischer Ausdruck in den Konjugierten ein Polynom mit ganzen rationalen Zahlkoeffizienten $c_p$, $F(x)$ ist durch $g(x)$ teilbar, und der Quotient
\[h(x) = \frac{F(x)}{g(x)} = \prod\limits_{i=2}^{n} g^{(i)}(x)\]
ist also ein Polynom mit Koeffizienten aus $K$, welche überdies ganze Zahlen sind, also etwa
\[h(x) = \beta_1 x + \beta_2 x^2 + \cdots + \beta_m x^m\]
mit ganzen $\beta$ in $K$. Bezeichnen wir mit $N$ den gr. gem. Teiler der ganzen rationalen Zahlen $c_p$, so daß also $\frac{F(x)}{N}$ ein primitives Polynom ist, und setzen
\[\mathfrak{b} = (\beta_1, \ldots \beta_m),\]
so behaupten wir die Richtigkeit der Gleichung
\[\mathfrak{ab} = (N).\]
\Pg{93}Nun ist $\mathfrak{a}\mathfrak{b} = (\ldots \alpha_i\beta_k \ldots)$. Nach Satz \Go{\Here-th-t-67}{67} geht $N$ in allen $\alpha_i\beta_k$ auf, da es in jedem Koeffizienten von $g(x) \cdot h(x)$ aufgeht. Also ist in
\[\alpha_i\beta_k = \lambda_{ik}N\]
$\lambda_{ik}$ eine ganze Zahl, und daher gehören alle $\alpha_i\beta_k$ und mithin alle Zahlen von $\mathfrak{a}\mathfrak{b}$ zu $(N)$. Zweitens aber ist $N$ gr. gem. Teiler aller Koeffizienten $c_p$ von $h(x) \cdot g(x)$, und es gibt also ganze rationale $x_p$, so daß
\[N = c_1x_1 + c_2x_2 + \cdots\]
Jedes $c$ ist eine Summe von Produkten $\alpha_i\beta_k$, mithin ist $N$ in der Form
\[N = \sum\limits_{i,k} \mu_{ik}\alpha_i\beta_k\]
mit ganzen (sogar rationalen) $\mu_{ik}$ darstellbar, also gehört $N$ und alle Zahlen von $(N)$ zu $\mathfrak{a}\mathfrak{b}$, d. h. $(N) = \mathfrak{a}\mathfrak{b}$.

Auf Grund des letzten Satzes erkennt man jetzt die Eindeutigkeit der Division der Ideale:

\AtKey{\Here-th-t-68}\emph{Satz 68. Ist $\mathfrak{a}\mathfrak{b} = \mathfrak{a}\mathfrak{c}$, so ist $\mathfrak{b} = \mathfrak{c}$, wenn $\mathfrak{a} \neq 0$.}

Denn man bestimme ein Ideal $\mathfrak{m}$, so daß $\mathfrak{a}\mathfrak{m} = (\delta)\Sic{22}$ ein Hauptideal ist; dann gilt
\[\mathfrak{a}\mathfrak{m}\mathfrak{b} = \mathfrak{a}\mathfrak{m}\mathfrak{c}, \qquad (\alpha)\mathfrak{b} = (\alpha)\mathfrak{c}.\]
Letztere Gleichung sagt aus, daß $\alpha \times$ jeder Zahl aus $\mathfrak{b}$ von der Form $\alpha \times$ Zahl aus $\mathfrak{c}$ ist, d. h. jede Zahl von $\mathfrak{b}$ gehört zu $\mathfrak{c}$, und ebenso ist das Umgekehrte richtig, also $\mathfrak{b} = \mathfrak{c}$.

Und nun gewinnen wir eine neue Definition der Teilbarkeit:

\AtKey{\Here-th-t-69}\emph{Satz 69. Ein Ideal $\mathfrak{c} = (\gamma_1, \ldots \gamma_r)$ ist dann und nur dann Teiler von $\mathfrak{a} = (\alpha_1, \ldots \alpha_m)$, wenn jede Zahl von $\mathfrak{a}$ zu $\mathfrak{c}$ gehört.}

Wenn $\mathfrak{c}/\mathfrak{a}$, so gibt es ein $\mathfrak{b} = (\beta_1, \ldots \beta_p)$, wofür $\mathfrak{b} \neq (0)$ und
\[(\alpha_1, \ldots \alpha_m) = (\beta_1, \ldots \beta_p) \cdot (\gamma_1, \ldots \gamma_r) = (\ldots \beta_i\gamma_k \ldots),\]
also ist jede Zahl $\alpha$ von $\mathfrak{a}$ in der Form
\[\alpha = \sum\limits_{i,k} \lambda_{ik}\beta_i\gamma_k = \sum\limits_{k=1}^{r} \gamma_k \left( \sum\limits_{i=1}^{p} \lambda_{ik}\beta_i \right)\]
mit ganzen $\lambda_{ik}$ darstellbar, gehört also zu $\mathfrak{c}$.

Wenn umgekehrt jede Zahl aus $\mathfrak{a}$ auch Zahl aus $\mathfrak{c}$ ist, also zu allen ganzen $\lambda_{ik}$ ganze $\mu_{pk}$ existieren, für welche
\[\sum\limits_{i} \lambda_{ik}\alpha_i = \sum\limits_{p} \mu_{pk}\gamma_p,\]
so ist auch für jedes $\mathfrak{d} = (\delta_1, \ldots \delta_s)$
\[\sum\limits_{k} \sum\limits_{i} \lambda_{ik}\alpha_i\delta_k = \sum\limits_{k} \sum\limits_{p} \mu_{pk}\gamma_p\delta_k,\]
\Pg{94}d. h. auch jede Zahl von $\mathfrak{a}\mathfrak{d}$ gehört zu $\mathfrak{c}\mathfrak{d}$. Nun wähle man $\mathfrak{d}$ so, daß $\mathfrak{c}\mathfrak{d} = (\delta)$ ein Hauptideal $(\delta \neq 0)$. Ist $\mathfrak{a}\mathfrak{d} = (\varrho_1, \varrho_2, \ldots)$, so ist jedes $\varrho_i$ eine Zahl aus $(\delta)$, also von der Form $\lambda_i\delta$ mit ganzem $\lambda$ und daher
\[\begin{aligned} (\varrho_1, \varrho_2, \ldots) &= (\delta)(\lambda_1, \lambda_2, \ldots), \\ \mathfrak{a}\mathfrak{d} &= \mathfrak{c}\mathfrak{d} \cdot (\lambda_1, \lambda_2, \ldots), \\ \mathfrak{a} &= \mathfrak{c} \cdot (\lambda_1, \lambda_2, \ldots), \quad \text{d. h. } \mathfrak{c}/\mathfrak{a}. \end{aligned}\]

Als unmittelbare Folgerungen dieses Satzes heben wir hervor:

Sei $\mathfrak{a}$ ein Ideal, das nicht $= (0)$ ist.

Die ganze Zahl $\alpha$ kommt dann und nur dann in $\mathfrak{a}$ vor, wenn $\mathfrak{a}/(\alpha)$. Wenn $\mathfrak{a}/(\alpha)$ und $\mathfrak{a}/(\beta)$, dann auch $\mathfrak{a}/(\lambda\alpha + \mu\beta)$ für alle ganzen $\lambda, \mu$.

Aus $\mathfrak{a}\mathfrak{b} = (1)$ folgt $\mathfrak{a} = (1)$ und $\mathfrak{b} = (1)$.

Wenn von zwei Idealen jedes ein Teiler des andern ist, so sind sie einander gleich.

\setcounter{footnote}{0}\PaperStart{26}{§ 25. Fundamentalsatz der Idealtheorie}
\SecTitle{§~25.}{\Example{23}Fundamentalsatz der Idealtheorie.}

\AtKey{\Here-th-t-70}\emph{Satz 70. Zu zwei Idealen $\mathfrak{a} = (\alpha_1, \ldots \alpha_r)$, $\mathfrak{b} = (\beta_1, \ldots \beta_s)$,} die \emph{nicht beide $= (0)$ sind, gibt es einen eindeutig bestimmten größten gemeinsamen Teiler $\mathfrak{d} = (\mathfrak{a}, \mathfrak{b})$, der folgende Eigenschaften hat: $\mathfrak{d}$ ist Teiler von $\mathfrak{a}$ und von $\mathfrak{b}$. Und wenn $\mathfrak{d}_1/\mathfrak{a}$ und $\mathfrak{d}_1/\mathfrak{b}$, dann ist $\mathfrak{d}_1$ ein Teiler von $\mathfrak{d}$. Und zwar ist $\mathfrak{d} = (\alpha_1, \ldots \alpha_r, \beta_1, \ldots \beta_s)$.}

Wir zeigen, daß $\mathfrak{d} = (\alpha_1, \ldots \alpha_r, \beta_1, \ldots \beta_s)$ die behaupteten Teilbarkeitseigenschaften hat. Weil offenbar jede Summe „Zahl aus $\mathfrak{a}$ $+$ Zahl aus $\mathfrak{b}$“ zu $\mathfrak{d}$ gehört, so gehören sämtliche Zahlen von $\mathfrak{a}$ und von $\mathfrak{b}$ zu $\mathfrak{d}$, mithin ist nach Satz \Go{\Here-th-t-69}{69} $\mathfrak{d}/\mathfrak{b}$.

Ist ferner $\mathfrak{d}_1/\mathfrak{a}$ und $\mathfrak{d}_1/\mathfrak{b}$, so gehören alle Zahlen von $\mathfrak{a}$ und von $\mathfrak{b}$ und folglich auch jede Summe „Zahl aus $\mathfrak{a}$ $+$ Zahl aus $\mathfrak{b}$“ zu $\mathfrak{d}_1$, d. h. jede Zahl aus $\mathfrak{d}$ gehört zu $\mathfrak{d}_1$, d. h. wiederum $\mathfrak{d}_1/\mathfrak{d}$.

Hat ein Ideal $\mathfrak{d}_2$ ebenfalls diese Eigenschaften, so ist $\mathfrak{d}_2/\mathfrak{d}$ und $\mathfrak{d}/\mathfrak{d}_2$, also $\mathfrak{d} = \mathfrak{d}_2$. Mithin ist $\mathfrak{d}$ durch diese Eigenschaften eindeutig bestimmt.

Wir sehen, daß darnach ein \emph{Ideal $\mathfrak{a} = (\alpha_1, \ldots \alpha_r)$ als gr. gem. Teiler der Hauptideale $(\alpha_1), (\alpha_2), \ldots (\alpha_r)$ aufgefaßt werden kann.}

Aus dem Ausdruck für $\mathfrak{d}$ folgt sofort
\FA{0-41}\[\mathfrak{c} \cdot (\mathfrak{a}, \mathfrak{b}) = (\mathfrak{c}\mathfrak{a}, \mathfrak{c}\mathfrak{b}). \tag{41}\]
Und daraus fließt der eine Teil des Fundamentalsatzes:

\AtKey{\Here-th-t-71}\emph{Satz 71. Wenn für ein Primideal $\mathfrak{p}$ gilt: $\mathfrak{p}/\mathfrak{a}\mathfrak{b}$, so geht $\mathfrak{p}$ entweder in $\mathfrak{a}$ oder in $\mathfrak{b}$ oder in beiden auf.}

\Pg{95}Wenn nämlich $\mathfrak{p}$ nicht in dem Faktor $\mathfrak{b}$ aufgeht, so kann nur
\[(\mathfrak{p}, \mathfrak{b}) = (1)\]
sein, weil $\mathfrak{p}$ als Primideal keine Teiler außer $(1)$ und $\mathfrak{p}$ hat. Nach \FR{0-41}{(41)} folgt
\[\mathfrak{a} = \mathfrak{a}(1) = \mathfrak{a}(\mathfrak{p}, \mathfrak{b}) = (\mathfrak{a}\mathfrak{p}, \mathfrak{a}\mathfrak{b})\]
und wegen $\mathfrak{p}/\mathfrak{a}\mathfrak{b}$ muß also $\mathfrak{p}$ in $\mathfrak{a}$ aufgehen.

Daraus ergibt sich, wie in der rationalen Zahlentheorie (Satz \Go{\Here-th-t-5}{5}), daß eine Darstellung eines Ideals als Produkt von Primidealen, wenn überhaupt, dann nur auf eine einzige Art möglich ist, von der Reihenfolge der Faktoren natürlich abgesehen.

Hier fehlt zum Abschluß also noch der Beweis, daß eine Zerlegung in Primidealfaktoren stets möglich ist. Dazu müssen wir zweierlei zeigen:

a) Daß jedes Ideal $\mathfrak{a}$, welches nicht $(0)$ ist, nur endlich viele Teiler besitzt.

b) Daß jeder Teiler von $\mathfrak{a}(\mathfrak{a} \neq (0))$, der nicht $= \mathfrak{a}$ ist, weniger Teiler als $\mathfrak{a}$ besitzt.

Zum Beweise von a) bedenken wir, daß jedes Ideal $\mathfrak{a}$, das nicht $= (0)$, in gewissen Hauptidealen $(\alpha)$ aufgeht, und da jeder Teiler von $\mathfrak{a}$ ein solcher von $(\alpha)$ ist, genügt es, die Endlichkeit der Teilerzahl jedes Hauptideals $(\alpha)$ nachzuweisen, und hier darf $\alpha$ als ganze rationale Zahl angenommen werden, da $\alpha/N(\alpha)$, also $(\alpha)/(N(\alpha))$ und $N(\alpha) = N$ eine solche Zahl ist.

Ein Ideal $(N)$ ist nach Satz \Go{\Here-th-t-69}{69} nur durch solche Ideale $\mathfrak{a}$ teilbar, in denen $N$ vorkommt. Es sei nun $\mathfrak{a} = (\alpha_1, \ldots \alpha_r)$ ein Teiler von $(N)$, es komme also $N$ in $\mathfrak{a}$ vor. Es genügt, $r \leq n$ anzunehmen, da man ja z. B. für die $\alpha$ eine Basis von $\mathfrak{a}$ wählen kann. Nun ist
\[(\alpha_1, \ldots \alpha_r) = (\alpha_1, \ldots \alpha_r, N) = (\alpha_1 - N\lambda_1, \alpha_2 - N\lambda_2, \ldots \alpha_r - N\lambda_r, N)\]
für beliebige ganze $\lambda_i$. Wir zeigen, daß die $\lambda_i$ so gewählt werden können, daß die Zahlen $\alpha_i - N\lambda_i$ einem bestimmten endlichen Wertevorrat angehören. Sei $\omega_1, \ldots \omega_n$ eine Körperbasis. Zu jeder ganzen Zahl $\alpha = x_1\omega_1 + \cdots + x_n\omega_n$ läßt sich offenbar ein ganzes $\lambda = u_1\omega_1 + \cdots + u_n\omega_n$ ($x_i$ und $u_i$ ganz rational) so bestimmen, daß in
\[\alpha - N\lambda = (x_1 - Nu_1)\omega_1 + \cdots + (x_n - Nu_n)\omega_n\]
die $n$ ganzen rationalen Zahlen $x_i - Nu_i$ dem Intervall $0 \ldots N - 1$ angehören. Unter diesen Zahlen, die wir für den Augenblick „reduziert mod. $N$“ nennen wollen, gibt es nur $|N|^n$ verschiedene. Wir wählen nun die $\lambda_i$ so, daß alle Zahlen $\alpha_i - \lambda_iN$ reduziert \Pg{96}mod. $N$ werden; dann gehören die höchstens $n$ Zahlen $\alpha_i - \lambda_iN$ einer bloß durch $N$ bestimmten endlichen Menge von Zahlen an, können also auch nur zu endlich vielen verschiedenen Idealen $\mathfrak{a}$ Anlaß geben, d. h. $(N)$ hat nur endlich viele Teiler, womit der Hilfssatz a) bewiesen ist. Um nun Hilfssatz b) zu beweisen, sei $\mathfrak{c}$ ein Teiler von $\mathfrak{a}$, der nicht $= \mathfrak{a}$ ist, $\mathfrak{a} = \mathfrak{b}\mathfrak{c}$, wo also $\mathfrak{b} \neq (1)$, $\mathfrak{c} \neq \mathfrak{a}$ ist. Dann hat $\mathfrak{c}$ gewiß nicht $\mathfrak{a}$ als Teiler und folglich mindestens einen Teiler weniger als $\mathfrak{a}$.

Unter den endlich vielen, etwa $m$ Teilern von $\mathfrak{a}$, welche $\neq (1)$, muß nun mindestens ein Primideal vorkommen, wenn $\mathfrak{a}$ nicht selbst $= (1)$, nämlich der oder die Teiler, welche eine möglichst geringe Anzahl von Teilern haben, sind offenbar Primideale, eben auf Grund vom Hilfssatz b). Mithin kann man von $\mathfrak{a}$ ein Primideal $\mathfrak{p}_1$ abspalten, $\mathfrak{a} = \mathfrak{p}_1\mathfrak{a}_1$, wo nun $\mathfrak{a}_1$ höchstens $m - 1$ Teiler $\neq (1)$ besitzt; von $\mathfrak{a}_1$ läßt sich wieder ein Primideal $\mathfrak{p}_2$ abspalten, wofern nicht $\mathfrak{a}_1 = (1)$, $\mathfrak{a} = \mathfrak{p}_1\mathfrak{p}_2\mathfrak{a}_2$, wo nun $\mathfrak{a}_2$ höchstens $m - 2$ Teiler $\neq (1)$ besitzt usf. Da die $\mathfrak{a}_1, \mathfrak{a}_2, \ldots$ beständig abnehmende Teilerzahlen haben, muß das Verfahren nach endlich vielen Schritten sein Ende erreichen, was nur dadurch eintritt, daß $\mathfrak{a}_k = (1)$. Dann ist $\mathfrak{a} = \mathfrak{p}_1\mathfrak{p}_2 \ldots \mathfrak{p}_k$ als Produkt von Primidealen dargestellt, und es ist bewiesen

\AtKey{\Here-th-t-72}\emph{Satz 72.} \textbf{(Fundamentalsatz der Idealtheorie):} \emph{Jedes von $(0)$ und $(1)$ verschiedene Ideal in $K$ läßt sich auf eine und (von der Reihenfolge abgesehen) nur eine Art als Produkt von Primidealen darstellen.}

\setcounter{footnote}{0}\PaperStart{27}{§ 26. Erste Anwendungen des Fundamentalsatzes}
\SecTitle{§~26.}{Erste Anwendungen des Fundamentalsatzes.}

Daß dieser Satz über Ideale zur Untersuchung der Teilbarkeitseigenschaften von Zahlen verwendet werden kann, erkennen wir sogleich z. B. daraus, daß hiermit eine ganz neue Methode gegeben ist, um zu entscheiden, ob eine ganze Zahl $\alpha$ durch eine ganze Zahl $\beta$ teilbar ist oder nicht. Nach \Go{\Here-25}{§ 24} haben wir zu untersuchen, ob $(\alpha)$ durch $(\beta)$ teilbar ist. Und nun zerlegen wir beide Ideale in ihre verschiedenen Primfaktoren:
\[\left. \begin{aligned} (\alpha) &= \mathfrak{p}_1^{a_1}\mathfrak{p}_2^{a_2} \ldots \mathfrak{p}_k^{a_k} \\ (\beta) &= \mathfrak{p}_1^{b_1}\mathfrak{p}_2^{b_2} \ldots \mathfrak{p}_k^{b_k} \end{aligned} \right\} \qquad (a_i, b_i \geq 0).\]
Auf Grund des Fundamentalsatzes geht $\beta$ dann und nur dann in $\alpha$ auf, wenn $a_i - b_i \geq 0$ für $i = 1, 2 \ldots k$.

\AtKey{\Here-th-t-73}\emph{Satz 73. Es gibt unendlich viele Primideale in jedem Körper.}

Denn jede rationale Primzahl $p$ definiert ein Ideal $(p)$, und wenn $p, q$ positive verschiedene Primzahlen sind, so ist im Sinne unserer Ideal\Pg{97}theorie $(p, q) = (1)$, weil in $(p, q)$ die Zahl 1 in der Form $px + qy$ vorkommt. Mithin gehen in $(p)$ und $(q)$ niemals dieselben Primideale auf, es gibt daher mindestens soviel Primideale, als es positive Primzahlen $p$ gibt.

Wir vereinfachen jetzt die Ausdrucksweise dadurch, daß wir bei der \emph{Bezeichnung der Hauptideale $(\alpha)$ die Klammern fortlassen,} wenn kein Mißverständnis zu befürchten ist; wir müssen aber nur darauf Rücksicht nehmen, daß aus der Gleichheit der Ideale $\alpha$ und $\beta$ nur folgt: $\alpha = \beta \times \text{Einheit}$. Ebenso ersetzen wir in allen Aussagen, welche die Teilbarkeit eines $(\alpha)$ betreffen, das Ideal durch die Zahl $\alpha$. $\alpha$ ist durch $\mathfrak{a}$ teilbar, bedeutet also: $(\alpha)$ ist durch $\mathfrak{a}$ teilbar. Die Aussage $\beta/\alpha$ hat bereits einen Sinn, deckt sich aber nach dem früheren wirklich mit $(\beta)/(\alpha)$. Der größte gemeinsame Teiler von $\alpha_1, \ldots \alpha_r$ ist darnach das Ideal $\mathfrak{a} = (\alpha_1, \ldots \alpha_r)$. Ist dieses $= (1)$, so nennen wir die Zahlen $\alpha_1, \ldots \alpha_r$ \textbf{teilerfremd.} Damit sie teilerfremd sind, ist notwendig und hinreichend, daß $\mathfrak{a}$ die Zahl 1 enthält, d. h. daß es ganze Zahlen $\lambda_i$ aus $K$ gibt, so daß
\[\lambda_1 \alpha_1 + \lambda_2 \alpha_2 + \cdots + \lambda_r \alpha_r = 1.\]
Aus $\mathfrak{a}/\alpha$ und $\mathfrak{a}/\beta$ folgt $\mathfrak{a}/\lambda\alpha + \mu\beta$ für jedes ganze $\lambda, \mu$ aus $K$.

\AtKey{\Here-th-t-74}\emph{Satz 74. Sind $\mathfrak{a}, \mathfrak{b}$ von $(0)$ verschiedene Ideale, so gibt es stets eine Zahl $\omega$, für die}
\[(\omega, \mathfrak{a}\mathfrak{b}) = \mathfrak{a}.\]

Dieses $\omega$ besitzt dann offenbar eine Zerlegung $\omega = \mathfrak{a}\mathfrak{c}$, wo $(\mathfrak{c}, \mathfrak{b}) = 1$. Und der Satz sagt also aus: Jedes $\mathfrak{a}$ kann durch Multiplikation mit einem solchen $\mathfrak{c}$, das zu dem gegebenen $\mathfrak{b}$ teilerfremd ist, zu einem Hauptideal gemacht werden.

Zum Beweise seien $\mathfrak{p}_1, \ldots \mathfrak{p}_r$ die sämtlichen in $\mathfrak{a}\mathfrak{b}$ aufgehenden verschiedenen Primideale, und $\mathfrak{a} = \mathfrak{p}_1^{a_1} \ldots \mathfrak{p}_r^{a_r} (a_i \geq 0)$. Wir definieren die $r$ Ideale $\mathfrak{d}_1, \ldots \mathfrak{d}_r$ durch
\[\mathfrak{p}_i^{a_i+1} \mathfrak{d}_i = \mathfrak{a}\mathfrak{p}_1 \ldots \mathfrak{p}_r, \qquad (i = 1, \ldots r)\]
so daß also $\mathfrak{d}_i$ zu $\mathfrak{p}_i$ teilerfremd ist, aber alle übrigen Primideale $\mathfrak{p}$ in höherer Potenz als $\mathfrak{a}$ enthält. Da diese $\mathfrak{d}$ in ihrer Gesamtheit teilerfremd sind, gibt es Zahlen $\delta_i$ aus $\mathfrak{d}_i$, so daß
\[\delta_1 + \delta_2 + \cdots + \delta_r = 1.\]
Hierin ist $\delta_i$ durch $\mathfrak{d}_i$, also durch alle $\mathfrak{p}_k (k \neq i)$ teilbar, und folglich, weil 1 es nicht ist, sicher nicht durch $\mathfrak{p}_i$ teilbar.

Wir bestimmen jetzt $r$ Zahlen $\alpha_i$, so daß $\mathfrak{p}_i^{a_i}/\alpha_i$, aber $\mathfrak{p}_i^{a_i+1}$ nicht in $\alpha_i$ aufgeht, was offenbar stets möglich ist, weil dazu $\alpha_i$ nur \Pg{98}eine Zahl aus $\mathfrak{p}_i^{a_i}$ sein muß, welche nicht in $\mathfrak{p}_i^{a_i+1}$ vorkommt. Dann hat die Zahl
\[\omega = \alpha_1 \delta_1 + \alpha_2 \delta_2 + \cdots + \alpha_r \delta_r\]
die im Satz \Go{\Here-th-t-74}{74} behauptete Eigenschaft. Denn jedes der Primideale $\mathfrak{p}_i$ kommt in $r - 1$ Summanden mindestens in der Potenz $\mathfrak{p}_i^{a_i+1}$ vor, in dem $i$\textsuperscript{ten} Summanden aber genau in der Potenz $\mathfrak{p}_i^{a_i}$; mithin ist $\omega$ genau durch die $a_i$\textsuperscript{te} Potenz von $\mathfrak{p}_i$, aber keine höhere teilbar.

Indem wir hier $\mathfrak{a}\mathfrak{b}$ selbst als ein Hauptideal $\beta$ wählen, welches durch $\mathfrak{a}$ teilbar ist, erhalten wir

\AtKey{\Here-th-t-75}\emph{Satz 75. Jedes Ideal $\mathfrak{a}$ läßt sich als größter gemeinsamer Teiler von zwei Körperzahlen darstellen: $\mathfrak{a} = (\omega, \beta)$.}

\setcounter{footnote}{0}\PaperStart{28}{§ 27. Kongruenzen und Restklassen nach Idealen. Die Gruppe der Restklassen bei Addition und bei Multiplikation}
\SecTitle{§~27.}{Kongruenzen und Restklassen nach Idealen. Die Gruppe der Restklassen bei Addition und bei Multiplikation.}

Wir übertragen jetzt den Kongruenzbegriff der rationalen Zahlentheorie auf die Idealtheorie. Gegenüber den früher gebrauchten Beweismethoden treten nur geringfügige Änderungen auf, weshalb wir uns bei den Beweisen sehr kurz fassen wollen.

\emph{Für zwei ganze Zahlen $\alpha, \beta$ und ein Ideal $\mathfrak{a}$, das in diesem Paragraphen stets als von $0$ verschieden vorausgesetzt wird, soll}
\[\alpha \equiv \beta \pmod{\mathfrak{a}} \quad (\alpha \text{ kongruent } \beta \text{ modulo } \mathfrak{a})\]
\emph{bedeuten:}
\[\mathfrak{a}/\alpha - \beta.\]

Wenn $\mathfrak{a}$ nicht in $\alpha - \beta$ aufgeht, so schreiben wir $\alpha \not\equiv \beta \pmod{\mathfrak{a}}$.

Diese Kongruenzen genügen denselben Rechenregeln aus \Go{\Here-3}{§ 2}, wie die Kongruenzen im rationalen Zahlkörper und bedeuten in den Fällen, wo $\alpha, \beta, \mathfrak{a}$ rationale Zahlen sind, genau dasselbe wie früher.

Alle Zahlen, welche einander kongruent sind mod. $\mathfrak{a}$, bilden eine Restklasse mod. $\mathfrak{a}$.

\AtKey{\Here-th-t-76}\emph{Satz 76. Die Anzahl der Restklassen mod. $\mathfrak{a}$ ist endlich. Wird ihre Anzahl mit $N(\mathfrak{a})$ bezeichnet und ist $\alpha_1, \ldots \alpha_n$ eine Basis von $\mathfrak{a}$, so ist $N(\mathfrak{a}) = \left|\frac{\Delta(\alpha_1, \ldots \alpha_n)}{\sqrt{d}}\right|$. Für ein Hauptideal $\mathfrak{a} = \alpha$} ist $N(\mathfrak{a}) = |N(\alpha)|$.

Die Zahlen von $\mathfrak{a}$ bilden nämlich eine Untergruppe der Gruppe $\mathfrak{G}$ aller ganzen Zahlen des Körpers. Die verschiedenen durch $\mathfrak{a}$ bestimmten Nebengruppen innerhalb $\mathfrak{G}$ bilden offenbar die verschiedenen Restklassen mod. $\mathfrak{a}$. Die Anzahl der verschiedenen Restklassen mod. $\mathfrak{a}$ ist also der Index von $\mathfrak{a}$ innerhalb $\mathfrak{G}$. \emph{Dieser Index ist endlich.} \Pg{99}Denn ist $\alpha$ irgendeine Zahl $\neq 0$ aus $\mathfrak{a}$, so gehört auch die positive ganze rationale Zahl $a = |N(\alpha)|$ zu $\mathfrak{a}$, weil $\alpha/N(\alpha)$, und folglich gehört das Produkt $a \times$ beliebige ganze Körperzahl zu $\mathfrak{a}$. Im Sinne der Komposition bei der gruppentheoretischen Ausdrucksweise ist also die $a$\textsuperscript{te} Potenz jedes Elementes von $\mathfrak{G}$ zu $\mathfrak{a}$ gehörig, mithin ist wegen Satz \Go{\Here-th-t-40}{40} der Index von $\mathfrak{a}$ endlich; er heiße $N(\mathfrak{a})$ (\textbf{Norm} von $\mathfrak{a}$). Ist $\alpha_1, \ldots \alpha_n$ eine Basis von $\mathfrak{a}$, $\omega_1, \ldots \omega_n$ eine Basis von $\mathfrak{G}$, so besteht ein System von Gleichungen
\[\alpha_i = \sum\limits_{k=1}^{n} c_{ik} \omega_k \qquad (i = 1, 2 \ldots n)\]
mit ganzen rationalen $c_{ik}$, und nach Satz \Go{\Here-th-t-39}{39} ist der Betrag der Determinante $\|c_{ik}\|$ gleich dem Index $N(\mathfrak{a})$. Andererseits folgt durch Übergang zu den Konjugierten
\[\Delta(\alpha_1, \ldots \alpha_n) = \|c_{ik}\| \cdot \Delta(\omega_1, \ldots \omega_n),\]
und wegen
\[\Delta^2(\omega_1, \ldots \omega_n) = d \neq 0\]
ist also
\[N(\mathfrak{a}) = \left|\frac{\Delta(\alpha_1, \ldots \alpha_n)}{\sqrt{d}}\right|.\]
Bei einem Hauptideal $(\alpha)$ erhält man offenbar eine Basis in der Gestalt $\alpha\omega_1, \ldots \alpha\omega_n$, und damit $\Delta(\alpha\omega_1, \ldots \alpha\omega_n) = N(\alpha)\Delta(\omega_1, \ldots \omega_n)$, $N(\mathfrak{a}) = |N(\alpha)|$.

\AtKey{\Here-th-t-78}\emph{Satz 78. Die Kongruenz}
\[\alpha\xi \equiv \beta \pmod{\mathfrak{a}}\]
\emph{ist bei gegebenem ganzen $\alpha, \beta$ durch eine ganze Zahl $\xi$ aus $K$ dann und nur dann lösbar, wenn $(\alpha, \mathfrak{a})/\beta$. Ist $(\alpha, \mathfrak{a}) = 1$, so ist die Lösung mod. $\mathfrak{a}$ völlig bestimmt.}

Setzen wir zunächst $(\alpha, \mathfrak{a}) = 1$ voraus und lassen $\xi$ ein System von $N(\mathfrak{a})$ inkongruenten Zahlen mod. $\mathfrak{a}$ durchlaufen, so durchläuft auch $\alpha\xi$ sämtliche Restklassen mod. $\mathfrak{a}$, denn aus $\alpha\xi_1 \equiv \alpha\xi_2 \pmod{\mathfrak{a}}$ folgt $\mathfrak{a}/\alpha(\xi_1 - \xi_2)$; da aber $(\alpha, \mathfrak{a}) = 1$, muß nach dem Fundamentalsatz $\mathfrak{a}/\xi_1 - \xi_2$, d. h. $\xi_1 \equiv \xi_2 \pmod{\mathfrak{a}}$ sein. Also kommen unter den Zahlen $\alpha\xi$ auch solche aus der Restklasse von $\beta$ vor. Aus demselben Grunde ist offenbar die Lösung eindeutig mod. $\mathfrak{a}$ bestimmt.

Ist nun weiter $(\alpha, \mathfrak{a}) = \mathfrak{d}$ und gibt es die ganze Zahl $\xi_0$ mit $\alpha\xi_0 \equiv \beta \pmod{\mathfrak{a}}$, so ist $\alpha\xi = \beta + \varrho$\Sic{23}, wo $\mathfrak{a}/\varrho$, also $\mathfrak{d}/\varrho$, also $\mathfrak{d}/\alpha\xi_0 - \varrho$, d. h. $\mathfrak{d}/\beta$.

Wenn umgekehrt
\[\mathfrak{d}/\beta, \quad \beta = \mathfrak{d}\mathfrak{b},\]
\Pg{100}so setze man $\alpha = \mathfrak{d}\mathfrak{a}_1$, $\mathfrak{a} = \mathfrak{d}\mathfrak{a}_2$, also $(\mathfrak{a}_1, \mathfrak{a}_2) = 1$ und bestimme eine Zahl $\mu = \mathfrak{m}\mathfrak{a}_1$ so, daß $(\mu, \mathfrak{a}_1\mathfrak{d}\mathfrak{a}_2) = \mathfrak{a}_1$, also $(\mathfrak{m}, \mathfrak{d}\mathfrak{a}_2) = 1$, was nach Satz \Go{\Here-th-t-74}{74} möglich ist. Dann ist $\mathfrak{d}\mathfrak{a}_1/\mathfrak{m}\mathfrak{a}_1\mathfrak{d}\mathfrak{b}$, also $\alpha/\mu\beta$ und die Kongruenz
\[\mu\xi \equiv \frac{\mu\beta}{\alpha} \pmod{\mathfrak{a}_2}\]
ist lösbar in $\xi$ nach dem eben Bewiesenen, weil $(\mu, \mathfrak{a}_2) = (\mathfrak{m}\mathfrak{a}_1, \mathfrak{a}_2) = 1$, wegen $(\mathfrak{m}, \mathfrak{a}_2) = 1$ und $(\mathfrak{a}_1, \mathfrak{a}_2) = 1$. Aus
\[\mathfrak{a}_2/\mu\xi - \frac{\mu\beta}{\alpha} \quad \text{folgt} \quad \alpha\mathfrak{a}_2/(\alpha\mu\xi - \mu\beta),\]
d. h.
\[\begin{gathered} \mathfrak{d}\mathfrak{a}_1\mathfrak{a}_2/(\mu)(\alpha\xi - \beta), \quad \mathfrak{d}\mathfrak{a}_1\mathfrak{a}_2/\mathfrak{m}\mathfrak{a}_1(\alpha\xi - \beta) \\ \mathfrak{d}\mathfrak{a}_2/\mathfrak{m}(\alpha\xi - \beta), \quad \mathfrak{d}\mathfrak{a}_2/\alpha\xi - \beta \end{gathered}\]
(weil $(\mathfrak{m}, \mathfrak{d}\mathfrak{a}_2) = 1$), d. h. $\alpha\xi \equiv \beta \pmod{\mathfrak{a}}$.

Zwei nach dem Modul $\mathfrak{a}$ kongruente Zahlen haben mit $\mathfrak{a}$ denselben gr. gem. Teiler, der also eine Eigenschaft der ganzen Restklasse ist. \emph{Die Anzahl der zu $\mathfrak{a}$ teilerfremden Restklassen werde mit $\varphi(\mathfrak{a})$ bezeichnet.}

\AtKey{\Here-th-t-79}\emph{Satz 79. Für zwei Ideale $\mathfrak{a}, \mathfrak{b}$ gilt stets $N(\mathfrak{a}\mathfrak{b}) = N(\mathfrak{a}) \cdot N(\mathfrak{b})$.}

Es sei $\alpha$ eine solche durch $\mathfrak{a}$ teilbare Zahl, daß $(\alpha, \mathfrak{a}\mathfrak{b}) = \mathfrak{a}$. Läßt man $\xi_i (i = 1, 2 \ldots N(\mathfrak{b}))$ ein volles Restsystem mod. $\mathfrak{b}$ und $\eta_k (k = 1, 2 \ldots N(\mathfrak{a}))$ ein volles Restsystem mod. $\mathfrak{a}$ durchlaufen, so sind keine zwei der Zahlen $\alpha\xi_i + \eta_k$ einander kongruent mod. $\mathfrak{a}\mathfrak{b}$. Andererseits ist jede ganze Zahl $\varrho$ einer dieser Zahlen $\alpha\xi_i + \eta_k$ kongruent mod. $\mathfrak{a}\mathfrak{b}$. Denn man bestimme $\eta_k$ so, daß
\[\eta_k \equiv \varrho \pmod{\mathfrak{a}}\]
und darnach $\xi$ so, daß
\[\alpha\xi \equiv \varrho - \eta_k \pmod{\mathfrak{a}\mathfrak{b}}.\]
Wegen $(\alpha, \mathfrak{a}\mathfrak{b}) = \mathfrak{a}$ und $\mathfrak{a}/\varrho - \eta_k$ ist diese Kongruenz nach Satz \Go{\Here-th-t-78}{78} lösbar und bestimmt $\xi$ mod. $\mathfrak{b}$, so daß $\xi$ gleich einem $\xi_i$ gewählt werden kann. Mithin bilden die $N(\mathfrak{a}) \cdot N(\mathfrak{b})$ Zahlen $\alpha\xi_i + \eta_k$ ein volles Restsystem mod. $\mathfrak{a}\mathfrak{b}$, ihre Anzahl muß also auch $N(\mathfrak{a}\mathfrak{b})$ sein.

\AtKey{\Here-th-t-80}\emph{Satz 80. Wenn $(\mathfrak{a}, \mathfrak{b}) = 1$, so ist $\varphi(\mathfrak{a}\mathfrak{b}) = \varphi(\mathfrak{a}) \cdot \varphi(\mathfrak{b})$, und allgemein}
\[\varphi(\mathfrak{a}) = N(\mathfrak{a}) \prod\limits_{\mathfrak{p}/\mathfrak{a}} \left(1 - \frac{1}{N(\mathfrak{p})}\right),\]
\emph{wo $\mathfrak{p}$ die verschiedenen Primteiler von $\mathfrak{a}$ durchläuft.}

Man wähle nämlich $\alpha$ so, daß $(\alpha, \mathfrak{a}\mathfrak{b}) = \mathfrak{a}$ und $\beta$ so, daß $(\beta, \mathfrak{a}\mathfrak{b}) = \mathfrak{b}$. Dann erhält man ein volles Restsystem mod. $\mathfrak{a}\mathfrak{b}$, wenn in $\alpha\xi + \beta\eta$ \Pg{101}das $\xi$ ein volles Restsystem mod. $\mathfrak{b}$, und $\eta$ ein solches mod. $\mathfrak{a}$ durchläuft. Diese Zahlen sind zu $\mathfrak{a}\mathfrak{b}$ dann und nur dann teilerfremd, wenn $(\xi, \mathfrak{b}) = 1$ und $(\eta, \mathfrak{a}) = 1$.

Für eine Potenz $\mathfrak{p}^a$ eines Primideals $\mathfrak{p}$ sind die zu $\mathfrak{p}^a$ nicht teilerfremden Zahlen diejenigen, welche durch $\mathfrak{p}$ teilbar sind. Unter ihnen gibt es $N(\mathfrak{p}^{a-1}) = N(\mathfrak{p})^{a-1}$ nach dem Modul $\mathfrak{p}^a$ inkongruente, also
\[\varphi(\mathfrak{p}^a) = N(\mathfrak{p})^a - N(\mathfrak{p})^{a-1} = N(\mathfrak{p}^a)\left(1 - \frac{1}{N(\mathfrak{p})}\right).\]

\AtKey{\Here-th-t-81}\emph{Satz 81. Die Norm eines Primideals $\mathfrak{p}$ ist Potenz einer gewissen rationalen Primzahl $p$, $N(\mathfrak{p}) = p^f$. $f$ heißt der Grad von $\mathfrak{p}$. Jedes Ideal $(p)$, wo $p$ rationale Primzahl, zerfällt in höchstens $n$ Faktoren.}

Jedes Primideal $\mathfrak{p}$ geht nämlich in gewissen rationalen Zahlen und folglich auch in gewissen rationalen Primzahlen $p$ auf. Sei etwa $\mathfrak{p}/p$, $p = \mathfrak{p} \cdot \mathfrak{a}$, so ist $N(p) = N(\mathfrak{p}) \cdot N(\mathfrak{a})$, und folglich geht die ganze rationale Zahl $N(\mathfrak{p})$ in $N(p) = p^n$ auf, also ist $N(\mathfrak{p}) = p^f$ und $f \leq n$. Denken wir uns $(p)$ in seine Primidealfaktoren zerlegt, $p = \mathfrak{p}_1 \cdot \mathfrak{p}_2 \ldots \mathfrak{p}_r$, so haben die positiven ganzen rationalen Zahlen $N(\mathfrak{p}_1), \ldots N(\mathfrak{p}_r)$ das Produkt $N(p) = p^n$, während keine $= 1$ ist, also muß die Anzahl $r \leq n$ sein.

Wir erhalten auf diese Art eine der wenigen Aussagen, welche den Grad eines Körpers mit andern Eigenschaften seiner Zahlen in Verbindung bringen: Ist von einer rationalen Primzahl $p$ bekannt, daß sie in einem Zahlkörper in $k$ Idealfaktoren zerlegbar ist, so ist der Grad des Körpers mindestens $= k$.

Man beweist, wie Satz \Go{\Here-th-t-12}{12} über rationale Primzahlen:

\AtKey{\Here-th-t-82}\emph{Satz 82. Eine Kongruenz nach einem Primideal $\mathfrak{p}$}
\[x^m + \alpha_1 x^{m-1} + \cdots + \alpha_{m-1} x + \alpha_m \equiv 0 \pmod{\mathfrak{p}}\]
\emph{mit ganzen Koeffizienten $\alpha$ besitzt höchstens $m$ nach dem Modul $\mathfrak{p}$ inkongruente Lösungen $x$.}

Das System der $N(\mathfrak{a})$ Restklassen mod. $\mathfrak{a}$ bildet bei Komposition durch \emph{Addition} wieder eine Abelsche Gruppe, indem zwei ganze Zahlen $\alpha$ und $\beta$ durch ihre Summe $\alpha + \beta$ eine weitere Restklasse mod. $\mathfrak{a}$ bestimmen, welche allein durch die Klassen von $\alpha$ und $\beta$ festgelegt ist. \emph{Die so definierte Abelsche Gruppe vom Grade $N(\mathfrak{a})$ heiße $\mathfrak{G}(\mathfrak{a})$.} Satz \Go{\Here-th-t-21}{19} der\Sic{24} Gruppentheorie $(A^h = E)$ sagt hier aus, daß für alle $\alpha$
\[\alpha \cdot N(\mathfrak{a}) \equiv 0 \pmod{\mathfrak{a}},\]
\Pg{102}da ja das Einheitselement durch die Restklasse der $0$ dargestellt wird. Für $\alpha = 1$ folgt insbesondere
\FA{0-42}\[N(\mathfrak{a}) \equiv 0 \pmod{\mathfrak{a}}. \tag{42}\]
Die Gruppe $\mathfrak{G}(\mathfrak{a})$ ist im allgemeinen \emph{nicht zyklisch}, wie im Körper $K(1)$. Z. B. sei $\mathfrak{a} = (a)$, wo $a$ eine positive ganze rationale Zahl. Da eine Zahl $x_1\omega_1 + \cdots + x_n\omega_n$ ($x_i$ ganz rational, die $\omega_i$ eine Basis des Körpers) dann und nur dann durch $a$ teilbar ist, wenn alle $x_i$ durch $a$ teilbar sind, so erhält man alle Restklassen mod. $a$ genau einmal in der Form $x_1\omega_1 + \cdots + x_n\omega_n$, wo $0 \leq x_i < a$. Mithin existieren für jede in $a$ aufgehende Primzahl $p$ grade $n$ \emph{Basisklassen}, deren Grad eine Potenz von $p$ ist. Weiter gilt für ein Primideal $\mathfrak{p}$:

\AtKey{\Here-th-t-83}\emph{Satz 83. Die Gruppe der Restklassen mod. $\mathfrak{p}$ bei Komposition durch Addition ist eine Abelsche Gruppe $\mathfrak{G}(\mathfrak{p})$ vom Grade $N(\mathfrak{p}) = p^f$, und die Anzahl der Basiselemente ist gleich dem Grade $f$ des Primideals $\mathfrak{p}$.}

Denn die Anzahl der Restklassen, deren Zahlen $\alpha$ die Bedingung
\[p\alpha \equiv 0 \pmod{\mathfrak{p}}\]
ist wegen\Sic{25} $\mathfrak{p}/p$ gleich der Anzahl aller Restklassen, also $p^f$, mithin nach Satz \Go{\Here-th-t-27}{27} $f$ gleich der Anzahl der Basiselemente. Demnach gibt es genau $f$ ganze Zahlen $\omega_1, \ldots \omega_f$ derart, daß man sämtliche Restklassen mod. $\mathfrak{p}$ genau einmal durch die Repräsentanten $x_1\omega_1 + \cdots + x_f\omega_f$ erhält, wo die ganzen rationalen $x_i$ den Ungleichungen $0 \leq x_i < p$ genügen.

\emph{Die Gruppe $\mathfrak{G}(\mathfrak{p})$ ist also zyklisch für die Primideale 1. Grades und nur für diese.} Die Primideale 1. Grades, welche, wie sich in \Go{\Here-44}{§ 43} ergeben wird, stets in unendlicher Zahl vorhanden sind, spielen bei der Untersuchung der Zahlkörper eine ausschlaggebende Rolle.

Das System zu $\mathfrak{a}$ teilerfremder Restklassen mod. $\mathfrak{a}$ bildet bei \emph{Komposition durch Multiplikation} wieder eine endliche Abelsche Gruppe, indem zwei zu $\mathfrak{a}$ teilerfremde Zahlen $\alpha, \beta$ durch ihr Produkt $\alpha \cdot \beta$ eine Restklasse mod. $\mathfrak{a}$ bestimmen, die nur durch die Klassen von $\alpha$ und $\beta$ völlig bestimmt ist und natürlich auch zu $\mathfrak{a}$ teilerfremd ist. Genau wie früher haben wir also

\AtKey{\Here-th-t-84}\emph{Satz 84. Die zu $\mathfrak{a}$ teilerfremden Restklassen mod. $\mathfrak{a}$ bilden bei Komposition durch Multiplikation eine Abelsche Gruppe vom Grade $\varphi(\mathfrak{a})$, welche durch $\mathfrak{R}(\mathfrak{a})$ bezeichnet werde. Für jedes Primideal $\mathfrak{p}$ ist $\mathfrak{R}(\mathfrak{p})$ eine zyklische Gruppe.}

Eine Zahl $\varrho$, deren Potenzen alle Klassen von $\mathfrak{R}(\mathfrak{p})$ liefern, heißt eine \textbf{Primitivzahl} mod. $\mathfrak{p}$.

\Pg{103}Insbesondere gilt für ein Primideal $\mathfrak{p}$ und jedes ganze $\alpha$ des Körpers die \emph{Verallgemeinerung des Fermatschen Satzes}:
\FA{0-43}\[\alpha^{N(\mathfrak{p})} \equiv \alpha \pmod{\mathfrak{p}}. \tag{43}\]

Wir können dagegen \emph{nicht} schließen, daß auch alle Gruppen $\mathfrak{R}(\mathfrak{p}^a)$ zyklisch sind.

Diejenigen Restklassen aus $\mathfrak{R}(\mathfrak{p})$, welche durch eine rationale Zahl repräsentiert werden können, bilden offenbar eine Untergruppe von $\mathfrak{R}(\mathfrak{p})$, es sind dies die Klassen von $1, 2, \ldots p - 1$, wenn $N(\mathfrak{p}) = p^f$. Diese sind auch mod. $\mathfrak{p}$ verschieden, da eine durch $p$ nicht teilbare ganze rationale Zahl $a$ zu $p$ teilerfremd ist in $k(1)$, also in der Form $ax + py$ die Zahl $1$ liefert, mithin $(a)$ und $(p)$ auch in $K$ teilerfremd sind, also endlich auch $(a, \mathfrak{p}) = 1$ und $a$ nicht durch $\mathfrak{p}$ teilbar ist. Für jede Klasse $A$ dieser Untergruppe, die also aus $p - 1$ Elementen besteht, ist $A^{p-1}$ die Einheitsklasse. Da die ganze Gruppe $\mathfrak{R}(\mathfrak{p})$ zyklisch ist, gibt es nicht mehr als $p - 1$ Klassen $C$, wofür $C^{p-1} = 1$. Also ist die Untergruppe der rationalen Restklassen aus $\mathfrak{R}(\mathfrak{p})$ identisch mit der Gruppe der Klassen, deren $(p - 1)$\textsuperscript{te} Potenz die Einheitsklasse ist. Damit ergibt sich

\AtKey{\Here-th-t-85}\emph{Satz 85. Damit eine Zahl $\alpha$ kongruent einer rationalen Zahl} mod. $\mathfrak{p}$ \emph{ist, ist notwendig und hinreichend, daß $\alpha^p \equiv \alpha \pmod{\mathfrak{p}}$.}

\setcounter{footnote}{0}\PaperStart{29}{§ 28. Polynome mit ganzen algebraischen Koeffizienten}
\SecTitle{§~28.}{Polynome mit ganzen algebraischen Koeffizienten.}

Zum Schluß dieser elementaren Betrachtungen über Kongruenzen ziehen wir noch kurz die Funktionenkongruenzen hinzu. In der Begründung, welche Kronecker der Idealtheorie gegeben hat, spielen diese eine ausschlaggebende Rolle, und gewisse Tatsachen der Idealtheorie lassen sich auch heute noch am einfachsten mit diesen Hilfsmitteln beweisen.

\emph{Unter einem Polynom werde in diesem Paragraphen eine ganze rationale Funktion von einer beliebigen Zahl von Veränderlichen $x_1, \ldots x_m$ verstanden, in welcher die Koeffizienten der verschiedenen Potenzprodukte sämtlich ganze Zahlen von $K$ sind.}

Ein Polynom $P(x_1, \ldots x_m)$ heißt $\equiv 0 \pmod{\mathfrak{a}}$, wenn sämtliche Koeffizienten durch $\mathfrak{a}$ teilbar sind, und ferner heißen zwei Polynome $P$ und $Q$ einander kongruent mod. $\mathfrak{a}$, wenn das Polynom $P - Q \equiv 0 \pmod{\mathfrak{a}}$. Für Polynome, welche sich auf Konstanten reduzieren, steht dies im Einklang mit der Definition der Kongruenz von Zahlen.

\AtKey{\Here-th-t-86}\emph{Satz 86. Wenn $\mathfrak{p}$ ein Primideal und für zwei Polynome $P$ und $Q$ das Produkt} \Pg{104}
\[P(x_1 \ldots x_m) \cdot Q(x_1 \ldots x_m) \equiv 0 \pmod{\mathfrak{p}},\]
\emph{so ist mindestens eines der Polynome $\equiv 0 \pmod{\mathfrak{p}}$.}

Der Satz ist richtig für Polynome von $0$ Veränderlichen, d. h. für Konstante. Wir zeigen die allgemeine Richtigkeit durch den Schluß von $m$ auf $m + 1$. Er sei bereits bewiesen für alle Polynome, deren Variabelnzahl $\leq m$ ist. Jedes Polynom von $m + 1$ Variabeln läßt sich in die Form setzen
\[P(x_0, \ldots x_m) = \sum\limits_{k} x_0^k P_k(x_1, \ldots x_m),\]
wo die $P_k$ Polynome von $x_1, \ldots x_m$ sind. $P \equiv 0 \pmod{\mathfrak{p}}$ bedeutet offenbar, daß sämtliche $P_k \equiv 0 \pmod{\mathfrak{p}}$ sind. Ohne Einschränkung der Allgemeinheit dürfen wir $P$ und $Q$ durch solche ihnen mod. $\mathfrak{p}$ kongruente Polynome ersetzen, in welchen die Glieder mit den höchsten Potenzen von $x_0$ nicht der Null kongruent sind, sofern nicht alle Glieder der Null kongruent sind. Sind diese höchsten Glieder resp. $x_0^p P_p(x_1 \ldots x_m)$ und $x_0^q Q_q(x_1 \ldots x_m)$, so ist das in $x_0$ höchste Glied von $P \cdot Q$ gleich dem Produkt $x_0^{p+q} P_p \cdot Q_q$ und aus
\[P(x_0, \ldots x_m) \cdot Q(x_0, \ldots x_m) \equiv 0 \pmod{\mathfrak{p}}\]
folgt also
\[P_p(x_1, \ldots x_m) \cdot Q_q(x_1, \ldots x_m) \equiv 0 \pmod{\mathfrak{p}}.\]
Da es sich hier aber um Polynome in $m$ Veränderlichen handelt, muß mindestens einer der Faktoren $\equiv 0 \pmod{\mathfrak{p}}$ sein. D. h. entweder in $P(x_0, \ldots x_m)$ oder in $Q(x_0, \ldots x_m)$ gibt es kein Glied, welches nicht $\equiv 0 \pmod{\mathfrak{p}}$ wäre, d. h. eines der beiden Polynome $P, Q$ muß $\equiv 0 \pmod{\mathfrak{p}}$ sein.

Hieraus folgt weiter: Seien $\mathfrak{p}^a$ bzw. $\mathfrak{p}^b$ die höchsten Potenzen eines Primideals $\mathfrak{p}$, die in allen Koeffizienten der Polynome $A(x_1, \ldots x_m)$ bzw. $B(x_1, \ldots x_m)$ aufgehen. Dann ist $\mathfrak{p}^{a+b}$ die höchste Potenz von $\mathfrak{p}$, die in allen Koeffizienten des Produktes $A(x_1, \ldots x_m) \cdot B(x_1, \ldots x_m)$ aufgeht.

Zum Beweise wählen wir etwa solche ganzen Zahlen $\alpha_1, \alpha_2$ aus $K$, daß $\frac{\alpha_1}{\alpha_2} A(x_1, \ldots x_m)$ ein Polynom ist, welches nicht sämtlich durch $\mathfrak{p}$ teilbare Koeffizienten besitzt. Man wähle zu diesem Zwecke
\[\alpha_2 = \mathfrak{a}\mathfrak{p}^a, \quad \alpha_1 = \mathfrak{a} \cdot \mathfrak{m}, \quad \text{wo} \quad (\mathfrak{a}, \mathfrak{p}) = (\mathfrak{m}, \mathfrak{p}) = 1.\]
Analog wähle man $\beta_1$ und $\beta_2$ so als ganze Zahlen, daß $\frac{\beta_1}{\beta_2} B(x_1, \ldots x_m)$ \Pg{105}auch ganze nicht sämtlich durch $\mathfrak{p}$ teilbare Koeffizienten erhält. Auf Grund von Satz \Go{\Here-th-t-86}{85}\Sic{26} ist dann das Produkt
\[\frac{\alpha_1}{\alpha_2} \cdot \frac{\beta_1}{\beta_2} A(x_1, \ldots) \cdot B(x_1, \ldots) = C(x_1, \ldots x_m)\]
ein Polynom, welches nicht $\equiv 0 \pmod{\mathfrak{p}}$ ist, während $A \cdot B = \frac{\alpha_2 \beta_2}{\alpha_1 \beta_1} C$ auch ganze Koeffizienten besitzt, und daher $\mathfrak{p}^{a+b}$ wegen des Zahlfaktors $\frac{\alpha_2 \beta_2}{\alpha_1 \beta_1}$ genau die höchste in $A \cdot B$ aufgehende Potenz von $\mathfrak{p}$ ist.

Verstehen wir jetzt unter dem \textbf{\Example{54}Inhalt eines Polynoms,} $J(P)$, das Ideal, welches gleich dem gr. gem. Teiler der Koeffizienten von $P$ ist, so folgt aus dem Bewiesenen:

\AtKey{\Here-th-t-87}\emph{Satz 87. Der Inhalt des Produktes zweier Polynome ist gleich dem Produkt der Inhalte der beiden Faktoren.}

Damit haben wir eine wesentliche Verschärfung des Kroneckerschen Satzes \Go{\Here-th-t-67}{67}, und die Verallgemeinerung des Gaußschen Satzes \Go{\Here-th-t-13}{13} auf mehrere Variable und beliebige algebraische Zahlkörper gewonnen.

Wenn man in einer richtigen Kongruenz für ein Polynom mod. $\mathfrak{a}$ die Variabeln $x_1 \ldots$ durch ganze Zahlen des Körpers $K$, dem das Ideal $\mathfrak{a}$ angehört, ersetzt, so entsteht offenbar eine richtige Zahlkongruenz zwischen ganzen Zahlen in $K$ mod. $\mathfrak{a}$.

Aus
\FA{0-43b}\[\alpha^{N(\mathfrak{p})} \equiv \alpha \pmod{\mathfrak{p}} \tag{43}\]
für jedes ganze $\alpha$ ergibt sich endlich für jedes Polynom $P(x_1, \ldots x_m)$
\FA{0-44}\[P(x_1, \ldots x_m)^{N(\mathfrak{p})} \equiv P(x_1^{N(\mathfrak{p})}, x_2^{N(\mathfrak{p})}, \ldots x_m^{N(\mathfrak{p})}) \pmod{\mathfrak{p}}. \tag{44}\]
Dieser Satz ist offenbar nach \FR{0-43b}{(43)} richtig für ein Polynom, das nur aus einem einzigen Glied besteht. Er sei bereits bewiesen für Polynome, welche höchstens $k$ Glieder enthalten. Ist nun $G$ ein solches Polynom, $\alpha$ irgendeine ganze Zahl aus $K$, so gilt für jede positive rationale Primzahl $p$
\[(G(x_1, \ldots x_m) + \alpha x_1^{a_1} \ldots x_m^{a_m})^p \equiv G^p + \alpha^p x_1^{p a_1} \ldots x_m^{p a_m} \pmod{p},\]
weil die Differenz beider Seiten, vermöge der Eigenschaften der Binomialkoeffizienten $\binom{p}{i}$, lauter durch $p$ teilbare Koeffizienten enthält. Durch mehrmaliges Potenzieren dieser Kongruenz ergibt sich so für jedes positive ganze rationale $f$
\[(G + \alpha x_1^{\alpha_1}\Sic{27} \ldots x_m^{a_m})^{p^f} \equiv G^{p^f} + \alpha^{p^f} x_1^{p^f a_1} \ldots x_m^{p^f a_m} \pmod{p}.\]
Geht nun in $(p)$ das Primideal $\mathfrak{p}$ auf, so ist diese Kongruenz auch \Pg{106}mod. $\mathfrak{p}$ richtig. Ist weiter $N(\mathfrak{p}) = p^f$, so folgt dann, vermöge der Annahme über $G$ die Richtigkeit der Behauptung \FR{0-44}{(44)}, auch für das höchstens $(k + 1)$-gliedrige Polynom, welches hier in der Klammer steht, und mithin gilt \FR{0-44}{(44)} allgemein.

\setcounter{footnote}{0}\PaperStart{30}{§ 29. Erster Typus von Zerlegungsgesetzen für rationale Primzahlen: Zerlegung im quadratischen Zahlkörper}
\SecTitle{§~29.}{Erster Typus von \Example{118}Zerlegungsgesetzen für rationale Primzahlen: Zerlegung im quadratischen Zahlkörper.}

Nachdem wir den Zusammenhang zwischen den rationalen Primzahlen und den Primidealen eines algebraischen Zahlkörpers in \Go{\Here-28}{§ 27} festgestellt haben, erhebt sich natürlich die Frage nach der genaueren Beschaffenheit dieses Zusammenhanges. Dabei handelt es sich um folgende drei Punkte:

1. Wieviel verschiedene Primideale eines bestimmten Zahlkörpers gehen in einer gegebenen rationalen Primzahl $p$ auf?

2. Welchen Grad haben diese Primideale?

3. In welcher Potenz gehen sie in $p$ auf?

Wir erwähnen zunächst ein Resultat über 3. von großer Allgemeinheit, das man Dedekind verdankt:

\emph{Die in der Diskriminante des Körpers aufgehenden Primzahlen haben die charakteristische Eigenschaft, daß sie und nur sie durch eine höhere als die erste Potenz eines Primideals teilbar sind. (Vgl. \Go{\Here-37}{§ 36}, \Go{\Here-39}{38}.)}

Dagegen sind unsere Kenntnisse über die Beantwortung von 1. und 2. außerordentlich gering. Eine allgemeine und erschöpfende Aussage über Anzahl und Grad der in einem $p$ aufgehenden Primideale können wir bisher nur bei einer ganz speziellen Art von algebraischen Zahlkörpern machen; diese Körper sind durch eine bestimmte Eigenschaft ihrer „\Example{26}Galoisschen Gruppe“, wie sie in der Algebra definiert wird, vollständig charakterisiert.\footnote{Es sind dies diejenigen Körper, deren erzeugende Zahlen sich durch übereinandergeschachtelte Wurzelzeichen darstellen lassen. Die zugehörigen Gleichungen sind die sog. algebraisch auflösbaren Gleichungen mit rationalen Koeffizienten.} Hierbei treten \emph{zwei formal ganz verschiedene Typen von Zerlegungsgesetzen} auf, welche wir jetzt kennen lernen wollen. Bei allen übrigen Körpern haben wir bisher noch gar keine Vorstellung auch nur von der ungefähren Beschaffenheit der in ihnen gültigen Zerlegungsgesetze.

Vor der Untersuchung der beiden bekannten Arten schicken wir eine allgemeine Bemerkung über \emph{Galoissche Körper} vorauf:

Jedes Ideal $\mathfrak{a} = (\alpha_1, \ldots \alpha_r)$ eines Körpers bestimmt eine Reihe von \Pg{107}$n$ Idealen $\mathfrak{a}^{(i)}$ $(i = 1, \ldots n)$, welche aus $\mathfrak{a}$ dadurch entstehen, daß man sämtliche Zahlen von $\mathfrak{a}$ durch die Konjugierten mit dem gleichen oberen Index $i$ ersetzt; offenbar ist $\mathfrak{a}^{(i)} = (\alpha_1^{(i)}, \ldots \alpha_r^{(i)})$. Diese $n$ Ideale bilden die \emph{konjugierten Ideale} zu $\mathfrak{a}$. Wegen Satz \Go{\Here-th-t-55}{55} bleibt jede richtige Kongruenz richtig, wenn wir sämtliche darin vorkommenden Zahlen und Ideale durch ihre Konjugierten ersetzen.

In einem Galoisschen Körper (\Go{\Here-21}{§ 20}, Schluß) kann man aber die konjugierten Ideale miteinander multiplizieren, da sie demselben Körper angehören. Hier gilt nun

\AtKey{\Here-th-t-88}\emph{Satz 88. Für jedes Ideal $\mathfrak{a}$ eines Galoisschen Körpers ist das Hauptideal $(N(\mathfrak{a})) = \mathfrak{a}^{(1)} \cdot \mathfrak{a}^{(2)} \ldots \mathfrak{a}^{(n)}$} (vgl. Satz \Go{\Here-th-t-107}{107}).

Wir bilden zum Beweise unter Einführung einer Variabeln $x$ mit $\mathfrak{a} = (\alpha_1, \ldots \alpha_r)$ das Polynom $P(x) = \alpha_1 x + \alpha_2 x^2 + \cdots + \alpha_r x^r$, dessen gr. gem. Koeffiziententeiler $= \mathfrak{a}$ ist. Das Produkt der konjugierten Polynome
\[f(x) = \prod\limits_{i=1}^{n} (\alpha_1^{(i)} x + \cdots + \alpha_r^{(i)} x^r)\]
ist dann ein Polynom mit ganzen rationalen Koeffizienten, deren gr. gem. Teiler $= a$ sei, wo $a$ eine ganze rationale Zahl ist. Da aus dem Koeffizienten\Sic{28} von $\frac{1}{a} f(x)$ also die $1$ linear kombinierbar ist, so ist auch das Ideal $(a)$ der gr. gem. Idealteiler der Koeffizienten von $f(x)$ in dem betrachteten Zahlkörper. Nach Satz \Go{\Here-th-t-87}{87} ist daher
\[\mathfrak{a}^{(1)} \cdot \mathfrak{a}^{(2)} \ldots \mathfrak{a}^{(n)} = (a).\]
Nun haben offenbar konjugierte Ideale die gleiche Norm. Mithin ist für jedes $i$ unter Anwendung von\Sic{29}
\[\begin{gathered} N(\mathfrak{a}^{(1)}) \ldots N(\mathfrak{a}^{(n)}) = N(\mathfrak{a}^{(i)})^n = N((a)) = |a|^n \\ N(\mathfrak{a}^{(i)}) = \pm a, \; (N(\mathfrak{a}^{(i)})) = (a) = \mathfrak{a}^{(1)} \ldots \mathfrak{a}^{(n)}, \end{gathered}\]
womit die Behauptung bewiesen ist. Diese Beziehung rechtfertigt den Namen Norm für die Anzahl inkongruenter Zahlen mod. $\mathfrak{a}$.

Insbesondere ist für ein Primideal vom Grade $f$
\[p^f = N(\mathfrak{p}) = \mathfrak{p}^{(1)} \ldots \mathfrak{p}^{(n)}.\]

Mithin gehen in $p$ keine andern als die konjugierten Primideale auf, und wenn $p$ durch kein Primidealquadrat teilbar ist, müssen daher unter den $\mathfrak{p}^{(1)}, \ldots, \mathfrak{p}^{(n)}$ je $f$ untereinander übereinstimmen, und es ist $p$ das Produkt der $k = \frac{n}{f}$ verschiedenen unter den $n$ konjugierten Primidealen $\mathfrak{p}^{(i)}$.

\Pg{108}\emph{Wenn also eine rationale Primzahl $p$ in einem Galoisschen Körper ein Produkt von $k$ voneinander verschiedenen Primidealen ist, so sind diese untereinander konjugiert und haben denselben Grad $f = \frac{n}{k}$, der also ein Teiler von $n$ ist.}

Wir wenden uns nun zum \emph{quadratischen Zahlkörper}, der ohne Einschränkung der Allgemeinheit als erzeugt durch die Wurzel einer Gleichung $x^2 - D = 0$ vorausgesetzt werden darf, wo $D$ eine (positive oder negative) ganze rationale Zahl ist, welche durch keine rationale Quadratzahl außer $1$ teilbar ist. Dieser Körper $K(\sqrt{D})$ ist ein Galoisscher Körper; seine Zahlen lassen sich eindeutig in die Form bringen
\[\alpha = x + y \sqrt{D}\]
wo $x, y$ rational. $\sqrt{D}$ sei dabei ein willkürlich fixierter der beiden Wurzelwerte. Die Konjugierte von $\alpha$ werde mit $\alpha'$ bezeichnet,
\[\alpha' = x - y \sqrt{D}, \quad (\alpha')' = \alpha.\]
Damit $\alpha$ ganz ist, ist notwendig und hinreichend, daß
\[\alpha + \alpha' \quad \text{und} \quad \alpha \alpha'\]
ganze Zahlen sind.

Wenn $2x$ und $x^2 - D y^2$ ganz sind, so kann, da $D$ quadratfrei angenommen war, $y$ wie auch $x$ höchstens den Nenner $2$ haben. Setzen wir $x = \frac{u}{2}$, $y = \frac{v}{2}$ mit ganzen rationalen $u, v$, so soll also
\[u^2 - D v^2 \equiv 0 \pmod{4}\]
sein. Ist $D \equiv 2$ oder $3 \pmod{4}$, so folgt offenbar, weil ein Quadrat nur kongruent $0$ oder $1$ mod. $4$ sein kann, daß $u, v$ beide gerade, mithin $x, y$ ganz sind. Ist aber $D \equiv 1 \pmod{4}$, so folgt $u \equiv v \pmod{2}$. Wir haben also in $\alpha$ eine ganze Zahl vor uns, wenn

a) bei $D \equiv 2, 3 \pmod{4}$: $\alpha = x + y \sqrt{D}$; $x, y$ beide ganz;

Basis von $K(\sqrt{D})$ ist: $1, \sqrt{D}$; Diskriminante $d = 4D$,

b) bei $D \equiv 1 \pmod{4}$: $\alpha = g + v \frac{1 + \sqrt{D}}{2}$; $g = \frac{u - v}{2}$, $v$ ganz;

Basis von $K(\sqrt{D})$ ist: $1, \frac{1 + \sqrt{D}}{2}$; Diskriminante $d = D$.
In jedem Falle ist also, wenn $d$ Diskriminante,
\[1, \frac{d + \sqrt{d}}{2} \quad \text{eine Basis.}\]

\Pg{109}Denn diese beiden Zahlen sind ganz, und ihre Diskriminante ist gleich $d$. Wir beweisen nun den Zerlegungssatz:

\AtKey{\Here-th-t-89}\emph{Satz 89. Sei $p$ eine nicht in $d$ aufgehende rationale Primzahl. Dann zerfällt $p$ im Körper $K(\sqrt{d})$ in zwei verschiedene Primideale $\mathfrak{p}, \mathfrak{p}'$, wenn die Kongruenz}
\FA{0-45}\[x^2 \equiv d \pmod{4p} \tag{45}\]
\emph{in ganzen rationalen $x$ lösbar ist. Ist sie aber nicht lösbar, so ist $p$ Primideal in $K(\sqrt{d})$.}

Zerfällt nämlich die nicht in $d$ aufgehende Primzahl $p$ im Körper $K(\sqrt{d})$, so kann sie nur in zwei Primfaktoren $\mathfrak{p}, \mathfrak{p}'$ zerfallen, die alsdann vom 1. Grade sind. Nach Satz \Go{\Here-th-t-85}{85} ist jede ganze Zahl aus $K$ einer rationalen Zahl mod. $\mathfrak{p}$ kongruent, und daher gibt es ein ganzes rationales $r$, so daß
\[r \equiv \frac{d + \sqrt{d}}{2} \pmod{\mathfrak{p}}.\]
Hieraus folgt
\[\begin{gathered} 2r - d \equiv \sqrt{d} \pmod{2\mathfrak{p}}, \\ (2r - d)^2 \equiv d \pmod{4\mathfrak{p}}. \end{gathered}\]
Diese Kongruenz zwischen rationalen Zahlen gilt dann aber auch mod. $4p$. Also ist $x = 2r - d$ eine Lösung von \FR{0-45}{(45)}. Das Ideal
\[\mathfrak{a} = \left(p, r - \frac{d + \sqrt{d}}{2}\right),\]
ist offenbar durch $\mathfrak{p}$ teilbar und
\[\begin{aligned} \mathfrak{a} \cdot \mathfrak{a}' &= \left(p^2, p\left(r - \frac{d + \sqrt{d}}{2}\right), p\left(r - \frac{d - \sqrt{d}}{2}\right), \frac{(2r - d)^2 - d}{4}\right) \\ &= (p)\left(p, r - \frac{d - \sqrt{d}}{2}, r - \frac{d + \sqrt{d}}{2}, \frac{(2r - d)^2 - d}{4p}\right). \end{aligned}\]
Der letzte Idealfaktor ist aber $= (1)$, denn dieses Ideal enthält $p$ und die Differenz der zweiten und dritten Zahl, das ist $\sqrt{d}$, also die beiden teilerfremden Zahlen $p, d$. Daraus ergibt sich endlich
\[\mathfrak{p} = \left(p, r - \frac{d + \sqrt{d}}{2}\right); \mathfrak{p}' = \left(p, r - \frac{d - \sqrt{d}}{2}\right).\]
Diese beiden Primideale sind überdies voneinander verschieden, also teilerfremd, da $(\mathfrak{p}, \mathfrak{p}')$ die beiden teilerfremden Zahlen $p, d$ enthält.

Ist umgekehrt $x$ eine Lösung von \FR{0-45}{(45)}, so ist die Zahl
\[\omega = \frac{x + \sqrt{d}}{2}\]
\Pg{110}offenbar eine ganze Zahl, ferner $\frac{\omega}{p}$ nicht ganz, da $\left(\frac{\omega - \omega'}{p}\right)^2 = \frac{d}{p^2}$ nicht ganz ist; da also $p$ nicht in $\omega$ oder $\omega'$ aufgeht, wohl aber in dem Produkt $\omega\omega'$, so kann $p$ kein Primideal sein, zerfällt daher in $K(\sqrt{d})$ in zwei Primfaktoren, welche nach dem Obigen voneinander verschieden sind.

Ist ferner $q$ ein ungrader Primfaktor von $d$, so findet man für das Ideal
\[\begin{gathered} \mathfrak{q} = \left(q, \frac{d + \sqrt{d}}{2}\right) = \left(q, \frac{-d + \sqrt{d}}{2} + d\right) = \left(q, \frac{d - \sqrt{d}}{2}\right) = \mathfrak{q}' \\ \mathfrak{q}^2 = \mathfrak{q} \cdot \mathfrak{q}' = q\left(q, \frac{d + \sqrt{d}}{2}, \frac{d - \sqrt{d}}{2}, \frac{d(d - 1)}{4q}\right) \end{gathered}\]
$\frac{d(d - 1)}{4q}$ ist aber nach der Definition der Diskriminante $d$ sicher nicht durch $q$ teilbar, d. h. es ist zu $q$ teilerfremd, mithin ist $\mathfrak{q}^2 = q$ und $\mathfrak{q}$ das einzige in $q$ aufgehende Primideal.

Endlich ist, falls $d$ grade, auch 2 das Quadrat eines Primideals, nämlich das Quadrat von $\mathfrak{q} = (2, \sqrt{D})$ für $D \equiv 2 \pmod{4}$ oder von $\mathfrak{q} = (2, 1 + \sqrt{D})$, wenn $D \equiv 3 \pmod{4}$.

Bedenken wir nun, daß nach \Go{\Here-15}{§ 14} und weil $d \equiv 0$ oder $1 \pmod{4}$, für eine ungerade Primzahl $p$ die Lösbarkeit von \FR{0-45}{(45)} mit der Lösbarkeit von $y^2 \equiv d \pmod{p}$ gleichbedeutend ist, so können wir diese Sätze auch so formulieren:

\AtKey{\Here-th-t-90}\emph{Satz 90. Ist $p$ eine ungerade Primzahl, so zerfällt im quadratischen Körper mit der Diskriminante $d$}

\emph{$p$ in zwei verschiedene Faktoren 1. Grades, wenn $\left(\frac{d}{p}\right) = +1$;}

\emph{$p$ in zwei gleiche Faktoren 1. Grades, wenn $\left(\frac{d}{p}\right) = 0$;}

\emph{$p$ ist selbst Primideal (2. Grades), wenn $\left(\frac{d}{p}\right) = -1$.}
\emph{Die Primzahl 2 zerfällt in zwei verschiedene Faktoren, wenn $d$ ungerade und quadratischer Rest mod. 8 ist; 2 ist selbst Primideal, wenn bei ungeradem $d$ dieses Nichtrest mod. 8 ist; bei geradem $d$ wird 2 ein Quadrat.}

\setcounter{footnote}{0}\PaperStart{31}{§ 30. Zweiter Typus von Zerlegungsgesetzen für rationale Primzahlen: Zerlegung im Körper K(e²πi/m)}
\SecTitle{§~30.}{Zweiter Typus von Zerlegungsgesetzen für rationale Primzahlen: Zerlegung im Körper $K\left(e^{\frac{2\pi i}{m}}\right)$.}

Wir untersuchen jetzt die Körper der $m$\textsuperscript{ten} Einheitswurzeln, wo $m$ eine ganze rationale Zahl $> 2$ ist. Die $m$\textsuperscript{ten} Einheitswurzeln sind \Pg{111}die $m$ Wurzeln von $x^m - 1 = 0$, also ganze algebraische Zahlen. \emph{Primitive $m$\textsuperscript{te} Einheitswurzeln} sind die $\varphi(m)$ Zahlen $e^{\frac{2\pi i a}{m}}$, wo $(a, m) = 1$; diese sind nicht auch Einheitswurzeln niedrigeren Grades. Bilden wir
\[g(x) = \prod\limits_{k=1}^{m-1}(x^k - 1),\]
so ist eine Wurzel von $g(x)$ dann und nur dann auch Wurzel von $f(x) = x^m - 1$, wenn sie eine nichtprimitive $m$\textsuperscript{te} Einheitswurzel ist; folglich ist
\[F(x) = \frac{x^m - 1}{d(x)}, \quad \text{wo} \quad d(x) = (f(x), g(x)),\]
ein Polynom mit ganzen rationalen Koeffizienten, dessen sämtliche Wurzeln die $\varphi(m)$ primitiven $m$\textsuperscript{ten} Einheitswurzeln sind. Da endlich unter den primitiven $m$\textsuperscript{ten} Einheitswurzeln jede eine Potenz jeder anderen ist, so ist der \emph{Körper $K\left(e^{\frac{2\pi i}{m}}\right)$ ein \Example{27}Galoisscher Zahlkörper,} dessen Grad $h \leq \varphi(m)$ ist. (Daß der Grad genau $= \varphi(m)$, also $F(x)$ irreduzibel ist, wird in diesem Paragraphen nicht gebraucht und wird als Nebenresultat in \Go{\Here-44}{§ 43} herauskommen.)

Wir setzen $\zeta = e^{\frac{2\pi i}{m}}$ und bedenken, daß nach dem Beweise bei Satz \Go{\Here-th-t-64}{64} alle ganzen Zahlen von $k(\zeta)$ sich eindeutig in der Form
\[\omega \equiv r_0 + r_1\zeta + \cdots r_{h-1}\Sic{30}\zeta^{h-1}\]
darstellen lassen, wo die $r_i$ rationale Zahlen von der Art sind, daß ihr Nenner Teiler einer festen ganzen Zahl $D$, der Diskriminante von $F(x)$, ist.

Nun sei $p$ eine nicht in $D$ aufgehende rationale Primzahl, und $D'$ so bestimmt, daß $D'D \equiv 1 \pmod{p}$. Dann erkennen wir, daß in jeder Restklasse mod. $p$ in $k(\zeta)$ Zahlen existieren, für welche $r_0, r_1, \ldots$ sämtlich \emph{ganze rationale} Zahlen sind, denn für jedes ganze $\omega$ ist
\[\omega \equiv DD'\omega \pmod{p}\]
und $DD'r_i$ sind nach dem Obigen ganz rational. Auf Grund dieser Tatsache brauchen wir bei der Untersuchung von $p$ nicht erst eine Basis des Körpers zu konstruieren.

\emph{Hilfssatz}: Wenn die Primzahl $p$ nicht in $D \cdot m$ aufgeht, so gilt für jede ganze Körperzahl $\omega$ aus $K(\zeta)$
\[\omega^{p^f} \equiv \omega \pmod{p}.\]
Dabei ist $f$ der kleinste positive Exponent derart, daß $p^f \equiv 1 \pmod{m}$.

\Pg{112}Zum Beweise denken wir uns $\omega$ in seiner Restklasse so gewählt, daß
\[\omega = a_0 + a_1\zeta + \cdots + a_{h-1}\zeta^{h-1}\]
mit \emph{ganzen} rationalen $a_i$. Alsdann schließen wir für das ganzzahlige Polynom in $k(1)$
\[Q(x) = a_0 + a_1x + \cdots + a_{h-1}x^{h-1}\]
nach \FR{0-44}{(44)} die Funktionenkongruenz
\[Q(x)^p \equiv Q(x^p) \pmod{p}, \quad \text{allgemein} \quad Q(x)^{p^f} \equiv Q(x^{p^f}) \pmod{p}.\]
Aus dieser Funktionenkongruenz wird eine richtige Zahlkongruenz, wenn man $x$ durch die ganze algebraische Zahl $\zeta$ ersetzt, und damit ist der Hilfssatz bewiesen.

\AtKey{\Here-th-t-91}\emph{Satz 91. Geht die Primzahl $p$ nicht in $D \cdot m$ auf, so ist $p$ in $K(\zeta)$ nicht durch das Quadrat eines Primideals teilbar.}

Denn wäre etwa $\mathfrak{p}^2/p$, so wähle man eine ganze Zahl $\omega$, welche durch $\mathfrak{p}$, aber nicht durch $\mathfrak{p}^2$ teilbar ist. Aus dem Hilfssatz folgt
\[\omega^{p^f} \equiv \omega \pmod{\mathfrak{p}^2},\]
d. h. wegen $p^f \geq 2$ und daher $\omega^{p^f} \equiv 0 \pmod{\mathfrak{p}^2}$
\[\omega \equiv 0 \pmod{\mathfrak{p}^2},\]
gegen die Annahme.

\AtKey{\Here-th-t-92}\emph{Satz 92. Geht die Primzahl $p$ nicht in $D \cdot m$ auf und ist $f$ der kleinste positive Exponent, so daß $p^f \equiv 1 \pmod{m}$, so zerfällt $p$ im Körper $K(\zeta)$ in genau $e = \frac{h}{f}$ verschiedene Primfaktoren. Jeder hat den Grad $f$.}

Sei nämlich $\mathfrak{p}$ ein Primfaktor von $p$ vom Grade $f_1$. Dann ist nach \FR{0-43b}{(43)} für jedes ganze $\omega$ in $K(\zeta)$
\FA{0-46}\[\omega^{p^{f_1}} \equiv \omega \pmod{\mathfrak{p}}, \tag{46}\]
und diese Kongruenz gilt mit keinem kleineren Wert als $f_1$ für jedes ganze $\omega$. Nach dem Hilfssatz ist also $f_1 \leq f$. Andererseits folgt aus \FR{0-46}{(46)} für $\omega = \zeta$
\[\zeta^{p^{f_1}} \equiv \zeta \pmod{\mathfrak{p}}.\]
Hier muß aber $p^{f_1} \equiv 1 \pmod{m}$ sein, denn andernfalls wäre $\zeta^{p^{f_1}}$ eine von $\zeta$ verschiedene primitive $m$\textsuperscript{te} Einheitswurzel und $\zeta^{p^{f_1}} - \zeta$ wäre dann ein Faktor der Diskriminante $D$ von $F(x)$, und $\mathfrak{p}$ ein Teiler von $D$, gegen die Voraussetzung.

Aus $p^{f_1} \equiv 1 \pmod{m}$ und $f_1 \leq f$ folgt aber nach der Definition von $f$ die Gleichung $f_1 = f$.

\Pg{113}Da die konjugierten Primideale in $p$ nach Satz \Go{\Here-th-t-91}{91} nur in erster Potenz aufgehen, zerfällt nach der Bemerkung in \Go{\Here-30}{§ 29} $p$ in genau $\frac{h}{f}$ Faktoren, womit alles bewiesen ist.

Hiernach steht der Körper $K(\zeta)$ in einer engen Beziehung zu der Gruppe der Restklassen mod. $m$ im Körper $k(1)$. \emph{Primzahlen, welche derselben Restklasse mod. $m$ angehören, zerfallen in $K(\zeta)$ in genau derselben Art} --- von endlich vielen Ausnahmen abgesehen. Später in \Go{\Here-44}{§ 43} werden wir auch noch zeigen, daß der Körper $K(\zeta)$ den Grad $\varphi(m)$ hat, also denselben wie die Gruppe $\mathfrak{R}(m)$ in $k(1)$. Endlich erwähnen wir noch ohne Beweis, daß die sog. Galoissche Gruppe von $K(\zeta)$ isomorph mit der Gruppe $\mathfrak{R}(m)$ ist.

Aus diesen Gründen nennt man $K(\zeta)$ einen \textbf{Klassenkörper,} der zu der Klasseneinteilung der rationalen Zahlen in Restklassen mod. $m$ gehört.

Nun enthält $K(\zeta)$, wie die Theorie der Kreisteilung lehrt, einen oder mehrere quadratische Körper, und jeder quadratische Körper ist auch stets in einem $K(\zeta)$ enthalten. Es zeigt sich dann, daß man von den Zerlegungsgesetzen in $K(\zeta)$ auf die jedes Unterkörpers schließen kann, und so ergibt sich für die quadratischen Körper ein ganz anderes Zerlegungsgesetz, als wir im \Go{\Here-30}{vorigen Paragraphen} fanden. Der Vergleich beider liefert dann den Beweis des in \Go{\Here-17}{§ 16} erwähnten \emph{quadratischen Reziprozitätsgesetzes.}\footnote{Der Gedanke dieses durchsichtigsten Beweises des quadratischen Reziprozitätsgesetzes stammt von \emph{Kronecker}. Vgl. etwa die Darstellung dieses Beweises in \emph{Hilberts} Bericht über die Theorie der algebraischen Zahlkörper, § 122. In dem vorliegenden Buche wird dieser Beweis nicht gebracht. Wie der Zusammenhang ist, zeigt im Prinzip der Körper $K(\sqrt{-3})$ der dritten Einheitswurzeln, in welchem beide Formen des Zerlegungsgesetzes gelten.}

\setcounter{footnote}{0}\PaperStart{32}{§ 31. Gebrochene Ideale}
\SecTitle{§~31.}{\Example{34}Gebrochene Ideale.}

Wir führen jetzt gebrochene Ideale ein, Zahlsysteme, welche auch nichtganze Zahlen des Körpers enthalten dürfen, und, soweit sie nur ganze Zahlen enthalten, mit den bisherigen Idealen übereinstimmen.

\emph{Ein System $S$ von ganzen oder gebrochenen Zahlen des Körpers heiße von nun ab ein Ideal, wenn}

1. \emph{mit $\alpha$ und $\beta$ auch $\lambda\alpha + \mu\beta$ bei beliebigen ganzen $\lambda, \mu$ aus $K$ zu $S$ gehört,}

2. \emph{eine feste von $0$ verschiedene ganze Zahl $\nu$ existiert, so daß das Produkt $\nu \times$ jeder Zahl aus $S$ ganz ist.}

\Pg{114}Ideale, welche nur ganze Zahlen enthalten, mögen als \textbf{ganze Ideale} bezeichnet werden, die übrigen als \textbf{gebrochene Ideale.} Zwei Ideale heißen gleich, wenn sie genau dieselben Zahlen enthalten.

\AtKey{\Here-th-t-93}\emph{Satz 93. Jedes Ideal $\mathfrak{g}$ ist der Wertevorrat einer linearen Form}
\[\xi_1\varrho_1 + \cdots + \xi_r\varrho_r,\]
\emph{wo $\varrho_1, \ldots \varrho_r$ gewisse ganze oder gebrochene Zahlen aus $g$\Sic{31} sind, während $\xi_i$ alle ganzen Zahlen aus $K$ durchlaufen. Man schreibt $\mathfrak{g} = (\varrho_1, \ldots \varrho_r)$.}

Sei $\nu$ zu $\mathfrak{g}$ nach 2. gewählt, so bilden offenbar alle Produkte von $\nu$ mit den Zahlen aus $\mathfrak{g}$ eine ganzes\Sic{32} Ideal $\mathfrak{a} = (\alpha_1, \ldots \alpha_r)$ und dann ist $\mathfrak{g} = \left(\frac{\alpha_1}{\nu}, \ldots \frac{\alpha_r}{\nu}\right)$.

Ist $\alpha_1, \ldots \alpha_n$ eine Basis des ganzen Ideals $\mathfrak{a}$, so ist $\frac{\alpha_1}{\nu}, \ldots \frac{\alpha_r}{\nu}\Sic{33}$ offenbar eine Basis von $\mathfrak{g}$, wenn wir $\mathfrak{g}$ wieder als unendliche Abelsche Gruppe auffassen.

Das Produkt zweier Ideale $\mathfrak{g} = (\gamma_1, \ldots \gamma_r)$, $\mathfrak{r} = (\varrho_1, \ldots \varrho_s)$ wird wie bei ganzen Idealen definiert:
\[\mathfrak{g} \cdot \mathfrak{r} = (\ldots, \gamma_i\varrho_k, \ldots),\]
und diese Multiplikation ist auch wieder kommutativ und assoziativ. Jedes Ideal $\mathfrak{g} \neq (0)$ kann durch Multiplikation mit einem geeigneten ganzen Ideal $(\nu)$ zu einem ganzen Ideal, und folglich durch Multiplikation mit einem geeigneten ganzen Ideal auch zu einem Hauptideal $(\omega)$ gemacht werden.

\emph{Aus $\mathfrak{g}\mathfrak{x} = \mathfrak{g}\mathfrak{y}$ folgt $\mathfrak{x} = \mathfrak{y}$, wenn $\mathfrak{g} \neq (0)$.}

Beweis wörtlich wie bei Satz \Go{\Here-th-t-68}{68}.

\emph{Sind $\mathfrak{g}_1, \mathfrak{g}_2$ beliebige Ideale, $\mathfrak{g}_1 \neq (0)$, so gibt es genau ein $\mathfrak{x}$, so daß}
\[\mathfrak{g}_1\mathfrak{x} = \mathfrak{g}_2.\]
\emph{Man schreibt $\mathfrak{x} = \frac{\mathfrak{g}_2}{\mathfrak{g}_1}$ und nennt $\mathfrak{x}$ den \textbf{Quotienten} von $\mathfrak{g}_2$ und $\mathfrak{g}_1$, der also nur für $\mathfrak{g}_1 \neq (0)$ einen Sinn haben soll.}

Denn man wähle $\mathfrak{a} \neq (0)$ so, daß $\mathfrak{a}\mathfrak{g}_1 = (\omega)$ ein Hauptideal, also $\omega \neq 0$, und setze, wenn $\mathfrak{a}\mathfrak{g}_2 = (\varrho_1, \ldots \varrho_r)$,
\[\mathfrak{x} = \left(\frac{\varrho_1}{\omega}, \ldots \frac{\varrho_r}{\omega}\right).\]
Dann ist in der Tat $\mathfrak{a}\mathfrak{g}_2 = (\omega)\mathfrak{x} = \mathfrak{a}\mathfrak{g}_1\mathfrak{x}$, $\mathfrak{g}_2 = \mathfrak{g}_1\mathfrak{x}$, und nach dem Vorangehenden ist $\mathfrak{x}$ eindeutig bestimmt.

Die Gleichung $\frac{\mathfrak{a}}{\mathfrak{b}} = \frac{\mathfrak{c}}{\mathfrak{d}}$ ist demnach völlig gleichbedeutend mit $\mathfrak{a}\mathfrak{d} = \mathfrak{b}\mathfrak{c}$, insbesondere ist also für jedes Ideal $\mathfrak{m} \neq (0)$ \Pg{115}
\[\frac{\mathfrak{a}}{\mathfrak{b}} = \frac{\mathfrak{a}\mathfrak{m}}{\mathfrak{b}\mathfrak{m}}, \quad \frac{\mathfrak{a}}{(1)} = \mathfrak{a}, \quad \frac{\mathfrak{m}}{\mathfrak{m}} = (1).\]
Jedes Ideal läßt sich daher als Quotient von ganzen teilerfremden Idealen darstellen, die wir wie bei Zahlen als Zähler- bzw. Nennerideal bezeichnen. Insbesondere läßt sich auch jedes gebrochene Hauptideal $\omega$ als Quotient von ganzen Idealen darstellen, was wieder unter Fortlassung der Klammern durch eine Gleichung
\[\omega = \frac{\mathfrak{a}}{\mathfrak{b}},\]
ausgedrückt sei.

Auch bei gebrochenen Idealen wollen wir von \textbf{Teilbarkeit} in dem Sinne reden, daß „$\mathfrak{a}/\mathfrak{b}$“ oder „$\mathfrak{a}$ geht in $\mathfrak{b}$ auf“ bedeuten soll, daß $\frac{\mathfrak{b}}{\mathfrak{a}}$ ein ganzes Ideal ist. Wenn $\mathfrak{a}$ und $\mathfrak{b}$ ganze Ideale sind, deckt sich diese Definition mit der früheren Teilbarkeitsdefinition.

Eine Zahl $\omega$ kommt darnach dann und nur dann in einem Ideal $\mathfrak{g}$ vor, wenn $(\omega)$ durch $\mathfrak{g}$ teilbar, d. h. $\omega$ eine Zerlegung
\[(\omega) = \mathfrak{m} \cdot \mathfrak{g}\]
mit einem ganzen Ideal $\mathfrak{m}$ besitzt.

Die Zahl $1$ kommt daher in allen und nur solchen Idealen vor, welche das Reziproke eines ganzen Ideals $\mathfrak{a}$, d. h. gleich $\frac{(1)}{\mathfrak{a}}$ sind.

Ist ein Ideal $\mathfrak{g}$ als Quotient von zwei ganzen teilerfremden Idealen $\mathfrak{a}$ und $\mathfrak{b}$ dargestellt, so definieren wir die \textbf{Norm von $\mathfrak{g}$:}
\[N(\mathfrak{g}) = \frac{N(\mathfrak{a})}{N(\mathfrak{b})}, \quad \text{wenn} \quad \mathfrak{g} = \frac{\mathfrak{a}}{\mathfrak{b}}.\]
Diese Gleichung ist auch dann noch richtig, wenn $\mathfrak{a}, \mathfrak{b}$ nicht teilerfremde oder auch gebrochene Ideale sind. Auch ist wieder
\[N(\mathfrak{g}_1 \cdot \mathfrak{g}_2) = N(\mathfrak{g}_1) \cdot N(\mathfrak{g}_2).\]
Zwischen Basis und Norm besteht wieder die Beziehung:

\emph{Ist $\alpha_1, \ldots \alpha_n$ eine Basis von $\mathfrak{g}$, so ist}
\FA{0-47}\[N(\mathfrak{g}) = \left|\frac{\Delta(\alpha_1, \ldots \alpha_n)}{\sqrt{d}}\right|. \tag{47}\]
Denn sei die ganze Zahl $\nu \neq 0$ so gewählt, daß $\nu\mathfrak{g}$ ein ganzes Ideal $\mathfrak{b}$, mit der Basis $\beta_1, \ldots \beta_n$, so ist $\frac{\beta_1}{\nu}, \ldots \frac{\beta_n}{\nu}$ eine Basis von $\mathfrak{g}$ und
\[N(\mathfrak{g}) = \frac{N(\mathfrak{b})}{|N(\nu)} =\Sic{34} \left|\frac{\Delta(\beta_1, \ldots \beta_n)}{|N(\nu)|\sqrt{d}}\right| = \left|\frac{\Delta\left(\frac{\beta_1}{\nu}, \ldots \frac{\beta_n}{\nu}\right)}{\sqrt{d}}\right|.\]

\setcounter{footnote}{0}\PaperStart{33}{§ 32. Der Minkowskische Satz über lineare Formen}
\SecTitle{\Pg{116}§~32.}{Der Minkowskische Satz über lineare Formen.}

In der weiteren Entwicklung der Theorie der algebraischen Zahlen spielt nun der Größenbegriff wieder eine wesentliche Rolle, anders wie bisher, wo alles auf dem Begriff der Teilbarkeit und den formalen algebraischen Prozessen beruhte. Das wichtigste Hilfsmittel ist dabei ein Satz über die Auflösung linearer Ungleichungen durch ganze rationale Zahlen, welcher auf \emph{Dirichlet} zurückgeht und dann durch \emph{Minkowski} erheblich erweitert und verschärft wurde. Dieser Satz und sein Beweis ist ganz unabhängig von den vorangehenden Theorien. Er lautet folgendermaßen:

\AtKey{\Here-th-t-94}\emph{Satz 94. Es seien $n$ lineare homogene Ausdrücke}
\[L_p(x) = \sum\limits_{q=1}^{n} a_{pq}x_q \qquad (p = 1, 2 \ldots n)\]
\emph{mit reellen Koeffizienten $a_{pq}$ gegeben, deren Determinante $D = |a_{pq}|$ von Null verschieden ist, sowie $n$ positive Größen $\varkappa_1, \ldots \varkappa_n$, wofür}
\[\varkappa_1 \cdot \varkappa_2 \ldots \varkappa_n \geq |D|.\]
\emph{Dann gibt es stets $n$ ganze rationale Zahlen $x_1, \ldots x_n$, welche nicht sämtlich gleich $0$ sind, so daß}
\FA{0-48}\[|L_p(x)| \leq \varkappa_p. \qquad (p = 1, \ldots n) \tag{48}\]

Der Beweis verläuft nach Minkowskis zahlengeometrischem Ansatz so, daß wir zunächst die andere Frage stellen: Was folgt über die Größen $\varkappa$, wenn die $n$ Ungleichungen \FR{0-48}{(48)} keine Lösung in ganzen rationalen Zahlen $x_q \neq 0$ haben? Wir zeigen, daß dann $\varkappa_1 \cdot \varkappa_2 \ldots \varkappa_n < |D|$ sein muß.

Zu diesem Zwecke betrachten wir im Raume von $n$ Dimensionen mit den Cartesischen Koordinaten $x_1, \ldots x_n$ das Parallelotop
\[|L_p(x)| \leq \frac{\varkappa_p}{2} \qquad (p = 1, 2 \ldots n)\]
und denken uns dasselbe parallel zu sich selbst sukzessive so verschoben, daß sein Mittelpunkt, das ist der Punkt $0, \ldots 0$, auf sämtliche Gitterpunkte $g_1, \ldots g_n$ zu liegen kommt, wo die $g_i$ alle ganzen rationalen Zahlen durchlaufen. Es entstehen so die unendlich vielen Parallelotope $\Pi_{g_1, \ldots g_n}$
\[|L_p(x - g)| \leq \frac{\varkappa_p}{2}. \qquad (p = 1, \ldots n)\]
Keine zwei derselben haben einen Punkt gemein, wenn \FR{0-48}{(48)} unlös\Pg{117}bar ist. Denn wenn ein Punkt $(x)$ zu den beiden Parallelotopen $\Pi_{g_1, \ldots g_n}$ und $\Pi_{g_1', \ldots g_n'}$ gehört, so folgt aus
\[-\frac{\varkappa_p}{2} \leq L_p(x - g) \leq \frac{\varkappa_p}{2}\]
und
\[-\frac{\varkappa_p}{2} \leq L_p(x - g') \leq \frac{\varkappa_p}{2}\]
durch Subtraktion
\[|L_p(g - g')| \leq \varkappa_p,\]
d. h. \FR{0-48}{(48)} hätte die Lösung $x_q = g_q - g_q'$.

Folglich muß die Summe der Inhalte aller $\Pi$, die einem bestimmten Quadrat $|x_q| \leq L$ $(q = 1, 2 \ldots n)$ angehören, kleiner als der Inhalt $(2L)^n$ dieses Quadrates sein, woraus sofort die Behauptung folgt Um\Sic{35} das einzusehen, sei zunächst $c$ eine solche Zahl, daß die Koordinaten aller Punkte der Ausgangsfigur $\Pi_{0 \ldots 0}$ sämtlich dem Betrage nach $\leq c$ sind. Dann gehören jedenfalls alle solche $\Pi_{g_1, \ldots g_n}$ zu dem Quadrate $|x_q| \leq L + c$, wofür
\[|g_q| \leq L \qquad (q = 1, \ldots n).\]
Denn aus $|L_p(x - g)| \leq \frac{\varkappa_p}{2}$ und $|g_q| \leq L$ folgt $|x_q| = |x_q - g_q + g_q| \leq |x_q - g_q| + |g_q| \leq c + L$. Ist also $L$ eine positive ganze rationale Zahl, so gibt es $(2L + 1)^n$ derartige $\Pi_{g_1 \ldots g_n}$, ihr Gesamtinhalt ist
\[(2L + 1)^n J < (2L + 2c)^n,\]
wo $J$ der Inhalt des einzelnen $\Pi$ ist. Nach Division mit $L^n$ und Übergang zu $\lim L = \infty$ folgt
\[J \leq 1.\]
Andererseits ist
\[J = \underset{|L_p(x)| \leq \frac{\varkappa_p}{2}}{\int \cdots \int} dx_1 \ldots dx_n = \frac{1}{|D|} \underset{|y_p| \leq \frac{\varkappa_p}{2}}{\int \cdots \int} dy_1 \ldots dy_n = \frac{\varkappa_1 \varkappa_2 \ldots \varkappa_n}{|D|}.\]
Wenn also die Ungleichungen in ganzen Zahlen außer $0, \ldots 0$ nicht lösbar sind, so ist $\varkappa_1 \ldots \varkappa_n \leq |D|$. In dieser Behauptung gilt aber notwendig das Zeichen $<$. Denn aus der Unlösbarkeit für die Werte $\varkappa_1, \ldots \varkappa_n$ folgt aus Stetigkeitsgründen auch die Unlösbarkeit für genügend benachbarte größere Werte der $\varkappa$, deren Produkt also ebenfalls noch $\leq |D|$ sein muß, so daß das Produkt der ursprünglichen $\varkappa$ notwendig $< |D|$ ist.

Damit ist aber bewiesen, daß, falls das Produkt der $\varkappa$ gleich $|D|$ oder größer ist, die Ungleichungen \FR{0-48}{(48)} eine Lösung in ganzen Zahlen haben müssen.

\Pg{118}Wir werden nachher unter den $L_p(x)$ die Konjugierten einer Linearform verstehen, wobei also auch komplexe Koeffizienten zulässig sein müssen. Durch eine leichte Umformung des obigen Satzes ergibt sich in dieser Beziehung

\AtKey{\Here-th-t-95}\emph{Satz 95. Es seien $n$ lineare Formen $L_p(x) = \sum\limits_{q=1}^{n} a_{pq} x_q$ $(p = 1, \ldots n)$ mit reellen oder komplexen Koeffizienten gegeben, deren Determinante $D \neq 0$. Falls aber eine der Formen nicht reell ist, soll unter den $L_p(x)$ stets auch die zu ihr konjugiert komplexe Form vorkommen. Endlich seien $\varkappa_1, \ldots \varkappa_n$ solche positive Größen, daß $\varkappa_\alpha = \varkappa_\beta$, wenn die Formen $L_\alpha(x)$ und $L_\beta(x)$ konjugiert komplex sind. Dann gibt es ganze rationale nicht sämtlich verschwindende $x_q$, so daß}
\[|L_p(x)| \leq \varkappa_p \qquad (p = 1, \ldots n),\]
\emph{wenn}
\[\varkappa_1 \cdot \varkappa_2 \ldots \varkappa_n \geq |D|.\]

Zum Beweise ersetzen wir das System $L_p(x)$ durch dasjenige System reeller Formen $L'(x)$, welches entsteht, wenn man die reellen und imaginären Bestandteile der $L_p(x)$ für sich betrachtet: Wir nehmen $L_p'(x) = L_p(x)$, wenn $L_p(x)$ eine reelle Form ist; ist dagegen $L_\alpha(x)$ und $L_\beta(x)$ konjugiert imaginär und etwa $\alpha < \beta$, so setzen wir
\[L_\alpha'(x) = \frac{L_\alpha(x) + L_\beta(x)}{2}, \quad L_\beta'(x) = \frac{L_\alpha(x) - L_\beta(x)}{2i}\]
und definieren gleichzeitig
\[\varkappa_\alpha' = \varkappa_\beta' = \frac{\varkappa_\alpha}{\sqrt{2}},\]
dagegen
\[\varkappa_p' = \varkappa_p\]
im ersten Falle.

Das reelle Formensystem $L'$ hat nun offenbar eine Determinante $D'$ mit
\[|D'| = 2^{-r_2} |D|,\]
wenn $r_2$ die Anzahl der Paare konjugiert-komplexer Formen unter den $L_p(x)$ bedeutet. Da also $\varkappa_1' \ldots \varkappa_n' \geq |D'|$, gibt es ganze rationale Zahlen $x_q$, die nicht alle $0$ sind, so daß
\[|L_p'(x)| \leq \varkappa_p' \qquad (p = 1, \ldots n).\]
Für eine nicht reelle Form $L_\alpha(x)$ ist nun
\[|L_\alpha(x)|^2 = L_\alpha'^2(x) + L_\beta'^2(x) \leq \varkappa_\alpha'^2 + \varkappa_\beta'^2 = \varkappa_\alpha^2,\]
woraus der behauptete Satz folgt.

\setcounter{footnote}{0}\PaperStart{34}{§ 33. Idealklassen und die Klassengruppe. Ideale Zahlen}
\SecTitle{\Pg{119}§~33.}{\Example{52}Idealklassen und die Klassengruppe. Ideale Zahlen.}

Wir können jetzt das Problem in Angriff nehmen, welches wir zu Beginn der Idealtheorie in \Go{\Here-24}{§ 23} gestellt haben, nämlich untersuchen, ob sich in der dort angegebenen Art alle Ideale stets durch Zahlen, die vielleicht anderen Körpern angehören, repräsentieren lassen. Zu diesem Zwecke führen wir einen Äquivalenzbegriff und dadurch eine Klasseneinteilung aller Ideale von $K$ ein durch folgende

\emph{Definition: Zwei ganze oder gebrochene Ideale $\mathfrak{a}, \mathfrak{b}$ heißen \textbf{äquivalent,} in Zeichen}
\[\mathfrak{a} \sim \mathfrak{b},\]
\emph{wenn sie sich nur um einen Hauptidealfaktor unterscheiden, d. h. wenn es ein (ganzes oder gebrochenes) Hauptideal $(\omega) \neq (0)$ gibt, so daß}
\[\mathfrak{a} = \omega \cdot \mathfrak{b}.\]

Dieser Äquivalenzbegriff hat folgende Eigenschaften:

1. $\mathfrak{a} \sim \mathfrak{a}$.

2. Aus $\mathfrak{a} \sim \mathfrak{b}$ folgt $\mathfrak{b} \sim \mathfrak{a}$.

3. Aus $\mathfrak{a} \sim \mathfrak{b}$ und $\mathfrak{b} \sim \mathfrak{c}$ folgt $\mathfrak{a} \sim \mathfrak{c}$.

4. Aus $\mathfrak{a} \sim \mathfrak{b}$ folgt $\mathfrak{a}\mathfrak{c} \sim \mathfrak{b}\mathfrak{c}$, und wenn $\mathfrak{c} \neq (0)$, auch umgekehrt.

Die Gesamtheit aller mit einem festen $\mathfrak{a}$ äquivalenten Ideale bildet eine \textbf{Idealklasse.} Insbesondere sind alle Hauptideale $(\neq 0)$ einander äquivalent. Sie bilden die \textbf{\Example{45}Hauptklasse.}

Diese Klassen lassen sich sofort wegen 4. zu einer Abelschen Gruppe vereinigen. Versteht man nämlich unter $\mathfrak{a}, \mathfrak{b}$ irgendein Ideal resp. aus den Klassen $A, B$, so gehört nach 4. das Produkt $\mathfrak{a} \cdot \mathfrak{b}$ einer allein durch $A, B$ bestimmten Klasse an, welche nicht abhängt von der Auswahl von $\mathfrak{a}$ und $\mathfrak{b}$ innerhalb ihrer Klassen. Wir bezeichnen die Klasse von $\mathfrak{a}\mathfrak{b}$ mit $AB$, und haben damit eine Komposition der Idealklassen definiert, vermöge der sie eine (endliche oder unendliche) Abelsche Gruppe, die \textbf{Klassengruppe des Körpers $\boldsymbol{K}$,} bilden. Das Einheitselement ist dabei die Hauptklasse.

Der Übergang von den Idealen zu den Idealklassen entspricht genau dem Übergang von den Zahlen zu den Restklassen nach einem Modul. Denn die Gesamtheit der ganzen und gebrochenen Ideale von $K$, welche $\neq (0)$ sind, bildet offenbar bei Komposition durch gewöhnliche Multiplikation eine unendliche Abelsche Gruppe. (Diese hat im Sinne von \Go{\Here-12}{§ 11} eine Basis von unendlich vielen Elementen, nämlich die Gesamtheit der Primideale.) Diese Gruppe $\mathfrak{M}$ enthält als Untergruppe die Gruppe aller Hauptideale $(\neq 0)$, welche mit $\mathfrak{H}$ \Pg{120}bezeichnet sei. \emph{Und die oben definierte Klassengruppe ist offenbar die Faktorgruppe $\mathfrak{M}/\mathfrak{H}$.} Ihre Elemente sind ja die verschiedenen „Reihen“ oder Nebengruppen, welche aus sämtlichen Idealen bestehen, die sich nur um ein Element aus $\mathfrak{H}$, d. h. ein Hauptideal als Faktor unterscheiden.

Es ist eines der Hauptprobleme der höheren Arithmetik, die feinere Struktur dieser Klassengruppe zu untersuchen. Sie spielt in beinahe allen Aussagen über die Zahlen in $K$ eine wesentliche Rolle. Doch sind unsere Kenntnisse hierüber in allgemeinen Körpern noch äußerst gering. Die wichtigste allgemeine Tatsache sprechen wir in folgendem Satze aus:

\AtKey{\Here-th-t-96}\emph{Satz 96. In jeder Idealklasse von $K$ gibt es ein ganzes Ideal, dessen Norm $\leq |\sqrt{d}|$ ist. Die Anzahl der Idealklassen von $K$ ist daher endlich.}

Es sei nämlich $\mathfrak{a}$ ein ganzes Ideal aus der Klasse $B^{-1}$, wo $B$ eine beliebig gegebene Klasse ist. Bedeutet $\alpha_1, \ldots \alpha_n$ eine Basis von $\mathfrak{a}$, so gibt es nach Satz \Go{\Here-th-t-95}{95} ganze rationale, nicht sämtlich verschwindende $x_1, \ldots x_n$, so daß
\[|\omega^{(i)}| = \left|\sum\limits_{k=1}^{n} \alpha_k^{(i)} x_k\right| \leq |\sqrt[n]{\Delta}| \qquad (i = 1, \ldots n)\]
wo $\Delta = \Delta(\alpha_1, \ldots \alpha_n) = N(\mathfrak{a})\sqrt{d}$ die Determinante der $\alpha_k^{(i)}$ ist. Für das Produkt dieser Konjugierten $\omega^{(i)}$ ist also
\FA{0-49}\[|N(\omega)| \leq |\Delta| = N(\mathfrak{a}) |\sqrt{d}|. \tag{49}\]
Nun ist nach Definition $\omega$ eine ganze durch $\mathfrak{a}$ teilbare, von Null verschiedene Zahl, hat also eine Zerlegung
\[\omega = \mathfrak{a} \cdot \mathfrak{b},\]
wo $\mathfrak{b}$ ein gewisses von $0$ verschiedenes ganzes Ideal ist, welches offenbar in der zu $B^{-1}$ reziproken Klasse $B$ liegt, da ja $\mathfrak{a}\mathfrak{b} \sim (1)$. Aus \FR{0-49}{(49)} folgt dann
\FA{0-50}\[|N(\mathfrak{b})| \leq |\sqrt{d}|, \tag{50}\]
womit der erste Teil bewiesen ist.

Nun gibt es aber nur endlich viele ganze Ideale, deren Norm einen gegebenen Wert $z$ hat, denn nach \FR{0-42}{(42)} in \Go{\Here-28}{§ 27} müssen sie Teiler des Ideals $(z)$ sein. Folglich gibt es auch nur endlich viele ganze Ideale, deren Norm unterhalb einer gegebenen Schranke liegt, da ja die Normen ganze rationale Zahlen sind. Mithin gibt es nur \Pg{121}endlich viele ganze Ideale $\mathfrak{b}$, welche der Bedingung \FR{0-50}{(50)} genügen, also ist die Anzahl der verschiedenen Idealklassen in $K$ endlich.

Diese \textbf{Klassenzahl} werde fortan mit $\mathbf{h}$ bezeichnet. Als unmittelbare Folge der Endlichkeit von $h$ ergibt sich aus Satz \Go{\Here-th-t-21}{21}:

\AtKey{\Here-th-t-97}\emph{Satz 97. Die $h$\textsuperscript{te} Potenz jedes Ideals in $K$ ist ein Hauptideal.}

Und damit endlich können wir die in \Go{\Here-25}{§ 24} ausgesprochene Behauptung beweisen:

\AtKey{\Here-th-t-98}\emph{Satz 98. Zu jedem Ideal $\mathfrak{a}$ aus $K$ gibt es eine Zahl $\Alpha$, welche im allgemeinen nicht dem Körper $K$ angehört, derart, daß die Zahlen von $\mathfrak{a}$ identisch mit denjenigen Zahlen des Körpers $K$ sind, welche durch $\Alpha$ teilbar sind.}

Nach Satz \Go{\Here-th-t-97}{97} ist nämlich $\mathfrak{a}^h$ gleich einem Hauptideal $(\omega)$. Die Zahl $\Alpha = \sqrt[h]{\omega}$ hat dann die behauptete Eigenschaft. Denn ist $\alpha$ eine Zahl aus $\mathfrak{a}$, so gehört $\alpha^h$ zu $\mathfrak{a}^h$, es ist also $\frac{\alpha^h}{\omega}$ ganz und also auch $\frac{\alpha}{\sqrt[h]{\omega}} = \frac{\alpha}{\Alpha}$ ganz.

Ist umgekehrt $\alpha$ eine Körperzahl, so daß $\frac{\alpha}{\Alpha}$ ganz, so ist $\frac{\alpha^h}{\omega}$ ganz, d. h. $\frac{\alpha^h}{\mathfrak{a}^h}$ ein ganzes Ideal; wegen des Fundamentalsatzes ist also auch $\frac{\alpha}{\mathfrak{a}}$ ein ganzes Ideal, d. h. $\alpha$ kommt in $\mathfrak{a}$ vor.

Die Zahlen $\Alpha$, welche nötig sind, um alle Ideale des Körpers $K$ zu repräsentieren, lassen sich nun wegen der Gruppeneigenschaft der Idealklassen so wählen, daß sie alle einem Körper vom Relativgrad $h$ über $K$ angehören, und zwar auf folgende Art:

Als endliche Abelsche Gruppe besitzt die Klassengruppe, falls $h > 1$, eine Basis, etwa die Klassen $B_1, \ldots B_m$ resp. von den Graden $c_1, \ldots c_m$ Wählen\Sic{36} wir aus jeder dieser Klassen ein Ideal $\mathfrak{b}_q (q = 1, \ldots m)$, so ist nach Definition der Basis jedes Ideal $\mathfrak{a}$ des Körpers äquivalent genau einem Potenzprodukte
\FA{0-51}\[\mathfrak{b}_1^{x_1} \ldots \mathfrak{b}_m^{x_m}. \qquad (0 \leq x_q < c_q;\ q = 1, \ldots m) \tag{51}\]
D. h. man erhält alle Ideale $\mathfrak{g}$ (ganze und gebrochene) genau einmal, wenn man in
\FA{0-52}\[\mathfrak{g} = \varrho \mathfrak{b}_1^{x_1} \ldots \mathfrak{b}_m^{x_m} \tag{52}\]
die Zahl $\varrho$ alle nicht assoziierten Körperzahlen und die $x_q$ alle ganzen rationalen Zahlen mit den Bedingungen \FR{0-51}{(51)} durchlaufen läßt. Bestimmt man daher nach Satz \Go{\Here-th-t-98}{98} zu jedem $\mathfrak{b}_q$ die Zahl $\Beta_q$, wo
\[\Beta_q = \sqrt[c_q]{\beta_q}, \qquad \mathfrak{b}_q^{c_q} = (\beta_q),\]
\Pg{122}so ist offenbar jedem $\mathfrak{g}$ der Form \FR{0-52}{(52)} die Zahl
\FA{0-53}\[\Gamma = \varrho \Beta_1^{x_1} \ldots \Beta_m^{x_m} \tag{53}\]
derart zugeordnet, daß die Zahlen von $\mathfrak{g}$ identisch mit denjenigen Zahlen des Körpers sind, welche durch dieses $\Gamma$ teilbar sind. Lassen wir in diesem Ausdruck \FR{0-53}{(53)} $\varrho$ alle Körperzahlen, auch die assoziierten, durchlaufen, so erhalten wir ein System von Zahlen, welches man ein \textbf{\Example{101}System idealer Zahlen zu $\mathbf{K}$} nennt. Dieses zerfällt, den Idealklassen entsprechend, in $h$ Klassen idealer Zahlen. Jede einzelne Klasse enthält die Zahlen \FR{0-53}{(53)} mit demselben Exponentensystem $x_q$, und die Gesamtheit der Zahlen derselben Klasse (inkl. 0) reproduziert sich durch Addition und Subtraktion, die Gesamtheit aller idealen Zahlen, welche $\neq 0$ sind, reproduziert sich durch Multiplikation und Division. In diesem System ist jedes Ideal von $K$ im Sinne von Satz \Go{\Here-th-t-98}{98} durch eine wirkliche Zahl repräsentierbar.

Diese Darstellung hat für neuere Untersuchungen der analytischen Zahlentheorie eine besondere Bedeutung gewonnen. Es sei übrigens noch ausdrücklich bemerkt, daß der Zahlkörper $K(\Beta_1, \ldots \Beta_m)$, welcher den Relativgrad $h$ in bezug auf $K$ besitzt, im allgemeinen \emph{nicht} mit dem sog. \Example{47}Hilbertschen Klassenkörper von $K$ identisch ist.

\setcounter{footnote}{0}\PaperStart{35}{§ 34. Einheiten. Obere Grenze für die Anzahl der Grundeinheiten}
\SecTitle{§~34.}{Einheiten. Obere Grenze für die Anzahl der Grundeinheiten.}

In diesem und dem folgenden Paragraphen werden wir einen vollständigen Überblick über die in einem Körper $K$ vorhandenen Einheiten gewinnen, indem wir den nachher formulierten Fundamentalsatz von \emph{Dirichlet} beweisen. Die Existenz von im allgemeinen unendlich vielen Einheiten in $K$ ist neben der Notwendigkeit, den Idealbegriff einzuführen, das zweite wesentliche Merkmal, welches die höheren algebraischen Zahlkörper von dem Körper der rationalen Zahlen unterscheidet.

Die Menge aller Einheiten des Körpers $K$ bildet zunächst offenbar bei Komposition durch Multiplikation eine Abelsche Gruppe. Diese Gruppe aller Einheiten in $K$ heiße $\mathfrak{E}$. Als Untergruppe ist in ihr enthalten die Gruppe $\mathfrak{W}$ aller Einheitswurzeln in $K$, welche mindestens zwei Elemente, nämlich $\pm 1$ enthält.

\emph{Hilfssatz} a): Es gibt höchstens endlich viele ganze Zahlen in $K$, welche nebst sämtlichen Konjugierten dem Betrage nach eine gegebene Konstante nicht übersteigen. Haben alle Konjugierten einer ganzen Zahl in $K$ den Betrag 1, so ist sie eine Einheitswurzel.

\Pg{123}Wenn nämlich etwa für die ganze Zahl $\alpha$ in $K$ die Ungleichungen $|\alpha^{(i)}| \leq C$ gelten, für $i = 1, 2 \ldots n$, so folgt hieraus sofort für die elementarsymmetrischen Funktionen der $\alpha^{(i)}$ eine nur von $C$ und $n$ abhängige Abschätzung ihrer Beträge nach oben. Diese Funktionen haben aber ganze rationale Zahlwerte und sind die Koeffizienten der Gleichung $n$\textsuperscript{ten} Grades mit den Wurzeln $\alpha^{(i)}$; für diese Koeffizienten bestehen daher nur endlich viele Möglichkeiten, und daher gibt es nur endlich viele Gleichungen $n$\textsuperscript{ten} Grades, deren Wurzeln ganze Zahlen und gleichzeitig sämtlich $\leq C$ sind.

Ist ferner $\alpha$ eine ganze Zahl in $K$ und $|\alpha^{(i)}| = 1$, für $i = 1, \ldots n$, so gilt dasselbe für alle unendlich vielen Potenzen $\alpha^q (q = 1, 2 \ldots)$. Diese können nach dem eben Bewiesenen nicht alle verschieden sein, mithin ist eine Potenz $\alpha^q = 1$, $\alpha$ also eine Einheitswurzel.

\AtKey{\Here-th-t-99}\emph{Satz 99. Die Gruppe $\mathfrak{W}$ aller Einheitswurzeln in $K$ ist endlich, und zwar eine zyklische Gruppe von einem Grade $w \geq 2$.}

Denn da alle Einheitswurzeln nebst allen Konjugierten den Betrag 1 haben, folgt aus dem Hilfssatz die erste Behauptung. Ist ferner $p$ eine im Grade von $\mathfrak{W}$ aufgehende Primzahl, so ist die Anzahl der Lösungen von $x^p = 1$ gleich $p^1$, und daher nach Satz \Go{\Here-th-t-28}{28} die zu $p$ gehörige Basiszahl der Gruppe $\mathfrak{W}$ gleich 1, also die Gruppe zyklisch.

Zur weiteren Untersuchung führen wir eine bestimmte Numerierung der konjugierten Körper $K^{(p)}$ ein. Es sei $\vartheta$ eine den Körper $K$ erzeugende Zahl und unter den $n$ Konjugierten seien
\[\vartheta^{(1)}, \vartheta^{(2)} \ldots \vartheta^{(r_1)} \text{ reell},\]
die übrigen $2r_2$ unter den $\vartheta^{(p)}$ seien nicht reell, und zwar
\[\vartheta^{(p + r_2)} \text{ konjugiert imaginär zu } \vartheta^{(p)} \text{ für } p = r_1 + 1, \ldots r_1 + r_2.\]
Diese Numerierung überträgt sich nach \Go{\Here-20}{§ 19} auf die Konjugierten aller Zahlen in $K$, und es ist also dann auch für jede Zahl $\alpha$ aus $K$
\FA{0-54}\[\begin{aligned}{}&\alpha^{(1)}, \ldots \alpha^{(r_1)} \text{ reell} \\ &|\alpha^{(p + r_2)}| = |\alpha^{(p)}| \quad \text{für} \quad p = r_1 + 1, \ldots r_1 + r_2. \end{aligned} \tag{54}\]
Wir definieren endlich
\[\begin{aligned} e_p &= 1 \quad \text{für} \quad p = 1, 2 \ldots r_1, \\ e_p &= 2 \quad \text{für} \quad p = r_1 + 1, \ldots n, \end{aligned}\]
also
\[\sum\limits_{p=1}^{r_1 + r_2} e_p = n.\]

\Pg{124}Unser Ziel ist nun der Beweis des folgenden Fundamentalsatzes von Dirichlet:

\AtKey{\Here-th-t-100}\emph{Satz 100. Die Gruppe $\mathfrak{E}$ aller Einheiten in $K$ besitzt eine endliche Basis. Und zwar besteht diese aus genau $r = r_1 + r_2 - 1$ Elementen von unendlichem Grade, während die übrigen Basiselemente Einheitswurzeln sind.}

Das bedeutet also:

\emph{Es gibt $r + 1$ Einheiten $\zeta, \eta_1, \eta_2, \ldots \eta_r$, wobei $\zeta$ eine $w$\textsuperscript{te} Einheitswurzel, derart, daß man in der Form}
\[\varepsilon = \zeta^a \eta_1^{a_1} \ldots \eta_r^{a_r}\]
\emph{jede Einheit des Körpers genau einmal erhält, wenn $a_1, \ldots a_r$ sämtliche ganzen rationalen Zahlen, $a$ dagegen nur die Werte $0, 1, 2 \ldots w - 1$ durchläuft.} $r$ derartige Einheiten $\eta_1, \ldots \eta_r$ heißen \textbf{Grundeinheiten} des Körpers.

Zur Vorbereitung des Beweises, welcher uns in diesem und dem folgenden Paragraphen beschäftigen wird, bedenken wir, daß $k$ Einheiten $\varepsilon_1 \ldots \varepsilon_k$ von unendlichem Grade (d. h. solche, die nicht zu $\mathfrak{W}$ gehören) im Sinne der Gruppentheorie unabhängig heißen, wenn eine Relation
\FA{0-55}\[\varepsilon_1^{a_1} \varepsilon_2^{a_2} \ldots \varepsilon_k^{\alpha_k}\Sic{37} = 1 \tag{55}\]
mit ganzen rationalen $a$ nur besteht, falls alle $a_1 = \cdots = a_n = 0\Sic{38}$. Mit einer Relation \FR{0-55}{(55)} bestehen nun aber gleichzeitig auch immer die analogen für jede Konjugierte, und daher auch
\[|\varepsilon_1^{(i)}|^{a_1} |\varepsilon_2^{(i)}|^{a_2} \ldots |\varepsilon_k^{(i)}|^{a_k} = 1 \qquad (i = 1, 2 \ldots, n)\]
oder
\FA{0-56}\[\sum\limits_{m=1}^{k} a_m \log |\varepsilon_m^{(i)}| = 0. \tag{56}\]
(Dabei sind die reellen Werte der Logarithmen gemeint). Umgekehrt folgt aus dem Bestehen dieser Relationen \FR{0-56}{(56)} mit ganzen rationalen $a$ für alle $i = 1, 2 \ldots n$ nach dem Hilfssatz a) sofort, daß $\varepsilon_1, \ldots \varepsilon_k$ nicht unabhängig sein können, da alsdann die Zahl
\[\varepsilon_1^{a_1} \ldots \varepsilon_k^{a_k}\]
eine ganze Zahl von $K$ ist, die nebst sämtlichen Konjugierten den Betrag 1 besitzt; sie ist daher eine $w$\textsuperscript{te} Einheitswurzel und ihre $w$\textsuperscript{te} Potenz $= 1$.

Nun folgt aber weiter aus den $r$ Gleichungen
\FA{0-57}\[\sum\limits_{m=1}^{k} \gamma_m \log |\varepsilon_m^{(i)}| = 0 \quad \text{für} \quad i = 1, 2, \ldots r_1 + r_2 - 1 \tag{57}\]
\Pg{125}(mit irgend welchen $\gamma$) bereits die Richtigkeit dieser Gleichungen auch für die übrigen Indizes $i = r_1 + r_2, \ldots n$. Denn es ist, weil $\varepsilon_m$ eine Einheit,
\[\sum\limits_{p=1}^{r_1+r_2} e_p \log |\varepsilon_m^{(p)}| = 0 \qquad (m = 1, 2, \ldots k),\]
und daher
\[e_{r_1+r_2} \sum\limits_{m=1}^{k} \gamma_m \log |\varepsilon_m^{(r_1+r_2)}| = -\sum\limits_{p=1}^{r_1+r_2-1} e_p \sum\limits_{m=1}^{k} \gamma_m \log |\varepsilon_m^{(p)}| = 0,\]
also ist \FR{0-57}{(57)} auch richtig für $i = r_1 + r_2$ und damit wegen \FR{0-54}{(54)} für $i = 1, 2, \ldots n$. Mithin sind die $k$ Einheiten $\varepsilon_1, \ldots \varepsilon_k$ dann und nur dann unabhängig, wenn die $r$ linearen homogenen Gleichungen für $k$ Unbekannte $\gamma_1, \ldots \gamma_k$
\FA{0-58}\[\sum\limits_{m=1}^{k} \gamma_m \log |\varepsilon_m^{(i)}| = 0 \qquad (i = 1, 2, \ldots r) \tag{58}\]
keine Lösungen in ganzen rationalen $\gamma$ außer $\gamma_m = 0$ besitzen.

Und nun ergibt sich eine obere Grenze für die Anzahl $k$ von unabhängigen Einheiten durch den folgenden

\emph{Hilfssatz} b): Bestehen für die $k$ Einheiten $\varepsilon_1 \ldots \varepsilon_k$ $r$ Relationen \FR{0-58}{(58)} mit irgend welchen \emph{reellen} $\gamma_m$, die nicht alle Null sind, so bestehen stets auch $r$ solche Relationen mit ganzen \emph{rationalen} $\gamma_m$, die nicht alle Null sind.

Es genügt offenbar, das nur für solche Einheiten zu beweisen, von denen keine eine Einheitswurzel ist. Es sei nun etwa $q$ als solche Anzahl gewählt, daß zwischen den Einheiten $\varepsilon_1, \varepsilon_2, \ldots \varepsilon_{q-1}$ die $r$ Gleichungen
\[\sum\limits_{m=1}^{q-1} \alpha_m \log |\varepsilon_m^{(i)}| = 0 \qquad (i = 1, \ldots r)\]
nur mit $\alpha_1 = \cdots \alpha_{q-1}\Sic{39} = 0$ gelten, daß dagegen zwischen den $q$ Einheiten $\varepsilon_1, \ldots \varepsilon_q$ ein solches System
\FA{0-59}\[\sum\limits_{m=1}^{q} \beta_m \log |\varepsilon_m^{(i)}| = 0 \qquad (i = 1, 2, \ldots r) \tag{59}\]
mit nicht sämtlich verschwindenden reellen $\beta_1, \ldots \beta_q$ besteht. Hierbei ist also $2 \leq q \leq k$, und wegen der Annahme über $q$ ist dann notwendig $\beta_q \neq 0$, und die $q - 1$ Quotienten $\frac{\beta_1}{\beta_q}, \ldots \frac{\beta_{q-1}}{\beta_q}$ in \FR{0-59}{(59)} sind eindeutig bestimmt. Der Hilfssatz b) wird bewiesen sein, wenn wir zeigen, daß diese $q - 1$ Quotienten $\frac{\beta_m}{\beta_q}$ $(m = 1, 2 \ldots q - 1)$ rationale Zahlen sind.

\Pg{126}Setzen wir
\[\frac{\beta_m}{\beta_q} = -\alpha_m, \qquad (m = 1, 2, \ldots q - 1)\]
so handelt es sich um die $n$ Gleichungen
\FA{0-60}\[\log |\varepsilon_q^{(i)}| = \sum\limits_{m=1}^{q-1} \alpha_m \log |\varepsilon_m^{(i)}|. \qquad (i = 1, 2, \ldots n) \tag{60}\]
Wir betrachten nun überhaupt sämtliche Einheiten $\eta$, deren Logarithmen mit irgend welchen reellen $\varrho_m$ sich in der Form
\FA{0-61}\[\log |\eta^{(i)}| = \sum\limits_{m=1}^{q-1} \varrho_m \log |\varepsilon_m^{(i)}| \qquad (i = 1, 2, \ldots n) \tag{61}\]
darstellen lassen. Wenn diese Darstellung überhaupt möglich ist, sind die $\varrho_m$ zu $\eta$ (wegen der Voraussetzung über $q$) eindeutig bestimmt. Unter den hierbei auftretenden Systemen $\varrho_1, \ldots \varrho_{q-1}$ gibt es nun nur endlich viele, deren sämtliche Elemente einen Betrag $< 1$ haben, denn für die zugehörigen $\eta$ gilt
\[\left| \log |\eta^{(i)}| \right| \leq \sum\limits_{m=1}^{q-1} \left| \log |\varepsilon_m^{(i)}| \right| \qquad (i = 1, 2, \ldots n)\]
und nach Hilfssatz a) kann es nur endlich viele ganze Zahlen des Körpers mit dieser Eigenschaft geben. Die Anzahl der verschiedenen Systeme $\varrho$ mit $|\varrho_i| \leq 1$ sei etwa $H$. Andererseits hat die Menge aller in \FR{0-61}{(61)} auftretenden Systeme $(\varrho_1, \ldots \varrho_{q-1})$ folgende Eigenschaft: Mit $(\varrho_1, \ldots \varrho_{q-1})$ kommt stets auch das System
\[(N\varrho_1 - n_1, \quad N\varrho_2 - n_2, \ldots N\varrho_{q-1} - n_{q-1})\]
in dieser Menge vor, wobei $N, n_1, n_2, \ldots n_{q-1}$ beliebige ganze rationale Zahlen sind. Nun lassen sich zu jedem $N$ die $n_1, \ldots n_{q-1}$ so wählen, daß alle Zahlen $|N\varrho_i - n_i| \leq \frac{1}{2}$ sind, und für verschiedene $N$ haben die Zahlen $N\varrho_1 - n_1$ stets verschiedene Werte, wenn $\varrho_1$ irrational ist. Damit ergeben sich unendlich viele Systeme $(\varrho_1, \ldots \varrho_{q-1})$, wo alle $|\varrho_i| < 1$, entgegen dem oben Bewiesenen; also kann weder $\varrho_1$ noch $\varrho_2, \ldots \varrho_{q-1}$ irrational sein, und alle $\alpha_m$ in \FR{0-60}{(60)} sind rational, womit der Hilfssatz bewiesen ist.

Über die etwaigen in dem $\varrho_m$ auftretenden Nenner ergibt sich aber gleichzeitig, daß ein festes ganzes rationales $M \neq 0$ existiert, welches nur von $\varepsilon_1, \ldots \varepsilon_{q-1}$, aber nicht von $\eta$ in \FR{0-61}{(61)} abhängt, so daß
\[M\varrho_m \text{ ganz rational.}\]
\Pg{127}Denn hat $\varrho_1$ in gekürzter Gestalt etwa die Form $\frac{a}{b}$ mit ganzem rationalen $a, b$ $(b > 0)$, so sind unter den Zahlen $|N\varrho_1 - n_1|$ gerade $b$ untereinander verschiedene, nämlich $0, \frac{1}{b}, \ldots \frac{b-1}{b}$, welche $< 1$ sind, mithin ist $b$ nicht größer als die oben definierte Zahl $H$ aller Systeme $(\varrho_1, \ldots \varrho_{q-1})$, wo alle $|\varrho_i| < 1$, also ist $H!\varrho_1$ ganz, und es kann also $M = H!$ gewählt werden. Damit ist also bewiesen:

\emph{Hilfssatz} c): Wenn $\varepsilon_1, \ldots \varepsilon_k$ solche Einheiten sind, daß die $r$ Gleichungen
\[\sum\limits_{m=1}^{k} \gamma_m \log |\varepsilon_m^{(i)}| = 0 \qquad (i = 1, 2 \ldots, r)\]
mit reellen $\gamma_m$ nur für $\gamma_m = 0$ bestehen, so gibt es eine feste ganze rationale Zahl $M \neq 0$, derart, daß die $n$ Ausdrücke
\[\sum\limits_{m=1}^{k} \varrho_m \log |\varepsilon_m^{(i)}|\]
nur dann, falls $M\varrho_m$ eine ganze rationale Zahl ist, resp. $= \log |\eta^{(i)}|$ (für $i = 1, 2 \ldots, n$) sein können, wobei $\eta$ eine Einheit in $K$.

Aus diesen beiden Hilfssätzen b) und c) folgt aber unmittelbar, daß die Anzahl $k$ der unabhängigen Einheiten unendlich hoher Ordnung höchstens $r$ ist. Denn für $k > r$ sind die $r$ linearen homogenen Gleichungen \FR{0-58}{(58)} für die $k$ Unbekannten $\gamma_1, \ldots \gamma_k$ sicher durch reelle, nicht sämtlich verschwindende Werte zu lösen, weil die Koeffizienten reell sind.

Aus c) folgt weiter:

\emph{Hilfssatz} d). Die Gruppe $\mathfrak{E}$ aller Einheiten hat eine endliche Basis, und die Anzahl $k$ der Basiselemente unendlichen Grades ist $\leq r$.

Es seien nämlich $\varepsilon_1, \ldots \varepsilon_k$ $k$ unabhängige Einheiten unendlichen Grades, und es gebe nicht $k + 1$ unabhängige Einheiten unendlichen Grades. Dann besteht mit einem gewissen positiven ganzen rationalen $M$ nach b) und c) für jede Einheit $\eta$ in $K$ ein System von Gleichungen
\[\log |\eta^{(i)}| = \sum\limits_{m=1}^{k} \frac{g_m}{M} \log |\varepsilon_m^{(i)}| \qquad (i = 1, 2, \ldots n)\]
mit ganzen rationalen $g_m$. Hieraus folgt nach Hilfssatz a)
\[\eta^M = \varepsilon_1^{g_1} \varepsilon_2^{g_2} \ldots \varepsilon_k^{g_k} \zeta,\]
\Pg{128}wo $\zeta$ eine Einheitswurzel in $K$, d. h. eine $w$\textsuperscript{te} Einheitswurzel; daher ist mit ganzem rationalem $x$
\[\eta = \varepsilon_1^{\frac{g_1}{M}} \cdot \varepsilon_2^{\frac{g_2}{M}} \ldots \varepsilon_k^{\frac{g_k}{M}} \zeta_0^x, \quad \text{wo} \quad \zeta_0 = e^{\frac{2\pi i}{Mw}}.\]
Wir betrachten nun\footnote{Wir erinnern uns hier an die analoge Schlußweise in \Go{\Here-23}{§ 22} beim Nachweis der Existenz einer Körperbasis.} die Gesamtheit aller Potenzprodukte der $k + 1$ Zahlen
\[\Eta_1 = \varepsilon_1^{\frac{1}{M}}, \ldots \Eta_k = \varepsilon_k^{\frac{1}{M}}, \Eta_{k+1} = \zeta_0\]
bei beliebig, aber fest gewählten Wurzelwerten. Die Menge dieser Zahlen bildet eine (gemischte) Abelsche Gruppe, wofür $\Eta_1, \ldots \Eta_{k+1}$ die Basis sind. In ihr ist nach dem Vorangehenden die Gruppe $\mathfrak{E}$ aller Einheiten von $K$ als Untergruppe enthalten, und zwar als eine von endlichem Index, da die $M$\textsuperscript{te} Potenz jedes Elementes zu $\mathfrak{E}$ gehört. Also hat nach Satz \Go{\Here-th-t-34}{34} auch $\mathfrak{E}$ eine endliche Basis, und die Anzahl der Basiselemente unendlichen Grades in $\mathfrak{E}$ ist $\leq k$. Unter den Potenzprodukten dieser Basiselemente unendlichen Grades müssen aber jedenfalls die $w$\textsuperscript{ten} Potenzen aller Einheiten, also auch $\varepsilon_1^w, \ldots \varepsilon_k^w$, das sind $k$ unabhängige Einheiten, vorkommen, mithin ist die Anzahl dieser Basiselemente genau $= k$ und Hilfssatz d) damit bewiesen.

\setcounter{footnote}{0}\PaperStart{36}{§ 35. Dirichlets Satz über die genaue Anzahl der Grundeinheiten}
\SecTitle{§~35.}{Dirichlets Satz über die genaue Anzahl der Grundeinheiten.}

Zum vollständigen Beweise von Dirichlets Satz \Go{\Here-th-t-100}{100} fehlt noch der Nachweis, daß die Anzahl $k$, welche wir als $\leq r$ erkannt haben, genau gleich $r = r_1 + r_2 - 1$ ist.

Wegen $n = r_1 + 2r_2$ ist $r = \frac{n + r_1}{2} - 1$, also $r = 0$ nur, wenn $n + r_1 = 2$, d. h. $n = 2$, $r_1 = 0$ oder $n = 1$, $r_1 = 1$. Das bedeutet den Fall des imaginären quadratischen Körpers und den trivialen Fall des rationalen Zahlkörpers.

\emph{Hilfssatz} a): Wenn $r = 0$, ist die Gruppe $\mathfrak{E}$ identisch mit der endlichen Gruppe $\mathfrak{W}$ der Einheitswurzeln in $K$.

Denn im imaginären quadratischen Körper folgt aus $N(\varepsilon) = \pm 1$ sofort $\varepsilon^{(1)} \cdot \varepsilon^{(2)} = +1$, und wegen $|\varepsilon^{(1)}| = |\varepsilon^{(2)}|$ ist diese Einheit mit ihren Konjugierten vom Betrage 1, also eine Einheitswurzel.

\Pg{129}\emph{Hilfssatz} b): Wenn $r > 0$, so gibt es zu jedem Systeme nicht sämtlich verschwindender reeller $c_1, \ldots c_r$ eine solche Einheit $\varepsilon$, daß
\[L(\varepsilon) = c_1 \log |\varepsilon^{(1)}| + c_2 \log |\varepsilon^{(2)}| + \cdots + c_r \log |\varepsilon^{(r)}| \neq 0.\]
Dieser zweite wesentliche Schluß des Dirichletschen Gedankenganges beruht auf dem Minkowskischen Satz \Go{\Here-th-t-95}{95}.

Wenn nämlich $\varkappa_1, \ldots \varkappa_n$ $n$ positive Größen von der Art sind, daß
\[\begin{gathered} \varkappa_1 \cdot \varkappa_2 \ldots \varkappa_n = |\sqrt{d}|, \\ \varkappa_{p+r_2} = \varkappa_p \quad \text{für} \quad p = r_1 + 1, \ldots r_1 + r_2, \end{gathered}\]
so gibt es nach Satz \Go{\Here-th-t-95}{95} eine ganze von Null verschiedene Zahl $\alpha$ in $K$, (deren Norm also mindestens den Betrag 1 hat), so daß
\[\begin{gathered} |\alpha^{(i)}| \leq \varkappa_i \quad \text{für} \quad i = 1, 2 \ldots n, \\ 1 \leq |N(\alpha)| \leq |\sqrt{d}|. \end{gathered}\]
Hieraus folgt
\[|\alpha^{(i)}| \geq \frac{1}{|\alpha^{(1)}| \cdot |\alpha^{(2)}| \cdots |\alpha^{(i-1)}| \cdot |\alpha^{(i+1)}| \cdots |\alpha^{(n)}|} \geq \frac{\varkappa_i}{\varkappa_1 \cdots \varkappa_n} = \frac{\varkappa_i}{|\sqrt{d}|}.\]
(Hieraus läßt sich übrigens $|d| > 1$ schließen, da für $|d| = 1$ in diesen Ungleichungen überall das Gleichheitszeichen gelten müßte.) Für diese Zahl ist der Ausdruck
\[\begin{gathered} L(\alpha) = \sum\limits_{m=1}^{r} c_m \log |\alpha^{(m)}| \\ \left| L(\alpha) - \sum\limits_{m=1}^{r} c_m \log \varkappa_m \right| \leq \sum\limits_{m=1}^{r} |c_m| \log |\sqrt{d}| < A, \end{gathered}\]
wo $A$ von $\alpha$ und den $\varkappa$ unabhängig gewählt sei. Die $r$ Größen $\varkappa_1, \ldots \varkappa_r$ sind beliebig wählbare positive Zahlen, so daß man eine solche Folge von Systemen $\varkappa_1^{(h)}, \ldots \varkappa_r^{(h)}$ ($h = 1, 2, \ldots$ in inf.) finden kann, daß
\[\sum\limits_{m=1}^{r} c_m \log \varkappa_m^{(h)} = 2Ah \qquad (h = 1, 2 \ldots),\]
und für die zugehörigen $\alpha_h$ ist
\[\begin{gathered} |L(\alpha_h) - 2Ah| < A \\ A(2h - 1) < L(\alpha_h) < A(2h + 1), \end{gathered}\]
mithin
\FA{0-62}\[L(\alpha_1) < L(\alpha_2) < L(\alpha_3) \ldots \text{ in inf.}, \tag{62}\]
während gleichzeitig
\[|N(\alpha_h)| \leq |\sqrt{d}|.\]
Diese unendlich vielen Hauptideale $(\alpha_h)$, deren Norm nicht größer als $|\sqrt{d}|$ ist, können nicht alle verschieden sein; es müssen daher \Pg{130}mindestens zwei verschiedene Indizes $h$ und $m$ existieren, so daß
\[(\alpha_h) = (\alpha_m), \quad \text{also} \quad \alpha_m = \varepsilon \alpha_h,\]
wo $\varepsilon$ eine Einheit in $k$\Sic{40}. Hierfür ist dann nach \FR{0-62}{(62)}
\[\begin{gathered} L(\alpha_h) \neq L(\alpha_m) = L(\varepsilon \alpha_h) \\ L(\varepsilon) = L(\varepsilon \alpha_h) - L(\alpha_h) \neq 0, \end{gathered}\]
womit der Hilfssatz b) bewiesen ist. Daraus ergibt sich

\emph{Hilfssatz} c): Wenn $r > 0$, ist die Anzahl $k$ der unabhängigen Einheiten des Körpers genau $= r$.

Denn nach b) gibt es eine Einheit $\varepsilon_1$, so daß
\[\log |\varepsilon_1^{(1)}| \neq 0.\]
Ist sodann $r > 1$, so gibt es ebenso eine Einheit $\varepsilon_2$, so daß
\[\begin{vmatrix} \log |\varepsilon_1^{(1)}|, & \log |\varepsilon_2^{(1)}| \\ \log |\varepsilon_1^{(2)}|, & \log |\varepsilon_2^{(2)}| \end{vmatrix} \neq 0\]
usf. Wir erschließen also aus b) die Existenz von $r$ Einheiten $\varepsilon_1, \ldots \varepsilon_r$, wofür die Determinante
\[\begin{vmatrix} \log |\varepsilon_1^{(1)}|, & \ldots, & \log |\varepsilon_r^{(1)}| \\ \log |\varepsilon_1^{(2)}|, & \ldots, & \log |\varepsilon_r^{(2)}| \\ \dots & \dots & \dots \\ \log |\varepsilon_1^{(r)}|, & \ldots, & \log |\varepsilon_r^{(r)}| \end{vmatrix} \neq 0.\]
Aus dem Nichtverschwinden dieser Determinante folgt gleichzeitig, daß keine dieser Einheiten eine Einheitswurzel ist, und daß die $r$ linearen homogenen Gleichungen für $\gamma_1, \ldots, \gamma_r$
\[\sum\limits_{m=1}^{r} \gamma_m \log |\varepsilon_m^{(i)}| = 0 \qquad (i = 1, 2 \ldots, r)\]
die einzige Lösung $\gamma_1 = \gamma_2 \ldots = \gamma_r\Sic{41} = 0$ haben. Mithin ist nach den Sätzen des \Go{\Here-35}{vorigen Paragraphen} die Anzahl $k$ der unabhängigen Einheiten unendlichen Grades genau $= r$, und in Verbindung mit dem Hilfssatz d) daselbst ergibt sich daraus die Richtigkeit des Dirichletschen Einheitensatzes 100.

Nach Satz \Go{\Here-th-t-38}{38}, \Go{\Here-12}{§ 11} erkennen wir sofort, daß zwischen zwei Systemen von Grundeinheiten in $K$: $\eta_1, \ldots \eta_r$ und $\varepsilon_1, \ldots \varepsilon_r$ Gleichungen von der Form
\[\eta_m = \zeta_m \varepsilon_1^{a_{m1}} \cdot \varepsilon_2^{a_{m2}} \ldots \varepsilon_r^{a_{mr}} \qquad (m = 1, 2 \ldots, r)\]
bestehen, wo $\zeta_m$ Einheitswurzeln sind, während die $a_{mk}$ ganze ratio\Pg{131}nale Zahlen mit der Determinante $\pm 1$ sind. Der Betrag der Determinante
\[\begin{vmatrix} \log |\eta_1^{(1)}|, & \ldots & \log |\eta_r^{(1)}| \\ \dots & \dots & \dots \\ \log |\eta_1^{(r)}|, & \ldots & \log |\eta_r^{(r)}| \end{vmatrix}\]
hat daher für jedes System von Grundeinheiten von $K$ den gleichen von 0 verschiedenen Wert, dieser ist also eine Konstante des Körpers.

Man nennt den Betrag $R$ der Determinante
\[\begin{vmatrix} e_1 \log |\eta_1^{(1)}|, & \ldots & e_1 \log |\eta_r^{(1)}| \\ \dots & \dots & \dots \\ e_r \log |\eta_1^{(r)}|, & \ldots & e_r \log |\eta_r^{(r)}| \end{vmatrix} = \pm R\]
den \textbf{\Example{86}Regulator $\mathbf{R}$} des Körpers $K$.

\setcounter{footnote}{0}\PaperStart{37}{§ 36. Differente und Diskriminante}
\SecTitle{§~36.}{Differente und Diskriminante.}

Wir beschäftigen uns in diesem Paragraphen mit den tieferen Eigenschaften der Diskriminante $d$ des Körpers $K$. Bisher war $d$ ziemlich formal als Determinante einer Körperbasis definiert; wir versuchen nun eine sich auf die inneren Eigenschaften von $d$ gründende Definition zu finden, die alsdann auch den Vorzug hat, sich auf \Example{93}Relativkörper (\Go{\Here-39}{§ 38}) übertragen zu lassen.

Wir definieren zunächst als \textbf{Differente der Zahl $\alpha^{(p)}$ in $\mathbf{K}^{(p)}$} die Zahl
\[\delta(\alpha^{(p)}) = \prod\limits_{h \neq p} (\alpha^{(p)} - \alpha^{(h)}).\]
Ist $F(x)$ das Polynom $n$\textsuperscript{ten} Grades mit rationalen Koeffizienten und höchstem Koeffizienten 1, welches die $n$ Größen $\alpha^{(1)}, \ldots \alpha^{(n)}$ zu Wurzeln hat, so ist offenbar
\FA{0-63}\[\delta(\alpha) = F'(\alpha). \tag{63}\]
Hiernach ist $\delta(\alpha^{(p)})$ eine Zahl aus $K^{(p)}$, und verschwindet nach Satz \Go{\Here-th-t-54}{54} dann und nur dann, wenn $\alpha$ eine Zahl von niederem als $n$\textsuperscript{ten} Grade ist. Für die Diskriminante der Zahl $\alpha$ findet sich dann der Wert
\[d(\alpha) = \prod\limits_{n \geq i > k \geq 1} (\alpha^{(i)} - \alpha^{(k)})^2 = (-1)^{\frac{n(n-1)}{2}} N(\delta(\alpha)).\]

Nun sei ein beliebiges Ideal $\mathfrak{a}(\neq 0)$ in $K$ vorgelegt, mit der Basis $\alpha_1, \ldots \alpha_n$.

\AtKey{\Here-th-t-101}\emph{Satz 101: Die Menge der Zahlen $\lambda$ in $K$, wofür die Spur}
\FA{0-64}\[S(\lambda \alpha) = \sum\limits_{p=1}^{n} \lambda^{(p)} \alpha^{(p)} = \text{ganze Zahl} \tag{64}\]
\Pg{132}\emph{bei jeder Zahl $\alpha$ aus $\mathfrak{a}$, bildet ein Ideal $\mathfrak{m}$. Dabei ist $\mathfrak{m}\mathfrak{a}$ ein von $\mathfrak{a}$ unabhängiges, allein durch den Körper $K$ bestimmtes Ideal, welches das Reziproke eines ganzen \textbf{Ideals $\mathfrak{d}$} ist. Eine Basis von $\mathfrak{m}$ wird gebildet von den $n$ Zahlen $\beta_1, \ldots \beta_n$, welche nebst ihren Konjugierten durch die Gleichungen}
\FA{0-65}\[S(\beta_i \alpha_k) = e_{ik} \qquad (i, k = 1, 2 \ldots n) \tag{65}\]
\emph{bestimmt sind. Dabei ist $e_{ik} = 1$, wenn $i = k$, sonst $e_{ik} = 0$.}

\emph{Beweis}: Die Zahlen $\lambda$ mit der Eigenschaft \FR{0-64}{(64)} können zunächst nicht beliebig hohe Idealnenner haben. Denn die Voraussetzung ist gleichbedeutend mit $n$ Gleichungen
\[S(\lambda \alpha_k) = g_k \qquad (k = 1, 2 \ldots n),\]
wo $g_k$ ganze rationale Zahlen sind, und aus diesen $n$ linearen Gleichungen für $\lambda^{(1)}, \ldots \lambda^{(n)}$ ergeben sich diese als Quotient von zwei Determinanten; der Nenner ist die feste Determinante der $\alpha_k^{(i)}$, gleich $N(\mathfrak{a})\sqrt{d}$, der Zähler ist ein ganzzahliges Polynom der $\alpha_k^{(i)}$; mithin gibt es eine nur von den $\alpha$ abhängige ganze Zahl $\omega$, so daß $\omega \lambda$ ganz ist. Wenn ferner $\lambda_1, \lambda_2$ zu jener Menge der $\lambda$ gehören, so ist für jedes ganze $\xi_1, \xi_2$ auch
\[S((\lambda_1 \xi_1 + \lambda_2 \xi_2)\alpha) = S(\lambda_1 \xi_1 \alpha) + S(\lambda_2 \xi_2 \alpha)\]
ganz, weil auch $\xi_1 \alpha$, $\xi_2 \alpha$ zum Ideal $\mathfrak{a}$ gehören; also gehört auch $\lambda_1 \xi_1 + \lambda_2 \xi_2$ zu der Menge der $\lambda$; diese ist daher nach \Go{\Here-32}{§ 31} ein Ideal, das von $\mathfrak{a}$ abhängt und etwa $\mathfrak{m} = \mathfrak{m}(\mathfrak{a})$ heiße. Hier ist nun $\mathfrak{a}\mathfrak{m}(\mathfrak{a}) = \mathfrak{m}(1)$, also von $\mathfrak{a}$ unabhängig. Denn gehört $\lambda$ zu $\mathfrak{m}(\mathfrak{a})$, so ist für jedes ganze $\xi$ auch $S(\lambda \alpha_k \xi)$ ganz, d. h. $\lambda \alpha_k$ gehört zu $\mathfrak{m}(1)$. Wenn umgekehrt $\mu$ zu $\mathfrak{m}(1)$ gehört, und $\varrho_1, \ldots \varrho_n$ eine Basis von $\frac{1}{\mathfrak{a}}$ bedeutet, so ist $\alpha \varrho_k$ eine ganze Zahl und daher $S(\mu \varrho_k \alpha)$ ganz, d. h. die Produkte von $\mu$ mit jeder Zahl aus $\frac{1}{\mathfrak{a}}$ gehören zu $\mathfrak{m}(\mathfrak{a})$, $\mu$ gehört zu $\mathfrak{a}\mathfrak{m}(\mathfrak{a})$.

Ferner ist $\mathfrak{m}(1)$ das Reziproke eines ganzen Ideals $\mathfrak{d}$, da offenbar die Zahl 1 zu $\mathfrak{m}(1)$ gehört. Mithin ist
\[\mathfrak{m} = \mathfrak{m}(\mathfrak{a}) = \frac{1}{\mathfrak{a}\mathfrak{d}},\]
wo $\mathfrak{d}$ ein ganzes, von $\mathfrak{a}$ unabhängiges Ideal ist.

Definiert man endlich die $n^2$ Zahlen $\beta_i^{(p)}$ durch die eindeutig lösbaren Gleichungen
\FA{0-65b}\[\sum\limits_{p=1}^{n} \beta_i^{(p)} \alpha_k^{(p)} = e_{ik} \qquad (i, k = 1, 2 \ldots n) \tag{65}\]
\Pg{133}und setzt, wenn $\lambda$ \FR{0-64}{(64)} erfüllt,
\[S(\lambda\alpha_k) = g_k \qquad (k = 1, 2 \ldots n),\]
so ist auch
\[S(\lambda_0\alpha_k) = g_k \quad \text{für} \quad \lambda_0 = g_1\beta_1 + \cdots + g_n\beta_n\]
mithin
\[\lambda = \lambda_0 = g_1\beta_1 + \cdots + g_n\beta_n,\]
und die $\beta_1, \ldots \beta_n$ bilden eine Basis von $\mathfrak{m}(\mathfrak{a})$, wenn sie Zahlen aus $K$ sind. Letzteres entnimmt man entweder unmittelbar aus der Determinantendarstellung der Lösungen von \FR{0-65b}{(65)}, oder man schließt durch Multiplikation mit $\alpha_i^{(q)}$ und Summation über $i$ aus \FR{0-65b}{(65)} das gleichwertige Gleichungssystem
\[\sum\limits_{p} \alpha_k^{(p)} \sum\limits_{i} \beta_i^{(p)} \alpha_i^{(q)} = \sum\limits_{i} e_{ik} \alpha_i^{(q)} = \alpha_k^{(q)} = \sum\limits_{p} e_{pq} \alpha_k^{(p)},\]
und hieraus
\[\sum\limits_{i} \beta_i^{(p)} \alpha_i^{(q)} = e_{pq}, \; \sum\limits_{i} \beta_i^{(p)} \sum\limits_{q} \alpha_i^{(q)} \alpha_k^{(q)} = \sum\limits_{q} e_{pq} \alpha_k^{(q)}\]
oder
\[\sum\limits_{i=1}^{n} \beta_i^{(p)} S(\alpha_i\alpha_k) = \alpha_k^{(p)}.\]
Da die Koeffizienten hier auf der linken Seite jetzt rational sind, sind die $\beta_i^{(p)}$ Zahlen aus $K^{(p)}$. Damit ist Satz \Go{\Here-th-t-101}{101} bewiesen.

Für spätere Anwendungen (\Go{\Here-C8}{Kap. VIII}) formulieren wir noch besonders

\AtKey{\Here-th-t-102}\emph{Satz 102. Sind $\alpha_1, \ldots \alpha_n$ Basiszahlen des Ideals $\mathfrak{a}$, so sind die $n$ Zahlenreihen $\beta_1^{(p)}, \ldots \beta_n^{(p)}$ $(p = 1, \ldots n)$, welche durch \FR{0-65b}{(65)} definiert sind, konjugierte Zahlenreihen aus $K$, und $\beta_1, \ldots \beta_n$ bilden eine Basis von $\frac{1}{\mathfrak{a}\mathfrak{d}}$.}

Da ferner hiernach
\[\Delta^2(\beta_1, \ldots \beta_n) = \frac{1}{\Delta^2(\alpha_1, \ldots \alpha_n)} = \frac{1}{d N^2(\mathfrak{a})}\]
und nach \FR{0-47}{(47)}
\[\Delta^2(\beta_1, \ldots \beta_n) = N^2(\mathfrak{m}) \, d = \frac{d}{N^2(\mathfrak{a}\mathfrak{d})},\]
so gilt

\AtKey{\Here-th-t-103}\emph{Satz 103. Es ist $N(\mathfrak{d}) = |d|$.}

Dieses durch Satz \Go{\Here-th-t-101}{101} definierte Ideal $\mathfrak{d}$ heiße die \textbf{Differente} oder das \textbf{\Example{39}Grundideal des Körpers.}

Um nun den fundamentalen Zusammenhang zwischen dieser \Example{61}Körperdifferente und den Differenten der Zahlen in $K$ aufzudecken, haben wir die Gesamtheit der Zahlen in $K$ zu untersuchen, welche sich in der Gestalt \Pg{134}
\[G(\vartheta) = a_0 + a_1\vartheta + a_2\vartheta^2 + \cdots + a_{n-1}\vartheta^{n-1}\]
mit ganzen rationalen $a_i$ darstellen lassen. Es sei $\vartheta$ eine ganze, den Körper $K$ erzeugende Zahl. Die Menge der Zahlen $G(\vartheta)$ mit ganzen rationalen $a_i$ heiße ein \textbf{\Example{117}Zahlring} \emph{oder \Example{55}Integritätsbereich} und werde mit $\mathbf{R(\vartheta)}$ bezeichnet. Die Zahlen dieses Ringes bilden erstlich sicher einen Modul mit den $n$ Basiselementen $1, \vartheta, \vartheta^2, \ldots \vartheta^{n-1}$, zweitens aber reproduzieren sie sich auch durch Multiplikation.

\emph{Hilfssatz} a): Jede Körperzahl $\alpha$, wofür $\mathfrak{d}\alpha$ ganz ist, läßt sich in der Form
\[\alpha = \frac{\varrho}{F'(\vartheta)}\]
darstellen, wo $\varrho$ eine Zahl des Ringes $R(\vartheta)$ und $F'(\vartheta)$ wie in \FR{0-63}{(63)} die Differente von $\vartheta$ ist.

Wir betrachten zum Beweise das Polynom in $x$
\FA{0-66}\[G(x) = \sum\limits_{i=1}^{n} \alpha^{(i)} \frac{F(x)}{x - \vartheta^{(i)}}, \tag{66}\]
wo
\[F(x) = \prod\limits_{i=1}^{n} (x - \vartheta^{(i)}) = c_0 + c_1 x + \cdots + c_{n-1} x^{n-1} + c_n x^n.\]
$G(x)$ ist ein Polynom mit ganzen rationalen Koeffizienten, denn
\[\frac{F(x)}{x - \vartheta} = \frac{F(x) - F(\vartheta)}{x - \vartheta} = \sum\limits_{h=1}^{n} c_h \sum\limits_{0 \leq r \leq h-1} x^r \vartheta^{h-r-1}\]
und daher
\[G(x) = \sum\limits_{h=1}^{n} c_h \sum\limits_{0 \leq r \leq h-1} x^r S(\alpha\vartheta^{h-r-1}).\]
Weil aber $\alpha\mathfrak{d}$ nach Voraussetzung ganz ist, sind die hier auftretenden Spuren nach Satz \Go{\Here-th-t-101}{101} ganze rationale Zahlen. Setzt man in \FR{0-66}{(66)} $x = \vartheta$, so erhält man
\[\alpha = \frac{G(\vartheta)}{F'(\vartheta)},\]
wo in der Tat also $G(\vartheta)$ eine Zahl des Ringes ist.

Hieraus folgt, daß $F'(\vartheta) \cdot \alpha$ eine ganze Zahl ist, wenn $\mathfrak{d}\alpha$ ganz, also besitzt $F'(\vartheta)$ die Zerlegung
\FA{0-67}\[F'(\vartheta) = \mathfrak{d}\mathfrak{f}, \tag{67}\]
wo $\mathfrak{f}$ ein ganzes Ideal.

\emph{Hilfssatz} b): Für jede Zahl $\varrho$, welche dem Ringe $R(\vartheta)$ angehört, ist
\[S\left(\frac{\varrho}{F'(\vartheta)}\right) = \text{ganze Zahl}.\]

\Pg{135}Offenbar braucht diese Behauptung nur bewiesen zu werden für $\varrho = 1, \vartheta, \ldots \vartheta^{n-1}$, wo sie aber unmittelbar aus den sog. Eulerschen Formeln folgt:
\[\sum\limits_{i=1}^{n} \frac{\vartheta^{(i)k}}{F'(\vartheta^{(i)})} = \left\{ \begin{aligned}{}&0 \text{ für } k = 0, 1, 2 \ldots n - 2 \\ &1 \text{ für } k = n - 1. \end{aligned} \right.\]
Diese ergeben sich, wie der Vollständigkeit halber angeführt sei, aus der Lagrangeschen Interpolationsformel
\[\sum\limits_{i=1}^{n} \frac{\vartheta^{(i)k+1}}{F'(\vartheta^{(i)})} \frac{F(x)}{x - \vartheta^{(i)}} = \left\{ \begin{aligned}{}&x^{k+1} \text{ für } k = 0, 1, \ldots n - 2 \\ &x^n - F(x) \text{ für } k = n - 1, \end{aligned} \right.\]
indem man hierin $x = 0$ setzt (oder auch nach Division mit $F(x)$ nach Potenzen von $\frac{1}{x}$ entwickelt).

\AtKey{\Here-th-t-104}\emph{Satz 104. Alle Zahlen des Ideals $\mathfrak{f} = \frac{F'(\vartheta)}{\mathfrak{d}}$ gehören dem Ringe $R(\vartheta)$ an, und wenn alle Zahlen eines Ideals $\mathfrak{a}$ dem Ringe $R(\vartheta)$ angehören, so ist $\mathfrak{a}$ durch $\mathfrak{f}$ teilbar.}

Ist nämlich $\omega \equiv 0 \pmod{\mathfrak{f}}$, so ist $\alpha = \frac{\omega}{F'(\vartheta)}$ eine Zahl mit dem Nenner $\mathfrak{d}$, und nach Hilfssatz a) muß daher $\alpha F'(\vartheta)$ eine Zahl des Ringes sein, womit der erste Teil unseres Satzes bewiesen ist.

Sind umgekehrt alle Zahlen von $\mathfrak{a}$ Ringzahlen, so ist nach Hilfssatz b) $S\left(\frac{\alpha}{F'(\vartheta)}\right)$ ganz, wenn $\alpha$ alle Zahlen von $\mathfrak{a}$ durchläuft. Folglich ist nach Satz \Go{\Here-th-t-101}{101} $\frac{1}{F'(\vartheta)}$ eine Zahl des Ideals $\mathfrak{m}(\mathfrak{a}) = \frac{1}{\mathfrak{a}\mathfrak{d}}$, also
\[F'(\vartheta) = \mathfrak{d}\mathfrak{f} \quad \text{geht auf in } \mathfrak{a}\mathfrak{d}; \; \mathfrak{f}/\mathfrak{a},\]
was bewiesen werden sollte.

Dieser Satz gibt also eine neue Definition von $\mathfrak{f}$ : $\mathfrak{f}$ \emph{ist der gr. gem. T. aller Ideale in $K$, welche nur Zahlen des Ringes enthalten.} $\mathfrak{f}$ heißt der \textbf{\Example{21}Führer des Ringes.}

\emph{Hilfssatz} c): Es gibt stets Ringe $R(\vartheta)$ in $K$, deren Führer $\mathfrak{f}$ durch ein beliebig gegebenes Primideal $\mathfrak{p}$ nicht teilbar ist.

Ist nämlich $\omega$ eine ganze durch $\mathfrak{p}$, aber nicht durch $\mathfrak{p}^2$ teilbare Zahl, so stellt der Ausdruck
\FA{0-68}\[\gamma_0 + \gamma_1\omega + \gamma_2\omega^2 + \cdots + \gamma_h\omega^h \tag{68}\]
offenbar alle Restklassen mod. $\mathfrak{p}^{h+1}$ dar, wenn $\gamma_0, \ldots \gamma_h$ unabhängig von einander je ein volles Restsystem mod. $\mathfrak{p}$ durchlaufen. Es sei nun $\vartheta$ eine solche Primitivzahl mod. $\mathfrak{p}$, daß die durch $\mathfrak{p}$ teilbare Zahl
\[\omega = \vartheta^{N(\mathfrak{p})} - \vartheta \not\equiv 0 \pmod{\mathfrak{p}^2}.\]
\Pg{136}(Hat $\vartheta$ nicht die letztere Eigenschaft, so gilt das aber sicher für $\vartheta + \pi$, wenn $\pi$ eine durch $\mathfrak{p}$, aber nicht durch $\mathfrak{p}^2$ teilbare Zahl ist.) Durch Veränderung mod. $\mathfrak{p}^2$ läßt sich weiter noch erreichen, daß $\vartheta$ von allen seinen Konjugierten verschieden ist und überdies
\FA{0-69}\[\vartheta \equiv 0 \pmod{\mathfrak{a}}, \quad \text{wo } p = \mathfrak{p}^e\mathfrak{a}, \; (\mathfrak{a}, \mathfrak{p}) = 1, \tag{69}\]
$p$ die durch $\mathfrak{p}$ teilbare rationale Primzahl ist.

Lassen wir nun $\gamma_i$ in \FR{0-68}{(68)} die $N(\mathfrak{p})$ nach $\mathfrak{p}$ inkongruenten Zahlen
\[0, \vartheta, \vartheta^2 \ldots \vartheta^{N(\mathfrak{p})-1}\]
durchlaufen, so erkennen wir, daß jede Restklasse mod. $\mathfrak{p}^h$ durch eine Zahl des Ringes $R(\vartheta)$ dargestellt werden kann. Dann aber kann, wenn \FR{0-69}{(69)} gilt, der Führer $\mathfrak{f}$ dieses Ringes nicht durch $\mathfrak{p}$ teilbar sein. Denn sei
\[N(\mathfrak{d}\mathfrak{f}) = p^k a, \quad \text{wo} \quad (a, p) = 1,\]
so gibt es zunächst nach dem Obigen zu jeder ganzen Zahl $\omega$ eine Ringzahl $\varrho$ derart, daß
\[\pi = \omega - \varrho \equiv 0 \pmod{\mathfrak{p}^{ek}}.\]
Hierin ist nun $\pi a \vartheta^k$ durch $F'(\vartheta) = \mathfrak{d}\mathfrak{f}$ teilbar, wie die Zerlegung
\[\frac{\pi a \vartheta^k}{F'(\vartheta)} = \frac{\pi \vartheta^k N(\mathfrak{d}\mathfrak{f})}{\mathfrak{d}\mathfrak{f} \cdot p^k} = \frac{N(\mathfrak{d}\mathfrak{f})}{\mathfrak{d}\mathfrak{f}} \cdot \frac{\pi}{\mathfrak{p}^{ek}} \frac{\vartheta^k}{\mathfrak{a}^k}\]
und Berücksichtigung von \FR{0-69}{(69)} zeigt. Also ist nach Hilfssatz a) diese Zahl in der Form darstellbar:
\[\frac{\pi a \vartheta^k}{F'(\vartheta)} = \frac{\varrho_1}{F'(\vartheta)}, \quad \text{also} \quad \pi = \frac{\varrho_1}{a \vartheta^k},\]
wobei $\varrho_1$ eine Zahl aus $R(\vartheta)$ ist. Dann aber ist
\[a\vartheta^k\omega = a\vartheta^k(\varrho + \pi) = a\vartheta^k\varrho + \varrho_1\]
ebenfalls eine Zahl des Ringes, also enthält das (durch $\mathfrak{p}$ nicht teilbare) Ideal $a\vartheta^k$ nur Ringzahlen, ist daher nach Satz \Go{\Here-th-t-104}{104} durch $\mathfrak{f}$ teilbar; mithin ist auch $\mathfrak{f}$ durch $\mathfrak{p}$ nicht teilbar. Daraus ergibt sich sofort der Hauptsatz dieser Theorie:

\AtKey{\Here-th-t-105}\emph{Satz 105. Der größte gemeinsame Teiler der Differenten $\delta(\vartheta)$ aller ganzen Zahlen $\vartheta$ in $K$ ist gleich der Differente $\mathfrak{d}$ des Körpers.}

Es ist eine bemerkenswerte Tatsache, daß im Gegensatz zur Differente die Körperdiskriminante $d$ zwar gemeinsamer Teiler der Diskriminanten $d(\vartheta)$ aller ganzen Zahlen $\vartheta$ in $K$ ist, aber nicht notwendig der größte gemeinsame Teiler derselben zu sein braucht.\footnote{\emph{R. Dedekind}, Über den Zusammenhang zwischen der Theorie der Ideale und der Theorie der höheren Kongruenzen --- und: Über die Diskriminanten endlicher Körper, Abh. d. K. Ges. d. Wiss. zu Göttingen 1878 und 1882, sowie die späteren Arbeiten von \emph{Hensel} in Crelles Journal, Bd. 105 (1889) und Bd. 113 (1894).}

\setcounter{footnote}{0}\PaperStart{38}{§ 37. Relativkörper. Beziehungen zwischen Idealen in verschiedenen Körpern}
\SecTitle{\Pg{137}§~37.}{Relativkörper. Beziehungen zwischen Idealen in verschiedenen Körpern.}

Wir wenden uns jetzt der Frage zu, wie sich die im Vorangehenden entwickelten Begriffsbildungen modifizieren, falls der Körper $K$ nicht relativ zu $k(1)$, sondern zu irgendeinem algebraischen Zahlkörper $k$ betrachtet wird, der ein Unterkörper von $K$ ist. In $k$ wie in $K$ gilt natürlich die bisherige Idealtheorie. Läßt sich nun zwischen den Idealen aus $K$ und aus $k$ eine Beziehung herstellen?

Wir verabreden, durch große Buchstaben Elemente (Zahlen oder Ideale) aus $K$ anzudeuten, während kleine Buchstaben stets Elemente aus $k$ bezeichnen. Es habe $K$ den Relativgrad $m$ in bezug auf $k$ (vgl. \Go{\Here-21}{§ 20}, Satz \Go{\Here-th-t-59}{59}), während die Grade von $K$ und $k$ in bezug auf den rationalen Zahlkörper gleich $N$ resp. $n$ seien. Dann ist
\[N = n \cdot m.\]

Ferner definieren $q$ beliebige Zahlen $\alpha_1, \ldots \alpha_q$ aus $k$ ein Ideal in $K$ und ein Ideal in $k$, nämlich die beiden mit $(\alpha_1, \ldots \alpha_q)$ zu bezeichnenden Ideale, die wir etwa als
\FA{0-70}\[\mathfrak{a} = (\alpha_1, \ldots \alpha_q)_k \quad \text{und} \quad \mathfrak{A} = (\alpha_1, \ldots \alpha_q)_K \tag{70}\]
unterscheiden. Gehört nun eine Zahl $\beta$ zu $\mathfrak{a}$, so gehört sie natürlich auch zu $\mathfrak{A}$; hier gilt nun auch die Umkehrung:

\emph{Hilfssatz} a): Gehört $\beta$ zu $\mathfrak{A}$, wobei \FR{0-70}{(70)} gelte, so gehört es auch zu $\mathfrak{a}$.

Denn besteht eine Gleichung
\[\beta = \sum\limits_{h} \Gamma_h \alpha_h\]
mit ganzen $\Gamma_h$ aus $K$, so bestehen auch die relativ-konjugierten
\[\beta = \sum\limits_{h} \Gamma_h^{(i)} \alpha_h; \qquad (i = 1, 2 \ldots m)\]
und durch Multiplikation folgt
\[\beta^m = \prod\limits_{i=1}^{m} (\sum\limits_{h} \Gamma_h^{(i)} \alpha_h).\]
Hierin ist nun offenbar für unbestimmte $x_1, \ldots x_q$ der Ausdruck
\FA{0-71}\[\prod\limits_{i=1}^{m} (\sum\limits_{h=1}^{q} \Gamma_h^{(i)} x_h) = \sum\limits_{n_1, \ldots n_q} \gamma_{n_1 n_2 \cdots n_q} x_1^{n_1} x_2^{n_2} \ldots x_q^{n_q} \tag{71}\]
ein homogenes Polynom von $x_1, \ldots x_q$ von den Dimension\Sic{42} $m$:
\[n_1 + n_2 + \cdots + n_q = m,\]
\Pg{138}dessen Koeffizienten $\gamma$ als symmetrische ganze Ausdrücke in den $\Gamma_h^{(i)}$ ganze Zahlen aus $k$ sind. Für $x_h = \alpha_h$ $(h = 1, 2 \ldots q)$ ist daher \FR{0-71}{(71)} eine Zahl aus dem Ideal $\mathfrak{a}^m$, mithin ist $\frac{\beta^m}{\mathfrak{a}^m}$ ganz, also auch $\frac{\beta}{\mathfrak{a}}$, d. h. $\beta$ kommt in $\mathfrak{a}$ vor.

Haben wir also ein weiteres Paar nach \FR{0-70}{(70)} zugeordneter Ideale:
\[\mathfrak{b} = (\beta_1, \ldots \beta_s)_k \quad \text{und} \quad \mathfrak{B} = (\beta_1, \ldots \beta_s)_K\]
so gilt

\emph{Hilfssatz} b): Wenn $\mathfrak{a} = \mathfrak{b}$, so ist $\mathfrak{A} = \mathfrak{B}$ und umgekehrt.

Die erste Hälfte ist selbstverständlich. Ist aber $\mathfrak{A} = \mathfrak{B}$, so gehört jedes $\beta$ zu $\mathfrak{A}$ und nach Hilfssatz a) dann auch zu $\mathfrak{a}$, ebenso jedes $\alpha$ zu $\mathfrak{B}$, also auch zu $\mathfrak{b}$, mithin ist $\mathfrak{a} = \mathfrak{b}$.

Man ordne jetzt jedem Ideal $\mathfrak{a}$ in $k$ ein Ideal $\mathfrak{A}$ in $K$ durch folgende Vorschrift zu: Man setze $\mathfrak{a} = (\alpha_1, \ldots \alpha_q)_k$ und definiere $\mathfrak{A} = (\alpha_1, \ldots \alpha_q)_K$. Diese Vorschrift liefert wegen des Hilfssatzes b) ein durch $\mathfrak{a}$ (unabhängig von der Darstellung von $\mathfrak{a}$) völlig bestimmtes Ideal $\mathfrak{A}$, und zwar gelangt man auf diese Art offenbar zu jedem solchen Ideal in $K$, das sich als gr. gem. Teiler von Zahlen aus dem Grundkörper darstellen läßt. Diese Zuordnung, ausgedrückt durch das Zeichen
\FA{0-72}\[\mathfrak{a} \rightleftarrows \mathfrak{A}, \tag{72}\]
ist dann nach Hilfssatz b) aber auch umkehrbar eindeutig. Mithin gilt

\AtKey{\Here-th-t-106}\emph{Satz 106: Durch \FR{0-72}{(72)} wird zwischen allen Idealen aus $k$ einerseits und allen Idealen aus $K$ andererseits, welche sich als gr. gem. Teiler von Zahlen aus $k$ darstellen lassen, eine derartige umkehrbar eindeutige Beziehung hergestellt, daß für eine beliebige Zahl $\alpha$ aus $k$ stets die beiden Aussagen}
\[\text{„}\alpha \text{ \emph{gehört zu} } \mathfrak{a}\text{“} \quad \text{\emph{und}} \quad \text{„}\alpha \text{ \emph{gehört zu} } \mathfrak{A}\text{“}\]
\emph{nur gleichzeitig richtig sind, falls \FR{0-72}{(72)} besteht. Überdies ist auch}
\[\mathfrak{a}\mathfrak{b} \rightleftarrows \mathfrak{A}\mathfrak{B}, \quad \text{\emph{wenn}} \quad \mathfrak{a} \rightleftarrows \mathfrak{A} \quad \text{\emph{und}} \quad \mathfrak{b} \rightleftarrows \mathfrak{B}.\]

\emph{Definition: Zwei durch \FR{0-72}{(72)} verknüpfte Ideale nennen wir daher einander gleich, und sagen, das Ideal $\mathfrak{A}$ aus $K$ liege im Körper $k$.}

Da die Beziehung „$=$“ zwischen Idealen verschiedener Körper noch nicht definiert ist, enthält diese Definition keinen Widerspruch mit früheren Festsetzungen. Es gelten wegen Satz \Go{\Here-th-t-106}{106} folgende Regeln:

\Pg{139}1. Aus $\mathfrak{a} = \mathfrak{A}$ und $\mathfrak{a} = \mathfrak{b}$ folgt $\mathfrak{b} = \mathfrak{A}$.

2. Aus $\mathfrak{a} = \mathfrak{A}$ und $\mathfrak{b} = \mathfrak{A}$ folgt $\mathfrak{a} = \mathfrak{b}$.

3. Aus $\mathfrak{a} = \mathfrak{A}$ und $\mathfrak{A} = \mathfrak{B}$ folgt $\mathfrak{a} = \mathfrak{B}$.

4. Aus $\mathfrak{a} = \mathfrak{A}$ und $\mathfrak{b} = \mathfrak{B}$ folgt $\mathfrak{a}\mathfrak{b} = \mathfrak{A}\mathfrak{B}$.

5. Aus $\mathfrak{a}^p = \mathfrak{A}^p$ folgt $\mathfrak{a} = \mathfrak{A}$ ($p$ ganz rational).

Der Sinn dieser Aussagen ist der, daß die Beziehung „$=$“ zwischen Idealen in verschiedenen Körpern eine Verallgemeinerung der schon definierten, ebenfalls durch das Zeichen „$=$“ angedeuteten Beziehung zwischen Idealen desselben Körpers ist.

Durch obige Definition wird also entschieden, ob zwei Symbole
\[(\alpha_1, \ldots, \alpha_q) \text{ in } k, \quad (\Alpha_1, \ldots, \Alpha_s) \text{ in } K\]
als gleich zu bezeichnen sind oder nicht. Dabei ist $K$ als \Example{73}Oberkörper von $k$ gedacht. Die beiden Symbole können aber unter Umständen bereits in einem Unterkörper $K'$ von $K$ einen Sinn haben, und nun wollen wir sehen, ob man aus der Gleichheit in dem einen Körper auch die im anderen Körper erschließen kann.

Dies ist in der Tat der Fall. Wenn nämlich $K'$ ein Oberkörper von $k$, aber ein Unterkörper von $K$ ist und wenn die $\Alpha$ bereits zu $K'$ gehören, so folgt aus
\FA{0-73}\[(\alpha_1, \ldots, \alpha_q)_{K'} = (\Alpha_1, \ldots, \Alpha_s)_{K'} \tag{73}\]
offenbar sofort auch
\[(\alpha_1, \ldots, \alpha_q)_K = (\Alpha_1, \ldots, \Alpha_s)_K.\]
Ist aber umgekehrt diese letzte Gleichung richtig, so ist nach dem zweiten Teil von Hilfssatz b), angewandt auf den Oberkörper $K$ von $K'$, auch in $K'$ die Gleichung \FR{0-73}{(73)} richtig.

Danach definiert also das Symbol $(\alpha_1, \ldots, \alpha_q)$ in jedem Körper, in welchem es überhaupt einen Sinn hat, das gleiche Ideal. Und wir können jetzt von zwei Idealen $\mathfrak{a}_1$, $\mathfrak{a}_2$, welche als gr. gem. Teiler von Zahlen resp. aus zwei beliebigen Körpern $k_1$, $k_2$ definiert sind, entscheiden, ob sie gleich sind oder nicht. Man gehe nämlich in irgendeinen Körper $K$ über, welcher sowohl $k_1$ als auch $k_2$ enthält, und stelle fest, ob im Körper $K$ diese beiden gr. gem. Teiler gleich sind oder nicht, im Sinne unserer allerersten Definition der Gleichheit von Idealen (\Go{\Here-25}{§ 24}). Das Resultat ist in allen Körpern $K$ dasselbe. Wir brauchen daher bei der Bezeichnung $\mathfrak{a} = (\alpha_1, \ldots \alpha_q)$ keinen Bezug auf einen bestimmten Körper zu nehmen. Wegen der Regel 4) ist auch das Produkt zweier Ideale $\mathfrak{a}$, $\mathfrak{b}$ ein allein durch \Pg{140}$\mathfrak{a}$, $\mathfrak{b}$ vollständig bestimmtes Ideal, das gleiche gilt für den Quotienten und den gr. gem. Teiler.

Insbesondere ist also die Aussage: „Die ganzen algebraischen Zahlen $\alpha_1, \ldots, \alpha_q$ sind teilerfremd (haben den gr. gem. Teiler $(1)$)“ unabhängig von der Bezugnahme auf einen speziellen Zahlkörper, und ist äquivalent mit der Aussage: Es gibt ganze algebraische Zahlen $\lambda_1, \ldots, \lambda_q$, wofür
\[\lambda_1 \alpha_1 + \cdots + \lambda_q \alpha_q = 1.\]
Es ist dann eine bemerkenswerte Tatsache, die unmittelbar aus unsern Festsetzungen folgt, daß, wenn überhaupt ganze $\lambda$ mit dieser Eigenschaft existieren, sie stets aus demjenigen Zahlkörper gewählt werden können, der durch $\alpha_1, \ldots, \alpha_q$ erzeugt wird.

Hervorzuheben ist aber, daß ein Ideal $\mathfrak{a}$ dadurch bestimmte Zahlkörper auszeichnet, daß $\mathfrak{a}$ im allgemeinen nicht in jedem Zahlkörper liegt, im Sinne der obigen Definition. Z. B. gilt
\[\mathfrak{a} = (5, \sqrt{10}) = (\sqrt{5}),\]
weil das Quadrat gleich $(5)$ ist. $\mathfrak{a}$ gehört also z. B. den beiden quadratischen Zahlkörpern $k(\sqrt{10})$ und $k(\sqrt{5})$ an, aber nicht dem Körper $k(1)$.

Die Eigenschaft, Primideal zu sein, kommt einem Ideal erst mit Bezug auf einen bestimmten Körper zu, in welchem es liegt.

Wenn wir nun diese Begriffe mit den Sätzen aus \Go{\Here-34}{§ 33} über ideale Zahlen in Verbindung bringen, ergibt sich folgendes: Ist $\mathfrak{a}$ ein Ideal in $k$ und $\mathfrak{a}^h$ gleich dem Hauptideal $(\omega)$ in $k$, so hat die Gleichung
\[\mathfrak{a} = (\sqrt[h]{\omega})\]
vermöge unserer jetzigen Festsetzungen einen Sinn, und zwar ist es eine richtige Gleichung. Ist weiter die Zahl $\Alpha$ im System der idealen Zahlen zu $k$ dem Ideal $\mathfrak{a}$ zugeordnet, so ist ebenfalls $\mathfrak{a} = (\Alpha)$. Die Gesamtheit der idealen Zahlen gehört einem Körper vom Relativgrade $h$ über $k$ an, und diese Tatsache läßt sich dann auch so ausdrücken: Ist $h$ die Klassenzahl von $k$, so gibt es einen Relativkörper vom Relativgrad $h$ über $k$, in welchem alle Ideale von $k$ Hauptideale werden. Der Relativkörper ist durch diese Forderung übrigens nicht etwa eindeutig bestimmt. Auch braucht seine Klassenzahl nicht 1 zu sein.

\setcounter{footnote}{0}\PaperStart{39}{§ 38. Relativnormen von Zahlen und Idealen. Relativdifferente und Relativdiskriminante}
\SecTitle{\Pg{141}§~38.}{\Example{94}Relativnormen von Zahlen und Idealen. \Example{90}Relativdifferente und Relativdiskriminante.}

Ist $\Alpha$ irgendeine Zahl aus $K$ und sind ihre Relativkonjugierten in bezug auf $k$ $\Alpha^{(i)}$ $(i = 1, \ldots m)$, so heißen
\[\begin{aligned} S_k(\Alpha) &= \Alpha^{(1)} + \Alpha^{(2)} + \cdots + \Alpha^{(m)} \\ N_k(\Alpha) &= \Alpha^{(1)} \cdot \Alpha^{(2)} \cdots \Alpha^{(m)} \end{aligned}\]
die \textbf{Relativspur} bzw. \textbf{Relativnorm} von $\Alpha$ (in bezug auf $k$). Sie sind Zahlen aus $k$. Bedeuten $S$ und $s$ die Spuren in $K$ und in $k$ in bezug auf $k(1)$, ebenso $N$ und $n$ die Normen in $K$ und $k$, so gilt nach Satz \Go{\Here-th-t-59}{59}
\FA{0-74}\[S(\Alpha) = s(S_k(\Alpha)); \quad N(\Alpha) = n(N_k(\Alpha)). \tag{74}\]
Die Zahl
\[\delta_k(\Alpha^{(q)}) = \prod\limits_{i=1,\, i \neq q}^{m} (\Alpha^{(q)} - \Alpha^{(i)})\]
heißt die \textbf{Relativdifferente} von $\Alpha^{(q)}$ im Körper $K^{(q)}$ in bezug auf $k$; sie ist eine Zahl aus dem Körper $K^{(q)}$. Wenn
\[\Phi(x) = \prod\limits_{i=1}^{m} (x - \Alpha^{(i)}) = x^m + \alpha_1 x^{m-1} + \cdots + \alpha_{m-1} x + \alpha_m\]
(wo die $\alpha_r$ offenbar Zahlen in $k$), so ist
\[\delta_k(\Alpha) = \Phi'(\Alpha).\]
Das Produkt
\[\begin{aligned} d_k(\Alpha) &= \prod\limits_{1 \leq i < q \leq m} (\Alpha^{(i)} - \Alpha^{(q)})^2 = (-1)^{\frac{m(m-1)}{2}} \prod\limits_{i=1}^{m} \Phi'(\Alpha^{(i)}) \\ &= (-1)^{\frac{m(m-1)}{2}} N_k(\delta_k(\Alpha)) \end{aligned}\]
heißt die \textbf{Relativdiskriminante} von $\Alpha$; sie ist eine Zahl in $k$.

Ist $\mathfrak{A}$ ein Ideal in $K$, so entsteht daraus das relativkonjugierte Ideal $\mathfrak{A}^{(i)}$, indem man jede Zahl $\Alpha$ aus $\mathfrak{A}$ durch $\Alpha^{(i)}$ ersetzt. Offenbar ist für zwei Ideale $\mathfrak{A}, \mathfrak{B}$
\[(\mathfrak{A} \cdot \mathfrak{B})^{(i)} = \mathfrak{A}^{(i)} \cdot \mathfrak{B}^{(i)}.\]

\emph{Definition:} \textbf{Relativnorm von $\mathfrak{A}$} in bezug auf $k$ heißt das Ideal
\[N_k(\mathfrak{A}) = \mathfrak{A}^{(1)} \cdot \mathfrak{A}^{(2)} \cdots \mathfrak{A}^{(m)}.\]
Dabei ist $N_k(\mathfrak{A}\mathfrak{B}) = N_k(\mathfrak{A}) \cdot N_k(\mathfrak{B})$.

\AtKey{\Here-th-t-107}\emph{Satz 107. Das Ideal $N_k(\mathfrak{A})$ ist ein Ideal in $k$. Wenn $k$ der rationale Zahlkörper, so ist $N_k(\mathfrak{A}) = (N(\mathfrak{A}))$.}

\Pg{142}Denn sei zunächst ein ganzes Ideal $\mathfrak{A} = (\Alpha_1, \ldots, \Alpha_s)$ vorgelegt, wo die $\Alpha$ Zahlen aus $K$, so ist nach \Go{\Here-29}{§ 28} für irgendwelche Variable $u_1, \ldots u_s$ der Inhalt der konjugierten Polynome
\[F^{(i)}(u) = \Alpha_1^{(i)} u_1 + \cdots + \Alpha_s^{(i)} u_s\]
gleich $\mathfrak{A}^{(i)}$. Nach Satz \Go{\Here-th-t-87}{87} ist daher
\[\mathfrak{A}^{(1)} \cdots \mathfrak{A}^{(m)} = I(F^{(1)}) \cdots I(F^{(m)}) = I(F^{(1)} \cdots F^{(m)}).\]
Das Polynom
\[Q(u) = F^{(1)} \cdot F^{(2)} \cdots F^{(m)}\]
ist aber offenbar ein Polynom in $k$, also $I(Q)$ ein Ideal in $k$. Damit ist die erste Hälfte von Satz \Go{\Here-th-t-107}{107} bewiesen, wenn wir noch bedenken, daß jedes Ideal als Quotient zweier ganzen Ideale darstellbar ist, und nach Definition
\[N_k\left(\frac{\mathfrak{A}}{\mathfrak{B}}\right) = \frac{N_k(\mathfrak{A})}{N_k(\mathfrak{B})}.\]
Zum Beweise des zweiten Teiles von Satz \Go{\Here-th-t-107}{107} sei etwa $h$ die Klassenzahl von $K$; alsdann ist $\mathfrak{A}^h = (\Alpha)$, wo $\Alpha$ eine gewisse Zahl aus $K$, und
\[N_k(\mathfrak{A})^h = N_k(\mathfrak{A}^h) = N((\Alpha)) = (N(\Alpha)).\]
Wegen
\[\pm N(\Alpha) = N(\mathfrak{A}^h) = N(\mathfrak{A})^h = a^h, \quad \text{wo} \quad a = N(\mathfrak{A}),\]
ist daher
\[N_k(\mathfrak{A})^h = (a)^h, \quad N_k(\mathfrak{A}) = (a).\]
Damit ist jetzt Satz \Go{\Here-th-t-88}{88} von \Go{\Here-30}{§ 29}, welcher dort nur für Galoissche Zahlkörper bewiesen wurde, für jeden Zahlkörper als richtig erkannt, und gleichzeitig hat die Bezeichnung „Norm von $\mathfrak{A}$“ für die Anzahl der Restklassen mod. $\mathfrak{A}$ ihre Rechtfertigung erhalten.

\AtKey{\Here-th-t-108}\emph{Satz 108. Zu jedem Primideal $\mathfrak{P}$ von $K$ gibt es genau ein Primideal $\mathfrak{p}$ in $k$, welches durch $\mathfrak{P}$ teilbar ist. Es ist dann}
\[N_k(\mathfrak{P}) = \mathfrak{p}^{f_1},\]
\emph{wo $f_1$ eine natürliche Zahl $\leq m$ ist. $f_1$ heißt der \textbf{Relativgrad von $\mathfrak{P}$ in bezug auf $k$.} $\mathfrak{p}$ zerfällt in $K$ in höchstens $m$ Faktoren.}

Nach Satz \Go{\Here-th-t-107}{107} ist nämlich $N_k(\mathfrak{P})$ ein Ideal in $k$, welches nach Definition durch $\mathfrak{P}$ teilbar ist. Zerlegt man $N_k(\mathfrak{P})$ in seine Primfaktoren in $k$, so muß nach dem Fundamentalsatz $\mathfrak{P}$ in mindestens einem dieser Primideale aus $k$ aufgehen. Ginge $\mathfrak{P}$ in zwei verschiedenen Primidealen $\mathfrak{p}_1, \mathfrak{p}_2$ aus $k$ auf, so müßte es auch ein Teiler von $(\mathfrak{p}_1, \mathfrak{p}_2) = 1$ sein, was aber nicht der Fall sein kann. Es gibt \Pg{143}also genau ein Primideal $\mathfrak{p}$ in $k$, welches durch $\mathfrak{P}$ teilbar ist. Ist die Zerlegung von $\mathfrak{p}$ in Primideale in $K$ etwa
\[\mathfrak{p} = \mathfrak{P}_1 \cdot \mathfrak{P}_2 \cdots \mathfrak{P}_v,\]
so folgt für die Relativnorm
\[N_k(\mathfrak{P}_1) \cdot N_k(\mathfrak{P}_2) \cdots N_k(\mathfrak{P}_v) = N_k(\mathfrak{p}) = \mathfrak{p}^m.\]
Jeder Faktor links ist nach dem vorigen Satz ein Ideal in $k$ und muß wegen dieser Gleichung offenbar eine Potenz von $\mathfrak{p}$ sein:
\[N_k(\mathfrak{P}_i) = \mathfrak{p}^{f_i} \quad \text{und} \quad f_1 + f_2 + \cdots f_v = m; \quad \text{also} \quad f_i \leq m \quad \text{und} \quad v \leq m.\]

\AtKey{\Here-th-t-109}\emph{Satz 109. Bezeichnet $N$ die Norm in $K$, $n$ die Norm in $k$, so ist für jedes Ideal $\mathfrak{A}$ in $K$}
\[N(\mathfrak{A}) = n(N_k(\mathfrak{A})).\]

Diese Behauptung folgt zunächst unmittelbar nach \FR{0-74}{(74)} für jede Zahl $\Alpha$ in $K$. Nach Satz \Go{\Here-th-t-107}{107} oder auch durch Betrachtung des Hauptideals $\mathfrak{A}^h$ ergibt sich die Richtigkeit auch für jedes Ideal in $K$.

\AtKey{\Here-th-t-110}\emph{Satz 110. Ist der Relativgrad des Primideals $\mathfrak{P}$ gleich $1$, so ist jede Zahl aus $K$ nach dem Modul $\mathfrak{P}$ einer Zahl aus $k$ kongruent.}

Denn nach Satz \Go{\Here-th-t-108}{108} ist $N(\mathfrak{P}) = n(\mathfrak{p})^{f_1}$; also ist für $f_1 = 1$ die Anzahl der Restklassen mod. $\mathfrak{P}$ in $K$ gleich der Anzahl der Restklassen mod. $\mathfrak{p}$ in $k$. Wenn aber eine Zahl $\alpha$ aus $k$ durch $\mathfrak{P}$ teilbar ist, so ist $(\alpha, \mathfrak{p})$ mindestens durch $\mathfrak{P}$ teilbar, folglich $\neq (1)$, also als Ideal in $k$ notwendig $= \mathfrak{p}$; mithin ist ein System mod. $\mathfrak{p}$ inkongruenter Zahlen aus $k$ auch mod. $\mathfrak{P}$ inkongruent und folglich gibt es $n(\mathfrak{p}) = N(\mathfrak{P})$ nach $\mathfrak{P}$ inkongruente Zahlen aus $k$.

Wir merken uns noch besonders die folgende Tatsache an: Wenn eine Zahl $\Alpha$ in $K$ \emph{ihren relativkonjugierten gleich} ist, so ist sie nach Satz \Go{\Here-th-t-56}{56} eine Zahl in $k$. \emph{Das Entsprechende für Ideale ist aber nicht richtig.} Z. B. ist in $K(\sqrt{5})$ das Ideal $(\sqrt{5})$ seinem Konjugierten in bezug auf $k(1)$ gleich, ist aber kein Ideal in $k(1)$.

Endlich lassen sich die Begriffsbildungen von \Go{\Here-37}{§ 36} auf Relativkörper übertragen und führen zu einer Definition der Relativdiskriminante.

\emph{Definition:} Die Menge der Zahlen $\Delta$ in $K$, wofür mit jeder ganzen Zahl $\Alpha$ in $K$ die Relativspur
\[S_k(\Delta\Alpha) = \text{ganze Zahl},\]
besteht aus den Zahlen eines gewissen Ideals $\mathfrak{M}$ in $K$. Dabei ist
\[\frac{1}{\mathfrak{M}} = \mathfrak{D}_k\]
\Pg{144}ein ganzes Ideal und heiße die \textbf{Relativdifferente von $K$ in bezug auf $k$.}

Der Beweis verläuft parallel zu dem von Satz \Go{\Here-th-t-101}{101}.

\AtKey{\Here-th-t-111}\emph{Satz 111. Wenn $\mathfrak{D}, \mathfrak{d}$ die Differenten von $K$ und $k$ sind, so besteht für die Relativdifferente $\mathfrak{D}_k$ die Beziehung}
\FA{0-75}\[\mathfrak{D} = \mathfrak{D}_k \cdot \mathfrak{d}. \tag{75}\]

\emph{Beweis}: Ist $\Delta$ eine solche Zahl in $K$, daß $\Delta\mathfrak{D}_k\mathfrak{d}$ ganz ist, so ist für jedes ganze $\Alpha$ nach der Definition von $\mathfrak{D}_k$
\FA{0-76}\[\mathfrak{d} S_k(\Delta\Alpha) \text{ ganz}, \tag{76}\]
da für jede durch $\mathfrak{d}$ teilbare Zahl $\xi$ in $k$
\[S_k(\Delta\Alpha\xi) = \xi S_k(\Delta\Alpha)\]
eine ganze Zahl ist. Nach \FR{0-76}{(76)} ist wegen der Definition von $\mathfrak{d}$ $s(S_k(\Delta\Alpha))$ ganz. Also ist $S(\Delta\Alpha)$ ganz und daher
\[\mathfrak{D}\Delta \text{ ganz}, \quad \text{wenn} \quad \mathfrak{D}_k \cdot \mathfrak{d}\Delta \text{ ganz ist}.\]
Wenn umgekehrt $\mathfrak{D}\Delta$ ganz, so ist für jedes ganze $\Alpha$ in $K$ und jedes ganze $\xi$ in $k$ auch $S(\Delta\Alpha\xi)$ ganz, also
\[s(S_k(\Delta\Alpha\xi)) = s(\xi S_k(\Delta\Alpha)) \text{ ganz},\]
also ist
\[\mathfrak{d} S_k(\Delta\Alpha) \text{ ganz}, \quad \text{d. h.} \quad S_k(\varrho\Delta\Alpha) \text{ ganz},\]
wenn $\varrho$ irgendeine Zahl von $\mathfrak{d}$ in $k$ ist, und $\varrho\Delta\mathfrak{D}_k$ ist daher ganz, und somit ist gezeigt, daß auch $\mathfrak{D}_k\mathfrak{d}\Delta$ ganz ist, wenn $\mathfrak{D}\Delta$ ganz ist, woraus die Richtigkeit von Satz \Go{\Here-th-t-111}{111} folgt.

Die schon aus dieser einfachen Gleichung \FR{0-75}{(75)} hervortretende Bedeutung der Relativdifferente wird noch evidenter, wenn wir folgende Tatsache, die auch als Definition von $\mathfrak{D}_k$ dienen kann, beweisen:

\AtKey{\Here-th-t-112}\emph{Satz 112. Die Relativdifferente von $K$ ist der gr. gem. Teiler aller Relativdifferenten ganzer Zahlen von $K$ in bezug auf $k$.}

Zum Beweise dieses Satzes haben wir fast genau so vorzugehen wie in \Go{\Here-37}{§ 36} bei Satz \Go{\Here-th-t-105}{105}:

Ist $\Theta$ eine den Körper $K$ erzeugende ganze Zahl, so verstehen wir unter dem \textbf{Relativring} $R_k(\Theta)$ die Gesamtheit aller Zahlen
\[\alpha_0 + \alpha_1 \Theta + \cdots + \alpha_{m-1} \Theta^{m-1},\]
wo $\alpha_0, \ldots \alpha_{m-1}$ alle ganzen Zahlen von $k$ durchlaufen. Ist $\Phi(x)$ die in $k$ irreduzible Funktion mit höchstem Koeffizienten 1, welche die Wurzel $\Theta$ hat, so gelten folgende Hilfssätze, die wie in \Go{\Here-37}{§ 36} bewiesen werden:

\Pg{145}\emph{Hilfssatz} a): Wenn $\Alpha$ eine solche Zahl in $K$ ist, daß $\Alpha\mathfrak{D}_k$ ganz, so ist $\Alpha$ in der Form
\[\Alpha = \frac{\Beta}{\Phi'(\Theta)}\]
darstellbar, wo $\Beta$ eine Zahl aus $R_k(\Theta)$. Also ist $\Phi'(\Theta)$ durch $\mathfrak{D}_k$ teilbar.

\emph{Hilfssatz} b): Für jede Zahl $\Beta$ aus $R_k(\Theta)$ ist
\[S_k\left(\frac{\Beta}{\Phi'(\Theta)}\right) \text{ ganz.}\]

\AtKey{\Here-th-t-113}\emph{Satz 113. Der gr gem. Teiler aller Ideale in $K$, welche nur Zahlen aus $R_k(\Theta)$ enthalten, ist $\mathfrak{F}$, wo $\mathfrak{F}\mathfrak{D}_k = \Phi'(\Theta)$.}

\emph{Hilfssatz} c): Zu jedem Primideal $\mathfrak{P}$ in $K$ gibt es Relativringe $R_k(\Theta)$, wo $\mathfrak{P}$ nicht in $\mathfrak{F} = \Phi'(\Theta)\mathfrak{D}_k^{-1}$ aufgeht.

Denn sei $\mathfrak{p}$ das durch $\mathfrak{P}$ teilbare Primideal in $k$,
\[\mathfrak{p} = \mathfrak{P}^e\mathfrak{A}, \quad \text{wo} \quad (\mathfrak{A}, \mathfrak{P}) = 1.\]
Wir verstehen unter $\Alpha$ eine solche Primitivzahl mod. $\mathfrak{P}$, daß jede ganze Zahl in $K$ nach jeder Potenz von $\mathfrak{P}$ einer Zahl aus $R_k(\Alpha)$ kongruent ist, und daß
\[\Alpha \equiv 0 \pmod{\mathfrak{A}}.\]
Endlich sei $\beta$ eine Zahl aus $k$, die durch $\Phi'(\Alpha) = \mathfrak{D}_k\mathfrak{F}$ teilbar ist, $\mathfrak{p}^b$ die höchste in $\beta$ aufgehende Potenz von $\mathfrak{p}$. Eine geeignete Potenz von $\beta$, etwa $\alpha = \beta^h$, gestattet dann eine Zerlegung in zwei Zahlfaktoren in $k$
\[\begin{aligned} \alpha &= \pi \cdot \mu, \quad \text{wo} \quad \pi = \mathfrak{p}^{hb},\ (\mu, \mathfrak{p}) = 1. \\ \alpha &\equiv 0 \pmod{\mathfrak{F}\mathfrak{D}_k}. \end{aligned}\]
Dann bestimme man zu einem beliebig gegebenen ganzen $\Delta$ in $K$ eine Zahl $\Gamma$ aus $R_k(\Alpha)$, so daß
\[\Delta \equiv \Gamma \pmod{\mathfrak{P}^{ehb}}.\]
Die Zahl $\Beta\mu\Alpha^{hb} = (\Delta - \Gamma)\mu\Alpha^{hb}$ ist dann durch $\mathfrak{D}_k\mathfrak{F} = \Phi'(\Alpha)$ teilbar, weil
\[\frac{\Beta\mu\Alpha^{hb}}{\Phi'(\Alpha)} = \frac{\pi\mu}{\mathfrak{D}_k\mathfrak{F}} \frac{\Beta\Alpha^{hb}}{\pi} = \frac{\alpha}{\mathfrak{D}_k\mathfrak{F}} \cdot \frac{\Beta\Alpha^{hb}}{\mathfrak{P}^{ehb}\mathfrak{A}^{hb}} \text{ ganz ist.}\]
Unter Anwendung von Hilfssatz a) ergibt sich daher für jedes $\Delta$ eine Darstellung
\[\Delta\mu\Alpha^{hb} = \text{Zahl aus } R_k(\Alpha),\]
woraus nach Satz \Go{\Here-th-t-113}{113} sich $\mu\Alpha^{hb}$ als ein durch $\mathfrak{F}$ teilbares Ideal ergibt, also $\mathfrak{F}$ jedenfalls zu $\mathfrak{P}$ prim folgt.

Damit ist dann auch Satz \Go{\Here-th-t-112}{112} bewiesen.

\Pg{146}Wir definieren dann: Unter der \textbf{Relativdiskriminante von $K$ in bezug auf $k$} verstehen wir die Relativnorm der Relativdifferente von $K$. Vermöge Satz \Go{\Here-th-t-103}{103} ist dann das so definierte Diskriminantenideal in bezug auf $k(1)$ auch mit dem Ideal $(d)$ übereinstimmend, wo $d$ die Diskriminante von $K$ ist. Wir haben aber zu unterscheiden die Diskriminante eines Körpers, die eine ganz bestimmte Zahl $d$ ist, von der Relativdiskriminante desselben Körpers in bezug auf $k(1)$, die ein Ideal, nämlich $(d)$, ist.

Als Abschluß der Untersuchungen über Differenten beweisen wir endlich den folgenden Satz, der für den Grundkörper $k = k(1)$ an unsere allgemeine Fragestellung zu Beginn von \Go{\Here-30}{§ 29} anknüpft:

\AtKey{\Here-th-t-114}\emph{Satz 114: Wenn ein Primideal $\mathfrak{P}$ aus $K$ in höherer als erster Potenz in einem Primideal $\mathfrak{p}$ aus $k$ aufgeht, so ist $\mathfrak{P}$ ein Faktor der Relativdifferente von $K$ in bezug auf $k$. Es kann also nur endlich viele Primideale $\mathfrak{P}$ dieser Art geben.}

Zum Beweise sei etwa die Zerlegung von $\mathfrak{p}$ in $K$
\[\mathfrak{p} = \mathfrak{P}^e\mathfrak{A}, \quad \text{wo} \quad (\mathfrak{A}, \mathfrak{P}) = 1,\ e \geq 2.\]
Für jede ganze Zahl $\Alpha$ aus $K$ ist nun wegen der oft benutzten Eigenschaften der Binomialkoeffizienten $\binom{p}{n}$
\FA{0-77}\[S_k(\Alpha)^p \equiv S_k(\Alpha^p) \pmod{p}, \quad \text{also auch} \quad \text{mod. } \mathfrak{p}, \tag{77}\]
wenn $p$ die durch $\mathfrak{p}$ teilbare rationale Primzahl ist. Wählen wir nun
\[\Alpha \equiv 0 \pmod{\mathfrak{P}^{e-1}\mathfrak{A}},\]
so ist wegen $e \geq 2$
\FA{0-78}\[\Alpha^p \equiv 0 \pmod{\mathfrak{p}},\ S_k(\Alpha^p) \equiv 0 \pmod{\mathfrak{p}}. \tag{78}\]
Aus \FR{0-78}{(78)} folgt daher wegen \FR{0-77}{(77)}
\FA{0-79}\[S_k(\Alpha) \equiv 0 \pmod{\mathfrak{p}}, \quad \text{wenn} \quad \Alpha \equiv 0 \pmod{\mathfrak{P}^{e-1}\mathfrak{A}}. \tag{79}\]
Sei nun $\alpha$ eine nicht-ganze Zahl aus $k$ mit dem Idealnenner $\mathfrak{p}$,
\[\alpha = \frac{\mathfrak{a}}{\mathfrak{p}},\ (\mathfrak{a}, \mathfrak{p}) = 1,\]
so ist nach \FR{0-79}{(79)}
\[\alpha S_k(\Alpha) = S_k(\alpha\Alpha) \text{ ganz,}\]
wenn $\Alpha$ alle Zahlen von $\mathfrak{P}^{e-1}\mathfrak{A}$, d. h. $\alpha\Alpha$ alle Zahlen von $\frac{\mathfrak{a}}{\mathfrak{P}}$ durchläuft. Also geht nach der Definition $\mathfrak{P}$ in der Relativdifferente $\mathfrak{D}_k$ auf.

Die Umkehrung von Satz \Go{\Here-th-t-114}{114} ist auch noch richtig, aber schwieriger zu beweisen. Wir erledigen hier nur den speziellen Fall des relativ-Galoisschen Körpers $K$.

\AtKey{\Here-th-t-115}\Pg{147}\emph{Satz 115. Es sei $K$ mit allen in bezug auf $k$ relativkonjugierten Körpern identisch (d. h. $K$ sei ein relativ-Galoisscher Körper). In der Relativdifferente $\mathfrak{D}_k$ von $K$ gehen alsdann nur solche Primideale von $K$ auf, welche in höherer als erster Potenz in einem Primideal von $k$ aufgehen.}

Ist nämlich $\mathfrak{p}$ ein Primideal in $k$ und $\mathfrak{P}$ ein Primteiler von $\mathfrak{p}$ in $K$, dessen Quadrat nicht in $\mathfrak{p}$ aufgeht, so gehen auch die relativkonjugierten Primideale $\mathfrak{P}^{(i)}$ in $\mathfrak{p}$ in genau der ersten Potenz auf. Die Relativnorm $\mathfrak{p}^f$ von $\mathfrak{P}$ ist das Produkt aller $\mathfrak{P}^{(i)}$, und letztere stimmen daher zu je $f$ miteinander überein, es gibt genau $\frac{m}{f}$ verschiedene unter den $\mathfrak{P}^{(i)}$. Es seien etwa $\mathfrak{P}^{(1)}, \ldots \mathfrak{P}^{(f)}$ die, welche mit $\mathfrak{P}$ identisch sind.

Zum Beweise von Satz \Go{\Here-th-t-115}{115} genügt es dann nach Satz \Go{\Here-th-t-112}{112}, eine Zahl $\Alpha$ aus $K$ anzugeben, deren Relativdifferente durch dieses $\mathfrak{P}$ nicht teilbar ist. Wir wählen $\Alpha$ als solche Primitivzahl mod. $\mathfrak{P}$, welche durch $\mathfrak{p} \cdot \mathfrak{P}^{-1}$ teilbar ist. Nach dem Obigen ist nun $\mathfrak{P}^{(f+1)}, \ldots \mathfrak{P}^{(m)}$ von $\mathfrak{P}$ verschieden, also
\[\frac{\mathfrak{p}}{\mathfrak{P}^{(i)}} \text{ durch } \mathfrak{P} \text{ teilbar für } i = f + 1, \ldots, m.\]
Mithin
\[\Alpha^{(i)} \equiv 0 \pmod{\mathfrak{P}} \text{ für } i = f + 1, \ldots, m.\]
Ist andererseits
\[\Phi(x) = \prod\limits_{r=1}^{m}(x - \Alpha^{(r)}),\]
also ein Polynom in $k$, so ist nach \FR{0-44}{(44)}
\[\Phi(x)^{n(\mathfrak{p})} \equiv \Phi(x^{n(\mathfrak{p})}) \pmod{\mathfrak{p}},\]
mithin hat $\Phi(x) \equiv 0 \pmod{\mathfrak{P}}$ jedenfalls die Wurzeln $0, \Alpha, \Alpha^{n(\mathfrak{p})}, \ldots, \Alpha^{n(\mathfrak{p})^{f-1}}$. Da $\Alpha$ Primitivzahl mod. $\mathfrak{P}$, so sind diese $f + 1$ Zahlen mod. $\mathfrak{P}$ sicher verschieden. Wegen der Faktorenzerlegung von $\Phi(x)$ müssen also unter den Zahlen $\Alpha^{(1)}, \ldots \Alpha^{(m)}$ mindestens $f + 1$ mod. $\mathfrak{P}$ verschiedene vorkommen, und da die letzten $m - f$ der Null kongruent sind mod. $\mathfrak{P}$, sind also $\Alpha^{(1)}, \ldots \Alpha^{(f)}$ mod. $\mathfrak{P}$ verschieden, und folglich ist die Relativdifferente
\[\delta_k(\Alpha^{(1)}) = (\Alpha^{(1)} - \Alpha^{(2)}) \ldots (\Alpha^{(1)} - \Alpha^{(m)})\]
durch $\mathfrak{P}$ nicht teilbar, womit unser Satz bewiesen ist.

\setcounter{footnote}{0}\PaperStart{40}{§ 39. Zerlegungsgesetze in den Relativkörpern K(ˡ√μ)}
\SecTitle{\Pg{148}§~39.}{Zerlegungsgesetze in den Relativkörpern $K(\sqrt[l]{\mu})$.}

Als wichtigstes Beispiel sollen hier die Zerlegungsgesetze der Primideale eines Grundkörpers $k$ in einem solchen Relativkörper $K$ untersucht werden, der durch Adjunktion einer $l$\textsuperscript{ten} Wurzel aus einer Zahl $\mu$ von $k$ entsteht. Dabei machen wir die

\emph{Voraussetzungen}: $l$ sei eine positive rationale Primzahl (auch 2). Und der Körper $k$ enthalte die $l$\textsuperscript{te} Einheitswurzel $\zeta = e^{\frac{2\pi i}{l}}$.

\emph{Hilfssatz}: Die Zahlen $1 - \zeta^{\alpha}\Sic{43}(a \not\equiv 0 \pmod{l})$ sind alle untereinander assoziiert. Es besteht die Idealgleichung
\FA{0-80}\[(l) = (1 - \zeta)^{l-1}. \tag{80}\]
Sind nämlich $a, a_1$ ganze zu $l$ teilerfremde rationale Zahlen, so bestimme man die positive ganze rationale Zahl $b$ so, daß
\[ab \equiv a_1 \pmod{l}, \quad \text{also} \quad \zeta^{a_1} = \zeta^{ab};\]
Damit ist
\[\frac{1 - \zeta^{a_1}}{1 - \zeta^a} = \frac{1 - \zeta^{ab}}{1 - \zeta^a} = 1 + \zeta^a + \zeta^{2a} + \cdots + \zeta^{(b-1)a},\]
folglich eine ganze Zahl, und das gleiche folgt ebenso für den inversen Quotienten, dieser muß also eine Einheit sein.

Ferner ist das Polynom
\[1 + x + x^2 + \cdots + x^{l-1} = \frac{x^l - 1}{x - 1} = (x - \zeta)(x - \zeta^2) \cdots (x - \zeta^{l-1}),\]
und für $x = 1$ ergibt sich hieraus
\[l = (1 - \zeta)(1 - \zeta^2) \cdots (1 - \zeta^{l-1}),\]
woraus nach dem Vorangehenden die Idealgleichung \FR{0-80}{(80)} folgt.

Aus diesem Hilfssatz entnimmt man übrigens die Tatsache, daß der Körper $k(\zeta)$ genau den Grad $l - 1$ hat. Denn nach \Go{\Here-31}{§ 30} ist sein Grad höchstens $\varphi(l) = l - 1$, andererseits wird in ihm nach \FR{0-80}{(80)} die Primzahl $l$ die $(l - 1)$\textsuperscript{te} Potenz eines Ideals; folglich ist nach Satz \Go{\Here-th-t-81}{81} sein Grad mindestens $l - 1$, also genau gleich $l - 1$; überdies ist darnach auch $1 - \zeta$ ein Primideal in $k(\zeta)$.

\AtKey{\Here-th-t-116}\emph{Satz 116. Wenn $\mu$ eine Zahl aus $k$ ist, welche nicht die $l$\textsuperscript{te} Potenz einer Zahl aus $k$ ist, so hat der Körper $K(\sqrt[l]{\mu}; k)$ den Relativgrad $l$ bezüglich $k$. Er ist mit seinen relativ-konjugierten Körpern identisch.}

Die Zahl $\Mu = \sqrt[l]{\mu}$ (der Wurzelwert sei irgendwie fixiert) genügt der Gleichung $x^l - \mu = 0$, deren sämtliche Wurzeln die $l$ Zahlen
\[\zeta^a\Mu \qquad (a = 0, 1, \ldots l - 1)\]
\Pg{149}sind. Unter diesen müssen jedenfalls alle Relativkonjugierten von $\Mu$ vorhanden sein. Es seien dies die $m$ $(m \leq l)$ Zahlen $\zeta^{a_1}\Mu, \ldots \zeta^{a_m}\Mu$. Ihr Produkt ist als Relativnorm von $\Mu$ eine Zahl aus $k$; darnach gehört $\Mu^m$ zu $k$, aber auch $\Mu^l = \mu$; sobald nun $m < l$, ist $m$ zu $l$ teilerfremd, weil $l$ Primzahl; folglich ist $\Mu$ selbst als Potenzprodukt von $\Mu^l$ und $\Mu^m$ darstellbar und mithin eine Zahl in $k$, weshalb dann der Relativgrad $m = 1$ ist. Es gibt also nur die Möglichkeiten $m = 1$ oder $m = l$, womit der Satz bewiesen ist.

Wir nehmen nun weiterhin an, daß der Relativgrad von $K(\sqrt[l]{\mu}; k)$ gleich $l$ ist. Die Zahlen $\Mu_1 = \sqrt[l]{\mu_1}$ und $\Mu_2 = \sqrt[l]{\mu_2}$ erzeugen offenbar denselben Relativkörper, wenn eine Gleichung
\[\mu_1^a \mu_2^b = \alpha^l\]
besteht, wo $\alpha$ eine Zahl aus $k$, $a$ und $b$ durch $l$ nicht teilbare ganze rationale Zahlen sind. Jede Zahl aus $K$ läßt sich auf genau eine Art in die Form setzen
\[\Alpha = \alpha_0 + \alpha_1 \Mu + \cdots + \alpha_{l-1} \Mu^{l-1},\]
wo die $\alpha_0, \ldots \alpha_{l-1}$ Zahlen aus $k$. Die Relativkonjugierten zu $\Alpha$ erhält man, indem man hierin $\Mu$ sukzessive durch $\zeta\Mu, \zeta^2\Mu, \ldots \zeta^{l-1}\Mu$ ersetzt. Es bedeute nun allgemein $s\Alpha$ diejenige unter den relativkonjugierten Zahlen, welche entsteht, wenn man $\Mu$ durch $\zeta\Mu$ ersetzt:
\[\begin{aligned} s\Alpha &= \alpha_0 + \alpha_1(\zeta\Mu) + \alpha_2(\zeta\Mu)^2 + \cdots + \alpha_{l-1}(\zeta\Mu)^{l-1} \\ s\Mu &= \zeta\Mu, \end{aligned}\]
und für jedes ganze rationale $n (n \geq 1)$
\[s^1\Alpha = s\Alpha,\ s^n\Alpha = s(s^{n-1}\Alpha), \quad \text{also} \quad s^n\Mu = \zeta^n\Mu,\]
so daß also immer
\[s^l\Alpha = s^{2l}\Alpha = \cdots = s^{ml}\Alpha = \Alpha\]
für jedes positive ganze rationale $m$. Diese $l$ „Substitutionen“ $s, s^2, \ldots s^l$ bilden dann offenbar eine zyklische Gruppe vom Grade $l$, wobei $s^l$ die Rolle des Einheitselementes spielt. Die negativen Potenzen von $s$ werden dann wie in \Go{\Here-6}{§ 5} erklärt:
\[s^0\Alpha = \Alpha,\ s^{-1}\Alpha = s^{l-1}\Alpha,\ s^{-n}\Alpha = s^{n(l-1)}\Alpha. \qquad (n > 0)\]
Aus Satz \Go{\Here-th-t-55}{55} folgt sogleich: \emph{Jede rationale Gleichung zwischen Zahlen $\Alpha_1, \Alpha_2, \ldots$ aus $K$ mit Koeffizienten aus $k$ bleibt richtig, wenn man gleichzeitig alle $\Alpha_1, \Alpha_2, \ldots$ durch $s\Alpha_1, s\Alpha_2, \ldots$ ersetzt, und folglich auch, wenn man sie durch $s^m\Alpha_1, s^m\Alpha_2, \ldots$ ersetzt.}

Mit Rücksicht auf diese Tatsache nennt man die zyklische Gruppe: $(s, s^2, \ldots s^{l-1}, s^l)$ die Galoissche Gruppe des Körpers $K$ in \Pg{150}bezug auf $k$ und nennt $K$ einen \emph{\Example{97}relativzyklischen Körper} bezüglich $k$.

Da der Relativgrad $l$ eine Primzahl ist, so ist nach Satz \Go{\Here-th-t-54}{54} eine Zahl $\Alpha$ in $K$ entweder von allen Zahlen $s\Alpha, s^2\Alpha, \ldots s^{l-1}\Alpha$ verschieden oder allen diesen gleich.

Die Substitutionszeichen $s^m$ verwenden wir auch bei Idealen, indem $s^m\mathfrak{A}$ dasjenige unter den zu $\mathfrak{A}$ konjugierten Idealen bedeuten soll, welches entsteht, wenn man alle Zahlen $\Alpha$ von $\mathfrak{A}$ durch $s^m\Alpha$ ersetzt.

\AtKey{\Here-th-t-117}\emph{Satz 117. Für das Verhalten eines Primideals $\mathfrak{p}$ von $k$ beim Übergang zu $K$ bestehen nur folgende Möglichkeiten:}

\emph{$\mathfrak{p}$ bleibt auch in $K$ ein Primideal,}

\emph{oder $\mathfrak{p}$ wird in $K$ die $l$\textsuperscript{te} Potenz eines Primideals,}

\emph{oder $\mathfrak{p}$ wird in $K$ das Produkt von $l$ verschiedenen Primidealen.}

Es sei nämlich $\mathfrak{P}$ ein in $\mathfrak{p}$ aufgehendes Primideal aus $K$, dann ist nach Satz \Go{\Here-th-t-107}{107} die Relativnorm von $\mathfrak{P}$
\[\mathfrak{P} \cdot s\mathfrak{P} \cdots s^{l-1}\mathfrak{P} = \mathfrak{p}^{f_1},\]
wo $f_1$ der Relativgrad von $\mathfrak{P}$, also gehen in $\mathfrak{p}$ keine andern als die Primideale $s^m\mathfrak{P}$ auf. Entweder ist nun $\mathfrak{P}$ \emph{einem} $s^m\mathfrak{P} (m \not\equiv 0 \pmod{l})$ und folglich allen $s^m\mathfrak{P}$ gleich, dann ist also mit einem ganzen rationalen $a$
\[\mathfrak{p} = \mathfrak{P}^a\]
und durch Bilden der Relativnorm folgt $\mathfrak{p}^l = \mathfrak{p}^{f_1 a}$, $l = f_1 a$, also ist $a = 1$, $\mathfrak{p}$ bleibt in $K$ ein Primideal; oder $a = l$, $\mathfrak{p}$ wird die $l$\textsuperscript{te} Potenz eines Primideals $\mathfrak{P}$. Oder zweitens: $\mathfrak{P}$ ist von allen relativkonjugierten Idealen verschieden und es besteht daher eine Zerlegung
\[\mathfrak{p} = \mathfrak{P}^a \cdot (s\mathfrak{P})^{a_1} \cdots (s^{l-1}\mathfrak{P})^{a_{l-1}}.\]
Übt man hierauf die Substitutionen $s, s^2, \ldots s^{l-1}$ aus, so ergibt sich
\[a = a_1 = \cdots = a_{l-1}\]
und
\[\begin{gathered} \mathfrak{p} = (\mathfrak{P} \cdot s\mathfrak{P} \cdots s^{l-1}\mathfrak{P})^a = \mathfrak{p}^{f_1 a} \\ 1 = f_1 a, \quad a = f_1 = 1. \end{gathered}\]
In diesem Falle ist $\mathfrak{p}$ das Produkt der $l$ verschiedenen konjugierten Ideale $\mathfrak{P}, \ldots s^{l-1}\mathfrak{P}$, welche alle vom Relativgrade 1 sind.

\AtKey{\Here-th-t-118}\emph{Satz 118. Es gehe das Primideal $\mathfrak{p}$ in der Zahl $\mu$ genau in der Potenz $\mathfrak{p}^a$ auf. Wenn dann $a$ nicht durch $l$ teilbar ist, so wird $\mathfrak{p}$ die $l$\textsuperscript{te} Potenz eines Primideals in $K$: $\mathfrak{p} = \mathfrak{P}^l$. Wenn aber $a = 0$ ist und $\mathfrak{p}$ nicht in $l$ aufgeht, so wird $\mathfrak{p}$ in $K$ das Produkt von $l$ verschiedenen Primidealen, falls die Kongruenz} \Pg{151}
\[\mu \equiv \xi^l \pmod{\mathfrak{p}}\]
\emph{durch eine ganze Zahl $\xi$ in $k$ lösbar ist, dagegen bleibt $\mathfrak{p}$ ein Primideal in $K$, falls diese Kongruenz unlösbar ist.}

\emph{Beweis}: I. Sei $a$ nicht durch $l$ teilbar, so darf man $a = 1$ annehmen. Denn wählt man $\beta$ als ganze durch $\mathfrak{p}$, aber nicht durch $\mathfrak{p}^2$ teilbare Zahl in $k$, so kann man, weil $(a, l) = 1$, die ganzen rationalen Zahlen $x, y$ so bestimmen, daß $\mu^* = \mu^x \beta^{ly}$ durch $\mathfrak{p}$, aber nicht durch $\mathfrak{p}^2$ teilbar ist, während $\sqrt[l]{\mu^*}$ denselben Relativkörper erzeugt, wie $\sqrt[l]{\mu}$. Und für dieses $\mu^*$ ist der neue Exponent $a = 1$, was wir daher bereits bei $\mu$ voraussetzen wollen. Nun ist für das Ideal
\[\mathfrak{P} = (\mathfrak{p}, \sqrt[l]{\mu})\]
die $l$\textsuperscript{te} Potenz $\mathfrak{P}^l = (\mathfrak{p}^l, \mu) = \mathfrak{p}$. Nach Satz \Go{\Here-th-t-108}{108} ist daher $\mathfrak{P}$ ein Primideal in $K$.

II. Es sei $a$ durch $l$ teilbar, dann wollen wir wieder $\mu$ durch ein solches $\mu^* = \mu\beta^{-a} = \mu\left(\beta^{-\frac{a}{l}}\right)\Sic{44}$ ersetzen, welches denselben Körper $K = K(\sqrt[l]{\mu^*})$ erzeugt, und wo der zugehörige Exponent $a = 0$ ist.

II 1. $\mathfrak{p}$ gehe also weder in $l$ noch in $\mu$ auf, und es gebe ein $\xi$ in $k$, so daß
\[\mu \equiv \xi^l \pmod{\mathfrak{p}}.\]
Hiernach geht $\mathfrak{p}$ in dem Produkt
\FA{0-81}\[\mu - \xi^l = (\Mu - \xi)(s\Mu - \xi) \cdots (s^{l-1}\Mu - \xi) \tag{81}\]
auf; es geht aber in keinem Faktor auf, da es, als Ideal in $k$, dann in allen (relativkonjugierten) Faktoren, also auch in der Differenz zweier aufgehen müßte, d. h.
\[\mathfrak{p}/\zeta^a\Mu - \zeta^b\Mu, \quad \mathfrak{p}/(\zeta^a - \zeta^b)\Mu.\]
Da aber $\mathfrak{p}$ zu $\Mu$ teilerfremd ist, müßte es in $\zeta^a - \zeta^b$, d. h. nach dem Hilfssatz in $l$ aufgehen, entgegen der Annahme. Also ist $\mathfrak{p}$ kein Primideal in $K$ und
\[\mathfrak{P} = (\mathfrak{p}, \Mu - \xi)\]
ist ein von 1 verschiedener Teiler von $\mathfrak{p}$, der von seinen Relativkonjugierten verschieden ist. Die Relativnorm ist offenbar $\mathfrak{p}$.

II 2. $\mathfrak{p}$ gehe weder in $l$ noch in $\mu$ auf, und es zerfalle $\mathfrak{p}$ in $l$ verschiedene Faktoren in $K$:
\[\mathfrak{p} = \mathfrak{P} \cdot s\mathfrak{P} \cdots s^{l-1}\mathfrak{P}.\]
$\mathfrak{P}$ hat hiernach den Relativgrad 1; nach Satz \Go{\Here-th-t-110}{110} ist daher jede \Pg{152}Zahl aus $K$ nach dem Modul $\mathfrak{P}$ einer Zahl aus $k$ kongruent, es gibt also ein $\xi$ in $k$, so daß
\[\Mu \equiv \xi \pmod{\mathfrak{P}};\]
die Relativnorm von $\Mu - \xi$, das ist $\mu - \xi^l$, ist daher durch die Relativnorm von $\mathfrak{P}$ teilbar, d. h.
\[\mu \equiv \xi^l \pmod{\mathfrak{p}}.\]
Damit ist Satz \Go{\Here-th-t-118}{117}\Sic{45} bewiesen.

So wie also die Zerfällung einer Primzahl $p$ im quadratischen Körper $K(\sqrt{d})$ mit den quadratischen Resten in $k(1)$ zusammenhängt, so sehen wir hier allgemein den Zusammenhang der Zerfällung von $\mathfrak{p}$ beim Übergang zu $K(\sqrt[l]{\mu}; k)$ mit den $l$\textsuperscript{ten} Potenzresten im Körper $k$.

Die Zerfällung der Faktoren von $l$ wird durch folgenden Satz gegeben:

\AtKey{\Here-th-t-119}\emph{Satz 119: Es sei $\mathfrak{l}$ ein Primfaktor von $1 - \zeta$, der darin genau zur $a$\textsuperscript{ten} Potenz aufgeht: $1 - \zeta = \mathfrak{l}^a \mathfrak{l}_1$; es gehe $\mathfrak{l}$ nicht in $\mu$ auf. Dann zerfällt $\mathfrak{l}$ in $l$ voneinander verschiedene Faktoren in $K(\sqrt[l]{\mu}; k)$, falls die Kongruenz}
\FA{0-82}\[\mu \equiv \xi^l \pmod{\mathfrak{l}^{al+1}} \tag{82}\]
\emph{durch eine Zahl $\xi$ in $k$ lösbar ist. Es bleibt $\mathfrak{l}$ auch in $K$ Primideal, wenn zwar die Kongruenz}
\FA{0-83}\[\mu \equiv \xi^l \pmod{\mathfrak{l}^{al}}, \tag{83}\]
\emph{aber nicht \FR{0-82}{(82)} lösbar ist. Endlich wird $\mathfrak{l}$ die $l$\textsuperscript{te} Potenz eines Primideals in $K$, wenn auch diese Kongruenz \FR{0-83}{(83)} unlösbar ist.}

Wir zeigen I.: Die Lösbarkeit von \FR{0-82}{(82)} ist identisch mit der Tatsache der Zerfällung von $\mathfrak{l}$ in lauter verschiedene Faktoren in $K$. Aus $\mathfrak{l} = \mathfrak{L} \cdot s\mathfrak{L} \ldots s^{l-1}\mathfrak{L}$, wo die Konjugierten untereinander verschieden sind, folgt nämlich wie beim Beweise von Satz \Go{\Here-th-t-110}{110}, daß nach jeder Potenz von $\mathfrak{L}$ jede ganze Zahl von $K$ einer solchen aus $k$ kongruent ist, also gibt es zu $b$ ein $\xi$ in $k$, so daß
\[\Mu - \xi \equiv 0 \; (\mathfrak{L}^b),\]
die Relativnorm dieser Zahl $\Mu - \xi$ ist mithin durch $N_k(\mathfrak{L})^b = \mathfrak{l}^b$ teilbar, mithin ist $\mu \equiv \xi^l \pmod{\mathfrak{l}^b}$ lösbar in $\xi$ für jedes ganze rationale positive $b$. Es sei umgekehrt $\mu \equiv \xi^l \pmod{\mathfrak{l}^{al+1}}$. Wir verstehen unter $\varrho$ eine solche nicht ganze Zahl in $k$, welche als Quotient
\[\varrho = \frac{\mathfrak{r}}{\mathfrak{l}^a}, \quad (\mathfrak{r}, \mathfrak{l}) = 1,\]
\Pg{153}mit einem ganzen zu $\mathfrak{l}$ teilerfremden Zählerideal $\mathfrak{r}$ darstellbar ist. Dann ist zunächst die Zahl
\[\Alpha = \varrho(\Mu - \xi) \text{ eine ganze Zahl.}\]
Sie ist nämlich Wurzel des Polynoms
\[\begin{aligned} f(x) = (x + \varrho\xi)^l - \varrho^l\mu = x^l &+ \binom{l}{1}\varrho\xi x^{l-1} + \binom{l}{2}\varrho^2\xi^2 x^{l-2} \\ &+ \cdots + \binom{l}{l-1}\varrho^{l-1}\xi^{l-1}x + \varrho^l(\xi^l - \mu). \end{aligned}\]
Die Binomialkoeffizienten sind durch $l$, also nach Voraussetzung nach \FR{0-80}{(80)} durch $\mathfrak{l}^{a(l-1)}$ teilbar, so daß also $\varrho^{l-1}l^{a(l-1)}\Sic{46}$ ganz ist, und das konstante Glied ist nach \FR{0-82}{(82)} ganz. Setzt man $\mathfrak{L} = (\mathfrak{l}, \Alpha)$, so ist dieses Ideal nicht $1$, da ja die $N_k(\Alpha) = \varrho^l(\xi^l - \mu)$ durch $\mathfrak{l}$ teilbar ist. Es ist weiter $\mathfrak{L}$ prim zu allen Konjugierten, weil in $(\mathfrak{L}, s\mathfrak{L})$ die Zahl
\[\Alpha - s\Alpha = \varrho\Mu(1 - \zeta)\]
enthalten ist, welche offenbar zu $\mathfrak{l}$ prim ist. Also enthält $\mathfrak{l}$ in $K$ einen Teiler, welcher von allen Konjugierten verschieden ist, zerfällt also nach Satz \Go{\Here-th-t-117}{117} in $l$ voneinander verschiedene Faktoren.

II. Ist $\mu \equiv \xi^l(\mathfrak{l}^{al})$ lösbar, so erkennen wir auf die gleiche Art, daß wieder $\Alpha = \varrho(\Mu - \xi)$ eine ganze Zahl in $K$ ist, deren Relativdifferente zu $\mathfrak{l}$ prim ist; mithin kann nach Satz \Go{\Here-th-t-114}{114} $\mathfrak{l}$ nicht die $l$\textsuperscript{te} Potenz eines Primideals in $K$ sein, und wenn also \FR{0-82}{(82)} unlösbar, zerfällt es nach I. nicht in $l$ verschiedene Faktoren, muß also nach Satz \Go{\Here-th-t-117}{117} auch in $K$ Primideal sein.

III. Es sei $\mu \equiv \xi^l(\mathfrak{l}^{al})$ unlösbar und es sei $u$ \emph{der höchste Exponent}, wofür $\mu \equiv \xi^l \pmod{\mathfrak{l}^u}$ lösbar ist. Hier ist jedenfalls $u \geq 1$, weil nach dem Modul $\mathfrak{l}$ jede Zahl kongruent einer $l$\textsuperscript{ten} Potenz wegen des Fermatschen Satzes ist. Ferner ist $u$ nicht durch $l$ teilbar. Denn sei
\[\mu \equiv \xi^l \pmod{\mathfrak{l}^{bl}}, \quad 0 < b \leq a - 1,\]
lösbar, so ist diese Kongruenz auch nach dem Modul $l^{bl+1}$\Sic{47} lösbar. Ist nämlich $\lambda$ eine solche ganze Zahl in $k$, so daß
\[\lambda \text{ teilbar durch } \mathfrak{l}^b, \text{ aber nicht durch } \mathfrak{l}^{b+1},\]
so ist für jede ganze Zahl $\omega$, wenn $b \leq a - 1$,
\[(\xi + \lambda\omega)^l \equiv \xi^l + \lambda^l\omega^l \pmod{\mathfrak{l}^{bl+1}},\]
und da $\omega^l$ nach dem Modul $\mathfrak{l}$ jede Restklasse darstellt, kann man $\omega$ derart bestimmen, daß
\[\mu - (\xi + \lambda\omega)^l \equiv 0 \; (\mathfrak{l}^{bl+1}),\]
\Pg{154}woraus wegen $u < al$ folgt, daß $u$ nicht\Sic{48} $l$ teilbar ist. Sei $u = bl + v$ $(0 < v \leq l - 1)$, und $u < al$,
\[\varrho \text{ eine Zahl mit dem Idealnenner } \mathfrak{l}^b,\]
so erkennen wir wie oben, daß $\Alpha = \varrho(\Mu - \xi)$ eine ganze Zahl ist, welche nicht durch $\mathfrak{l}$ teilbar, wenn $\mu \equiv \xi^l \pmod{\mathfrak{l}^u}$, aber $N_k(\Alpha)$ ist durch $\mathfrak{l}^v$ teilbar. Also ist $\mathfrak{L} = (\mathfrak{l}, \Alpha)$ ein von $\mathfrak{l}$ und $(1)$ verschiedenes Ideal in $K$. Daher ist $\mathfrak{l}$ kein Primideal in $K$, und da Fall I. nicht vorliegt, kann $\mathfrak{l}$ nach Satz \Go{\Here-th-t-117}{117} nur die $l$\textsuperscript{te} Potenz eines Primideals in $K$ sein.

Aus Satz \Go{\Here-th-t-118}{118} und \Go{\Here-th-t-119}{119} ergibt sich ferner sofort

\AtKey{\Here-th-t-120}\emph{Satz 120. Die Relativdiskriminante von $K(\sqrt[l]{\mu}; k)$ in bezug auf $k$ ist dann und nur dann gleich $1$, wenn $\mu$ die $l$\textsuperscript{te} Potenz eines Ideals in $k$ ist, und gleichzeitig, sofern dann $\mu$ zu $l$ teilerfremd gewählt wird, die Kongruenz $\mu \equiv \xi^l \pmod{(1 - \xi)^l\Sic{49}}$ durch eine Zahl $\xi$ in $k$ lösbar ist.}

Wie schon auf \Go{\Here-p-129}{S. 129} erwähnt wurde, kann die Diskriminante eines Körpers nie gleich $\pm 1$ sein. Es ist nun eine für die ganze Arithmetik fundamentale Tatsache, daß die Relativdiskriminante in bezug auf andere Zahlkörper als $k(1)$ sehr wohl gleich $1$ sein kann. Diese Entdeckung rührt von \emph{Kronecker} her. Hilbert hat die Bedeutung dieser Körper für die allgemeine Arithmetik erkannt und hat hierauf die Theorie der höheren Reziprozitätsgesetze begründet. Es gilt nämlich der Satz\footnote{Zu diesen Fragen vgl. § 54--58 in Hilberts Zahlbericht, sowie \emph{Hilberts} grundlegende Arbeit „über die Theorie der relativ Abelschen Zahlkörper“ (Acta mathematica, Bd. 26 (1902) und Göttinger Nachrichten 1898). Die Ansätze Hilberts sind dann durchgeführt und zum Teil zum Abschluß gebracht worden von \emph{Furtwängler}, in einer großen Reihe von Abhandlungen (die zwei wichtigsten: „Allgemeiner Existenzbeweis für den Klassenkörper eines beliebigen algebraischen Zahlkörpers“ Math. Ann. Bd. 63 (1906) und „Die Reziprozitätsgesetze für Potenzreste mit Primzahlexponenten in algebraischen Zahlkörpern“ I, II, III. Math. Ann. Bd. 67, 72, 74 (1909/13).}, daß ein Körper $K(\sqrt[l]{\mu}; k)$ mit der Relativdiskriminante $1$ dann und nur dann existiert, wenn in $k$ die Anzahl der Idealklassen\footnote{Im Falle $l = 2$ muß dabei ein engerer Klassenbegriff zugrunde gelegt werden. (Vgl. den letzten Paragraphen dieses Buches.)} durch $l$ teilbar ist. Ein solcher Relativkörper $K$ heißt ein \textbf{Hilbertscher Klassenkörper} von $k$.

\KOpening{C6}{1}{\Pg{155}Kapitel VI.}{Einführung transzendenter Hilfsmittel in die Arithmetik der Zahlkörper.}{Kapitel VI. Einführung transzendenter Hilfsmittel in die Arithmetik der Zahlkörper}

\setcounter{footnote}{0}\PaperStart{41}{§ 40. Die Dichtigkeit der Ideale in einer Klasse}
\SecTitle{§~40.}{Die \Example{8}Dichtigkeit der Ideale in einer Klasse.}

\emph{Dirichlet} hat im Jahre 1840 in seiner bahnbrechenden Arbeit „Recherches sur diverses applications de l'analyse infinitésimale à la théorie des nombres“ (Crelles Journal Bd. 19; Werke Bd. I S. 411) gezeigt, wie man das mächtige Hilfsmittel der Analysis kontinuierlicher Variabler zur Lösung rein arithmetischer Probleme verwenden kann. Diese Methoden haben für die Arithmetik der Zahlkörper immer größere Bedeutung gewonnen. Auch heute noch sind das Klassenzahlproblem und das Problem der Verteilung der Primideale nur diesen transzendenten Methoden zugänglich und entziehen sich zurzeit noch völlig einer rein arithmetischen Behandlung.

In diesem Kapitel soll von den beiden genannten Problemen und ihrer Lösung durch die Methoden von Dirichlet die Rede sein.

Die grundlegende Tatsache, welche Dirichlet entdeckt hat\footnote{\emph{Dirichlet} hat seine Resultate nur für quadratische Körper und hier nicht für die Ideale, sondern für quadratische Formen entwickelt (vgl. \Go{\Here-54}{§ 53}). Auf allgemeine algebraische Zahlkörper sind die Überlegungen von \emph{Dedekind} übertragen worden.}, ist die, daß man von einer „Dichtigkeit“ der Ideale in einer bestimmten Idealklasse des Körpers $K$ sprechen kann, und daß diese Dichtigkeit für alle Idealklassen von $K$ die gleiche ist. Und zwar gilt genauer der folgende Satz:

\AtKey{\Here-th-t-121}\emph{Satz 121. Es sei $A$ eine beliebige Idealklasse von $K$, und $Z(t; A)$ bezeichne die Anzahl der ganzen Ideale aus der Klasse $A$, deren Norm $\leq t$ ist. Dann existiert der Grenzwert}
\[\lim\limits_{t=\infty} \frac{Z(t; A)}{t} = \varkappa,\]
\Pg{156}\emph{und dabei ist $\varkappa$ die von $A$ unabhängige, allein durch den Körper bestimmte Zahl}
\[\varkappa = \frac{2^{r_1+r_2}\pi^{r_2}R}{w\left|\sqrt{d}\right|}.\]
(Die Bezeichnungen sind die aus \Go{\Here-35}{§ 34}, \Go{\Here-36}{35}.)

\emph{Beweis}: Es sei $\mathfrak{a}$ ein ganzes Ideal der zu $A$ reziproken Klasse $A^{-1}$, so daß jedes Ideal aus $A$ durch Multiplikation mit $\mathfrak{a}$ zu einem Hauptideal wird. Sonach existiert also zu jedem ganzen Ideal $\mathfrak{b}$ aus $A$ genau ein einziges durch $\mathfrak{a}$ teilbares Hauptideal $(\omega)$, so daß
\[\mathfrak{a}\mathfrak{b} = \omega.\]
Mithin ist $Z(t; A)$ gleich der Anzahl der nicht-assoziierten durch $\mathfrak{a}$ teilbaren ganzen Körperzahlen $\omega$, deren Norm, dem Betrage nach, $\leq t \cdot N(\mathfrak{a})$.

Nunmehr suchen wir aus jedem System assoziierter Zahlen durch Ungleichungen ein einziges Individuum auszusondern. Zu diesem Zweck sei $\varepsilon_1, \varepsilon_2 \ldots \varepsilon_r$ wie in \Go{\Here-36}{§ 35} ein System von $r$ Grundeinheiten. Zu jeder von $0$ verschiedenen Körperzahl $\omega$ gibt es dann ein eindeutig bestimmtes System reeller Zahlen $c_1, c_2, \ldots c_r$, so daß für die $r$ ersten Konjugierten gilt:
\FA{0-84}\[\log\left|\frac{\omega^{(p)}}{\sqrt[n]{N(\omega)}}\right| = c_1\log|\varepsilon_1^{(p)}| + \cdots + c_r\log|\varepsilon_r^{(p)}|. \qquad (p = 1, 2 \ldots r) \tag{84}\]
Die $c$ mögen die Exponenten von $\omega$ heißen. Ist wieder $e_p = 1$, wenn $K^{(p)}$ reell ist, sonst $e_p = 2$, so gilt wegen
\[\sum\limits_{p=1}^{r+1} e_p\log\left|\frac{\omega^{(p)}}{\sqrt[n]{N(\omega)}}\right| = 0 \quad \text{und} \quad \sum\limits_{p=1}^{r+1} e_p\log|\varepsilon_k^{(p)}| = 0\]
die Gleichung \FR{0-84}{(84)} auch für $p = r + 1$ und folglich auch für sämtliche Konjugierten. Da nun jede Einheit nach Satz \Go{\Here-th-t-100}{100} die Form
\[\zeta\varepsilon_1^{m_1}\varepsilon_2^{m_2} \ldots \varepsilon_r^{m_r}\]
hat, wo $\zeta$ eine der $w$ im Körper $K$ vorhandenen Einheitswurzeln ist, während die $m_i$ ganze rationale Zahlen sind, so hat das System der assoziierten $\omega$ die Exponenten
\[c_1 + m_1, \; c_2 + m_2, \ldots c_r + m_r.\]
Mithin gibt es zu jedem $\omega$ eine solche assoziierte Zahl, deren Exponenten $c_i$ den Bedingungen
\[0 \leq c_i < 1 \qquad (i = 1, 2 \ldots r)\]
genügen. Und unter den zu $\omega$ assoziierten gibt es dann genau $w$ untereinander verschiedene dieser Art. Daraus folgt: $w \cdot Z(t; A)$ ist \Pg{157}gleich der Anzahl derjenigen durch $\mathfrak{a}$ teilbaren ganzen Körperzahlen $\omega$, welche den Bedingungen genügen:
\FA{0-85}\[|N(\omega)| = |\omega^{(1)} \cdot \omega^{(2)} \cdots \omega^{(n)}| \leq N(\mathfrak{a}) \cdot t \tag{85}\]
\FA{0-86}\[\log \left| \frac{\omega^{(p)}}{\sqrt[n]{N(\omega)}} \right| = \sum\limits_{q=1}^{r} c_q \log |\varepsilon_q^{(p)}|; \quad 0 \leq c_q < 1. \qquad (p = 1, \ldots n) \tag{86}\]
Damit aber $\omega$ durch $\mathfrak{a}$ teilbar ist, ist notwendig und hinreichend, daß
\FA{0-87}\[\omega^{(p)} = \sum\limits_{k=1}^{n} x_k \alpha_k^{(p)} \qquad (p = 1, 2 \ldots n) \tag{87}\]
mit ganzen rationalen $x_1, \ldots x_n$, während $\alpha_1, \ldots \alpha_n$ eine bestimmte Basis des Ideals $\mathfrak{a}$ bedeutet. Mithin ist $w \cdot Z(t; A)$ die Anzahl der ganzen rationalen $x_1, \ldots x_n$, welche die drei Bedingungen \FR{0-85}{(85)}, \FR{0-86}{(86)}, \FR{0-87}{(87)} erfüllen, wobei nicht alle $x_i = 0$ sein sollen.

Wählt man jetzt für die $x_i$ beliebige reelle Werte, so gehören zu den entsprechenden $\omega^{(p)}$ auf Grund der Gleichungen \FR{0-86}{(86)} eindeutig bestimmte reelle $c_q$, sofern alle $\omega^{(p)} \neq 0$. Deutet man daher $x_1, \ldots x_n$ als rechtwinklige Cartesische Punktkoordinaten im $n$-dimensionalen Raume, und betrachtet zunächst nur solche Punkte, welche nicht auf einer der linearen Mannigfaltigkeiten niederer Dimension $\omega^{(p)} = 0$ liegen, so definieren die Ungleichungen \FR{0-85}{(85)}, \FR{0-86}{(86)} in dem übrig bleibenden Teil des Raumes offenbar einen ganz im Endlichen liegenden Bereich $B_t$; denn es ist ja
\[|\omega^{(p)}| = |\sqrt[n]{N(\omega)}| \, e^{\sum\limits_{q=1}^{r} c_q \log |\varepsilon_q^{(p)}|} \leq \sqrt[n]{t N(\mathfrak{a})} \, e^{rM}, \qquad (p = 1, 2 \ldots n)\]
wo $M$ den Betrag des absolut größten der Werte $\log |\varepsilon_q^{(p)}|$ bedeutet. Den Bereich $B_t$ ergänzen wir jetzt zu einem abgeschlossenen, ebenfalls noch im Endlichen liegenden Bereiche $B_t^*$, indem wir zu $B_t$ hinzunehmen diejenigen endlich vielen Teile der linearen Mannigfaltigkeiten $\omega^{(p)} = 0$, welche überdies die Bedingungen
\[\left\{ \begin{aligned}{}&|\omega^{(p)}| \leq e^{rM} \sqrt[n]{t N(\mathfrak{a})}; \qquad (p = 1, 2 \ldots n) \\ &\text{mindestens ein } \omega^{(p)} = 0 \end{aligned} \right.\]
erfüllen. Die Anzahl der Gitterpunkte $x_1, \ldots x_n$ (d. h. der Punkte mit ganzen rationalen Koordinaten), welche diesem abgeschlossenen Bereiche $B_t^*$ angehören, ist die um 1 (dem Nullpunkt entsprechend) vermehrte Anzahl $w Z(t; A)$. \emph{Die Anzahl der Gitterpunkte ist aber asymptotisch gleich dem Volumen dieses Bereiches.} Wenn nämlich $x_k = y_k \sqrt[n]{t}$ gesetzt wird, so geht der Bereich $B_t^*$ in \Pg{158}dem Raume der $x$ in den Bereich $B_1^*$ im Raume der $y$ über. Die Gitterpunkte $x$ entsprechen denjenigen Punkten $y$, deren Koordinaten die Form $\frac{\text{ganze rationale Zahl}}{\sqrt[n]{t}}$ haben; es ist also der $y$-Raum mit einem Netz von Würfeln mit der Kantenlänge $\frac{1}{\sqrt[n]{t}}$ bedeckt, und nach der Definition des Volumens, bzw. des vielfachen Integrales ist daher
\[\lim\limits_{\mathrm{t} = \infty} \frac{w Z(t; A)}{t} = \int\limits_{(B_1^*)} \cdots \int dy_1 \cdots dy_n = J.\]
Dabei ist $B_1^*$ derjenige Bereich, welcher durch die folgenden Ungleichungen beschrieben wird. Es sei gesetzt
\[\omega^{(p)} = \sum\limits_{k=1}^{n} y_k \alpha_k^{(p)}, \qquad (p = 1, 2 \ldots n)\]
und nun soll sein
\[0 < |\omega^{(1)} \cdot \omega^{(2)} \cdots \omega^{(n)}| \leq N(\mathfrak{a})\]
\[\log \left| \frac{\omega^{(p)}}{\sqrt[n]{N(\omega)}} \right| = \sum\limits_{q=1}^{r} c_q \log |\varepsilon_q^{(p)}| \quad \text{mit} \quad 0 \leq c_q < 1, \qquad (p, q = 1, 2 \ldots r)\]
oder
\[|\omega^{(p)}| \leq e^{rM} \sqrt[n]{N(\mathfrak{a})} \text{ und mindestens ein } \omega^{(p)} = 0.\]
Da dieser letzte Zusatz nur Mannigfaltigkeiten niederer Dimension definiert, liefert dieser Teil des Bereiches keinen Beitrag zu dem $n$-fachen Integral und diese Bedingungen können fortgelassen werden.

Zur Auswertung jenes Integrals $J$ führen wir an Stelle der $y$ als Variable die reellen und imaginären Teile der $\omega^{(p)}$ ein.

Wir setzen
\[\begin{aligned} z_p &= \omega^{(p)} \quad \text{für} \quad p = 1, 2 \ldots r_1, \\ z_p + i z_{p+r_2} &= \omega^{(p)} \quad \text{für} \quad p = r_1 + 1, \ldots r_1 + r_2, \end{aligned}\]
so daß die Funktionaldeterminante (wie bei Satz \Go{\Here-th-t-95}{95})
\[\left| \frac{\partial (z_1, \ldots z_n)}{\partial (y_1, \ldots y_n)} \right| = 2^{-r_2} N(\mathfrak{a}) |\sqrt{d}|.\]
Führen wir dann für $z_p$ und $z_{p+r_2}$ Polarkoordinaten ein:
\[\begin{aligned} z_p &= \varrho_p \cos \varphi_{p-r_1} \, (\varrho_p > 0, \; 0 \leq \varphi_{p-r_1} < 2\pi, \; p = r_1 + 1, \ldots r_1 + r_2), \\ z_{p+r_2} &= \varrho_p \sin \varphi_{p-r_1}, \end{aligned}\]
und der Symmetrie halber
\[z_p = \varrho_p, \quad p = 1, 2 \ldots r_1,\]
so ist \Pg{159}
\[\left| \frac{\partial (z_1, \ldots z_n)}{\partial (\varrho_1, \ldots \varrho_{r+1}, \varphi_1, \varphi_2 \ldots \varphi_{r_2})} \right| = \varrho_{r_1+1} \cdots \varrho_{r_1+r_2}\]
und der Bereich $B_1^*$ lautet in den neuen Variabeln
\[0 < \prod\limits_{p=1}^{r+1} |\varrho_p|^{e_p} \leq N(\mathfrak{a})\]
\[\log |\varrho_p| = \frac{1}{n} \log \prod\limits_{k=1}^{r+1} |\varrho_k|^{e_k} + \sum\limits_{q=1}^{r} c_q \log |\varepsilon_q^{(p)}|, \quad 0 \leq c_q < 1\]
\[\varrho_p > 0 \quad \text{und} \quad 0 \leq \varphi_{p-r_1} < 2\pi \quad \text{für} \quad p = r_1 + 1, \ldots r_1 + r_2.\]
Die Integration nach den $\varphi$ läßt sich ausführen, außerdem brauchen wir nur über den Teil des Bereiches mit $\varrho_1 > 0, \ldots \varrho_{r_1} > 0$ zu integrieren, wenn wir vor das Integral den Faktor $2^{r_1}$ setzen, und so ergibt sich
\[\begin{aligned} J &= \frac{2^{r_1+r_2}\Sic{50} \pi^{r_2}}{N(\mathfrak{a}) |\sqrt{d}|} \int \cdots \int \varrho_{r_1+1} \cdot \varrho_{r_1+2} \cdots \varrho_{r_1+r_2} \, d\varrho_1 \, d\varrho_2 \ldots d\varrho_{r+1} \\ &= \frac{2^{r_1+r_2} \pi^{r_2}}{N(\mathfrak{a}) |\sqrt{d}|} \int \cdots \int dv_1 \, dv_2 \ldots dv_{r+1}, \end{aligned}\]
wenn wir $v_k = \varrho_k^{e_k}$ einführen, und die Bedingungen für die $v$ lauten:
\[0 < v_1 \cdot v_2 \ldots v_{r+1} \leq N(\mathfrak{a}), \quad v_p > 0\]
\[\log v_p = \frac{e_p}{n} \log (v_1 \ldots v_{r+1}) + e_p \sum\limits_{q=1}^{r} c_q \log |\varepsilon_q^{(p)}|. \quad 0 \leq c_q < 1\]
Endlich führen wir an Stelle der $v$ als neue Variable die $c_1, \ldots c_r$ und
\[u = v_1 \cdot v_2 \ldots v_{r+1}\]
ein, wobei also
\[\log v_p = \frac{e_p}{n} \log u + e_p \sum\limits_{q=1}^{r} c_q \log |\varepsilon_q^{(p)}|,\]
\[\frac{\partial (v_1, \ldots v_{r+1})}{\partial (u, c_1, \ldots c_r)} = \frac{v_1 \cdot v_2 \ldots v_{r+1}}{u} \begin{vmatrix} e_1 \log |\varepsilon_1^{(1)}| & \ldots & e_1 \log |\varepsilon_r^{(1)}| \\ \dots & \dots & \dots \\ e_r \log |\varepsilon_1^{(r)}| & \ldots & e_r \log |\varepsilon_r^{(r)}| \end{vmatrix} = \pm R.\]
Schließlich kommt
\[J = \frac{2^{r_1+r_2} \pi^{r_2}}{N(\mathfrak{a}) |\sqrt{d}|} R \int\limits_{u=0}^{N(\mathfrak{a})} du \int\limits_{0 \leq c_q < 1} \ldots \int dc_1 \, dc_2 \ldots dc_r = \frac{2^{r_1+r_2} \pi^{r_2} R}{|\sqrt{d}|},\]
und damit ist Satz \Go{\Here-th-t-121}{121} bewiesen.

\setcounter{footnote}{0}\PaperStart{42}{§ 41. Die Dichtigkeit der Ideale und die Klassenzahl}
\SecTitle{\Pg{160}§~41.}{Die Dichtigkeit der Ideale und die Klassenzahl.}

Wenn wir die eben bewiesene Limesgleichung für jede einzelne Idealklasse ansetzen und darnach über alle Klassen summieren, ergibt sich sogleich der von Dirichlet-Dedekind gefundene Zusammenhang zwischen der Dichtigkeit der ganzen Ideale des Körpers und seiner Klassenzahl, nämlich

\AtKey{\Here-th-t-122}\emph{Satz 122. Es bezeichne $Z(t)$ die Anzahl aller ganzen Ideale des Körpers, deren Norm $\leq t$ ist. Dann gilt}
\FA{0-88}\[\lim\limits_{\mathrm{t} = \infty} \frac{Z(t)}{t} = h \cdot \varkappa, \tag{88}\]
\emph{wo $h$ die Klassenzahl des Körpers ist.}

Die Zahl $Z(t)$, in deren Definition der Klassenbegriff nicht mehr vorkommt, läßt sich nun auf andere Weise, nämlich vermöge der Kenntnis der Zerlegung der rationalen Primzahlen in dem Körper, berechnen; dadurch wird die Klassenzahl in Zusammenhang mit den Zerlegungsgesetzen gebracht, und in gewissen Fällen kann man heute daraus einen sehr merkwürdigen einfachen Ausdruck für die Klassenzahl ableiten, zu dem man bisher noch auf keinem anderen Wege gelangt ist.

Bedeutet nämlich $F(m)$ die Anzahl der ganzen Ideale des Körpers, deren Norm gleich der positiven Zahl $m$ ist, so ist offenbar
\[Z(t) = \sum\limits_{m=1}^{t} F(m).\]
Dabei bedeutet $\sum\limits_{m=1}^{t}$, daß der Summationsbuchstabe $m$ alle ganzen rationalen Zahlen durchläuft, wofür $1 \leq m \leq t$. Nun gilt weiter für zwei ganze rationale $a, b$
\FA{0-89}\[F(ab) = F(a) \cdot F(b), \quad \text{wenn} \quad (a, b) = 1. \tag{89}\]
Denn aus zwei ganzen Idealen $\mathfrak{a}$, $\mathfrak{b}$ mit $N(\mathfrak{a}) = a$, $N(\mathfrak{b}) = b$ entsteht ein Ideal $\mathfrak{c} = \mathfrak{a} \cdot \mathfrak{b}$ mit $N(\mathfrak{c}) = ab$. Und wenn umgekehrt $\mathfrak{c}$ ein ganzes Ideal mit der Norm $ab$, so setze man
\FA{0-90}\[(\mathfrak{c}, a) = \mathfrak{a}_1, \quad (\mathfrak{c}, b) = \mathfrak{b}_1; \tag{90}\]
durch Multiplikation folgt daraus
\[\mathfrak{a}_1 \cdot \mathfrak{b}_1 = (\mathfrak{c}^2, \mathfrak{c}a, \mathfrak{c}b, ab) = \mathfrak{c} \left( \mathfrak{c}, a, b, \frac{ab}{\mathfrak{c}} \right) = \mathfrak{c}.\]
Durch Übergang zu den Konjugierten ergibt sich aus \FR{0-90}{(90)} $N(\mathfrak{a}_1)$ als Teiler von $a^n$, also teilerfremd zu $b$ und $N(\mathfrak{b}_1)$ teilerfremd zu $a$, \Pg{161}während das Produkt $N(\mathfrak{a}_1) \cdot N(\mathfrak{b}_1) = ab$, mithin ist $N(\mathfrak{a}_1) = a$, $N(\mathfrak{b}_1) = b$, und $\mathfrak{c}$ ist also in zwei Faktoren zerlegt, deren Norm resp. $a$ und $b$ ist. Daraus folgt die Behauptung \FR{0-89}{(89)}.

Durch Benutzung dieser Formel läßt sich also allgemein die Berechnung von $F(m)$ auf die von $F(p^k)$, wo $p^k$ eine Primzahlpotenz ist, zurückführen.

Die rechnerische Durchführung der Bestimmung von $F(p^k)$ und damit von $F(m)$ wird nun wesentlich erleichtert durch Einführung einer neuen Funktion, durch die der Grenzprozeß \FR{0-88}{(88)} in einen der Rechnung bequemer zugänglichen Grenzprozeß transformiert wird. Diese Funktion ist die \emph{Zetafunktion von Dirichlet-Dedekind.}

\setcounter{footnote}{0}\PaperStart{43}{§ 42. Die Dedekindsche Zetafunktion}
\SecTitle{§~42.}{Die Dedekindsche Zetafunktion.}

Unter einer \Example{11}Dirichletschen Reihe versteht man eine Reihe von der Gestalt
\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s};\]
dabei ist $a_1, a_2, \ldots$ eine gegebene Zahlfolge, $s$ ist eine Variable, für die im folgenden nur reelle Werte in Frage kommen, und das Zeichen $n^s$ bedeutet den positiven Wert der Potenz. Die $a_n$ heißen die Koeffizienten der Reihe. Falls die Reihe konvergiert, stellt sie eine Funktion von $s$ dar.

\emph{Hilfssatz} a): Die Reihe $\sum\limits_{n=1}^{\infty} \frac{1}{n^s}$ konvergiert für $s > 1$, stellt hier eine stetige Funktion dar, die sogenannte Riemannsche Zetafunktion $\zeta(s)$, und weiter ist
\[\lim_{s=1} (s - 1)\zeta(s) = 1.\]

Aus der Definition des bestimmten Integrals folgt nämlich
\[\int\limits_{n}^{n+1} \frac{dx}{x^s} < \frac{1}{n^s} < \int\limits_{n-1}^{n} \frac{dx}{x^s}. \qquad (n > 1)\]
Daher konvergiert die Reihe für $s > 1$, stellt folglich als Reihe mit nur positiven stetigen Gliedern eine stetige Funktion $\zeta(s)$ vor, und es ist
\[\begin{gathered} \int\limits_{1}^{\infty} \frac{dx}{x^s} < \zeta(s) < \int\limits_{1}^{\infty} \frac{dx}{x^s} + 1 \\ 1 < (s - 1)\zeta(s) < s, \end{gathered}\]
woraus auch die Limesgleichung folgt.

\Pg{162}\emph{Hilfssatz} b): Es werde gesetzt
\[S(m) = a_1 + a_2 + \cdots + a_m, \quad \text{also} \quad a_n = S(n) - S(n - 1).\]
Wenn dann eine Zahl $\sigma(> 0)$ existiert, für welche der Quotient
\FA{0-91}\[\left|\frac{S(m)}{m^\sigma}\right| < A, \qquad (m = 1, 2, \ldots) \tag{91}\]
wo $A$ eine von $m$ unabhängige Konstante, dann konvergiert die Reihe $\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}$ für $s > \sigma$ und ist hier eine stetige Funktion von $s$.

Für alle positiven ganzen Zahlen $m$, $h$ ist nämlich
\[\begin{aligned} \sum\limits_{n=m}^{m+h} \frac{a_n}{n^s} &= \sum\limits_{n=m}^{m+h} \frac{S(n) - S(n - 1)}{n^s} = \frac{S(m + h)}{(m + h)^s} - \frac{S(m - 1)}{m^s} \\ &+ \sum\limits_{n=m}^{m+h-1} S(n) \left(\frac{1}{n^s} - \frac{1}{(n + 1)^s}\right). \end{aligned}\]
Wegen
\[\frac{1}{n^s} - \frac{1}{(n + 1)^s} = s \int\limits_{n}^{n+1} \frac{dx}{x^{s+1}}\]
folgt daher mit Rücksicht auf \FR{0-91}{(91)} für $s > \sigma$
\[\left|\sum\limits_{n=m}^{m+h} \frac{a_n}{n^s}\right| < \frac{2A}{m^{s-\sigma}} + As \int\limits_{m}^{\infty} \frac{dx}{x^{s-\sigma+1}} = \frac{2A}{m^{s-\sigma}} + \frac{As}{s - \sigma} \frac{1}{m^{s-\sigma}}.\]
Mithin konvergiert die Reihe für $s > \sigma$, und zwar gleichmäßig in jedem Intervall $\sigma + \delta \leq s \leq \sigma + \delta'$ (wo $\delta' > \delta > 0$), stellt also hier eine stetige Funktion von $s$ dar.

\emph{Hilfssatz} c): Wenn in den obigen Bezeichnungen
\[\lim_{m=\infty} \frac{S(m)}{m} = c,\]
so ist bei Annäherung an $s = 1$ (von $s > 1$ her)
\[\lim_{s=1} (s - 1) \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s} = c.\]

Nach b) konvergiert die Reihe für $s > 1$. Setzt man
\[S(n) = cn + \varepsilon_n n,\]
wo dann nach Voraussetzung $\lim\limits_{n=\infty} \varepsilon_n = 0$, und \Pg{163}
\[\varphi(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s},\]
so folgt wie oben für $s > 1$
\[|\varphi(s) - c\zeta(s)| = s \left|\sum\limits_{n=1}^{\infty} n\varepsilon_n \int\limits_{n}^{n+1} \frac{dx}{x^{s+1}}\right| < s \sum\limits_{n=1}^{\infty} |\varepsilon_n| \int\limits_{n}^{n+1} \frac{dx}{x^s}.\]
Zu einem beliebigen $\delta > 0$ wähle man nun eine ganze Zahl $N$ so, daß $|\varepsilon_n| < \delta$ für $n \geq N$, überdies $C$ so, daß für alle $n$ auch noch $|\varepsilon_n| < C$, so folgt
\[\begin{gathered} |(s - 1)\varphi(s) - c(s - 1)\zeta(s)| < Cs(s - 1) \sum\limits_{n=1}^{N-1} \int\limits_{n}^{n+1} \frac{dx}{x} \\ + \delta s(s - 1) \sum\limits_{N}^{\infty} \int\limits_{n}^{n+1} \frac{dx}{x^s} < Cs(s - 1) \log N + \delta s(s - 1) \int\limits_{N}^{\infty} \frac{dx}{x^s}. \end{gathered}\]
Da der letzte Ausdruck gegen $\delta$ konvergiert, wenn $s$ nach 1 konvergiert, so muß
\[\lim_{s=1} \{(s - 1)\varphi(s) - c(s - 1)\zeta(s)\} = 0\]
sein, womit unter Berücksichtigung von a) unser Hilfssatz c) bewiesen ist.

Nunmehr ordnen wir jedem algebraischen Zahlkörper $k$ eine Funktion einer kontinuierlichen Variabeln $s$ zu, die sog. \textbf{Zetafunktion von $\mathbf{k}$,} wie sie Dirichlet für quadratische Körper, Dedekind für beliebige $k$ eingeführt hat, nämlich
\FA{0-92}\[\zeta_k(s) = \sum\limits_{\mathfrak{a}} \frac{1}{N(\mathfrak{a})^s}. \tag{92}\]
Hierin soll $\mathfrak{a}$ alle ganzen von Null verschiedenen Ideale von $k$ einmal durchlaufen. Unter Benutzung der Bezeichnung $F(n)$ aus dem \Go{\Here-42}{vorigen Paragraphen} schreibt sich die Reihe auch als
\[\zeta_k(s) = \sum\limits_{n=1}^{\infty} \frac{F(n)}{n^s}\]
und aus dem Grenzwertsatz \Go{\Here-th-t-122}{122} und dem Hilfssatz b) und c) ergibt sich

\AtKey{\Here-th-t-123}\emph{Satz 123. $\zeta_k(s)$ ist durch die für $s > 1$ konvergente Reihe \FR{0-92}{(92)} als stetige Funktion von $s$ definiert, und bei Annäherung an $s = 1$ ist}
\[\lim_{s=1} (s - 1)\zeta_k(s) = h \cdot \varkappa.\]

\Pg{164}Aus dieser Formel gewinnt man nun eine Möglichkeit, $h$ zu berechnen, wenn man die Funktion $\zeta_k(s)$ in wesentlich anderer Art mit Hilfe der Primideale von $k$ ausdrückt.

\AtKey{\Here-th-t-124}\emph{Satz 124. Für $s > 1$ gilt die Gleichung}
\FA{0-93}\[\zeta_k(s) = \prod\limits_{\mathfrak{p}} \frac{1}{1 - \frac{1}{N(\mathfrak{p})^s}}; \tag{93}\]
\emph{hier durchläuft $\mathfrak{p}$ alle verschiedenen Primideale von $k$.}

Zunächst konvergiert nämlich dieses Produkt, weil $\sum\limits_{\mathfrak{p}} \frac{1}{N(\mathfrak{p})^s}$ als Bestandteil der Reihe für $\zeta_k(s)$ konvergiert. Für den einzelnen Faktor erhält man eine konvergente Reihe positiver Glieder
\FA{0-94}\[\frac{1}{1 - N(\mathfrak{p})^{-s}} = 1 + \frac{1}{N(\mathfrak{p})^s} + \frac{1}{N(\mathfrak{p}^2)^s} + \cdots \tag{94}\]
Multiplizieren wir rein formal diese Ausdrücke für alle $\mathfrak{p}$, so ergibt sich eine Reihe mit den Gliedern
\[\frac{1}{N(\mathfrak{p}_1^{a_1} \mathfrak{p}_2^{a_2} \ldots \mathfrak{p}_r^{a_r})^s},\]
wo unter dem Zeichen Norm jedes Potenzprodukt von Primidealen genau einmal auftritt. Nach dem Fundamentalsatz erhält man in dieser Form aber jedes ganze Ideal von $k$ genau einmal, d. h. es treten genau sämtliche Glieder der konvergenten Reihe $\zeta_k(s)$ je einmal auf. Da nun aber für $s > 1$ die Reihe in dem einzelnen Faktor, wie auch das Produkt absolut konvergiert, so folgt aus der formalen Übereinstimmung der Reihenglieder auch die Gleichheit der Reihenwerte, d. h. die Richtigkeit von \FR{0-93}{(93)}.

\AtKey{\Here-th-t-125}\emph{Satz 125. Die Bestimmung der Klassenzahl $h$ wird nach Dedekind auf die Bestimmung der Primideale des Körpers zurückgeführt durch die Gleichung}
\FA{0-95}\[h \cdot \varkappa = \lim_{s=1} (s - 1) \prod\limits_{\mathfrak{p}} \frac{1}{1 - \frac{1}{N(\mathfrak{p})^s}}. \tag{95}\]

Diese fundamentale Formel ist also, wie schon erwähnt, nur eine andere Schreibweise für die Gleichung \FR{0-88}{(88)}, ist aber als Ausgangspunkt der weiteren Rechnung bequemer als jene.

Während nun in denjenigen Körpern, wo die Zerlegung der rationalen Primzahlen $p$ in Primideale bekannt ist, hieraus sich ein brauchbarer Ausdruck für die Klassenzahl herleiten läßt (vgl. \Go{\Here-52}{§ 51}, wo die Rechnung für die quadratischen Körper durchgeführt wird), kann man nun umgekehrt auch aus Satz \Go{\Here-th-t-123}{123} und \Go{\Here-th-t-124}{124} Aussagen über die \Pg{165}Primideale gewinnen, indem man nur von der Tatsache Gebrauch macht, daß jedenfalls $h \cdot \varkappa$ von Null verschieden ist. Davon wird in dem nächsten Paragraphen die Rede sein.

\setcounter{footnote}{0}\PaperStart{44}{§ 43. Die Verteilung der Primideale 1. Grades, insbesondere der rationalen Primzahlen in arithmetischen Reihen}
\SecTitle{§~43.}{Die Verteilung der Primideale 1. Grades, insbesondere der rationalen Primzahlen in arithmetischen Reihen.}

Aus Satz \Go{\Here-th-t-123}{123} ergibt sich nämlich sofort: Die Dedekindsche Zetafunktion $\zeta_k(s)$ wird bei Annäherung an $s = 1$ von der ersten Ordnung unendlich groß, derart, daß
\FA{0-96}\[\log \zeta_k(s) = \log \frac{1}{s-1} + g(s), \tag{96}\]
wo $g(s)$ eine bei Annäherung an $s = 1$ beschränkt bleibende Funktion ist. Aus der Produktdarstellung \FR{0-93}{(93)} aber folgt dann

\AtKey{\Here-th-t-126}\emph{Satz 126. Durchläuft $\mathfrak{p}_1$ nur die verschiedenen Primideale ersten Grades in $k$, so ist für $s > 1$}
\FA{0-97}\[\sum\limits_{\mathfrak{p}_1} \frac{1}{N(\mathfrak{p}_1)^s} = \log \frac{1}{s-1} + g_1(s), \tag{97}\]
\emph{wo wieder $g_1(s)$ bei Annäherung an $s = 1$ beschränkt bleibt. Es gibt also in $k$ unendlich viele Primideale ersten Grades.}

\emph{Beweis}: Es durchlaufe $\mathfrak{p}_f$ die verschiedenen Primideale vom Grade $f$ für $f = 1, 2 \ldots n$. (Natürlich brauchen nicht für jedes $f$ auch $\mathfrak{p}_f$ zu existieren.) Da nun in einer gegebenen rationalen Primzahl $p$ höchstens $n$ verschiedene Primideale von $k$ aufgehen, so ist jedenfalls für $s > 1$
\[1 \leq \prod\limits_{\mathfrak{p}_f} \frac{1}{1 - \frac{1}{N(\mathfrak{p}_f)^s}} \leq \prod\limits_{p} \frac{1}{\left(1 - \frac{1}{p^{fs}}\right)^n} = \zeta(fs)^n.\]

Das Produkt über $\mathfrak{p}_f$ bleibt daher, wenn $s$ gegen 1 konvergiert, für $f \geq 2$ zwischen zwei festen positiven Schranken. Das Unendlichwerden von $\zeta_k(s)$ wird daher allein durch die Primideale $\mathfrak{p}_1$ hervorgerufen, und zwar ist beim Übergang zu den Logarithmen
\FA{0-98}\[\log \zeta_k(s) = - \sum\limits_{\mathfrak{p}_1} \log \left(1 - \frac{1}{N(\mathfrak{p}_1)^s}\right) + f(s), \tag{98}\]
wo wieder $f(s)$ beschränkt bleibt. Wegen $N(\mathfrak{p}_1) \geq 2$ ist aber für $s \geq 1$
\[\begin{gathered} - \log \left(1 - \frac{1}{N(\mathfrak{p}_1)^s}\right) = \frac{1}{N(\mathfrak{p}_1)^s} + \varphi(\mathfrak{p}_1, s), \\ 0 \leq \varphi(\mathfrak{p}_1, s) = \frac{1}{2} \frac{1}{N(\mathfrak{p}_1)^{2s}} + \frac{1}{3} \frac{1}{N(\mathfrak{p}_1)^{3s}} + \cdots \\ < \frac{1}{N(\mathfrak{p}_1)^{2s}} \left(1 + \frac{1}{2^s} + \frac{1}{4^s} + \cdots\right) < \frac{2}{N(\mathfrak{p}_1)^{2s}}, \end{gathered}\]
\Pg{166}und daher ist die Summe über $\mathfrak{p}_1$
\[0 \leq \sum\limits_{\mathfrak{p}_1} \varphi(\mathfrak{p}_1, s) \leq 2 \sum\limits_{\mathfrak{p}_1} \frac{1}{N(\mathfrak{p}_1)^{2s}} \leq 2n \sum\limits_{p} \frac{1}{p^{2s}} \leq 2n \sum\limits_{p} \frac{1}{p^2},\]
d. h. für $s \geq 1$ beschränkt. In Verbindung mit \FR{0-98}{(98)} folgt daher, daß
\[\log \zeta_k(s) - \sum\limits_{\mathfrak{p}_1} \frac{1}{N(\mathfrak{p}_1)^s}\]
beschränkt bleibt, wenn $s$ gegen 1 konvergiert, und damit nach \FR{0-96}{(96)} die Behauptung \FR{0-97}{(97)}. Die Summe über $\mathfrak{p}_1$ wird also bei Annäherung an $s = 1$ beliebig groß und muß daher notwendig aus unendlich vielen Gliedern bestehen.

Dieser allgemeine für jeden algebraischen Zahlkörper geltende Satz gestattet nun, sehr wichtige Tatsachen der rationalen Arithmetik zu beweisen, welche sich auf die Verteilung der Primzahlen beziehen.

Wählen wir nämlich als Körper $k$ den \Example{60}Körper der $m$\textsuperscript{ten} Einheitswurzeln. In ihm sind die Normen der Primideale 1. Grades nach Satz \Go{\Here-th-t-92}{92} genau die rationalen Primzahlen $p$ mit der Kongruenzeigenschaft $p \equiv 1 \pmod{m}$, abgesehen von endlich vielen Ausnahmen. Mithin folgt aus Satz \Go{\Here-th-t-126}{126}

\AtKey{\Here-th-t-127}\emph{Satz 127. Es gibt unendlich viele positive rationale Primzahlen, mit der Eigenschaft $p \equiv 1 \pmod{m}$.}

Ist $n_0$ der Grad des Körpers der $m$\textsuperscript{ten} Einheitswurzeln (der nach \Go{\Here-31}{§ 30} nicht größer als $\varphi(m)$ ist), so gehen in einem solchen $p$ genau $n_0$ verschiedene Primideale von $k$ auf, und die Gleichung \FR{0-97}{(97)} lautet hier also
\FA{0-99}\[n_0 \sum\limits_{p \equiv 1 (m)} \frac{1}{p^s} = \log \frac{1}{s-1} + g_1(s). \tag{99}\]

Dirichlet hat nun gezeigt, wie man hieraus durch relativ einfache formale Überlegungen auch über das Vorhandensein von Primzahlen in anderen Restklassen mod. $m$ Aufschluß erhalten kann. Zu diesem Zwecke führen wir die Restcharaktere $\chi(a)$ nach dem Modul $m$ ein, wie sie in \Go{\Here-16}{§ 15} definiert worden sind.

\AtKey{\Here-th-t-128}\emph{Satz 128. Bedeutet $\chi(n)$ einen Restcharakter von $n$} mod. \emph{$m$, so ist die Dirichletsche Reihe}
\[L(s, \chi) = \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s}\]
\emph{für $s > 1$ absolut konvergent, und es gilt, solange $s > 1$, auch die Produktdarstellung} \Pg{167}
\FA{0-100}\[L(s, \chi) = \prod\limits_{p} \frac{1}{1 - \frac{\chi(p)}{p^s}}, \tag{100}\]
\emph{in welcher $p$ alle positiven rationalen Primzahlen durchläuft. Ist $\chi$ überdies nicht der Hauptcharakter, so ist die unendliche Reihe für $L(s, \chi)$ sogar für $s > 0$ konvergent.}

Die absolute Konvergenz der Reihe und des Produktes für $s > 1$ ergibt sich zunächst sofort daraus, daß die Koeffizienten $\chi(n)$ dem Betrage nach nicht größer als 1 sind, da $\chi(n)$ entweder eine Einheitswurzel oder, falls $(n, m) > 1$, gleich 0 ist. Wegen der Regel
\[\chi(ab) = \chi(a)\chi(b)\]
für je zwei positive ganze Zahlen $a, b$ erhalten wir weiter für den einzelnen Faktor des unendlichen Produktes
\[\frac{1}{1 - \frac{\chi(p)}{p^s}} = 1 + \frac{\chi(p)}{p^s} + \frac{\chi(p^2)}{p^{2s}} + \cdots\]
und hieraus durch Multiplikation wegen der absoluten Konvergenz wie oben beim Beweise von Satz \Go{\Here-th-t-124}{124} die Behauptung \FR{0-100}{(100)}.

Ist endlich $\chi$ nicht der Hauptcharakter $\chi_1$ mod. $m$, so ist nach der Grundeigenschaft der Charaktere $\sum\limits_{n} \chi(n) = 0$, wenn $n$ irgendein volles Restsystem mod. $m$ durchläuft. Ist daher die ganze Zahl $x = y \cdot m + r$, wo $y, r$ ganz und $0 \leq r < m$, so ist
\[\left| \sum\limits_{n=1}^{x} \chi(n) \right| = \left| \sum\limits_{n=1}^{ym} \chi(n) + \sum\limits_{n=0}^{r} \chi(n) \right| = \left| \sum\limits_{n=0}^{r} \chi(n) \right| \leq m,\]
also beschränkt für ins Unendliche wachsende $x$, und nach Hilfssatz b) des \Go{\Here-43}{vorigen Paragraphen} konvergiert die Dirichletsche Reihe für $s > 0$. Insbesondere folgt hieraus, daß die Funktionen $L(s, \chi)$ auch noch im Punkte $s = 1$ stetig sind, falls $\chi$ nicht der Hauptcharakter ist.

\AtKey{\Here-th-t-129}\emph{Satz 129. Für jeden Charakter $\chi$} mod. \emph{$m$ ist, wenn $s > 1$,}
\[\log L(s, \chi) = \sum\limits_{p} \frac{\chi(p)}{p^s} + g(s, \chi),\]
\emph{wo $g(s, \chi)$ bei Annäherung an $s = 1$ beschränkt bleibt.}

Erklären wir nämlich die Funktion log für $s > 0$ durch die konvergente Reihe
\[\log \frac{1}{1 - \frac{\chi(p)}{p^s}} = \frac{\chi(p)}{p^s} + \frac{1}{2} \frac{\chi(p^2)}{p^{2s}} + \frac{1}{3} \frac{\chi(p^3)}{p^{3s}} + \cdots = \frac{\chi(p)}{p^s} + \frac{f(s, p)}{p^{2s}},\]
wo offenbar \Pg{168}
\[|f(s, p)| \leq 1 \quad \text{für} \quad p \geq 2, \quad s \geq 1,\]
so konvergiert für $s > 1$ auch die über alle positiven Primzahlen $p$ erstreckte Summe dieser Ausdrücke, und diese stellt daher einen der unendlich vielen Werte von $\log L(s, \chi)$ dar. Für diesen gilt dann Satz \Go{\Here-th-t-129}{129}.

Überdies ist mit dem Hauptcharakter $\chi = \chi_1$ genauer
\FA{0-101}\[\log L(s, \chi_1) = \log \frac{1}{s-1} + H(s), \tag{101}\]
wo $H(s)$ für $s \geq 1$ endlich bleibt.

Denn wenn man in \FR{0-97}{(97)} für $k$ den Körper $k(1)$ wählt, ergibt sich, daß
\[\sum\limits_{p} \frac{1}{p^s} - \log \frac{1}{s-1}\]
für $s \rightarrow 1$ endlich bleibt; andrerseits ist $\chi_1(p)$ im allgemeinen $= 1$ und von 1 verschieden $(= 0)$ nur für die endlich vielen Primzahlen $p$, die in $m$ aufgehen, wodurch in der Tat \FR{0-101}{(101)} bewiesen ist.

Um von hier nun auf Summen zu kommen, welche nur über die Primzahlen einer Restklasse mod. $m$ erstreckt werden, sei $a$ eine beliebige ganze, rationale zu $m$ teilerfremde Zahl, und $b$ eine solche ganze rationale Zahl, daß
\[ab \equiv 1 \pmod{m}.\]
Dann ist, solange $s > 1$, falls $\sum\limits_{\chi}$ eine über alle Charaktere $\chi$ mod. $m$ zu erstreckende Summe bedeutet,
\[\sum\limits_{\chi} \chi(b) \log L(s, \chi) = \sum\limits_{\chi} \chi(b) \sum\limits_{p} \frac{\chi(p)}{p^s} + \sum\limits_{\chi} \chi(b) g(s, \chi).\]
Die letzte Summe, welche mit $f(s)$ bezeichnet sei, bleibt jedenfalls endlich, wenn $s$ gegen 1 konvergiert. In der Doppelsumme ist aber
\[\sum\limits_{\chi} \chi(b)\chi(p) = \sum\limits_{\chi} \chi(bp) = \left\{ \begin{array}{cll} 0, & \text{wenn} & bp \not\equiv 1 \pmod{m}, \\ \varphi(m), & \text{wenn} & bp \equiv 1 \pmod{m}, \end{array} \right.\]
so daß man also erhält
\FA{0-102}\[\sum\limits_{\chi} \chi(b) \log L(s, \chi) = \varphi(m) \sum\limits_{p \equiv a \pmod{m}} \frac{1}{p^s} + f(s), \tag{102}\]
worin nun die Summe nur über die positiven Primzahlen $p$ zu erstrecken ist, die $\equiv a \pmod{m}$ sind.

Lassen wir hierin endlich $s$ gegen den kritischen Wert 1 konvergieren. Auf der linken Seite wird dann das Glied, welches mit \Pg{169}dem Hauptcharakter $\chi = \chi_1$ gebildet ist, positiv unendlich groß nach \FR{0-101}{(101)}; \emph{falls also die übrigen Summanden endlich bleiben, wächst auch die ganze linke Seite von} \FR{0-102}{(102)} \emph{über alle Grenzen,} und folglich muß dann die Summe rechts unendlich viele Glieder enthalten, es gibt dann also unendlich viele $p$, welche $\equiv a \pmod{m}$ sind.

Darnach bleibt also der wesentliche Punkt des Dirichletschen Gedankenganges der Nachweis folgender Behauptung:

Wenn $\chi$ nicht der Hauptcharakter ist, so bleiben die Größen $\log L(s, \chi)$ bei Annäherung an $s = 1$ endlich.

Da nun nach dem letzten Teil von Satz \Go{\Here-th-t-128}{128} diese $L(s, \chi)$ für $s > 0$ stetige Funktionen von $s$ sind, so ist die Behauptung identisch mit

\AtKey{\Here-th-t-130}\emph{Satz 130. Wenn $\chi$ nicht der Hauptcharakter ist, so ist}
\[L(1, \chi) = \lim\limits_{s=1} L(s, \chi) \neq 0.\]

Dieses Nichtverschwinden der $L$-Reihen ist nun eine unmittelbare Folge davon, daß $\zeta_k(s)$ bei $s = 1$ von der ersten Ordnung unendlich wird. Denn aus \FR{0-102}{(102)} folgt für $a = b = 1$
\[\sum\limits_{\chi} \log L(s, \chi) = \varphi(m) \sum\limits_{p \equiv 1 \pmod{m}} \frac{1}{p^s} + G(s)\]
und unter Benutzung von \FR{0-99}{(99)} hieraus
\FA{0-103}\[\sum\limits_{\chi} \log L(s, \chi) = \frac{\varphi(m)}{n_0} \log \frac{1}{s-1} + G_1(s) \tag{103}\]
mit endlich bleibendem $G(s)$ und $G_1(s)$. Auf der linken Seite wird nun das dem Hauptcharakter $\chi_1$ entsprechende Glied nach \FR{0-101}{(101)} unendlich groß, und für den übrig bleibenden Teil ergibt sich daher
\[\begin{gathered} \sum\limits_{\chi \neq \chi_1} \log L(s, \chi) = \left(\frac{\varphi(m)}{n_0} - 1\right) \log \frac{1}{s-1} + G_2(s), \\ \prod\limits_{\chi \neq \chi_1} L(s, \chi) = \left(\frac{1}{s-1}\right)^{\frac{\varphi(m)}{n_0} - 1} e^{G_2(s)}. \end{gathered}\]
Wie schon erwähnt, ist $\varphi(m) \geq n_0$; nun wird die rechte Seite bei Annäherung an $s = 1$ unendlich groß, falls $\varphi(m) > n_0$, während das Produkt links sicher endlich bleibt, weil dies für jeden Faktor gilt. Also folgt \emph{erstens} $\varphi(m) = n_0$; \emph{zweitens} ist dann die ganze rechte Seite
\[e^{G_2(s)},\]
die als Exponentialgröße aber sicher nicht gegen 0 konvergiert. Also \Pg{170}ist dies auch für die linke Seite der Fall, d. h. da jeder Faktor links einen endlichen Grenzwert besitzt, es gilt in der Tat Satz \Go{\Here-th-t-130}{130}.

Damit ist dann, wie oben gezeigt, die berühmte Aussage von Dirichlet bewiesen:

\AtKey{\Here-th-t-131}\emph{Satz 131. Wenn $(a, m) = 1$, so gibt es unendlich viele positive Primzahlen $p$, wofür $p \equiv a \pmod{m}$. D. h. $p = mx + a$ stellt für $x = 1, 2, 3, \ldots$} in inf. \emph{unendlich oft eine Primzahl dar.}

Als ein Nebenresultat ergibt sich bei dem Beweise die Gleichung
\[\varphi(m) = n_0,\]
d. h. aus den Zerlegungsgesetzen folgt auch der genaue Grad des Körpers der $m$\textsuperscript{ten} Einheitswurzeln. Damit ist also bewiesen, daß die in \Go{\Here-31}{§ 30} aufgestellte algebraische Gleichung für $\zeta = e^{\frac{2\pi i}{m}}$ im Körper der rationalen Zahlen irreduzibel ist.

Gehen wir noch einmal die Schlußkette durch, welche uns zu dem Beweise von Satz \Go{\Here-th-t-131}{131} führte, so erscheint als der schwierigste Punkt der Nachweis, daß $L(1, \chi) \neq 0$, und dieser wurde geführt nach Gl. \FR{0-103}{(103)} auf Grund der Tatsache, daß die Funktion $\zeta_k(s)$ bei $s = 1$ von erster Ordnung unendlich wird. Dieses wiederum basiert auf den Sätzen aus \Go{\Here-41}{§ 40} über die Dichtigkeit der Ideale, zu deren Beweis die ganze Theorie der Einheiten erforderlich war. Es ist nun von Wichtigkeit, daß man an Stelle dieser zahlentheoretischen Hilfsmittel auch genauere Kenntnisse der funktionentheoretischen Eigenschaften der $L(s, \chi)$ mit demselben Erfolg verwenden kann. Hierüber mögen noch einige orientierende Bemerkungen folgen:

Zunächst läßt sich nach Hilfssatz b, \Go{\Here-43}{§ 42} beweisen, daß $L(s, \chi)$ bei $s = 1$ differentiierbar ist (durch gliedweise Differentiation der Reihe) und daß daher, wenn $L(1, \chi) = 0$ sein sollte, diese Funktion bei $s = 1$ in mindestens 1. Ordnung Null wird, weil dann
\[\lim\limits_{s=1} \frac{L(s, \chi)}{s-1} = \lim\limits_{s=1} \frac{L(s, \chi) - L(1, \chi)}{s-1} = \left.\frac{dL(s, \chi)}{ds}\right|_{s=1}\]
vorhanden ist. Andrerseits ist das Produkt aller $\varphi(m)$ Reihen für $s > 1$ eine konvergente Reihe mit lauter positiven Gliedern; denn wenn $p$ in der Gruppe der Restklassen mod. $m$ ein Element vom Grade $f$ ist, so sind nach Satz \Go{\Here-th-t-32}{32} die $\varphi(m)$ Zahlen $\chi(p)$ sämtliche $f$\textsuperscript{ten} Einheitswurzeln, jede gleich oft; also ist
\[\prod\limits_{\chi} \left(1 - \frac{\chi(p)}{p^s}\right) = \left(1 - \frac{1}{p^{fs}}\right)^e, \quad \left(e = \frac{\varphi(m)}{f}\right),\]
\Pg{171}und $\prod\limits_{\chi} L(s, \chi)$ ist darnach eine Reihe mit positiven Koeffizienten, und zwar $> 1$ für alle $s > 1$. Da nun die dem Hauptcharakter entsprechende Reihe $L(s, \chi_1)$, von unwesentlichen Faktoren abgesehen, mit $\zeta(s)$ übereinstimmt, wird sie in 1. Ordnung unendlich bei $s = 1$; und da die übrigen $L(s, \chi)$ entweder in mindestens 1. Ordnung Null werden oder jedenfalls einen endlichen Grenzwert haben, kann höchstens ein einziger Faktor $L(1, \chi)$ gleich Null sein. Und zwar muß dann das $\chi$, bei dem dies eintritt, ein reeller Charakter sein (der also nur die Werte $\pm 1, 0$ hat, d. h. ein quadratischer Charakter mod. $m$ ist). Denn wenn $\chi$ ein nicht-reeller Charakter ist, so ist die konjugiert-imaginäre Funktion $\bar{\chi}$ ebenfalls ein Charakter mod. $m$, aber von $\chi$ verschieden, und aus dem Verschwinden von $L(1, \chi)$ folgt dann auch das der konjugiert-imaginären Größe $L(1, \bar{\chi})$, was nach dem Obigen aber nicht vorkommen kann. Somit ist nur nachzuweisen daß $L(1, \chi) \neq 0$ für alle quadratischen Charaktere $\chi$.

Hier hat nun \emph{Mertens}\footnote{\emph{Mertens,} Über das Nichtverschwinden Dirichletscher Reihen mit reellen Gliedern. Sitzungsber. d. Akad. d. Wiss. in Wien, math.-naturw. Klasse, Bd. 104 (1895).} durch eine direkte Abschätzung der reellen Reihenglieder diese Behauptung bewiesen. So entsteht ein von der Körpertheorie unabhängiger Beweis des Dirichletschen Satzes.

Dirichlet selbst benutzte das quadratische Reziprozitätsgesetz, vermittels dessen sich zeigt, daß die den reellen Charakteren zugeordneten Reihen $L(s, \chi)$ als Faktoren in den Zetafunktionen gewisser quadratischer Zahlkörper auftreten und dann aus diesem Grunde bei $s = 1$ nicht Null sein können. Er braucht also im Vergleich zu dem oben geführten Beweis nicht die Arithmetik der Kreisteilungskörper, sondern nur die der quadratischen Körper.

Die letzte Gruppe bilden die \emph{rein funktionentheoretischen Beweise,} sie sind am weitesten verallgemeinerungsfähig. Bei ihnen werden die Funktionen $L(s, \chi)$ als analytische Funktionen der komplexen Variabeln $s$ untersucht. Es wird gezeigt, daß die $L(s, \chi)$ für alle endlichen Werte von $s$ reguläre analytische Funktionen von $s$ sind, mit Ausnahme von $L(s, \chi_1)$, das nur bei $s = 1$ einen Pol 1. Ordnung besitzt. Falls nun eine der $L$-Reihen bei $s = 1$ Null wäre, müßte das Produkt aller eine überall im Endlichen reguläre Funktion von $s$ sein. Der Widerspruch ergibt sich dann daraus, daß eine solche Dirichletsche Reihe mit positiven Koeffizienten vermöge eines all\Pg{172}gemeinen Satzes der Funktionentheorie mindestens eine singuläre Stelle im Endlichen besitzen muß.\footnote{Siehe etwa \emph{E. Landau}, Handbuch der Lehre von der Verteilung der Primzahlen (Leipzig 1909) Bd. I, § 121; oder \emph{Hecke,} Über die $L$-Funktionen und den Dirichletschen Primzahlsatz für einen beliebigen Zahlkörper (Nachr. v. d. K. Ges. d. Wissensch. zu Göttingen 1917).}

Der Gedanke, welcher der Dirichletschen Methode der Einführung von Gruppencharakteren zugrunde liegt, ist weitgehender Verallgemeinerung fähig: Wir können statt der Einteilung der rationalen Zahlen in $k(1)$ in Restklassen mod. $m$ auch ausgehen von den Zahlen irgendeines Körpers $k$, welche in anderer Art in Klassen eingeteilt werden, die eine Abelsche Gruppe bilden.\footnote{Ein allgemeiner Ansatz in dieser Richtung stammt von \emph{H. Weber,} Über Zahlengruppen in algebraischen Körpern I. II. III. Math. Ann. 48. 49. 50 (1897/98).} Endlich läßt sich auch Satz \Go{\Here-th-t-126}{126} unmittelbar auf andere Körper, an Stelle von $k\left(e^{\frac{2\pi i}{m}}\right)$, anwenden, auch auf Relativkörper. Und jedesmal erhält man aus der Kenntnis des Zerlegungsgesetzes den Nachweis der Existenz von unendlich vielen Primzahlen bzw. Primidealen des Grundkörpers mit gewissen Eigenschaften. Für den quadratischen Körper werden diese Ansätze im nächsten Kapitel (\Go{\Here-49}{§ 48}) näher ausgeführt werden.

\KOpening{C7}{1}{\Pg{173}Kapitel VII.}{Der quadratische Zahlkörper.}{Kapitel VII. Der quadratische Zahlkörper}

\setcounter{footnote}{0}\PaperStart{45}{§ 44. Zusammenstellung. Das System der Idealklassen}
\SecTitle{§~44.}{Zusammenstellung. Das System der Idealklassen.}

Der quadratische Zahlkörper, welcher in \Go{\Here-30}{§ 29} bereits als Beispiel behandelt wurde, soll in diesem Kapitel genauer weiter diskutiert werden. Wir erinnern zunächst noch einmal an das dort Bewiesene:

Sei $D$ eine positive oder negative ganze rationale Zahl, von 1 verschieden, und durch keine rationale Quadratzahl außer 1 teilbar. Die Zahl $\sqrt{D}$ erzeugt dann den allgemeinsten quadratischen Körper. Seine Diskriminante ist
\[\begin{aligned}{}&d = D, \quad \text{wenn} \quad D \equiv 1 \pmod{4} \\ &d = 4D, \quad \text{wenn} \quad D \equiv 2 \quad \text{oder} \quad 3 \pmod{4}. \end{aligned}\]
Eine Basis ist in jedem Falle $1, \frac{d + \sqrt{d}}{2}$. Jede ganze Zahl der Körper hat die Form $\alpha = \frac{x + y\sqrt{d}}{2}$ mit ganzen rationalen $x, y$. Eine ungrade positive Primzahl $p$ zerfällt in zwei verschiedene oder gleiche Primfaktoren oder bleibt unzerlegt, je nachdem, ob das quadratische Restsymbol $\left(\frac{d}{p}\right)$ den Wert 1 oder 0 oder $-1$ besitzt.

Wir definieren jetzt das \textbf{quadratische Restsymbol mit dem Nenner 2,} aber nur für solche Zähler $d$, welche Diskriminanten quadratischer Körper sind:

Wenn $d$ grade, so sei $\left(\frac{d}{2}\right) = 0$.

Wenn $d$ ungrade, so sei $\left(\frac{d}{2}\right) = +1$, wenn $d$ quadratischer Rest mod. 8, und $\left(\frac{d}{2}\right) = -1$, wenn $d$ quadratischer Nichtrest mod. 8.

Das Zerlegungsgesetz für die Zahl 2 in $k(\sqrt{d})$ lautet dann formal ebenso wie das oben angegebene für ungerade $p$.

Im \emph{reellen} quadratischen Körper ist die Anzahl der Grundeinheiten nach Satz \Go{\Here-th-t-100}{100} gleich 1. Da die einzigen reellen Einheits\Pg{174}wurzeln $\pm 1$ sind, so sind sämtliche Einheiten des Körpers die Zahlen $\pm \varepsilon^n$ $(n = 0, \pm 1, \pm 2, \ldots)$, wo $\varepsilon$ eine Grundeinheit; letztere ist durch die Zusatzbedingung $\varepsilon > 1$ offenbar eindeutig fixiert. Die sämtlichen Einheiten $\eta = \frac{x + y\sqrt{d}}{2}$ erhält man offenbar durch die Lösung der Gleichung $N(\eta) = \pm 1$, d. h.
\FA{0-104}\[x^2 - dy^2 = \pm 4 \tag{104}\]
in ganzen rationalen $x, y$. Das ist die sog. \emph{\Example{74}Pellsche Gleichung.}

Im \emph{imaginären} quadratischen Körper ist jede Einheit $\eta$ eine Einheitswurzel. Für $d < 0$ hat die obige Gleichung (wo dann natürlich das obere Zeichen gelten muß) außer der trivialen Lösung $y = 0$, $x = \pm 1$\Sic{51}, d. h. $\eta = \pm 1$, nur für $d \geq -4$ Lösungen, und zwar für $d = -4$ die zwei weiteren Lösungen $x = 0$, $y = \pm 1$, und für $d = -3$ vier weitere Lösungen $x = \pm 1$, $y = \pm 1$. Die Anzahl $w$ der Einheitswurzeln ist also in $k(\sqrt{-3})$, dem Körper der dritten Einheitswurzeln, gleich 6, in $k(\sqrt{-1})$ gleich 4, in allen anderen quadratischen Körpern gleich 2.

Wir versuchen jetzt, aus der allgemeinen Theorie eine Methode zu finden, um zu entscheiden, ob zwei gegebene Ideale $\mathfrak{a}$, $\mathfrak{b}$ eines quadratischen Körpers äquivalent sind oder nicht, und dadurch dann ein vollständiges System nichtäquivalenter Ideale anzugeben, also auch die Klassenzahl zu berechnen.

Da $N(\mathfrak{b}) = \mathfrak{b}\mathfrak{b}'$ ein rationales Hauptideal, so ist die Äquivalenz $\mathfrak{a} \sim \mathfrak{b}$ gleichbedeutend mit $\mathfrak{a}\mathfrak{b}' \sim 1$; man hat also zu entscheiden, ob ein gegebenes Ideal ein Hauptideal ist. Wenn nun das ganze Ideal $\mathfrak{a}$ etwa als gr. gem. Teiler zweier Hauptideale $(\alpha, \beta)$ vorgelegt ist, so ist $\mathfrak{a}$ der Inhalt der Form $\alpha u + \beta v$, folglich $\mathfrak{a}\mathfrak{a}' = N(\mathfrak{a})$ der Inhalt von $(\alpha u + \beta v)(\alpha' u + \beta' v) = \alpha\alpha' u^2 + uv(\alpha'\beta + \alpha\beta') + \beta\beta' v^2$, d. h. $N(\mathfrak{a})$ ist der gr. gem. Teiler der rationalen Zahlen $\alpha\alpha'$, $\alpha'\beta + \alpha\beta'$, $\beta\beta'$. Ergibt sich hierfür die positive rationale Zahl $n$, so ist also die weitere Frage, ob $\pm n$ die Norm einer ganzen Körperzahl ist und ob dann weiter, wenn $N(\omega) = \pm n$, die Gleichung $(\omega) = (\alpha, \beta)$ richtig ist. Dies wieder ist dann und nur dann der Fall, wenn $\frac{\alpha}{\omega}$ und $\frac{\beta}{\omega}$ ganze Zahlen sind, denn in diesem Falle ist ja nach Konstruktion das Ideal $\left(\frac{\alpha}{\omega}, \frac{\beta}{\omega}\right)$ ein ganzes Ideal mit der Norm 1, also selbst $= (1)$.

Die einzige Schwierigkeit ist also noch, alle verschiedenen ganzen Hauptideale $(\omega)$ zu finden, deren Norm einen gegebenen Wert hat. \Pg{175}Dies kommt auf die Lösung der Aufgabe hinaus, alle ganzen rationalen $x, y$ zu finden, wofür $\left(\omega = \frac{x + y\sqrt{d}}{2} \text{ gesetzt}\right)$
\FA{0-105}\[x^2 - dy^2 = \pm 4n. \tag{105}\]
Für imaginäre quadratische Körper sind sämtliche Lösungen $x, y$ durch endlich viele Versuche leicht zu ermitteln. Denn wegen $d < 0$ hat man nur diejenigen ganzen rationalen Paare $x, y$ durchzuprobieren, wofür
\[|x| \leq 2\sqrt{n}, \quad |\sqrt{d}|\,|y| \leq 2\sqrt{n};\]
d. h. man stellt durch Ausrechnen fest, für welche ganzen rationalen $y$ mit $0 \leq y \leq 2\left|\sqrt{\frac{n}{d}}\right|$ der Ausdruck $\sqrt{4n + dy^2}$ eine rationale Zahl ist.

Um bei $d > 0$, im reellen quadratischen Körper, die Lösungen von \FR{0-105}{(105)} zu finden, ist die Kenntnis einer von $\pm 1$ verschiedenen Einheit (nicht notwendig der Grundeinheit) erforderlich. Ist etwa
\[\eta = \frac{u + v\sqrt{d}}{2} \qquad (v > 0)\]
eine Einheit in $k(\sqrt{d})$ mit $\eta > 1$, so kann man unter den zu einem gegebenen $\omega$ assoziierten Zahlen $\alpha = \omega\eta^n$ $(n = 0, \pm 1, \pm 2, \ldots)$ sicher eine solche finden, daß etwa (vgl. Gl. \FR{0-86}{86})
\[1 \leq \left|\frac{\alpha}{\alpha'}\right| < \eta^2\]
ist. Es genügt also für unsere Frage, nur solche Lösungen von \FR{0-105}{(105)} aufzusuchen, wofür überdies noch für $\omega = \frac{x + y\sqrt{d}}{2}$ diese Ungleichungen erfüllt sind, welche man auch in der Form
\[|\omega'| \leq |\omega| < |\omega'|\eta^2 \quad \text{oder} \quad |\omega|\eta^{-2} < |\omega'| \leq |\omega|\]
oder wegen $|\omega\omega'| = n$ auch
\FA{0-106}\[\begin{aligned} \sqrt{n} \leq |\omega| &< \eta\sqrt{n} \\ \eta^{-1}\sqrt{n} < |\omega'| &\leq \sqrt{n} \end{aligned} \tag{106}\]
schreiben kann. Nehmen wir überdies $\omega > 0$ an, so folgt bei dem oberen Zeichen in \FR{0-105}{(105)} auch $\omega' > 0$ und durch Addition aus \FR{0-106}{(106)}
\FA{0-107}\[(\eta^{-1} + 1)\sqrt{n} < x < (\eta + 1)\sqrt{n}; \tag{107}\]
dagegen bei dem unteren Zeichen
\FA{0-108}\[(\eta^{-1} + 1)\sqrt{n} < y\sqrt{d} < (\eta + 1)\sqrt{n}. \tag{108}\]
\Pg{176}Jedenfalls ist aber nur eine endliche Anzahl von Werten $x, y$ auf das Bestehen der Gleichung \FR{0-105}{(105)} zu prüfen. Ob unter den so gefundenen Zahlen $\omega = \frac{x + y\sqrt{d}}{2}$ noch assoziierte sich finden, ist dann durch einfache Division festzustellen.

Die Ermittelung einer Einheit $\eta$ kann auf verschiedene Arten erfolgen. Der Beweis des Dirichletschen Einheitensatzes (Hilfssatz b) in \Go{\Here-36}{§ 35}) liefert unmittelbar ein Verfahren. Dies kommt im wesentlichen auf die Kettenbruchentwickelung von $\sqrt{d}$ hinaus. Das Ergebnis von \Go{\Here-53}{§ 52} über die Klassenzahl wird uns einen anderen Ausdruck für eine Einheit in $k(\sqrt{d})$ liefern, welcher sich aus $d$-ten Einheitswurzeln aufbaut.

Jedenfalls ist so ein Weg angegeben, um durch endlich viele rationale Operationen zu entscheiden, ob zwei gegebene Ideale eines quadratischen Körpers äquivalent sind.

Um hierdurch die Klassenzahl zu finden, bedenken wir, daß nach Satz \Go{\Here-th-t-96}{96} in jeder Klasse ein ganzes Ideal existiert, dessen Norm $\leq |\sqrt{d}|$. Man stelle daher erst sämtliche ganzen Ideale auf, deren Norm diese Bedingung erfüllt. Das gelingt zunächst für die Primideale auf Grund der Zerlegungsgesetze (\Go{\Here-30}{§ 29}), und daraus findet man durch Multiplikation alle Ideale dieser Art. Die Anzahl der nichtäquivalenten unter diesen endlich vielen Idealen ist dann die Klassenzahl. Es ist nützlich, sich an einigen Zahlbeispielen die Verhältnisse klar zu machen:

1. $k(\sqrt{-1})$, $k(\sqrt{-3})$, $k(\sqrt{\pm 2})$ haben die Klassenzahl $\mathbf{h = 1}$. Die zu $|\sqrt{d}|$ nächstkleineren ganzen Zahlen sind nämlich bzw. $1, 1, 2$. In den beiden ersten Körpern gibt es also in jeder Klasse ein ganzes Ideal mit einer Norm $\leq 1$, dieses ist notwendig das Ideal $(1)$, also ein Hauptideal. In $k(\sqrt{\pm 2})$ haben wir überdies auch die Ideale mit der Norm 2 zu untersuchen. Hier wird 2 das Quadrat eines Primideals $\mathfrak{p}$, das offenbar $= (\sqrt{\pm 2})$, also ein Hauptideal ist.

2. In $k(\sqrt{7})$ ist $d = 28$, es sind also die Ideale mit den Normen 2, 3, 4, 5 aufzusuchen. Hier zerfallen nun die Primzahlen 2, 3, 5 auf folgende Art in Primideale:
\[2 = \mathfrak{p}_2^2, \quad 3 = \mathfrak{p}_3 \cdot \mathfrak{p}_3', \quad 5 \text{ ist selbst Primideal.}\]
Ideale mit der Norm 4 gibt es daher nur eines, nämlich $\mathfrak{p}_2^2 = 2$, also ein Hauptideal. Es kommen also außer der Hauptklasse nur noch die durch $\mathfrak{p}_2$, $\mathfrak{p}_3$, $\mathfrak{p}_3'$ repräsentierten Klassen vor. Durch Probieren findet man \Pg{177}
\[2 = 3^2 - 7 \cdot 1^2, \text{ d. h. } \mathfrak{p}_2 = (3 + \sqrt{7}), \text{ also } \mathfrak{p}_2 \sim 1.\]
Da ferner $\mathfrak{p}_2 = \mathfrak{p}_2'$, müssen $3 + \sqrt{7}$ und $3 - \sqrt{7}$ assoziiert sein, also ist der Quotient
\[\eta = \frac{3 + \sqrt{7}}{3 - \sqrt{7}} = \frac{(3 + \sqrt{7})^2}{2} = 8 + 3\sqrt{7}\]
eine Einheit. Wäre $\mathfrak{p}_3$ ein Hauptideal $(a + b\sqrt{7})$, so müßte sein
\[\pm 3 = a^2 - 7b^2, \quad \text{also} \quad \pm 3 \equiv a^2 \pmod{7}.\]
Hiernach kann nur das untere Zeichen gelten, da $+3$ Nichtrest $\;\mathrm{mod}\;7$ ist. Für $b$ brauchen wir also nach \FR{0-108}{(108)} nur die Werte $b$ mit
\[(9 - 3\sqrt{7})\sqrt{3} < b\sqrt{28} < (9 + 3\sqrt{7})\sqrt{3}\]
durchzuprobieren, d. h.
\[0 < b < \left(\sqrt{\frac{81}{28}} + \frac{3}{2}\right)\sqrt{3} < 3 + \sqrt{\frac{27}{4}}, \quad 0 < b \leq 5.\]
$b = 1$ liefert bereits
\[a = \sqrt{-3 + 7 \cdot 1^2} = 2,\]
so daß also $\mathfrak{p}_3 = (2 + \sqrt{7})$ ein Hauptideal. Auch hier ist also $\mathbf{h = 1}$.

3. In $k(\sqrt{-5})$ ist nach den Rechnungen in \Go{\Here-24}{§ 23} die Klassenzahl von 1 verschieden, da dort gezeigt wurde, daß das Ideal $\mathfrak{p}_3 = (3, 4 + \sqrt{-5})$ kein Hauptideal ist, wohl aber $\mathfrak{p}_3^2 = (2 + \sqrt{-5})$. Nach dem Obigen sind wegen $d = -20$ die Ideale mit den Normen 2, 3, 4 zu untersuchen. Es wird $2 = \mathfrak{p}_2^2$; hier ist $\mathfrak{p}_2$ kein Hauptideal, da 2 nicht von der Form $a^2 + 5b^2$. Das einzige Ideal mit der Norm 4 ist das Hauptideal $\mathfrak{p}_2^2 = 2$; da endlich $\mathfrak{p}_3 \cdot \mathfrak{p}_3' = 3$, und $\mathfrak{p}_3^2 \sim 1$, so ist $\mathfrak{p}_3' \sim \mathfrak{p}_3$, und außer der Hauptklasse sind hier die durch $\mathfrak{p}_2$, $\mathfrak{p}_3$ repräsentierten Idealklassen vorhanden. Wäre $\mathfrak{p}_2$ nicht mit $\mathfrak{p}_3$ äquivalent, so hätten wir genau drei verschiedene Klassen, und wegen der Gruppeneigenschaft müßte die 3. Potenz von $\mathfrak{p}_2$ ein Hauptideal sein, woraus wegen $\mathfrak{p}_2^2 \sim 1$ bereits $\mathfrak{p}_2 \sim 1$ folgen würde, was nicht der Fall ist. Also ist $\mathfrak{p}_2 \sim \mathfrak{p}_3$ und mithin $\mathbf{h = 2}$.

4. In $k(\sqrt{-23})$ ist $d = -23$; es kommen in Frage die Normenwerte 2, 3, 4. Es ist
\[\begin{aligned} \left(\frac{-23}{2}\right) &= +1, \quad 2 = \mathfrak{p}_2 \cdot \mathfrak{p}_2' \\ \left(\frac{-23}{3}\right) &= +1, \quad 3 = \mathfrak{p}_3 \cdot \mathfrak{p}_3'. \end{aligned}\]
Die Ideale mit den Normen 2, 3, 4 sind also
\FA{0-109}\[\mathfrak{p}_2, \mathfrak{p}_2', \mathfrak{p}_3, \mathfrak{p}_3', \mathfrak{p}_2^2, \mathfrak{p}_2'^2, \mathfrak{p}_2\mathfrak{p}_2'. \tag{109}\]
\Pg{178}Hiervon ist das letzte ein Hauptideal. Damit $\mathfrak{p}_2 \sim \mathfrak{p}_3$, müßte $\mathfrak{p}_2\mathfrak{p}_3' \sim 1$; wegen $N(\mathfrak{p}_2\mathfrak{p}_3') = 6$ haben wir also zu sehen, ob 6 Norm einer Zahl ist; dies ist der Fall:
\[6 = \frac{x^2 + 23y^2}{4}, \text{ nur für } x = \pm 1, y = \pm 1.\]
Es gibt also genau zwei Hauptideale mit der Norm 6, und diese sind konjugiert, so daß also entweder $\mathfrak{p}_2\mathfrak{p}_3'$ oder $\mathfrak{p}_2\mathfrak{p}_3$ gleich einem Hauptideal sind. Die Bezeichnung hinsichtlich der Konjugierten sei so gewählt, daß $\mathfrak{p}_2\mathfrak{p}_3' \sim 1$. Es bleiben mithin aus \FR{0-109}{(109)} höchstens noch
\[1, \mathfrak{p}_2, \mathfrak{p}_2', \mathfrak{p}_2^2, \mathfrak{p}_2'^2\]
als nichtäquivalente Ideale übrig. Das Ideal $\mathfrak{p}_2$ ist weder mit $\mathfrak{p}_2'$ noch mit $\mathfrak{p}_2^2$ äquivalent, wohl aber
\[\mathfrak{p}_2 \sim \mathfrak{p}_2'^2, \text{ das bedeutet } \mathfrak{p}_2^3 \sim 1.\]
Denn $N(\mathfrak{p}_2^3) = 8$, und 8 ist Norm der ganzen Zahl $\frac{3 + \sqrt{-23}}{2}$, welche offenbar durch keine rationale Zahl außer $\pm 1$ teilbar ist. Die einzigen Ideale, die ohne rationalen Teiler sind und die Norm 8 haben, sind aber $\mathfrak{p}_2^3$ und $\mathfrak{p}_2'^3$, und mithin ist eines davon, folglich auch das andere, ein Hauptideal.

Wir finden also $\mathbf{h = 3}$ und als Repräsentanten die drei Klassen
\[\mathfrak{p}_2, \mathfrak{p}_2^2, \mathfrak{p}_2^3 \sim 1.\]

\setcounter{footnote}{0}\PaperStart{46}{§ 45. Der engere Äquivalenzbegriff. Die Struktur der Klassengruppe}
\SecTitle{§~45.}{Der engere Äquivalenzbegriff. Die Struktur der Klassengruppe.}

Für die Untersuchung der quadratischen Körper ist es nützlich, einen etwas modifizierten Äquivalenzbegriff einzuführen.

\emph{Definition}: Wir nennen zwei Ideale $\mathfrak{a}, \mathfrak{b} (\neq 0)$ des quadratischen Körpers $k$ \textbf{äquivalent im engeren Sinne,} falls eine Zahl $\lambda$ in $k$ existiert, so daß
\[\mathfrak{a} = \lambda\mathfrak{b} \quad \text{und} \quad N(\lambda) > 0.\]
Wir schreiben
\[\mathfrak{a} \approx \mathfrak{b}\]
und rechnen $\mathfrak{a}$ und $\mathfrak{b}$ zur selben \textbf{Idealklasse im engeren Sinne.}

Diese Klassen lassen sich in der uns geläufigen Weise zu einer Abelschen Gruppe vereinigen. Ist $\mathfrak{M}$ die Gruppe aller von 0 verschiedenen Ideale, $\mathfrak{H}_0$ die Gruppe aller Hauptideale $(\mu)$ mit $N(\mu) > 0$, $\mathfrak{H}$ die Gruppe aller Hauptideale $(\neq 0)$, wobei die Komposition die Multiplikation der Ideale bedeutet, so sind die Idealklassen im enge\Pg{179}ren Sinne die Reihen oder Nebengruppen, welche bei der Zerlegung von $\mathfrak{M}$ nach $\mathfrak{H}_0$ entstehen; die Faktorgruppe $\mathfrak{M}/\mathfrak{H}_0$ ist die Gruppe der Idealklassen im engeren Sinne. Das Einheitselement ist hierbe das\Sic{52} System der Ideale in $\mathfrak{H}_0$. Die Klassengruppe im bisherigen Sinne ist die Faktorgruppe $\mathfrak{M}/\mathfrak{H}$.

Aus $\mathfrak{a} \approx \mathfrak{b}$ folgt $\mathfrak{a} \sim \mathfrak{b}$; die neue Klasseneinteilung ist also eine Verfeinerung der alten. Ist umgekehrt $\mathfrak{a} \sim \mathfrak{b}$, so ist offenbar entweder $\mathfrak{a} \approx \mathfrak{b}$ oder $\mathfrak{a} \approx \mathfrak{b}\sqrt{d}$. Eine Klasse im weiteren Sinne zerfällt also höchstens in zwei Klassen des engeren Äquivalenzbegriffes. Die Klassenzahl $h_0$ im engeren Sinne ist also auch endlich und $\leq 2h$.

Da aus einer Idealgleichung $\mathfrak{a} = \mu\mathfrak{b}$ die Zahl $\mu$ nur bis auf einen Einheitsfaktor bestimmt ist, so sind die beiden Äquivalenzbegriffe identisch, wenn in jeder vollständigen Reihe assoziierter Zahlen solche mit positiver Norm vorkommen, d. h. also $\mathbf{h_0 = h}$, wenn $k$ imaginär oder $k$ reell und die Grundeinheit in $k$ die Norm $-1$ besitzt.

In dem noch übrigen Falle, daß $k$ reell und jede Einheit in $k$ die Norm $+1$ hat, sind $\mathfrak{a}$ und $\mathfrak{a}\sqrt{d}$ offenbar nicht äquivalent im engeren Sinne, und dann ist $\mathbf{h_0 = 2h}$.

Die Hauptaufgabe wäre nun, die Struktur dieser Klassengruppe zu untersuchen. Davon ist aber gegenwärtig nur der sehr kleine Teil erledigt, der sich in folgendem Satz ausspricht:

\AtKey{\Here-th-t-132}\emph{Satz 132. Die zu 2 gehörige Basiszahl der engeren Klassengruppe ist $e_0(2) = t - 1$, wobei $t$ die Anzahl der verschiedenen Primzahlen bedeutet, welche in der Diskriminante $d$ von $k$ aufgehen.}

Zum Beweise haben wir nach Satz \Go{\Here-th-t-27}{28}\Sic{53} zu zeigen, daß genau $2^{t-1}$ Klassen in $k$ existieren, deren Quadrat die engere Hauptklasse ist. Hierzu bedenken wir nun, daß die $t$ verschiedenen Primideale $\mathfrak{q}_1, \ldots, \mathfrak{q}_t$, welche in $d$ aufgehen, wegen der oben erwähnten Zerlegungsgesetze die Eigenschaft haben, daß ihr Quadrat ein rationales Hauptideal, also $\approx 1$ ist. Wir zeigen zuerst, daß jedes Ideal $\mathfrak{a}$ mit $\mathfrak{a}^2 \approx 1$ notwendig einem Potenzprodukt dieser $\mathfrak{q}$ äquivalent ist. Aus $\mathfrak{a}^2 \approx 1$ und $\mathfrak{a}\mathfrak{a}' \approx 1$ folgt
\[\frac{\mathfrak{a}}{\mathfrak{a}'} \approx 1, \quad \frac{\mathfrak{a}}{\mathfrak{a}'} = \omega,\]
wo $\omega$ eine Zahl mit positiver Norm ist, die wir, falls sie reell ist, auch $> 0$ voraussetzen. Sie ist Quotient zweier konjugierter \emph{Ideale}, daher $N(\omega) = 1$. Mithin ist sie auch Quotient zweier konjugierter \emph{Zahlen}, nämlich
\[\omega = \frac{1 + \omega}{1 + \omega'}.\]
\Pg{180}Das Ideal
\[\frac{\mathfrak{a}}{1 + \omega} = \frac{\mathfrak{a}'}{1 + \omega'}\]
ist seinem konjugierten gleich, also auf Grund der Zerlegungsgesetze
\[\frac{\mathfrak{a}}{1 + \omega} = r \cdot \mathfrak{q}_1^{a_1} \cdots \mathfrak{q}_t^{a_t},\]
wo $r$ eine rationale Zahl ist und die $a_i$ gleich 0 oder 1 sind. Das bedeutet aber, wie behauptet wurde,
\[\mathfrak{a} \approx \mathfrak{q}_1^{a_1} \ldots \mathfrak{q}_t^{a_t}.\]
Denn $N(1 + \omega) = \omega(1 + \omega')^2$ ist $> 0$.

Solche ganzen Ideale in $k(\sqrt{d})$, welche ihren konjugierten gleich sind, ohne aber (außer $\pm 1$) einen rationalen Faktor zu enthalten, nennt man \textbf{\Example{4}ambige Ideale.} Idealklassen, welche ihren konjugierten gleich sind, nennt man \textbf{\Example{3}ambige Klassen.} Und der obige Beweis zeigt, daß in jeder ambigen Klasse ein ambiges Ideal vorkommt.

Nun ist noch zu zeigen, daß unter den $t$ ambigen Klassen $Q_1, \ldots, Q_t$, welche resp. durch $\mathfrak{q}_1, \ldots, \mathfrak{q}_t$ definiert sind, genau $t - 1$ unabhängige (im Sinne der Gruppentheorie) vorhanden sind. Besteht nun eine Relation
\FA{0-110}\[Q_1^{a_1} \ldots Q_t^{a_t} = 1, \tag{110}\]
welche nicht die triviale ist, wo alle $a_i$ gerade sind, so gibt es eine Zahl $\alpha$ derart, daß
\FA{0-111}\[\alpha = \mathfrak{q}_1^{a_1} \cdots \mathfrak{q}_t^{a_t}, \; N(\alpha) > 0. \tag{111}\]
Hierin ist dann $(\alpha) = (\alpha')$, $\alpha = \eta\alpha'$, wo $\eta$ eine Einheit mit $N(\eta) = +1$. Wir unterscheiden nun drei Fälle:

a) $d < 0$, wo wir gleich $d < -4$ annehmen, da für $d = -3$ oder $-4$ unser Satz \Go{\Here-th-t-132}{132} wegen $h = 1$ und $t = 1$ sich bereits als richtig erweist. In $k$ gibt es dann nur die Einheiten $\pm 1$, also ist
\FA{0-112}\[\alpha = \pm \alpha', \quad \alpha = r(\sqrt{d})^n, \qquad (n = 0 \text{ oder } 1) \tag{112}\]
wo $r$ eine rationale Zahl ist. Bei $n = 0$ sind alle Exponenten $a$ in \FR{0-111}{(111)} gerade, bei $n = 1$ ist mindestens ein $a$ ungerade, weil $d$ kein Quadrat ist.

b) $d > 0$ und die Norm der Grundeinheit $\varepsilon$ ist $-1$. Hier ist $\eta > 0$, weil $N(\alpha) > 0$, daher $\eta = \varepsilon^{2n}$ mit ganzem rationalem $n$. Wegen
\[\varepsilon^2 = -\frac{\varepsilon}{\varepsilon'} = \frac{\varepsilon\sqrt{d}}{-\varepsilon'\sqrt{d}}\]
wird also \Pg{181}
\FA{0-113}\[\frac{\alpha}{(\varepsilon\sqrt{d})^n} = \frac{\alpha'}{(-\varepsilon'\sqrt{d})^n}, \quad \alpha = r(\varepsilon\sqrt{d})^n \tag{113}\]
mit rationalem $r$. Wieder entspricht einem geraden $n$ ein Exponentensystem $a$ von lauter geraden Zahlen, bei ungeradem $n$ ist mindestens ein $a$ ungerade.

c) $d > 0$ und die Norm der Grundeinheit $\varepsilon$ ($\varepsilon > 0$) ist $+1$. Hier ist
\FA{0-114}\[\eta = \varepsilon^n, \quad \varepsilon = \frac{1+\varepsilon}{1+\varepsilon'}, \quad \eta = \frac{(1+\varepsilon)^n}{(1+\varepsilon')^n}, \quad \alpha = r(1+\varepsilon)^n. \tag{114}\]
Das Ideal $(1+\varepsilon)$ ist seinem konjugierten gleich, aber sicher kein rationales Hauptideal. Denn wäre mit rationalem $r_1$
\[1+\varepsilon = r_1\varepsilon^k,\]
so wäre
\[\varepsilon = \frac{1+\varepsilon}{1+\varepsilon'} = \varepsilon^{2k}, \quad \varepsilon^{2k-1} = 1,\]
was nicht der Fall ist. Mithin hat $(1+\varepsilon)$ eine Zerlegung
\[(1+\varepsilon) = \text{rationales Ideal} \times \mathfrak{q}_1^{b_1} \cdots \mathfrak{q}_t^{b_t},\]
wo mindestens einer der Exponenten $b_i$ ungerade ist.

In jedem Fall ergibt sich also, daß, wenn für $\alpha$ eine Zerlegung \FR{0-111}{(111)} besteht, wo die Exponenten $a_i$ nicht sämtlich gerade sind, $\alpha$ von einer der drei Formen \FR{0-112}{(112)}, \FR{0-113}{(113)}, \FR{0-114}{(114)} sein muß, wo $n$ ungerade ist. Mithin sind die Exponenten $a_i$ in \FR{0-110}{(110)} nach dem Modul 2 eindeutig bestimmt. Es besteht also \emph{höchstens eine} nicht triviale Relation zwischen den $t$ Klassen $Q_1, \ldots Q_t$. Umgekehrt besteht aber auch \emph{wirklich eine} solche Relation, wie die Zerlegung des Hauptideals (im engeren Sinne) $\sqrt{d}$, resp. $\varepsilon\sqrt{d}$, resp. $1+\varepsilon$ in den Fällen a), b), c) zeigt, wo mindestens einer der Exponenten $a_1, \ldots a_t$ ungerade ist.

Das besagt, daß unter den Klassen $Q$ genau $t-1$ unabhängige Klassen vorhanden sind, womit Satz \Go{\Here-th-t-132}{132} bewiesen ist.

Zwei wichtige Folgerungen hieraus formulieren wir noch besonders:

\AtKey{\Here-th-t-133}\emph{Satz 133. Wenn die Diskriminante $d$ von $k(\sqrt{d})$ nur durch eine einzige Primzahl teilbar ist $(t = 1)$, so ist $h_0$ und daher auch $h$ ungerade und daher ist, sofern $d > 0$, die Norm der Grundeinheit $= -1$.}

\AtKey{\Here-th-t-134}\emph{Satz 134. Wenn $d$ das Produkt zweier positiver Primzahlen $q_1, q_2$ ist, welche $\equiv 3 \pmod{4}$ sind, so wird in $k(\sqrt{q_1 q_2})$ entweder $q_1$ oder $q_2$ die Norm eines Hauptideals im engeren Sinne.}

\Pg{182}In einem solchen Körper ist nämlich zunächst die Norm jeder Einheit $= +1$. Denn aus $N(\alpha) = -1$ für $\alpha = \frac{x+y\sqrt{q_1 q_2}}{2}$ würde folgen
\[-4 \equiv x^2 \pmod{q_1 q_2};\]
es wäre also $-1$ quadratischer Rest $\;\mathrm{mod}\;q_1$. Nach der Gl. \FR{0-31}{(31)} in \Go{\Here-17}{§ 16} ist aber dem entgegen das Restsymbol
\[\left(\frac{-1}{q_1}\right) = (-1)^{\frac{q_1-1}{2}} = -1.\]

Ferner folgt aus dem Beweise \Go{\Here-p-181}{S. 181}, daß in $k(\sqrt{q_1 q_2})$ ein Äquivalenz\Sic{54}
\FA{0-115}\[\mathfrak{q}_1^{a_1}\mathfrak{q}_2^{a_2} \approx 1 \tag{115}\]
besteht, wo $a_1, a_2$ nicht beide gerade sind. Wären sie nun beide ungerade, so wäre $\mathfrak{q}_1\mathfrak{q}_2 = (\sqrt{q_1 q_2}) \approx 1$, es gäbe also eine Einheit $\eta$, so daß $N(\eta\sqrt{q_1 q_2}) > 0$, d. h. $N(\eta) = -1$, was, wie eben gezeigt, nicht möglich ist. In \FR{0-115}{(115)} kann man also einen der Exponenten $= 1$, den anderen $= 0$ nehmen, womit der Satz \Go{\Here-th-t-134}{134} bewiesen ist.

Da in diesem Körper $h_0 = 2h$ sein muß, bleibt hier noch mit Rücksicht auf Satz \Go{\Here-th-t-132}{132} die Möglichkeit, daß vielleicht $h$ ungerade ist. Dies ist in der Tat der Fall, wie man sich ohne Schwierigkeit durch einen zu dem von Satz \Go{\Here-th-t-132}{132} analogen Beweis überzeugt.

\setcounter{footnote}{0}\PaperStart{47}{§ 46. Das quadratische Reziprozitätsgesetz. Neue Formulierung der Zerlegungsgesetze in quadratischen Körpern}
\SecTitle{§~46.}{Das quadratische Reziprozitätsgesetz. Neue Formulierung der Zerlegungsgesetze in quadratischen Körpern.}

\AtKey{\Here-th-t-135}\emph{Satz 135. Sind $p$ und $q$ ungerade positive Primzahlen, so gelten die Beziehungen}
\[\begin{gathered} \text{I. } \left(\frac{-1}{p}\right) = (-1)^{\frac{p-1}{2}}, \qquad \text{II. } \left(\frac{p}{q}\right) = \left(\frac{q}{p}\right)(-1)^{\frac{p-1}{2}\cdot\frac{q-1}{2}}, \\ \text{III. } \left(\frac{2}{p}\right) = (-1)^{\frac{p^2-1}{8}}. \end{gathered}\]

Die erste Formel entnehmen wir unmittelbar aus der Definition des Restsymbols Gl. \FR{0-31}{(31)} in \Go{\Here-17}{§ 16}. Etwas umständlicher, aber in Analogie mit dem späteren Beweise von II. und III., können wir aber aus der Körpertheorie auch so schließen: Wenn $\left(\frac{-1}{p}\right) = +1$, so zerfällt $p$ in $k(\sqrt{-1})$, und wegen $h_0 = 1$ ist $p$ Norm eines Haupt\Pg{183}ideals, $x$ also\Sic{55} $p = a^2+b^2$. Da jedes Quadrat $\equiv 0$ oder $1 \pmod{4}$, ist also $p \equiv 1 \pmod{4}$. Wenn umgekehrt $p \equiv 1 \pmod{4}$, so ist in $k(\sqrt{p})$ nach dem zweiten Teil von Satz \Go{\Here-th-t-133}{133} die Zahl $-1$ Norm einer ganzen Zahl $\varepsilon = \frac{a+b\sqrt{p}}{2}$, also $-4 \equiv a^2 \pmod{p}$, d. h. $-1$ ist quadratischer Rest $\;\mathrm{mod}\;p$, womit I. bewiesen ist.

Beim Beweis von II. unterscheiden wir drei Fälle:

1. Sei $p \equiv q \equiv 1 \pmod{4}$. Wir zeigen, daß $\left(\frac{p}{q}\right)$ und $\left(\frac{q}{p}\right)$ gleichzeitig $+1$ und folglich auch gleichzeitig $-1$ sind, also einander gleich sind, wie die Behauptung es in unserem Falle fordert.

Denn wenn $\left(\frac{q}{p}\right) = +1$, so zerfällt in $k(\sqrt{q})$ die Primzahl $p$ in zwei verschiedene Faktoren $\mathfrak{p}, \mathfrak{p}'$. Ferner kann man setzen
\[\mathfrak{p}^{h_0} = \alpha = \frac{x+y\sqrt{q}}{2},\]
wo $\alpha$ eine Zahl positiver Norm ist, also
\[p^{h_0} = \frac{x^2-qy^2}{4}, \quad 4p^{h_0} \equiv x^2 \pmod{q}.\]
Darnach ist $p^{h_0}$ quadratischer Rest $\;\mathrm{mod.}\;q$ und da $h_0$ nach Satz \Go{\Here-th-t-133}{133} ungerade, so ist $p$ selbst Rest $\;\mathrm{mod.}\;q$, d. h. $\left(\frac{p}{q}\right) = +1$. Da die Voraussetzungen symmetrisch in $p, q$ sind, ist die Formel II in unserem Fall bewiesen.

2. Sei $q \equiv 1 \pmod{4}$, $p \equiv 3 \pmod{4}$. Aus $\left(\frac{q}{p}\right) = +1$ folgt, wie oben, auch $\left(\frac{p}{q}\right) = +1$, also auch nach I. $\left(\frac{-p}{q}\right) = \left(\frac{-1}{q}\right)\left(\frac{p}{q}\right) = +1$.

Wenn umgekehrt $\left(\frac{-p}{q}\right) = +1$, so schließt man auf dieselbe Art durch Zuhilfenahme des Körpers $k(\sqrt{-p})$, daß auch $\left(\frac{q}{p}\right) = +1$; also ist immer
\[\left(\frac{-p}{q}\right) = \left(\frac{q}{p}\right), \text{ d. h,\Sic{56} } \left(\frac{p}{q}\right) = \left(\frac{q}{p}\right)\]
in Übereinstimmung mit II.

3. Sind endlich $p \equiv q \equiv 3 \pmod{4}$, so schließt man zwar wieder ebenso:
\[\text{Aus } \left(\frac{-p}{q}\right) = +1 \text{ folgt } \left(\frac{-q}{p}\right) = -1,\]
aber die Umkehrung ist nicht auf diese Art zu beweisen. Hierzu gehen wir in den Körper $k(\sqrt{pq})$ über, in dem nach Satz \Go{\Here-th-t-134}{134} $p$ \Pg{184}oder $q$ Norm einer ganzen Zahl $\frac{x+y\sqrt{pq}}{2}$ ist. Es sei etwa
\[4p = x^2 - pqy^2.\]
Hierin muß ersichtlich $x$ durch $p$ teilbar sein, $x = pu$, also
\[4 = pu^2 - qy^2.\]
Aus dieser Gleichung entnehmen wir, daß
\[\left(\frac{p}{q}\right) = +1 \text{ und } \left(\frac{-q}{p}\right) = +1, \text{ d. h. } \left(\frac{q}{p}\right) = -1,\]
also sind $\left(\frac{p}{q}\right)$ und $\left(\frac{q}{p}\right)$ stets voneinander verschieden, es gilt daher auch jetzt II.

Um endlich die letzte Formel, III., zu beweisen, nehmen wir an, daß $\left(\frac{2}{p}\right) = +1$; dann zerfällt $p$ in $k(\sqrt{2})$, und da hier $h = h_0 = 1$, so wird $p$ Norm einer ganzen Zahl:
\[p = x^2 - 2y^2.\]
Hieraus folgt $p \equiv x^2 \pmod{8}$, wenn $y$ gerade,
\[p \equiv x^2 - 2 \pmod{8}, \text{ wenn } y \text{ ungerade},\]
d. h,\Sic{57} da $x$ ungerade ist, $p \equiv \pm 1 \pmod{8}$.

Wenn umgekehrt $p \equiv \pm 1 \pmod{8}$, so gehe man in den Körper $k(\sqrt{\pm p})$, in welchem nach Satz \Go{\Here-th-t-133}{133} $h_0$ ungerade ist; in ihm zerfällt nach dem Zerlegungssatze 2 in verschiedene Faktoren, folglich ist 2 quadratischer Rest $\;\mathrm{mod.}\;p$.

Damit ist gezeigt:
\[\left(\frac{2}{p}\right) = +1 \text{ dann und nur dann, wenn } p \equiv \pm 1 \pmod{8}.\]
Das ist aber gleichbedeutend mit III.

Wir \emph{verallgemeinern} jetzt die Formeln auf den Fall, daß die beiden Zahlen $p, q$ \emph{zusammengesetzte} positive ungerade Zahlen sind: Das von Legendre eingeführte Symbol, dessen „Nenner“ eine Primzahl ist, haben wir schon am Ende von \Go{\Here-17}{§ 31}\Sic{58} für zusammengesetzte Nenner definiert. Es ist nun bemerkenswert, daß auch für dieses „Jacobische Symbol“ die gleichen Reziprozitätsformeln gelten.

Zum Beweise seien $a, b$ irgend welche ganzen ungeraden Zahlen. Da
\[(a-1)(b-1) \equiv 0 \pmod{4},\]
so ist \Pg{185}
\[ab - 1 \equiv a - 1 + b - 1 \pmod{4}\]
\FA{0-116}\[\frac{ab-1}{2} \equiv \frac{a-1}{2} + \frac{b-1}{2} \pmod{2}. \tag{116}\]
Desgleichen folgt aus
\[(a^2 - 1)(b^2 - 1) \equiv 0 \pmod{16}\]
\FA{0-117}\[\frac{a^2b^2-1}{8} \equiv \frac{a^2-1}{8} + \frac{b^2-1}{8} \pmod{2}. \tag{117}\]
Durch Wiederholung dieser Schlußweise ergeben sich daher für $r$ ganze ungerade Zahlen $p_1, \ldots p_r$
\[\frac{p_1 \cdot p_2 \ldots \cdot p_r - 1}{2} \equiv \sum\limits_{i=1}^{r} \frac{p_i-1}{2} \pmod{2}\]
\[\frac{(p_1 \cdot p_2 \ldots \cdot p_r)^2 - 1}{8} \equiv \sum\limits_{i=1}^{r} \frac{p_i^2-1}{8} \pmod{2}.\]
Seien jetzt die positiven ungeraden Zahlen $P$, $Q$ in ihre Primfaktoren zerlegt resp.
\[P = p_1 \cdot p_2 \ldots p_r, \quad Q = q_1 \cdot q_2 \ldots q_s,\]
so ist nach Definition in \Go{\Here-17}{§ 31}\Sic{59} und Anwendung von \FR{0-116}{(116)} und \FR{0-117}{(117)}
\FA{0-118}\[\left(\frac{-1}{P}\right) = \left(\frac{-1}{p_1}\right) \cdot \left(\frac{-1}{p_2}\right) \cdots \left(\frac{-1}{p_r}\right) = (-1)^{\sum\limits_{i=1}^{r} \frac{p_i-1}{2}} = (-1)^{\frac{P-1}{2}}, \tag{118}\]
\FA{0-119}\[\left(\frac{2}{P}\right) = (-1)^{\sum\limits_{i=1}^{r} \frac{p_i^2-1}{8}} = (-1)^{\frac{P^2-1}{8}} \tag{119}\]
und endlich
\[\left(\frac{P}{Q}\right) \cdot \left(\frac{Q}{P}\right) =\Sic{60} \prod\limits_{\substack{i=1 \ldots r \\ k=1 \ldots s}} \left(\frac{p_i}{q_k}\right) = (-1)^{\left(\sum\limits_{i=1}^{r} \frac{p_i-1}{2}\right)\left(\sum\limits_{k=1}^{s} \frac{q_k-1}{2}\right)} \prod\limits_{\substack{i=1, \ldots r \\ k=1, \ldots s}} \left(\frac{q_k}{p_i}\right)\]
\FA{0-120}\[\left(\frac{P}{Q}\right) = \left(\frac{Q}{P}\right) (-1)^{\frac{P-1}{2} \cdot \frac{Q-1}{2}}. \tag{120}\]
Schließlich erweitern wir noch die Definition auf \textbf{negative Nenner,} indem wir festsetzen:
\FA{0-121}\[\left(\frac{a}{n}\right) = \left(\frac{a}{-n}\right). \tag{121}\]
Um dann für negative Zahlen die Reziprozitätsgesetze zu formulieren, benutzen wir für reelle $a$ das Zeichen „\textbf{sgn} $\mathbf{a}$“ (lies „signum $a$“): \Pg{186}
\[\operatorname{sgn} a = \left\{ \begin{aligned}{}&+1, \text{ wenn } a > 0 \\ &-1, \text{ wenn } a < 0 \end{aligned} \right.\]
\[|a| = a \cdot \operatorname{sgn} a,\]
mit dessen Hilfe wir aus \FR{0-116}{(116)} sofort folgern, daß für ungerade $P$
\[\left(\frac{-1}{P}\right) = (-1)^{\frac{|P|-1}{2}} = (-1)^{\frac{P-1}{2} + \frac{\operatorname{sgn} P-1}{2}}.\]
Folglich für ungerade $P$, $Q$
\[\left(\frac{P}{Q}\right) = \left(\frac{\operatorname{sgn} P}{Q}\right) \cdot \left(\frac{|P|}{Q}\right) = (-1)^{\frac{\operatorname{sgn} P-1}{2} \cdot \frac{Q-1}{2} + \frac{\operatorname{sgn} P-1}{2} \frac{\operatorname{sgn} Q-1}{2}} \left(\frac{|P|}{Q}\right).\]
Und nach \FR{0-120}{(120)} ist
\[\begin{aligned} \left(\frac{|P|}{Q}\right) &= \left(\frac{|P|}{|Q|}\right) = \left(\frac{|Q|}{|P|}\right) (-1)^{\frac{|P|-1}{2} \cdot \frac{|Q|-1}{2}} \\ &= \left(\frac{Q}{P}\right) (-1)^{\frac{\operatorname{sgn} Q-1}{2} \cdot \frac{|P|-1}{2} + \frac{|P|-1}{2} \cdot \frac{|Q|-1}{2}}. \end{aligned}\]
Aus diesen Formeln ergibt sich endlich

\AtKey{\Here-th-t-136}\emph{Satz 136.} \textbf{(Allgemeines quadratisches Reziprozitätsgesetz):} \emph{Sind $P$, $Q$ ungerade ganze rationale Zahlen, so gilt}
\[\left(\frac{-1}{P}\right) = (-1)^{\frac{P-1}{2} + \frac{\operatorname{sgn} P-1}{2}}\]
\[\left(\frac{2}{P}\right) = (-1)^{\frac{P^2-1}{8}}\]
\[\left(\frac{P}{Q}\right) = \left(\frac{Q}{P}\right) \cdot (-1)^{\frac{P-1}{2} \cdot \frac{Q-1}{2} + \frac{\operatorname{sgn} P-1}{2} \cdot \frac{\operatorname{sgn} Q-1}{2}}.\]

Endlich verallgemeinern wir die Definition des \textbf{Restsymbols für gerade Nenner,} schränken dann aber die Zähler ein. Nach Satz \Go{\Here-th-t-45}{45} ist die Restklassengruppe mod. $8$ und nach höheren Potenzen von $2$ nicht mehr zyklisch, sondern besitzt zwei Basisklassen. Jede ungerade Zahl ist $\equiv (-1)^a \cdot 5^b \pmod{2^k}$ $(k \geq 3)$, wo der Exponent $a$ mod. $2$, der Exponent $b$ mod. $2^{k-2}$ eindeutig bestimmt ist. Die Zahlen mit $a \equiv 0 \pmod{2}$ bilden eine zyklische Untergruppe von $\mathfrak{R}(2^k)$, es sind die Zahlen, welche $\equiv 1 \pmod{4}$ sind. Unter den Klassen dieser Untergruppe sind diejenigen, welche Quadrate sind, dann durch einen einzigen Charakter festzulegen. Dementsprechend definieren wir

\emph{Definition}: Wenn $a$ eine ganze rationale Zahl und $\equiv 0$ oder $1 \pmod{4}$ ist, so setzen wir \Pg{187}
\FA{0-122}\[\left(\frac{a}{2}\right) = \left(\frac{a}{-2}\right) = \left\{ \begin{aligned} 0, &\text{ wenn } a \equiv 0 \pmod{4} \\ +1, &\text{ wenn } a \equiv 1 \pmod{8} \\ -1, &\text{ wenn } a \equiv 5 \pmod{8}. \end{aligned} \right. \tag{122}\]
Nach Satz \Go{\Here-th-t-136}{136} ist $\left(\frac{a}{2}\right) = \left(\frac{2}{a}\right)$, wenn das erste Symbol einen Sinn hat. Für zwei solche Zahlen $a$, $a'$ ist ferner
\[\left(\frac{a}{2}\right) = \left(\frac{a'}{2}\right), \text{ wenn } a \equiv a' \pmod{8};\]
\[\left(\frac{a \cdot a'}{2}\right) = \left(\frac{a}{2}\right) \cdot \left(\frac{a'}{2}\right).\]
Endlich setzen wir allgemein, wenn $a \equiv 0$ oder $1 \pmod{4}$, für beliebige Nenner
\FA{0-123}\[\left(\frac{a}{2}\right)^c = \left(\frac{a}{2^c}\right), \left(\frac{a}{mn}\right) = \left(\frac{a}{m}\right) \cdot \left(\frac{a}{n}\right). \tag{123}\]
Die Definition \FR{0-122}{(122)} steht im Einklang mit der Festsetzung in \Go{\Here-45}{§ 44}, weil jede Körperdiskriminante $d \equiv 0$ oder $1 \pmod{4}$ ist.

\AtKey{\Here-th-t-137}\emph{Satz 137. Wenn $d$ Diskriminante eines quadratischen Körpers ist, und $n$, $m$ positive ganze Zahlen, so ist}
\FA{0-124}\[\left(\frac{d}{n}\right) = \left(\frac{d}{m}\right), \text{ wenn } n \equiv m \pmod{d}. \tag{124}\]
\FA{0-125}\[\left(\frac{d}{n}\right) = \left(\frac{d}{m}\right) \cdot \operatorname{sgn} d, \text{ wenn } n \equiv -m \pmod{d}. \tag{125}\]

{\itshape Hiernach stellt also $\left(\frac{d}{n}\right)$ für positive $n$ einen Restcharakter mod. $d$ vor.\par}

Zum Beweise sind die höchsten in $d$, $n$, $m$ aufgehenden Potenzen von $2$ abzuspalten. Sei
\[d = 2^a d', \quad n = 2^b n', \quad m = 2^c m'\]
mit ungeraden $d'$, $n'$, $m'$.

1. Fall: $a > 0$. Der Fall $b > 0$ ist hier trivial, weil dann nach Voraussetzung auch $c > 0$ sein muß, und beide Symbole in \FR{0-124}{(124)}, \FR{0-125}{(125)} den Wert Null haben. Es sei also $b = c = 0$. Nach Satz \Go{\Here-th-t-136}{136} wird dann
\FA{0-126}\[\left(\frac{2^a d'}{n}\right) = \left(\frac{2}{n}\right)^a \cdot \left(\frac{d'}{n}\right) = (-1)^{a \cdot \frac{n^2-1}{8}} \left(\frac{n}{d'}\right) (-1)^{\frac{n-1}{2} \cdot \frac{d'-1}{2}} \tag{126}\]
und das analoge für $m$. Da $d$ mindestens durch $4$ teilbar ist, stimmen die ersten Faktoren für $n$ und $m$ überein; das gleiche gilt auch für die beiden andern Faktoren, falls $n \equiv m \pmod{d}$; wenn aber $n \equiv -m \pmod{d}$, so unterscheiden sie sich gerade um den Faktor $\operatorname{sgn} d'$.

\Pg{188}2. Fall. $a = 0$, also $d \equiv 1 \pmod{4}$.
\FA{0-127}\[\left(\frac{d}{2^b n'}\right) = \left(\frac{d}{2}\right)^b \left(\frac{d}{n'}\right) = \left(\frac{2}{d}\right)^b \left(\frac{n'}{d}\right) = \left(\frac{n}{d}\right), \tag{127}\]
woraus unmittelbar die Behauptung abzulesen ist.

Aus diesem Satz ergibt sich nun, daß das Zerlegungsgesetz für den quadratischen Körper, wie es in \Go{\Here-30}{§ 29} bewiesen wurde, zwar formal von ganz anderem Typus als das für die Kreiskörper ist, inhaltlich aber dagegen mit diesem eine große Ähnlichkeit aufweist. Denn Satz \Go{\Here-th-t-137}{137} zeigt: \emph{Wenn zwei positive Primzahlen derselben Restklasse mod. $d$ angehören, so zerfallen sie in $k(\sqrt{d})$ in genau derselben Art.} \textbf{Auch $\mathbf{k}(\sqrt{\mathbf{d}})$ ist also ein Klassenkörper}, der zu einer Klasseneinteilung der rationalen Zahlen mod. $d$ gehört. Rechnen wir nämlich diejenigen Zahlen $n$ zu derselben „Art“, wofür $\left(\frac{d}{n}\right)$ denselben von $0$ verschiedenen Wert hat, so zerfallen die positiven ganzen, zu $d$ primen Zahlen in zwei verschiedene Arten. Zu derselben Art wie $a$ gehören nach Satz \Go{\Here-th-t-137}{137} auch alle mit $a$ mod. $d$ kongruenten primitiven Zahlen. Mithin besteht eine Art aus gewissen $\frac{1}{2}\varphi(d)$ zu $d$ teilerfremden Restklassen mod. $d$. Sind etwa $a_1, a_2, \ldots a_m$ $(m = \frac{1}{2}\varphi(d))$ die mod. $d$ inkongruenten Zahlen, welche zu derselben Art wie $1$ gehören (unter ihnen kommen auch alle quadratischen Reste mod. $d$ vor), so lautet das Zerlegungsgesetz:

Sei $p$ eine positive zu $d$ teilerfremde Primzahl und $f$ der kleinste positive Exponent, so daß $p^f$ einer der Zahlen $a_1, \ldots a_m$ nach dem Modul $d$ kongruent ist. Dann zerfällt $p$ in $k(\sqrt{d})$ in $\frac{2}{f}$ verschiedene Primideale. Alle diese haben den Grad $f$.

Ist speziell die Diskriminante $d$ eine ungerade Primzahl, $d = (-1)^{\frac{q-1}{2}} q$, so ist nach der obigen Formel \FR{0-127}{(126)}\Sic{61} $\left(\frac{d}{n}\right) = \left(\frac{n}{q}\right)$ und weiter
\[\left(\frac{n}{q}\right) \equiv n^{\frac{q-1}{2}} \pmod{q}.\]
Der Exponent $f$, von dem eben die Rede war, ist daher der kleinste positive Exponent zu $p$, wofür
\[p^{f \cdot \frac{q-1}{2}} \equiv 1 \pmod{q}.\]

\setcounter{footnote}{0}\PaperStart{48}{§ 47. Normenreste. Die Gruppe der Zahlnormen}
\SecTitle{\Pg{189}§~47.}{\Example{71}Normenreste. Die Gruppe der \Example{116}Zahlnormen.}

Durch den quadratischen Körper $k(\sqrt{d})$ wird unter den rationalen Zahlen für jeden Modul $n$ eine bestimmte Restklassengruppe definiert. Sei nämlich $n$ eine ganze rationale Zahl. In der Gruppe $\mathfrak{R}(n)$ der zu $n$ teilerfremden Restklassen mod. $n$ betrachten wir dann diejenigen Restklassen, welche durch Normen ganzer Zahlen aus $k(\sqrt{d})$ repräsentiert werden können. Diese bilden offenbar eine Untergruppe von $\mathfrak{R}(n)$, welche wir die Gruppe der \textbf{Normenreste mod. $n$} (für den Körper $k(\sqrt{d})$) nennen und mit $\mathfrak{N}(n)$ bezeichnen. Insbesondere heißt die zu $n$ teilerfremde ganze Zahl $a$ ein Normenrest mod. $n$, wenn es eine ganze Zahl $\alpha$ in $k$ gibt, so daß
\[a \equiv N(\alpha) \pmod{n},\]
im andern Falle heißt $a$ ein \textbf{\Example{70}Normennichtrest} mod. $n$. (Die zu $n$ nicht teilerfremden $a$ bleiben also ganz außer Betracht bei dieser Unterscheidung.)

Es zeigt sich nun, daß im allgemeinen $\mathfrak{N}(p)$ und $\mathfrak{R}(p)$ identisch sind, nur wenn die Primzahl $p$ in der Diskriminante $d$ aufgeht, sind die beiden Gruppen verschieden.

\AtKey{\Here-th-t-138}\emph{Satz 138. Wenn die ungerade Primzahl $p$ nicht in der Diskriminante $d$ aufgeht, so ist jede zu $p$ teilerfremde ganze rationale Zahl ein Normenrest mod. $p$ für $k(\sqrt{d})$.}

Wir unterscheiden beim Beweise zwei Fälle:

1. $p$ zerfällt in $k(\sqrt{d})$ in zwei verschiedene Faktoren 1. Grades $\mathfrak{p}$ und $\mathfrak{p}'$. Alsdann gibt es eine durch $\mathfrak{p}$, aber nicht durch $\mathfrak{p}'$ teilbare Zahl $\pi$ in $k(\sqrt{d})$, und für jede ganze Zahl $\alpha$ ist dann
\[N(\pi'\alpha + \pi) \equiv \pi'^2\alpha \pmod{\mathfrak{p}}.\]
Hieraus folgt, daß die rationalen Zahlen $N(\pi'\alpha + \pi)$ ein volles Restsystem mod. $\mathfrak{p}$, also auch mod. $p$ durchlaufen, wenn $\alpha$ ein volles Restsystem mod. $\mathfrak{p}$ durchläuft.

2. $p$ bleibt in $k(\sqrt{d})$ unzerlegt, ist also ein Primideal 2. Grades. Sei $\varrho$ eine Primitivzahl mod. $p$ in $k(\sqrt{d})$, dann gilt
\FA{0-128}\[\varrho^p \equiv \varrho' \pmod{p} \quad \text{und folglich} \quad N(\varrho) \equiv \varrho^{p+1} \pmod{p}. \tag{128}\]
Denn wenn die quadratische Funktion $f(x) = x^2 + ax + b$ mit ganzen rationalen Koeffizienten die Wurzeln $\varrho$, $\varrho'$ hat, so zeigt die Funktionenkongruenz \Pg{190}
\[f(x)^p \equiv f(x^p) \pmod{p},\]
daß
\[0 \equiv f(\varrho^p) \equiv (\varrho^p - \varrho)(\varrho^p - \varrho') \pmod{p},\]
woraus \FR{0-128}{(128)} folgt. Für $a = 1, 2, \ldots p - 1$ sind daher die Restklassen von
\[N(\varrho^a) \equiv \varrho^{a(p+1)} \pmod{p}\]
alle untereinander verschieden, da zwei Potenzen von $\varrho$ dieselbe Restklasse nur dann liefern, wenn die Exponenten kongruent mod. $(N(p) - 1)$, d. h. mod. $(p^2 - 1)$ sind. Also sind $N(\varrho^a)$ nach dem Modul $p$ sämtliche zu $p$ teilerfremden rationalen Restklassen.

\AtKey{\Here-th-t-139}\emph{Satz 139. Wenn die ungrade Primzahl $q$ in der Diskriminante $d$ von $k(\sqrt{d})$ aufgeht, so sind genau die Hälfte der Klassen von $\mathfrak{R}(q)$ Normenreste mod. $q$, und zwar sind es die Klassen von $\mathfrak{R}(q)$, welche als Quadrat einer Klasse dargestellt werden können.}

Ist nämlich $\mathfrak{q}$ das in $q$ aufgehende Primideal von $k(\sqrt{d})$, so ist jede ganze Zahl $\alpha$ aus $k$ kongruent einer rationalen Zahl mod. $\mathfrak{q}$, etwa $r$; aber aus $\alpha \equiv r \pmod{\mathfrak{q}}$ folgt wegen $\mathfrak{q} = \mathfrak{q}'$ auch $\alpha' \equiv r \pmod{\mathfrak{q}}$ und
\[N(\alpha) \equiv r^2 \pmod{\mathfrak{q}}, \text{ also auch mod. } q,\]
d. h., wenn $(r, q) = 1$,
\[\left(\frac{N(\alpha)}{q}\right) = +1.\]
Ist umgekehrt die Bedingung $\left(\frac{a}{q}\right) = +1$ erfüllt, so gibt es ein ganzes rationales $x$ mit $a \equiv x^2 \pmod{q}$, und wegen $a \equiv N(x) \pmod{q}$ ist $a$ ein Normenrest. Im übrigen erkennt man für beliebige zusammengesetzte Moduln $m$, $n$:

\emph{Hilfssatz}: Sei $(m, n) = 1$. Wenn dann zu $a$ zwei ganze Zahlen $\alpha$ und $\beta$ in $k(\sqrt{d})$ existieren mit
\[a \equiv N(\alpha) \pmod{m} \quad \text{und} \quad a \equiv N(\beta) \pmod{n},\]
so gibt es auch eine ganze Zahl $\gamma$ in $k(\sqrt{d})$, für die
\[a \equiv N(\gamma) \pmod{mn}.\]

Man wähle nämlich je einen positiven Exponenten $b$, $c$, so daß
\[m^b \equiv 1 \pmod{n} \quad \text{und} \quad n^c \equiv 1 \pmod{m}\]
(etwa $b = \varphi(n)$ und $c = \varphi(m)$), dann hat
\[\gamma = n^c\alpha + m^b\beta\]
die behauptete Eigenschaft.

\Pg{191}Was die Primzahl 2 angeht, so betrachten wir hierfür die Gruppe $\mathfrak{R}(2^a)$ für $a = 2$ oder 3.

\AtKey{\Here-th-t-140}\emph{Satz 140: Ist die Diskriminante $d$ von $k(\sqrt{d})$ ungerade, so ist jede ungerade Zahl Normenrest mod. $8$. Wenn aber $d$ gerade ist, so ist genau die Hälfte aller mod. $8$ inkongruenten ungeraden Zahlen Normenrest mod. $8$.}

Zum Beweise probieren wir die Restklassen mod. $8$ in $k(\sqrt{d})$ durch. Wir finden mit $\alpha = x + y\sqrt{d}$, wenn $d$ ungerade, resp.
\[\begin{aligned} x &= 0, 1, 2, 1 \\ y &= 1, 0, 1, 2 \\ N(\alpha) &\equiv 3, 1, 7, 5 \pmod{8}, \text{ wenn } d \equiv 5 \pmod{8} \\ N(\alpha) &\equiv 7, 1, 3, 5 \pmod{8}, \text{ wenn } d \equiv 1 \pmod{8} \end{aligned}\]
womit die erste Behauptung bewiesen ist.

Auf dieselbe Art findet man den zweiten Teil des Satzes. Als Normenreste mod. $8$ treten für gerades $d$ genau folgende Restklassen mod. $8$ auf:
\FA{0-129}\[\begin{aligned} N(\alpha) &\equiv 1 \text{ oder } 5 \pmod{8}, \text{ wenn } \frac{d}{4} \equiv 3 \pmod{4} \\ N(\alpha) &\equiv 1 \text{ oder } -1 \pmod{8}, \text{ wenn } \frac{d}{4} \equiv 2 \pmod{8} \\ N(\alpha) &\equiv 1 \text{ oder } 3 \pmod{8}, \text{ wenn } \frac{d}{4} \equiv 6 \pmod{8}. \end{aligned} \tag{129}\]
Wir beachten dabei, daß für $\frac{d}{4} \equiv 3 \pmod{4}$ die einzigen Normenreste mod. $4$ in der Restklasse $1$ mod. $4$ liegen, also auch $\mathfrak{N}(4)$ von $\mathfrak{R}(4)$ verschieden ist.

Den gefundenen Sachverhalt wollen wir jetzt durch die Begriffe der allgemeinen Gruppentheorie aus \Go{\Here-11}{§ 10} etwas übersichtlicher ausdrücken. Von Interesse werden nur die Normenreste nach den Teilern von $d$ sein. Es seien $q_1, q_2, \ldots q_t$ die $t$ verschiedenen in $d$ aufgehenden positiven Primzahlen mit der Ausnahme, daß \textbf{im Falle eines geraden $d$ die Zahl $q_t$ die höchste in $d$ aufgehende Potenz von 2 bedeutet.} Für jedes $i = 1, \ldots t$ ist dann die Gruppe $\mathfrak{N}(q_i)$ der Normenreste in $k(\sqrt{d})$ eine Untergruppe vom Index 2 innerhalb $\mathfrak{R}(q_i)$. Die Zugehörigkeit einer Klasse aus $\mathfrak{R}(q_i)$ zu der Untergruppe wird daher nach Satz \Go{\Here-th-t-33}{33} dadurch ausgedrückt, daß ein völlig bestimmter Charakter $\chi_i$ der Gruppe $\mathfrak{R}(q_i)$ für diese Klasse den Wert 1 hat. Dieser Charakter $\chi_i(n)$ --- wenn wir, wie bei Restklassen gewöhnlich, als \Pg{192}Argument $n$ einen Repräsentanten der Klasse schreiben --- ist sofort angebbar. Nach Satz \Go{\Here-th-t-139}{139} ist nämlich
\FA{0-130}\[\chi_i(n) = \left(\frac{n}{q_i}\right), \text{ wenn } q_i \text{ ungerade.} \tag{130}\]
Die Gruppe $\mathfrak{R}(8)$ hat 2 Basisklassen, jede vom Grade 2, folglich hat sie drei verschiedene Untergruppen vom Index 2, und wie die Tabelle \FR{0-129}{(129)} zeigt, tritt jede von diesen auch einmal als $\mathfrak{N}(8)$ auf. Die drei, von 1 verschiedenen, quadratischen Charaktere mod. $8$ sind
\[(-1)^{\frac{n-1}{2}}, (-1)^{\frac{n^2-1}{8}}, (-1)^{\frac{n-1}{2}+\frac{n^2-1}{8}},\]
und wir finden also für gerades $d$ den letzten Charakter
\FA{0-131}\[\begin{aligned} \chi_t(n) &= (-1)^{\frac{n-1}{2}}, \text{ wenn } \frac{d}{4} \equiv 3 \pmod{4}, \\ &= (-1)^{\frac{n^2-1}{8}}, \text{ wenn } \frac{d}{4} \equiv 2 \pmod{8}, \\ &= (-1)^{\frac{n-1}{2}+\frac{n^2-1}{8}}, \text{ wenn } \frac{d}{4} \equiv 6 \pmod{8}, \end{aligned} \tag{131}\]
d. h.
\FA{0-132}\[\chi_t(n) = (-1)^{a\frac{n^2-1}{8}+\frac{d'-1}{2}\frac{n-1}{2}}, \text{ wenn } d = 2^a d', d' \text{ ungerade.} \tag{132}\]
Mit Rücksicht auf den Hilfssatz folgt daher sofort

\AtKey{\Here-th-t-141}\emph{Satz 141. Die Gruppe $\mathfrak{N}(d)$ der Normenreste mod. $d$ für einen quadratischen Körper mit Diskriminante $d$ hat innerhalb $\mathfrak{R}(d)$ den Index $2^t$, wo $t$ die Anzahl der verschiedenen Primfaktoren von $d$ bedeutet. Damit eine Zahl $n$ Normenrest mod. $d$ ist, ist notwendig und hinreichend, daß die $t$ durch \FR{0-130}{(130)} und \FR{0-132}{(132)} definierten Restcharaktere $\chi_i(n)$ $(i = 1, \ldots t)$ den Wert $+1$ haben.}

Zur Erleichterung des Literaturstudiums sei bemerkt, daß \emph{Hilbert} den Begriff Normenrest mod. $p$ auch für solche Zahlen $n$ definiert hat, die zu $p$ nicht teilerfremd sind, und die Definition auch in den übrigen Fällen der Form nach anders faßt:

Definition des \textbf{Hilbertschen \Example{72}Normenrestsymbols}: Es seien $n$, $m$ ganze rationale Zahlen, $m$ kein Quadrat, $p$ eine Primzahl (auch 2). Wenn dann nach jeder Potenz $p^e$ die Zahl $n$ kongruent der Norm einer ganzen Zahl in $k(\sqrt{m})$ ist, so setze man
\[\left(\frac{n, m}{p}\right) = +1\]
und nenne $n$ einen Normenrest des Körpers $k(\sqrt{m})$ mod. $p$. In \Pg{193}jedem andern Falle sei dieses Symbol gleich $-1$, und $n$ heiße ein Normennichtrest mod. $p$.

Falls $n$ durch $p$ nicht teilbar und $p$ in der Diskriminante von $k(\sqrt{m})$ aufgeht, ist
\[\begin{aligned} \left(\frac{n,\ d}{q_i}\right) &= \chi_i(n) \qquad (q_i \text{ ungerade}) \\ \left(\frac{n,\ d}{2}\right) &= \chi_t(n). \qquad (d \text{ gerade}) \end{aligned}\]
Wenn $p$ dagegen nicht in $nd$ aufgeht, so stellt sich $\left(\frac{n,\ d}{p}\right) = +1$ heraus.

\setcounter{footnote}{0}\PaperStart{49}{§ 48. Die Gruppe der Idealnormen und die Gruppe der Geschlechter. Bestimmung der Anzahl der Geschlechter}
\SecTitle{§~48.}{Die Gruppe der \Example{53}Idealnormen und die \Example{41}Gruppe der Geschlechter. Bestimmung der Anzahl der Geschlechter.}

Wie eben die Zahlnormen lassen sich nun auch die Idealnormen von $k$ untersuchen. Diejenigen Restklassen mod. $d$, welche durch die positiv zu nehmenden Normen ganzer, zu $d$ teilerfremder Ideale in $k(\sqrt{d})$ repräsentiert werden können, bilden offenbar eine Untergruppe von $\mathfrak{R}(d)$. Sie heiße die \textbf{Gruppe der Idealnormen mod. $\boldsymbol{d}$,} und werde mit $\mathfrak{I}(d)$ bezeichnet. $\mathfrak{N}(d)$ ist eine Untergruppe von $\mathfrak{I}(d)$. Denn wenn eine Klasse mod. $d$ durch eine Zahlnorm $N(\alpha)$ repräsentiert werden kann, so gehört $N(\alpha + dx)$ für ganzes rationales $x$ derselben Klasse an und ist für hinreichend großes $x$ offenbar positiv, also die Norm des Hauptideals $(\alpha + dx)$.

Da die Struktur von $\mathfrak{N}(d)$ uns durch Satz \Go{\Here-th-t-141}{141} bereits bekannt ist, brauchen wir nur noch die Faktorgruppe $\mathfrak{I}/\mathfrak{N}$ zu untersuchen. Da $\mathfrak{N}$ den Grad $\frac{\varphi(d)}{2^t}$ hat, so ist der Grad von $\mathfrak{I}(d)$ ein Multiplum von dieser Zahl, anderseits ein Teiler des Grades $\varphi(d)$ von $\mathfrak{R}(d)$, mithin ist der Grad von $\mathfrak{I}/\mathfrak{N}$ gleich $2^u$, wo die ganze Zahl $u \leq t$ ist. Das eine Hauptresultat wird die Gleichung $u = t - 1$ sein, das zweite die Aufdeckung des Zusammenhanges dieser Gruppe mit der Gruppe der Idealklassen und dem Satz \Go{\Here-th-t-132}{133}\Sic{62}.

Die Faktorgruppe $\mathfrak{I}/\mathfrak{N}$ kommt dadurch zustande, daß wir Idealnormen, welche sich mod. $d$ nur um Zahlnormen von $k$ als Faktor unterscheiden, als nicht verschieden ansehen. Für die Ideale ergibt sich auf diese Art eine Einteilung, die wir zweckmäßig so definieren:

Zwei ganze, zu $d$ teilerfremde Ideale $\mathfrak{a}$, $\mathfrak{b}$ in $k$ rechnen wir zu demselben \textbf{\Example{36}Geschlecht,} wenn es eine ganze Zahl $\alpha$ in $k$ gibt, so daß
\[|N(\mathfrak{a})| \equiv N(\alpha)\,|N(\mathfrak{b})| \pmod{d}.\]

\Pg{194}In der uns geläufigen Art verknüpfen wir die Geschlechter in $k$ zu der Abelschen \textbf{Gruppe der Geschlechter,} indem wir als Produkt der Geschlechter $G_1$, $G_2$ dasjenige Geschlecht definieren, welchem das Idealprodukt $\mathfrak{a}_1 \cdot \mathfrak{a}_2$ angehört, wenn $\mathfrak{a}_1$, $\mathfrak{a}_2$ Ideale aus $G_1$ resp. $G_2$ sind. Die Gruppe der Geschlechter ist offenbar isomorph mit der Gruppe $\mathfrak{I}/\mathfrak{N}$. Das Einheitselement dieser Gruppe heiße das \textbf{\Example{44}Hauptgeschlecht;} es ist dasjenige, welches das Ideal 1, also die Hauptideale im engeren Sinne enthält. Ideale, welche im engeren Sinne äquivalent sind, gehören offenbar zu demselben Geschlecht, wenn sie zu $d$ prim sind, mithin besteht jedes Geschlecht aus einer gewissen Anzahl von Idealklassen im engeren Sinne. Da die Klassen, die zum Hauptgeschlecht gehören --- ihre Anzahl sei $f$ --- offenbar eine Untergruppe der engeren Klassengruppe bilden, so ist $f$ ein Teiler von $h_0$, und jedes Geschlecht enthält genau $f$ Klassen. Bedeutet $g$ die Anzahl der verschiedenen Geschlechter, so ist also
\[h_0 = g \cdot f.\]

Das Quadrat jedes Geschlechtes ist das Hauptgeschlecht. Denn für jedes Ideal $\mathfrak{a}$ ist, wenn $a = |N(\mathfrak{a})|$ gesetzt wird,
\[|N(\mathfrak{a}^2)| = N(a).\]
Folglich muß der Grad $g$ der Gruppe der Geschlechter eine Potenz von 2 sein, $g = 2^u$, wie wir schon oben für die Gruppe $\mathfrak{I}/\mathfrak{N}$ fanden. Wir erhalten aber sofort eine genauere Angabe über $u$, wenn wir bedenken, daß die Anzahl der verschiedenen Klassen, welche als Quadrate darstellbar sind, nach Satz \Go{\Here-th-t-132}{133}\Sic{63} wegen des Gruppensatzes \Go{\Here-th-t-29}{29} genau $\frac{h_0}{2^{t-1}}$ ist. Mithin ist
\FA{0-133}\[f \geq \frac{h_0}{2^{t-1}}, \quad g = \frac{h_0}{f} \leq 2^{t-1}, \quad u \leq t - 1. \tag{133}\]

Um nun die Gleichung $u = t - 1$ zu beweisen, suchen wir uns für die Gruppe der Geschlechter die Gruppencharaktere zu konstruieren. Solche erhalten wir sogleich aus den $t$ Funktionen $\chi_i(n)$ des \Go{\Here-48}{vorigen Paragraphen}. Für jeden Normenrest $n$ mod. $d$ haben die $\chi_i(n)$ den Wert 1. Definieren wir nun zu jedem ganzen zu $d$ teilerfremden Ideal $\mathfrak{a}$ aus $k(\sqrt{d})$ die $t$ Funktionen
\FA{0-134}\[\gamma_i(\mathfrak{a}) = \chi_i(|N(\mathfrak{a})|) \qquad (i = 1, \cdots t) \tag{134}\]
so hat jedes $\gamma_i(\mathfrak{a})$ für Ideale desselben Geschlechtes denselben Wert. Überdies ist $\gamma_i(\mathfrak{a}\mathfrak{b}) = \gamma_i(\mathfrak{a}) \cdot \gamma_i(\mathfrak{b})$, also folgt:

\AtKey{\Here-th-t-142}\emph{Satz 142. Die $t$ Funktionen \FR{0-134}{(134)} $\gamma_i(\mathfrak{a})$ sind Gruppencharaktere des durch $\mathfrak{a}$ repräsentierten Geschlechtes.}

\Pg{195}Nun ist nach \Go{\Here-11}{§ 10} die Gruppe der Charaktere einer Abelschen Gruppe mit dieser isomorph. In der Gruppe der Geschlechter gibt es nun $u$ unabhängige Elemente und nicht mehr, weil sie vom Grade $2^u$ ist und jedes Element höchstens den Grad 2 hat. Folglich gibt es auch genau $u$ unabhängige Charaktere. Zwischen den $t$ Charakteren $\gamma_i(\mathfrak{a})$ müssen daher mindestens $t - u$ Relationen bestehen. D. h. wegen $\phantom{t} - u \geq 1$\Sic{64}:

\AtKey{\Here-th-t-143}\emph{Satz 143. Es besteht mindestens eine Relation für alle zu $d$ teilerfremden Ideale $\mathfrak{a}$ des Körpers}
\[\prod\limits_{i=1}^{t} \gamma_i^{c_i}(\mathfrak{a}) = 1,\]
\emph{wo die ganzen rationalen $c_i$ von $\mathfrak{a}$ unabhängige, nicht sämtlich durch 2 teilbare Zahlen sind.}

Für $t = 1$ muß also die Gleichung
\[\gamma_1(\mathfrak{a}) = \chi_1(|N(\mathfrak{a})|) = 1\]
bestehen. Das ist nun in der Tat gerade der eine Teil des quadratischen Reziprozitätsgesetzes, welches bisher in \Go{\Here-48}{§ 47} und \Go{\Here-49}{48} nicht benutzt worden ist. Wir sehen, daß der Beweis dieser Gleichung wesentlich auf das Ungeradesein von $h_0$ für Körper mit $t = 1$ herauskommt, wie unser Beweis in \Go{\Here-47}{§ 46}.

Wir wollen jetzt umgekehrt aus dem quadratischen Reziprozitätsgesetz die Gleichung
\FA{0-135}\[\prod\limits_{i=1}^{t} \gamma_i(\mathfrak{a}) = 1 \tag{135}\]
folgern. Dazu zeigen wir, daß für jedes positive ganze zu $d$ teilerfremde $n$ die Gleichung
\FA{0-136}\[\prod\limits_{i=1}^{t} \chi_i(n) = \left(\frac{d}{n}\right) \tag{136}\]
richtig ist. Für ungerades $d$ ist nämlich
\[\prod\limits_{i=1}^{t} \chi_i(n) = \prod\limits_{i=1}^{t} \left(\frac{n}{q_i}\right) = \left(\frac{n}{q_1 \ldots q_t}\right) = \left(\frac{n}{d}\right),\]
und dieses ist nach \FR{0-127}{(127)} gleich dem inversen Symbol. Ist aber $q_t = 2^a (a > 0)$ und $d = 2^a d'$, so ist
\[\prod\limits_{i=1}^{t-1} \chi_i(n) = \left(\frac{n}{d'}\right), \quad \chi_t(n) = (-1)^{a \frac{n^2-1}{8} + \frac{d'-1}{2} \frac{n-1}{2}},\]
und aus \FR{0-126}{(126)} folgt dann ebenfalls \FR{0-136}{(136)}.

\Pg{196}Hieraus ergibt sich nun die Charakterenrelation \FR{0-135}{(135)} sofort für Primideale 1. Grades. Denn für solche $\mathfrak{a} = \mathfrak{p}$ ist ja nach den Zerlegungssätzen $\left(\frac{d}{N(\mathfrak{p})}\right) = +1$. Ist aber $\mathfrak{a}$ ein Primideal 2. Grades, so ist $N(\mathfrak{a})$ ein rationales Quadrat, daher jedes $\gamma_i(\mathfrak{a}) = 1$. Ist \FR{0-135}{(135)} aber für jedes nicht in $d$ aufgehende Primideal richtig, dann auch für jedes $\mathfrak{a}$ mit $(\mathfrak{a}, d) = 1$.

Die Tatsache, daß die Anzahl der Geschlechter $g$ genau $= 2^{t-1}$ ist, wird nun am bequemsten mit Benutzung transzendenter Methoden dadurch bewiesen, daß wir zeigen, zwischen den $t$ Charakteren $\gamma_i(\mathfrak{a})$ besteht nur die eine Relation \FR{0-135}{(135)}, daher gibt es $t - 1$ unabhängige Charaktere $\gamma_i(\mathfrak{a})$ der Gruppe der Geschlechter, deren Grad also mindestens $2^{t-1}$, folglich wegen \FR{0-133}{(133)} genau $2^{t-1}$ ist.

\AtKey{\Here-th-t-144}\emph{Satz 144. Sind $e_1, e_2, \ldots e_t$ $t$ Zahlen $\pm 1$ mit dem Produkt 1,}
\[e_1 \cdot e_2 \cdots e_t = 1,\]
\emph{so gibt es unendlich viele Primideale 1. Grades $\mathfrak{p}$ in $k(\sqrt{d})$, wofür die Charaktere}
\[\gamma_i(\mathfrak{p}) = e_i \quad (i = 1, 2, \cdots t).\]

Setzen wir $N(\mathfrak{p}) = p$, so besagt die Behauptung offenbar: Es gibt unendlich viele rationale Primzahlen $p$, welche die Bedingungen
\[\chi_i(p) = e_i \quad (i = 1, \cdots t) \quad \text{und} \quad \left(\frac{d}{p}\right) = +1\]
erfüllen. Nach \FR{0-136}{(136)} ist nun die letzte Bedingung, wegen $e_1 \cdot e_2 \cdots e_t = +1$, eine Folge der $t$ ersten Bedingungen; wir brauchen daher nur noch diese im Auge zu behalten.

Da jedes $\chi_i(n)$ ein Restcharakter mod. $q_i$ ist, so verlangt die einzelne Gleichung
\[\chi_i(n) = e_i,\]
daß $n$ gewissen Restklassen mod. $q_i$ angehört, und solche ganze rationale $n$ gibt es stets. Das gleichzeitige Bestehen der $t$ Gleichungen verlangt also, daß $n$ nach jedem der $t$ Moduln $q_i$ gewissen Restklassen angehört, und nach Satz \Go{\Here-th-t-15}{15} bedeutet dies, daß $n$ gewissen Restklassen mod. $q_1 \cdot q_2 \cdots q_t$, d. h. mod. $d$ angehört (die natürlich zu $d$ prim sind). Nun existieren aber in jeder zu $d$ teilerfremden Restklasse mod. $d$ auch unendlich viele positive rationale Primzahlen, nach Satz \Go{\Here-th-t-131}{131}, und damit ist unsere Behauptung bewiesen.

Die Existenz dieser Primzahlen haben wir in \Go{\Here-44}{§ 43} mit der Theorie des Kreisteilungskörpers der $|d|$-ten Einheitswurzeln bewiesen. Es ist von Wichtigkeit, daß man die Existenz von unendlich vielen $p$ \Pg{197}mit $\chi_i(p) = e_i$ auch allein aus der Theorie der quadratischen Körper (auch auf transzendentem Wege) erschließen kann, wie wir in \Go{\Here-50}{§ 49} noch zeigen wollen.

Aus Satz \Go{\Here-th-t-144}{144} folgt, wie oben schon gezeigt, daß $g = 2^{t-1}$, also auch $f = \frac{h_0}{2^{t-1}}$. D. h. die Anzahl der Klassen im Hauptgeschlecht ist gleich der Anzahl derjenigen Idealklassen, welche als Quadrate von Klassen dargestellt werden können. Damit ist dann bewiesen:

\AtKey{\Here-th-t-145}\emph{Satz 145. \textbf{Fundamentalsatz über die Geschlechter:} In dem quadratischen Körper mit der Diskriminante $d$ ist die Anzahl der Geschlechter gleich $2^{t-1}$. Ein vollständiges System unabhängiger Charaktere der Gruppe der Geschlechter wird von beliebigen $t - 1$ der Funktionen}
\[\gamma_i(\mathfrak{a}) = \chi_i(|N(\mathfrak{a})|) \qquad (i = 1, \cdots t)\]
\emph{gebildet. Damit eine Idealklasse ein Quadrat ist, ist notwendig und hinreichend, daß sie dem Hauptgeschlecht angehört.}

Gauß hat diesen Satz zuerst gefunden und für ihn einen rein arithmetischen Beweis gegeben. Ein solcher ist auch in Hilberts Bericht dargestellt.

Aus dem letzten Teil des obigen Satzes schließen wir noch: Damit das zu $d$ teilerfremde Ideal $\mathfrak{a}$ mit dem Quadrat eines Ideals äquivalent ist, ist notwendig und hinreichend, daß $|N(\mathfrak{a})|$ ein Normenrest mod. $d$ ist, d. h. die Lösbarkeit der Kongruenz
\[|N(\mathfrak{a})| \equiv x^2 \pmod{d}\]
in ganzen rationalen $x$. Alsdann ist die Idealnorm $|N(\mathfrak{a})|$ auch Norm einer ganzen oder gebrochenen Körperzahl. Denn aus $\mathfrak{a} \approx \mathfrak{b}^2$ folgt die Existenz einer Körperzahl $\alpha$ mit
\[\begin{gathered} \mathfrak{a} = \alpha \cdot \mathfrak{b}^2, \quad N(\alpha) > 0, \quad \text{also} \\ |N(\mathfrak{a})| = N(\alpha) \cdot |N(\mathfrak{b}^2)| = N(\alpha) \cdot N(\mathfrak{b})^2 = N(\alpha b), \quad \text{wo} \quad b = |N(\mathfrak{b})|. \end{gathered}\]

\setcounter{footnote}{0}\PaperStart{50}{§ 49. Die Zetafunktion von k(√d) und die Existenz von Primzahlen mit vorgeschriebenen quadratischen Restcharakteren}
\SecTitle{§~49.}{Die Zetafunktion von $k(\sqrt{d})$ und die Existenz von Primzahlen mit vorgeschriebenen quadratischen Restcharakteren.}

Um die Zetafunktion $\zeta_k(s)$ von $k(\sqrt{d})$ durch einfachere Funktionen auszudrücken, betrachten wir in dem unendlichen Produkt
\[\zeta_k(s) = \prod\limits_{\mathfrak{p}} \frac{1}{1 - N(\mathfrak{p})^{-s}}\]
diejenigen Faktoren, welche von den in einer bestimmten rationalen \Pg{198}Primzahl $p$ aufgehenden Primidealen $\mathfrak{p}$ herrühren. Auf Grund der Zerlegungsgesetze erkennt man sofort, daß dieses Teilprodukt
\[\prod\limits_{\mathfrak{p} | p} (1 - N(\mathfrak{p})^{-s}) = (1 - p^{-s}) \left(1 - \left(\frac{d}{p}\right) p^{-s}\right).\]
Mithin wird $\zeta_k(s)$ das ebenfalls für $s > 1$ konvergente Produkt
\[\zeta_k(s) = \prod\limits_{p} \frac{1}{1 - p^{-s}} \cdot \prod\limits_{p} \frac{1}{1 - \left(\frac{d}{p}\right) p^{-s}},\]
wo $p$ alle positiven Primzahlen durchläuft. Also ist
\FA{0-137}\[\begin{aligned} \zeta_k(s) &= \zeta(s) \cdot L(s) \\ L(s) &= \prod\limits_{p} \frac{1}{1 - \left(\frac{d}{p}\right) p^{-s}}. \end{aligned} \tag{137}\]
Setzen wir diesen Ausdruck für $\zeta_k(s)$ in die Klassenzahlformel \FR{0-95}{(95)} ein, so ergibt sich
\FA{0-138}\[h \cdot \varkappa = \lim\limits_{s=1} L(s). \tag{138}\]
Hieraus schließen wir, daß $L(s)$ bei Annäherung an $s = 1$ einem endlichen von 0 verschiedenen Grenzwert zustrebt. Und nun wollen wir aus dieser Tatsache ähnlich wie in \Go{\Here-44}{§ 43} Aussagen über die Verteilung der Symbole $\left(\frac{d}{p}\right)$ herleiten. Aus \FR{0-138}{(138)} folgt
\FA{0-139}\[\lim\limits_{s=1} \log L(s) \quad \text{ist endlich.} \tag{139}\]
Wie in \Go{\Here-44}{§ 43} bei $L(s, \chi)$ finden wir
\[\begin{aligned} \log L(s) &= -\sum\limits_{p} \log \left(1 - \left(\frac{d}{p}\right) p^{-s}\right) = \sum\limits_{p} \sum\limits_{m=1}^{\infty} \frac{1}{m p^{ms}} \left(\frac{d}{p}\right)^m \\ &= \sum\limits_{p} \left(\frac{d}{p}\right) \frac{1}{p^s} + H(s), \end{aligned}\]
wo $H(s)$ eine für $s > \frac{1}{2}$ konvergente Dirichletsche Reihe ist, also für $s \to 1$ einen Grenzwert hat. Nach \FR{0-139}{(139)} gilt daher
\FA{0-140}\[\lim\limits_{s=1} \sum\limits_{p} \left(\frac{d}{p}\right) \frac{1}{p^s} \text{ ist endlich.} \tag{140}\]
Diese Behauptung bleibt offenbar auch noch richtig, wenn man endlich viele beliebige $p$ in der Summe fortläßt, und folglich auch, wenn man $d$ hierin durch eine sich von $d$ um eine rationale Quadratzahl unterscheidende ganze Zahl ersetzt. D. h.

\AtKey{\Here-th-t-146}\Pg{199}\emph{Satz 146. Wenn $a$ eine beliebige positive oder negative ganze rationale Zahl ist, welche kein Quadrat ist, so hat die Funktion}
\[L(s;\ a) = \sum\limits_{p>2} \left(\frac{a}{p}\right) \frac{1}{p^s}\]
\emph{für $s \to 1$ einen endlichen Grenzwert.}

Ein Formalismus ähnlich wie in \Go{\Here-44}{§ 43} führt uns dann hieraus zu

\AtKey{\Here-th-t-147}\emph{Satz 147. Es seien $a_1, a_2, \ldots a_r$ irgendwelche ganze rationale Zahlen derart, daß ein Potenzprodukt}
\[a_1^{u_1} a_2^{u_2} \ldots a_r^{u_r}\]
\emph{nur dann ein rationales Quadrat ist, wenn alle $u$ gerade sind. Ferner seien $c_1, c_2, \ldots c_r$ beliebige Werte $\pm 1$. Dann gibt es unendlich viele Primzahlen $p$, welche die Bedingungen}
\FA{0-141}\[\left(\frac{a_i}{p}\right) = c_i \quad \text{für } i = 1, 2, \cdots r \tag{141}\]
\emph{erfüllen.}

Zum Beweise setzen wir der Symmetrie halber
\[L(s;\ 1) = \sum\limits_{p>2} \frac{1}{p^s}\]
(eine Funktion, die nach \Go{\Here-44}{§ 43} für $s \to 1$ über alle Grenzen wächst) und bilden die aus $2^r$ Gliedern bestehende Summe ($s > 1$)
\FA{0-142}\[\sum\limits_{u_1, \ldots, u_r} c_1^{u_1} c_2^{u_2} \cdots c_r^{u_r} L(s;\ a_1^{u_1} \cdot a_2^{u_2} \cdots a_r^{u_r}) = \varphi(s), \tag{142}\]
worin jedes $u_i$ die Werte 0, 1 durchläuft. Hierfür ergibt die Definition der $L$
\FA{0-143}\[\varphi(s) = \sum\limits_{p>2} \left(1 + c_1 \left(\frac{a_1}{p}\right)\right) \left(1 + c_2 \left(\frac{a_2}{p}\right)\right) \cdots \left(1 + c_r \left(\frac{a_r}{p}\right)\right) \frac{1}{p^s}. \tag{143}\]
In dieser Summe über $p$ haben ersichtlich nur diejenigen Glieder $p^{-s}$ einen von 0 verschiedenen Faktor (und zwar den Faktor $2^r$), wo $p$ die Bedingungen \FR{0-141}{(141)} der Behauptung erfüllt, abgesehen von den endlich vielen in den $a$ aufgehenden $p$. Nun ist
\[\lim\limits_{s=1} \varphi(s) = \infty,\]
da in jener Summe \FR{0-142}{(142)} $L(s, 1)$ über alle Grenzen wächst, während alle übrigen $L(s;\ a)$ vermöge unserer Voraussetzung nach Satz \Go{\Here-th-t-146}{146} endlich bleiben. Folglich müssen auch in \FR{0-143}{(143)} unendlich viele von Null verschiedene Glieder auftreten, wodurch unser Satz bewiesen ist.

\Pg{200}Insbesondere folgt daraus für $r = 1$:

\emph{In jedem quadratischen Körper gibt es unendlich viele Primideale sowohl vom ersten als auch vom zweiten Grade.}

Wählen wir in den Bezeichnungen des \Go{\Here-49}{vorigen Paragraphen} die $a_i = \pm q_i$ und $r = t$, so daß jedes $a_i$ selbst eine Körperdiskriminante und das Produkt $a_1 \cdot a_2 \ldots a_t$ gerade $= d$ ist, so ist vermöge der Formel \FR{0-136}{(136)}, angewandt auf jeden einzelnen Körper $k(\sqrt{a_i})$,
\[\chi_i(p) = \left(\frac{a_i}{p}\right), \qquad (i = 1, \cdots, t)\]
und damit ist dann Satz \Go{\Here-th-t-144}{144} des \Go{\Here-49}{vorigen Paragraphen} ohne den Dirichletschen Primzahlsatz, d. h. ohne die Theorie der Kreisteilungskörper, bewiesen.

\setcounter{footnote}{0}\PaperStart{51}{§ 50. Bestimmung der Klassenzahl von k(√d) ohne Benutzung der Zetafunktion}
\SecTitle{§~50.}{Bestimmung der Klassenzahl von $k(\sqrt{d})$ ohne Benutzung der Zetafunktion.}

Wir wenden uns nun zur Bestimmung der Anzahl $h$ der Idealklassen (im weiteren Sinne) nach den Methoden von \Go{\Here-C6}{Kapitel VI}. Zuerst wollen wir diese Bestimmung nach \Go{\Here-42}{§ 41}, allein aus der Dichtigkeit der Ideale, ohne Benutzung von $\zeta_k(s)$, vornehmen, hernach die formal elegantere Methode von Satz \Go{\Here-th-t-125}{125} mit Hilfe von $\zeta_k(s)$ anwenden.

Bei dem ersten Weg ist die Bestimmung der Funktion $F(n)$, der Anzahl der ganzen Ideale des Körpers mit der Norm $n$, erforderlich. Nach \FR{0-89}{(89)} ist für teilerfremde $a, b : F(ab) = F(a) \cdot F(b)$.

\emph{Hilfssatz}: Für jede Potenz $p^k$ der Primzahl $p$ ist
\FA{0-144}\[F(p^k) = \sum\limits_{i=0}^{k} \left(\frac{d}{p^i}\right) = 1 + \sum\limits_{i=1}^{k} \left(\frac{d}{p}\right)^i \tag{144}\]

Fall a): $\left(\frac{d}{p}\right) = -1$. Wenn $N(\mathfrak{a}) = p^k$, so muß $\mathfrak{a} = p^u$ mit einem positiven ganzen rationalen $u$ sein, daher $2u = k$, d. h.
\[F(p^k) = \left\{ \begin{aligned}{}&1, \text{ wenn } k \text{ gerade} \\ &0, \text{ wenn } k \text{ ungerade} \end{aligned} \right.\]
in Übereinstimmung mit der Behauptung \FR{0-144}{(144)}.

Fall b): $\left(\frac{d}{p}\right) = 0$. Es ist $p$ das Quadrat eines Primideals $\mathfrak{p}$, und aus $N(\mathfrak{a}) = p^k$ folgt $\mathfrak{a} = \mathfrak{p}^u$, $u = k$, $F(p^k) = 1$.

\Pg{201}Fall c): $\left(\frac{d}{p}\right) = +1$. $p$ ist das Produkt zweier verschiedenen Primideale $\mathfrak{p}$, $\mathfrak{p}'$, und aus $N(\mathfrak{a}) = p^k$ folgt $\mathfrak{a} = \mathfrak{p}^u \cdot \mathfrak{p}'^{u'}$ mit $u + u' = k$. Alsdann liefern die $k + 1$ Zahlpaare $u$, $k - u$ für $u = 0, 1, \cdots, k$ genau $k + 1$ verschiedene Ideale $\mathfrak{a}$, und es wird
\[F(p^k) = k + 1,\]
wie es der Hilfssatz behauptet.

\AtKey{\Here-th-t-148}\emph{Satz 148. Für eine jede natürliche Zahl $n$ ist}
\[F(n) = \sum\limits_{m \mid n} \left(\frac{d}{m}\right),\]
\emph{wo $m$ alle verschiedenen positiven Teiler von $n$ durchläuft.}

Zerlegen wir nämlich $n$ in seine verschiedenen Primfaktoren
\[n = p_1^{k_1} \cdot p_2^{k_2} \cdots p_r^{k_r},\]
so ist
\[\begin{aligned} F(n) &= F(p_1^{k_1}) \cdot F(p_2^{k_2}) \cdots F(p_r^{k_r}) = \prod\limits_{i=1}^{r} \sum\limits_{c_i=0}^{k_i} \left(\frac{d}{p_i^{c_i}}\right) \\ F(n) &= \sum\limits_{\substack{c_1 = 0 \ldots k_1 \\ c_2 = 0 \ldots k_2 \\ \ldots}} \left(\frac{d}{p_1^{c_1} p_2^{c_2} \ldots p_r^{c_r}}\right) = \sum\limits_{m \mid n} \left(\frac{d}{m}\right). \end{aligned}\]

Wir setzen fortan
\[\left(\frac{d}{n}\right) = \chi(n), \qquad (n > 0)\]
um damit schon an die durch Satz \Go{\Here-th-t-137}{137} bewiesene Tatsache zu erinnern, daß $\left(\frac{d}{n}\right)$ \emph{für positive} $n$ ein Restcharakter mod. $d$ ist.

Wir tragen jetzt den gefundenen Ausdruck von $F(n)$ in die Grenzformel \FR{0-88}{(88)} von \Go{\Here-42}{§ 41} ein und erhalten
\[h \cdot \varkappa = \lim\limits_{x=\infty} \frac{\sum\limits_{n \leq x} F(n)}{x} = \lim\limits_{x=\infty} \frac{1}{x} \sum\limits_{n \leq x} \sum\limits_{m \mid n} \chi(m).\]
In der endlichen Doppelsumme setzen wir (mit ganzem $m'$)
\[n = m \cdot m', \quad \sum\limits_{n \leq x} F(n) = \sum\limits_{\substack{m, m' > 0 \\ m \cdot m' \leq x}} \chi(m),\]
worin also $m, m'$ alle natürlichen Zahlen durchlaufen, deren Produkt $\leq x$ ist. $m'$ hat also die ganzen Zahlen mit der Eigenschaft
\[1 \leq m' \leq \frac{x}{m}\]
\Pg{202}zu durchlaufen, deren Anzahl $\left[\frac{x}{m}\right]$ ist, wo $[u]$ die größte natürliche Zahl $\leq u$ bedeutet. Mithin kommt
\[\sum\limits_{1 \leq n \leq x} F(n) = \sum\limits_{1 \leq m \leq x} \chi(m) \left[\frac{x}{m}\right] = x \sum\limits_{1 \leq m \leq x} \frac{\chi(m)}{m} + \sum\limits_{1 \leq n \leq x} \chi(m)\Sic{65} \left(\left[\frac{x}{m}\right] - \frac{x}{m}\right).\]
Nach Division mit $x$ hat für $x \to \infty$ die erste Summe den Grenzwert
\[\sum\limits_{m=1}^{\infty} \frac{\chi(m)}{m},\]
da diese Reihe nach Satz \Go{\Here-th-t-128}{128} als Reihe $L(s, \chi)$ für $s = 1$ konvergiert. Also wird
\[h \cdot \varkappa = \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n} + \lim\limits_{x=\infty} \frac{1}{x} \sum\limits_{1 \leq n \leq x} \chi(n) \left(\left[\frac{x}{n}\right] - \frac{x}{n}\right).\]

Dieser letzte Grenzwert ist aber gleich 0 vermöge folgenden allgemeinen Grenzwertsatzes\footnote{Zu diesem Satze vgl. \emph{E. Landau}, Über einige neuere Grenzwertsätze. Rendiconti del Circolo Matematico di Palermo 34 (1912).}:

Es sei eine Koeffizientenfolge $a_1, a_2, \ldots$ so beschaffen, daß
\[\lim\limits_{x=\infty} \frac{1}{x} \sum\limits_{n \leq x} a_n = 0 \quad \text{und} \quad \sum\limits_{n \leq x} |a_n| \leq x \text{ für alle } x > 0,\]
dann ist
\[\lim\limits_{x=\infty} \frac{1}{x} \sum\limits_{n \leq x} a_n \left(\left[\frac{x}{n}\right] - \frac{x}{n}\right) = 0.\]
Die Voraussetzungen treffen nach dem Beweis von Satz \Go{\Here-th-t-128}{128} für $a_n = \chi(n)$ zu. Damit ergibt sich
\FA{0-145}\[h \cdot \varkappa = \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n}. \tag{145}\]

Diese Gleichung werden wir kürzer im nächsten Paragraphen mit der Zetafunktion beweisen und die Summe hernach weiter behandeln.

\setcounter{footnote}{0}\PaperStart{52}{§ 51. Bestimmung der Klassenzahl mit Hilfe der Zetafunktion}
\SecTitle{§~51.}{Bestimmung der Klassenzahl mit Hilfe der Zetafunktion.}

Wir haben in \Go{\Here-50}{§ 49} bereits $\zeta_k(s)$ als $\zeta(s) \cdot L(s)$ dargestellt, wo
\FA{0-137b}\[L(s) = \prod\limits_{p} \frac{1}{1 - \chi(p) p^{-s}}. \tag{137}\]
und daraus geschlossen, daß
\FA{0-138b}\[h \cdot \varkappa = \lim\limits_{s=1} L(s). \tag{138}\]

\Pg{203}Da nun $\chi(n)$ für natürliche Zahlen $n$ ein Restcharakter mod. $d$ ist, so ist die durch \FR{0-137b}{(137)} definierte Funktion mit einem $L(s, \chi)$ aus \Go{\Here-44}{§ 43} identisch, und es gilt
\[L(s) = \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s},\]
woraus weiter nach Satz \Go{\Here-th-t-128}{128} die Gleichung folgt:
\FA{0-145b}\[h \cdot \varkappa = L(1) = \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n}, \tag{145}\]
die wir eben in \Go{\Here-51}{§ 50}, ohne die Zetafunktion zu benutzen, erhielten. Vergleichen wir die zwei Beweise dieser Formel, so sehen wir, daß die Darstellung von $\zeta_k(s)$ als $\zeta(s) \, L(s)$ auf Grund der Zerlegungsgesetze inhaltlich dasselbe bedeutet wie die Ermittelung von $F(n)$ nach Satz \Go{\Here-th-t-148}{148}.

Für den quadratischen Körper mit der Diskriminante $d$ ist nun
\[\begin{aligned} \varkappa &= \frac{2 \log \varepsilon}{|\sqrt{d}|}, \quad \text{wenn } d > 0,\ \varepsilon \text{ die Grundeinheit mit } \varepsilon > 1 \\ \varkappa &= \frac{2\pi}{w |\sqrt{d}|}, \quad \text{wenn } d < 0;\ (w = 2 \text{ für } d < -4). \end{aligned}\]

Für positive $d$ ergibt sich daher aus \FR{0-145b}{(145)} der merkwürdige

\AtKey{\Here-th-t-149}\emph{Satz 149. Der Ausdruck}
\[\varepsilon^{2h} = e^{\sqrt{d} \sum\limits_{n=1}^{\infty} \left(\frac{d}{n}\right) \frac{1}{n}}\]
\emph{stellt bei $d > 0$ eine Einheit unendlichen Grades in $k(\sqrt{d})$ dar. Und}
\[\varepsilon^{2h} + \varepsilon'^{2h} = \varepsilon^{2h} + \varepsilon^{-2h} = e^{\sqrt{d} L(1)} + e^{-\sqrt{d} L(1)} = A\]
\emph{ist eine ganze rationale Zahl, derart, daß jene Einheit die größere der beiden Wurzeln der Gleichung}
\[x^2 - Ax + 1 = 0\]
\emph{ist.}

Die ganze rationale Zahl $A$ läßt sich also auch numerisch durch Restabschätzung der konvergenten Reihe $L(1)$ berechnen, und damit haben wir \emph{eine transzendente Methode zur Auffindung einer Einheit in reellen quadratischen Körpern}.

Die Reihe $L(1)$ läßt sich aber in jedem Falle in einer sehr übersichtlichen Form summieren, und es ergibt sich da insbesondere ein überraschend einfacher Ausdruck für $h$ bei dem imaginären quadratischen Körper.

\Pg{204}Da $\chi(n)$ eine für $n > 0$ periodische Funktion des ganzen Argumentes $n$ mit der Periode $|d|$ ist, liegt der Gedanke nahe, $\chi(n)$ in eine Art endliche Fouriersche Reihe zu entwickeln. Wir suchen also die $|d|$ Größen $c_n (n = 0, 1, \cdots, |d| - 1)$ so zu bestimmen, daß
\FA{0-146}\[\chi(a) = \sum\limits_{n=0}^{|d|-1} c_n \zeta^{an} \qquad \left(\zeta = e^{\frac{2\pi i}{|d|}}\right) \tag{146}\]
für
\[a = 0, 1, \cdots, |d| - 1.\]
Diese $|d|$ linearen Gleichungen für die $c_n$ sind gewiß eindeutig lösbar, da die Determinante der Koeffizienten $\zeta^{an}$ sicher von 0 verschieden ist. Zur Berechnung ist es zweckmäßig, $\chi(n)$ und $c_n$ für beliebige, auch \emph{negative} ganze rationale $n$ zu definieren, indem man setzt
\[\chi(n) = \chi(m) \quad \text{und } c_n = c_m, \quad \text{wenn } n \equiv m \pmod{d}\]
wodurch die Gl. \FR{0-146}{(146)} für jedes ganze rationale $a$ richtig wird.

(Für $\chi(n)$ entspricht das bei negativen $n$ nicht immer der Bedeutung $\chi(n) = \left(\frac{d}{n}\right)$, da nach unserer früheren Festsetzung $\left(\frac{d}{n}\right) = \left(\frac{d}{-n}\right)$ ist.)

Nach Satz \Go{\Here-th-t-137}{137} wird
\FA{0-147}\[\chi(n) = \chi(-n) \cdot \operatorname{sgn} d. \tag{147}\]
und hieraus folgt eine analoge Eigenschaft von $c_n$. Setzt man nämlich
\[\chi(-a) = \sum\limits_{n} c_n \zeta^{-an},\]
worin dann $n$ ein beliebiges volles Restsystem mod. $d$ durchläuft, so wird, da das gleiche alsdann für $-n$ gilt,
\[\begin{aligned} \chi(-a) &= \sum\limits_{n} c_{-n} \zeta^{an} \\ \chi(a) &= \sum\limits_{n} c_{-n} \operatorname{sgn} d \, \zeta^{an}. \end{aligned}\]
Wegen der eindeutigen Bestimmtheit der $c_n$ aus \FR{0-146}{(146)} ist also
\FA{0-147a}\[c_{-n} = c_n \cdot \operatorname{sgn} d. \tag{147a}\]
Die Bestimmung der $c_n$ werden wir nachher vornehmen; wir können aber jetzt schon $L(1)$ in wesentlich andere Form setzen:
\[L(1) = \sum\limits_{m=1}^{\infty} \frac{\chi(n)}{n}\Sic{66} = \sum\limits_{n=1}^{\infty} \frac{1}{n} \sum\limits_{q=0}^{|d|-1} c_q \zeta^{qn}.\]

\Pg{205}Da nun bekanntlich für $\zeta^q \neq 1$, $|\zeta| = 1$,
\[-\log(1-\zeta^q) = \sum\limits_{n=1}^{\infty} \frac{\zeta^{qn}}{n},\]
insbesondere also diese Reihe für $q \not\equiv 0 \pmod{d}$ konvergiert, so muß $c_0 = 0$ sein, da $\sum\limits_{n=1}^{\infty} \frac{1}{n}$ divergiert, aber die ganze Reihe $L(1)$ konvergiert. Wir schreiben also
\[L(1) = \sum\limits_{q=1}^{|d|-1} c_q \sum\limits_{n=1}^{\infty} \frac{\zeta^{qn}}{n}.\]
Nehmen wir hier die Glieder mit $q$ und $|d| - q$ zusammen und berücksichtigen \FR{0-147a}{(147a)}, so erhalten wir
\[L(1) = \frac{1}{2} \sum\limits_{q=1}^{|d|-1} c_q \sum\limits_{n=1}^{\infty} \frac{\zeta^{qn} + \operatorname{sgn} d \cdot \zeta^{-qn}}{n}\]
und somit für $d > 0$ und $d < 0$ zwei wesentlich verschiedene Ausdrücke:

\textbf{1.} $d < 0$.
\[L(1) = i \sum\limits_{q=1}^{|d|-1} c_q \sum\limits_{n=1}^{\infty} \frac{\sin \frac{2\pi qn}{|d|}}{n}.\]
Bekanntlich ist aber
\[\sum\limits_{n=1}^{\infty} \frac{\sin 2\pi nx}{n} = \pi \left(\frac{1}{2} - x\right) \quad \text{für } 0 < x < 1.\]
Daher
\[L(1) = \frac{\pi i}{2} \sum\limits_{q} c_q - \pi i \sum\limits_{q=1}^{|d|-1} c_q \frac{q}{|d|}.\]

Die erste Summe ist nach \FR{0-146}{(146)}, wenn man $a = 0$ setzt, gleich 0, also
\FA{0-148}\[\begin{gathered} L(1) = -\frac{\pi i}{|d|} \sum\limits_{n=1}^{|d|-1} n c_n \\ h = \frac{-wi}{2|\sqrt{d}|} \sum\limits_{n=1}^{|d|-1} n c_n \end{gathered} \tag{148}\]

\textbf{2.} $d > 0$. \Pg{206}
\[\begin{aligned} L(1) &= \frac{1}{2} \sum\limits_{q=1}^{d-1} c_q \sum\limits_{n=1}^{\infty} \frac{\zeta^{qn} + \zeta^{-qn}}{n} = -\sum\limits_{q=1}^{d-1} c_q \mathfrak{R} \log(1-\zeta^q)\footnotemark{} \\ &= -\sum\limits_{q=1}^{d-1} c_q \log|1-\zeta^q| = -\sum\limits_{q=1}^{d-1} c_q \log\left|e^{\frac{\pi iq}{d}} - e^{-\frac{\pi iq}{d}}\right|, \end{aligned}\]\footnotetext{$\mathfrak{R}u$ bedeutet den reellen Teil von $u$.}
wo zuletzt das Zeichen log den reellen Wert bedeutet.
\FA{0-149}\[h = \frac{-|\sqrt{d}|}{2\log\varepsilon} \sum\limits_{n=1}^{d-1} c_n \log\sin\frac{\pi n}{d}. \tag{149}\]
In den beiden Endformeln für $h$ sind noch die $c_n$ aus den linearen Gleichungen \FR{0-146}{(146)} zu berechnen, was nun geschehen soll.

\setcounter{footnote}{0}\PaperStart{53}{§ 52. Die Gaußschen Summen und die endgültige Formel für die Klassenzahl}
\SecTitle{§~52.}{Die \Example{33}Gaußschen Summen und die endgültige Formel für die Klassenzahl.}

Für die $c_n$ ergibt sich aus den Definitionsgleichungen sofort durch Multiplikation mit $\zeta^{-am}$ und Summation über $a$ mod. $d$
\[\begin{gathered} \sum\limits_{a=0}^{|d|-1} \chi(a)\zeta^{-am} = \sum\limits_{n=0}^{|d|-1} c_n \sum\limits_{a=0}^{|d|-1} \zeta^{a(n-m)} = c_m \cdot |d| \\ c_n = \frac{1}{|d|} \sum\limits_{a=0}^{|d|-1} \chi(a)\zeta^{-an} = \frac{\chi(-1)}{|d|} \sum\limits_{a} \chi(-a)\zeta^{-an} = \frac{1}{d} \sum\limits_{a=0}^{|d|-1} \chi(a)\zeta^{an}. \end{gathered}\]
Diese letzteren Summen nennt man \emph{Gaußsche Summen}. Gauß hat sie zuerst untersucht und ihren Wert ermittelt, wobei die Hauptschwierigkeit die Bestimmung eines Vorzeichens ist. Wir wollen in diesem Paragraphen nur ihre einfachsten Eigenschaften feststellen, die nähere Untersuchung aber auf das nächste Kapitel verschieben, wo wir das Analogon Gaußscher Summen in beliebigen algebraischen Zahlkörpern behandeln werden.

\emph{Wir setzen in diesem Paragraphen für eine beliebige Diskriminante $d$ eines quadratischen Körpers und ein ganzes rationales $n$}
\FA{0-150}\[G(n, d) = \sum\limits_{a\;\mathrm{mod.}\;d} \chi(a) e^{\frac{2\pi ian}{|d|}}, \tag{150}\]
wo
\[\chi(-a) = \chi(a) \cdot \operatorname{sgn} d\]
und für positive $a$
\[\chi(a) = \left(\frac{d}{a}\right).\]
\Pg{207}Aus der Definition folgt
\[G(n_1, d) = G(n_2, d), \text{ wenn } n_1 \equiv n_2 \pmod{d}.\]

Wir zeigen ferner, daß sich $G(n, d)$ auf $G(n, q)$ zurückführen läßt, wo $q$ eine nur durch eine einzige Primzahl teilbare Diskriminante ist. Zu diesem Zwecke setzen wir mit den Bezeichnungen von \Go{\Here-48}{§ 47}, falls $t > 1$,
\[d = (\pm q_1) \cdot (\pm q_2) \cdots (\pm q_t),\]
wo die Vorzeichen so gewählt sind, daß jedes $\pm q$ selbst eine Diskriminante ist. Ferner definieren wir den Restcharakter
\FA{0-151}\[\left. \begin{aligned} \chi_r(n) &= \left(\frac{\pm q_r}{n}\right) \\ \chi_r(-n) &= \chi_r(n) \operatorname{sgn}(\pm q_r), \end{aligned} \right\} \qquad (r = 1, \cdots t),\ n > 0 \tag{151}\]
so daß sich also mit $\chi_r(n)$ die Gaußsche Summe $G(n, \pm q_r)$ bilden läßt. Endlich wählen wir ein spezielles Restsystem $a$ mod. $d$ aus, nämlich
\[a = a_1 \frac{|d|}{q_1} + \cdots a_t \frac{|d|}{q_t},\]
wo jedes $a_r$ je ein volles Restsystem mod. $q_r$ durchlaufen soll. Hier ist
\[\begin{aligned} \chi(n) &= \chi_1(n) \cdot \chi_2(n) \cdots \chi_t(n) \\ \chi_r(a) &= \chi_r(a_r) \cdot \chi_r\left(\frac{|d|}{q_r}\right) \\ G(n, d) &= \sum\limits_{a_1, \cdots a_t} \chi_r(a_1)\Sic{67} \cdots \chi_t(a_t) e^{2\pi in\left(\frac{a_1}{q_1} + \cdots + \frac{a_t}{q_t}\right)} \cdot C \end{aligned}\]
mit
\FA{0-152}\[C = \prod\limits_{r=1}^{t} \chi_r\left(\frac{|d|}{q_r}\right). \tag{152}\]
Also ist
\FA{0-153}\[G(n, d) = C \prod\limits_{r=1}^{t} G(n, \pm q_r), \quad C = \pm 1. \tag{153}\]
Aus dieser Gleichung entnehmen wir:
\FA{0-154}\[G(n, d) = 0, \text{ wenn } (n, d) \neq 1. \tag{154}\]
Denn hat $n$ mit $d$ eine ungerade Primzahl $q_r$ als Faktor gemein, so ist für dieses $q_r$
\[G(n, \pm q_r) = G(0, \pm q_r) = \sum\limits_{a\;\mathrm{mod.}\;q_r} \chi_r(a) = 0\]
nach Satz \Go{\Here-th-t-31}{31}, weil $\chi_r$ ein Charakter mod. $q_r$ ist. Haben aber $n$ und $d$ \Pg{208}den Faktor 2 gemein, dann tritt als letzter Faktor in dem Produkt \FR{0-153}{(153)} $G(n, -4)$ oder $G(n, \pm 8)$ auf. Dieser ist aber für gerade $n$ auch 0, wie man sich durch Ausrechnen überzeugt.

Als dritte Eigenschaft von $G$ finden wir für ganze rationale $c$, $n$
\FA{0-155}\[G(cn, d) = \chi(c) G(n, d), \text{ wenn } (c, d) = 1. \tag{155}\]
Denn
\[\chi(c) G(cn; d) = \sum\limits_{a\;\mathrm{mod.}\;d} \chi(ac) e^{\frac{2\pi inac}{|d|}} = G(n, d),\]
weil mit $a$ auch $ac$ ein volles Restsystem mod. $d$ durchläuft. Wegen $\chi^2(c) = 1$ folgt dann die Behauptung.

\AtKey{\Here-th-t-150}\emph{Satz 150. Für jedes ganze rationale $n$ ist}
\[\begin{aligned} G(n, d) &= \chi(n) G(1, d), \\ c_n &= \chi(n) \cdot \frac{G(1, d)}{d}. \end{aligned}\]

Denn sind $n$ und $d$ nicht teilerfremd, so sind beide Seiten der ersten Gleichung nach \FR{0-154}{(154)} gleich 0. Wenn aber $(n, d) = 1$, so wähle man in \FR{0-155}{(155)} $c$ so, daß $cn \equiv 1 \pmod{d}$, also $\chi(c) = \chi(n)$ ist.

Zur völligen Bestimmung von $c_n$ fehlt also noch die von $G(1, d)$, was von $n$ unabhängig ist.

\AtKey{\Here-th-t-151}\emph{Satz 151. Es ist $G^2(1, d) = d$.}

Wegen der Gleichung \FR{0-153}{(153)} brauchen wir die Behauptung nur für solche $d$ zu beweisen, welche nur durch eine einzige Primzahl teilbar sind. Für $d = -4$ oder $\pm 8$ folgt die Richtigkeit durch unmittelbare Ausrechnung. Für $|d| =$ ungerade Primzahl $q$ aber findet man
\[\begin{aligned} G^2(1, \pm q) &= \sum\limits_{a, b} \chi(a)\chi(b)\zeta^{a+b} = \sum\limits_{a=1}^{q-1} \chi(a) \sum\limits_{b=1}^{q-1} \chi(ab)\zeta^{a+ab} \\ &= \sum\limits_{b=1}^{q-1} \chi(b) \sum\limits_{a=1}^{q-1} \zeta^{(b+1)a}. \end{aligned}\]
Nun ist
\[1 + \zeta^n + \zeta^{2n} + \cdots + \zeta^{(q-1)n} = \left\{ \begin{aligned}{}&0, \text{ wenn } (n, q) = 1 \\ &q, \text{ wenn } n \equiv 0 \pmod{q}. \end{aligned} \right.\]
Also
\[\begin{aligned} G^2(1, \pm q) &= -\sum\limits_{b \not\equiv -1 \pmod{q}} \chi(b) + (q-1)\chi(-1) \\ &= q\chi(-1) - \sum\limits_{b\;\mathrm{mod.}\;d} \chi(b) = \pm q. \end{aligned}\]

\Pg{209}Es entsteht nun also das Problem anzugeben, welcher der beiden Werte $\sqrt{d}$ die auf transzendentem Wege, nämlich mittels der Exponentialfunktion, definierte Zahl $G(1, d)$ ist, das berühmte \emph{Problem der Vorzeichenbestimmung der Gaußschen Summen}, das wir im nächsten Kapitel erledigen wollen.

\AtKey{\Here-th-t-152}\emph{Satz 152. Die Klassenzahl $h$ des quadratischen Körpers mit der Diskriminante $d$ hat den Wert}
\[\begin{aligned}{}&1.\quad h = -\frac{\varrho}{|d|} \sum\limits_{n=1}^{|d|-1} n \left(\frac{d}{n}\right), &\quad &\varrho = \frac{-iG(1, d)}{|\sqrt{d}|} = \pm 1 \text{ für } d < -4. \\ &2.\quad h = \frac{\varrho}{2\log\varepsilon} \log \frac{\prod\limits_{a} \sin\frac{\pi a}{d}}{\prod\limits_{b} \sin\frac{\pi b}{d}}, &\quad &\varrho = \frac{G(1, d)}{|\sqrt{d}|} = \pm 1 \text{ für } d > 0. \end{aligned}\]
In dem zweiten Ausdruck durchlaufen $a$, $b$ diejenigen Zahlen $1, 2, \cdots d-1$, wofür
\[\text{resp. } \left(\frac{d}{a}\right) = -1, \quad \left(\frac{d}{b}\right) = +1.\]
Das endgültige Resultat wird sein, daß immer $\varrho = +1$ ist (\Go{\Here-59}{§ 58}). Die Formel für die Klassenzahl imaginärer Körper wird dann merkwürdig einfach und gehört anscheinend ihrem Bau nach völlig der elementaren Arithmetik an. Trotzdem ist es bisher nicht gelungen, diese Formel auf rein arithmetischem Wege ohne die transzendenten Hilfsmittel von Dirichlet zu beweisen. Man kann bisher nicht einmal auf anderem Wege zeigen, daß der Ausdruck für $h$ stets positiv ist. \emph{Gegenwärtig können wir diese Formel nur als rechnerische Tatsache hinnehmen, die uns noch völlig unverständlich ist.}

Ebenso verhält es sich mit der zweiten Formel. Aus ihr entnehmen wir insbesondere, daß der Quotient $\frac{\prod\limits_{a}}{\prod\limits_{b}}$ eine Einheit des Körpers $k(\sqrt{d})$ ist. Dieses letztere läßt sich auch ziemlich einfach aus der Theorie des Körpers der $2d$-ten Einheitswurzeln beweisen, dem offenbar die Zahl angehört. Daß diese Einheit aber $> 1$ ist und sie mit der Klassenzahl auf die obige Art zusammenhängt, ist bisher auch auf rein arithmetischem Wege noch nicht bewiesen worden.

\setcounter{footnote}{0}\PaperStart{54}{§ 53. Zusammenhang zwischen Idealen in k(√d) und binären quadratischen Formen}
\SecTitle{\Pg{210}§~53.}{Zusammenhang zwischen Idealen in $k(\sqrt{d})$ und \Example{7}binären quadratischen Formen.}

Zum Schluß dieses Kapitels soll noch der Zusammenhang zwischen der modernen Theorie des quadratischen Körpers und der klassischen von Gauß begründeten Theorie der binären quadratischen Formen dargestellt werden.

Unter einer binären \textbf{quadratischen Form} der Variabeln $x$, $y$ versteht man einen Ausdruck
\[F(x, y) = Ax^2 + Bxy + Cy^2,\]
worin $A$, $B$, $C$, die Koeffizienten der Form, von $x$ und $y$ unabhängige Größen sind, die nicht alle $0$ sein sollen.

Eine solche Form läßt sich offenbar immer als Produkt zweier homogener linearer Funktionen von $x$, $y$ darstellen:
\FA{0-156}\[F(x, y) = (\alpha x + \beta y)(\alpha' x + \beta' y). \tag{156}\]
Die vier Größen $\alpha$, $\beta$, $\alpha'$, $\beta'$ sind natürlich durch $A$, $B$, $C$ nicht eindeutig bestimmt. Wenn $A \neq 0$, ist z. B.
\[F(x, y) = \left(\sqrt{A}x + \frac{B + \sqrt{B^2 - 4AC}}{2\sqrt{A}} y\right)\left(\sqrt{A}x + \frac{B - \sqrt{B^2 - 4AC}}{2\sqrt{A}} y\right).\]
Durch Koeffizientenvergleichung bestätigt man sofort
\FA{0-157}\[D = B^2 - 4AC = (\alpha\beta' - \alpha'\beta)^2 = \begin{vmatrix} \alpha & \beta \\ \alpha' & \beta' \end{vmatrix}^2. \tag{157}\]
Dieser Ausdruck heißt die \textbf{Diskriminante} (oder auch Determinante) der Form.

Wenn wir auf die Variabeln $x$, $y$ eine homogene lineare Transformation
\FA{0-158}\[x = ax_1' + by_1', \quad y = cx_1' + dy_1'\Sic{68} \tag{158}\]
ausüben, so geht $F(x, y)$ offenbar in eine quadratische Form von $x'$, $y'$\Sic{69} über. Wählen wir die Gestalt \FR{0-156}{(156)}, so ist
\[\begin{aligned} F(ax_1 + by_1, cx_1 + dy_1) = ((\alpha a + \beta c)x_1 + (\alpha b + \beta d)y_1)((\alpha' a + \beta' c)x_1 \\ + (\alpha' b + \beta' d)y_1) = A_1x_1^2 + B_1x_1y_1 + C_1y_1^2 = F_1(x_1, y_1). \end{aligned}\]
Auf den Zusammenhang zwischen den $A$, $B$, $C$ und $A_1$, $B_1$, $C_1$ im einzelnen kommt es uns nicht an, nur für die Diskriminante merken wir uns \Pg{211}
\FA{0-159}\[\begin{gathered} D_1 = B_1^2 - 4A_1C_1 = \begin{vmatrix} \alpha a + \beta c, & \alpha b + \beta d \\ \alpha' a + \beta' c, & \alpha' b + \beta' d \end{vmatrix}^2 = \begin{vmatrix} \alpha & \beta \\ \alpha' & \beta' \end{vmatrix}^2 \cdot \begin{vmatrix} a & b \\ c & d \end{vmatrix}^2 \\ D_1 = D(ad - bc)^2. \end{gathered} \tag{159}\]
Wenn die Determinante der Transformation, $ad - bc$, von $0$ verschieden ist, so geht auch umgekehrt durch eine geeignete Transformation der $x_1$, $y_1$ die Form $F_1(x_1, y_1)$ in die ursprüngliche $F(x, y)$ über. Denn aus \FR{0-158}{(158)} folgt
\FA{0-160}\[x_1 = \frac{dx - by}{ad - bc}, \quad y_1 = \frac{-cx + ay}{ad - bc}. \tag{160}\]
Diese Transformation heißt \textbf{reziprok} zu der Transformation \FR{0-158}{(158)}. Ihre Determinante ist $\frac{1}{ad - bc}$.

Nunmehr betrachten wir ausschließlich solche Transformationen, wo die Koeffizienten $a$, $b$, $c$, $d$ ganze rationale Zahlen mit der Determinante $ad - bc = +1$ sind, sog. \textbf{\Example{107}unimodulare ganzzahlige Transformationen.} Die Reziproke einer solchen Transformation hat, wie die obigen Formeln zeigen, ebenfalls diese Eigenschaft.

\emph{Definition}: Wenn eine Form $F(x, y)$ durch eine unimodulare ganzzahlige Transformation in die Form $F_1(x_1, y_1)$ übergeht, so nennen wir $F$ mit $F_1$ \textbf{äquivalent,} in Zeichen
\[F \sim F_1.\]

Nach dem eben Auseinandergesetzten ist dann auch $F_1 \sim F$, da durch die reziproke Transformation $F_1$ in $F$ übergeht. Die Äquivalenzbeziehung ist daher symmetrisch in $F$ und $F_1$. Ferner ist stets $F \sim F$.

\emph{Hilfssatz} $a$): Wenn für drei quadratische Formen $F$, $F_1$, $F_2$ gilt
\[F_1 \sim F \quad \text{und} \quad F_1 \sim F_2,\]
so ist auch
\[F \sim F_2.\]

In der Tat, gibt es zwei unimodulare Transformationen mit den ganzzahligen Koeffizienten $a$, $b$, $c$, $\partial$ resp. $a_1$, $b_1$, $c_1$, $\partial_1$, wofür
\[\begin{aligned} F(ax + by, \quad cx + \partial y) &= F_1(x, y) \text{ und} \\ F_1(a_1x + b_1y, \quad c_1x + \partial_1y) &= F_2(x, y), \end{aligned}\]
so setze man in der ersten Gleichung
\[x = a_1x_1 + b_1y_1, \quad y = c_1x_1 + \partial_1y_1\]
\Pg{212}und lasse hernach bei den Variabeln $x_1$, $y_1$, auf deren Bezeichnung es ja nicht ankommt, den Index 1 weg. Durch Kombination mit der zweiten Gleichung folgt dann
\[F((aa_1 + bc_1)x + (ab_1 + b\partial_1)y, (ca_1 + \partial c_1)x + (cb_1 + \partial\partial_1)y) = F_2(x, y).\]
Die Argumente von $F$ entstehen aus $x$, $y$ durch eine ganzzahlige homogene lineare Transformation, und die Determinante ihrer Koeffizienten ist
\[\begin{vmatrix} aa_1 + bc_1, & ab_1 + b\partial_1 \\ ca_1 + \partial c_1, & cb_1 + \partial\partial_1 \end{vmatrix} = (a\partial - bc)(a_1\partial_1 - b_1c_1) = 1.\]
D. h. $F \sim F_2$. Die Äquivalenzbeziehung ist also transitiv.

Unter einer \emph{Klasse äquivalenter Formen} verstehen wir die Gesamtheit aller Formen, welche mit einer gegebenen Form, etwa $F$, äquivalent sind, und nennen $F$ einen Repräsentanten der Klasse. Alle Formen einer Klasse haben nach \FR{0-159}{(159)} dieselbe Diskriminante.

Wir beschränken uns weiterhin auf \emph{reelle Formen}, d. h. solche mit reellen Koeffizienten. Ist $F$ eine reelle Form, so gilt das gleiche für alle mit $F$ äquivalenten Formen.

\AtKey{\Here-th-t-153}\emph{Satz 153. Ist $D$ die Diskriminante von $F$ und $D > 0$, so vermag $F(x, y)$ für geeignete reelle $x$, $y$ sowohl positive wie auch negative Werte anzunehmen. Ist $D < 0$, so ist entweder für alle reellen $x$, $y$ der Wert von $F \geq 0$ oder für alle reellen $x$, $y$ $F(x, y) \leq 0$, und $F(x, y) = 0$ ist nur für $x = y = 0$ möglich.}

Zum Beweise betrachten wir die Zerlegung
\[A \cdot F(x, y) = \left(Ax + \frac{B}{2} y\right)^2 - \frac{D}{4} y^2.\]
Ist nun $D = B^2 - 4AC < 0$, so muß $A \neq 0$ sein, und aus der Gl. folgt
\[AF(x, y) \geq 0,\]
wobei das Gleichheitszeichen nur gilt, wenn $y = 0$ und $Ax + \frac{B}{2} y = 0$, d. h. $x = y = 0$. Mithin hat $F(x, y)$ stets das Vorzeichen von $A$, wenn $x^2 + y^2 \neq 0$.

Ist dagegen $D > 0$, so sei zunächst $A \neq 0$. Dann ist
\[\begin{gathered} A \cdot F(1, 0) = A^2 > 0 \\ A \cdot F(B, -2A) = -DA^2 < 0, \end{gathered}\]
also ist $F$ beider Vorzeichen fähig, und kann offenbar auch für reelle $x$, $y$ Null sein, ohne daß beide $x$, $y$ verschwinden.

\Pg{213}Ist $D > 0$ und $A = 0$, so zeigt die Gleichung
\[F(xy)\Sic{70} = y(Bx + Cy)\]
die Richtigkeit der Behauptung.

Die Form $F$ heißt \textbf{indefinit,} wenn $D > 0$; dagegen \textbf{definit,} wenn $D < 0$ und in letzterem Falle \textbf{positiv definit} bzw. \textbf{negativ definit,} je nachdem ob $F(x, y) \leq 0$ oder $F(x, y) \geq 0$\Sic{71} ist.

Von nun ab betrachten wir ausschließlich ganzzahlige Formen, d. h. solche mit ganzen rationalen Koeffizienten. Ihre Diskriminante $D$ ist offenbar $\equiv 0$ oder $1 \pmod{4}$.

Es sei jetzt $d$ die Diskriminante des quadratischen Körpers $k(\sqrt{d})$. Wir wollen eine Methode entwickeln, \emph{wie man jeder Idealklasse von $k(\sqrt{d})$ (im engeren Sinne) eine Klasse äquivalenter Formen mit der Diskriminante $d$ zuordnen kann.}

Es sei zu diesem Zweck $\mathfrak{a}$ ein beliebiges ganzes Ideal einer gegebenen Klasse aus $k(\sqrt{d})$. Wir verstehen unter
\FA{0-161}\[\begin{gathered} \alpha_1, \alpha_2 \text{ eine Basis von } \mathfrak{a}, \text{ für welche} \\ \alpha_1 \alpha_2' - \alpha_2 \alpha_1' = N(\mathfrak{a}) \sqrt{d} \quad \text{positiv oder positiv imaginär ist.} \end{gathered} \tag{161}\]

Wir ordnen dem Ideal $\mathfrak{a}$ die Form zu:
\[F(x, y) = \frac{(\alpha_1 x + \alpha_2 y)(\alpha_1' x + \alpha_2' y)}{|N(\mathfrak{a})|}.\]

Die Form hat offenbar ganze rationale Koeffizienten, da der Koeffiziententeiler des Zählers nach Satz \Go{\Here-th-t-87}{87} gleich dem Produkt $\mathfrak{a} \cdot \mathfrak{a}' = N(\mathfrak{a})$ ist. Und die Diskriminante ist nach Gl. \FR{0-157}{(157)}
\[D = \frac{(\alpha_1 \alpha_2' - \alpha_2 \alpha_1')^2}{N(\mathfrak{a})^2} = d.\]

Wenn eine Form $F(x, y)$ in dieser Weise aus dem Ideal $\mathfrak{a}$ hergeleitet wird, so sagen wir: \textbf{$\mathbf{F}$ gehört zu $\mathbf{\mathfrak{a}}$} und schreiben $F(x, y) \to \mathfrak{a}$.

Bei $d < 0$ erhält man offenbar so nur positiv definite Formen, denn der erste Koeffizient ist
\[A = \frac{\alpha_1 \alpha_1'}{|N(\mathfrak{a})|} = \frac{|N(\alpha_1)|}{|N(\mathfrak{a})|} > 0.\]

\emph{Hilfssatz} \emph{b}): Zu jeder indefiniten ($d > 0$) oder positiv definiten ($d < 0$) ganzzahligen Form $F$ mit der Diskriminante $d$ gibt es ein Ideal $\mathfrak{a}$, so daß $F \to \mathfrak{a}$.

Die Form $F(x, y) = Ax^2 + Bxy + Cy^2$, wo $B^2 - 4AC = d$, ist zunächst ein primitives Polynom, da, wenn $p$ in $A$, $B$, $C$ aufgeht, \Pg{214}auch noch $\frac{d}{p^2}$ eine Diskriminante sein muß, was für Körperdiskriminanten nur mit $p = \pm 1$ zutrifft. Wir betrachten jetzt das Ideal
\[\mathfrak{m} = \left(A, \frac{B - \sqrt{d}}{2}\right)\]
wo $\sqrt{d}$ den positiven bzw. positiv imaginären Wert bedeutet. Nach Satz \Go{\Here-th-t-87}{87} ist $N(\mathfrak{m}) = \mathfrak{m} \cdot \mathfrak{m}'$ der Inhalt der Form
\[\begin{gathered} \left(Ax + \frac{B - \sqrt{d}}{2} y\right)\left(Ax + \frac{B + \sqrt{d}}{2} y\right) = A \cdot F(x, y), \\ N(\mathfrak{m}) = |A|. \end{gathered}\]
Folglich sind die beiden Zahlen $A$ und $\frac{B - \sqrt{d}}{2}$ aus $\mathfrak{m}$ eine Basis von $\mathfrak{m}$, da ihr Determinantenquadrat den Wert $N^2(\mathfrak{m})d$ hat. Ebenso ist daher auch
\[\alpha_1 = \lambda A, \; \alpha_2 = \lambda \frac{B - \sqrt{d}}{2} \text{ eine Basis von } \lambda \mathfrak{m}\]
wenn $\lambda$ eine Zahl aus $k(\lambda \neq 0)$. Wegen
\[\alpha_1 \alpha_2' - \alpha_2 \alpha_1' = \lambda \lambda' A \sqrt{d}\]
hat diese Basis auch noch die Eigenschaft \FR{0-161}{(161)}, wenn
\[\lambda \lambda' A > 0.\]
Wir wählen daher

1. wenn $d < 0 : \lambda = 1$ (da nach Voraussetzung hier $A > 0$ ist);

2. wenn $d > 0$ und $A > 0$ wieder $\lambda = 1$,

3. wenn $d > 0$ und $A < 0$ aber $\lambda = \sqrt{d}$.
In jedem Falle ist dann
\[\lambda \lambda' A = |N(\lambda \mathfrak{m})|\]
und mithin ist $F \to \lambda \mathfrak{m}$.

\AtKey{\Here-th-t-154}\emph{Satz 154. Äquivalente Formen gehören zu (im engeren Sinne) äquivalenten Idealen und umgekehrt.}

Aus der Basis $\alpha_1$, $\alpha_2$ von $\mathfrak{a}$ resp. der Basis $\beta_1$, $\beta_2$ von $\mathfrak{b}$ entstehe
\FA{0-162}\[\begin{aligned} F(x, y) &= \frac{(\alpha_1 x + \alpha_2 y)(\alpha_1' x + \alpha_2' y)}{|N(\mathfrak{a})|} \\ G(x, y) &= \frac{(\beta_1 x + \beta_2 y)(\beta_1' x + \beta_2' y)}{|N(\mathfrak{b})|}. \end{aligned} \tag{162}\]
Die beiden Basen haben also die Eigenschaft \FR{0-161}{(161)}.

\Pg{215}Wenn nun $F \sim G$, so gibt es ganze rationale $a$, $b$, $c$, $\partial$, mit $a\partial - bc = 1$, so daß
\FA{0-163}\[\begin{gathered} F(ax + by, cx + \partial y) = G(x, y), \\ \frac{(a\alpha_1 + c\alpha_2)x\Sic{72} + (b\alpha_1 + \partial\alpha_2)y) \cdot ((a\alpha_1' + c\alpha_2')x + (b\alpha_1' + \partial\alpha_2')y)}{|N(\mathfrak{a})|} \\ = \frac{(\beta_1 x + \beta_2 y)(\beta_1' x + \beta_2' y)}{|N(\mathfrak{b})|}. \end{gathered} \tag{163}\]
Da die Quotienten $-\frac{\beta_2}{\beta_1}$ und $-\frac{\beta_2'}{\beta_1'}$ eindeutig (bis auf die Reihenfolge) als die Nullstellen von $G(x, 1)$ definiert sind, so ist
\[\frac{a\alpha_1 + c\alpha_2}{b\alpha_1 + \partial\alpha_2} = \frac{\beta_1}{\beta_2} \text{ oder } \frac{\beta_1'}{\beta_2'}.\]
Es gibt also ein $\lambda$, derart, daß
\[\begin{aligned} a\alpha_1 + c\alpha_2 &= \lambda\beta_1 \\ b\alpha_1 + \partial\alpha_2 &= \lambda\beta_2 \end{aligned} \quad \text{oder} \quad \begin{aligned}{}&= \lambda\beta_1' \\ &= \lambda\beta_2'. \end{aligned}\]
In beiden Fällen ist nach \FR{0-163}{(163)}
\[\lambda\lambda' = \frac{|N(\mathfrak{a})|}{|N(\mathfrak{b})|} > 0.\]
Folglich kann nur der erste der genannten Fälle vorliegen, da im zweiten
\[(a\partial - bc)(\alpha_1\alpha_2' - \alpha_2\alpha_1') = -\lambda\lambda'(\beta_1\beta_2' - \beta_2\beta_1')\]
wäre gegen die Voraussetzung \FR{0-161}{(161)}.

Wegen $a\partial - bc = 1$ ist nun auch $\lambda\beta_1$, $\lambda\beta_2$ eine Basis von $\mathfrak{a}$, also
\[\begin{gathered} \mathfrak{a} = \lambda(\beta_1, \beta_2) = \lambda \cdot \mathfrak{b} \\ \mathfrak{a} \approx \mathfrak{b}. \end{gathered}\]

Es sei umgekehrt $\mathfrak{a} \approx \mathfrak{b}$ und $\lambda$ eine solche Zahl mit positiver Norm, daß $\mathfrak{a} = \lambda\mathfrak{b}$. Dann muß $\lambda\beta_1$, $\lambda\beta_2$ eine Basis von $\mathfrak{a}$ sein und geht daher aus $\alpha_1$, $\alpha_2$ durch eine ganzzahlige Transformation mit der Determinante $\pm 1$ hervor, es gibt also ganze rationale $a, b, c, \partial$, so daß
\[a\alpha_1 + c\alpha_2 = \lambda\beta_1, \quad b\alpha_1 + \partial\alpha_2 = \lambda\beta_2.\]
Aus der Eigenschaft \FR{0-161}{(161)} der beiden Paare und $N(\lambda) > 0$ folgt $a\partial - bc = +1$ und
\[\lambda\lambda' = \frac{|N(\mathfrak{a})|}{|N(\mathfrak{b})|}\]
und daraus die Gl. \FR{0-163}{(163)}, d. h. $F \sim G$.

\Pg{216}Vermöge der in Satz \Go{\Here-th-t-154}{154} ausgesprochenen Tatsache sind also die $h_0$ Idealklassen von $k(\sqrt{d})$ umkehrbar eindeutig den \Example{20}Formenklassen der Diskriminante $d$ (bei $d < 0$ nur den positiv definiten Formen) zugeordnet. \emph{Die Anzahl der nicht äquivalenten ganzzahligen Formen der Diskriminante $d$ ist daher endlich, und zwar gleich $h_0$ oder, bei $d < 0$, gleich $2h_0$,} wenn wir positiv und negativ definite Formenklassen mitrechnen. Z. B. ist also jede positive Form mit der Diskriminante $-4$ äquivalent mit $x^2 + y^2$, da $k(\sqrt{-4})$ die Klassenzahl 1 hat.

Ein großer Teil der Idealtheorie läßt sich dann in die Sprache der Formentheorie übersetzen, und umgekehrt. Letzteres ist von besonderem Interesse für die klassische Theorie der \Example{84}reduzierten Formen, vermöge der es möglich ist, durch Ungleichungen ein vollständiges System nicht äquivalenter Formen aufzustellen und damit ein weit bequemeres Verfahren zur Aufstellung aller Idealklassen anzugeben als in \Go{\Here-45}{§ 44}.\footnote{Diese Reduktionstheorie tritt ebenfalls auf in der Theorie der elliptischen Modulfunktionen, welche überhaupt zu den quadratischen Zahlkörpern eine enge Beziehung haben. Vgl. z. B. \emph{Klein-Fricke}, Vorl. üb. d. Theorie d. ellipt. Modulfunktionen, Leipzig 1890/92. Bd. I, S. 243--269, Bd. II, S. 161--203, sowie \emph{H. Weber,} Elliptische Funktionen und algebraische Zahlen (= Lehrbuch d. Algebra. Bd. III) 2. Aufl., Braunschweig 1908.}

Die Theorie der Einheiten (mit der Norm $+1$) findet sich in der Formentheorie in folgender Gestalt wieder: Man soll alle unimodularen ganzzahligen Transformationen aufstellen, welche eine gegebene Form in sich selbst überführen. In der Tat ist ja für jede Einheit $\varepsilon$ mit $N(\varepsilon) = +1$, mit $\alpha_1$, $\alpha_2$ stets auch $\varepsilon\alpha_1$, $\varepsilon\alpha_2$ eine Basis von $\mathfrak{a}$, und daher besteht eine Beziehung
\[\varepsilon\alpha_1 = a\alpha_1 + c\alpha_2, \quad \varepsilon\alpha_2 = b\alpha_1 + \partial\alpha_2,\]
wo $a$, $b$, $c$, $\partial$ ganze rationale Zahlen mit der Determinante $\pm 1$ sind. Hat $F$ dann wieder die Bedeutung \FR{0-162}{(162)}, so ist offenbar
\[F(ax + by, cx + \partial y) = F(x, y).\]

Weiterhin beschäftigt sich die Formentheorie mit der Frage, welche Zahlen durch $F(x, y)$ dargestellt werden können, wenn $x$, $y$ alle ganzen rationalen Zahlenpaare durchlaufen. Das kommt offenbar auf die Frage hinaus, welche Zahlen als Normen ganzer Ideale einer gegebenen Idealklasse auftreten.

\Pg{217}Die schwierige Kompositionstheorie der Formenklassen läßt sich in der Sprache der Idealtheorie sehr einfach ausdrücken, indem die Komposition der Formen unmittelbar durch die der Idealklassen definiert wird.

Die Untersuchung solcher Formen, deren Diskriminante $Q^2 d$ ist, wo $Q$ eine ganze rationale Zahl bedeutet, wird zurückgeführt auf den Zahlring in $k(\sqrt{d})$ mit dem Führer $Q$ (\Go{\Here-37}{§ 36}). Von den Zahlen, welche in einem Ideal vorkommen, werden dann nur die in Betracht gezogen, welche diesem Ringe angehören. So entsteht der Begriff des Ringideals und der Ringidealklasse, welche alsdann einer Formenklasse der Diskriminante $Q^2 d$ zugeordnet wird.

\KOpening{C8}{1}{\Pg{218}Kapitel VIII.}{Das quadratische Reziprozitätsgesetz in beliebigen Zahlkörpern.}{Kapitel VIII. Das quadratische Reziprozitätsgesetz in beliebigen Zahlkörpern}

\setcounter{footnote}{0}\PaperStart{55}{§ 54. Quadratische Restcharaktere und Gaußsche Summen in beliebigen Zahlkörpern}
\SecTitle{§~54.}{Quadratische Restcharaktere und Gaußsche Summen in beliebigen Zahlkörpern.}

Die Gaußschen Summen sind uns bei der Bestimmung der Klassenzahl quadratischer Körper zuerst entgegengetreten. Ausdrücke dieser Art stellen sich bei vielen andern Problemen ein, und Gauß war der erste, der die große Bedeutung erkannte, welche ihnen in der Arithmetik zukommt. Er ist auf den Zusammenhang zwischen diesen Summen und dem quadratischen Reziprozitätsgesetz aufmerksam geworden und hat gezeigt, wie sich aus der Bestimmung des Wertes dieser Summen ein Beweis für das Reziprozitätsgesetz ergibt. Wir kennen heute eine ganze Reihe von Methoden zur Auswertung dieser Summen. Unter ihnen ist eine transzendente Methode, die von \emph{Cauchy} herrührt, von besonderem Interesse, da sie verallgemeinerungsfähig ist.

Von dem Verfasser ist 1919 der Begriff der Gaußschen Summe für einen beliebigen algebraischen Zahlkörper aufgestellt worden.\footnote{Verallgemeinerungen in anderer Richtung sind die sog. Lagrangeschen Wurzelzahlen in der Theorie der Kreisteilung} Die Cauchysche Methode zur Wertbestimmung läßt sich dann übertragen, und so ergibt sich ein transzendenter Beweis des quadratischen Reziprozitätsgesetzes in jedem algebraischen Körper. Dieser soll im folgenden dargestellt werden.

Wir legen der Untersuchung einen algebraischen Zahlkörper $k$ zugrunde, welcher den Grad $n$ habe. Zuerst werden wir die Begriffe und Sätze aus \Go{\Here-17}{§ 16} über quadratische Restcharaktere auf den Körper $k$ übertragen. Dabei können wir uns sehr kurz fassen, da wir die \Pg{219}zugrundeliegenden allgemeinen gruppentheoretischen Begriffe zur Genüge kennen gelernt haben.

Eine ganze Zahl oder ein ganzes Ideal in $k$ heißen \textbf{ungerade}, wenn sie zu 2 teilerfremd sind.

\emph{Definition:} Es sei $\mathfrak{p}$ ein ungerades Primideal in $k$, $\alpha$ eine beliebige ganze, durch $\mathfrak{p}$ nicht teilbare Zahl in $k$. Wir nennen $\alpha$ einen \textbf{quadratischen Rest mod. $\mathfrak{p}$} und setzen
\[\left(\frac{\alpha}{\mathfrak{p}}\right) = +1,\]
wenn es eine ganze Zahl $\xi$ in $k$ gibt, so daß $\alpha \equiv \xi^2 \pmod{\mathfrak{p}}$. Im andern Falle heiße $\alpha$ ein \textbf{quadratischer Nichtrest mod. $\mathfrak{p}$}, und es werde
\[\left(\frac{\alpha}{\mathfrak{p}}\right) = -1\]
gesetzt. Endlich setzen wir
\[\left(\frac{\alpha}{\mathfrak{p}}\right) = 0, \text{ wenn } \alpha \equiv 0 \pmod{\mathfrak{p}}.\]

Auf Grund von Satz \Go{\Here-th-t-84}{84} ergibt sich wie in \Go{\Here-17}{§ 16}, daß für jedes ganze $\alpha$ das Symbol $\left(\frac{\alpha}{\mathfrak{p}}\right)$ diejenige der drei Zahlen $0, 1, -1$ bedeutet, wofür gilt
\FA{0-164}\[\alpha^{\frac{N(\mathfrak{p})-1}{2}} \equiv \left(\frac{\alpha}{\mathfrak{p}}\right) \pmod{\mathfrak{p}}. \tag{164}\]
Wenn wir Restsymbole in verschiedenen Zahlkörpern zu behandeln haben, werden sie durch die als Index angefügte Bezeichnung des Körpers voneinander unterschieden.

Es gilt wieder für ganze $\alpha, \beta$
\[\begin{aligned}{}&\left(\frac{\alpha}{\mathfrak{p}}\right) = \left(\frac{\beta}{\mathfrak{p}}\right), \text{ wenn } \alpha \equiv \beta \pmod{\mathfrak{p}} \\ &\left(\frac{\alpha \cdot \beta}{\mathfrak{p}}\right) = \left(\frac{\alpha}{\mathfrak{p}}\right) \left(\frac{\beta}{\mathfrak{p}}\right). \end{aligned}\]
Sei jetzt $\mathfrak{n}$ \emph{ein ganzes ungerades Ideal}, in seine Primidealfaktoren zerlegt
\[\mathfrak{n} = \mathfrak{p}_1 \cdot \mathfrak{p}_2 \ldots \mathfrak{p}_r.\]
Wir definieren dann für beliebiges ganzes $\alpha$ (in $k$)
\FA{0-165}\[\left(\frac{\alpha}{\mathfrak{n}}\right) = \left(\frac{\alpha}{\mathfrak{p}_1}\right) \cdot \left(\frac{\alpha}{\mathfrak{p}_2}\right) \cdots \left(\frac{\alpha}{\mathfrak{p}_r}\right). \tag{165}\]
Dieses Symbol ist also Null, wenn $\alpha$ zu $\mathfrak{n}$ nicht teilerfremd ist, sonst $\pm 1$. Wieder gelten die Rechenregeln für ganze $\alpha, \beta$ \Pg{220}
\[\begin{aligned}{}&\left(\frac{\alpha}{\mathfrak{n}}\right) = \left(\frac{\beta}{\mathfrak{n}}\right), \text{ wenn } \alpha \equiv \beta \pmod{\mathfrak{n}} \\ &\left(\frac{\alpha \beta}{\mathfrak{n}}\right) = \left(\frac{\alpha}{\mathfrak{n}}\right) \cdot \left(\frac{\beta}{\mathfrak{n}}\right). \end{aligned}\]
Wenn $k$ der rationale Zahlkörper ist, decken sich die beiden Definitionen \FR{0-164}{(164)} und \FR{0-165}{(165)} mit den früheren in \Go{\Here-17}{§ 16}.

Wir ordnen jetzt jeder von Null verschiedenen, ganzen oder gebrochenen Zahl $\omega$ von $k$ eine Summe in folgender Art zu:

Es bedeute $\mathfrak{d}$ die Differente von $k$, und $\mathfrak{d}\omega$ sei als Quotient zweier ganzer teilerfremder Ideale $\mathfrak{b}$ und $\mathfrak{a}$ dargestellt:
\[\omega = \frac{\mathfrak{b}}{\mathfrak{a}\mathfrak{d}}; \; (\mathfrak{a}, \mathfrak{b}) = 1.\]
Die Spur $S(\nu\omega)$ für jedes ganze durch $\mathfrak{a}$ teilbare $\nu$ ist nach Satz \Go{\Here-th-t-101}{101} eine ganze rationale Zahl. Mithin hängt für ganzes $\nu$ die Zahl
\[e^{2\pi i S(\nu\omega)}\]
nur von der Restklasse ab, welcher $\nu$ mod. $\mathfrak{a}$ angehört. Bilden wir jetzt die Summe
\FA{0-166}\[C(\omega) = \sum\limits_{\mu \text{ mod. } \mathfrak{a}} e^{2\pi i S(\mu^2 \omega)}, \tag{166}\]
wo $\mu$ irgendein volles Restsystem mod. $\mathfrak{a}$ durchläuft, so erhalten wir eine nur von $\omega$ abhängige, von der speziellen Wahl des Restsystems aber unabhängige Zahl. Eine solche Summe nennen wir eine \textbf{Gaußsche Summe in $k$}, die zu dem Nenner $\mathfrak{a}$ gehört. Wir verabreden dabei, daß ein Zusatz am Zeichen $\sum$ wie „$\mu$ mod. $\mathfrak{a}$“ bedeuten soll, daß der Summationsbuchstabe $\mu$ ein volles Restsystem mod. $\mathfrak{a}$ zu durchlaufen hat, mit evtl. noch weiter anzuführenden Nebenbedingungen.

Im rationalen Zahlkörper sind diese $C(\omega)$ formal von den in \Go{\Here-53}{§ 52} definierten Gaußschen Summen verschieden, jene lassen sich aber, wie wir gleich sehen werden, auf die $C(\omega)$ zurückführen. --- Ist der Nenner $\mathfrak{a} = 1$, so ist offenbar $C(\omega) = 1$.

Wir schreiben, wenn die Formeln dadurch übersichtlicher werden,
\[e^x = \exp x.\]

\emph{Hilfssatz} a): Es habe $\mathfrak{d}\omega$ den Nenner $\mathfrak{a}$. Dann ist, wenn $\mathfrak{a} \neq 1$,
\[\sum\limits_{\mu \text{ mod. } \mathfrak{a}} e^{2\pi i S(\mu\omega)} = 0.\]

Denn mit $\mu$ durchläuft auch $\mu + \alpha$ ein volles Restsystem mod. $\mathfrak{a}$, wenn $\alpha$ ganz ist. Bezeichnen wir den Wert der obigen Summe mit $A$, so ist daher \Pg{221}
\FA{0-167}\[A = A \cdot e^{2\pi i S(\alpha\omega)}. \tag{167}\]
Hierin kann der Exponentialfaktor nicht für jedes ganze $\alpha$ gleich 1 sein, da alsdann stets $S(\alpha\omega)$ eine ganze rationale Zahl wäre; also müßte nach Satz \Go{\Here-th-t-101}{101} $\mathfrak{d}\omega$ ganz sein, entgegen der Voraussetzung. Aus \FR{0-167}{(167)} folgt daher $A = 0$.

Sind $\varkappa_1$, $\varkappa_2$, $\alpha$ ganze, zum Nenner $\mathfrak{a}$ von $\mathfrak{d}\omega$ teilerfremde Zahlen, so ist
\FA{0-168}\[C(\varkappa_1\omega) = C(\varkappa_2\omega), \text{ wenn } \varkappa_1 \equiv \varkappa_2\alpha^2 \pmod{\mathfrak{a}}. \tag{168}\]
Denn $\mu\alpha$ durchläuft gleichzeitig mit $\mu$ ein volles Restsystem mod. $\mathfrak{a}$, also $C(\varkappa_2\omega) = C(\varkappa_2\alpha^2\omega)$. Für ganzes $\mu$ ist dann aber
\[S(\mu^2\varkappa_1\omega) - S(\mu^2\varkappa_2\alpha^2\omega) = S(\mu^2(\varkappa_1 - \varkappa_2\alpha^2)\omega)\]
wegen der Voraussetzung eine ganze rationale Zahl, also
\[C(\varkappa_2\alpha^2\omega) = C(\varkappa_1\omega).\]

Wir zeigen weiter, daß die Gaußschen Summen zum Nenner $\mathfrak{a}$ auf die zum Nenner $\mathfrak{a}_1$ und $\mathfrak{a}_2$ zurückgeführt werden können, wenn $\mathfrak{a} = \mathfrak{a}_1 \cdot \mathfrak{a}_2$ und die ganzen Ideale $\mathfrak{a}_1$ und $\mathfrak{a}_2$ teilerfremd sind.

Hierzu seien $\mathfrak{c}_1$, $\mathfrak{c}_2$ solche ganzen Hilfsideale, daß
\[\mathfrak{a}_1\mathfrak{c}_1 = \alpha_1, \; \mathfrak{a}_2\mathfrak{c}_2 = \alpha_2\]
ganze Zahlen sind und $(\mathfrak{a}, \mathfrak{c}_1\mathfrak{c}_2) = 1$. Wir setzen in \FR{0-166}{(166)}
\[\omega = \frac{\beta}{\alpha_1\alpha_2}, \text{ wo } \beta = \frac{\mathfrak{b}\mathfrak{c}_1\mathfrak{c}_2}{\mathfrak{d}}.\]
Ein volles Restsystem mod. $\mathfrak{a}$ erhalten wir in der Form
\[\mu = \varrho_1\alpha_2 + \varrho_2\alpha_1,\]
wo $\varrho_1$, $\varrho_2$ je ein volles Restsystem mod. $\mathfrak{a}_1$ bzw. mod. $\mathfrak{a}_2$ durchlaufen. Es ist dann
\[e^{2\pi i S(\mu^2\omega)} = e^{2\pi i S\left(\frac{\varrho_1^2\alpha_2\beta}{\alpha_1}\right) + 2\pi i S\left(\frac{\varrho_2^2\alpha_1\beta}{\alpha_2}\right)}.\]
Daher
\FA{0-169}\[C(\omega) = C\left(\frac{\beta}{\alpha_1\alpha_2}\right) = C\left(\frac{\alpha_2\beta}{\alpha_1}\right) \cdot C\left(\frac{\alpha_1\beta}{\alpha_2}\right). \tag{169}\]
Vermöge dieser Gleichung \FR{0-169}{(169)} ist die Berechnung von $C(\omega)$ auf die einer Gaußschen Summe zurückführbar, deren Nenner Potenz eines Primideals ist.

Bei ungeraden Nennern läßt sich die Reduktion noch weiter treiben, nämlich bis zu Primidealnennern.

Es sei nämlich der Nenner $\mathfrak{a} = \mathfrak{p}^a$ Potenz eines ungeraden Primideals $\mathfrak{p}$ und $a \geq 2$. Bedeutet wieder $\mathfrak{c}$ ein solches ganzes, durch $\mathfrak{p}$ nicht teilbares Hilfsideal, daß $\mathfrak{a}\mathfrak{c} = \alpha$\Sic{73} eine Zahl ist, also \Pg{222}
\[\omega = \frac{\beta}{\alpha^a}, \text{ wo } \beta = \frac{\mathfrak{b}\mathfrak{c}^a}{\mathfrak{d}},\]
so gilt die Rekursionsformel
\FA{0-170}\[C\left(\frac{\beta}{\alpha^a}\right) = N(\mathfrak{p})\, C\left(\frac{\beta}{\alpha^{a-2}}\right). \tag{170}\]
Die Summe rechts gehört offenbar zum Nenner $\mathfrak{p}^{a-2}$.

Zum Beweise setzen wir ein volles Restsystem mod. $\mathfrak{p}^a$ in der Form voraus
\[\mu + \varrho\alpha^{a-1},\]
wo
\[\mu \text{ mod. } \mathfrak{p}^{a-1}, \; \varrho \text{ mod. } \mathfrak{p}\]
je ein volles Restsystem durchlaufen. Dann ist
\[\begin{aligned} C\left(\frac{\beta}{\alpha^a}\right) &= \sum\limits_{\mu \text{ mod. } \mathfrak{p}^{a-1}} \sum\limits_{\varrho \text{ mod } \mathfrak{p}} \exp\left\{2\pi i S\left(\frac{(\mu + \varrho\alpha^{a-1})^2\beta}{\alpha^a}\right)\right\} \\ &= \sum\limits_{\mu \text{ mod. } \mathfrak{p}^{a-1}} \exp\left\{2\pi i S\left(\frac{\mu^2\beta}{\alpha^a}\right)\right\} \sum\limits_{\varrho \text{ mod. } \mathfrak{p}} \exp\left\{2\pi i S\left(\frac{2\mu\varrho}{\alpha}\beta\right)\right\}. \end{aligned}\]
Nach Hilfssatz a) ist die Summe über $\varrho$ gleich Null, wenn $2\mu$, d. h. also, weil $\mathfrak{p}$ ungerade, wenn $\mu$ durch $\mathfrak{p}$ nicht teilbar ist. Im andern Falle ist sie gleich $N(\mathfrak{p})$, da jedes ihrer Glieder gleich 1 ist. Mithin
\[C\left(\frac{\beta}{\alpha^a}\right) = N(\mathfrak{p}) \sum\limits_{\substack{\mu \text{ mod. } \mathfrak{p}^{a-1} \\ \mu \equiv 0 \text{ (mod } \mathfrak{p})}} \exp\left\{2\pi i S\left(\frac{\mu^2\beta}{\alpha^a}\right)\right\}\]
$\mu$ hat also alle Zahlen $\nu\alpha$ zu durchlaufen, wo $\nu$ ein volles Restsystem mod. $\mathfrak{p}^{a-2}$ durchläuft, d. h. es folgt die behauptete Gl. \FR{0-170}{(170)}.

Durch wiederholte Anwendung dieser Formel kommen wir bei geradem $a$ auf die Summe $C(\beta)$, welche zum Nenner 1 gehört, also gleich 1 ist. Daher ergibt sich

\emph{Hilfssatz} b): Ist der Nenner von $\frac{\mathfrak{d}\beta}{\alpha^a}$ gleich $\mathfrak{p}^a$, wo $\mathfrak{p}$ ein ungerades in $\alpha$ genau zur ersten Potenz aufgehendes Primideal ist, so ist
\[\begin{aligned} C\left(\frac{\beta}{\alpha^a}\right) &= N(\mathfrak{p})^{\frac{a}{2}}, \text{ wenn } a \text{ gerade;} \\ C\left(\frac{\beta}{\alpha^a}\right) &= N(\mathfrak{p})^{\frac{a-1}{2}} C\left(\frac{\beta}{\alpha}\right), \text{ wenn } a \text{ ungerade.} \end{aligned}\]

Eine ähnliche Reduktion ist auch für Primideale $\mathfrak{p}$ möglich, welche in 2 aufgehen. Für die späteren Anwendungen haben wir davon aber keinen Gebrauch zu machen.

\AtKey{\Here-th-t-155}\Pg{223}\emph{Satz 155: Sei der Nenner $\mathfrak{a}$ von $\mathfrak{d}\omega$ ein ungerades Ideal. Für jede ganze zu $\mathfrak{a}$ teilerfremde Zahl $\varkappa$ gilt dann}
\[C(\varkappa\omega) = \left(\frac{\varkappa}{\mathfrak{a}}\right) C(\omega).\]

Der Satz ist zunächst richtig, wenn $\mathfrak{a}$ ein Primideal $\mathfrak{p}$ ist. Denn dann ist unter Anwendung von Hilfssatz a)
\[\sum\limits_{\mu \text{ mod. } \mathfrak{p}} \left(\frac{\mu}{\mathfrak{p}}\right) e^{2\pi i S(\mu\omega)} = \sum\limits_{\mu \text{ mod. } \mathfrak{p}} \left(\left(\frac{\mu}{\mathfrak{p}}\right) + 1\right) e^{2\pi i S(\mu\omega)}.\]
In dieser zweiten Summe haben außer dem Gliede, welches der Restklasse $\mu = 0$ entspricht, nur diejenigen Glieder einen von Null verschiedenen Wert, wo $\mu$ quadratischer Rest mod. $\mathfrak{p}$ ist. Und ihr Wert ist daher
\[1 + 2 \sum\limits_{\mu^2} e^{2\pi i S(\mu^2\omega)},\]
worin jetzt $\mu^2$ nur die verschiedenen quadratischen Reste, exkl. 0, durchläuft. Das ist dann gerade die Summe $C(\omega)$, da in ihr jedes Quadrat außer 0 gerade zweimal vorkommt. Also ist
\FA{0-171}\[C(\omega) = \sum\limits_{\mu \text{ mod. } \mathfrak{p}} \left(\frac{\mu}{\mathfrak{p}}\right) e^{2\pi i S(\mu\omega)}. \tag{171}\]
Ersetzt man hierin $\mu$ durch $\mu\varkappa$, was an dem Wert der Summe nichts ändert, so erhält man die behauptete Gleichung.

Nach Hilfssatz b) gilt dann die Behauptung auch, wenn der Nenner $\mathfrak{a}$ eine Primidealpotenz $\mathfrak{p}^a$ ist. Denn für gerades $a$ ist $\left(\frac{\varkappa}{\mathfrak{p}^a}\right) = \left(\frac{\varkappa}{\mathfrak{p}}\right)^a = 1$, und in der Tat hat die Gaußsche Summe für $\omega$ und $\varkappa\omega$ denselben Wert. Für ungerades $a$ tritt aber nach dem eben Bewiesenen der Faktor $\left(\frac{\varkappa}{\mathfrak{p}}\right) = \left(\frac{\varkappa}{\mathfrak{p}^a}\right)$ hinzu.

Endlich zeigt dann die Formel \FR{0-169}{(169)} sofort die Richtigkeit unseres Satzes für beliebige ungerade Nenner.

Aus \FR{0-171}{(171)} entnehmen wir, daß in der Tat die in \Go{\Here-53}{§ 52} für den rationalen Zahlkörper definierten Summen $G(1, d)$ eng mit den Gaußschen Summen $C(\omega)$ zusammenhängen und mit der Bestimmung von $C(\omega)$ auch die von $G(1, d)$ geleistet ist.

Endlich schließen wir noch aus \FR{0-169}{(169)} und Hilfssatz b):

\AtKey{\Here-th-t-156}\emph{Satz 156. Gehört die Gaußsche Summe $C(\omega)$ zum Nenner $\mathfrak{a}$ und ist $\mathfrak{a}$ das Quadrat eines ungeraden Ideals, so ist}
\[C(\omega) = \left|\sqrt{N(\mathfrak{a})}\right|.\]

\setcounter{footnote}{0}\PaperStart{56}{§ 55. Thetafunktionen und ihre Fourierentwicklung}
\SecTitle{\Pg{224}§~55.}{Thetafunktionen und ihre Fourierentwicklung.}

Das analytische Hilfsmittel, welches uns zur Bestimmung der Gaußschen Summen führen wird, ist die Thetafunktion von $n$ Veränderlichen. Die beiden Begriffe hängen auf folgende Art zusammen:

Nehmen wir als einfachsten Fall den Grundkörper $k = k(1)$. Dann untersuchen wir die durch folgende Reihe definierte Funktion von $\tau$:
\[\vartheta(\tau) = \sum\limits_{m = -\infty}^{+\infty} e^{-\pi\tau m^2}.\]
Diese Reihe (eine sog. einfache Thetareihe) konvergiert, solange der reelle Teil von $\tau$ positiv ist. Die imaginäre Achse erweist sich als singuläre Linie der analytischen Funktion $\vartheta(\tau)$. Und nun untersuchen wir das Verhalten von $\vartheta(\tau)$ bei Annäherung an einen singulären Punkt $\tau = 2i \cdot r$, wo $r$ eine rationale Zahl. Es zeigt sich, daß $\vartheta(\tau)$ unendlich wird und daß
\[\lim\limits_{\tau = 0} \sqrt{\tau}\, \vartheta(\tau + 2ir)\]
existiert. Dieser Grenzwert ist, von unwesentlichen Zahlfaktoren abgesehen, die im \Go{\Here-55}{vorigen Paragraphen} definierte Gaußsche Summe $C(-r)$. Das Verhalten von $\vartheta(\tau)$ läßt sich aber noch auf eine zweite Art bestimmen; es existiert nämlich eine „\Example{106}Transformationsformel“ für $\vartheta(\tau)$:
\[\vartheta\left(\frac{1}{\tau}\right) = \sqrt{\tau}\, \vartheta(\tau).\]
Hierdurch wird das Verhalten von $\vartheta(\tau)$ im Punkte $\tau = 2ir$ in Verbindung gebracht mit dem Verhalten von $\vartheta(\tau')$ im Punkte
\[\tau' = \frac{1}{2ir} = -\frac{2i}{4r}.\]
Letzteres hängt, wie oben gesagt, mit der Gaußschen Summe $C\left(\frac{1}{4r}\right)$ zusammen, und durch Vergleich der beiden Resultate ergibt sich eine Beziehung zwischen $C(r)$ und $C\left(-\frac{1}{4r}\right)$, aus der sich $C(r)$ bestimmen läßt und aus der mit Hilfe der Formeln des \Go{\Here-55}{vorigen Paragraphen} das Reziprozitätsgesetz folgt.

Ist der Körper $k$ vom Grade $n$, und nebst sämtlichen konjugierten Körpern $k^{(p)}$ reell, so tritt an Stelle der einfachen Thetareihe die $n$-fache Reihe
\[\sum\limits_{\mu} e^{-\pi(t_1\mu^{(1)2} + t_2\mu^{(2)2} + \cdots + t_n\mu^{(n)2})},\]
\Pg{225}worin die $t_1, \ldots t_n$ Variable mit positiv reellem Teil sind und die Summation über alle ganzen Körperzahlen $\mu$ von $k$ zu erstrecken ist. In dieser Reihe setzt man $t_p = w + 2i\omega^{(p)}$, wo $\omega$ eine Zahl aus $k$, und läßt die positive Größe $w$ gegen Null konvergieren.

Ist endlich $k$ ein allgemeiner algebraischer Zahlkörper, unter dessen konjugierten $k^{(1)}, \ldots k^{(r_1)}$ reell, die übrigen nicht reell sind, so haben wir wieder eine $n$-fache Reihe zu untersuchen. Wir kommen dann aber nicht mit ein- und derselben Funktion von $t_1, \ldots t_n$ zur Ermittelung aller Summen $C(\omega)$ aus, sondern wir brauchen die von $\omega$ abhängigen Funktionen
\[\sum\limits_{\mu} \exp \left\{ -\pi \sum\limits_{p=1}^{n} t_p |\mu^{(p)}|^2 + 2\pi i \sum\limits_{p=1}^{n} \omega^{(p)} \mu^{(p)2} \right\}\]
in der Nähe des Punktes $t_1 = t_2 \cdots = t_n = 0$. Dabei durchläuft wieder $\mu$ alle ganzen Zahlen von $k$.

Schon an dieser Skizze des Beweises ist zu erkennen, was ihm gemeinsam ist mit den transzendenten Methoden des \Go{\Here-C6}{Kap. VI}. Es ist die Tatsache, daß \textbf{die genauere Kenntnis des Verhaltens einer analytischen Funktion in der Nähe ihrer singulären Stellen eine Quelle von arithmetischen Sätzen} ist.

Dadurch, daß die absoluten Beträge der $\mu^{(p)}$ im einzelnen Glied auftreten, wird die Herleitung der nötigen Formeln im allgemeinsten Falle komplizierter. Um den Hauptgedanken der Beweisführung leichter verständlich zu machen, soll daher im nächsten Paragraphen erst der formal leichtere Fall diskutiert werden, daß alle konjugierten Körper von $k$ reell sind.

Hier entwickeln wir zunächst die Gedankenkette, welche in allen Fällen zur Definition und Aufstellung der Thetareihen und ihrer Transformationsformel führt.

Unter einer \textbf{quadratischen Form der $n$ Variabeln} $x_1, \ldots x_n$ versteht man einen Ausdruck
\[Q(x_1, \ldots x_n) = \sum\limits_{i. k=1}^{n} a_{ik} x_i x_k = a_{11} x_1^2 + 2 a_{12} x_1 x_2 + \cdots,\]
worin die Koeffizienten $a_{ik}$ von den $x_1, \ldots x_n$ unabhängige, reelle oder komplexe Größen mit der Symmetrieeigenschaft $a_{ik} = a_{ki}$ sind.

Eine quadratische Form mit reellen Koeffizienten heiße \textbf{positiv definit,} wenn für alle reellen $x_1, \ldots x_n$
\[Q(x_1, \ldots x_n) \geq 0\]
\Pg{226}und das Gleichheitszeichen nur für $x_1 = x_2 \cdots = x_n = 0$ gilt. Eine positiv definite Form von $x_1, \ldots x_n$ ist z. B. $x_1^2 + x_2^2 + \cdots + x_n^2$.

\emph{Hilfssatz} a): Zu jeder positiv definiten Form $Q(x_1, \ldots x_n)$ gibt es eine positive Größe $c$, so daß für alle reellen $x_1, \ldots x_n$
\FA{0-172}\[Q(x_1, \ldots x_n) \geq c(x_1^2 + x_2^2 + \cdots + x_n^2). \tag{172}\]

Für alle Punkte der $n$-dimensionalen Kugel $y_1^2 + y_2^2 + \cdots + y_n^2 = 1$ ist nämlich nach Voraussetzung $Q(y_1, \ldots y_n) > 0$, folglich besitzt die stetige Funktion $Q$ auf dieser Kugelfläche ein positives Minimum $c$, d. h.
\[Q(y_1, \ldots y_n) \geq c, \text{ wenn } y_1^2 + \cdots + y_n^2 = 1.\]
Setzt man also bei beliebigen reellen $x$, die nicht alle $0$ sind,
\[y_i = \frac{x_i}{\sqrt{x_1^2 + \cdots + x_n^2}} \qquad (i = 1, 2, \ldots n),\]
so folgt die Behauptung \FR{0-172}{(172)}.

\AtKey{\Here-th-t-157}\emph{Satz 157. Es sei $Q(x_1, \ldots x_n) = \sum\limits_{i, k=1}^{n} a_{ik} x_i x_k$ eine quadratische Form mit reellen oder komplexen Koeffizienten von der Art, daß der reelle Teil von $Q$ positiv definit ist. Ferner seien $u_1, \ldots u_n$ reelle Veränderliche. Dann ist}
\FA{0-173}\[\sum\limits_{m_1, \cdots, m_n = -\infty}^{+\infty} e^{-\pi Q(m_1 + u_1, \cdots, m_n + u_n)} \tag{173}\]
\emph{eine absolut konvergente Reihe, und sie stellt also eine Funktion $T(u_1, \ldots u_n)$ dar. Diese Funktion ist mit Einschluß aller Ableitungen nach den $u$ stetig und hat überdies in jeder der Variabeln $u$ die Periode $1$.}

Die Reihe \FR{0-173}{(173)} heißt eine \textbf{$n$-fache Thetareihe.}

Zum Beweise sei etwa mit $Q_0$ der reelle Teil von $Q$ bezeichnet. Wegen Hilfssatz a) gibt es ein positives $c$, so daß
\[Q_0(m_1 + u_1, \cdots, m_n + u_n) \geq c\left((m_1 + u_1)^2 + \cdots + (m_n + u_n)^2\right).\]
Ferner ist
\[\left| e^{-\pi Q} \right| = e^{-\pi Q_0} \leq e^{-\pi c \sum\limits_{i=1}^{n} (m_i + u_i)^2}.\]
Wenn wir nun die reellen $u_i$ auf ein Gebiet $|u_i| \leq \frac{C}{2}$ beschränken, so ergibt sich, unter $K$ eine geeignete Konstante verstanden,
\[\left| e^{-\pi Q} \right| \leq e^{-\pi c \sum\limits_{i=1}^{n} (m_i^2 - C|m_i|) + K}.\]
\Pg{227}Wegen der für jedes $\varepsilon > 0$ gültigen Ungleichung
\[|m_1| + \cdots + |m_n| \leq \sqrt{n(m_1^2 + \cdots + m_n^2)} \leq \varepsilon \sqrt{n}(m_1^2 + \cdots + m_n^2),\]
falls
\FA{0-174}\[m_1^2 + \cdots + m_n^2 > \frac{1}{\varepsilon^2}, \tag{174}\]
erhalten wir aber die Abschätzung
\[\left| e^{-\pi Q} \right| \leq \exp\left\{ -\pi c \left(1 - \varepsilon C \sqrt{n}\right)(m_1^2 + \cdots + m_n^2) + K \right\}.\]
Nimmt man $\varepsilon$ klein genug, so ist $a = c(1 - \varepsilon C \sqrt{n}) > 0$, und die Glieder der gegebenen Reihe sind daher (mit höchstens endlich vielen Ausnahmen, die \FR{0-174}{(174)} nicht erfüllen) dem Betrage nach kleiner als die entsprechenden Glieder der offenbar konvergenten Reihe mit konstanten Gliedern
\[\sum\limits_{m_1, \ldots, m_n} e^{-\pi a (m_1^2 + \cdots + m_n^2) + K}.\]
Die Reihe der absoluten Beträge von \FR{0-173}{(173)} ist daher gleichmäßig konvergent, die Summe ist also eine stetige Funktion von $u_1, \ldots u_n$. Diese Funktion $T(u_1, \ldots u_n)$ hat in jeder der Variabeln die Periode $1$. Denn es geht z. B. $T(u_1 + 1, u_2, \ldots, u_n)$ in die Reihe für $T(u_1, \ldots u_n)$ über, wenn man den Summationsbuchstaben $m_1$ durch $m_1 - 1$ ersetzt.

Die gleichmäßige Konvergenz der Reihen, welche aus $T$ durch gliedweises ein- oder mehrmaliges Differentiieren nach den $u$ entstehen, sieht man auf dieselbe Art ein. Wegen
\[\begin{aligned} Q(m_1 + u_1, \ldots, m_n + u_n) = {} & Q(m_1, \ldots m_n) + 2 \sum\limits_{i, k=1}^{n} a_{ik} m_i u_k \\ & + Q(u_1, \cdots, u_n), \end{aligned}\]
genügt es, die gliedweise Differentiation von
\[\sum\limits_{m_1, \ldots, m_n} \exp\left\{ -\pi Q(m_1, \ldots, m_n) - 2\pi \sum\limits_{i, k=1}^{n} a_{ik} m_i u_k \right\}\]
zu untersuchen. Durch Differentiation treten im einzelnen Gliede Potenzprodukte von $m_1, \ldots m_n$ und lineare Kombinationen von solchen als Faktoren hinzu. Wegen $|m| < e^{|m|}$ ist aber
\[\left| m_1^{c_1} \cdots m_n^{c_n} \right| < e^{c_1 |m_1| + \cdots + c_n |m_n|} \qquad (c_i \geq 0)\]
und eine Schlußweise, wie die oben ausgeführte, zeigt dann die gleichmäßige Konvergenz der differentiierten Reihen, womit der Satz vollständig bewiesen ist.

Die Transformationsformel für die Thetareihen, von der im Anfang dieses Paragraphen die Rede war, erhalten wir nun, indem wir \Pg{228}die Periodizität der Funktion $T$ durch ihre Entwicklung in eine Fouriersche Reihe zum Ausdruck bringen, und zwar auf Grund folgender Tatsache, welche wir aus der Analysis herübernehmen:

{\itshape Es sei $\varphi(u_1, \ldots u_n)$ eine (reelle oder komplexe) Funktion der reellen Variabeln $u$, welche in jedem Argument periodisch mit der Periode $1$ sei. Ferner mögen alle partiellen Ableitungen von $\varphi$ bis zur $2n$\textsuperscript{ten} Ordnung stetig sein. Dann ist $\varphi$ in eine absolut konvergente Fourierreihe entwickelbar:
\[\varphi(u_1, \ldots u_n) = \sum\limits_{m_1, \ldots, m_n} a(m_1, \ldots m_n) e^{-2\pi i (m_1 u_1 + \cdots + m_n u_n)},\]
worin die Koeffizienten folgende Werte haben:
\[a(m_1, \ldots m_n) = \int\limits_{0}^{1} \cdots \int\limits_{0}^{1} e^{2\pi i (m_1 u_1 + \cdots + m_n u_n)} \varphi(u_1, \ldots u_n) du_1 du_2 \ldots du_n.\]
\par}

Für $n = 1$ pflegt dieser Satz in den Lehrbüchern der Analysis bewiesen zu werden. Durch den Schluß von $n$ auf $n + 1$ läßt er sich dann leicht allgemein beweisen.

Setzen wir hier $\varphi$ gleich der Thetareihe, die ja die Voraussetzungen erfüllt, so ergibt sich für die Koeffizienten
\[a(m_1, \ldots m_n) = \mathop{\int \cdots \int}\limits_{0}^{1} e^{2\pi i (m_1 u_1 + \cdots + m_n u_n)} \sum\limits_{k_1, \ldots, k_n = -\infty}^{+\infty} e^{-\pi Q(k_1 + u_1, \cdots, k_n + u_n)} dU,\]
worin zur Abkürzung $dU = du_1 du_2 \cdots du_n$ gesetzt ist. Hier vertauschen wir Summation und Integration, was wegen der gleichmäßigen Konvergenz erlaubt ist, und führen dann in dem einzelnen Gliede als neue Integrationsvariable $u_1 - k_1, \cdots, u_n - k_n$ ein. Dadurch verschwinden die $k_1, \ldots, k_n$ aus dem Integranden, treten dafür in den Grenzen auf, und es wird
\[a(m_1, \ldots m_n) = \sum\limits_{k_1, \cdots, k_n} \int\limits_{-k_1}^{-k_1 + 1} \cdots \int\limits_{-k_n}^{-k_n + 1} e^{2\pi i (m_1 u_1 + \cdots + m_n u_n) - \pi Q(u_1, \cdots, u_n)} dU.\]
Die Summe aller dieser Integrale schließt sich zu einem einzigen Integral über den ganzen unendlichen Raum zusammen, und damit ist bewiesen

\AtKey{\Here-th-t-158}\emph{Satz 158. Die $n$-fache Thetareihe}
\[T(u_1, \ldots u_n) = \sum\limits_{m_1, \cdots, m_n = -\infty}^{+\infty} e^{-\pi Q(m_1 + u_1, \cdots, m_n + u_n)}\]
\emph{gestattet die Darstellung} \Pg{229}
\[T(u_1, \ldots u_n) = \sum\limits_{m_1, \cdots, m_n = -\infty}^{+\infty} a((m)) e^{-2\pi i (m_1 u_1 + \cdots + m_n u_n)},\]
\emph{wobei}
\[\begin{aligned} a((m)) &= a(m_1, \ldots m_n) \\ &= \int\limits_{-\infty}^{+\infty} \cdots \int e^{-\pi Q(u_1, \cdots, u_n) + 2\pi i (m_1 u_1 + \cdots + m_n u_n)} du_1\, du_2 \ldots du_n, \end{aligned}\]

Für $Q$ wollen wir nun speziell gewählte Formen einsetzen und die Integrale alsdann auswerten.

\setcounter{footnote}{0}\PaperStart{57}{§ 56. Die Reziprozität zwischen Gaußschen Summen in total reellen Körpern}
\SecTitle{§~56.}{Die Reziprozität zwischen Gaußschen Summen in \Example{105}total reellen Körpern.}

Wir nehmen in diesem Paragraphen an, daß der algebraische Zahlkörper $k$, in welchem wir die Gaußschen Summen aus \Go{\Here-55}{§ 54} untersuchen, \textbf{total reell} sei, d. h. daß alle konjugierten Körper $k^{(p)}$ reell seien. Ferner bedeute $\mathfrak{a}$ ein Ideal in $k (\neq 0)$, mit der Basis $\alpha_1, \ldots \alpha_n$. Alsdann verstehen wir unter $t_1, \ldots t_n$ $n$ zunächst positive reelle Variable und wählen die quadratische Form $Q$ von Satz \Go{\Here-th-t-158}{158}
\[Q(x_1, \ldots x_n) = \sum\limits_{p=1}^{n} t_p (\alpha_1^{(p)} x_1 + \cdots + \alpha_n^{(p)} x_n)^2,\]
die ja offenbar positiv ist. Die zugehörige Thetareihe ist
\FA{0-175}\[\vartheta(t, z; \mathfrak{a}) = \sum\limits_{\mu \text{ in } \mathfrak{a}} \exp\left\{ -\pi \sum\limits_{p=1}^{n} t_p (\mu^{(p)} + z_p)^2 \right\}, \tag{175}\]
worin
\FA{0-176}\[z_p = \sum\limits_{q=1}^{n} \alpha_q^{(p)} u_q \qquad (p = 1, \cdots n) \tag{176}\]

In der Reihe \FR{0-175}{(175)} durchläuft $\mu$ alle Zahlen aus $\mathfrak{a}$ genau einmal. Die Fourierkoeffizienten $a(m_1, \ldots m_n)$ aus Satz \Go{\Here-th-t-158}{158} haben hier die Werte
\[a(m_1, \ldots m_n) = \int\limits_{-\infty}^{+\infty} \cdots \int \exp\left\{ -\pi \sum\limits_{p=1}^{n} t_p z_p^2 + 2\pi i \sum\limits_{p=1}^{n} m_p u_p \right\} dU,\]
wo die $z_p$ mit den Integrationsvariabeln $u_p$ wieder vermöge \FR{0-176}{(176)} zusammenhängen.

In diesem Integral führen wir nun die $z_p$ als Integrationsvariable ein. Die Umkehrung der Gleichungen \FR{0-176}{(176)} ist
\[u_k = \sum\limits_{p=1}^{n} \beta_k^{(p)} z_p \qquad (k = 1, \ldots n),\]
\Pg{230}worin nach Satz \Go{\Here-th-t-102}{102} die Zahlen $\beta_1, \ldots \beta_n$ eine Basis des Ideals $\frac{1}{\mathfrak{a}\mathfrak{d}}$ in $k$ bilden. Es ist dann
\FA{0-177}\[\sum\limits_{k=1}^{n} m_k u_k = \sum\limits_{p=1}^{n} \lambda^{(p)} z_p, \quad \text{wo} \tag{177}\]
\[\lambda = \sum\limits_{k=1}^{n} \beta_k m_k \text{ eine Zahl aus } \frac{1}{\mathfrak{a}\mathfrak{d}}.\]
\[a((m)) = \frac{1}{|N(\mathfrak{a})\sqrt{d}|} \int\limits_{-\infty}^{+\infty} \cdots \int \exp\left\{ -\pi \sum\limits_{p=1}^{n} t_p z_p^2 + 2\pi i \sum\limits_{p=1}^{n} \lambda^{(p)} z_p \right\} dz_1 \cdots dz_n.\]
Nun ist für positive $t$ und reelle $\lambda$
\FA{0-178}\[\int\limits_{-\infty}^{+\infty} e^{-\pi t z^2 + 2\pi i \lambda z} dz = e^{-\frac{\pi \lambda^2}{t}} \int\limits_{-\infty}^{+\infty} e^{-\pi t \left(z - \frac{i\lambda}{t}\right)^2} dz = \frac{e^{-\frac{\pi \lambda^2}{t}}}{\sqrt{t}}, \tag{178}\]
wobei $\sqrt{t}$ den positiven Wert bedeutet. Der Koeffizient $a$ ist also ein Produkt von $n$ solchen Integralen, und damit erhalten wir schließlich aus dem Satz des \Go{\Here-56}{vorigen Paragraphen}:

\AtKey{\Here-th-t-159}\emph{Satz 159. Die durch \FR{0-175}{(175)} definierte Thetareihe gestattet auch die Darstellung}
\FA{0-179}\[\vartheta(t, z; \mathfrak{a}) = \frac{1}{N(\mathfrak{a}) |\sqrt{d}| \sqrt{t_1 \cdot t_2 \cdots t_n}} \sum\limits_{\lambda \text{ in } \frac{1}{\mathfrak{a}\mathfrak{d}}} \exp\left\{ -\pi \sum\limits_{p=1}^{n} \frac{\lambda^{(p)2}}{t_p} - 2\pi i \sum\limits_{p=1}^{n} \lambda^{(p)} z_p \right\} \tag{179}\]
\emph{Hierbei durchläuft auf der rechten Seite $\lambda$ alle Zahlen des Ideals $\frac{1}{\mathfrak{a}\mathfrak{d}}$ in $k$.}

Man erkennt nun sofort, daß diese Gleichung auch für nicht reelle $t$ gilt, wenn nur der reelle Teil von allen $t_p$ positiv ist. Denn dann ist auch der reelle Teil von $\frac{1}{t_p}$ positiv, und die Reihen auf beiden Seiten der Formel stellen wegen der gleichmäßigen Konvergenz in $t$ reguläre analytische Funktionen von $t_1, \ldots t_n$ vor, welche regulär sind für $\mathfrak{R}(t_p) > 0$ $(p = 1, \ldots n)$. Die obige Formel gilt also auch für beliebige $t$, welche der rechten Halbebene angehören, wenn man unter $\sqrt{t_p}$ diejenige hier eindeutige analytische Funktion versteht, welche für positive $t$ positiv ist, deren Amplitude also zwischen $-\frac{\pi}{4}$ und $+\frac{\pi}{4}$ liegt, und wenn man setzt
\[\sqrt{t_1 \cdots t_n} = \sqrt{t_1} \cdot \sqrt{t_2} \cdots \sqrt{t_n}.\]

\Pg{231}Indem wir $z_1 = \cdots = z_n = 0$ nehmen und $\mathfrak{f}$ an Stelle von $\mathfrak{a}$ schreiben, schließen wir aus Satz \Go{\Here-th-t-159}{159}

\AtKey{\Here-th-t-160}\emph{Satz 160. Für die Funktion von $t_1, \ldots, t_n$}
\[\vartheta(t; \mathfrak{f}) = \vartheta(t, 0; \mathfrak{f}) = \sum\limits_{\mu \text{ in } \mathfrak{f}} \exp\left\{ -\pi \sum\limits_{p=1}^{n} t_p \mu^{(p)2} \right\}\]
\emph{besteht die Transformationsformel}
\FA{0-180}\[\vartheta(t; \mathfrak{f}) = \frac{1}{N(\mathfrak{f}) |\sqrt{d}| \sqrt{t_1 \cdots t_n}} \vartheta\left(\frac{1}{t}; \frac{1}{\mathfrak{f}\mathfrak{d}}\right). \tag{180}\]

Weiter entnehmen wir aus Satz \Go{\Here-th-t-159}{159}

\emph{Hilfssatz} a): Es ist
\[\lim\limits_{t=0} \sqrt{t_1 \cdots t_n}\, \vartheta(t, z; \mathfrak{a}) = \frac{1}{N(\mathfrak{a})\sqrt{d}}, \text{ unabhängig von } z,\]
wenn die komplexen Variabeln $t_1, \ldots t_n$ gleichzeitig so gegen Null konvergieren, daß die reellen Teile von $\frac{1}{t_p}$ positiv ins Unendliche wachsen.

Bezeichnen wir nämlich die kleinste der $n$ Zahlen $\mathfrak{R}\left(\frac{1}{t_p}\right)$ mit $r$, so ist
\[\left| \exp\left\{ -\pi \sum\limits_{p=1}^{n} \frac{1}{t_p} \lambda^{(p)2} \right\} \right| \leq \exp\left\{ -\pi r \sum\limits_{p=1}^{n} \lambda^{(p)2} \right\} \leq e^{-\pi r c (m_1^2 + \cdots + m_n^2)},\]
wenn $c$ eine nach \FR{0-172}{(172)} geeignet gewählte, positive von den $t_p$ unabhängige Konstante ist. Die Summe auf der rechten Seite von \FR{0-179}{(179)} mit Ausschluß des Gliedes $m_1 = \cdots = m_n = 0$ ist daher dem Betrage nach
\[\leq \left( \sum\limits_{m=-\infty}^{+\infty} e^{-\pi r c m^2} \right)^n - 1 < \left( 1 + 2 \sum\limits_{m=1}^{\infty} e^{-\pi r c m} \right)^n - 1 = \left( 1 + \frac{2 e^{-\pi r c}}{1 - e^{-\pi r c}} \right)^n - 1,\]
woraus für $\lim r = \infty$ der Hilfssatz a) folgt.

Die Formel \FR{0-180}{(180)} wird uns jetzt die gesuchte Beziehung zwischen zwei Gaußschen Summen in $k$ liefern, wenn wir in ihr $\mathfrak{f} = 1$ nehmen. Es sei $\omega$ eine von Null verschiedene Zahl in $k$, $\mathfrak{d}\omega$ habe den Nenner $\mathfrak{a}$, den Zähler $\mathfrak{b}$:
\[\omega = \frac{\mathfrak{b}}{\mathfrak{a}\mathfrak{d}},\ (\mathfrak{a}, \mathfrak{b}) = 1.\]
Wir setzen in \FR{0-180}{(180)}
\[t_p = x - 2i\omega^{(p)}, \quad \mathfrak{f} = 1,\]
wo $x$ eine positive Größe ist.

\Pg{232}Und nun bestimmen wir nach Hilfssatz a), wie sich die beiden Seiten von \FR{0-180}{(180)} bei Annäherung an $x = 0$ verhalten.

Zunächst ist
\[\begin{aligned} \vartheta(x - 2i\omega; 1) &= \sum\limits_{\mu} \exp\left\{ -\pi \sum\limits_{p=1}^{n} (x - 2i\omega^{(p)}) \mu^{(p)2} \right\} \\ &= \sum\limits_{\varrho \;\mathrm{mod}\; \mathfrak{a}} e^{2\pi i S(\omega \varrho^2)} \sum\limits_{\nu \text{ in } \mathfrak{a}} \exp\left\{ -\pi \sum\limits_{p=1}^{n} x (\nu^{(p)} + \varrho^{(p)})^2 \right\}. \end{aligned}\]
Denn $\mu = \nu + \varrho$ durchläuft alle ganzen Körperzahlen, wenn $\varrho$ ein volles Restsystem $\;\mathrm{mod}\;\mathfrak{a}$ und $\nu$ alle Zahlen aus $\mathfrak{a}$ durchläuft. Hier ist die innere Summe über $\nu$ wieder eine Thetareihe, also
\[\vartheta(x - 2i\omega; 1) = \sum\limits_{\varrho \;\mathrm{mod}\; \mathfrak{a}} e^{2\pi i S(\varrho^2 \omega)} \vartheta(x, \varrho; \mathfrak{a}).\]
Und nach Hilfssatz a) ist dann endlich
\FA{0-181}\[\lim\limits_{x=0} x^{\frac{n}{2}} \vartheta(x - 2i\omega; 1) = \frac{C(\omega)}{N(\mathfrak{a}) |\sqrt{d}|}, \tag{181}\]
wo $C(\omega)$ die Gaußsche Summe aus \Go{\Here-55}{§ 54} bedeutet.

Ebenso ermitteln wir das Verhalten der rechten Seite in \FR{0-180}{(180)} bei $x = 0$. Es ist
\[\frac{1}{t_p} = \frac{i}{2\omega^{(p)}} + \tau_p, \text{ wo } \tau_p = \frac{-ix}{2\omega^{(p)} (x - 2i\omega^{(p)})},\]
und daher ist der reelle Teil von $\frac{1}{\tau_p}$
\[\mathfrak{R}\left(\frac{1}{\tau_p}\right) = \frac{4\omega^{(p)2}}{x};\]
er wächst also für $x \rightarrow 0$ über alle Grenzen. Wir verstehen weiter unter $\mathfrak{c}$ ein ganzes Hilfsideal, so daß
\[\mathfrak{c}\mathfrak{d} \text{ ein Hauptideal, } \mathfrak{c}\mathfrak{d} = \delta \text{ und } (\mathfrak{c}, 2\mathfrak{b}) = 1.\]
Die Zahlen aus $\frac{1}{\mathfrak{d}}$ erhält man dann in der Form $\frac{\mu}{\delta}$, wo $\mu$ alle Zahlen aus $\mathfrak{c}$ durchläuft. So kommt
\[\vartheta\left(\frac{1}{t}; \frac{1}{\mathfrak{d}}\right) = \sum\limits_{\mu \text{ in } \mathfrak{c}} \exp\left\{ -\pi \sum\limits_{p=1}^{n} \left(\tau_p + \frac{i}{2\omega^{(p)}}\right) \frac{\mu^{(p)2}}{\delta^{(p)2}} \right\}.\]

Es sei jetzt
\FA{0-182}\[\mathfrak{b}_1 \text{ der Nenner von: } \frac{\mathfrak{d}\mathfrak{c}^2}{4\omega\delta^2} = \frac{\mathfrak{a}}{4\mathfrak{b}}. \tag{182}\]
\Pg{233}Dann setze man in dieser Summe $\mu = \nu + \varrho$, wo $\varrho$ ein volles Restsystem $\;\mathrm{mod}\;\mathfrak{b}_1$, welches durch $\mathfrak{c}$ teilbar ist, und $\nu$ alle Zahlen von $\mathfrak{b}_1\mathfrak{c}$ durchläuft, und man erhält
\[\begin{aligned} \vartheta\left(\frac{1}{t}; \frac{1}{\mathfrak{d}}\right) &= \sum\limits_{\substack{\varrho \;\mathrm{mod}\; \mathfrak{b}_1 \\ \varrho \equiv 0 (\mathfrak{c})}} e^{-2\pi i S\left(\frac{\varrho^2}{4\omega\delta^2}\right)} \sum\limits_{\nu \text{ in } \mathfrak{b}_1\mathfrak{c}} \exp\left\{-\pi \sum\limits_{p=1}^{n} \frac{\tau_p}{\delta^{(p)2}} (\nu^{(p)} + \varrho^{(p)})^2\right\} \\ &= \sum\limits_{\substack{\varrho \;\mathrm{mod}\; \mathfrak{b}_1 \\ \varrho \equiv 0 (\mathfrak{c})}} e^{-2\pi i S\left(\frac{\varrho^2}{4\omega\delta^2}\right)} \vartheta\left(\frac{\tau}{\delta^2}, \varrho; \mathfrak{b}_1\mathfrak{c}\right). \end{aligned}\]
Nach Hilfssatz a) ist also, wenn $x$, d. h. $\tau_p$, gegen Null konvergiert,
\[\lim_{x=0} \sqrt{\frac{\tau_1 \cdots \tau_n}{N(\delta)^2}} \vartheta\left(\frac{1}{t}; \frac{1}{\mathfrak{d}}\right) = \frac{A}{N(\mathfrak{b}_1\mathfrak{c})|\sqrt{d}|},\]
wo zur Abkürzung steht
\FA{0-183}\[A = \sum\limits_{\substack{\varrho \;\mathrm{mod}\; \mathfrak{b}_1 \\ \varrho \equiv 0 (\mathfrak{c})}} e^{-2\pi i S\left(\frac{\varrho^2}{4\omega\delta^2}\right)}. \tag{183}\]
Nach der Festsetzung der Bedeutung der Wurzelzeichen ist
\[\lim_{x=0} \frac{1}{\left|x^{\frac{n}{2}}\right|} \sqrt{\frac{\tau_1 \cdots \tau_n}{N(\delta)^2}} = \frac{1}{|N(2\omega\delta)|},\]
so daß wir auch schreiben können
\FA{0-184}\[\lim_{x=0} x^{\frac{n}{2}} \vartheta\left(\frac{1}{t}; \frac{1}{\mathfrak{d}}\right) = \frac{|N(2\omega\delta)|}{|N(\mathfrak{b}_1\mathfrak{c})\sqrt{d}|} \cdot A. \tag{184}\]

Wenn wir dann endlich in der Transformationsformel \FR{0-180}{(180)}, wo $\mathfrak{f} = 1$, nach Multiplikation mit $x^{\frac{n}{2}}$ die Größe $x$ gegen Null konvergieren lassen und berücksichtigen, daß im Nenner
\[\lim_{x=0} \sqrt{(x - 2i\omega^{(1)}) \cdots (x - 2i\omega^{(n)})} = |\sqrt{N(2\omega)}| e^{-\frac{\pi i}{4}(\operatorname{sgn}\omega^{(1)} + \operatorname{sgn}\omega^{(2)} + \cdots \operatorname{sgn}\omega^{(n)})},\]
so folgt aus \FR{0-181}{(181)}, \FR{0-184}{(184)} und wegen $|d| = N(\mathfrak{d})$:
\[\begin{gathered} \frac{C(\omega)}{N(\mathfrak{a})} = |\sqrt{d}| \cdot \left|\frac{\sqrt{N(2\omega)}}{N(\mathfrak{b}_1)}\right| A \cdot e^{\frac{\pi i}{4} S(\operatorname{sgn}\omega)} \\ \frac{C(\omega)}{|\sqrt{N(\mathfrak{a})}|} = \left|\frac{\sqrt{N(2\mathfrak{b})}}{N(\mathfrak{b}_1)}\right| e^{\frac{\pi i}{4} S(\operatorname{sgn}\omega)} A. \quad \left(S(\operatorname{sgn}\omega) = \sum\limits_{p=1}^{n} \operatorname{sgn}\omega^{(p)}\right) \end{gathered}\]
Die Größe $A$ ist nun ebenfalls eine Gaußsche Summe, und zwar gehört sie zum Nenner $\mathfrak{b}_1$. Bedeutet nämlich $\alpha$ eine ganze durch $\mathfrak{c}$ \Pg{234}teilbare Zahl, so daß $\frac{\alpha}{\mathfrak{c}}$ zu $\mathfrak{b}_1$ prim ist, so kann man in \FR{0-183}{(183)} $\varrho$ durch $\varrho\alpha$ ersetzen, und dann $\varrho$ ein volles Restsystem $\;\mathrm{mod}\;\mathfrak{b}_1$ durchlaufen lassen, und daraus erkennt man, daß
\[A = C\left(-\frac{1}{4\omega} \frac{\alpha^2}{\delta^2}\right).\]
So ergibt sich endlich, wenn man $\frac{\alpha}{\delta} = \gamma$ setzt,

\AtKey{\Here-th-t-161}\emph{Satz 161. Zwischen Gaußschen Summen besteht die Reziprozität}
\[\frac{C(\omega)}{|\sqrt{N(\mathfrak{a})}|} = \left|\frac{\sqrt{N(2\mathfrak{b})}}{N(\mathfrak{b}_1)}\right| e^{\frac{\pi i}{4} S(\operatorname{sgn}\omega)} C\left(-\frac{1}{4\omega}\gamma^2\right).\]
\emph{Hier bedeutet $\mathfrak{a}$ den Nenner von $\mathfrak{d}\omega$, $\mathfrak{b}$ den Zähler von $\mathfrak{d}\omega$, ferner ist $\mathfrak{b}_1$ der Nenner von $\frac{\mathfrak{a}}{4\mathfrak{b}}$ und $\gamma$ ist eine beliebige Körperzahl, so daß $\mathfrak{d}\gamma$ ganz und zu $\mathfrak{b}_1$ prim ist.}

Das Beweisverfahren, welches wir eben kennen lernten, wird durchsichtiger, wenn es erst für den speziellen Fall ausgeführt wird, daß die Differente $\mathfrak{d}$ des Körpers ein Hauptideal ist, weil dann die Einführung eines Hilfsideals $\mathfrak{c}$ überflüssig wird.

\setcounter{footnote}{0}\PaperStart{58}{§ 57. Reziprozität zwischen Gaußschen Summen in beliebigen algebraischen Zahlkörpern}
\SecTitle{§~57.}{Reziprozität zwischen Gaußschen Summen in beliebigen algebraischen Zahlkörpern.}

Der Zahlkörper $k$ vom Grade $n$ sei jetzt beliebig; die Numerierung der Konjugierten sei wie in \Go{\Here-35}{§ 34} getroffen, so daß für alle Zahlen $\mu$ in $k$
\[\begin{array}{l} \mu^{(p)} \text{ reell für } p = 1, 2 \cdots r_1 \\ \mu^{(p)} \text{ konjugiert imaginär zu } \mu^{(p+r_2)} \text{ für } p = r_1 + 1, \cdots r_1 + r_2. \end{array}\]
Wir betrachten jetzt die zu einem beliebigen Ideal $\mathfrak{a}$ ($\neq 0$) von $k$ gehörige Funktion
\FA{0-185}\[\vartheta(t, z, \omega; \mathfrak{a}) = \sum\limits_{\mu \text{ in } \mathfrak{a}} \exp\left\{-\pi \sum\limits_{p=1}^{n} [t_p |\mu^{(p)} + z_p|^2 - 2i\omega^{(p)}(\mu^{(p)} + z_p)^2]\right\}, \tag{185}\]
worin $\mu$ alle Zahlen von $\mathfrak{a}$ durchläuft und die Zeichen folgende Bedeutung haben:
\[\begin{array}{l} t_p > 0 \text{ für alle } p = 1, \ldots n, \\ t_{p+r_2} = t_p \text{ für } p = r_1 + 1, \ldots r_1 + r_2, \\ z_p, \omega^{(p)} \text{ reell für } p = 1, 2, \ldots r_1, \\ \left.\begin{array}{l} z_{p+r_2} \\ \omega^{(p+r_2)} \end{array}\right\} \text{ konjugiert imaginär zu } \left\{\begin{array}{l} z_p \\ \omega^{(p)} \end{array}\right. \text{ für } p = r_1 + 1, \ldots r_1 + r_2. \end{array}\]
\Pg{235}Bedeutet wieder $\alpha_1, \cdots \alpha_n$ eine Basis von $\mathfrak{a}$, und setzen wir
\FA{0-186}\[z_p = \sum\limits_{k=1}^{n} \alpha_k^{(p)} u_k, \quad \mu^{(p)} = \sum\limits_{k=1}^{n} \alpha_k^{(p)} m_k, \tag{186}\]
worin dann die $u_1, \ldots u_n$ reell, die $m_1, \ldots m_n$ ganze rationale Zahlen sind, so erkennen wir, daß der in \FR{0-185}{(185)} auftretende Exponent eine quadratische Form von $m_1 + u_1, \ldots m_n + u_n$ ist, deren reeller Teil positiv definit ist. Mithin ist die Reihe konvergent, und es kann auf sie Satz \Go{\Here-th-t-158}{158} angewendet werden.

Der Fourierkoeffizient hat hier folgenden Wert:
\FA{0-187}\[a((m)) = \mathop{\int \cdots \int}\limits_{-\infty}^{+\infty} \exp\left\{-\pi \sum\limits_{p=1}^{n} [t_p |z_p|^2 - 2i\omega^{(p)} z_p^2 - 2i m_p u_p]\right\} dU, \tag{187}\]
worin die $z_1, \ldots z_n$ mit den Integrationsvariabeln $u_1, \ldots u_n$ wieder durch \FR{0-186}{(186)} zusammenhängen. Drücken wir die $u$ durch die $z$ aus, so nimmt der Exponent wegen Satz \Go{\Here-th-t-102}{102} wie bei der analogen Formel im \Go{\Here-57}{vorigen Paragraphen} folgende Gestalt an:
\[-\pi \sum\limits_{p=1}^{n} [t_p |z_p|^2 - 2i\omega^{(p)} z_p^2 - 2i\lambda^{(p)} z_p],\]
wo
\[\lambda = \sum\limits_{k=1}^{n} \beta_k m_k \text{ eine Zahl aus } \frac{1}{\mathfrak{a}\mathfrak{d}} \text{ ist,}\]
und die $\beta$ eine Basis von $\frac{1}{\mathfrak{a}\mathfrak{d}}$ bilden, definiert durch
\[\sum\limits_{p=1}^{n} \beta_q^{(p)} \alpha_k^{(p)} = \left\{\begin{array}{l} 0 \text{ für } q \neq k \\ 1 \text{ für } q = k. \end{array}\right.\]
Als reelle Integrationsvariable an Stelle der $u$ führen wir nun die reellen und imaginären Teile der $z$ ein: Wir setzen
\[\left.\begin{aligned} z_p &= x_p + iy_p \\ z_{p+r_2} &= x_p - iy_p \end{aligned}\right\} \quad p = r_1 + 1, \ldots r_1 + r_2,\]
und
\[z_p = x_p \qquad p = 1, \ldots r_1\]
Die Funktionaldeterminante der $u_1, \ldots u_n$ nach den $x$, $y$ hat, wie schon in \Go{\Here-41}{§ 40} benutzt wurde, den Betrag
\FA{0-188}\[\frac{2^{r_2}}{|N(\mathfrak{a})\sqrt{d}|}, \tag{188}\]
\Pg{236}und der Exponent erhält die Gestalt
\[\begin{aligned}{}&-\pi \sum\limits_{p=1}^{r_1} (t_p - 2i\omega^{(p)}) x_p^2 \\ &-\pi \sum\limits_{p=r_1+1}^{r_1-r_2}\Sic{74} [2t_p(x_p^2 + y_p^2) - 2i(\omega^{(p)}(x_p + iy_p)^2 + \bar{\omega}^{(p)}(x_p - iy_p)^2)] \\ &+ 2\pi i \sum\limits_{p=1}^{r_1} \lambda^{(p)} x_p + 2\pi i \sum\limits_{p=r_1+1}^{r_1+r_2} [\lambda^{(p)}(x_p + iy_p) + \bar{\lambda}^{(p)}(x_p - iy_p)]. \end{aligned}\]

(Der Querstrich bedeutet wieder die konjugiert imaginäre Größe.) Das Integral \FR{0-187}{(187)} geht durch diese Substitution in ein Produkt von $r_1$ einfachen Integralen nach je einer der Variabeln $x_1, \ldots x_{r_1}$ und ein Produkt von $r_2$ Doppelintegralen nach den $r_2$ Paaren $x_p$, $y_p$ über.

Wir erhalten für $p = 1, \ldots r_1$
\FA{0-189}\[\int\limits_{-\infty}^{+\infty} \exp\{-\pi(t_p - 2i\omega^{(p)})x^2 + 2\pi i\lambda^{(p)}x\}\,dx = \frac{1}{\sqrt{t_p - 2i\omega^{(p)}}} e^{-\pi \frac{\lambda^{(p)2}}{t_p - 2i\omega^{(p)}}}. \tag{189}\]
Die Wurzel ist dabei mit positiv reellem Teil zu nehmen.

Die Doppelintegrale sind von folgender Gestalt:
\[\begin{aligned} J = \iint\limits_{-\infty}^{+\infty} &\exp\{-2\pi t(x^2 + y^2) + 2\pi i(\omega(x + iy)^2 + \bar{\omega}(x - iy)^2 \\ &+ \lambda(x + iy) + \bar{\lambda}(x - iy))\}\,dx\,dy. \end{aligned}\]
Ist nun hier $\omega = 0$, so ergibt sich als Integralwert, wie eben:
\[J = \frac{e^{-\frac{2\pi}{t}|\lambda|^2}}{2t}, \text{ wenn } \omega = 0.\]
Ist dagegen $\omega \neq 0$, so bringen wir die quadratische Form von $x$, $y$ in die Gestalt einer Quadratsumme durch Einführung der reellen Variabeln $u$, $v$:
\[\begin{aligned} \sqrt{\omega}(x + iy) &= u + iv \\ \sqrt{\bar{\omega}}(x - iy) &= u - iv. \end{aligned}\]
Dabei wählen wir $\sqrt{\omega}$ irgendwie fest, aber $\sqrt{\bar{\omega}}$ als konjugiert imaginär dazu. Für die Funktionaldeterminante erhält man
\[\frac{\partial(x, y)}{\partial(u, v)} = \frac{1}{\sqrt{\omega}\sqrt{\bar{\omega}}} = \frac{1}{|\omega|},\]
und der Exponent im Integranden lautet nun \Pg{237}
\[\begin{aligned}{}&-2\pi t\,\frac{u^2+v^2}{|\omega|}+4\pi i(u^2-v^2)+2\pi i\left(\frac{\lambda}{\sqrt{\omega}}(u+iv)+\frac{\bar{\lambda}}{\sqrt{\bar{\omega}}}(u-iv)\right)\\ &=\left(-\frac{2\pi t}{|\bar{\omega}|}+4\pi i\right)u^2+2\pi i\left(\frac{\lambda}{\sqrt{\omega}}+\frac{\bar{\lambda}}{\sqrt{\bar{\omega}}}\right)u\\ &+\left(-\frac{2\pi t}{|\omega|}-4\pi i\right)v^2+2\pi i\left(\frac{i\lambda}{\sqrt{\omega}}-\frac{i\bar{\lambda}}{\sqrt{\bar{\omega}}}\right)v. \end{aligned}\]
Dadurch ist $J$ als Produkt zweier einfacher Integrale dargestellt, und zwar findet sich
\FA{0-190}\[J=\frac{1}{2\sqrt{t^2+4|\omega|^2}}\exp\left\{-\frac{2\pi t}{t^2+4|\omega|^2}|\lambda|^2-\frac{2\pi i}{t^2+4|\omega|^2}(\lambda^2\bar{\omega}+\bar{\lambda}^2\omega)\right\} \tag{190}\]
eine Formel, die ersichtlich auch noch für $\omega=0$ richtig ist.

Wählen wir in diesem Ausdruck $\lambda$ und $\omega$ reell, so wird der Exponent gerade das Doppelte von dem in \FR{0-189}{(189)} rechts auftretenden Exponenten.

Schließlich ergibt sich so für $a(m_1,\ldots m_n)$ der Wert
\[a(m_1,\ldots,m_n)=\frac{1}{N(\mathfrak{a})\,|\sqrt{d}|\,W(t,\omega)}\exp\left\{-\pi\sum\limits_{p=1}^{n}\tau_p|\lambda^{(p)}|^2+2\pi i\sum\limits_{p=1}^{n}\lambda^{(p)\,2}\varkappa^{(p)}\right\}\]
\FA{0-191}\[\left.\begin{aligned} \tau_p&=\frac{t_p}{t_p^2+4|\omega^{(p)}|^2}\\ \varkappa^{(p)}&=\frac{-\bar{\omega}^{(p)}}{t_p^2+4|\omega^{(p)}|^2}\\ W(t,\omega)&=\prod\limits_{p=1}^{r_1}\sqrt{t_p-2i\omega^{(p)}}\cdot\prod\limits_{p=r_1+1}^{r_1+r_2}\sqrt{t_p^2+4|\omega^{(p)}|^2}\\ \lambda^{(p)}&=\sum\limits_{q=1}^{n}\beta_q^{(p)}m_q \end{aligned}\right\}. \tag{191}\]
Die Quadratwurzeln sind dabei mit positiv reellem Teil zu nehmen.

Wählen wir die $z_1,\ldots z_n$, d. h. auch $u_1,\ldots u_n$ in \FR{0-185}{(185)} gleich Null, so erhalten wir zuerst aus Satz \Go{\Here-th-t-158}{158} die folgende Transformationsformel:

\AtKey{\Here-th-t-162}\emph{Satz 162. Für die durch \FR{0-185}{(185)} definierte Funktion gilt die Transformationsformel}
\FA{0-192}\[\vartheta(t,0,\omega;\mathfrak{f})=\frac{1}{N(\mathfrak{f})\,|\sqrt{d}|\,W(t,\omega)}\,\vartheta\left(\tau,0,\varkappa;\frac{1}{\mathfrak{f}\mathfrak{d}}\right), \tag{192}\]
\emph{wobei der Zusammenhang zwischen $t$, $\omega$ und $\tau$, $\varkappa$ durch \FR{0-191}{(191)} gegeben ist.}

Um das Verhalten der beiden hier auftretenden Thetareihen bei Annäherung an $t_1=t_2\cdots=t_n=0$ zu ermitteln, müssen wir das \Pg{238}Verhalten von $\vartheta(t,z,\omega;\mathfrak{f})$ an diesem Punkte kennen. Das wird bestimmt durch

\emph{Hilfssatz} a): Es seien $\sigma_1(t_1)$, $\sigma_2(t_2),\ldots\sigma_n(t_n)$ solche Funktionen resp. von $t_1,\ldots t_n$, daß $\sigma_{p+r_2}=\bar{\sigma}_p$ für $p=r_1+1,\ldots r_1+r_2$, und $\sigma_p$ reell für $p=1,2\ldots r_1$. Dann gilt, wenn die $t_1,\ldots t_n$ gleichzeitig gegen 0 konvergieren,
\[\lim\limits_{t=0}\sqrt{t_1t_2\ldots t_n}\,\vartheta(t,z,t\cdot\sigma;\mathfrak{f})=\frac{1}{N(\mathfrak{f})\,|\sqrt{d}|},\]
also unabhängig von den $z$, falls
\[\lim\limits_{t_p=0}\sigma_p(t_p)=0.\]

Zum Beweise haben wir auf die Reihe nur Satz \Go{\Here-th-t-158}{158} anzuwenden und den oben gefundenen Wert der Koeffizienten $a$ einzusetzen Es\Sic{75} ist nämlich danach, wenn wir an Stelle der $m_1,\ldots,m_n$ die Zahl $\lambda$ als Kennzeichen des einzelnen Gliedes wählen,
\FA{0-193}\[\vartheta(t,z,t\cdot\sigma;\mathfrak{f})=M\sum\limits_{\lambda\text{ in }\frac{1}{\mathfrak{f}\mathfrak{d}}}b(\lambda)e^{2\pi i\sum\limits_{p=1}^{n}\lambda^{(p)}z_p} \tag{193}\]
mit den Werten
\[\begin{aligned} M&=\frac{1}{N(\mathfrak{f})\,|\sqrt{d}|\,W(t,t\sigma)}\\ b(\lambda)&=\exp\left\{-\pi\sum\limits_{p=1}^{n}\frac{|\lambda^{(p)}|^2}{t_p(1+4|\sigma_p|^2)}-2\pi i\sum\limits_{p=1}^{n}\frac{\lambda^{(p)\,2}\bar{\sigma}_p}{t_p(1+4|\sigma_p|^2)}\right\}. \end{aligned}\]
Nun ist
\[\lim\limits_{t=0}\sqrt{t_1\ldots t_n}\cdot M=\frac{1}{N(\mathfrak{f})\,|\sqrt{d}|}\lim\limits_{t=0}\frac{\sqrt{t_1\ldots t_n}}{W(t,t\sigma)}=\frac{1}{N(\mathfrak{f})\,|\sqrt{d}|},\]
und wenn wir in der Reihe \FR{0-193}{(193)} das Glied mit $\lambda=0$ auf die andere Seite nehmen, ergibt sich die Ungleichung
\[|\vartheta(t,\ldots)-M|\leq M\Sic{76}\sum\limits_{\substack{\lambda\text{ in }\frac{1}{\mathfrak{f}\mathfrak{d}}\\ \lambda\neq 0}}\exp\left\{-\pi\sum\limits_{p=1}^{n}\frac{|\lambda^{(p)}|^2}{t_p(1+4|\sigma_p|^2)}\right\},\]
aus welcher dann wie im \Go{\Here-57}{vorigen Paragraphen} die Behauptung von Hilfssatz a) abzulesen ist.

Nun gelangen wir zur Gaußschen Summe, wenn wir in \FR{0-192}{(192)} $\omega$ gleich einer von 0 verschiedenen Zahl aus $k$ und $\mathfrak{f}=1$ nehmen: \Pg{239}
\[\omega=\frac{\mathfrak{b}}{\mathfrak{a}\mathfrak{d}},\quad(\mathfrak{a},\mathfrak{b})=1.\]
Es ist
\[\vartheta(t,0,\omega;1)=\sum\limits_{\varrho\text{ mod. }\mathfrak{a}}e^{2\pi iS(\varrho^2\omega)}\vartheta(t,\varrho,0;\mathfrak{a}).\]
Nach Hilfssatz a) wird also
\FA{0-194}\[\lim\limits_{t=0}\sqrt{t_1\ldots t_n}\,\vartheta(t,0,\omega;1)=\frac{C(\omega)}{N(\mathfrak{a})\,|\sqrt{d}|}. \tag{194}\]
Zur Untersuchung der rechten Seite von \FR{0-192}{(192)} führen wir ein ganzes Hilfsideal $\mathfrak{c}$ ein, so daß
\[\mathfrak{c}\cdot\mathfrak{d}=\delta\text{ eine Zahl in }k,\quad(\mathfrak{c},4\mathfrak{b})=1.\]
Es sei weiter
\[\mathfrak{b}_1\text{ der Nenner von }\frac{\mathfrak{a}}{4\mathfrak{b}}.\]
Nun folgt wieder unmittelbar aus der Definition der Thetareihen
\[\vartheta\left(\tau,0,\varkappa;\frac{1}{\mathfrak{d}}\right)=\vartheta\left(\frac{\tau}{|\delta^2|},0,\frac{\varkappa}{\delta^2};\mathfrak{c}\right)=\sum\limits_{\substack{\varrho\text{ mod. }\mathfrak{b}_1\\ \varrho\equiv 0\,(\mathfrak{c})}}\vartheta\left(\frac{\tau}{|\delta|^2},\varrho,\frac{\varkappa}{\delta^2};\mathfrak{b}_1\mathfrak{c}\right).\]
Nach \FR{0-191}{(191)} ist nun
\[\begin{aligned}{}&\varkappa^{(p)}=\frac{-\bar{\omega}^{(p)}}{t_p^2+4|\omega^{(p)}|^2}=-\frac{1}{4\omega^{(p)}}+\frac{t_p^2}{4\omega^{(p)}(t_p^2+4|\omega^{(p)}|^2)}\\ &\varkappa^{(p)}=-\frac{1}{4\omega^{(p)}}+\tau_p\sigma_p,\text{ wo }\sigma_p=\frac{t_p}{4\omega^{(p)}},\\ &\begin{aligned} \vartheta\left(\frac{\tau}{|\delta|^2},\varrho,\frac{\varkappa}{\delta^2};\mathfrak{b}_1\mathfrak{c}\right)&=\vartheta\left(\frac{\tau}{|\delta|^2},\varrho,\frac{-1}{4\omega\delta^2}+\frac{\tau\sigma}{\delta^2};\mathfrak{b}_1\mathfrak{c}\right)\\ &=e^{2\pi iS\left(\frac{-\varrho^2}{4\omega\delta^2}\right)}\vartheta\left(\frac{\tau}{|\delta|^2},\varrho,\frac{\tau\sigma}{\delta^2};\mathfrak{b}_1\mathfrak{c}\right). \end{aligned} \end{aligned}\]
Auf diese letzte Thetareihe ist wieder Hilfssatz a) anwendbar, wenn wir die $t$, d. h. $\tau$ gegen 0 konvergieren lassen, wo sich ergibt
\FA{0-195}\[\lim\limits_{t=0}\sqrt{\frac{\tau_1\ldots\tau_n}{N(\delta)^2}}\,\vartheta\left(\tau,0,\varkappa;\frac{1}{\mathfrak{d}}\right)=\frac{1}{N(\mathfrak{b}_1\mathfrak{c})\,|\sqrt{d}|}\sum\limits_{\substack{\varrho\text{ mod. }\mathfrak{b}_1\\ \varrho\equiv 0\,(\mathfrak{c})}}e^{-2\pi iS\left(\frac{\varrho^2}{4\omega\delta^2}\right)}. \tag{195}\]
Die letzte Summe ist wieder, wie am Schluß des \Go{\Here-57}{vorigen Paragraphen} bewiesen wurde, $C\left(\frac{-\gamma^2}{4\omega}\right)$, wo $\gamma$ eine beliebige Zahl aus $k$ ist, für welche
\FA{0-196}\[\mathfrak{d}\gamma\text{ ganz und zu }\mathfrak{b}_1\text{ teilerfremd ist.} \tag{196}\]
Die Gleichung \FR{0-195}{(195)} läßt sich dann schreiben
\FA{0-197}\[\lim\limits_{t=0}\sqrt{t_1\ldots t_n}\,\vartheta\left(\tau,0,\varkappa;\frac{1}{\mathfrak{d}}\right)=\left|\frac{N(2\omega)}{N(\mathfrak{b}_1)}\sqrt{d}\right|C\left(\frac{-\gamma^2}{4\omega}\right). \tag{197}\]
\Pg{240}Wenn wir endlich in der Transformationsformel \FR{0-192}{(192)} nach Multiplikation mit $\sqrt{t_1\ldots t_n}$ alle $t$ gegen Null streben lassen, und berücksichtigen, daß
\[\lim\limits_{t=0}W(t,\omega)=|\sqrt{N(2\omega)}|\,e^{-\frac{\pi i}{4}S(\operatorname{sgn}\omega)},\]
wo
\FA{0-198}\[S(\operatorname{sgn}\omega)=\operatorname{sgn}\omega^{(1)}+\cdots+\operatorname{sgn}\omega^{(r_1)},\ (=0,\text{ wenn }r_1=0), \tag{198}\]
so erhalten wir aus \FR{0-194}{(194)}, \FR{0-197}{(197)}:

\AtKey{\Here-th-t-163}\emph{Satz 163. Für Gaußsche Summen in $k$ besteht die Reziprozität}
\FA{0-199}\[\frac{C(\omega)}{|\sqrt{N(\mathfrak{a})}|}=\left|\frac{\sqrt{N(2\mathfrak{b})}}{N(\mathfrak{b}_1)}\right|e^{\frac{\pi i}{4}S(\operatorname{sgn}\omega)}\,C\left(\frac{-\gamma^2}{4\omega}\right). \tag{199}\]
\emph{Hierbei sind $\mathfrak{a}$, $\mathfrak{b}$ ganze teilerfremde Ideale, $\omega=\frac{\mathfrak{b}}{\mathfrak{a}\mathfrak{d}}$, $\mathfrak{b}_1$ ist der Nenner von $\frac{\mathfrak{a}}{4\mathfrak{b}}$, und $\gamma$ und $S(\operatorname{sgn}\omega)$ sind durch \FR{0-196}{(196)}, \FR{0-198}{(198)} erklärt.}

Diese Gleichung stimmt formal mit der am Schluß des \Go{\Here-57}{vorigen Paragraphen} überein, wo sie aber nur für total reelle Körper bewiesen wurde.\footnote{Ohne die Thetafunktionen, nur durch Benutzung des Cauchyschen Integralsatzes, hat \emph{L. J. Mordell} (1920) diese Reziprozitätsformel für quadratische Körper bewiesen: On the reciprocity formula for the Gauß’s sums in the quadratic field, Proc. of the London Mathem. Society, Ser. 2. Vol. 20 (4). Eine verwandte Formel findet sich schon bei \emph{A. Krazer}, Zur Theorie der mehrfachen Gaußschen Summen, Weber-Festschrift (1912).}

\setcounter{footnote}{0}\PaperStart{59}{§ 58. Die Vorzeichenbestimmung der Gaußschen Summen im rationalen Zahlkörper}
\SecTitle{§~58.}{Die Vorzeichenbestimmung der Gaußschen Summen im rationalen Zahlkörper.}

Die Formel \FR{0-199}{(199)} ermöglicht uns nun schon die Wertbestimmung der Gaußschen Summen. Wir wollen in diesem Paragraphen jetzt diese Bestimmung für den rationalen Zahlkörper vornehmen und damit die am Schluß von \Go{\Here-53}{§ 52}, Satz \Go{\Here-th-t-152}{152} aufgeworfene Frage erledigen.

Die Differente von $k(1)$ ist 1.

Wenn also $a$, $b$ teilerfremde ganze rationale Zahlen sind, so ist
\[C\left(\frac{b}{a}\right)=\sum\limits_{n\text{ mod. }a}e^{2\pi i\frac{n^2b}{a}}.\]
Für ungerade $a$ sagt die Reziprozitätsformel Satz \Go{\Here-th-t-163}{163} \Pg{241}
\[\begin{gathered} \frac{C\left(\frac{1}{a}\right)}{|\sqrt{a}|} = \frac{e^{\frac{\pi i}{4}\operatorname{sgn} a}}{2|\sqrt{2}|}\, C\left(\frac{-a}{4}\right) = \frac{e^{\frac{\pi i}{4}\operatorname{sgn} a}}{2\sqrt{2}} \sum\limits_{a\;\mathrm{mod.}\;4}\Sic{77} e^{-2\pi i\frac{n^2 a}{4}} \\ C\left(\frac{-a}{4}\right) = 2\left(1 + e^{-\frac{\pi i}{2}a}\right) = 2(1 + (-i)^a) = 2(1 - i^a) \\ e^{\frac{\pi i}{4}\operatorname{sgn} a} = \frac{\sqrt{2}}{2}(1 + i \operatorname{sgn} a) \\ \frac{C\left(\frac{1}{a}\right)}{|\sqrt{a}|} = \frac{1}{2}(1 + i \operatorname{sgn} a)(1 - i^a) = \left\{ \begin{aligned}{}&1, \text{ wenn } a > 0, a \equiv 1(4) \\ &i, \text{ wenn } a > 0, a \equiv 3(4) \end{aligned} \right. \\ C\left(\frac{1}{a}\right) = \sqrt{(-1)^{\frac{a-1}{2}} a}, \quad \text{für} \quad a > 0, \end{gathered}\]
wo die Wurzel positiv bzw. positiv imaginär zu nehmen ist. Andererseits ist für Primzahlen $a$ nach \FR{0-171}{(171)}, \Go{\Here-p-223}{Seite 223}
\[C\left(\frac{1}{|a|}\right) = \sum\limits_{n\;\mathrm{mod.}\;a} \left(\frac{n}{a}\right) e^{2\pi i\frac{n}{|a|}}.\]
Für eine ungerade Diskriminante $a = d$ ist aber nach \FR{0-127}{(127)}
\[\left(\frac{n}{a}\right) = \left(\frac{a}{n}\right) \quad \text{für} \quad n > 0.\]
Also ist für ungerade Primzahldiskriminanten $a$
\[\sum\limits_{n=1}^{|a|-1} \left(\frac{a}{n}\right) e^{2\pi i\frac{n}{|a|}} = (\operatorname{sgn} a)^{\frac{|a|-1}{2}} \Sic{78}\sqrt{(-1)^{\frac{|a|-1}{2}} |a|} = \sqrt{a},\]
wo die Wurzel positiv bzw. positiv imaginär zu nehmen ist.

Für ungerade Körperdiskriminanten $d$ ist daher die Gaußsche Summe $G(1, d)$ aus \Go{\Here-53}{§ 52}, Gl. \FR{0-150}{(150)}
\FA{0-200}\[G(1, d) = \sqrt{d}, \quad \text{wenn } d \text{ eine ungerade Primzahl,} \tag{200}\]
mit $\sqrt{d}$ gleich einer positiven oder positiv imaginären Größe.

Sind nun weiter $d_1, d_2$ zwei ungerade teilerfremde Diskriminanten so ist nach \Go{\Here-53}{§ 52}
\[\begin{gathered} G(1, d_1 d_2) = \sum\limits_{n\;\mathrm{mod.}\;d_1 d_2} \left(\frac{n}{d_1}\right) \left(\frac{n}{d_2}\right) e^{2\pi i\frac{n}{|d_1 d_2|}} \\ = \left(\frac{|d_2|}{d_1}\right) \left(\frac{|d_1|}{d_2}\right) G(1, d_1) G(1, d_2) = (-1)^{\frac{\operatorname{sgn} d_1 - 1}{2} \frac{\operatorname{sgn} d_2 - 1}{2}} G(1, d_1) G(1, d_2). \end{gathered}\]
Hieraus folgt, daß, wenn \FR{0-200}{(200)} für zwei ungerade teilerfremde Diskriminanten $d_1, d_2$ gilt, sie auch für das Produkt richtig ist. Mithin gilt \FR{0-200}{(200)} für jede ungerade Diskriminante.

\Pg{242}Schließlich sind noch $G(1, -4)$ und $G(1, \pm 8)$ zu berechnen. Wir finden
\FA{0-201}\[G(1, -4) = 2i, \quad G(1, 8) = 2|\sqrt{2}|, \quad G(1, -8) = 2i|\sqrt{2}|. \tag{201}\]
Ist endlich $u$ eine ungerade Diskriminante, $q$ eine Diskriminante ohne ungeraden Primfaktor, so ist wieder nach \FR{0-152}{(152)}, \FR{0-153}{(153)} in \Go{\Here-53}{§ 52}
\[\begin{aligned} G(1, qu) &= \left(\frac{q}{u}\right) \left(\frac{u}{q}\right) G(1, q)\, G(1, u) \\ &= (-1)^{\frac{\operatorname{sgn} q - 1}{2} \cdot \frac{\operatorname{sgn} u - 1}{2}} G(1, q)\, G(1, u), \end{aligned}\]
woraus endlich mit den Werten \FR{0-201}{(201)} folgt:

\AtKey{\Here-th-t-164}\emph{Satz 164. Die Gaußschen Summen $G(1, d)$ für die Diskriminante $d$ eines quadratischen Zahlkörpers haben den Wert}
\[G(1, d) = \sqrt{d}, \text{ \emph{mit positiver bzw. positiv imaginärer Wurzel.}}\]
Der Zahlfaktor $\varrho$ in der Klassenzahlformel von Satz \Go{\Here-th-t-152}{152} hat daher, wie dort schon angegeben wurde, den Wert $+1$.

\setcounter{footnote}{0}\PaperStart{60}{§ 59. Das quadratische Reziprozitätsgesetz und der erste Teil der Ergänzungssätze}
\SecTitle{§~59.}{Das quadratische Reziprozitätsgesetz und der erste Teil der Ergänzungssätze.}

Nunmehr gehen wir zur Herleitung des quadratischen Reziprozitätsgesetzes für einen beliebigen algebraischen Zahlkörper aus der Formel \FR{0-199}{(199)} über. Wir definieren zunächst:

Eine ganze Zahl in $k$ heißt \textbf{primär}, wenn sie ungerade und dem Quadrat einer Zahl aus $k$ nach dem Modul 4 kongruent ist.

Eine Zahl $\alpha$ in $k$ heißt \textbf{\Example{104}total positiv}, wenn unter ihren Konjugierten die $r_1$ Zahlen $\alpha^{(1)}, \ldots \alpha^{(r_1)}$ positiv sind.

Wenn alle konjugierten Körper zu $k$ nicht reell sind ($r_1 = 0$), so heißt also jede Zahl in $k$ total positiv. Auch darf man nicht übersehen, daß die Aussage „$\alpha$ ist total positiv“ erst in bezug auf einen gegebenen Körper, welcher $\alpha$ enthält, einen Sinn hat. Z. B. ist $-1$ in $k(1)$ nicht total positiv, wohl aber im Körper $k(i)$.

Um den einfachen Grundgedanken unseres Beweises zu erläutern, machen wir nun \emph{zuerst die vereinfachende Annahme}, daß die Differente $\mathfrak{d}$ des Körpers $k$ ein Hauptideal (im weitesten Sinne) ist, d. h. es gebe eine Zahl $\delta$ in $k$, so daß
\[(\delta) = \mathfrak{d}.\]

Nun seien $\alpha, \beta$ zwei ganze ungerade teilerfremde Zahlen. Wir setzen in \FR{0-199}{(199)} \Pg{243}
\[\omega = \frac{1}{\alpha\beta\delta}, \quad \gamma = \frac{1}{\delta}, \quad \mathfrak{a} = \alpha\beta, \quad \mathfrak{b} = 1, \quad \mathfrak{b}_1 = 4\]
\[\frac{C\left(\frac{1}{\alpha\beta\delta}\right)}{|\sqrt{N(\alpha\beta)}|} = \frac{e^{\frac{\pi i}{4} S(\operatorname{sgn} \alpha\beta\delta)}}{|\sqrt{N(8)}|} \, C\left(\frac{-\alpha\beta}{4\delta}\right).\]
Überdies ist nach \FR{0-169}{(169)} und Satz \Go{\Here-th-t-155}{155}
\[C\left(\frac{1}{\alpha\beta\delta}\right) = \left(\frac{\alpha}{\beta}\right) \left(\frac{\beta}{\alpha}\right) C\left(\frac{1}{\alpha\delta}\right) C\left(\frac{1}{\beta\delta}\right).\]
Nehmen wir nun an (was nachher allgemein bewiesen wird), daß alle Gaußschen Summen mit ungeradem Nenner und auch alle mit dem Nenner 4 von 0 verschieden sind, so können wir auf jede der drei vorkommenden Summen die Reziprozitätsformel anwenden und erhalten
\FA{0-202}\[\left(\frac{\alpha}{\beta}\right) \cdot \left(\frac{\beta}{\alpha}\right) = e^{\frac{\pi i}{4} S(\operatorname{sgn} \alpha\beta\delta - \operatorname{sgn} \alpha\delta - \operatorname{sgn} \beta\delta)} \, \frac{C\left(\frac{-\alpha\beta}{4\delta}\right) \sqrt{N(8)}}{C\left(\frac{-\alpha}{4\delta}\right) C\left(\frac{-\beta}{4\delta}\right)}. \tag{202}\]

Ist nun mindestens eine der beiden Zahlen $\alpha, \beta$, etwa $\alpha$ primär, so ist nach \FR{0-168}{(168)}
\[C\left(\frac{-\alpha}{4\delta}\right) = C\left(\frac{-1}{4\delta}\right), \quad C\left(\frac{-\alpha\beta}{4\delta}\right) = C\left(\frac{-\beta}{4\delta}\right),\]
und aus \FR{0-202}{(202)} folgt für $\alpha\beta = 1$
\[\frac{C\left(\frac{-1}{4\delta}\right)}{\sqrt{N(8)}} = e^{-\frac{\pi i}{4} S(\operatorname{sgn} \delta)}.\]
So erhalten wir
\[\left(\frac{\alpha}{\beta}\right) \cdot \left(\frac{\beta}{\alpha}\right) = e^{\frac{\pi i}{4} S(\operatorname{sgn} \alpha\beta\delta - \operatorname{sgn} \alpha\delta - \operatorname{sgn} \beta\delta + \operatorname{sgn} \delta)}.\]
Es ist aber für reelle $\alpha, \beta, \delta$
\[\operatorname{sgn} \alpha\beta\delta - \operatorname{sgn} \alpha\delta - \operatorname{sgn} \beta\delta + \operatorname{sgn} \delta = (\operatorname{sgn} \alpha - 1)(\operatorname{sgn} \beta - 1) \cdot \operatorname{sgn} \delta \equiv 0 \pmod{4}\]
daher
\[\left(\frac{\alpha}{\beta}\right) \cdot \left(\frac{\beta}{\alpha}\right) = (-1)^{\sum\limits_{p=1}^{r_1} \frac{\operatorname{sgn} \alpha^{(p)} - 1}{2} \cdot \frac{\operatorname{sgn} \beta^{(p)} - 1}{2}}.\]
Und dies ist das \emph{quadratische Reziprozitätsgesetz} für zwei ungerade teilerfremde Zahlen, von denen mindestens eine primär ist.

Wir lassen nun jede besondere Annahme über denen Körper\Sic{79} $k$ fallen. \emph{Der allgemeine Fall, daß die Differente von $k$ kein Haupt\Pg{244}ideal ist}, wird dadurch formal komplizierter, daß wir noch akzessorische Hilfsideale in den Beweis hineinziehen müssen.

\emph{Hilfssatz} a): Alle Gaußschen Summen, die zu ungeraden Nennern gehören, sind von Null verschieden.

Ist nämlich $C(\omega)$ eine Summe, zum ungeraden Nenner $\mathfrak{a}$ gehörig, so erhält man alle Summen vom Nenner $\mathfrak{a}$ in der Gestalt $C(\varkappa\omega)$, wo $\varkappa$ ein reduziertes Restsystem $\;\mathrm{mod}\;\mathfrak{a}$ durchläuft. Denn gehört $C(\omega_1)$ auch zum Nenner $\mathfrak{a}$, so läßt sich die ganze Zahl $\varkappa$ so bestimmen, daß $\mathfrak{d}(\varkappa\omega - \omega_1)$ ein ganzes Ideal ist, und hierfür ist nach \FR{0-168}{(168)} $C(\varkappa\omega) = C(\omega_1)$. $C(\varkappa\omega)$ unterscheidet sich aber nach Satz \Go{\Here-th-t-155}{155} von $C(\omega)$ nur um den Faktor $\pm 1$. Also genügt es, das Nichtverschwinden einer einzigen Gaußschen Summe, die zu dem Nenner $\mathfrak{a}$ gehört, nachzuweisen.

Man wähle zu $\mathfrak{a}$ ein ganzes ungerades, zu $\mathfrak{a}$ teilerfremdes Ideal $\mathfrak{c}$, so daß
\[\mathfrak{a}\mathfrak{c}\mathfrak{d} = \varkappa \quad \text{eine ganze Zahl in } k.\]
Die Summe $C\left(\frac{1}{4\varkappa}\right)$ läßt sich nach \FR{0-169}{(169)} als Produkt von drei Gaußschen Summen, resp. zu den Nennern 4, $\mathfrak{a}$, $\mathfrak{c}$ darstellen. Folglich ist es zum Beweise unseres Hilfssatzes ausreichend zu zeigen, daß $C\left(\frac{1}{4\varkappa}\right) \neq 0$. Dies aber folgt aus \FR{0-199}{(199)} für $\omega = \frac{1}{4\varkappa}$, da die Summe rechts zum Nenner 1 gehört, also $= 1$ ist.

\emph{Hilfssatz} b): Jede Gaußsche Summe, die zum Nenner 4 gehört, ist $\neq 0$.

Denn sei $\mathfrak{a}$ ein ungerades Ideal, so daß $\mathfrak{a}\mathfrak{d}$ eine Zahl $\varkappa$ ist. Für jede ungerade ganze Zahl $\mu$ ist dann nach Hilfssatz a) $C\left(\frac{1}{\mu\varkappa}\right) \neq 0$; nach \FR{0-199}{(199)} ist daher auch
\[C\left(\frac{-\gamma^2\varkappa\mu}{4}\right) \neq 0.\]
Ist aber $\varphi$ irgendeine Körperzahl, so daß $\mathfrak{d}\varphi$ den Nenner 4 hat, so gibt es ein ganzes ungerades $\mu$, wofür
\[\mathfrak{d}\left(\varphi + \frac{\gamma^2\varkappa\mu}{4}\right) \quad \text{ein ganzes Ideal;}\]
wegen
\[C(\varphi) = C\left(\frac{-\gamma^2\varkappa\mu}{4}\right)\]
ist daher auch $C(\varphi) \neq 0$.

Nunmehr seien $\alpha, \beta$ ganze ungerade teilerfremde Zahlen in $k$. Es sei \Pg{245}
\[\omega = \frac{\mathfrak{b}}{\mathfrak{d}}, \text{ wo } \mathfrak{b} \text{ ganz, ungerade und zu } \alpha\beta \text{ teilerfremd.}\]
Nach \FR{0-169}{(169)} und Satz \Go{\Here-th-t-155}{155} ist
\[C\left(\frac{\omega}{\alpha \cdot \beta}\right) = C\left(\frac{\beta\omega}{\alpha}\right) \cdot C\left(\frac{\alpha\omega}{\beta}\right) = \left(\frac{\alpha}{\beta}\right) \left(\frac{\beta}{\alpha}\right) C\left(\frac{\omega}{\alpha}\right) C\left(\frac{\omega}{\beta}\right)\]
\FA{0-203}\[\left(\frac{\alpha}{\beta}\right) \cdot \left(\frac{\beta}{\alpha}\right) = \frac{C\left(\frac{\omega}{\alpha}\right) C\left(\frac{\omega}{\beta}\right)}{C\left(\frac{\omega}{\alpha\beta}\right)}. \tag{203}\]
Auf jede dieser drei Summen werde nun Satz \Go{\Here-th-t-163}{163} angewandt. Dabei ist $\mathfrak{b}_1 = 4\mathfrak{b}$ und
\[\frac{C\left(\frac{\omega}{\alpha}\right) \cdot C\left(\frac{\omega}{\beta}\right)}{C\left(\frac{\omega}{\alpha\beta}\right)} = \frac{1}{|\sqrt{N(8\mathfrak{b})}|} \, \frac{C\left(\frac{-\gamma^2\alpha}{4\omega}\right) C\left(\frac{-\gamma^2\beta}{4\omega}\right)}{C\left(\frac{-\gamma^2\alpha\beta}{4\omega}\right)} \cdot e^{\frac{\pi i}{4} S(\operatorname{sgn} \omega\alpha + \operatorname{sgn} \omega\beta - \operatorname{sgn} \omega\alpha\beta)}.\]
Hier drücken wir $\sqrt{N(8\mathfrak{b})}$ wieder durch eine Gaußsche Summe aus, indem wir in dieser Gleichung $\alpha = \beta = 1$ nehmen, wodurch die linke Seite 1 wird, und durch Einsetzen ergibt sich
\FA{0-204}\[\frac{C\left(\frac{\omega}{\alpha}\right) C\left(\frac{\omega}{\beta}\right)}{C\left(\frac{\omega}{\alpha\beta}\right)} = v(\alpha, \beta) \frac{C\left(\frac{-\gamma^2\alpha}{4\omega}\right) C\left(\frac{-\gamma^2\beta}{4\omega}\right)}{C\left(\frac{-\gamma^2\alpha\beta}{4\omega}\right) C\left(\frac{-\gamma^2}{4\omega}\right)}, \tag{204}\]
worin nun
\[v(\alpha, \beta) = e^{\frac{\pi i}{4} S(\operatorname{sgn} \omega\alpha + \operatorname{sgn} \omega\beta - \operatorname{sgn} \omega\alpha\beta - \operatorname{sgn} \omega)}\]
von $\omega$ ganz unabhängig ist, da für reelle $\omega, \alpha, \beta$
\[\operatorname{sgn} \omega\alpha + \operatorname{sgn} \omega\beta - \operatorname{sgn} \omega\alpha\beta - \operatorname{sgn} \omega = -\operatorname{sgn} \omega (\operatorname{sgn} \alpha - 1)(\operatorname{sgn} \beta - 1)\]
durch 4 teilbar ist und folglich
\FA{0-205}\[v(\alpha, \beta) = (-1)^{\sum\limits_{p=1}^{r_1} \frac{\operatorname{sgn} \alpha^{(p)} - 1}{2} \, \frac{\operatorname{sgn} \beta^{(p)} - 1}{2}}. \tag{205}\]
Die Abhängigkeit der rechten Seite in \FR{0-204}{(204)} von dem akzessorischen $\omega$ machen wir dadurch übersichtlicher, daß wir jede der Gaußschen Summen vom Nenner $4\mathfrak{b}$ in zwei vom Nenner 4 bzw. $\mathfrak{b}$ zerspalten. Man stelle nämlich $\gamma$ als Quotienten ganzer Ideale dar, etwa
\[\gamma = \frac{\mathfrak{c}}{\mathfrak{d}}, \quad \text{wo } (\mathfrak{c}, 4\mathfrak{b}) = 1,\]
und wähle ein ganzes Hilfsideal $\mathfrak{m}$, so daß \Pg{246}
\[\mathfrak{b}\mathfrak{m} = \mu \text{ ungerade;} \quad \mu\frac{\gamma^2}{\omega} = \frac{\mathfrak{m}\mathfrak{c}^2}{\mathfrak{d}} \quad \text{werde} = \varkappa \text{ gesetzt.}\]
Nach \FR{0-169}{(169)} und Satz \Go{\Here-th-t-155}{155} ist dann
\[C\left(\frac{-\gamma^2\alpha}{4\omega}\right) = C\left(\frac{-\varkappa\alpha}{4\mu}\right) = C\left(\frac{-\varkappa\mu\alpha}{4}\right) \cdot C\left(\frac{-4\varkappa\alpha}{\mu}\right) = \left(\frac{\alpha}{\mathfrak{b}}\right) C\left(\frac{-\varkappa\mu\alpha}{4}\right) C\left(-\frac{4\varkappa}{\mu}\right),\]
und drei weitere Gleichungen ergeben sich, wenn wir hierin $\alpha$ durch $1, \beta, \alpha\beta$ ersetzen. Ferner ist $\varkappa\mu = \omega\sigma^2$, wo $\sigma = \mathfrak{m}\mathfrak{c}$ eine ganze Zahl ist. In den Summen mit dem Nenner 4 darf also $\varkappa\mu$ durch $\omega$ ersetzt werden. So ergibt sich schließlich aus \FR{0-203}{(203)}, \FR{0-204}{(204)}
\FA{0-206}\[\left(\frac{\alpha}{\beta}\right) \cdot \left(\frac{\beta}{\alpha}\right) = v(\alpha, \beta) \cdot \frac{C\left(\frac{-\omega\alpha}{4}\right) C\left(\frac{-\omega\beta}{4}\right)}{C\left(\frac{-\omega}{4}\right) \cdot C\left(\frac{-\omega\alpha\beta}{4}\right)}, \tag{206}\]
worin $\omega$ nun eine beliebige Körperzahl ist, wofür $\mathfrak{d}\omega$ ganz und ungerade.

Setzen wir hier voraus, daß mindestens eine der beiden Zahlen $\alpha, \beta$ primär ist, etwa $\alpha$, so ist nach \FR{0-168}{(168)}
\[C\left(\frac{-\omega\alpha\beta}{4}\right) = C\left(\frac{-\omega\beta}{4}\right); \quad C\left(\frac{-\omega\alpha}{4}\right) = C\left(\frac{-\omega}{4}\right),\]
und daraus folgt

\AtKey{\Here-th-t-165}\emph{Satz 165. \textbf{(Quadratisches Reziprozitätsgesetz):} Für zwei ungerade teilerfremde ganze Zahlen $\alpha, \beta$, von denen mindestens eine primär ist, gilt}
\[\left(\frac{\alpha}{\beta}\right) \cdot \left(\frac{\beta}{\alpha}\right) = (-1)^{\sum\limits_{p=1}^{r_1} \frac{\operatorname{sgn} \alpha^{(p)} - 1}{2} \cdot \frac{\operatorname{sgn} \beta^{(p)} - 1}{2}}.\]

Die Einheit rechts ist sicher $+1$, wenn mindestens eine der beiden Zahlen $\alpha, \beta$ total positiv ist.

Hieraus schließen wir insbesondere für die Restcharaktere von gewissen ausgezeichneten Zahlen: Es sei $\beta$ eine Einheit oder das Quadrat eines ungeraden Ideals, so ist jedenfalls $\left(\frac{\alpha}{\beta}\right) = +1$ nach Definition für jedes ungerade teilerfremde $\alpha$. Wählen wir nun $\alpha$ so, daß
\[\alpha = \mathfrak{a}\mathfrak{c}^2 \quad \text{und } \alpha \text{ total positiv und primär,}\]
so ist nach Satz \Go{\Here-th-t-165}{164}\Sic{80}
\[\left(\frac{\beta}{\mathfrak{a}}\right) = \left(\frac{\beta}{\alpha}\right) = \left(\frac{\alpha}{\beta}\right) = +1.\]
d. h.

\AtKey{\Here-th-t-166}\Pg{247}\emph{Satz 166. Jedes ungerade Ideal $\mathfrak{a}$, welches durch Multiplikation mit einem Idealquadrat zu einer total positiven primären Zahl gemacht werden kann, hat die Eigenschaft:}
\[\left(\frac{\varepsilon}{\mathfrak{a}}\right) = +1\]
\emph{für alle Einheiten und Idealquadrate $\varepsilon$, soweit sie zu $\mathfrak{a}$ teilerfremd sind.}

Daß dieser Satz auch umkehrbar ist, wird erst im nächsten Paragraphen bewiesen werden.

Die Gl. \FR{0-206}{(206)} gibt übrigens in jedem Falle den Wert von $\left(\frac{\alpha}{\beta}\right)\left(\frac{\beta}{\alpha}\right)$, wenn $\alpha$, $\beta$ ungerade nicht primäre Zahlen sind. Setzen wir mit festem $\omega$
\[r(\alpha) = \frac{C\left(\frac{\omega}{4}\alpha\right)}{C\left(\frac{\omega}{4}\right)},\]
so ist
\[r(\alpha_1) = r(\alpha_2), \quad \text{wenn } \alpha_1 \equiv \alpha_2 \xi^2 \pmod{4}\]
für irgendein ungerades $\xi$; und \FR{0-206}{(206)} geht über in
\FA{0-207}\[\left(\frac{\alpha}{\beta}\right) \cdot \left(\frac{\beta}{\alpha}\right) = v(\alpha, \beta) \frac{r(\alpha) r(\beta)}{r(\alpha\beta)}, \tag{207}\]
gültig für alle ungeraden teilerfremden $\alpha$, $\beta$.

Der zweite Ergänzungssatz bezieht sich auf den Fall, daß die eine der Zahlen $\alpha$, $\beta$ nicht mehr ungerade ist.

Es sei die ganze Zahl $\lambda$ in zwei solche Idealfaktoren $\mathfrak{l} \cdot \mathfrak{r}$ zerlegt, daß $\mathfrak{r}$ ungerade ist, während $\mathfrak{l}$ keinen ungeraden Primfaktor enthält.
\[\lambda = \mathfrak{l}\mathfrak{r}, \quad (2, \mathfrak{r}) = 1.\]
$\alpha$ sei eine zu $\lambda$ teilerfremde ungerade Zahl, $\omega = \frac{\mathfrak{b}}{\mathfrak{d}}$, $(\mathfrak{b}, 2\alpha\lambda) = 1$. Aus der nach Satz \Go{\Here-th-t-155}{155} richtigen Gleichung
\[C\left(\frac{\lambda\omega}{\alpha}\right) = \left(\frac{\lambda}{\alpha}\right) C\left(\frac{\omega}{\alpha}\right)\]
schließen wir unter Anwendung der Reziprozität \FR{0-199}{(199)}
\FA{0-208}\[\left(\frac{\lambda}{\alpha}\right) = \frac{C\left(\frac{\lambda\omega}{\alpha}\right)}{C\left(\frac{\omega}{\alpha}\right)} = \frac{C\left(\frac{-\gamma^2\alpha}{4\omega\lambda}\right)}{C\left(\frac{-\gamma^2\alpha}{4\omega}\right)} \cdot \frac{e^{\frac{\pi i}{4} S(\operatorname{sgn} \lambda\omega\alpha - \operatorname{sgn} \omega\alpha)}}{|\sqrt{N(\lambda)}|} \tag{208}\]
insbesondere hieraus für $\alpha = 1$ \Pg{248}
\FA{0-209}\[1 = \frac{C\left(\frac{-\gamma^2}{4\omega\lambda}\right)}{C\left(\frac{-\gamma^2}{4\omega}\right)} \frac{e^{\frac{\pi i}{4} S(\operatorname{sgn} \lambda\omega - \operatorname{sgn} \omega)}}{|\sqrt{N(\lambda)}|}. \tag{209}\]
Nun ist wie im vorhergehenden Beweis, weil $4\lambda$ und $\mathfrak{b}$ teilerfremd sind,
\[\begin{aligned} C\left(\frac{-\gamma^2\alpha}{4\omega\lambda}\right) &= C\left(\frac{-\varkappa\mu\alpha}{4\lambda}\right) C\left(\frac{-4\lambda\varkappa\alpha}{\mu}\right) = \left(\frac{\alpha}{\mathfrak{b}}\right) C\left(\frac{-4\lambda\varkappa}{\mu}\right) C\left(\frac{-\varkappa\mu\alpha}{4\lambda}\right), \\ C\left(\frac{-\gamma^2\alpha}{4\omega}\right) &= \phantom{C\left(\frac{-\varkappa\mu\alpha}{4\lambda}\right) C\left(\frac{-4\lambda\varkappa\alpha}{\mu}\right) = {}} \left(\frac{\alpha}{\mathfrak{b}}\right) C\left(\frac{-4\varkappa}{\mu}\right) \; C\left(\frac{-\varkappa\mu\alpha}{4}\right) \end{aligned}\]
und wieder speziell für $\alpha = 1$, wenn wir dividieren,
\[\frac{C\left(\frac{-\gamma^2}{4\omega\lambda}\right)}{C\left(\frac{-\gamma^2}{4\omega}\right)} = \frac{C\left(\frac{-4\lambda\varkappa}{\mu}\right)}{C\left(\frac{-4\varkappa}{\mu}\right)} \cdot \frac{C\left(\frac{-\varkappa\mu}{4\lambda}\right)}{C\left(\frac{-\varkappa\mu}{4}\right)}\]
\FA{0-210}\[\frac{C\left(\frac{-\gamma^2\alpha}{4\omega\lambda}\right)}{C\left(\frac{-\gamma^2\alpha}{4\omega}\right)} = \frac{C\left(\frac{-\gamma^2}{4\omega\lambda}\right)}{C\left(\frac{-\gamma^2}{4\omega}\right)} \cdot \frac{C\left(\frac{-\varkappa\mu\alpha}{4\lambda}\right) C\left(\frac{-\varkappa\mu}{4}\right)}{C\left(\frac{-\varkappa\mu}{4\lambda}\right) C\left(\frac{-\varkappa\mu\alpha}{4}\right)} \tag{210}\]
wobei wir zuletzt noch $\varkappa\mu$ durch $\omega$ ersetzen können. Indem wir \FR{0-210}{(210)} durch \FR{0-209}{(209)} dividieren und \FR{0-208}{(208)} anwenden, finden wir
\FA{0-211}\[\left(\frac{\lambda}{\alpha}\right) = v(\alpha, \lambda) \cdot \frac{C\left(\frac{-\omega\alpha}{4\lambda}\right) C\left(\frac{-\omega}{4}\right)}{C\left(\frac{-\omega}{4\lambda}\right) C\left(\frac{-\omega\alpha}{4}\right)}. \tag{211}\]
Die Gaußschen Summen mit dem Nenner $4\lambda = 4\mathfrak{l}\mathfrak{r}$ lassen sich aber wieder nach \FR{0-169}{(169)} auf solche vom Nenner $4\mathfrak{l}$ und $\mathfrak{r}$ zurückführen Dann\Sic{81} wählen wir Hilfsideale $\mathfrak{m}$, $\mathfrak{n}$, welche ungerade und zu $\mathfrak{r}\alpha$ prim sind und wofür
\[\lambda_1 = \mathfrak{l}\mathfrak{m}, \quad \varrho = \mathfrak{r}\mathfrak{n}, \quad \sigma = \frac{\lambda_1\varrho}{\lambda} = \mathfrak{m}\mathfrak{n},\]
so ist
\[\begin{gathered} C\left(\frac{-\omega\alpha}{4\lambda}\right) = C\left(\frac{-\omega\sigma\alpha}{4\lambda_1\varrho}\right) = C\left(\frac{-\omega\sigma\varrho\alpha}{4\lambda_1}\right) \cdot C\left(\frac{-4\lambda_1\omega\sigma\alpha}{\varrho}\right) \\ = \left(\frac{\alpha}{\mathfrak{r}}\right) C\left(\frac{-\omega\sigma\varrho\alpha}{4\lambda_1}\right) C\left(\frac{-4\lambda_1\omega\sigma}{\varrho}\right) = \left(\frac{\alpha}{\mathfrak{r}}\right) C\left(\frac{-\omega\varrho^2\alpha}{4\lambda}\right) C\left(\frac{-4\lambda_1\omega\sigma}{\varrho}\right). \end{gathered}\]
Setzen wir endlich hierin $\alpha = 1$ und tragen die Resultate in \FR{0-211}{(211)} ein, so erhalten wir
\[\left(\frac{\lambda}{\alpha}\right)\left(\frac{\alpha}{\mathfrak{r}}\right) = v(\alpha, \lambda) \cdot \frac{C\left(\frac{-\omega\varrho^2\alpha}{4\lambda}\right) C\left(\frac{-\omega}{4}\right)}{C\left(\frac{-\omega\varrho^2}{4\lambda}\right) C\left(\frac{-\omega\alpha}{4}\right)}.\]
\Pg{249}$\varrho$ ist hierbei eine beliebige ungerade, durch $\mathfrak{r}$ teilbare Zahl. Diese letzten Summen hängen nur noch von dem Verhalten von $\alpha$ mod. $4\mathfrak{l}$ ab. Wählen wir insbesondere $\alpha$ als quadratischen Rest mod. $4\mathfrak{l}$, so ergibt sich

\AtKey{\Here-th-t-167}\emph{Satz 167. Ist $\mathfrak{l}$ ein ganzes Ideal ohne ungeraden Primfaktor, $\lambda$ eine ganze Zahl mit der Zerlegung $\lambda = \mathfrak{l}\mathfrak{r}$, wo $\mathfrak{r}$ ein ganzes ungerades Ideal, so gilt}
\[\left(\frac{\lambda}{\alpha}\right)\left(\frac{\alpha}{\mathfrak{r}}\right) = (-1)^{\sum\limits_{p=1}^{r_1} \frac{\operatorname{sgn} \alpha^{(p)} - 1}{2} \frac{\operatorname{sgn} \lambda^{(p)} - 1}{2}}.\]
\emph{wenn die ungerade Zahl $\alpha$ quadratischer Rest mod. $4\mathfrak{l}$ und zu $\lambda$ teilerfremd ist.}

\setcounter{footnote}{0}\PaperStart{61}{§ 60. Relativquadratische Körper und Anwendungen auf die Theorie der quadratischen Reste}
\SecTitle{§~60.}{\Example{96}Relativquadratische Körper und Anwendungen auf die Theorie der quadratischen Reste.}

Wir betrachten jetzt den Körper $K = K(\sqrt{\mu}, k)$, welcher durch die Quadratwurzel aus einer Zahl $\mu$ in $k$ relativ zu $k$ erzeugt wird. Für ihn gelten die Sätze aus \Go{\Here-40}{§ 39} mit $l = 2$. Es ist zweckmäßig, einen Restcharakter einzuführen, welcher etwas von dem quadratischen Restsymbol abweicht.

Definition: Für ein beliebiges Primideal $\mathfrak{p}$ in $k$ werde gesetzt
\[Q(\mu, \mathfrak{p}) = \left\{ \begin{array}{rl} 1, & \text{wenn } \mathfrak{p} \text{ in } K(\sqrt{\mu}, k) \text{ in zwei verschiedene Faktoren zerfällt,} \\ -1, & \text{wenn } \mathfrak{p} \text{ in } K(\sqrt{\mu}, k) \text{ unzerlegt bleibt,} \\ 0, & \text{wenn } \mathfrak{p} \text{ in } K(\sqrt{\mu}, k) \text{ das Quadrat eines Primideals wird.} \end{array} \right.\]
Nach den Ergebnissen von \Go{\Here-40}{§ 39} ist dadurch $Q(\mu, \mathfrak{p})$ für alle Primideale definiert, wenn $\mu$, aber nicht $\sqrt{\mu}$ zu $k$ gehört. Überdies ist
\FA{0-212}\[Q(\mu, \mathfrak{p}) = \left(\frac{\mu}{\mathfrak{p}}\right), \text{ wenn } \mathfrak{p} \text{ ungerade und nicht in } \mu \text{ aufgeht.} \tag{212}\]
\[Q(\mu\alpha^2, \mathfrak{p}) = Q(\mu, \mathfrak{p}) \text{ für jedes } \alpha \neq 0 \text{ in } k.\]

Wir setzen ferner für beliebige ganze Ideale $\mathfrak{a}(\neq 0)$ in $k$
\FA{0-213}\[Q(\mu, \mathfrak{a}) = Q(\mu, \mathfrak{p}_1)^{a_1} \cdot Q(\mu, \mathfrak{p}_2)^{a_2} \cdots Q(\mu, \mathfrak{p}_m)^{a_m}, \tag{213}\]
wenn $\mathfrak{a}$ die Zerlegung hat
\[\mathfrak{a} = \mathfrak{p}_1^{a_1} \ldots \mathfrak{p}_m^{a_m}\]
und für jede Quadratzahl $\mu^2$ in $k$
\[Q(\mu^2, \mathfrak{a}) = 1.\]
\Pg{250}Hiernach ist also für zwei ganze Ideale $\mathfrak{a}$, $\mathfrak{b}$ in $k$
\[Q(\mu, \mathfrak{a}\mathfrak{b}) = Q(\mu, \mathfrak{a}) \cdot Q(\mu, \mathfrak{b}).\]
Endlich ist für ungerade $\mathfrak{a}$, die zu den ganzen Zahlen $\mu$ und $\nu$ teilerfremd sind,
\[Q(\mu\nu, \mathfrak{a}) = Q(\mu, \mathfrak{a}) \cdot Q(\nu, \mathfrak{a}).\]
Im rationalen Zahlkörper wäre die Einführung dieses Symbols überflüssig, da man hier die Zahlen $\mu$ immer von unnötigen quadratischen Faktoren befreit voraussetzen kann, während in anderen Körpern, falls die Klassenzahl gerade ist, $\mu$ auch noch akzessorische quadratische Faktoren haben kann, die sich nicht vermeiden lassen.

Mit Hilfe des Symbols $Q$ läßt sich die Zetafunktion von $K$ durch die von $k$ und eine weitere Reihe ausdrücken, wie es in \Go{\Here-50}{§ 49} für den quadratischen Körper geschehen ist. Bedeutet nämlich $\mathfrak{P}$ ein Primideal von $K$, so ist die Relativnorm in bezug auf $k$ in den Bezeichnungen von Satz \Go{\Here-th-t-108}{108}
\[N_k(\mathfrak{P}) = \mathfrak{p} \quad \text{oder} \quad \mathfrak{p}^2, \quad \text{und} \quad N(\mathfrak{P}) = n(\mathfrak{p}) \quad \text{oder} \quad n(\mathfrak{p}^2),\]
wo $\mathfrak{p}$ das durch $\mathfrak{P}$ teilbare Primideal aus $k$ ist. Wir greifen in dem unendlichen Produkt
\[\zeta_K(s) = \prod\limits_{\mathfrak{P}} \frac{1}{1 - N(\mathfrak{P})^{-s}}\]
diejenigen Faktoren heraus, welche von allen Primteilern $\mathfrak{P}$ eines festen $\mathfrak{p}$ herrühren. Für diese ist dann gerade
\[\prod\limits_{\mathfrak{P}|\mathfrak{p}} (1 - N(\mathfrak{P})^{-s}) = (1 - n(\mathfrak{p})^{-s})(1 - Q(\mu, \mathfrak{p}) n(\mathfrak{p})^{-s})\]
und daher
\[\begin{gathered} \zeta_K(s) = \zeta_k(s) Z(s) \\ Z(s) = \prod\limits_{\mathfrak{p}} \frac{1}{1 - Q(\mu, \mathfrak{p}) \cdot n(\mathfrak{p})^{-s}} = \sum\limits_{\mathfrak{a}} \frac{Q(\mu, \mathfrak{a})}{n(\mathfrak{a})^s}. \end{gathered}\]

Da nach der Klassenzahlformel von Satz \Go{\Here-th-t-123}{123}
\[\lim\limits_{s=1} \frac{\zeta_K(s)}{\zeta_k(s)}\]
gleich einer endlichen, von Null verschiedenen Zahl, so schließen wir:

\AtKey{\Here-th-t-168}\emph{Satz 168.}
\[\lim\limits_{s=1} \log Z(s) \text{ \emph{ist endlich.}}\]

Und aus dieser Tatsache entnehmen wir das Analogon zu Satz \Go{\Here-th-t-147}{147}:

\AtKey{\Here-th-t-169}\Pg{251}\emph{Satz 169. Es seien $\mu_1, \mu_2, \ldots \mu_m$ ganze Zahlen in $k$, derart, daß ein Potenzprodukt $\mu_1^{x_1} \ldots \mu_m^{x_m}$ nur dann das Quadrat einer Zahl in $k$ ist, wenn alle Exponenten $x_1, \ldots x_m$ gerade sind. Es seien $c_1, c_2, \ldots, c_m$ beliebige Werte $\pm 1$. Dann gibt es unendlich viele Primideale $\mathfrak{p}$ in $k$, welche die $m$ Bedingungen}
\[\left(\frac{\mu_1}{\mathfrak{p}}\right) = c_1, \quad \ldots \quad \left(\frac{\mu_m}{\mathfrak{p}}\right) = c_m\]
\emph{erfüllen.}

Infolge der Voraussetzung definiert nämlich die Quadratwurzel aus jedem der $2^m - 1$ Potenzprodukte $\mu = \mu_1^{x_1} \ldots \mu_m^{x_m}$ ($x_i = 0$ oder $1$, nicht alle $x_i = 0$) einen relativquadratischen Körper $K(\sqrt{\mu}, k)$. Nun folgt offenbar wie in \Go{\Here-50}{§ 49}, daß für $s > 1$
\[\log \prod\limits_{\mathfrak{p}} \left(1 - \frac{Q(\mu, \mathfrak{p})}{n(\mathfrak{p})^s}\right) = - \sum\limits_{\mathfrak{p}} \frac{Q(\mu, \mathfrak{p})}{n(\mathfrak{p})^s} + \varphi(\mu, s),\]
wo $\varphi(\mu, s)$ bei Annäherung an $s = 1$ einem endlichen Grenzwert zustrebt, und daß daher nach Satz \Go{\Here-th-t-168}{168} auch die erste Summe rechts diese Eigenschaft hat, folglich bleibt auch
\[L(s, \mu) = \sideset{}{'}\sum\limits_{\mathfrak{p}} \left(\frac{\mu}{\mathfrak{p}}\right) \frac{1}{n(\mathfrak{p})^s} \text{ endlich,}\]
da diese Summe sich nach \FR{0-212}{(212)} von jener nur in endlich vielen Gliedern unterscheidet. Der Akzent am Zeichen $\sum$ mag hier bedeuten, daß $\mathfrak{p}$ nur die ungeraden Primideale durchlaufen soll, welche nicht in $\mu_1, \mu_2, \ldots, \mu_m$ aufgehen. Andrerseits folgt wieder aus dem Unendlichwerden von $\zeta_k(s)$, wenn $s \to 1$, daß
\[L(s, 1) = \sideset{}{'}\sum\limits_{\mathfrak{p}} \frac{1}{n(\mathfrak{p})^s} \to \infty.\]
Mithin wächst in der Gleichung
\[\begin{aligned}{}&\sum\limits_{x_1, \ldots, x_m = 0, 1} c_1^{x_1} \ldots c_m^{x_m} L(s, \mu_1^{x_1} \cdot \mu_2^{x_2} \ldots \mu_m^{x_m}) \\ &= \sideset{}{'}\sum\limits_{\mathfrak{p}} \left(1 + c_1 \left(\frac{\mu_1}{\mathfrak{p}}\right)\right) \cdots \left(1 + c_m \left(\frac{\mu_m}{\mathfrak{p}}\right)\right) \frac{1}{n(\mathfrak{p})^s} \end{aligned}\]
die linke Seite über alle Grenzen, falls $s \to 1$, da nur ein einziges Glied unendlich wird. Auf der rechten Seite bleiben aber nur die Glieder stehen, deren $\mathfrak{p}$ die Forderungen unserer Behauptung erfüllen. Folglich muß es unendlich viele $\mathfrak{p}$ dieser Art geben.

\Pg{252}Dieser Existenzsatz ist das wichtigste Hilfsmittel beim Beweise der Umkehrung von Satz \Go{\Here-th-t-166}{166} und Satz \Go{\Here-th-t-167}{167}, den wir nun führen werden.

\setcounter{footnote}{0}\PaperStart{62}{§ 61. Zahlgruppen und Idealgruppen. Singuläre Primärzahlen}
\SecTitle{§~61.}{\Example{114}Zahlgruppen und \Example{51}Idealgruppen. \Example{100}Singuläre Primärzahlen.}

In der weiteren Untersuchung haben wir mit solchen Faktorgruppen Abelscher Gruppen zu tun, welche durch die Quadrate der Elemente bestimmt sind. Ist $\mathfrak{G}$ eine Abelsche Gruppe, $\mathfrak{U}_2$ die Untergruppe der Quadrate aller Elemente von $\mathfrak{G}$, so wollen wir jede der Reihen oder Nebengruppen, welche durch $\mathfrak{U}_2$ definiert ist, als einen \textbf{\Example{110}Verband} von Elementen aus $\mathfrak{G}$ bezeichnen. Die Faktorgruppe $\mathfrak{G}/\mathfrak{U}_2$ ist nach \Go{\Here-10}{§ 9} die Gruppe der Verbände. Das Einheitselement in der Faktorgruppe ist der \textbf{\Example{46}Hauptverband,} d. h. das System der Elemente aus $\mathfrak{U}_2$. Das Quadrat jedes Verbandes ist der Hauptverband; und es gibt genau $2^e$ verschiedene Verbände, wo $e$ die zu $2$ gehörige Basiszahl von $\mathfrak{G}$ ist, falls $\mathfrak{G}$ eine endliche Gruppe ist. Die Anzahl der unabhängigen Verbände, d. h. der unabhängigen Elemente von $\mathfrak{G}/\mathfrak{U}_2$ ist dann $e$.

Wir führen jetzt eine Reihe von wichtigen Gruppen, Verbänden und darauf bezüglichen Konstanten an:

1. Die Einheiten von $k$ bilden bei Komposition durch Multiplikation eine Gruppe. Die Anzahl der verschiedenen \textbf{Einheitenverbände} ist $2^m$, wo $m = \frac{n + r_1}{2}$ ist. Denn es gibt $r_1 + r_2 - 1 = m - 1$ Grundeinheiten, dazu tritt noch eine Einheitswurzel aus $k$, deren Quadratwurzel nicht in $k$ liegt.

2. Alle von Null verschiedenen Zahlen aus $k$ bilden bei Komposition durch Multiplikation eine Gruppe. Ein Zahlverband ist also das System aller Zahlen $\alpha\xi^2$, wo $\alpha$ fest, $\xi$ alle Zahlen von $k$ durchläuft. Alle Zahlen desselben Zahlverbandes haben dieselbe \Example{112}Vorzeichenfolge, wenn wir als Vorzeichenfolge einer Zahl $\omega$ in $k$ die $r_1$ Werte $\pm 1 : \operatorname{sgn} \omega^{(1)}, \ldots, \operatorname{sgn} \omega^{(r_1)}$ bezeichnen. (Für $r_1 = 0$ verstehen wir darunter die Zahl $+ 1$.) Innerhalb der Gruppe aller Zahlverbände bildet die Gruppe der \textbf{total positiven Zahlverbände} eine Untergruppe vom Index $2^{r_1}$. Es gibt nämlich, falls $r_1 > 0$, offenbar Zahlen $\omega$ aus $k$ mit einer beliebig vorgeschriebenen Vorzeichenfolge. Denn ist $\vartheta$ eine erzeugende Zahl von $k$, so nehmen die $r_1$ Ausdrücke $a_0 + a_1 \vartheta^{(i)} + \cdots + a_{r_1 - 1} \vartheta^{(i) r_1 - 1}$ ($i = 1, \ldots r_1$) für reelle $a$ jedes beliebige reelle Wertsystem an, also für rationale $a$ jede Vorzeichenkombination.

\Pg{253}3. In der Gruppe der Idealklassen von $k$ gibt es genau $\mathbf{2}^e$ \textbf{verschiedene Klassenverbände,} wo $e$ die zu $2$ gehörige Basiszahl der Klassengruppe bezeichnet.

4. Diejenigen Zahlverbände, deren Zahlen Quadrate von Idealen in $k$ sind, bilden eine Untergruppe in der Gruppe aller Zahlverbände. Ihr Grad ist $2^{m+e}$. Denn nach 3. gibt es $e$ Ideale $\mathfrak{a}_1, \ldots, \mathfrak{a}_e$, welche $e$ unabhängige Klassenverbände definieren, und deren Quadrate Hauptideale sind, etwa $\mathfrak{a}_i^2 = \alpha_i$ ($i = 1, 2, \ldots, e$). Die $e$ Zahlen $\alpha_1, \ldots, \alpha_e$ definieren $e$ unabhängige Zahlverbände. Ist $\omega$ eine Zahl, welche das Quadrat eines Ideals $\mathfrak{c}$ in $k$ ist, so ist $\mathfrak{c}$ einem Potenzprodukt der $\mathfrak{a}_1, \ldots, \mathfrak{a}_e$ äquivalent, und $\omega$ unterscheidet sich also nach Multiplikation mit einer geeigneten Einheit von einem Potenzprodukt der $\alpha_1, \ldots, \alpha_e$ um eine Quadratzahl als Faktor. Wir nennen eine Zahl in $k$ \textbf{singulär,} wenn sie das Quadrat eines Ideals in $k$ ist. Es gibt also $\mathbf{m + e}$ \textbf{unabhängige singuläre Zahlverbände.} Sie werden repräsentiert durch $\alpha_1, \ldots \alpha_e$ und $m$ Einheiten aus den $m$ unabhängigen Verbänden.

5. Es bedeute $p$ die Anzahl der unabhängigen singulären Zahlverbände, welche aus total positiven Zahlen bestehen. Demnach gibt es $\mathbf{2}^p$ \textbf{singuläre, total positive Zahlverbände.} Die $2^{m+e}$ singulären Zahlverbände weisen daher Zahlen mit nur $2^{m+e-p}$ verschiedenen Vorzeichenfolgen auf.

6. Wir rechnen zwei von $0$ verschiedene Ideale $\mathfrak{a}$, $\mathfrak{b}$ zur selben \textbf{\Example{14}engeren Idealklasse} und nennen $\mathfrak{a}$ und $\mathfrak{b}$ \textbf{im engeren Sinne äquivalent,} falls $\frac{\mathfrak{a}}{\mathfrak{b}}$ gleich einer total positiven Körperzahl gesetzt werden kann. Wir schreiben wieder $\mathfrak{a} \approx \mathfrak{b}$. Die engeren Klassen werden wieder zu einer Abelschen Gruppe, der engeren Klassengruppe, vereinigt. Diejenigen engeren Klassen, welche die Hauptideale im weiteren Sinne enthalten, bilden eine Untergruppe vom Index $h$. Die Hauptideale definieren offenbar höchstens $2^{r_1}$ verschiedene engere Klassen. Die engere Klassengruppe hat daher höchstens den Grad $2^{r_1} h$. Es bedeute $e_0$ die zu $2$ gehörige Basiszahl dieser engeren Klassengruppe. Wir bezeichnen mit $\mathfrak{J}_0$ \textbf{die Gruppe der engeren Idealklassenverbände.} Ihr Grad ist also $2^{e_0}$. Indem wir den Grad von $\mathfrak{J}_0$ auf eine zweite Art bestimmen, ergibt sich die Gleichung
\FA{0-214}\[e_0 = p + r_1 - m. \tag{214}\]
Bezeichnen wir nämlich mit $\mathfrak{H}$ diejenige Untergruppe von $\mathfrak{J}_0$, deren Klassenverbände durch Hauptideale (im weiteren Sinne) repräsentiert \Pg{254}werden können, so ist nach den allgemeinen Gruppensätzen der Grad von $\mathfrak{J}_0$ gleich dem Grade der Faktorgruppe $\mathfrak{J}_0/\mathfrak{H}$ multipliziert mit dem Grad von $\mathfrak{H}$. Nun hat die Faktorgruppe $\mathfrak{J}_0/\mathfrak{H}$ den Grad $2^e$. Denn bedeuten $\mathfrak{b}_1, \mathfrak{b}_2, \ldots \mathfrak{b}_e$ Repräsentanten der $e$ unabhängigen Klassenverbände (im weiteren Sinne), so definieren die $2^e$ Potenzprodukte $\mathfrak{b} = \mathfrak{b}_1^{x_1} \ldots \mathfrak{b}_e^{x_e}$ ($x_i = 0$ oder $1$) genau $2^e$ verschiedene Nebengruppen innerhalb $\mathfrak{J}_0$ in bezug auf $\mathfrak{H}$. Andererseits gibt es zu jedem Ideal $\mathfrak{a}$ eines unter den Potenzprodukten $\mathfrak{b}$ und ein Idealquadrat $\mathfrak{c}^2$, so daß $\mathfrak{a} \sim \mathfrak{b}\mathfrak{c}^2$, also $\mathfrak{a} = \alpha\mathfrak{b}\mathfrak{c}^2$ für eine gewisse Zahl $\alpha$ gilt. Der Verband, welchem $\mathfrak{a}$ angehört, unterscheidet sich also von dem Verband, dem $\mathfrak{b}$ angehört, um den Verband von $\alpha$, d. h. einen Verband aus der Gruppe $\mathfrak{H}$. Also ist der Grad von $\mathfrak{J}_0/\mathfrak{H}$ gleich $2^e$.

Nun gehört ein Hauptideal $(\gamma)$ zum Einheitselement von $\mathfrak{J}_0$ dann und nur dann, wenn $(\gamma)$ im engeren Sinne äquivalent mit einem Idealquadrat ist, d. h. wenn $\gamma$ gleich einer total positiven Zahl multipliziert mit einer singulären Zahl ist, d. h. wenn $\gamma$ durch Multiplikation mit einer singulären Zahl total positiv gemacht werden kann. Von den $2^{r_1}$ für $\gamma$ möglichen Vorzeichenfolgen werden nach 5. genau $2^{m+e-p}$ durch singuläre Zahlen realisiert, so daß also die Hauptideale genau $2^{r_1-(m+e-p)}$ verschiedene engere Idealklassenverbände definieren. So groß ist daher der Grad von $\mathfrak{H}$. Damit ist die Behauptung \FR{0-214}{(214)} bewiesen.

7. Unter den ungeraden Restklassen mod. $4$ gibt es genau $\mathbf{2}^n$ \textbf{verschiedene Restklassenverbände mod. 4}. Denn aus $\xi^2 \equiv 1 \pmod{4}$ folgt $\xi \equiv 1 \pmod{2}$, $\xi = 1 + 2\omega$ mit ganzem $\omega$. Unter diesen Zahlen sind $N(2) = 2^n$ inkongruente mod. $4$ vorhanden.

8. Wir rechnen zwei Zahlen $\alpha$, $\beta$ zu derselben \textbf{\Example{15}engeren Restklasse mod.} $\mathfrak{a}$, wenn $\alpha \equiv \beta \pmod{\mathfrak{a}}$ und $\frac{\alpha}{\beta}$ total positiv. In jeder Restklasse mod. $\mathfrak{a}$ gibt es aber offenbar Zahlen $\alpha$, deren $r_1$ Konjugierte dieselben Vorzeichen haben, wie die einer beliebig gegebenen ganzen Zahl $\omega$. Denn $\alpha + x |N(\mathfrak{a})| \omega$ gehört für jedes ganze rationale $x$ in dieselbe Restklasse mod. $\mathfrak{a}$ wie $\alpha$ und hat für alle hinreichend großen $x$ die gewünschten Vorzeicheneigenschaften. Jede Restklasse mod. $\mathfrak{a}$ zerfällt also in genau $2^{r_1}$ engere Restklassen mod. $\mathfrak{a}$. Insbesondere gibt es also $\mathbf{2}^{n+r_1}$ \textbf{verschiedene engere Restklassenverbände mod. 4.}

9. Sei $\mathfrak{l}$ ein Primfaktor von $2$. Unter den ungeraden Restklassen mod. $4\mathfrak{l}$ gibt es $\mathbf{2}^{n+1}$ \textbf{verschiedene Restklassenverbände mod.} $\mathbf{4}\mathfrak{l}$. Denn aus $\xi^2 \equiv 1 \pmod{4\mathfrak{l}}$ folgt $\xi = 1 + 2\omega$ mit ganzem $\omega$ und für $\omega$ die Bedingung $\omega(\omega + 1) \equiv 0 \pmod{\mathfrak{l}}$, also $\omega \equiv 0$ oder $1$ \Pg{255}$\pmod{\mathfrak{l}}$, das ergibt für $\xi$ genau $2N(2) = 2^{n+1}$ nach $4\mathfrak{l}$ inkongruente Zahlen. Entsprechend gibt es $2^{n+r_1+1}$ verschiedene engere Restklassenverbände mod. $4\mathfrak{l}$.

10. Das Hauptinteresse beanspruchen die singulären Zahlen, welche zugleich primäre Zahlen sind, ohne Quadratzahlen zu sein. Solche Zahlen heißen \textbf{singuläre Primärzahlen}. Nach Satz \Go{\Here-th-t-120}{120} liefern die singulären Primärzahlen $\omega$ diejenigen Körper $K(\sqrt{\omega}, k)$, welche in bezug auf $k$ die Relativdiskriminante $1$ haben. Es mögen $q$ \textbf{unabhängige Verbände von singulären Primärzahlen} existieren. Nach 4. ist dann $q \leq m + e$. Die $2^{m+e}$ verschiedenen singulären Zahlverbände definieren also $2^{m+e-q}$ verschiedene Restklassenverbände mod. $4$, da genau $2^q$ dieser Zahlverbände primär sind, d. h. dem Hauptverband der Restklassen mod. $4$ angehören.

11. Ebenso bezeichne $q_0$ \textbf{die Anzahl der unabhängigen Verbände von singulären Primärzahlen, welche total positiv sind.} Die $2^{m+e}$ verschiedenen singulären Zahlverbände definieren also nur $2^{m+e-q_0}$ verschiedene engere Restklassenverbände mod. $4$, da je $2^{q_0}$ unter den singulären Zahlverbänden denselben engeren Restklassenverband mod. $4$ definieren.

12. Wir werden schließlich durch Satz \Go{\Here-th-t-166}{166} zu einer neuen Klasseneinteilung aller ungeraden Ideale nach dem Modul $4$ geführt. Zwei ganze ungerade Ideale werden in dieselbe \textbf{„Idealklasse mod. $\mathbf{4}$“} gerechnet, wenn es ein Idealquadrat $\mathfrak{c}^2$ in $k$ gibt, so daß $\mathfrak{a} \sim \mathfrak{b}\mathfrak{c}^2$ und die ganzen Zahlen $\alpha, \beta$ so gewählt werden können, daß $\alpha\mathfrak{a} = \beta\mathfrak{b}\mathfrak{c}^2$ und $\alpha \equiv \beta \equiv 1 \pmod{4}$. Die durch die Multiplikation der Ideale definierte Komposition dieser Klassen bestimmt die \textbf{„Klassengruppe mod. $\mathbf{4}$“;} sie möge mit $\mathfrak{B}$ bezeichnet werden.

Zur Bestimmung des Grades von $\mathfrak{B}$ führen wir die Untergruppe $\mathfrak{H}$ derjenigen Klassen von $\mathfrak{B}$ ein, welche durch ganze ungerade Hauptideale repräsentiert werden können. Der Grad von $\mathfrak{B}$ ist dann nach den allgemeinen Gruppensätzen gleich dem Grad von $\mathfrak{H}$ multipliziert mit dem Grade der Faktorgruppe $\mathfrak{B}/\mathfrak{H}$. Diese Faktorgruppe hat nun den Grad $2^e$. Denn sind $\mathfrak{b}_1, \ldots, \mathfrak{b}_e$ ungerade Repräsentanten der $e$ unabhängigen Idealklassenverbände, so definieren die $2^e$ Potenzprodukte $\mathfrak{b}_1^{x_1} \ldots \mathfrak{b}_e^{x_e} = \mathfrak{b}$ ($x_i = 0$ oder $1$) genau $2^e$ verschiedene Nebengruppen innerhalb $\mathfrak{B}$ mit Bezug auf $\mathfrak{H}$. Und zu jedem ungeraden Ideal $\mathfrak{a}$ gibt es eines dieser Produkte $\mathfrak{b}$ und ein ungerades Idealquadrat $\mathfrak{c}^2$, so daß $\mathfrak{a} \sim \mathfrak{b}\mathfrak{c}^2$, also mit ungeraden Zahlen $\alpha, \beta$ die Gleichung $\alpha\mathfrak{a} = \beta\mathfrak{b}\mathfrak{c}^2$ besteht. Hierin können wir durch Multiplikation mit demselben Zahlfaktor auf beiden Seiten erreichen, daß \Pg{256}$\alpha \equiv 1 \pmod{4}$, folglich gehören $\mathfrak{a}$ und $\beta\mathfrak{b}$ derselben Idealklasse mod. $4$ an; $\beta\mathfrak{b}$ und $\mathfrak{b}$ unterscheiden sich aber nur um ein Ideal aus $\mathfrak{H}$, also wird auch jede Nebengruppe innerhalb $\mathfrak{B}$ durch die $\mathfrak{b}$ repräsentiert, d. h. $\mathfrak{B}/\mathfrak{H}$ hat wirklich den Grad $2^e$.

Um weiter den Grad von $\mathfrak{H}$ zu finden, bedenken wir, daß zwei ganze ungerade Zahlen $\gamma_1, \gamma_2$ jedenfalls dann Hauptideale $(\gamma_1)$ und $(\gamma_2)$ aus derselben Idealklasse mod. $4$ definieren, wenn $\gamma_1$ und $\gamma_2$ demselben Restklassenverband mod. $4$ angehören. Die Idealklasse mod. $4$, welcher das Ideal $(1)$ angehört, besteht aus allen den ungeraden Idealen $(\gamma)$, wofür $\gamma$ kongruent einer singulären Zahl mod. $4$ ist. Die singulären Zahlen definieren nach 10. aber genau $2^{m+e-q}$ verschiedene Restklassenverbände mod. $4$. Folglich gehören die $2^n$ Restklassenverbände mod. $4$ zu je $2^{m+e-q}$ zu derselben Idealklasse mod. $4$. Der Grad von $\mathfrak{H}$ ist daher $2^{n-(m+e-q)}$. Dadurch ergibt sich
\[\textbf{Grad von } \mathfrak{B} \textbf{ gleich } \mathbf{2}^{n-m+q} = \mathbf{2}^{m-r_1+q}.\]

13. Ist $r_1 > 0$, so definieren wir entsprechend die Gruppe $\mathfrak{B}_0$ der \textbf{„engeren Idealklassen mod. $\mathbf{4}$“.} Wir rechnen zwei ungerade Ideale $\mathfrak{a}, \mathfrak{b}$ zu derselben engeren Idealklasse mod. $4$, wenn es ein Idealquadrat $\mathfrak{c}^2$ gibt, so daß $\mathfrak{a} \sim \mathfrak{b}\mathfrak{c}^2$, und die Zahlen $\alpha, \beta$ so gewählt werden können, daß $\alpha\mathfrak{a} = \beta\mathfrak{b}\mathfrak{c}^2$, $\alpha \equiv \beta \equiv 1 \pmod{4}$, $\alpha$ und $\beta$ überdies total positiv sind.

Der Grad von $\mathfrak{B}_0$ wird ähnlich wie der von $\mathfrak{B}$ bestimmt. Ist $\mathfrak{H}_0$ die Untergruppe von $\mathfrak{B}_0$, welche durch die ungeraden Hauptideale repräsentiert wird, so ist der Grad von $\mathfrak{B}_0/\mathfrak{H}_0$ wieder $2^e$. Der Grad von $\mathfrak{H}_0$ ergibt sich aber nach 11. zu $2^{n+r_1-(m+e-q_0)}$, weil unter den $2^{n+r_1}$ engeren Restklassenverbänden mod. $4$ je $2^{m+e-q_0}$ sich um einen singulären Zahlverband unterscheiden.

Daher ist der
\[\textbf{Grad von } \mathfrak{B}_0 \textbf{ gleich } \mathbf{2}^{n+r_1-m+q_0} = \mathbf{2}^{m+q_0}.\]

\setcounter{footnote}{0}\PaperStart{63}{§ 62. Die Existenz der singulären Primärzahlen und die Ergänzungssätze zum Reziprozitätsgesetz}
\SecTitle{§~62.}{Die Existenz der singulären Primärzahlen und die Ergänzungssätze zum Reziprozitätsgesetz.}

Die Bestimmung von $q$ und $q_0$ ergibt sich jetzt durch eine sehr einfache Abzählung.

\emph{Hilfssatz} a). Es ist $q_0 \leq e$ und $q \leq e_0$.

Seien nämlich $q_0$ unabhängige total positive singuläre Primärzahlen $\omega_1, \omega_2, \ldots \omega_{q_0}$ vorgelegt, und betrachten wir die $q_0$ Funktionen \Pg{257}
\[\chi_i(\mathfrak{a}) = Q(\omega_i, \mathfrak{a}), \quad i = 1, \ldots q_0,\]
des ungeraden Ideals $\mathfrak{a}$. Diese hängen nur von dem Idealklassenverband ab, welchem $\mathfrak{a}$ angehört. Denn ist $\mathfrak{a} \sim \mathfrak{b}\mathfrak{c}^2$ mit ungeradem $\mathfrak{a}, \mathfrak{b}, \mathfrak{c}$ und sind die ungeraden Zahlen $\alpha, \beta$ so gewählt, daß $\alpha\mathfrak{a} = \beta\mathfrak{b}\mathfrak{c}^2$, so ist, wenn wir $\omega_i$ zu $\alpha\mathfrak{a}$ teilerfremd annehmen,
\[\chi_i(\alpha\mathfrak{a}) = \chi_i(\beta\mathfrak{b}\mathfrak{c}^2) = \left(\frac{\omega_i}{\alpha\mathfrak{a}}\right) = \left(\frac{\omega_i}{\beta\mathfrak{b}\mathfrak{c}^2}\right) = \left(\frac{\omega_i}{\beta\mathfrak{b}}\right).\]
Für jede ganze Zahl $\gamma$, welche zu $2\omega_i$ teilerfremd ist, ist aber nach dem Reziprozitätsgesetz
\[\left(\frac{\omega_i}{\gamma}\right) = \left(\frac{\gamma}{\omega_i}\right),\]
weil $\omega_i$ primär und total positiv; das letzte Symbol ist aber $+1$, weil $\omega_i$ singulär ist. Also folgt in der Tat
\[\chi_i(\mathfrak{a}) = \left(\frac{\omega_i}{\mathfrak{a}}\right) = \left(\frac{\omega_i}{\mathfrak{b}}\right) = \chi_i(\mathfrak{b}), \quad \text{wenn} \quad \mathfrak{a} \sim \mathfrak{b}\mathfrak{c}^2.\]
Da ferner $\chi_i(\mathfrak{a}_1 \cdot \mathfrak{a}_2) = \chi_i(\mathfrak{a}_1) \cdot \chi_i(\mathfrak{a}_2)$, so sind nach \Go{\Here-11}{§ 10} die $q_0$ Funktionen $\chi_i(\mathfrak{a})$ Gruppencharaktere der Gruppe der Idealklassenverbände Nach\Sic{82} Satz \Go{\Here-th-t-169}{169} sind sie auch unabhängige Charaktere. Andererseits hat nach Satz \Go{\Here-th-t-33}{33} die Gruppe der Idealklassenverbände, da sie den Grad $2^e$ hat, genau $e$ unabhängige Charaktere, also ist $q_0 \leq e$.

Analog beweist man, wenn man den engeren Äquivalenzbegriff zugrunde legt, die Beziehung $q \leq e_0$.

\emph{Hilfssatz} b): Seien $\varepsilon_1, \ldots \varepsilon_{m+e}$ $m + e$ unabhängige singuläre Zahlen. Dann bilden die $m + e$ Funktionen des ungeraden Ideals $\mathfrak{a}$
\[Q(\varepsilon_i, \mathfrak{a}) \qquad (i = 1, 2, \ldots m + e)\]
ein System unabhängiger Gruppencharaktere der Gruppe $\mathfrak{B}_0$.

Daß diese Funktionen Gruppencharaktere von $\mathfrak{B}_0$ sind, folgt wieder aus Satz \Go{\Here-th-t-165}{165}. Daß sie unabhängig sind, zeigt Satz \Go{\Here-th-t-169}{169}.

Nach den allgemeinen Gruppensätzen von \Go{\Here-11}{§ 10} ist daher
\[m + e \leq m + q_0,\]
weil $m + q_0$ nach 13.\Sic{83} der Grad von $\mathfrak{B}_0$ ist, also $q_0 \geq e$, und wegen Hilfssatz a) mithin $q_0 = e$. Damit sind folgende beiden Sätze bewiesen:

\AtKey{\Here-th-t-170}\emph{Satz 170. Es gibt genau $e$ unabhängige singuläre Primärzahlen, etwa $\omega_1, \ldots \omega_e$, die total positiv sind. Dabei ist $e$ die zu $2$ gehörige Basiszahl der Gruppe der weiteren Idealklassen des Körpers. Die $e$ Charaktere $Q(\omega_i, \mathfrak{a})$ bilden das vollständige Charakterensystem der Gruppe der Klassenverbände.}

\AtKey{\Here-th-t-171}\Pg{258}\emph{Satz 171. Damit ein ungerades Ideal $\mathfrak{a}$ durch Multiplikation mit einem Idealquadrat in eine total positive und primäre Körperzahl verwandelt werden kann, ist notwendig und hinreichend, daß die Bedingungen}
\[Q(\varepsilon, \mathfrak{a}) = +1\]
\emph{für jede singuläre Zahl $\varepsilon$ erfüllt sind.}

Analog folgt durch Betrachtung der Gruppe $\mathfrak{B}$ anstatt $\mathfrak{B}_0$:

\emph{Hilfssatz} c): Es seien $\varepsilon_1, \ldots \varepsilon_p$ die $p = e_0 + m - r_1$ unabhängigen total positiven singulären Zahlen. Dann bilden die $p$ Funktionen $Q(\varepsilon_i, \mathfrak{a})$ $(i = 1, \ldots p)$ für ungerade $\mathfrak{a}$ ein System unabhängiger Gruppencharaktere der Gruppe $\mathfrak{B}$.

Hieraus folgt, da $\mathfrak{B}$ den Grad $2^{m-r_1+q}$ hat, wieder
\[\begin{gathered} m - r_1 + q \geq p = m - r_1 + e_0 \\ e_0 \leq q, \end{gathered}\]
also $e_0 = q$ wegen Hilfssatz a) und daher hat $\mathfrak{B}$ den Grad $2^p$. Damit ist bewiesen:

\AtKey{\Here-th-t-172}\emph{Satz 172. Es gibt genau $e_0$ unabhängige singuläre Primärzahlen, etwa $\omega_1, \ldots \omega_{e_0}$. Dabei ist $e_0$ die zu $2$ gehörige Basiszahl der Gruppe der engeren Idealklassen des Körpers. Die $e_0$ Charaktere $Q(\omega_i, \mathfrak{a})$ bilden für ungerades $\mathfrak{a}$ das vollständige Charakterensystem der Gruppe der engeren Klassenverbände.}

\AtKey{\Here-th-t-173}\emph{Satz 173. Damit ein ungerades Ideal $\mathfrak{a}$ durch Multiplikation mit einem Idealquadrat in eine primäre Körperzahl verwandelt werden kann, ist notwendig und hinreichend, daß die Bedingungen}
\[Q(\varepsilon, \mathfrak{a}) = +1\]
\emph{für jede total positive singuläre Zahl $\varepsilon$ erfüllt sind.}

Satz \Go{\Here-th-t-171}{171} und \Go{\Here-th-t-173}{173} pflegt man als den \textbf{ersten Ergänzungssatz} zu bezeichnen.

In ähnlicher Weise gelangen wir zur Umkehrung des Satzes \Go{\Here-th-t-167}{167}, der den Restcharakter nach Zahlen betrifft, die nicht ungerade sind. Wir nennen eine ungerade ganze Zahl $\alpha$ \textbf{\Example{49}hyperprimär nach $\mathfrak{l}$}, wo $\mathfrak{l}$ einen Primfaktor von $2$ bedeutet, wenn $\alpha \equiv \xi^2 \pmod{4\mathfrak{l}}$ durch eine Zahl $\xi$ aus $k$ erfüllt wird. Die hyperprimären Zahlen nach $\mathfrak{l}$ definieren also den Hauptverband der Restklassen mod. $4\mathfrak{l}$. Nach Nr. 9 des \Go{\Here-62}{vorigen Paragraphen} gibt es $2^{n+1}$ verschiedene Verbände mod. $4\mathfrak{l}$, aber nur $2^n$ verschiedene Verbände mod. $4$, also enthält jeder Verband mod. $4$ genau zwei verschiedene Verbände mod. $4\mathfrak{l}$. Die primären Zahlen definieren also genau zwei verschiedene Rest\Pg{259}klassenverbände mod. $4\mathfrak{l}$, sie seien mit $R_1$ und $R_2$ bezeichnet, $R_1$ dabei als der Hauptverband mod. $4\mathfrak{l}$ gewählt.

\AtKey{\Here-th-t-174}\emph{Satz 174. Wenn das in 2 aufgehende Primideal $\mathfrak{l}$ dem Hauptklassenverband im engeren Sinne angehört, so sind alle $e_0$ unabhängigen singulären Primärzahlen auch hyperprimär nach $\mathfrak{l}$, im andern Fall sind dagegen nur $e_0 - 1$ unabhängige singuläre Primärzahlen auch hyperprimär nach $\mathfrak{l}$.}

\emph{Beweis}: Es sei $\mathfrak{c}$ als ungerades Ideal so gewählt, daß $\mathfrak{l}\mathfrak{c}^2 = \lambda$ eine total positive Zahl ist, was im ersten der in Satz \Go{\Here-th-t-174}{174} genannten Fälle möglich ist. Nach Satz \Go{\Here-th-t-167}{167} ist dann für jede ungerade, zunächst zu $\mathfrak{l}\mathfrak{c}$ teilerfremde Zahl $\alpha$
\[\left(\frac{\lambda}{\alpha}\right) = \left(\frac{\lambda}{\alpha}\right)\left(\frac{\alpha}{\mathfrak{c}^2}\right) = + 1,\]
wenn $\alpha$ zum Verband $R_1$ gehört. Betrachten wir nun die Funktion $\left(\frac{\lambda}{\alpha}\right) = Q(\lambda, \alpha)$ nur für primäre Zahlen $\alpha$, so ist $Q(\lambda, \alpha_1) = Q(\lambda, \alpha_2)$, wenn $\alpha_1$ und $\alpha_2$ zu demselben Verbande $R_1$ oder $R_2$ gehören, ferner $Q(\lambda, \alpha_1 \alpha_2) = Q(\lambda, \alpha_1) \cdot Q(\lambda, \alpha_2)$, also ist $Q(\lambda, \alpha)$ ein Gruppencharakter der Gruppe zweiten Grades, die aus den Elementen $R_1$, $R_2$ gebildet wird, wo $R_2^2 = R_1$. Dieser Charakter ist aber nicht der Hauptcharakter; denn es gibt nach Satz \Go{\Here-th-t-169}{169} unendlich viele Primideale $\mathfrak{p}$, wofür $\left(\frac{\lambda}{\mathfrak{p}}\right) = - 1$, während die Charaktere $Q(\varepsilon, \mathfrak{p})$ für jedes der $p$ unabhängigen total positiven Idealquadrate $\varepsilon$ gleich $+ 1$ sind. Nach Satz \Go{\Here-th-t-173}{173} kann man dann $\mathfrak{p}$ durch Multiplikation mit einem geeigneten $\mathfrak{m}^2$ zu einer primären Zahl machen, etwa $\alpha = \mathfrak{p}\mathfrak{m}^2$. Dann ist $Q(\lambda, \alpha) = \left(\frac{\lambda}{\mathfrak{p}}\right) = - 1$. Folglich ist $Q(\lambda, \alpha)$ der eindeutig bestimmte Gruppencharakter der Gruppe $(R_1, R_2)$, welcher nicht der Hauptcharakter ist, er ist also $= 1$ dann und nur dann, wenn die primäre Zahl $\alpha$ zu $R_1$ gehört, d. h. wenn $\alpha$ auch hyperprimär nach $\mathfrak{l}$ ist. Für jede singuläre Primärzahl $\omega$ ist nun $Q(\lambda, \omega) = + 1$, also sind alle ungeraden singulären Primärzahlen auch hyperprimär nach $\mathfrak{l}$.

Gehört zweitens $\mathfrak{l}$ nicht zum engeren Hauptklassenverband, so wähle man ein ungerades Ideal $\mathfrak{r}$, so daß $\lambda = \mathfrak{l} \cdot \mathfrak{r}$ eine total positive Zahl ist. Da auch $\mathfrak{r}$ nicht dem engeren Hauptklassenverband angehört, gibt es nach Satz \Go{\Here-th-t-172}{172} unter den $e_0$ singulären Primärzahlen genau $e_0 - 1$ unabhängige, etwa $\omega_2, \ldots \omega_{e_0}$, so daß $Q(\omega_i, \mathfrak{r}) = + 1$ für $i = 2, 3, \ldots e_0$, und eine von jenen unabhängige, $\omega_1$, wofür $Q(\omega_1, \mathfrak{r}) = - 1$. Dieses $\omega_1$ ist dann sicher nicht hyperprimär nach $\mathfrak{l}$, denn andernfalls wäre nach Satz \Go{\Here-th-t-167}{167} \Pg{260}
\[\left(\frac{\omega_1}{\mathfrak{r}}\right) = \left(\frac{\lambda}{\omega_1}\right) \cdot \left(\frac{\omega_1}{\mathfrak{r}}\right) = + 1,\]
während das Produkt nach der Definition von $\omega_1$ gleich $- 1$ ist. Es gehört also $\omega_1$ zum Verband $R_2$ mod. $4\mathfrak{l}$. Daher gehört jede primäre Zahl zum Verband $\omega_1$ oder $\omega_1^2$ mod. $4\mathfrak{l}$. Wenn nun aber die ungeraden Zahlen $\alpha$ und $\beta$ demselben Verband mod. $4\mathfrak{l}$ angehören, so ist, wenn $\chi(\alpha) = \left(\frac{\lambda}{\alpha}\right)\left(\frac{\alpha}{\mathfrak{r}}\right)$ gesetzt wird,
\[\chi(\alpha) \cdot \chi(\beta) = \chi(\alpha\beta) = 1, \quad \text{weil } \alpha\beta \text{ hyperprimär mod. } \mathfrak{l},\]
d. h.
\[\chi(\alpha) = \chi(\beta).\]
Folglich kann keine der Zahlen $\omega_2, \ldots, \omega_{e_0}$ dem durch $\omega_1$ repräsentierten Verbande $R_2$ angehören, da sonst $\chi(\omega_2) = - 1$ wäre, während es nach der Definition von $\omega_2$ gleich 1 ist. Mithin sind $\omega_2, \ldots, \omega_{e_0}$ hyperprimär nach $\mathfrak{l}$, $\omega_1$ ist es nicht, womit Satz \Go{\Here-th-t-174}{174} bewiesen ist.

\AtKey{\Here-th-t-175}\emph{Satz 175. Es sei $\lambda = \mathfrak{l} \cdot \mathfrak{r}$ eine total positive Zahl, $\mathfrak{r}$ ein ungerades Ideal, $\mathfrak{l}$ ein Primfaktor von 2 Damit\Sic{84} die primäre, zu $\lambda$ teilerfremde ganze Zahl $\alpha$ hyperprimär nach $\mathfrak{l}$ ist, ist notwendig und hinreichend, daß}
\[\chi(\alpha) = \left(\frac{\lambda}{\alpha}\right)\left(\frac{\alpha}{\mathfrak{r}}\right) = + 1.\]

Daß die Bedingung notwendig ist, sagt Satz \Go{\Here-th-t-167}{167} aus. Daß sie hinreichend ist, zeigt der Beweis des vorigen Satzes auf folgende Art: Sei erstens $\mathfrak{l}$ äquivalent im engeren Sinne mit einem Idealquadrat; dann kann man ganze Zahlen $\beta$, $\varrho$, $\lambda$ so finden\Sic{85}, daß $\beta$ ungerade und zu $\alpha\mathfrak{r}$ teilerfremd
\[\lambda\beta^2 = \lambda_0\varrho, \quad \lambda_0 = \mathfrak{l} \cdot \mathfrak{r}_1^2, \quad \varrho = \mathfrak{r}\mathfrak{r}_1^2, \quad \lambda_0, \varrho \text{ total positiv}.\]
Dann ist
\[\chi(\alpha) = \left(\frac{\lambda\beta^2}{\alpha}\right)\left(\frac{\alpha}{\mathfrak{r}}\right) = \left(\frac{\lambda_0\varrho}{\alpha}\right)\left(\frac{\alpha}{\mathfrak{r}}\right) = \left(\frac{\lambda_0}{\alpha}\right)\left(\frac{\alpha}{\varrho}\right)\left(\frac{\alpha}{\mathfrak{r}}\right) = \left(\frac{\lambda_0}{\alpha}\right),\]
und $\left(\frac{\lambda_0}{\alpha}\right) = + 1$ ist die notwendige und hinreichende Bedingung, wie oben gezeigt, daß die primäre Zahl $\alpha$ auch hyperprimär ist.

Ist aber $\mathfrak{l}$ nicht im engeren Hauptklassenverband gelegen, so gibt es ja eine singuläre Primzahl\Sic{86} $\omega_1$, wofür $\left(\frac{\omega_1}{\mathfrak{r}}\right) = - 1$; und $1$, $\omega_1$ repräsentiert zugleich die beiden verschiedenen Restklassenverbände mod. $4\mathfrak{l}$, die aus primären Zahlen entstehen. Gehören $\alpha$ und $\omega_1^a$ ($a = 0$ oder $1$) demselben Verband mod. $4\mathfrak{l}$ an, so ist nach Satz \Go{\Here-th-t-167}{166}\Sic{87} $\chi(\alpha) = \chi(\omega_1^a) = (- 1)^a$, also $\chi(\alpha) = + 1$, wenn $\alpha$ hyperprimär nach $\mathfrak{l}$ ist, sonst $- 1$.

Satz \Go{\Here-th-t-175}{175} wird der \textbf{zweite Ergänzungssatz} genannt.

\setcounter{footnote}{0}\PaperStart{64}{§ 63. Eine Eigenschaft der Körperdifferente. Die Hilbertschen Klassenkörper vom Relativgrad 2}
\SecTitle{\Pg{261}§~63.}{Eine Eigenschaft der Körperdifferente. Die Hilbertschen Klassenkörper vom Relativgrad 2.}

Wir wollen zum Schluß zwei Anwendungen des Reziprozitätsgesetzes machen. Die erste betrifft die Idealklasse, welcher die Körperdifferente $\mathfrak{d}$ angehört.

\AtKey{\Here-th-t-176}\emph{Satz 176. Die Differente $\mathfrak{d}$ des Körpers $k$ ist stets äquivalent dem Quadrat eines Ideals in $k$.}

Wählen wir eine durch $\mathfrak{d}$ teilbare ganze Zahl $\omega$ in $k$ mit der Zerlegung
\[\omega = \mathfrak{a}\mathfrak{d}, \qquad \mathfrak{a} \text{ ungerade},\]
so brauchen wir zum Beweise unseres Satzes nach Satz \Go{\Here-th-t-170}{170} nur zu zeigen, daß für jede singuläre total positive Primärzahl $\varepsilon$ das Restsymbol $\left(\frac{\varepsilon}{\mathfrak{a}}\right) = + 1$ ist, wenn $(\varepsilon, \mathfrak{a}) = 1$.

Hierzu greifen wir auf die Formel \FR{0-199}{(199)} für Gaußsche Summen zurück und benutzen Satz \Go{\Here-th-t-156}{156}, welcher den Wert einer Summe bestimmt, die zu einem quadratischen Nenner gehört. Die zum Nenner $4\mathfrak{a}$ gehörige Summe $C\left(\frac{\varepsilon}{4\omega}\right)$, wo $(\varepsilon, \mathfrak{a}) = 1$, zerlegen wir nach \FR{0-169}{(169)} in eine Summe vom Nenner $4$ und eine vom Nenner $\mathfrak{a}$, indem wir ein ungerades Hilfsideal $\mathfrak{c}$ einführen, so daß
\[\mathfrak{a}\mathfrak{c} = \text{einer Zahl } \alpha, \quad \gamma = \frac{\alpha}{\omega} = \frac{\mathfrak{c}}{\mathfrak{d}}.\]
Dann ist nach \FR{0-169}{(169)}
\[C\left(\frac{\varepsilon}{4\omega}\right) = C\left(\frac{\varepsilon\gamma}{4\alpha}\right) = C\left(\frac{4\varepsilon\gamma}{\alpha}\right) C\left(\frac{\alpha\varepsilon\gamma}{4}\right),\]
und wenn $\varepsilon$ primär ist, ist die rechte Seite
\[= \left(\frac{\varepsilon}{\mathfrak{a}}\right) C\left(\frac{\gamma}{\alpha}\right) C\left(\frac{\alpha\gamma}{4}\right).\]
Für $\varepsilon = 1$ folgt insbesondere
\[C\left(\frac{1}{4\omega}\right) = C\left(\frac{\gamma}{\alpha}\right) C\left(\frac{\alpha\gamma}{4}\right)\]
und folglich
\FA{0-215}\[\left(\frac{\varepsilon}{\mathfrak{a}}\right) = \frac{C\left(\frac{\varepsilon}{4\omega}\right)}{C\left(\frac{1}{4\omega}\right)}. \tag{215}\]
Auf die letzten Summen wenden wir nun die Reziprozitätsformel \FR{0-199}{(199)} \Pg{262}an, wodurch sie in Summen vom Nenner $\varepsilon$ übergehen, welche nach Satz \Go{\Here-th-t-156}{156} unmittelbar sich bestimmen lassen.

Es wird
\[\frac{C\left(\frac{\varepsilon}{4\omega}\right)}{\left|\sqrt{N(4\mathfrak{a})}\right|} = \left|\sqrt{N\left(\frac{2}{\varepsilon}\right)}\right| e^{\frac{\pi i}{4} S(\operatorname{sgn} \omega\varepsilon)} C\left(\frac{- \gamma^2\omega}{\varepsilon}\right).\]
Ebenso ist
\[\frac{C\left(\frac{1}{4\omega}\right)}{\left|\sqrt{N(4\mathfrak{a})}\right|} = \left|\sqrt{N(2)}\right| e^{\frac{\pi i}{4} S(\operatorname{sgn} \omega)},\]
daher folgt aus \FR{0-215}{(215)}
\[\left(\frac{\varepsilon}{\mathfrak{a}}\right) = e^{\frac{\pi i}{4} S(\operatorname{sgn} \omega\varepsilon - \operatorname{sgn} \omega)} \cdot \frac{C\left(\frac{- \gamma^2\omega}{\varepsilon}\right)}{\left|\sqrt{N(\varepsilon)}\right|},\]
gültig für jede primäre, zu $\mathfrak{a}$ teilerfremde Zahl $\varepsilon$. Setzen wir jetzt voraus, daß $\varepsilon$ auch noch eine singuläre Zahl ist, so erhalten wir nach Satz \Go{\Here-th-t-156}{156} für die Summe $C\left(\frac{- \gamma^2\omega}{\varepsilon}\right)$ den Wert $\left|\sqrt{N(\varepsilon)}\right|$, und folglich
\[\left(\frac{\varepsilon}{\mathfrak{a}}\right) = e^{\frac{\pi i}{4} S(\operatorname{sgn} \omega\varepsilon - \operatorname{sgn} \omega)}, \quad \text{wenn } \omega = \mathfrak{a}\mathfrak{d}, \mathfrak{a} \text{ ungerade},\]
und $\varepsilon$ singuläre Primärzahl, $(\varepsilon, \mathfrak{a}) = 1$.

Ist endlich überdies $\varepsilon$ total positiv, so folgt $\left(\frac{\varepsilon}{\mathfrak{a}}\right) = + 1$, und daraus nach Satz \Go{\Here-th-t-170}{170}, daß $\mathfrak{a}$, also auch die Differente $\mathfrak{d}$, dem Hauptklassenverband angehört.

Da die Differenten von Relativkörpern sich nach Satz \Go{\Here-th-t-111}{111} zusammensetzen, so folgt aus dem eben Bewiesenen auch:

Die Relativdifferente $\mathfrak{D}_k$ eines Körpers $K$ in bezug auf einen Unterkörper $k$ ist stets einem Idealquadrat in $K$ äquivalent.

Da weiter die Relativnorm von $\mathfrak{D}_k$ gleich der Relativdiskriminante von $K$ in bezug auf $k$ ist, so ergibt sich, daß diese in $k$ ebenfalls einem Quadrat äquivalent ist. Und damit ist gezeigt:

\AtKey{\Here-th-t-177}\emph{Satz 177. Wenn das Ideal $\mathfrak{d}_k$ in $k$ Relativdiskriminante eines Körpers in bezug auf $k$ ist, so ist $\mathfrak{d}_k$ einem Quadrat in $k$ äquivalent.}

Als zweite Anwendung der Reziprozitätsgesetze wollen wir die Hilbertschen Klassenkörper von $k$ vom Relativgrad 2 untersuchen. Wir nennen mit Hilbert einen Körper \textbf{\Example{109}unverzweigt} in bezug auf $k$, wenn seine Relativdiskriminante gleich 1 ist. Die unverzweigten Körper, welche durch Adjunktion der Quadratwurzel einer Zahl aus $k$ zu $k$ entstehen, lassen sich angeben, denn nach Satz \Go{\Here-th-t-120}{120} entstehen sie durch Adjunktion der Quadratwurzel aus einer singulären Primär\Pg{263}zahl in $k$. Die Anzahl der verschiedenen Verbände singulärer Primärzahlen in $k$ ist aber nach Satz \Go{\Here-th-t-172}{172} gleich $2^{e_0} - 1$ (die Quadratzahlen werden ja nicht zu den singulären Primärzahlen mitgerechnet). Also gilt

\AtKey{\Here-th-t-178}\emph{Satz 178. Es gibt relativ zu $k$ genau $2^{e_0} - 1$ verschiedene unverzweigte Körper vom Relativgrade 2.}

Diese Körper stehen darnach im Zusammenhang mit den Idealklassen von $k$. Ist die engere Klassenzahl in $k$ ungerade, so gibt es überhaupt keinen unverzweigten Körper vom Relativgrade 2.

Der Zusammenhang mit den Idealklassen tritt noch deutlicher hervor in der Formulierung der Zerlegungsgesetze.

\AtKey{\Here-th-t-179}\emph{Satz 179. Es sei $\omega$ eine singuläre Primärzahl. Dann gibt es in der Gruppe der $h_0$ engeren Idealklassen eine Untergruppe $\mathfrak{G}(\omega)$ vom Grade $\frac{h_0}{2}$ von der Art, daß ein Primideal $\mathfrak{p}$ dann und nur dann im Körper $K(\sqrt{\omega}, k)$ zerfällt, wenn $\mathfrak{p}$ zu $\mathfrak{G}(\omega)$ gehört.}

Die Gesamtheit der ungeraden Ideale $\mathfrak{r}$, wofür $Q(\omega, \mathfrak{r}) = +1$, definiert nämlich in der Gruppe der engeren Klassenverbände nach Satz \Go{\Here-th-t-172}{172} eine Untergruppe vom Grade $2^{e_0-1}$. Da jeder Klassenverband aus $\frac{h_0}{2^{e_0}}$ engeren Klassen besteht, so sind die ungeraden Ideale $\mathfrak{r}$ mit $Q(\omega, \mathfrak{r}) = +1$ identisch mit den ungeraden Idealen, welche in den $\frac{h_0}{2}$ engeren Klassen dieser Gruppe $\mathfrak{G}(\omega)$ liegen.

Das gilt aber auch von den in 2 aufgehenden Primidealen $\mathfrak{l}$. Denn nach Satz \Go{\Here-th-t-119}{119} ist das in \Go{\Here-61}{§ 60} definierte Zerfällungssymbol $Q(\omega, \mathfrak{l}) = +1$, wenn die ungerade Zahl $\omega$ kongruent dem Quadrate einer Zahl aus $k$ mod. $\mathfrak{l}^{2c+1}$ ist, wo $\mathfrak{l}^c$ die höchste in 2 aufgehende Potenz von $\mathfrak{l}$ ist. Im anderen Falle ist für ungerade $\omega$ $Q(\omega, \mathfrak{l}) = -1$. Nun ist aber $\omega$ primär, und $\mathfrak{l}^{2c+1}$ und $\frac{4}{\mathfrak{l}^{2c}}$ sind teilerfremd, also ist $Q(\omega, \mathfrak{l})$ dann und nur dann $= +1$, wenn $\omega$ quadratischer Rest mod. $4\mathfrak{l}$ ist. Nach Satz \Go{\Here-th-t-175}{175} ist aber dies in der Tat nur durch die Idealklasse, welcher $\mathfrak{l}$ angehört, bedingt. Ist nämlich $\lambda = \mathfrak{l} \cdot \mathfrak{r}$ total positiv und $\mathfrak{r}$ ungerade, so ist $\omega$ dann und nur dann hyperprimär nach $\mathfrak{l}$, wenn $\left(\frac{\omega}{\mathfrak{r}}\right) = +1$.

Wegen dieser engen Beziehung zu den Idealklassen nennt man die Körper $K(\sqrt{\omega}, k)$ \textbf{Klassenkörper} zu $k$.

In der Art, wie wir die Theorie des relativquadratischen Körpers begründet haben, erscheint das Reziprozitätsgesetz als das erste, die \Pg{264}Existenz der Klassenkörper als eine Folge desselben. In den klassischen Begründungen von \emph{Hilbert} und \emph{Furtwängler} (bei der Untersuchung auch höherer Potenzreste) verläuft der Gedankengang umgekehrt. Es wird erst die Existenz der Klassenkörper auf anderem, übrigens sehr kompliziertem Wege bewiesen, ihr Zusammenhang mit den Idealklassen diskutiert und daraus dann das Reziprozitätsgesetz abgeleitet. Dabei ist das sog. \emph{Eisenstein}sche Reziprozitätsgesetz ein bisher unentbehrliches Hilfsmittel. Auf diesen Weg ist man in allen Fällen angewiesen, wo es sich um Körper von höherem Relativgrad als 2 handelt. Man hat bisher noch nicht solche transzendenten Funktionen entdeckt, welche, wie die Thetafunktionen unserer Theorie, eine Reziprozitätsbeziehung zwischen den Summen ergeben, die für höhere Potenzreste an Stelle der Gaußschen Summen treten. Einen neuen, mit dem Hilbertschen verwandten, sehr fruchtbaren Ansatz macht \emph{Takagi}\footnote{Über eine Theorie des relativ-Abelschen Zahlkörpers, Journal of the College of Science, Imperial University of Tokyo, Vol. XLI (1920).}, dem es damit auch gelingt, einen vollständigen Überblick über alle Relativkörper von $k$ zu gewinnen, die „relativ-Abelsch“ sind, d. h. zu $k$ in derselben Beziehung stehen, wie die Kreisteilungskörper zu $k(1)$.

\setcounter{footnote}{0}\PaperStart{65}{Zeittafel}
\FrontTitle{\Pg{265}Zeittafel.}

\begin{KNames}
Euclid (um 300 v. Chr.)

Diophant (um 300 n. Chr.)

Fermat (1601--1665)

Euler (1707--1783)

Lagrange (1736--1813)

Legendre (1752--1833)

Fourier (1768--1830)

Gauß (1777--1855)

Cauchy (1789--1857)

Abel (1802--1829)

Jacobi (1804--1851)

Dirichlet (1805--1859)

Liouville (1809--1882)

Kummer (1810--1893)

Galois (1811--1832)

Hermite (1822--1901)

Eisenstein (1823--1852)

Kronecker (1823--1891)

Riemann (1826--1866)

Dedekind (1831--1916)

Bachmann (1837--1920)

Gordan (1837--1912)

H. Weber (1842--1913)

G. Cantor (1845--1918)

Hurwitz (1859--1919)

Minkowski (1864--1909).
\end{KNames}

\setcounter{footnote}{0}\PaperStart{66}{Literaturangaben}
\FrontTitle{\Pg{266}Literaturangaben.}

Weitere Ausführungen der in diesem Buch dargestellten Theorieen findet der Leser in folgenden Büchern:

\begin{KBooks}
P. Bachmann, Allgemeine Arithmetik der Zahlkörper ($=$ Zahlentheorie, Bd. V). Leipzig 1905.

--- Die analytische Zahlentheorie ($=$ Zahlentheorie, Bd. II). Leipzig 1894.

--- Grundlehren der neueren Zahlentheorie, 2. Aufl. Berlin-Leipzig 1921.

--- Die Lehre von der Kreisteilung und ihre Beziehungen zur Zahlentheorie. Leipzig 1872.

P. G. Lejeune-Dirichlet, Vorlesungen über Zahlentheorie Herausgegeben\Sic{88} und mit Zusätzen versehen von R. Dedekind, 4. Aufl. Braunschweig 1894.

R. Fueter, Synthetische Zahlentheorie. Leipzig 1917.

--- Die Klassenkörper der komplexen Multiplikation und ihr Einfluß auf die Entwickelung der Zahlentheorie. (Bericht mit ausführlichem Literaturverzeichnis.) Jahresbericht der Deutschen Mathematiker-Vereinigung, Bd. 20 (1911).

K. Hensel, Zahlentheorie. Leipzig 1913.

D. Hilbert, Bericht über die Theorie der algebraischen Zahlkörper. Jahresbericht der Deutschen Mathematiker-Vereinigung, Bd. 4 (1897). Hier findet sich ein ausführliches Verzeichnis auch der älteren Literatur.

L. Kronecker, Vorlesungen über Zahlentheorie. Herausgegeben von K. Hensel. Bd. 1. Leipzig 1913.

E. Landau, Handbuch der Lehre von der Verteilung der Primzahlen, Bd. 1, 2. Leipzig 1910.

--- Einführung in die elementare und analytische Theorie der algebraischen Zahlen und der Ideale. Leipzig 1918.

H. Minkowski, Diophantische Approximationen. Eine Einführung in die Zahlentheorie. Leipzig 1907.

H. Weber, Lehrbuch der Algebra, Bd. 1--3, 2. Aufl. Braunschweig 1899/1908. (Bd. 3 unter dem Titel: Elliptische Funktionen und algebraische Zahlen.)
\end{KBooks}

\clearpage\endgroup
\begingroup\EnterEnglish
\bookmark[dest=\DestPrefix en-1,level=0]{English: AI translation}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{Preface}
\FrontTitle{\Pg{III}Preface.}

This book grew out of lectures I gave several times in Basel, Göttingen, and Hamburg. Its aim is to introduce the reader, without assuming any knowledge of number theory, to an understanding of the questions that now form the summit of the theory of algebraic \Example{115}number fields. The first seven chapters contain nothing new in substance;\Sic{1} as for the form, I have drawn the conclusion from developments in mathematics, and in arithmetic in particular, and have used the language and methods of group theory throughout, right from the start. For this purpose I have developed the necessary theorems on finite and infinite \Example{1}\Example{89}Abelian groups in \Go{\Here-C2}{Chapter II}. This makes for considerable simplifications in both form and concepts. Readers who know the theory may nevertheless find a few details of interest, such as the proof of the fundamental theorem on Abelian groups (\Go{\Here-9}{§ 8}), the theory of \Example{91}relative discriminants (\Go{\Here-37}{§ 36}, \Go{\Here-39}{38}), which I treat using Dedekind's original approach, and the way of finding the \Example{58}class number without the zeta function (\Go{\Here-51}{§ 50}).

The last chapter, the eighth, takes the reader to the summit of the modern theory. It gives a new proof of the most general \Example{81}quadratic reciprocity law in arbitrary algebraic number fields, one that uses \Example{103}theta functions and is substantially shorter than the proofs known so far. The method cannot be generalized, it is true; but it has the advantage of very quickly giving beginners a view of the new kinds of concepts that appear with \Example{76}power residues in algebraic number fields, and of making the \Example{48}higher reciprocity laws, too, easier for them to reach from here. The book ends by proving the existence of \Example{57}class fields of relative degree 2; here their existence follows from the reciprocity law.

\Pg{IV}The only prerequisites are the elements of \Example{10}differential and integral calculus and of algebra, and for the last chapter the elements of complex function theory as well.

I am indebted to Mr. Behnke, Mr. Hamburger, and Mr. Ostrowski for their help in reading the proofs of this book and for advice of many kinds. The publisher has kept to the plan for the book, drawn up before the war, with a persistence for which I am grateful, and despite unfavorable circumstances has now made its publication possible. The publisher deserves my special thanks for the trouble they have taken.

Hamburg, Mathematical Seminar, March 1923.

{\raggedleft E. Hecke.\par}

\KOpening{C1}{1}{\Pg{1}Chapter I.}{Elements of \Example{82}rational number theory.}{Chapter I. Elements of rational number theory}

\setcounter{footnote}{0}\PaperStart{2}{§ 1. Divisibility. Greatest common divisor. Modules. Prime numbers. Fundamental theorem of number theory}
\SecTitle{§~1.}{Divisibility. Greatest common divisor. \Example{65}Modules. Prime numbers. Fundamental theorem of number theory.}

The objects of arithmetic are, to begin with, the \Example{31}integers, $0, \pm 1, \pm 2, \ldots$, which we can combine to get integers again by addition, subtraction, multiplication, and (though not always) division. Higher arithmetic also subjects other real or complex numbers to similar methods of investigation. To derive its theorems it also uses analytic tools from other areas of mathematics, such as calculus and complex function theory. Since these too will come up in the last parts of this book, we assume that the reader is familiar with the totality of real and (ordinary) complex numbers, a domain of numbers in which the four arithmetic operations (except division by $0$) can be performed without restriction, as is usually explained more fully in the elements of algebra or differential calculus. In this broad domain of numbers, one number, the unit $1$, is singled out as the one that satisfies the equation
\[1 \cdot a = a\]
for every number $a$. From the number $1$ we get all the \emph{integers} in succession by adding and subtracting, and if we now also divide, we get the set of \emph{rational numbers}, the totality of quotients of integers. Not until later, from \Go{\Here-22}{§ 21} onward, will the concept of an “integer” be substantially extended.

In this introductory part we will briefly set out the basic facts of rational arithmetic insofar as they concern the divisibility properties of integers.

\Pg{2}Two \Example{30}rational integers $a, b$ always give integers again in the forms $a + b$, $a - b$, $a \cdot b$, but the quotient $\frac{a}{b}$ need not be an integer. If it is, this is a special property of $a$ and $b$ that we will express by the sign $\mathbf{b/a}$, in words: $b$ divides $a$ or $b$ goes into $a$, $b$ is a \textbf{divisor} of $a$ or $a$ is a multiple of $b$. Every integer $a (\neq 0)$ has the trivial divisors $\pm a$, $\pm 1$; $a$ and $-a$ have the same divisors; the only numbers that divide every number are the two “units” $1$ and $-1$. A nonzero integer $a$ always has only finitely many divisors, since their absolute values cannot exceed $|a|$; by contrast, $0$ is divisible by every other integer.

If $b \neq 0$ and is an integer, then among the multiples of $b$ no greater than a given number $a$ there is exactly one greatest, say $q \cdot b$, and then $a - qb = r$ is a nonnegative integer less than $|b|$. This integer $r$, uniquely determined by $a$ and $b$ through the requirement
\[a = qb + r, \quad q \text{ an integer}, \quad 0 \leq r < |b|,\]
is called the remainder on dividing $a$ by $b$, or the \textbf{remainder of $\mathbf{a}$ modulo $\mathbf{b}$.} The statement $b/a$ is thus equivalent to $r = 0$.

Let us now turn to the common divisors $c$ of two integers $a, b$, for which $c/a$ and $c/b$ hold. To begin with, there is again a uniquely determined greatest common divisor (abbreviated: \textbf{g.c.d.}); we denote it by $(\mathbf{a}, \mathbf{b}) = d$. By this definition we always have $d \geq 1$. To find the properties of this $(a, b)$, consider that $d/ax + by$ also always holds for all integers $x, y$. Now consider the set of all numbers $L(x, y) = ax + by$ as $x, y$ run through all integers. Clearly $d$ is also the g.c.d. of all the $L(x, y)$, since it divides every $L(x, y)$ and there is no greater number with this property: after all, no greater number is supposed to divide both $a = L(1, 0)$ and $b = L(0, 1)$. Let $d_0 = L(x_0, y_0)$ be the least of the positive numbers $L(x, y)$, so that
\FA{0-1}\[L(x, y) > 0 \quad \text{implies at once that} \quad L(x, y) \geq d_0. \tag{1}\]

We now show that every $n = L(x, y)$ is a multiple of $d_0$ and that $d = d_0$. To see this, find the remainder $r$ of $n$ mod. $d_0$:
\Pg{3}\[r = n - q \cdot d_0 = L(x - qx_0, y - qy_0).\]
Here $0 \leq r < d_0$; if $r > 0$, then by \FR{0-1}{(1)} we would have $r \geq d_0$, so we can only have $r = 0$, that is, $n = qd_0$. The numbers $L(x, y)$ are therefore precisely all the multiples of $d_0$, for every multiple $qd_0 = L(qx_0, qy_0)$ also occurs among the $L(x, y)$. Hence $d_0$ too is the g.c.d. of all the $L(x, y)$ and is therefore the same as $d$. In particular, it follows that:

\AtKey{\Here-th-t-1}\emph{Theorem 1. If $(a, b) = d$, then the equation}
\[n = ax + by\]
\emph{is solvable in integers $x, y$ if and only if $d/n$.}

And it follows further that every common divisor of $a$ and $b$ divides the g.c.d. of $a, b$.

To find the g.c.d. we use the familiar procedure that goes back to Euclid, the so-called \emph{Euclidean algorithm}. The point of the procedure is to reduce the calculation of $(a, b)$ to finding the g.c.d. of two smaller numbers. For from $a = qb + r$ it follows that the common divisors of $a$ and $b$ are the same as those of $b$ and $r$, and so $(a, b) = (b, r)$. For convenience let us assume $a > 0$, $b > 0$, and for symmetry set $a = a_1$, $b = a_2$. Let the remainder of $a_1$ mod. $a_2$ be $a_3$, and in general
\[a_{i+2} \text{ is the remainder of } a_i \text{ mod. } a_{i+1}, \quad \text{for } i = 1, 2, \ldots\]
as long as we can find the remainder, that is, as long as $a_{i+1} > 0$, with
\[a_i = q_i a_{i+1} + a_{i+2}, \quad 0 \leq a_{i+2} < a_{i+1}.\]
Since by this rule the $a_i$ for $i \geq 2$ form a decreasing sequence of integers, the procedure must end after finitely many steps, which can only happen when the remainder becomes zero. Say $a_{k+2} = 0$. Since
\[(a_1, a_2) = (a_2, a_3) = \cdots = (a_i, a_{i+1})\Sic{2} = (a_{k+1}, a_{k+2}) = (a_{k+1}, 0) = a_{k+1},\]
the last nonzero remainder $a_{k+1}$ is the g.c.d. we were looking for.

In proving Theorem \Go{\Here-th-t-1}{1} we used only one property of the set of numbers $L(x, y)$: that it is a module. We define this as follows:

\emph{Definition: A system $S$ of integers is called a \textbf{module} if it contains at least one nonzero number, and if whenever $m, n$ belong to $S$, so do $m + n$, $m - n$.}

\Pg{4}So if $m$ belongs to $S$, then so do $m + m = 2m$, $m + 2m = 3m$, and so on; but so do $m - m = 0$, $m - 2m = -m$, $m - 3m = -2m$, and so on. Thus, in general, $mx$ also belongs to $S$ for every integer $x$ whenever $m$ belongs to $S$, and consequently $mx + ny$ also belongs to $S$ for every pair of integers $x, y$ if $m, n$ do.

Using the proof of Theorem \Go{\Here-th-t-1}{1} as a guide, we can now prove the following very general theorem about modules:

\AtKey{\Here-th-t-2}\emph{Theorem 2. The numbers of a module $S$ are precisely all the multiples of a certain number $d$. The number $d$ is determined by $S$ up to a factor of $\pm 1$.}

For the proof, note that $S$ certainly contains positive numbers too. Let $d$ be the least positive number in $S$. If $n$ belongs to $S$, then by what precedes so does $n - qd$ for every integer $q$, in particular the remainder of $n$ mod. $d$, which is $< d$ but $\geq 0$ and so must be $= 0$. Thus every $n$ in $S$ is a multiple of $d$, and since $d$ belongs to $S$, so do all multiples of $d$. If $d'$ is a second number with the same property—that the numbers of $S$ are precisely the multiples of $d'$—then $d$ must be a multiple of $d'$, and conversely; that is, $d' = \pm d$.

If in an arbitrary linear form $a_1 x_1 + a_2 x_2 + \cdots + a_n x_n$ with integer coefficients $a_1, \ldots a_n$ we let $x_1, \ldots x_n$ run through all integers, the resulting range of values of the form is clearly a module. Thus in particular we have

\AtKey{\Here-th-t-3}\emph{Theorem 3. The \Example{113}range of values of a linear form in $n$ variables with integer coefficients not all zero is the same as the range of values of a certain form in \emph{one} variable, $d \cdot x$. Here $d$ is the g.c.d. of the coefficients of the original form.}

Thus for the equation (a so-called Diophantine equation)
\[k = a_1 x_1 + a_2 x_2 + \cdots + a_n x_n\]
to be solvable in integers $x_1, \ldots x_n$, it is necessary and sufficient that the g.c.d. of $a_1, \ldots a_n$ divide $k$.

If $(a, b) = 1$, we call $a$ and $b$ \textbf{\Example{102}coprime} or \textbf{\Example{95}relatively prime}. By Theorem \Go{\Here-th-t-1}{1}, the necessary and sufficient condition for $(a, b) = 1$ is that the equation
\[ax + by = 1\]
be solvable in integers $x, y$.

We state the most important rule for calculating with the symbol $(a, b)$:

\AtKey{\Here-th-t-4}\Pg{5}\emph{Theorem 4. For three integers $a, b, c$, with $c > 0$, we always have}
\FA{0-2}\[(a, b)c = (ac, bc). \tag{2}\]
Indeed, if $(a, b) = d$, the equation $ax + by = d$, which by Theorem \Go{\Here-th-t-1}{1} is certainly solvable, gives the equation $acx + bcy = cd$. Hence, again by Theorem \Go{\Here-th-t-1}{1}, $cd$ is a multiple of $(ac, bc)$; on the other hand, $cd$ is clearly a common divisor of $ac, bc$ and must therefore be $= (ac, bc)$.

We also note the concept of the \emph{least common multiple} of two numbers $a, b$. It is the least positive number $v$ that is divisible by both $a$ and $b$. For it we have
\FA{0-3}\[v = \frac{|a \cdot b|}{d}, \text{ if } (a, b) = d. \tag{3}\]
For by \FR{0-2}{(2)} we have
\[\left(\frac{a}{d}, \frac{b}{d}\right) = 1, \quad v = \left(\frac{a}{d} v, \frac{b}{d} v\right).\]
But $\frac{ab}{d}$ is a common divisor of $\frac{a}{d} v$ and $\frac{b}{d} v$, so it divides $v$, that is, $v \geq \frac{|ab|}{d}$; on the other hand, $\frac{ab}{d}$ is a number divisible by both $a$ and $b$ and hence is $\geq v$ in absolute value. So we can only have $\frac{ab}{d} = \pm v$.

Since the numbers divisible by $a$ and $b$ form a module and $v$ is the least positive number in it, every number divisible by $a$ and $b$ must be a multiple of $v$.

We now turn to the \emph{multiplicative \Example{119}decomposition} of a number $a$. If there is no decomposition into integer factors other than the trivial one, in which one factor is $\pm 1$ and the other $\pm a$, we call $a$ a \textbf{prime number}. There are such numbers, for example $\pm 2, \pm 3, \pm 5 \ldots$. We will not count the units $\pm 1$ as primes. If for simplicity we restrict ourselves to decomposing positive numbers $a$ into positive factors, we see first that every $a > 1$ is divisible by at least one positive prime, since the least positive divisor of $a$ that is $> 1$ clearly can only be prime. From the positive number $a$ we split off a prime $p_1$ by a decomposition $a = p_1 \cdot a_1$; from $a_1$, if it is $> 1$, we split off another prime $p_2$ by $a_1 = p_2 a_2$, and so on. Since the $a_1, a_2 \ldots$ form a decreasing sequence of positive integers, the procedure must come to an end after finitely many steps; that is, some $a_k$ must \Pg{6}become $= 1$. This represents $a$ as a product of primes $p_1 \cdot p_2 \ldots p_k$. So primes are the building blocks from which we can build every integer by multiplication. We now have

\AtKey{\Here-th-t-5}\emph{Theorem 5. \textbf{(\Example{22}Fundamental theorem of arithmetic.)} Every positive integer $> 1$ can be represented in one and—apart from the order of the factors—only one way as a product of positive primes.}

For this it suffices to show that a prime $p$ can divide a product of two integers $a \cdot b$ only if it divides at least one factor. But that follows from Theorem \Go{\Here-th-t-4}{4}. For if the prime $p$ does not divide $a$, then, being prime, it cannot have any divisor at all in common with $a$, so $(a, p) = 1$. Then for every positive integer $b$, by Theorem \Go{\Here-th-t-4}{4},
\[(ab, pb) = b.\]
Now if $p/ab$, it follows that $p/b$ too, so the prime $p$ must divide the other factor $b$ of the product $ab$. This theorem carries over at once to products of more than two factors.

To prove Theorem \Go{\Here-th-t-5}{5}, we consider two representations of a positive number $a$ as products of powers of distinct positive primes $p_i, q_i$:
\[p_1^{a_1} p_2^{a_2} \ldots p_r^{a_r} = q_1^{b_1} q_2^{b_2} \ldots q_k^{b_k}.\]
By what we have just proved, every prime $q$ divides at least one prime factor on the left-hand side and so is identical to some $p_i$. The $q_1, \ldots q_k$ therefore match the $p_1, \ldots p_r$, apart perhaps from their order, so $k = r$ as well. We number them so that $p_i = q_i$. Now if corresponding exponents were unequal, say $a_1 > b_1$, then on dividing the equation by $q_1^{b_1}$ we find that the left-hand side still has the factor $p_1 = q_1$, but the right-hand side no longer does. So $a_1 = b_1$ and, in general, $a_i = b_i$.

This theorem on the \emph{unique} decomposition of every number into prime factors gives us a substantially different method for deciding the questions treated above: for example, whether a given number $b$ divides another, $a$, how to find $(a, b)$ or the least common multiple of $a$ and $b$, and so on. For imagine $a$ and $b$ decomposed into their prime factors $p_1 \ldots p_r$:
\[a = p_1^{a_1} p_2^{a_2} \ldots p_r^{a_r}, \quad b = p_1^{b_1} p_2^{b_2} \ldots p_r^{b_r}.\]
\Pg{7}If we also allow zeros among the exponents $a_i, b_i$, then clearly $b/a$ holds if and only if we always have $a_i \geq b_i$. Further,
\[\begin{aligned} (a, b) &= p_1^{d_1} p_2^{d_2} \ldots p_r^{d_r} & \qquad d_i &= \operatorname{Min}(a_i, b_i) \quad i = 1, 2 \ldots r. \\ v &= p_1^{c_1} p_2^{c_2} \ldots p_r^{c_r} & \qquad c_i &= \operatorname{Max}(a_i, b_i) \quad i = 1, 2 \ldots r.\end{aligned}\]
That there are \emph{infinitely many primes} follows at once from the fact that
\[z = p_1 \cdot p_2 \ldots p_n + 1\]
is a number divisible by none of the primes $p_1, \ldots p_n$. So $z$ is divisible by at least one prime different from $p_1, \ldots p_n$, and consequently there are also $n + 1$ primes if there are $n$ primes.

\setcounter{footnote}{0}\PaperStart{3}{§ 2. Congruences and residue classes}
\SecTitle{§~2.}{Congruences and \Example{98}residue classes.}

From what precedes, an integer $n \neq 0$ at once determines a division of all integers according to the remainder they give mod. $n$. We put two integers $a, b$ that give the same remainder mod. $n$ in the same \textbf{“residue class mod. $n$”}, or more simply “class mod. $n$,” and write
\[a \equiv b \pmod{n}, \quad (a \text{ congruent to } b \text{ modulo } n),\]
which is thus equivalent to $n/a - b$. If $a$ is not congruent to $b$ modulo $n$, we write $a \not\equiv b \pmod{n}$. The statement $a \equiv 0 \pmod{n}$ says that $a$ is divisible by $n$. Each number is called a \emph{representative} of its class. Since the distinct remainders mod. $n$ are the numbers $0, 1, 2 \ldots |n| - 1$, the number of distinct residue classes mod. $n = |n|$. The following easily checked rules hold for calculating with congruences. If $a, b, c, d, n$ are integers, with $n \neq 0$, then:
\FA{0-I}\[a \equiv a \pmod{n}. \tag{I.}\]
\FA{0-II}\[\text{From } a \equiv b \pmod{n} \text{ it follows that } b \equiv a \pmod{n}. \tag{II.}\]
\FA{0-III}\[\text{From } a \equiv b \pmod{n} \text{ and } b \equiv c \pmod{n} \text{ it follows that } a \equiv c \pmod{n}. \tag{III.}\]
\FA{0-IV}\[\text{From } a \equiv b \pmod{n} \text{ and } c \equiv d \pmod{n} \text{ it follows that } a \pm c \equiv b \pm d \pmod{n}. \tag{IV.}\]
\FA{0-V}\[\text{From } a \equiv b \pmod{n} \text{ it follows that } ac \equiv bc \pmod{n}. \tag{V.}\]
In general, from $a \equiv b \pmod{n}$ and $c \equiv d \pmod{n}$ it also follows that $ac \equiv bd \pmod{n}$. In particular, $a^k \equiv b^k \pmod{n}$ for every positive integer $k$ whenever $a \equiv b \pmod{n}$. And by repeatedly applying IV and V we find: If $a \equiv b \pmod{n}$, then $f(a) \equiv f(b)$ \Pg{8}$\pmod{n}$, if $f(x)$ is a rational integral function of $x$ (a \Example{29}\Example{75}polynomial in $x$) with integer coefficients.

In short, as far as the integral rational operations (addition, subtraction, multiplication) are concerned, we can calculate with congruences modulo the same modulus just as we do with equations. Not so with division. From $ca \equiv cb \pmod{n}$ it does not follow that $a \equiv b \pmod{n}$, for the hypothesis means $n/c(a - b)$. Now if $(n, c) = d$, we also have
\[\left(\frac{n}{d}, \frac{c}{d}\right) = 1, \quad \frac{n}{d} \Big/ \frac{c}{d} \cdot (a - b),\]
and so by Theorem \Go{\Here-th-t-4}{4},
\[\frac{n}{d} \Big/ a - b, \text{ that is, } a \equiv b \left(\text{mod. } \frac{n}{d}\right).\]
For example: From $5 \cdot 4 \equiv 5 \cdot 1 \pmod{15}$ it does not follow that $4 \equiv 1 \pmod{15}$, but only that the congruence holds mod. $\frac{15}{5} = 3$. Thus we have

\AtKey{\Here-th-t-6}\emph{Theorem 6. From $ca \equiv cb \pmod{n}$ it follows that $a \equiv b \left(\text{mod. } \frac{n}{d}\right)$ if $(c, n) = d$, and conversely.}

Related to this is the fact:

\emph{A product of two integers may be congruent to zero mod. $n$, even though neither factor has this property.}

For example, $2 \cdot 3 \equiv 0 \pmod{6}$, but neither 2 nor 3 is $\equiv 0 \pmod{6}$. As for the relation between congruences modulo \emph{different moduli}, we see directly from the definition: If a congruence holds mod. $n$, it also holds modulo every divisor of $n$, in particular modulo $-n$. Further, if
\[a \equiv b \pmod{n_1} \text{ and } a \equiv b \pmod{n_2},\]
then we also have
\[a \equiv b \pmod{v},\]
where $v$ is the least common multiple of $n_1$ and $n_2$.

Since the residue classes modulo $n$ and modulo $-n$ coincide, it suffices to study the residue classes modulo a positive $n$.

We call a system of integers that contains exactly one representative from each residue class mod. $n$ a \textbf{\Example{111}complete residue system mod. $n$}. Since it consists of $|n|$ distinct numbers, $|n|$ numbers incongruent modulo $n$ always form a complete residue system mod. $n$, for example the numbers $0, 1, 2 \ldots |n| - 1$. More generally:

\AtKey{\Here-th-t-7}\emph{Theorem 7. If $x_1, x_2, \ldots x_n$ form a complete residue system mod. $n$} \Pg{9}\emph{($n > 0$), then $ax_1 + b, \ldots ax_n + b$ also form one, provided $a, b$ are integers and $(a, n) = 1$.}

For by Theorem \Go{\Here-th-t-6}{6} the $n$ numbers $ax_i + b$ $(i = 1, 2, \ldots n)$ are likewise incongruent modulo $n$.

The following theorem gives a way to represent a residue system modulo a composite modulus that is useful in a great many cases:

\AtKey{\Here-th-t-8}\emph{Theorem 8. If $a_1, a_2, \ldots a_n$ are pairwise coprime integers, then we get a complete residue system mod. $A$, where $A = a_1 \cdot a_2 \ldots a_n$, in the form}
\[L(x_1, \ldots x_n) = \frac{A}{a_1} c_1 x_1 + \frac{A}{a_2} c_2 x_2 + \cdots + \frac{A}{a_n} c_n x_n,\]
\emph{when the $x_i$ each run through a complete residue system mod. $a_i$ $(i = 1, 2, \ldots n)$ independently of one another. Here the $c_i$ can be any integers coprime to $a_i$.}

For there are $|A|$ of these numbers $L$, and they are incongruent mod. $A$. Indeed, if the congruence mod. $A$
\[L(x_1, \ldots x_n) \equiv L(x_1', \ldots x_n') \pmod{A}\]
holds, then it holds modulo each $a_i$ as well. Since
\[\frac{A}{a_k} \equiv 0 \pmod{a_i} \text{ for } k \neq i,\]
we then have for $i = 1, 2, \ldots n$
\[c_i \frac{A}{a_i} x_i \equiv c_i \frac{A}{a_i} x_i' \pmod{a_i},\]
and since $(c_i, a_i) = 1$ and $\left(\frac{A}{a_i}, a_i\right)\Sic{3} = 1$, Theorem \Go{\Here-th-t-6}{6} gives $x_i \equiv x_i' \pmod{a_i}$. So any two numbers $L$ of the kind that occur in Theorem \Go{\Here-th-t-8}{8} are always incongruent mod. $A$.

In the same way we prove that we get a complete residue system mod. $a \cdot b$ when in $x + by$ we let $x$ run through a complete residue system mod. $b$ and then let $y$ run through a complete residue system mod. $a$.

A characteristic of every residue class mod. $n$ is the g.c.d. of any number in the class and $n$. This really does depend only on the class, since from
\[a \equiv b \pmod{n} \text{ it follows that } a = b + qn\]
with an integer $q$, and hence every common divisor of $a$ and $n$ is also a common divisor of $b$ and $n$, and conversely. So it makes sense to speak of the \emph{g.c.d. of a residue class mod. $n$ and $n$}.

\Pg{10}In particular, we ask for the \emph{number of residue classes} mod. $n$ \emph{that are coprime to $n$}. Their number is Euler's function $\boldsymbol{\varphi}\mathbf{(n)}$. To begin with, $\varphi(n)$ is easy to determine when $n = p^k$ is a power of a positive prime $p$. For $\varphi(p^k)$ is the number of those among $1, \ldots p^k$ that are not divisible by $p$. The number of those that are divisible by $p$ is the number of multiples of $p$ from 1 to $p^k$, namely $p^{k-1}$, and therefore
\[\varphi(p^k) = p^k - p^{k-1} = p^k \left(1 - \frac{1}{p}\right).\]
To determine $\varphi(n)$ for composite $n$, we prove the

\emph{Lemma}: $\varphi(ab) = \varphi(a) \cdot \varphi(b)$ if $(a, b) = 1$.

By Theorem \Go{\Here-th-t-8}{8} we get a complete residue system mod. $ab$ in the form $ax + by$, where $x$ runs through a complete residue system mod. $b$ and $y$ through one mod. $a$. But for such a number to be coprime to $ab$, that is, to both $a$ and $b$, it is necessary and sufficient that $(ax, b) = 1$ and $(by, a) = 1$. Since $(a, b) = 1$, this means $(x, b) = 1$ and $(y, a) = 1$. We therefore get the numbers $ax + by$ coprime to $ab$ by letting $x$ run through the residue classes coprime to $b$ mod. $b$, and $y$ through the residue classes coprime to $a$ mod. $a$. This proves the lemma. Applying it several times gives the following when $n$ is decomposed into its positive prime factors: For $n = p_1^{a_1} p_2^{a_2} \ldots p_r^{a_r}$ we have
\FA{0-4}\[\varphi(n) = \varphi(p_1^{a_1}) \cdot \varphi(p_2^{a_2}) \ldots \varphi(p_r^{a_r}) = n \prod\limits_{p/n} \left(1 - \frac{1}{p}\right). \tag{4}\]
In the product, $p$ runs through all the distinct positive primes dividing $n$.

The complete system of residue classes coprime to $n$ mod. $n$ is called a \textbf{reduced system of residue classes} mod. $n$. It contains $\varphi(n)$ classes, and a system consisting of one representative from each of these classes is called a \textbf{complete \Example{85}reduced residue system mod. $\mathbf{n}$}. As in Theorem \Go{\Here-th-t-7}{7} we prove:

If $x_1, x_2, \ldots x_h$ form a complete reduced residue system mod. $n$, then $ax_1, ax_2, \ldots ax_h$ form one too, provided $(a, n) = 1$.

This gives us a very important statement about every number $a$ coprime to $n$. For by what we have just seen, each of the numbers $ax_1, \ldots ax_h$ is congruent to exactly one of the numbers $x_1, \ldots x_h$ mod. $n$. Hence the product of the numbers $ax_1, \ldots ax_h$ is congruent to the product $x_1 \ldots x_h$, that is,
\[a^h x_1 x_2 \ldots x_h \equiv x_1 x_2 \ldots x_h \pmod{n},\]
\Pg{11}and since every $x$ is coprime to $n$, it follows that
\[a^h \equiv 1 \pmod{n}.\]
So, since $h = \varphi(n)$, we have

\AtKey{\Here-th-t-9}\emph{Theorem 9. (Fermat's theorem.) For every number $a$ coprime to $n$ we have}
\[a^{\varphi(n)} \equiv 1 \pmod{n}.\]
If in particular $n$ is a prime $p$ $(> 0)$, then $\varphi(p) = p - 1$, and by multiplying by $a$ we get the congruence, now valid for every integer $a$,
\FA{0-5}\[a^p \equiv a \pmod{p}. \tag{5}\]

The significance of this theorem and the heart of its proof will become properly clear only in \Go{\Here-C2}{Chapter II}, when we bring the general concept of a group into these investigations. The theorem makes a statement about the solutions of the congruence $x^p - x \equiv 0 \pmod{p}$ and forms the basis of the theory of higher congruences.

\setcounter{footnote}{0}\PaperStart{4}{§ 3. Integral polynomials. Congruences between functions. Divisibility mod. p}
\SecTitle{§~3.}{\Example{32}Integral polynomials. \Example{25}Congruences between functions. Divisibility mod. $p$.}

If we let analogies from algebra guide us in developing the ideas we have set out so far, our next aim is to study how polynomials $f(x)$ with integer coefficients behave with respect to a modulus $n$, and then to ask whether a congruence $f(x) \equiv 0 \pmod{n}$ can be solved, to begin with, in integers $x$.

By an \emph{integral polynomial} $f(x) = c_0 + c_1 x + \cdots + c_k x^k$ we mean one for which $c_0, c_1, \ldots c_k$ are integers. Two integral \textbf{polynomials} $f(x)$ and $g(x)$, where $g(x) = a_0 + a_1 x + \cdots + a_k x^k$, \textbf{are called congruent modulo} $n$, or
\[f(x) \equiv g(x) \pmod{n},\]
if
\[c_i \equiv a_i \pmod{n} \text{ for } i = 0, 1, 2, \ldots k.\]
(For constants, that is, polynomials of the 0\textsuperscript{th} degree, this concept of congruence agrees with the one we have used so far.) This definition thus concerns how $f(x)$ and $g(x)$ behave as expressions in the variable $x$ itself, not merely at particular numerical values of $x$. Even if for all integer values $x_0$ we always have
\[f(x_0) \equiv g(x_0) \pmod{n},\]
\Pg{12}the polynomials $f(x)$ and $g(x)$ need not be congruent, as the example ($p$ a prime $> 0$)
\[x^p \equiv x \pmod{p}\]
shows. By Fermat's theorem this is a valid \emph{congruence between numbers} for every integer $x$; but the \emph{polynomials} $x^p$ and $x$ are not congruent to each other.

For these congruences between functions, exactly the same rules I--V on \Go{\Here-p-7}{page 7} hold as for congruences between numbers. The proof is just as simple, so we will not go into it.

\emph{Definition: Of two integral polynomials $f(x)$ and $g(x)$, we call $f(x)$ \textbf{divisible mod. $\mathbf{n}$} by $g(x)$ if there is a polynomial $g_1(x)$ of the same kind such that}
\[f(x) \equiv g(x) \cdot g_1(x) \pmod{n}.\]
\emph{If, further, $a$ is an integer such that}
\[f(a) \equiv 0 \pmod{n},\]
\emph{then $a$ is called a \textbf{root of $\mathbf{f(x)}$ mod. $\mathbf{n}$}.}

If $a$ is a root of $f(x)$ mod. $n$ and $a \equiv b \pmod{n}$, then clearly $b$ is also a root of $f(x)$ mod. $n$.

The following fact establishes the connection between roots mod. $n$ and divisibility mod. $n$:

\AtKey{\Here-th-t-10}\emph{Theorem 10. If $a$ is a root of the integral polynomial $f(x)$ mod. $n$, then $f(x)$ is divisible by $x - a$ mod. $n$, and conversely.}

For since $f(a) \equiv 0 \pmod{n}$, we have
\[f(x) \equiv f(x) - f(a) \pmod{n}.\]
But $\frac{f(x) - f(a)}{x - a}$ is an integral polynomial $g(x)$, because for every positive $m$
\[\frac{x^m - a^m}{x - a} = x^{m-1} + ax^{m-2} + a^2 x^{m-3} + \cdots + a^{m-2} x + a^{m-1}\]
is an integral polynomial and $f(x) - f(a)$ is an integral combination of expressions $x^m - a^m$. Hence
\[f(x) \equiv (x - a)\, g(x) \pmod{n}.\]
The converse is trivial.

If $f, g, g_1$ are integral polynomials and $f(x) \equiv g(x) g_1(x) \pmod{n}$, then, contrary to what the analogy with algebra might suggest, a root $a$ of $f(x)$ mod. $n$ need \emph{not} also be a root of $g(x)$ or $g_1(x)$ mod. $n$. For example,
\[x^2 \equiv (x - 2)(x - 2) \pmod{4}.\]
\Pg{13}4 is a root of $x^2$ mod. 4, but not a root of $x - 2$ mod. 4. Only for prime moduli do we have

\AtKey{\Here-th-t-11}\emph{Theorem 11. If $f(x) \equiv g(x) g_1(x) \pmod{p}$, where $p$ is a prime, then every root of $f(x)$ mod. $p$ is a root of at least one of the two polynomials $g(x)$, $g_1(x)$ mod. $p$.}

If the integer $a$ satisfies $f(a) \equiv 0 \pmod{p}$, then
\[g(a) \cdot g_1(a) \equiv f(a) \equiv 0 \pmod{p};\]
if the prime $p$ divides the product $g(a) \cdot g_1(a)$, it also divides one of the two factors.

\AtKey{\Here-th-t-12}\emph{Theorem 12. An integral polynomial $f(x)$ of degree $k$ has no more than $k$ incongruent roots modulo a prime modulus $p$, unless $f(x) \equiv 0 \pmod{p}$, that is, unless all its coefficients are divisible by $p$.}

The theorem holds for polynomials of degree 0, the constants. For if $f(x) = c_0$ is independent of $x$, then $f(x) \equiv 0 \pmod{p}$ has either 0 solutions—when $p$ does not divide $c_0$—or more than 0 solutions—namely, every integer—when $c_0$ is divisible by $p$, that is, when the polynomial $f(x) \equiv 0 \pmod{p}$. Now suppose our theorem has been proved for all polynomials of degree $\leq k - 1$. We then show that it holds for polynomials of degree $k$ as well. If $a$ is a root of $f(x)$ mod. $p$, by the proof of Theorem \Go{\Here-th-t-10}{10} we can write
\[f(x) \equiv (x - a) f_1(x) \pmod{p},\]
where $f_1(x)$ has degree at most $k - 1$. By Theorem \Go{\Here-th-t-11}{11} every root of $f(x)$ mod. $p$ is a root of $f_1(x)$ or a root of $x - a \;\mathrm{mod}\;p$ (or both). But $x - a \equiv 0 \pmod{p}$ has only one incongruent solution, and by hypothesis either $f_1(x) \equiv 0 \pmod{p}$ has at most $k - 1$ incongruent solutions—in which case $f(x)$ has at most $k - 1 + 1 = k$ solutions—or the polynomial $f_1(x) \equiv 0 \pmod{p}$, in which case the polynomial $f(x) \equiv 0 \pmod{p}$ as well. This proves the theorem by mathematical induction.

The theorem does not hold for composite moduli, as the example of $x^2 - 1$ modulo 8 shows. This polynomial of degree 2 has four incongruent roots mod. 8, namely $x = 1, 3, 5, 7$.

\AtKey{\Here-th-t-13}\emph{Theorem 13. If for two integral polynomials $f(x)$ and $g(x)$ we have}
\[f(x) \cdot g(x) \equiv 0 \pmod{p}, \quad p \text{ \emph{a prime number}},\]
\emph{then either $f(x) \equiv 0 \pmod{p}$ or $g(x) \equiv 0 \pmod{p}$, or both.}

Suppose the theorem were false, so that neither $f(x)$ nor $g(x) \equiv 0 \pmod{p}$. Then drop from $f(x)$ and $g(x)$ all terms divisible by $p$. We get \Pg{14}two nonzero polynomials $f_1(x)$, $g_1(x)$, none of whose coefficients is divisible by $p$, while at the same time
\[f(x) \equiv f_1(x), \quad g(x) \equiv g_1(x), \quad \text{so } f_1(x) \cdot g_1(x) \equiv 0 \pmod{p}.\]
The leading term of $f_1(x) \cdot g_1(x)$ must therefore, on the one hand, be $\equiv 0 \pmod{p}$, but on the other hand it is the product of the leading terms of $f_1(x)$ and $g_1(x)$. Since $p$ is a prime and none of the terms of $f_1(x)$ and $g_1(x)$ is divisible by $p$, the product of two such terms cannot be divisible by $p$ either. Hence the assumption is false, and the theorem is proved.

\emph{Definition: An integral polynomial $f(x)$ is called \textbf{primitive} if its coefficients are coprime, that is, if for every prime $p$ we have $f(x) \not\equiv 0 \pmod{p}$.}

Theorem \Go{\Here-th-t-13}{13} can then clearly also be stated as follows:

\AtKey{\Here-th-t-13a}\emph{Theorem 13a. The product of two primitive polynomials is again a primitive polynomial. (Gauss's theorem.)}

\setcounter{footnote}{0}\PaperStart{5}{§ 4. Congruences of the first degree}
\SecTitle{§~4.}{Congruences of the first degree.}

Polynomials of the first degree and their roots mod. $n$ are still easy to deal with. This leads to the theory of linear congruences with one or more unknowns.

Let the integers $a$, $b$, $n$ $(n > 0)$ be given. What can we say about the integer solutions $x$ of
\FA{0-6}\[ax + b \equiv 0 \pmod{n}? \tag{6}\]
Since whenever there are solutions, all the numbers of a residue class $\;\mathrm{mod}\;n$ occur as solutions at once, we ask only for the solutions that are incongruent mod. $n$. The answer is given by

\AtKey{\Here-th-t-14}\emph{Theorem 14. The congruence \FR{0-6}{(6)} has one solution, completely determined mod. $n$, if $(a, n) = 1$.}

For by Theorem \Go{\Here-th-t-7}{7}, $ax + b$ falls into the residue class 0 exactly once as $x$ runs through a complete residue system mod. $n$.

But if $(a, n) = d$ and \FR{0-6}{(6)} is solvable, then the congruence also holds mod. $d$ and gives the condition on $b$ that
\[b \equiv 0 \pmod{d}.\]

By Theorem \Go{\Here-th-t-6}{6}, \FR{0-6}{(6)} is then equivalent to
\[\frac{a}{d} x + \frac{b}{d} \equiv 0 \left(\text{mod. } \frac{n}{d}\right),\]
and by Theorem \Go{\Here-th-t-14}{14} this has exactly one solution $x_0$, completely determined mod. $\frac{n}{d}$. All \Pg{15}the solutions of \FR{0-6}{(6)} are thus the numbers
\[x = x_0 + \frac{n}{d} \cdot y\]
with $y$ an integer, and among them there are exactly $d$ distinct mod. $n$. We get them by letting $y$ run through a complete residue system mod. $d$.

\emph{If $(a, n) = d > 1$, then \FR{0-6}{(6)} is thus solvable only if $d/b$. But then the number of distinct solutions mod. $n$ is $d$.}

The congruence \FR{0-6}{(6)} is equivalent to an equation $ax + b = nz$, with $z$ an integer; that is, solving it is equivalent to solving the linear Diophantine equation $ax - nz = -b$. Applying Theorem \Go{\Here-th-t-1}{1} to this equation naturally leads to the same result. In particular, if $(a, n) = 1$, the congruence
\[aa' \equiv 1 \pmod{n}\]
always has exactly one solution $a'$ determined mod. $n$, and by multiplying by $a'$ we get the solution of the more general congruence $ax + b \equiv 0 \pmod{n}$ in the form
\[x \equiv -a'b \pmod{n}.\]
By Theorem \Go{\Here-th-t-9}{9}, incidentally, we can take $a'$ to be the number $a^{\varphi(n)-1}$.

We can think of several linear congruences with a single unknown $x$ but with different moduli as already put into the form
\FA{0-7}\[x \equiv a_1 \pmod{n_1}, \quad x \equiv a_2 \pmod{n_2}, \ldots \quad x \equiv a_k \pmod{n_k}. \tag{7}\]

If $x$, $y$ are two numbers that satisfy this system, then $x - y$ is divisible by each of the $n_i$, hence also by the least common multiple $v$ of $n_1, \ldots n_k$, that is, $x \equiv y \pmod{v}$. Conversely, if $x$ is a solution of \FR{0-7}{(7)} and $x \equiv y \pmod{v}$, then $y$ is also a solution. Thus the solutions of \FR{0-7}{(7)}, if there are any, are uniquely determined mod. $v$. We are interested only in the most important case:

\AtKey{\Here-th-t-15}\emph{Theorem 15. The $k$ congruences \FR{0-7}{(7)} have exactly one solution determined mod. $n_1 \cdot n_2 \ldots n_k$ if the moduli are pairwise coprime.}

To see this, with Theorem \Go{\Here-th-t-8}{8} in mind, set
\[x = \frac{v}{n_1} x_1 + \frac{v}{n_2} x_2 + \cdots + \frac{v}{n_k} x_k \qquad (v = n_1 \cdot n_2 \ldots n_k)\]
and find the $x_i$ from the congruences
\[\frac{v}{n_i} x_i \equiv a_i \pmod{n_i}, \qquad (i = 1, 2 \ldots k),\]
\Pg{16}which under the hypothesis is always possible by Theorem \Go{\Here-th-t-14}{14}. Any $x$ found this way is a solution of \FR{0-7}{(7)}.

Studying the roots of polynomials of higher degree mod. $n$ then leads to congruences of higher degree with one unknown. To tackle even the elements of this much more complicated theory, we must think more carefully about how we calculate with residue classes. What is essential here will meet us many times later on in other forms. So it makes sense to peel out the concept that can be realized in such different ways, and to study it for its own sake. It is the \emph{concept of a group}. The next chapter is devoted to it.

\KOpening{C2}{1}{\Pg{17}Chapter II.}{Abelian groups.}{Chapter II. Abelian groups}

\setcounter{footnote}{0}\PaperStart{6}{§ 5. The general concept of a group. Calculating with the elements of the group}
\SecTitle{§~5.}{The general concept of a group. Calculating with the elements of the group.}

\emph{Definition of a group:} A system $S$ of elements $A, B, C \ldots$ of any kind is called a \textbf{group} if the following conditions hold:

I. \emph{There is a rule (rule of \Example{59}composition) that always assigns to an element $A$ and an element $B$ a unique element of $S$, say $C$.}

We write this relation symbolically as
\[AB = C \quad \text{and} \quad C = AB \quad \text{or} \quad (AB) = C.\]
This composition need not be commutative in the elements $A$ and $B$; that is, $AB$ may differ from $BA$.

II. \emph{The associative law must hold for composition:} Thus for any three elements $A, B, C$ we always have
\[A(BC) = (AB)C.\]

III. \emph{If $A, A', B$ are any three elements of $S$, the following must hold:}
\[\begin{aligned}{}&\textit{From} \quad AB = A'B \quad \textit{it follows that} \quad A = A'. \\ &\textit{From} \quad BA = BA' \quad \textit{it follows that} \quad A = A'.\end{aligned}\]

IV. \emph{For any two elements $A, B$ of $S$, there is an element $X$ of $S$ such that $AX = B$, and an element $Y$ of $S$ such that $YA = B$.}

If the system $S$ has only finitely many distinct elements—let their number be $h$—then IV holds automatically as a consequence of I and III. For in $AX$ let $X$ run through the $h$ distinct elements $X_1, \ldots X_h$ of the group. By I, $AX$ is always an element of the group again, and by III the $h$ elements we get this way are all distinct. Consequently every element of the group appears exactly once, in particular \Pg{18}the element $B$; so there is an $X$ such that $AX = B$. The same reasoning applies to the second part of IV.

If a group contains infinitely many distinct elements, it is called an \textbf{infinite group}; otherwise it is a \textbf{finite \Example{37}group of \Example{38}order $\boldsymbol{h}$}, where $h$ is the number of its elements.

The property of being a group does not belong to a system $S$ in itself, but only with respect to a particular kind of composition. Under one kind of composition $S$ may be a group, while under another kind of combination the same elements need not form a group.

Examples of groups are:

The system of all integers under composition by addition. The system of all positive numbers (integers and fractions) under composition by multiplication.

The system of positive integers alone, on the other hand, does not form a group under composition by multiplication, because condition IV fails.

If we further regard two integers as equal whenever they are congruent to each other modulo a given modulus $n$, then the system of residues mod. $n$ forms a finite group of order $n$ under composition by addition.

Likewise the system of residues mod. $n$ coprime to $n$ forms a finite group of order $\varphi(n)$ under composition by multiplication. In all these examples the rule of combination is commutative. An example of a noncommutative group is the system of all rotations about the center of a regular solid, such as a cube, that carry the solid onto itself. Here the combination of two such rotations $A$ and $B$, denoted by $AB$, is the rotation we get by performing $B$ first and then $A$.

The set of all permutations of $n$ digits also forms a finite group. Composition of the permutation $A$ with $B$ means the permutation $AB$ that results when we apply $B$ and then apply $A$.

Suppose two groups $\mathfrak{G}_1$ and $\mathfrak{G}_2$ are given, with their elements marked by the indices 1 and 2 respectively. If we can set up a correspondence, unique in both directions (denoted by $\rightarrow$), between the elements of $\mathfrak{G}_1$ and $\mathfrak{G}_2$ in such a way that we always have the implication
\[\begin{array}{ll} \text{from} & A_1 \rightarrow A_2 \quad \text{and} \quad B_1 \rightarrow B_2 \\ \text{it follows that} & \qquad A_1 B_1 \rightarrow A_2 B_2,\end{array}\]
\Pg{19}then we call the two groups $\mathfrak{G}_1$ and $\mathfrak{G}_2$ \textbf{isomorphic}. Thus two isomorphic groups differ only in the names of their elements and of the operation that combines them. So any property that can be stated using only the group axioms I--IV holds, if it holds for one group, for every group isomorphic to it. In group theory, then, we do not distinguish between isomorphic groups.

Now let $\mathfrak{G}$ be a group. In what follows we will denote its elements by capital Latin letters. The combination provided by I defines the “product” of two elements of $\mathfrak{G}$. We now define the product of $k$ elements by mathematical induction:

\emph{Definition: Suppose we have already defined which element of $S$ is meant by a product $A_1 \cdot A_2 \cdot \ldots \cdot A_n$ of $n$ arbitrary elements $A_1, A_2, \ldots A_n$ of $S$. Then we define the product of $n + 1$ arbitrary elements $A_1, \ldots A_{n+1}$ of $\mathfrak{G}$ by the equation}
\[A_1 \cdot A_2 \ldots A_{n+1} = (A_1 \cdot A_2 \ldots A_n) \cdot A_{n+1}.\]
We now prove the

\emph{Lemma}: For any integer $k \geq 3$ we also have
\[A_1 \cdot A_2 \ldots A_k = A_1 \cdot (A_2 \cdot A_3 \ldots A_k).\]
For $k = 3$ this clearly holds by the associative law II. But if it holds for $k = n$, then it holds for $k = n + 1$ as well, as we see from
\[\begin{aligned} A_1 \cdot A_2 \ldots A_{n+1} &= (A_1 \cdot A_2 \ldots A_n) \cdot A_{n+1} = A_1 (A_2 A_3 \ldots A_n) \cdot A_{n+1} \\ &= A_1 \cdot (A_2 A_3 \ldots A_{n+1}).\end{aligned}\]
This proves the lemma in general.

It follows further, for $1 < l < k$, that
\[\begin{aligned} (A_1 \cdot A_2 \ldots A_l)(A_{l+1} \ldots A_k) &= [(A_1 \cdot A_2 \ldots A_{l-1}) \cdot A_l](A_{l+1} \ldots A_k) \\ &= (A_1 \cdot A_2 \ldots A_{l-1}) \cdot [A_l \cdot (A_{l+1} \ldots A_k)] \\ &= (A_1 A_2 \ldots A_{l-1})(A_l A_{l+1} \ldots A_k);\end{aligned}\]
that is, the two inner parentheses in the original product can be shifted one place to the left without changing the result. Consequently we can shift them any number of places to the right or left, so
\[(A_1 \cdot A_2 \ldots A_l)(A_{l+1} \ldots A_k) = A_1 \cdot A_2 \ldots A_k\]
\Pg{20}quite independently of where the parentheses stand. In a product of two parenthesized expressions, then, we can leave out the parentheses without changing the result, and by mathematical induction we can again easily prove the theorem for several parenthesized expressions:

\AtKey{\Here-th-t-16}\emph{Theorem 16. A product of $r + 1$ parenthesized expressions}
\[(A_1 \ldots A_{n_1}) \cdot (A_{n_1+1} \ldots A_{n_2}) \cdot (A_{n_2+1} \ldots A_{n_3}) \ldots (A_{n_r+1} \ldots A_k)\]
\emph{does not change if we leave out the parentheses, and so is independent of where they stand,}
\[= A_1 \cdot A_2 \ldots A_k.\]

\AtKey{\Here-th-t-17}\emph{Theorem 17. In every group there is exactly one element $E$ such that}
\[AE = EA = A\]
\emph{for every element $A$ of the group. $E$ is called the \textbf{\Example{12}unit element}.}

For by IV there is, for a given $A$, an $E$ such that
\[AE = A, \quad \text{hence also} \quad YAE = YA.\]
As $Y$ runs through all the group elements, by IV this holds for every $YA = B$, so $BE = B$ for every $B$, and $E$ is independent of $B$.

Likewise there is an $E'$ such that for every $A$ we have
\[E'A = A.\]
For $A = E$ it follows that
\[E'E = E,\]
and from $AE = A$ it follows for $A = E'$ that
\[E'E = E', \quad \text{hence} \quad E = E',\]
which proves the theorem. This unit element can therefore be left out when it occurs as a component of a product; it thus plays the part of the number 1 in ordinary multiplication and is also denoted by 1.

Finally, again by IV, for every $A$ there are an $X$ and a $Y$ such that
\[AX = E, \qquad YA = E.\]
By composing with $Y$ we get
\[\begin{gathered} YAX = YE, \quad \text{so} \quad EX = YE, \\ X = Y.\end{gathered}\]
We call the element $X$, thus uniquely determined by $A$, \Pg{21}the \textbf{recip}\textbf{rocal element} of $A$ and denote it by $A^{-1}$. It is defined by
\[A \cdot A^{-1} = A^{-1} \cdot A = E.\]
Now we can introduce powers of an element $A$:

For a positive integer $m$, by $A^m$ we mean a “product” of $m$ elements, each $= A$. By Theorem \Go{\Here-th-t-16}{16}, then, for any positive integers $m, n$ we have
\[A^{m+n} = A^m \cdot A^n = A^n \cdot A^m.\]
Further, by Theorem \Go{\Here-th-t-16}{16},
\[A^m \cdot (A^{-1})^m = E;\]
that is, $(A^{-1})^m$ is the reciprocal of $A^m$, hence $= (A^m)^{-1}$, and we denote this element by
\[A^{-m} = (A^{-1})^m = (A^m)^{-1}.\]
Finally, for every $A$ we set
\[A^0 = E.\]
Just as in elementary algebra, we prove for these powers with arbitrary integer exponents:

\AtKey{\Here-th-t-18}\emph{Theorem 18. For all integers $m, n$ we have}
\[\begin{gathered} A^m \cdot A^n = A^n \cdot A^m = A^{m+n} \\ (A^m)^n = (A^n)^m = A^{nm}.\end{gathered}\]
With the help of reciprocals we can solve an equation between group elements with one unknown: By multiplying by $A^{-1}$ we get from
\[AX = B: \quad X = A^{-1}B\]
and from
\[YA = B: \quad Y = BA^{-1}.\]

\setcounter{footnote}{0}\PaperStart{7}{§ 6. Subgroups. Division of the group according to a subgroup}
\SecTitle{§~6.}{Subgroups. Division of the group according to a subgroup.}

Suppose some of the elements of $\mathfrak{G}$ already form a group on their own with respect to the same rule of composition. Such a part is called a \emph{divisor} of $\mathfrak{G}$ or a \textbf{subgroup of $\mathfrak{G}$}. Let $\mathfrak{U}$ denote a particular subgroup, say, and let the distinct elements of $\mathfrak{U}$ (finitely or infinitely many) be $U_1, U_2, \ldots$. If $A$ is an arbitrary element of $\mathfrak{G}$, we write
\[A\mathfrak{U} = (AU_1, AU_2, \ldots)\]
\Pg{22}for the set of all the elements $AU_i (i = 1, 2, \ldots)$. We can now arrange the elements of $\mathfrak{G}$ in \textbf{\Example{87}rows}\footnote{These “rows” are also called “cosets,” although only the elements in the row $\mathfrak{U}$ form a group.} of the form $A\mathfrak{U}$; here the following holds:

\emph{Lemma}: If two rows $A\mathfrak{U}$ and $B\mathfrak{U}$ have one element in common, they have all their elements in common, and thus coincide apart from the order of the elements.

For if $AU_a = BU_b$ is a common element, it follows that $B = AU_a U_b^{-1}$, so
\[B\mathfrak{U} = (AU_a U_b^{-1} U_1, \quad AU_a U_b^{-1} U_2, \ldots).\]
Now by group property IV of $\mathfrak{U}$, for $i = 1, 2 \ldots$ the expression $U_a U_b^{-1} U_i$ runs through all the elements of $\mathfrak{U}$, so $A\mathfrak{U}$ and $B\mathfrak{U}$ do in fact coincide.

The number of distinct elements in a row $A\mathfrak{U}$ is clearly independent of the choice of $A$: it is the order of $\mathfrak{U}$. Let this order be $N$; here we may also have $N = \infty$. Every element $A$ of $\mathfrak{G}$ does occur in such a row: for example, $A$ occurs in $A\mathfrak{U}$, because $\mathfrak{U}$ is a group and so must contain the unit element $E$, and $AE = A$. Thus we get every element of $\mathfrak{G}$ exactly once by running through all the elements in the distinct rows $A\mathfrak{U}$. We express this symbolically by the equation
\[\mathfrak{G} = A_1\mathfrak{U} + A_2\mathfrak{U} + \cdots,\]
in which $A_1\mathfrak{U}, A_2\mathfrak{U}, \ldots$ denote the distinct rows of this kind.

If now $\mathfrak{G}$ is a \emph{finite} group of order $h$, then the order $N$ of $\mathfrak{U}$ is finite too, and so is the number of distinct rows, say $= j$. Since each element of $\mathfrak{G}$ occurs in exactly one row and each row contains exactly $N$ distinct elements, we have
\[h = j \cdot N,\]
and this proves

\AtKey{\Here-th-t-19}\emph{Theorem 19. In a finite group of order $h$, the order $N$ of every subgroup is a divisor of $h$.}

The quotient $\frac{h}{N} = j$ is called the \textbf{index} of the subgroup with respect to $\mathfrak{G}$.

If $\mathfrak{G}$ is an \emph{infinite} group, the order \Pg{23}of $\mathfrak{U}$ can be infinite, and so can the number of distinct rows; clearly at least one of the two must be infinite. Here too, the number of distinct rows is called the \textbf{index} of $\mathfrak{U}$ with respect to $\mathfrak{G}$, whether it is finite or not.

\emph{Our further investigations will for now concern finite groups.}

A system $S = (U_1, U_2, \ldots)$ of elements of a finite group $\mathfrak{G}$ forms a subgroup of $\mathfrak{G}$ provided only that every product of two elements $U$ belongs to $S$ again. For the group axioms II and III hold automatically, I holds by hypothesis, and in finite groups IV follows from the others.

So, for example, all the powers of an element $A$ of $\mathfrak{G}$ with positive exponents always form a subgroup of $\mathfrak{G}$. These powers cannot all be distinct, since $\mathfrak{G}$ has only finitely many elements. But from $A^m = A^n$ it follows that $A^{m-n} = E$. So some power of $A$ with nonzero exponent is always $= E$.

To get an overview of the exponents $q$ for which $A^q = E$, note that these exponents clearly form a \emph{module}. For from $A^q = E$ and $A^r = E$ it follows that $A^{q \pm r} = E$. Thus by Theorem \Go{\Here-th-t-2}{2}\Sic{4} these $q$ are precisely all the multiples of an integer $a (> 0)$. This exponent $a$, uniquely determined by $A$, is called the \textbf{order of $A$}. It has the property:

$A^r = E$ if and only if $r \equiv 0 \pmod{a}$.

The only element of order 1 is $E$.

More generally we have

\AtKey{\Here-th-t-20}\emph{Theorem 20. If $a$ is the order of $A$, then}
\[A^m = A^n, \text{ if and only if } m \equiv n \pmod{a}.\]
Consequently there are only $a$ distinct powers of $A$, say $A^0 = E, A^1, \ldots A^{a-1}$, and as we have just seen, these form a subgroup of $\mathfrak{G}$ of order $a$. It follows further from Theorem \Go{\Here-th-t-19}{19} that

\AtKey{\Here-th-t-21}\emph{Theorem 21. The order $a$ of every element of $\mathfrak{G}$ is a divisor of the order $h$ of $\mathfrak{G}$, and therefore we have}
\[A^h = E\]
\emph{for every element $A$.}

\setcounter{footnote}{0}\PaperStart{8}{§ 7. Abelian groups. Product of two Abelian groups}
\SecTitle{\Pg{24}§~7.}{Abelian groups. Product of two Abelian groups.}

The groups that occur in number theory are almost exclusively those whose law of composition is \emph{commutative}: $AB = BA$ for all their elements. Groups of this kind are called \textbf{Abelian groups}. In this section and the next we will look more closely at the structure of an arbitrary finite Abelian group. In what follows, let $\mathfrak{G}$ denote a finite Abelian group of order $h$.

\AtKey{\Here-th-t-22}\emph{Theorem 22. If a prime $p$ divides the order $h$ of $\mathfrak{G}$, then there is an element of order $p$ in $\mathfrak{G}$.}

Then let $C_1, C_2, \ldots C_h$ be the $h$ elements of $\mathfrak{G}$, with orders $c_1, c_2, \ldots c_h$ respectively. We form all the products
\FA{0-8}\[C_1^{x_1} \cdot C_2^{x_2} \ldots C_h^{x_h}, \tag{8}\]
in which each $x_i$ runs through a complete residue system mod. $c_i$. We thus get $c_1 \cdot c_2 \ldots c_h$ formally distinct products, including every element of $\mathfrak{G}$. And since two different representations of the same element give at once a representation of the unit element, all elements occur in the form \FR{0-8}{(8)} equally often, say $Q$ times. So
\[c_1 c_2 \ldots c_h = h \cdot Q.\]
The prime $p$ that divides $h$ must therefore divide at least one of the $c_i$, say $c_1$. Then
\[A = C_1^{\frac{c_1}{p}}\]
is by Theorem \Go{\Here-th-t-20}{20} an element of order $p$.

\AtKey{\Here-th-t-23}\emph{Theorem 23. Let $h = a_1 \cdot a_2 \ldots a_r$ and let the integers $a_1, \ldots a_r$ be pairwise coprime. Then every element $C$ of $\mathfrak{G}$ can be represented in one and only one way in the form}
\[C = A_1 \cdot A_2 \ldots A_r\]
\emph{subject to the conditions}
\[A_1^{a_1} = A_2^{a_2} \cdots = A_r^{a_r} = E.\]

To do this, choose $r$ integers $n_1, \ldots n_r$ so that
\[\frac{h}{a_1} n_1 + \frac{h}{a_2} n_2 + \cdots + \frac{h}{a_r} n_r = 1,\]
which by Theorem \Go{\Here-th-t-3}{3} is always possible under the hypothesis on the $a_i$. If we then set
\[A_i = C^{\frac{h}{a_i} n_i}, \qquad (i = 1, 2 \ldots r),\]
by Theorem \Go{\Here-th-t-21}{21} we \Pg{25}have
\[A_i^{a_i} = C^{h n_i} = E,\]
so we have the required representation
\[C = A_1 \cdot A_2 \ldots A_r.\]
To see that the representation is unique, let $C = B_1 \cdot B_2 \ldots B_r$ be another one of this kind. Then
\FA{0-9}\[(B_1 \cdot B_2 \ldots B_r)^{\frac{h}{a_1}} = (A_1 \cdot A_2 \ldots A_r)^{\frac{h}{a_1}}. \tag{9}\]
But because composition is commutative, which we use for the first time at this point, it follows from \FR{0-9}{(9)} that
\[B_1^{\frac{h}{a_1}} \cdot B_2^{\frac{h}{a_1}} \ldots B_r^{\frac{h}{a_1}} = A_1^{\frac{h}{a_1}} \cdot A_2^{\frac{h}{a_1}} \ldots A_r^{\frac{h}{a_1}}.\]
Now since $\frac{h}{a_1}$ is a multiple of each of $a_2, a_3 \ldots a_r$, the factors with indices $2, 3 \ldots r$ must all be $E$ by the hypothesis on the $A_i$, $B_i$, so
\[B_1^{\frac{h}{a_1}} = A_1^{\frac{h}{a_1}}.\]
Since $\left(a_1, \frac{h}{a_1}\right) = 1$, there are integers $x$, $y$ with $a_1 x + \frac{h}{a_1} y = 1$, and in view of
\[E = B_1^{a_1} = A_1^{a_1},\]
we therefore have
\[B_1 = B_1^{a_1 x + \frac{h}{a_1} y} = A_1^{a_1 x + \frac{h}{a_1} y} = A_1.\]
In general we get $A_i = B_i$ in the same way, which proves the uniqueness of the representation of $C$.

If $a_i'$ is the number of distinct elements $A$ with the property
\[A^{a_i} = E,\]
then the set of all of them clearly forms a subgroup of $\mathfrak{G}$ of order $a_i'$, because the product of two elements of this kind has the same property. At any rate, Theorem \Go{\Here-th-t-23}{23} gives
\FA{0-10}\[h = a_1' \cdot a_2' \ldots a_r' = a_1 \cdot a_2 \ldots a_r. \tag{10}\]
We now see that $a_i' = a_i$ must hold.

For if $p$ is a prime and $p/a_i'$, then by Theorem \Go{\Here-th-t-22}{22} there is an element of order $p$ among the elements $A$ with $A^{a_i} = E$, so $p/a_i$. Hence $a_i'$ has no prime factors other than those of $a_i$. By equation \FR{0-10}{(10)}, and since the $a_i$ are pairwise coprime, we must therefore have $a_i' = a_i$.

\Pg{26}We have thus proved:

\AtKey{\Here-th-t-24}\emph{Theorem 24. If $c/h$, $\left(\frac{h}{c}, c\right) = 1$ $(c > 0)$, then the set of all elements of $\mathfrak{G}$ with the property}
\[A^c = 1\]
\emph{forms a subgroup of order $c$.}

Theorem \Go{\Here-th-t-23}{23} suggests giving a special name to the relation of the group $\mathfrak{G}$ to the $r$ subgroups of the $A_1, \ldots A_r$ out of which, by that theorem, the group $\mathfrak{G}$ can be built. We can simply define $\mathfrak{G}$ as the “product” of these subgroups. But if, starting with two groups $\mathfrak{G}_1$ and $\mathfrak{G}_2$, we are first to define the group $\mathfrak{G}$ that contains $\mathfrak{G}_1$ and $\mathfrak{G}_2$ as subgroups and is then to be called the product of these subgroups, we must bear in mind that to begin with a “product” of an element of $\mathfrak{G}_1$ and an element of $\mathfrak{G}_2$ has no meaning at all.

We therefore proceed as follows: We mark the elements of the Abelian group $\mathfrak{G}_i$ $(i = 1, 2)$ with the index $i$. We now define a new group whose elements are the \emph{pairs} $(A_1, A_2)$, and stipulate:

1. $(A_1, A_2) = (B_1, B_2)$ means $A_1 = B_1$ and $A_2 = B_2$.

2. The rule of composition for these pairs is to be:
\[(A_1, A_2) \cdot (B_1, B_2) = (A_1 B_1, A_2 B_2).\]
This brings the $h_1 \cdot h_2$ new elements ($h_i$ is the order of $\mathfrak{G}_i$) together into an Abelian group $\mathfrak{G}$. Its unit element is $(E_1, E_2)$, where $E_i$ is the unit element of $\mathfrak{G}_i$. The $h_1$ elements $(A_1, E_2)$, with $A_1$ running through the group $\mathfrak{G}_1$, clearly form a subgroup of $\mathfrak{G}$, and this subgroup is isomorphic to $\mathfrak{G}_1$. Likewise the group of elements $(E_1, A_2)$ is isomorphic to $\mathfrak{G}_2$. The two subgroups have only the one element $(E_1, E_2)$ in common. Every element of $\mathfrak{G}$ can be represented in exactly one way as a product of two elements of the two subgroups:
\[(A_1, A_2) = (A_1, E_2) \cdot (E_1, A_2).\]
Finally, we define

3. $(A_1, E_2) = A_1$, $(E_1, A_2) = A_2$, so in particular $E_1 = E_2$. These stipulations “$=$” are allowed because the relation “$=$” has not yet been defined between the elements of $\mathfrak{G}$, $\mathfrak{G}_1$, and $\mathfrak{G}_2$, and combining \Pg{27}elements declared equal again gives equal results. We call the group $\mathfrak{G}$ thus defined by 1), 2), 3), with its $h_1 \cdot h_2$ elements $A_1 \cdot A_2$, the \textbf{product of the two groups} $\mathfrak{G}_1$ and $\mathfrak{G}_2$, and write
\[\mathfrak{G} = \mathfrak{G}_1 \cdot \mathfrak{G}_2 = \mathfrak{G}_2 \cdot \mathfrak{G}_1.\]

With this terminology, it follows at once from Theorem \Go{\Here-th-t-23}{23}, since the formation of these products is associative:

\AtKey{\Here-th-t-25}\emph{Theorem 25. Every finite Abelian group can be represented as a product of Abelian groups whose orders are \Example{79}prime powers.}

\setcounter{footnote}{0}\PaperStart{9}{§ 8. Basis of an Abelian group}
\SecTitle{§~8.}{Basis of an Abelian group.}

And now we can prove the following theorem, which gives us a complete picture of the structure of the most general finite Abelian group:

\AtKey{\Here-th-t-26}\emph{Theorem 26. (Fundamental theorem on Abelian groups.) In every Abelian group $\mathfrak{G}$ of order $h$ $(> 1)$ there are certain elements $B_1, \ldots B_r$, of orders $h_1, \ldots h_r$ $(h_i > 1)$ respectively, such that we get each element of $\mathfrak{G}$ exactly once in the form}
\[C = B_1^{x_1} B_2^{x_2} \ldots B_r^{x_r},\]
\emph{where the integers $x_i$ each run through a complete residue system mod. $h_i$, independently of one another. Moreover the $h_i = p_i^{k_i}$ are prime powers and $h = h_1 \cdot h_2 \ldots h_r$.}

$r$ such elements are called a \textbf{basis of $\mathfrak{G}$}.

From what precedes we see at once that the theorem holds for arbitrary $h$ if only we prove it for all Abelian groups of prime power order.

So now let the order $h$ of $\mathfrak{G} = p^k$, where $p$ is a prime and $k$ an integer, $\geq 1$. The order of every element of $\mathfrak{G}$ then has a value $p^\alpha$, where $0 \leq \alpha \leq k$ and $\alpha$ is an integer.

A system of $m$ elements $A_1, \ldots A_m$, of orders $a_1, \ldots a_m$ respectively, is called \textbf{independent} if
\[\begin{gathered} \text{from } A_1^{x_1} \cdot A_2^{x_2} \ldots A_m^{x_m} = E \text{ it follows that} \\ x_i \equiv 0 \pmod{a_i} \text{ for } i = 1, 2, \ldots m.\end{gathered}\]
For example, each element $A$ on its own is an independent element. The products of powers of $m$ independent elements clearly form a group containing exactly $a_1 \cdot a_2 \ldots a_m$ distinct elements. Along with $A_1, \ldots A_m$, the $m + 1$ elements $A_1, \ldots A_m, E$ are always independent, and conversely. We now agree always \Pg{28}to number the independent elements so that their orders form a nonincreasing sequence:
\[a_1 \geq a_2 \geq a_3 \ldots \geq a_m \geq 1.\]
We call this system of numbers, $a_1, a_2, \ldots a_m$, the system of rank numbers of $A_1, \ldots A_m$, or the \emph{rank $R$ of $A_1, \ldots A_m$.} We now put a definite ordering on the systems $R$. Suppose we are given two independent systems
\[\begin{aligned}{}& A_i \text{ of order } a_i = p^{\alpha_i} \qquad (i = 1, 2, \ldots m) \\ & B_q \text{ of order } b_q = p^{\beta_q} \qquad (q = 1, 2, \ldots n).\end{aligned}\]
If $m \neq n$ and, say, $m > n$, we set $\beta_{n+1} = \beta_{n+2} \cdots = \beta_m = 0$. The two systems are said to have \emph{the same rank} if $\alpha_i = \beta_i$ for every $i = 1, \ldots m$. Otherwise the rank of $(A_1, \ldots A_m)$ is said to be \emph{higher} or \emph{lower} than that of $(B_1, \ldots B_n)$ according as, for the first nonzero difference, $\alpha_i - \beta_i > 0$ or $< 0$. So removing or adjoining elements $E$ does not change the rank. If the rank of $(A_1, \ldots)$ is higher than that of $(B_1, \ldots)$, and that in turn is higher than the rank of $(C_1, \ldots)$, then the rank of $(A_1, \ldots)$ is also higher than that of $(C_1, \ldots)$. For the rank of systems of elements independent of one another and distinct from $E$, there are clearly at most $h^h$ possibilities. Hence there are systems of independent elements of the highest possible rank; we will call these simply \emph{maximal systems}. Let $B_1, \ldots B_r$ be a maximal system with no element $= E$. \emph{We show that} $B_1, \ldots B_r$ \emph{is a system of \Example{6}basis elements.} For this we need only show that every element of $\mathfrak{G}$ can be represented as a product of powers of the $B_i$; the following lemmas serve this purpose:

\emph{Lemma} a). None of the elements $B_1, \ldots B_r$ can be the $p$\textsuperscript{th} power of an element of $\mathfrak{G}$.

For if, say, $B_m = C^p$, then the system we get by replacing $B_m$ by $C$ among the $B_1, \ldots B_r$ and renumbering if necessary would also be independent, but clearly of higher rank than the maximal system $B_1, \ldots B_r$, which is impossible.

\emph{Lemma} b). If we replace one of the $B$ in the system $B_1, \ldots B_r$, say $B_m$, by
\[A = B_m^u B_{m+1}^{x_{m+1}} \ldots B_r^{x_r},\]
where $u \not\equiv 0 \pmod{p}$ but the $x_i$ are arbitrary integers, then \Pg{29}the rank does not change, and the new system is again a maximal system.

For $A$ has the same order as $B_m$, since the orders of $B_{m+1}, \ldots B_r$ are no greater than that of $B_m$ and thus are divisors of it. Further, every product of powers of $A, B_{m+1}, \ldots B_r$ can also be represented as a product of powers of $B_m, B_{m+1}, \ldots B_r$, and conversely. The new system is therefore also independent, and hence a maximal system.

\emph{Lemma} c). If an element $C^p$ can be represented as a product of powers of the $B_i$, the same holds for $C$.

For if
\FA{0-11}\[C^p = B_1^{x_1} \ldots B_r^{x_r}, \tag{11}\]
then $x_i \equiv 0 \pmod{p}$ holds for all the exponents. For if $x_m = u$ were the first exponent not divisible by $p$, we could replace $B_m$ in the system of the $B_i$ by
\[A = B_m^{u} B_{m+1}^{x_{m+1}} \ldots B_r^{x_r} = C^p B_1^{-x_1} \ldots B_{m-1}^{-x_{m-1}}.\]
By b) this new system would again be a maximal system, but it would contain the $p$\textsuperscript{th} power of an element, namely $A$, contrary to a). So in \FR{0-11}{(11)} we can set $x_i = p y_i$ with integers $y_i$, and hence
\[(C^{-1} B_1^{y_1} \ldots B_r^{y_r})^p = 1.\]
Now if $C$ could not be represented as a product of powers of the $B_i$, neither could any $C^n$ with $n \not\equiv 0 \pmod{p}$, and the expression in parentheses above would also be
\[C' = C^{-1} B_1^{y_1} \ldots B_r^{y_r} \neq 1,\]
hence an element of order $p$. So the $r + 1$ elements
\[B_1, B_2, \ldots B_r, C'\]
would also be independent and would be correctly arranged by order, from greatest to least (since the order of $B_r$ is greater than 1 and hence $\geq p$), but would have a higher rank than the maximal system $B_1, \ldots B_r$, which is impossible. So the assumption is false, and c) is proved.

But repeated application of c) shows that every element $A$ of $\mathfrak{G}$ can be represented by the $B_i$. For if $A$ has order $p^m$, then
\[A^{p^m} = 1\]
can certainly be represented by the $B_i$; by c), so can $A^{p^{m-1}}$, and so can $A^{p^{m-2}}$ if $m > 1$, and so on, until we reach $A^{p^0} = A$ itself.

\Pg{30}The elements of a basis of $\mathfrak{G}$ are not uniquely determined by $\mathfrak{G}$. Yet certain properties of the basis are characteristic of $\mathfrak{G}$ itself. The most important constant determined by $\mathfrak{G}$ alone is the number $e = e(p)$ of basis elements whose orders are divisible by the prime $p$; we call $e$ \textbf{the \Example{9}basis number belonging to $p$}. That it is independent of the choice of basis elements is shown by

\AtKey{\Here-th-t-27}\emph{Theorem 27. If $p$ is a prime, then the number of distinct elements of $\mathfrak{G}$ with the property}
\[A^p = 1\]
\emph{is $p^e$, where $e$ is the basis number belonging to $p$.}

For if $B_1, B_2, \ldots B_e$ are the basis elements whose orders are powers of $p$, then from
\[A = B_1^{x_1} B_2^{x_2} \ldots B_e^{x_e} B_{e+1}^{x_{e+1}} \ldots B_r^{x_r} \text{ and } A^p = 1\]
we get the series of congruences
\[p x_i \equiv 0 \pmod{h_i} \qquad i = 1, 2, \ldots r,\]
and thus for $i = e + 1, \ldots r$, since $(h_i, p) = 1$, we get $x_i \equiv 0 \pmod{h_i}$, and for $i = 1, 2, \ldots e$, since $h_i = p^{k_i}$,
\[x_i \equiv 0 \left(\text{mod. } \frac{h_i}{p}\right);\]
conversely, these congruences also imply the equation $A^p = 1$. The number of solutions of each of these congruences that are incongruent mod. $h_i$ is 1 for $i = e + 1, \ldots r$ and $p$ for $i = 1, 2, \ldots e$. Hence the number of incongruent systems of solutions is $p^e$.

The statement also holds when $p$ does not divide the group order $h$, since then $e = 0$.

The simplest Abelian groups arise by taking powers of an element: $A^0 = 1, A, A^2, \ldots$ and $A^{-1}, A^{-2}, \ldots$. If all the elements of an Abelian group are powers of a single one of them, the group is called \textbf{cyclic}, and $A$ a \textbf{\Example{17}generating element} of the group. We have

\AtKey{\Here-th-t-28}\emph{Theorem 28. An Abelian group $\mathfrak{G}$ of order $h$ is cyclic if and only if, for every prime $p$ dividing $h$, the number of elements $A$ with $A^p = 1$ is $p$.}

By the preceding theorem, this condition is equivalent to the following: The basis number belonging to $p$ must be $= 1$.

The condition is necessary. For if
\[C, C^2, \ldots C^{h-1}, C^h = 1\]
\Pg{31}are the $h$ elements of $\mathfrak{G}$, then from $A^p = 1$ for $A = C^x$ we get
\[\begin{aligned} px &\equiv 0 \pmod{h} \\ x &\equiv 0 \left(\text{mod. } \frac{h}{p}\right);\end{aligned}\]
that is, mod. $h$ the exponent $x$ has one of the $p$ values $\frac{h}{p}, 2\frac{h}{p}, \ldots p \cdot \frac{h}{p}$, and conversely this also gives $p$ distinct elements $A$ with $A^p = 1$.

But the condition is also sufficient; for if the decomposition of $h$ into distinct prime factors is $h = p_1^{k_1} \ldots p_r^{k_r}$, then by hypothesis each $p_i$ has only one basis element belonging to it. So all elements of $\mathfrak{G}$ have the form
\[A = B_1^{x_1} \ldots B_r^{x_r},\]
where
\[B_i^{h_i} = 1 \quad \text{with} \quad h_i = p_i^{k_i}.\]
But then we get $h$ distinct elements, hence all elements of $\mathfrak{G}$, if for example we take the successive powers of
\[C = B_1 \cdot B_2 \ldots B_r.\]
For if $u$ is the order of $C$, then because the $B$ form a basis we have
\[u \equiv 0 \pmod{h_i} \quad \text{for} \quad i = 1, 2, \ldots r,\]
and since the $h_i$ are pairwise coprime, $u$ is divisible by $h_1 \ldots h_r = h$, so $= h$, since it cannot be greater.

\setcounter{footnote}{0}\PaperStart{10}{§ 9. Composition of cosets. The factor group}
\SecTitle{§~9.}{Composition of \Example{66}cosets. The \Example{19}factor group.}

If $\mathfrak{U}$ is a subgroup of the Abelian group $\mathfrak{G}$, and hence itself Abelian, then $\mathfrak{U}$ gives rise to another group. For by \Go{\Here-7}{§ 6}, $\mathfrak{U}$ uniquely determines the rows or cosets $A\mathfrak{U}$. There are $\frac{h}{N}$ of them, where $N$ is the order of $\mathfrak{U}$; we denote them by $R_1, R_2, \ldots$. We now set a law of combination for the $R$ on the basis of the following observation. If $A_1$ and $A_1'$ are elements of $R_1$, and $A_2$ and $A_2'$ elements of $R_2$, then $A_1 A_2$ and $A_1' A_2'$ belong to the same row $R_3$. For
\[\begin{aligned} A_1' &= A_1 U_1 \\ A_2' &= A_2 U_2,\end{aligned}\]
where $U_1, U_2$ are elements of $\mathfrak{U}$, so $A_1' A_2' = A_1 A_2 U_1 U_2$ (here we use that the combination of elements of $\mathfrak{G}$ is \Pg{32}commutative). Since $A_1 A_2$ and $A_1' A_2'$ differ only by a factor from $\mathfrak{U}$, they belong to the same row $R_3$, and so $R_3$ is uniquely determined by $R_1$ and $R_2$. We write
\[R_1 \cdot R_2 = R_3.\]
With this composition of the $R$, the group axioms I--III hold. Moreover, the composition is clearly commutative. Hence the rows $R$ form an Abelian group $\mathfrak{R}$ of order $\frac{h}{N}$.

\emph{Definition: The group $\mathfrak{R}$ we have just defined is called the \textbf{factor group} of $\mathfrak{U}$. Its order is the index of $\mathfrak{U}$. We write}
\[\mathfrak{R} = \mathfrak{G}/\mathfrak{U}.\]
We can also describe it as follows: It arises from $\mathfrak{G}$ when we do not distinguish two elements of $\mathfrak{G}$ whenever they differ from one another only by an element of $\mathfrak{U}$ as a factor, and otherwise keep the rule of composition of $\mathfrak{G}$.

Later on we will apply these concepts chiefly to the case where $\mathfrak{U}$ is the group of elements of $\mathfrak{G}$ that can be represented as $p$\textsuperscript{th} powers of elements of $\mathfrak{G}$, with $p$ a prime dividing $h$. For this particular subgroup $\mathfrak{U}$ let us now use the notation $\mathfrak{U}_p$. We have

\AtKey{\Here-th-t-29}\emph{Theorem 29. The order of $\mathfrak{G}/\mathfrak{U}_p$ is $p^e$ when $e$ is the basis number belonging to $p$ for $\mathfrak{G}$. The group $\mathfrak{G}/\mathfrak{U}_p$ is isomorphic to the group of elements $C$ of $\mathfrak{G}$ with $C^p = 1$.}

Indeed, from Theorem \Go{\Here-th-t-26}{26} we see that every element $X$ of $\mathfrak{G}$ can be represented in the form
\[X = B_1^{x_1} B_2^{x_2} \ldots B_e^{x_e} A^p,\]
where the $B_1, \ldots B_e$ are the $e$ basis elements belonging to the prime $p$, and the $e$ numbers $x_1, \ldots x_e$ are uniquely determined mod. $p$ by $X$, while $A^p$ is a suitably chosen $p$\textsuperscript{th} power, that is, an element of $\mathfrak{U}_p$. Such an element $X$ is a $p$\textsuperscript{th} power if and only if $x_i \equiv 0 \pmod{p}$ for every index. Thus the number of rows or cosets determined by $\mathfrak{U}_p$ is the number of distinct systems of $x_i$ mod. $p$, that is, $= p^e$. The $p$\textsuperscript{th} power of every coset is identical to the system $\mathfrak{U}_p$ itself. That is, in the group $\mathfrak{G}/\mathfrak{U}_p$\Sic{5} of order $p^e$, every element other than the unit element has order $p$. So $\mathfrak{G}/\mathfrak{U}_p$ must have exactly $e$ basis elements, each of order \Pg{33}$p$. By Theorem \Go{\Here-th-t-27}{27} the group of the $C$ with $C^p = 1$ has the same structure. We see, moreover, that in the factor group the $e$ rows
\[B_i \mathfrak{U} \qquad i = 1, 2, \ldots e\]
form a system of basis elements, and that in the group of the $C$ with $C^p = 1$ the $e$ elements
\[B_i^{\frac{h_i}{p}} \qquad i = 1, 2, \ldots e\]
are basis elements. Hence the two groups are isomorphic.

\setcounter{footnote}{0}\PaperStart{11}{§ 10. Characters of Abelian groups}
\SecTitle{§~10.}{Characters of Abelian groups.}

Since the law of composition of an Abelian group is commutative, like ordinary multiplication, the symbolic equation $A^h = 1$ makes its elements behave formally like $h$-th \Example{13}roots of unity, that is, like certain numbers. It is natural to ask whether we can turn the study of Abelian groups generally into a question about numbers, say as follows:

To each element $A$ of a given Abelian group $\mathfrak{G}$ we are to assign a number, denoted by $\chi(A)$, say, so that for any two elements $A$, $B$ of $\mathfrak{G}$ we always have
\FA{0-12}\[\chi(A) \cdot \chi(B) = \chi(AB), \tag{12}\]
and thus multiplication of the assigned numbers corresponds to composition of the elements.

The fundamental theorem gives us all these “functions” $\chi(A)$ as follows.

We leave the trivial solution “$\chi(A) = 0$ for all $A$” aside.

First, for the unit element we must have
\[\chi(E) = 1.\]
Indeed, for every $A$ we have
\[\chi(A)\, \chi(E) = \chi(A \cdot E) = \chi(A).\]

If, further, $B_1, \ldots B_r$ is a basis of $\mathfrak{G}$, then repeated use of \FR{0-12}{(12)} gives
\FA{0-13}\[\begin{gathered} A = B_1^{x_1} \cdot B_2^{x_2} \ldots B_r^{x_r} \\ \chi(A) = \chi(B_1)^{x_1} \ldots \chi(B_r)^{x_r}.\end{gathered} \tag{13}\]
Thus $\chi(A)$ is known for every element $A$ once it is known for the $r$ basis elements $B_i$. But the values $\chi(B_i)$ are not \Pg{34}arbitrary. They must be chosen so that all systems of exponents $x_i$ that lead to the same $A$ also give the same value for $\chi(A)$ in \FR{0-13}{(13)}. That is, $\chi(B_i)$ must be a number such that
\[\chi(B_i)^{x_i}\]
depends only on the value of $x_i$ mod. $h_i$. Since $1 = \chi(E) = \chi(B_i^{h_i}) = \chi(B_i)^{h_i}$, we have $\chi(B_i) \neq 0$, so it is an $h_i$-th root of unity.

But this condition is also sufficient. For let
\[\chi(B_m) = \zeta_m\]
for $m = 1, \ldots r$, with arbitrary $h_m$-th roots of unity
\[\zeta_m = e^{\frac{2\pi i}{h_m} \cdot a_m}, \qquad (a_m \text{ an arbitrary integer});\]
we then define
\FA{0-14}\[\chi(A) = \zeta_1^{x_1} \ldots \zeta_r^{x_r}, \quad \text{if } A = B_1^{x_1} \ldots B_r^{x_r}. \tag{14}\]
Since the expression $\chi(A)$ does in fact depend only on the residue class to which each $x_m$ belongs mod. $h_m$, and since that class is uniquely determined by the element $A$, this defines $\chi(A)$ uniquely, and it also satisfies condition \FR{0-12}{(12)}. Now there are exactly $h_m$ distinct roots of unity of degree $h_m$, corresponding to the values $a_m = 1, 2, \ldots h_m$. So there are exactly $h = h_1 \cdot h_2 \ldots h_r$ formally distinct functions $\chi(A)$, and no two of them are identical on all elements, since they differ on at least one basis element. This proves:

\AtKey{\Here-th-t-30}\emph{Theorem 30. There are exactly $h$ distinct functions $\chi(A)$ with the following property: $\chi(AB) = \chi(A) \cdot \chi(B)$ and it is not the case that $\chi(A)$ is $= 0$ for all elements $A$ of $\mathfrak{G}$. Each $\chi$ is an $h$-th root of unity.}

Each such function $\chi(A)$ is called a \textbf{\Example{42}group character} or a \textbf{character of $\mathfrak{G}$}.

Among the characters $\chi(A)$, one has the value $1$ for every $A$; it is called the \emph{\Example{43}principal character.} Conversely, there is exactly one element, namely $E$, such that $\chi(E) = 1$ for every character.

The characters themselves in turn form an Abelian group of order $h$. For if $\chi_1(A)$ and $\chi_2(A)$ are characters, then $f(A) = \chi_1(A) \cdot \chi_2(A)$ also satisfies the defining equations of a $\chi$, and so is a character of $\mathfrak{G}$. As $\chi(A)$ runs through all the characters, with $\chi_1(A)$ a fixed one, $\chi(A) \chi_1(A)$ also runs through all the characters of $\mathfrak{G}$. If by $\sum\limits_{A}$ we \Pg{35}mean a sum over all $h$ elements $A$ of $\mathfrak{G}$, and by $\sum\limits_{\chi}$ a sum over all $h$ characters $\chi$, then the following holds:

\AtKey{\Here-th-t-31}\emph{Theorem 31. We have}
\[\begin{aligned} \sum\limits_{A} \chi(A) &= \left\{ \begin{array}{ll} h, & \textit{if } \chi \textit{ is the principal character.} \\ 0, & \textit{if } \chi \textit{ is not the principal character.} \end{array} \right. \\ \sum\limits_{\chi} \chi(A) &= \left\{ \begin{array}{ll} h, & \textit{if } A = E. \\ 0, & \textit{if } A \neq E.\end{array}\right.\end{aligned}\]
The first half of each assertion is trivial, since each summand is then $= 1$. If $B$ is an arbitrary element, then $AB$, like $A$, runs through all the elements of $\mathfrak{G}$, so
\[\begin{gathered} \sum\limits_{A} \chi(A) = \sum\limits_{A} \chi(AB) = \chi(B) \sum\limits_{A} \chi(A), \text{ so} \\ (1 - \chi(B)) \sum\limits_{A} \chi(A) = 0.\end{gathered}\]
Now if $\chi$ is not the principal character, then $\chi(B) \neq 1$ for at least one $B$, so $\sum\limits_{A}$ is equal to 0.

Likewise, let $\chi_1$ be an arbitrary character. Then
\[\begin{gathered} \sum\limits_{\chi} \chi(A) = \sum\limits_{\chi} \chi_1(A)\, \chi(A) = \chi_1(A) \sum\limits_{\chi} \chi(A) \\ (1 - \chi_1(A)) \sum\limits_{\chi} \chi(A) = 0.\end{gathered}\]
If $A \neq E$, there is at least one character for which $\chi_1(A) \neq 1$, so $\sum\limits_{\chi}$ is equal to 0.

The element $A$ is uniquely determined by the $h$ numbers $\chi_n(A)$, where $\chi_n$ for $n = 1, 2 \ldots h$ are the $h$ characters. For if a second element $B$ had the same values $\chi_n(B)$, we would have $\chi_n(AB^{-1}) = 1$ for every $n$, and $AB^{-1}$ would be the unit element, so $A = B$.

But the $h$ numbers $\chi_n(A)$ are not arbitrary. Instead, we have the following:

\AtKey{\Here-th-t-32}\emph{Theorem 32. If $A$ is an element of order $f$, then $\chi_n(A)$ is an $f$-th root of unity. Among the $h$ numbers $\chi_n(A)$ for $n = 1, \ldots h$, all the $f$-th roots of unity occur equally often, namely $\frac{h}{f}$ times.}

First, since $A^f = 1$, we have $\chi_n(A)^f = \chi_n(A^f) = \chi_n(1) = 1$, so the first part of the theorem is correct. Now let $\zeta$ be an arbitrary $f$-th root of unity and consider \Pg{36}the sum
\[\sum\limits_{n=1}^{h} (\zeta^{-1} \chi_n(A) + \zeta^{-2} \chi_n(A^2) + \cdots + \zeta^{-f} \chi_n(A^f)) = S.\]
Since by hypothesis $A^m$ is not the unit element for $1 < m < f$ --- leaving out the trivial case $f = 1$, that is, $A = E$ --- Theorem \Go{\Here-th-t-31}{31} gives $S = h$ when we split the sum into $f$ separate sums.

On the other hand, each parenthesis is equal to $\varepsilon + \varepsilon^2 + \cdots + \varepsilon^f$, where
\[\varepsilon = \zeta^{-1} \chi_n(A), \quad \varepsilon^f = 1,\]
so it is equal to 0 or $f$ according as $\varepsilon \neq 1$ or $= 1$, that is, according as $\chi_n(A) \neq \zeta$ or $= \zeta$. If $k$ denotes the number of characters $\chi_n(A)$ for which $\chi_n(A) = \zeta$, it follows that $S = kf$. Together with the first result this gives
\[kf = h, \quad k = \frac{h}{f},\]
independently of $\zeta$, as we wanted to prove.

\emph{The group of characters, incidentally, is isomorphic to the group $\mathfrak{G}$ itself.} Assign to each basis element $B_q$ a primitive $h_q$-th root of unity, say
\[\zeta_q = e^{\frac{2\pi i}{h_q}}.\]
Then every character $\chi(A)$ can be expressed uniquely in terms of the $r$ basis characters
\[\chi_q(A) = \zeta_q^{x_q} \qquad (q = 1, 2 \ldots r)\]
in the form
\[\chi(A) = \chi_1^{y_1}(A) \cdot \chi_2^{y_2}(A) \ldots \chi_r^{y_r}(A)\]
when
\[A = B_1^{x_1} \ldots B_r^{x_r},\]
where the $y_q$ are integers determined uniquely mod. $h_q$. If we now assign to the character
\[\chi = \chi_1^{y_1} \chi_2^{y_2} \ldots \chi_r^{y_r}\]
the element
\[B_1^{y_1} B_2^{y_2} \ldots B_r^{y_r},\]
this clearly sets up an isomorphism between the group of characters and the group $\mathfrak{G}$.

The characters of an Abelian group can be used to specify any subgroup. If we take any distinct characters $\chi_1, \chi_2, \ldots \chi_k$ of $\mathfrak{G}$, then the set of elements $U$ for which $\chi_1(U) = \chi_2(U) = \cdots \chi_k(U) = 1$ clearly forms \Pg{37}a subgroup $\mathfrak{U}$ of $\mathfrak{G}$, for if two elements $U_1$, $U_2$ have that property, so does their product $U_1 \cdot U_2$.

To see that every subgroup $\mathfrak{U}$ of $\mathfrak{G}$ can indeed be obtained this way, let $\mathfrak{U}$ be an arbitrary subgroup of $\mathfrak{G}$. The factor group $\mathfrak{G}/\mathfrak{U}$, whose elements are the distinct cosets $A\mathfrak{U}$, is also an Abelian group and so has exactly $j$ characters, which we may denote by $\lambda_1(A\mathfrak{U})$, $\lambda_2(A\mathfrak{U}) \ldots \lambda_j(A\mathfrak{U})$. With their help we define a character $\chi_k(A)$ by setting
\[\chi_k(A) = \lambda_k(A\mathfrak{U}) \quad \text{for } k = 1, 2 \ldots j.\]
For each $k$ this prescription is unambiguous, since each element $A$ belongs to only one coset. Further, for any two elements $A$, $B$ of $\mathfrak{G}$ we always have
\[\chi_k(A) \cdot \chi_k(B) = \lambda_k(A\mathfrak{U}) \cdot \lambda_k(B\mathfrak{U}) = \lambda_k(AB\mathfrak{U}) = \chi_k(AB),\]
so $\chi_k(A)$ really is a character of the group $\mathfrak{G}$. The characters $\lambda_k(A\mathfrak{U})$ for $k = 1, 2 \ldots j$ all have the value 1 only at the unit element of $\mathfrak{G}/\mathfrak{U}$, that is, at the coset that is $\mathfrak{U}$ itself. So all $j$ characters $\chi_k(A)$ are simultaneously equal to 1 for precisely those elements $A$ that belong to $\mathfrak{U}$. That is, we can define the subgroup $\mathfrak{U}$ as the set of elements $A$ for which the $j$ conditions
\FA{0-15}\[\chi_k(A) = 1 \quad \text{for } k = 1, 2 \ldots j \tag{15}\]
hold.

But these $j$ conditions that each individual element $A$ of $\mathfrak{U}$ must satisfy are not independent of one another. For along with $\chi_1$ and $\chi_2$, the product $\chi_1 \cdot \chi_2 = \chi_3$ also occurs among the $\chi_k$, so the condition $\chi_3(A) = 1$ already follows from the two conditions $\chi_1(A) = \chi_2(A) = 1$. To find the number of independent conditions among the $j$ conditions \FR{0-15}{(15)}, recall that the $\lambda_k$, which uniquely determine the $\chi_k$, make up the full set of characters of $\mathfrak{G}/\mathfrak{U}$ and so form a group isomorphic to it. They can therefore be expressed in terms of a basis, say $\lambda_1, \ldots \lambda_{r_0}$, where $r_0$ is the number of basis elements of $\mathfrak{G}/\mathfrak{U}$. That is, each character $\lambda_k$ is a product of powers of these $r_0$ characters. Thus the $r_0$ conditions
\[\chi_1(A) = \chi_2(A) = \cdots = \chi_{r_0}(A) = 1\]
already imply that $A$ satisfies all $j$ conditions \FR{0-15}{(15)} and hence belongs to $\mathfrak{U}$. Now if $h_i$ is the order of the basis character $\lambda_i$, and $\zeta_i$ $(i = 1, 2 \ldots r_0)$ are arbitrarily \Pg{38}given $h_i$-th roots of unity, then there is always a coset $A\mathfrak{U}$ such that $\lambda_i(A\mathfrak{U}) = \zeta_i$ for $i = 1, 2 \ldots r_0$. This proves:

\AtKey{\Here-th-t-33}\emph{Theorem 33. If $\mathfrak{U}$ is a subgroup of $\mathfrak{G}$ and the factor group $\mathfrak{G}/\mathfrak{U}$ has $r_0$ basis elements, then among the $h$ characters of $\mathfrak{G}$ there are $r_0$ characters $\chi_i$ of prime-power order $h_i$ $(i = 1, 2 \ldots r_0)$ such that the $r_0$ conditions}
\[\chi_i(A) = 1 \qquad (i = 1, 2 \ldots r_0)\]
\emph{hold for all and only the elements $A$ of $\mathfrak{U}$, while on the other hand there are always elements $B$ in $\mathfrak{G}$ for which those $r_0$ characters $\chi_i(B)$ are arbitrarily prescribed $h_i$-th roots of unity.}

\setcounter{footnote}{0}\PaperStart{12}{§ 11. Infinite Abelian groups}
\SecTitle{§~11.}{Infinite Abelian groups.}

At present the theory of infinite Abelian groups is not yet as complete in any direction as the theory of finite Abelian groups just developed. The few theorems that do exist concern groups that are more specialized still. This section sets out the concepts and facts that will find a use in arithmetic later in this account. The theory of infinite Abelian groups, incidentally, will only be used later, from \Go{\Here-C4}{Chap. IV} on, in the theory of fields.

In an infinite group $\mathfrak{G}$ we distinguish elements of finite order from those of \textbf{infinite order}, according as some power of the element is ever equal to $E$ or not --- excluding the zeroth power, of course. As examples will show later, an infinite Abelian group may contain only elements of infinite order (apart from $E$), or it may contain only elements of finite order.

We call a finite system of elements of $\mathfrak{G}$, $A_1, A_2, \ldots A_r$, $T_1, T_2, \ldots T_q$, with each $A$ of infinite order and each $T_i$ of finite order $h_i$, \textbf{independent} of one another if a relation
\[A_1^{x_1} A_2^{x_2} \ldots A_r^{x_r} T_1^{y_1}\Sic{6} \ldots T_q^{y_q} = 1\]
with integer $x$, $y$ holds only when all $x_i = 0$ and each $y_i \equiv 0 \pmod{h_i}$. In this case the expression on the left clearly gives distinct elements as each $x$ runs through all the integers (positive and negative) and each $y_i$ through a complete residue system mod. $h_i$.

\Pg{39}A finite or infinite system of elements of $\mathfrak{G}$, $A_i$ $(i = 1, 2, \ldots)$, $T_k$ $(k = 1, 2 \ldots)$ (the $A_i$ of infinite order and the $T_k$ of finite order), is called a \textbf{basis of $\mathfrak{G}$} if every element of $\mathfrak{G}$ can be written in the form
\[A_1^{x_1} A_2^{x_2} \ldots T_1^{y_1} T_2^{y_2} \ldots = C,\]
with the following requirements:

1. The exponents $x_i$ and $y_k$ are integers and only finitely many are $\neq 0$,

2. $C$ determines the exponents $x_i$ uniquely and the exponents $y_k$ uniquely mod. $h_k$.

Clearly, the elements of a basis must be independent in every finite set. --- For simplicity we do not require here that the orders $h_k$ be prime powers.

A basis is called finite if it consists of only finitely many elements.

\AtKey{\Here-th-t-34}\emph{Theorem 34. If an infinite Abelian group $\mathfrak{G}$ has a finite basis, then every subgroup of $\mathfrak{G}$ also has a finite basis.}

Let $B_1, B_2, \ldots B_m$, say, be a basis of $\mathfrak{G}$, with $B_1, \ldots B_r$ the elements of infinite order and $B_{r+1}, \ldots B_m$ those of finite orders $h_1, \ldots h_{m-r}$. We consider the systems of exponents of all products of powers
\[U = B_1^{u_1} \ldots B_m^{u_m}\]
that belong to $\mathfrak{U}$. The last exponents $u_{r+1}, \ldots u_m$ too are to run through all the numbers, not just those distinct mod. $h_i$, as long as the product belongs to $\mathfrak{U}$. Since $\mathfrak{U}$ is a group, the following is clear: whenever the systems of exponents $(u_1, \ldots u_m)$ and $(u_1', \ldots u_m')$ occur for elements $U$, so do the systems $(u_1 + u_1', \ldots u_m + u_m')$ and $(u_1 - u_1', \ldots u_m - u_m')$. In particular, for a fixed $k$, consider the elements
\FA{0-16}\[U = B_k^{z_k} B_{k+1}^{z_{k+1}} \ldots B_m^{z_m} \qquad (1 \leq k \leq m) \tag{16}\]
of $\mathfrak{U}$ for which $u_1 = \cdots u_{k-1} = 0$ --- such elements exist, since setting all $u_t = 0$ gives the unit element, which belongs to $\mathfrak{U}$. Then the set of possible first exponents $z_k$ in \FR{0-16}{(16)} forms a module of integers in the sense of \Go{\Here-2}{§ 1}, unless perhaps $z_k = 0$ always. But the numbers of a module are precisely the multiples of a certain integer. Hence, unless $z_k = 0$ always, there is an element $U_k$ of $\mathfrak{U}$ with an $r_k \neq 0$,
\Pg{40}\[U_k = B_k^{r_k} B_{k+1}^{r'_{k+1}} \ldots,\]
such that in \FR{0-16}{(16)} $z_k$ is a multiple of this $r_k$. Among the $U_k$ with this $r_k$ --- of which there may be infinitely many --- we choose a particular one for each $k = 1, \ldots m$, setting $U_k = E$, $r_k = 0$ if in \FR{0-16}{(16)} $z_k = 0$ always for this $k$.

We show that every element of $\mathfrak{U}$ can be expressed as a product of these elements $U_1, \ldots U_m$. Indeed, let
\[U = B_1^{u_1} \ldots B_m^{u_m}\]
be an element of $\mathfrak{U}$. By what precedes, $u_1$ is a multiple of $r_1$, $u_1 = v_1 r_1$, and so
\FA{0-17}\[U U_1^{-v_1} = B_2^{u_2'} B_3^{u_3'} \ldots B_m^{u'_m} \tag{17}\]
is a product of powers of only $B_2, \ldots B_m$, and still belongs to $\mathfrak{U}$ since $\mathfrak{U}$ is a group. If $r_1 = 0$, $U_1 = E$, we take $v_1 = 0$. Similarly, in \FR{0-17}{(17)}, $u_2'$ must be a multiple of $r_2$ if the latter is $\neq 0$, so $u_2' = v_2 r_2$. But if $r_2 = 0$, then of course $u_2' = 0$ too, and we take $v_2 = 0$. In either case, $U U_1^{-v_1} U_2^{-v_2}$ is then an element of $\mathfrak{U}$ and can be expressed as a product of powers involving only $B_3 \ldots B_m$, and so on, until in this way we reach the unit element and get an expression
\[U = U_1^{v_1} U_2^{v_2} \ldots U_m^{v_m}.\]

The $U_1, \ldots U_r$ are of infinite order when they are $\neq E$, and the remaining elements are of finite order.

The products of powers of $U_{r+1} \ldots U_m$ form a finite Abelian group and can therefore, by Theorem \Go{\Here-th-t-26}{26}, be expressed in terms of a basis $C_1, \ldots C_q$. We now claim that $U_1, \ldots U_r$, $C_1, \ldots C_q$, after we omit the elements $U_i = E$, form a basis of $\mathfrak{U}$. To begin with, every element of $\mathfrak{U}$\Sic{7} can be expressed in terms of $U_1, \ldots U_m$, and hence also in terms of $U_1, \ldots U_r$, $C_1, \ldots C_q$. Now if
\FA{0-18}\[U_1^{v_1} U_2^{v_2} \ldots U_r^{v_r} C_1^{c_1} \ldots C_q^{c_q} = 1 \tag{18}\]
is an expression for the unit element, with $v_i = 0$ assumed for $U_i = E$ (that is, $r_i = 0$), then on substituting the $B_i$ for the $U_i$ and $C_k$ we get first
\[v_1 r_1 = 0,\]
so either $v_1 = 0$ or $r_1 = 0$, and in the latter case $v_1 = 0$ by convention all the same. Then $v_2 = 0$ in the same way, and so on up to $v_r = 0$. Since the $C_k$ form a basis of the finite group, each $c_k$ in \FR{0-18}{(18)} must then be a multiple of the order of $C_k$. Now every element is expressed \Pg{41}the same number of times in terms of the $U_i$ and $C_k$, namely as many times as the unit element, so these elements do indeed form a basis of $\mathfrak{U}$, as we wanted to prove.

Of chief interest are the infinite Abelian groups in which no element other than $E$ has finite order. Let us call such groups \textbf{\Example{88}pure infinite groups} and the others \textbf{\Example{35}mixed} groups.

If $\mathfrak{G}$ is a pure group, so is every subgroup of $\mathfrak{G}$. In particular, let $\mathfrak{U}$ be a subgroup of $\mathfrak{G}$ of finite index (\Go{\Here-7}{§ 6}). Then some power of every element of $\mathfrak{G}$, with nonzero exponent, must always belong to $\mathfrak{U}$. For if $A$ is an element of $\mathfrak{G}$, the rows or cosets
\[A\mathfrak{U}, A^2\mathfrak{U}, \ldots A^m\mathfrak{U} \ldots\]
cannot all be distinct, since the index, after all, is to be finite. So at some point we must have $A^m\mathfrak{U} = A^n\mathfrak{U}$, that is, $A^{m-n}$ must belong to $\mathfrak{U}$, with $m - n \neq 0$. Hence in the proof above, applied to $\mathfrak{G}$ and $\mathfrak{U}$, the case $r_k = 0$, $U_k = E$ can clearly never arise, since there is always a system of values $z_k \neq 0, z_{k+1} = \ldots z_m = 0$ such that
\[U_k = B_k^{z_k} \text{ belongs to } \mathfrak{U} \text{}.\]
From this it follows immediately:

\AtKey{\Here-th-t-35}\emph{Theorem 35. If $\mathfrak{G}$ is a pure infinite group with finite basis $B_1, \ldots B_n$, then every subgroup $\mathfrak{U}$ of $\mathfrak{G}$ of finite index has a basis $U_1, \ldots U_n$ of the form}
\[\begin{array}{llll} U_1 = & B_1^{r_{11}} & B_2^{r_{12}} \ldots & B_n^{r_{1n}}, \\ U_2 = & & B_2^{r_{22}} \ldots & B_n^{r_{2n}}, \\ \vdots & & & \\ U_n = & & & B_n^{r_{nn}}\end{array}\]
\emph{with $r_{ii} \neq 0$ for $i = 1, 2, \ldots n$.}

\AtKey{\Here-th-t-36}\emph{Theorem 36. The index of $\mathfrak{U}$ in $\mathfrak{G}$ is $j = |r_{11} \cdot r_{22} \ldots r_{nn}|$.}

To prove this, we need to determine how many elements of $\mathfrak{G}$ there are that do not differ merely by a factor from $\mathfrak{U}$. First we show that an element
\[B_1^{x_1} B_2^{x_2} \ldots B_n^{x_n},\]
with all $|x_i| < r_{ii}$, belongs to $\mathfrak{U}$ only when all $x_i = 0$. By the definition of the $U_i$ in the preceding proof, $x_1$ must be divisible by $r_{11}$ and, since $|x_1| < r_{11}$, must therefore be $= 0$. But then $x_2$ must be divisible by $r_{22}$ and so must also be $= 0$, and so on.

\Pg{42}It follows that among the $j = |r_{11} \cdot r_{22} \ldots r_{nn}|$ elements
\FA{0-19}\[\left. \begin{array}{l} B_1^{z_1} \cdot B_2^{z_2} \ldots B_n^{z_n}, \\ 0 \leq z_i < r_{ii} \end{array} \right\}, \tag{19}\]
no two differ by a factor from $\mathfrak{U}$. Thus there are at least $j$ distinct cosets --- each represented by one of these elements. On the other hand, by multiplying these by all the elements of $\mathfrak{U}$ we get all the elements of $\mathfrak{G}$, so $j$ is the exact value of the index. For given an arbitrary product of $B_k, B_{k+1} \ldots B_n$,
\[P = B_k^{x_k} B_{k+1}^{x_{k+1}} \ldots B_n^{x_n},\]
we can always choose an integer $b_k$ such that
\[P U_k^{-b_k} = B_k^{z_k} B_{k+1}^{z'_{k+1}} \ldots\]
and the first exponent $z_k$ in this expression satisfies $0 \leq z_k < r_{kk}$. Clearly, $z_k$ is the least positive residue of $x_k$ mod. $r_{kk}$. Repeating the argument, we see that for every $A$ of $\mathfrak{G}$ we can find a sequence of exponents $b_1, \ldots b_n$ such that
\[A U_1^{-b_1} U_2^{-b_2} \ldots U_n^{-b_n}\]
is an element of the system \FR{0-19}{(19)}. Thus $A$ differs from one of these elements only by a factor from $\mathfrak{U}$.

We now look at the relation between different bases of a group $\mathfrak{G}$, to find which properties of a basis are determined by $\mathfrak{G}$ alone.

\AtKey{\Here-th-t-37}\emph{Theorem 37. If the pure infinite group $\mathfrak{G}$ has a finite basis of $n$ elements $B_1, \ldots B_n$, then $n$ is the maximum number of independent elements in $\mathfrak{G}$, regardless of the choice of basis.}

Since the $B_1, \ldots B_n$ are certainly independent, there are $n$ independent elements in $\mathfrak{G}$, and all that remains is to show that $n + 1$ elements in $\mathfrak{G}$ are not independent. In fact, between any $n + 1$ elements
\[A_i = B_1^{c_{i1}} \cdot B_2^{c_{i2}} \ldots B_n^{c_{in}} \qquad (i = 1, 2 \ldots n + 1)\]
there is the relation
\[A_1^{x_1} A_2^{x_2} \ldots A_{n+1}^{x_{n+1}} = 1\]
if we choose the $n + 1$ integers $x_i$ to satisfy the $n$ homogeneous linear equations
\[\sum\limits_{i=1}^{n+1} x_i c_{ik} = 0 \qquad (k = 1, 2 \ldots n).\]
\Pg{43}As is well known, this is always possible, since the coefficients $c_{ik}$ are integers.

\AtKey{\Here-th-t-38}\emph{Theorem 38. From a basis $B_1, \ldots B_n$ of a pure infinite group $\mathfrak{G}$ we get all bases $B_1', \ldots B_n'$} of $\mathfrak{G}$ in the form
\[B_i' = B_1^{a_{i1}} \cdot B_2^{a_{i2}} \ldots B_n^{a_{in}}, \qquad (i = 1, 2 \ldots n),\]
\emph{where the array of exponents $a_{ik}$ consists of arbitrary integers with determinant $\pm 1$.}

First, the $B_i'$ always form a basis. We need only show that we can express the $B_i$ in terms of the $B_i'$. The equation
\[B_m = B_1'^{x_1} \cdot B_2'^{x_2} \ldots B_n'^{x_n}\]
holds if we choose the integers $x$ so that the $n$ equations
\[x_1 a_{1i} + x_2 a_{2i} + \cdots x_n a_{ni} = \left\{ \begin{array}{l} 0, \text{ if } i \neq m \\ 1, \text{ if } i = m\end{array}\right.\]
hold. Since the determinant of the (integer) coefficients is $= \pm 1$ and the right-hand sides too are integers, the $x$ are uniquely determined integers.

Second, if $n$ elements
\[B_i' = B_1^{c_{i1}} \ldots B_n^{c_{in}} \qquad (i = 1, 2 \ldots n)\]
are to form a basis, it must be possible to express $B_q$ in terms of the $B_i'$,
\[B_q = B_1'^{b_{q1}} \cdot B_2'^{b_{q2}} \ldots B_n'^{b_{qn}}, \qquad (q = 1, \ldots n),\]
and if we now replace the $B'$ by their expressions in the $B$, the fact that the $B$ form a basis gives us the $n^2$ equations
\[\sum\limits_{i=1}^{n} b_{qi} c_{ik} = \left\{ \begin{array}{l} 0, \text{ if } q \neq k, \\ 1, \text{ if } q = k.\end{array}\right.\]
The determinant of this array is therefore $= 1$. On the other hand, by the multiplication theorem for determinants it equals the product of the two determinants $|b_{ik}|$ and $|c_{ik}|$. Each of these integers must therefore divide 1 and so is itself $= \pm 1$; hence $|c_{ik}| = \pm 1$.

Finally, combining the last three theorems gives:

\AtKey{\Here-th-t-39}\emph{Theorem 39. If $\mathfrak{G}$ is a pure infinite group with finite basis $B_1, \ldots B_n$ and $\mathfrak{U}$ is a subgroup of finite index $j$, then $\mathfrak{U}$ also has a finite basis $U_1 \ldots U_n$, and in the $n$ equations}
\[U_i = B_1^{a_{i1}} B_2^{a_{i2}} \ldots B_n^{a_{in}}. \qquad (i = 1, 2 \ldots n)\]
\emph{the absolute value of the determinant $|a_{ik}|$ is always equal to $j$.}

\Pg{44}The last assertion holds for the particular basis mentioned in Theorem \Go{\Here-th-t-36}{36}. By Theorem \Go{\Here-th-t-38}{38} we pass from this particular basis $U'$ to an arbitrary basis $U$ by an array of exponents with determinant $\pm 1$. But in passing from $B$ to $U$ we clearly get an array of exponents whose determinant is the product of the determinants that occur in passing from $B$ to $U'$ and from $U'$ to $U$, and is therefore equal to $\pm j$.

Finally, we give a simple criterion for $\mathfrak{U}$ to have finite index:

\AtKey{\Here-th-t-40}\emph{Theorem 40. If $\mathfrak{G}$ is a group with finite basis $B_1, \ldots B_m$, then a subgroup $\mathfrak{U}$ has finite index if and only if some power of each element of $\mathfrak{G}$ belongs to $\mathfrak{U}$.}

If the $N_h$\textsuperscript{th} power $(N_h > 0)$ of $B_h$ belongs to $\mathfrak{U}$, and we set
\[N = N_1 \cdot N_2 \ldots N_m,\]
then $B_h^N$ also belongs to $\mathfrak{U}$, and hence the $N$\textsuperscript{th} power of every element likewise belongs to $\mathfrak{U}$. So every element of $\mathfrak{G}$ differs from one of
\[B_1^{x_1} \ldots B_m^{x_m} \qquad (0 \leq x_i < N)\]
by a factor from $\mathfrak{U}$. There are therefore at most $N^m$ distinct cosets, represented by the elements above. So the index of $\mathfrak{U}$\Sic{8} is finite.

Conversely, if the index is finite, the infinitely many rows
\[A\mathfrak{U}, A^2\mathfrak{U}, A^3\mathfrak{U} \ldots\]
cannot all be distinct, so some power of $A$ must belong to $\mathfrak{U}$.

We also see that the definition of the factor group $\mathfrak{G}/\mathfrak{U}$ carries over unchanged from finite groups to infinite Abelian groups, whether or not the group $\mathfrak{G}$ has a basis.

\KOpening{C3}{1}{\Pg{45}Chapter III.}{Abelian groups in rational number theory.}{Chapter III. Abelian groups in rational number theory}

\setcounter{footnote}{0}\PaperStart{13}{§ 12. Groups of integers under addition and under multiplication}
\SecTitle{§~12.}{Groups of integers under addition and under multiplication.}

In the elements of rational number theory we are constantly dealing with Abelian groups. The set of all integers has the following properties:

I) $a+b$ is an integer if $a$ and $b$ are; $a+b=b+a$

II) $a+(b+c)=(a+b)+c$

III) From $a+b=a'+b$ it follows that $a=a'$

IV) Given $a$ and $b$, there is an integer $x$ such that $a+x=b$. So under composition by addition the set of all integers (positive and negative!) forms an infinite Abelian group $\mathfrak{G}$. The unit element is the number zero: $a+0=a$. This group is generated by composing the element 1 with itself. So we are dealing with a \emph{pure group} with \emph{one} basis element, hence with a \emph{cyclic group}. Clearly, the integers of a module also form an Abelian group, and indeed a subgroup of $\mathfrak{G}$. What we proved earlier about a module in Theorem \Go{\Here-th-t-2}{2} can be put in the terminology of group theory as follows: \emph{Every subgroup of an infinite cyclic group is again a cyclic group.}

The module of numbers divisible by a fixed number $k$ forms a subgroup $\mathfrak{U}_k$ of $\mathfrak{G}$. The index of $\mathfrak{U}_k$ is the number of distinct integers that do not differ additively by an element of $\mathfrak{U}_k$, that is, by a multiple of $k$. So the index of $\mathfrak{U}_k$ is the number of incongruent numbers mod. $k$, that is, $=k$ (assuming $k>0$). What we called rows or cosets $A\mathfrak{U}_k$ in group theory is in this case the system of numbers that arise from a fixed $a$ by composition \Pg{46}with all elements of $\mathfrak{U}_k$, that is, by adding all multiples of $k$; \emph{the cosets are thus simply the distinct residue classes mod. $k$.} The composition of cosets, which led us to the factor group $\mathfrak{G}/\mathfrak{U}_k$, appears here as a composition of residue classes mod. $k$, which we call addition of residue classes.

So under composition by addition the $k$ residue classes mod. $k$ form an Abelian group isomorphic to the factor group $\mathfrak{G}/\mathfrak{U}_k$.

In all these cases we are dealing with cyclic groups, hence very simple ones. More important and more difficult is the study of the other way of composing numbers, multiplication.

First we note that under composition by multiplication the positive integers \emph{do not form a group}, since group axioms I--III hold but IV does not: given integers $a$, $b$, there is not always an integer $x$ such that $ax=b$. But if we include fractions too, we see:

\emph{Under composition by multiplication the positive rational numbers form an infinite Abelian group, and indeed a pure group $\mathfrak{M}$.} The unit element is the number 1. The theorem that integers decompose uniquely into prime factors clearly says:

\emph{In the group $\mathfrak{M}$ the positive prime numbers form an infinite basis.}

The simplest subgroups of $\mathfrak{M}$ arise, for example, as the set of all rational numbers whose representation requires only certain primes (finitely or infinitely many).

If we include the negative rational numbers as well (excluding 0), we get an enlarged group in which an element of finite order occurs, namely $-1$.

We now want to compose the residue classes mod. $n$ by a kind of multiplication. Let $A$ and $B$ be two residue classes mod. $n$, and let $a_1\equiv a_2 \pmod{n}$ and $b_1\equiv b_2 \pmod{n}$ be two representatives each of $A$ and $B$. Then $a_1b_1\equiv a_2b_2 \pmod{n}$; that is, the residue class that $a_1\cdot b_1$ belongs to is determined by the classes $A$, $B$ alone and does not depend on the choice of representatives. We write the class thus defined by $A$, $B$ as $A\cdot B$, or more briefly $AB$. Clearly $AB=BA$ and $A(BC)=(AB)C$. But the residue classes mod. $n$ do not form a group, since $R_0A=R_0B$ for every $A$, $B$ if $R_0$ denotes the residue class of zero, so axiom III is not satisfied.

\Pg{47}But if $A$ and $B$ are residue classes coprime to $n$ mod. $n$, then so is $AB$. And from $ab\equiv a'b \pmod{n}$ it follows that $a\equiv a' \pmod{n}$ if $b$ and $n$ are coprime. This proves:

\AtKey{\Here-th-t-41}\emph{Theorem 41. Under composition by multiplication the system of all residue classes mod. $n$ is not a group. But the $\varphi(n)$ residue classes coprime to $n$ do form an Abelian group under composition by multiplication. Let this be called simply the \textbf{“group of residue classes mod. $n$”} and be denoted by $\mathfrak{R}(n)$. The unit element is the class that contains $1$.}

From this fact, as a consequence of the group-theoretic Theorem \Go{\Here-th-t-21}{21}, we get \emph{Fermat's theorem} at once: $A^{\varphi(n)}=E$ or $a^{\varphi(n)}\equiv 1 \pmod{n}$, if $(a,n)=1$.

Our task is to describe the structure of this finite Abelian group.

\setcounter{footnote}{0}\PaperStart{14}{§ 13. Structure of the group R(n) of residue classes mod. n coprime to n}
\SecTitle{§~13.}{Structure of the group $\mathfrak{R}(n)$ of residue classes mod. $n$ coprime to $n$.}

We first reduce the study of $\mathfrak{R}(n)$ to the case where $n$ is a prime power, by the following theorem:

\AtKey{\Here-th-t-42}\emph{Theorem 42. Let $(n_1,n_2)=1$, $n=n_1\cdot n_2$. Then}
\[\mathfrak{R}(n)=\mathfrak{R}(n_1)\cdot\mathfrak{R}(n_2).\]

To see this, assign to each element $A$ of $\mathfrak{R}(n)$ a pair of elements $C_1$ of $\mathfrak{R}(n_1)$ and $C_2$ of $\mathfrak{R}(n_2)$ as follows. If $a$ is a number in $A$, choose any two numbers $c_1$, $c_2$ satisfying the conditions
\FA{0-20}\[\begin{aligned} c_1&\equiv a \pmod{n_1}\\ c_2&\equiv a \pmod{n_2}.\end{aligned}\tag{20}\]
The residue class $C_1$ mod. $n_1$ of $c_1$ is uniquely determined by $A$, and so is the residue class $C_2$ mod. $n_2$ of $c_2$. We set
\[A=(C_1,C_2).\]
$C_1$ belongs to $\mathfrak{R}(n_1)$ and $C_2$ to $\mathfrak{R}(n_2)$.\Sic{9} Conversely, if $c_1$ and $c_2$ are numbers coprime to $n_1$ and $n_2$, respectively, then since $(n_1,n_2)=1$, Theorem \Go{\Here-th-t-15}{15} gives an $a$, uniquely determined modulo $n=n_1\cdot n_2$, that satisfies \FR{0-20}{(20)}. Clearly, it also follows from
\[A=(C_1,C_2),\quad A'=(C_1',C_2')\]
that
\[AA'=(C_1C_1',C_2C_2').\]

\Pg{48}This does indeed express the group $\mathfrak{R}(n)$ as the product of the groups $\mathfrak{R}(n_1)$ and $\mathfrak{R}(n_2)$.

Applying the theorem repeatedly to a product made up of distinct primes $p_1,p_2,\ldots p_k$, we get
\[\mathfrak{R}(p_1^{\alpha_1}p_2^{\alpha_2}\ldots p_k^{\alpha_k})=\mathfrak{R}(p_1^{\alpha_1})\cdot\mathfrak{R}(p_2^{\alpha_2})\ldotp\quad\mathfrak{R}(p_k^{\alpha_k}).\]
This reduces the study of $\mathfrak{R}(n)$ to the case of a prime power $n$.

\AtKey{\Here-th-t-43}\emph{Theorem 43. If $p$ is a prime, then the group $\mathfrak{R}(p)$ of residue classes mod. $p$ is a cyclic group of order $p-1$.}

By Theorem \Go{\Here-th-t-28}{28}\Sic{10} we need only show that if $q$ is a prime dividing $p-1$, the number of classes $A$ with $A^q=1$ is $q$. (By Theorem \Go{\Here-th-t-22}{22} it must, after all, be at least $q$.) But the number of these classes $A$ is exactly the number of incongruent numbers $a$ mod. $p$ with $a^q\equiv 1 \pmod{p}$, that is, the number of distinct roots mod. $p$ of $x^q-1\equiv 0 \pmod{p}$. By Theorem \Go{\Here-th-t-12}{12} this is at most the degree $q$, because the modulus is a prime. So it is exactly $q$.

There is therefore a generating class mod. $p$. Every number $g$ in this class is called a \textbf{\Example{78}primitive root} mod. $p$. Thus $g$ is a primitive root mod. $p$ if $g,g^2,g^3,\ldots g^{p-1}$\Sic{11} are all incongruent mod. $p$. The powers $g^u$ with $(u,p-1)=1$, and only these, are again primitive roots. So there are $\varphi(p-1)$ distinct primitive roots mod. $p$.

\AtKey{\Here-th-t-44}\emph{Theorem 44. If $p$ is an odd prime, then the residue class group modulo any power $p^\alpha$ is also cyclic.}

The order of this group is $h=\varphi(p^\alpha)=p^{\alpha-1}(p-1)$. Here we may assume $\alpha\geq 2$. The primes dividing $h$ are $p$ and the prime divisors $q$ of $p-1$. The basis number $e$ belonging to $p$ in $\mathfrak{R}(p^\alpha)$ is the number of incongruent solutions $a$ mod. $p^\alpha$ of
\FA{0-21}\[a^p\equiv 1 \pmod{p^\alpha}.\tag{21}\]
By Fermat's theorem, for every such solution we have $a\equiv 1 \pmod{p}$. We assume $a\neq 1$ and set $a=1+up^m$, where $p^m$ is the highest power of $p$ dividing $a-1$, so
\FA{0-22}\[m\geq 1,\ (u,p)=1.\tag{22}\]
From \FR{0-21}{(21)} it follows that
\FA{0-23}\[(1+up^m)^p\equiv 1 \pmod{p^\alpha}.\tag{23}\]
Now we expand the $p^{\text{th}}$ power by the binomial theorem and bear in mind that for a prime $p$ all the binomial \Pg{49}coefficients
\[\binom{p}{k} = \frac{p(p-1)(p-2)\ldots(p-k+1)}{1 \cdot 2 \cdot 3 \ldots k} \qquad (\text{for } k = 1, 2, \ldots p-1)\]
are divisible by $p$, since the numerator is divisible by $p$ and the denominator is not divisible by the prime $p$. For $m$ in \FR{0-23}{(23)} we now want to show that $m \geq \alpha - 1$. For if $m \leq \alpha - 2$, then \FR{0-23}{(23)} would give
\FA{0-24}\[(1 + up^m)^p \equiv 1 \pmod{p^{m+2}}. \tag{24}\]
\[(1 + up^m)^p = 1 + \binom{p}{1} up^m + \cdots + \binom{p}{p-1} u^{p-1} p^{m(p-1)} + u^p p^{mp};\]
since $p > 2$, $m \geq 1$, the terms from the third on are divisible by $p^{m+2}$, that is,
\[(1 + up^m)^p \equiv 1 + up^{m+1} \pmod{p^{m+2}}.\]
So \FR{0-24}{(24)} gives
\[\begin{gathered} up^{m+1} \equiv 0 \pmod{p^{m+2}} \\ u \equiv 0 \pmod{p} \text{ contradicting \FR{0-22}{(22)}}.\end{gathered}\]
Thus in \FR{0-23}{(23)} we have $a = 1 + up^m$ with $m \geq \alpha - 1$. But among these numbers there are at most $p$ incongruent numbers modulo $p^\alpha$.

So the basis number $e$ belonging to $p$ in this group is $\leq 1$, hence $= 1$. The simplest way to see that the basis number for the primes $q$ is also 1 is this: By Theorems \Go{\Here-th-t-23}{23} and \Go{\Here-th-t-24}{24} the elements of the \Example{56}class group mod. $p^\alpha$ can be written in the form
\[A \cdot B,\]
where $B$ runs through the $p-1$ classes with $B^{p-1} = 1$, and $A$ through the $p^{\alpha-1}$ classes with $A^{p^{\alpha-1}} = 1$. So it remains only to show that the subgroup of the $B$ is cyclic. Now if $a$ is a primitive root mod. $p$, then because $a \equiv a^p \equiv a^{p^2} \ldots \equiv a^{p^{\alpha-1}} = b$, the number $b$ is one too. Hence the numbers $b, b^2, \ldots b^{p-1}$ are distinct mod. $p$, and so a fortiori mod. $p^\alpha$, while their $(p-1)$\textsuperscript{th} powers are $\equiv 1 \pmod{p^\alpha}$. Thus the group of classes $B$ consists of the powers of the class of $b$, so it is cyclic, which proves Theorem \Go{\Here-th-t-44}{44}.

The next theorem deals with the exceptional position of the prime 2.

\AtKey{\Here-th-t-45}\emph{Theorem 45. The groups $\mathfrak{R}(2)$ and $\mathfrak{R}(4)$ are cyclic. If $\alpha \geq 3$, then the class group $\mathfrak{R}(2^\alpha)$ of order $h = \varphi(2^\alpha) = 2^{\alpha-1}$ has exactly two basis classes, one of order 2 and the other of order $\frac{h}{2} = 2^{\alpha-2}$.}

The assertions for moduli 2 and 4 are trivial. So let $\alpha \geq 3$. The class group mod. $2^\alpha$ has order $h = \varphi(2^\alpha) = 2^{\alpha-1}$.\Sic{13} \Pg{50}The number of incongruent solutions of $x^2 \equiv 1 \pmod{2^\alpha}$ is $2^2$, that is, $e = 2$, since $x$ must in any case be odd, $x = 1 + 2v$, and it then follows that
\[\begin{gathered} 0 \equiv x^2 - 1 \equiv (1 + 2v)^2 - 1 \equiv 4v(v+1) \pmod{2^\alpha} \\ v(v+1) \equiv 0 \pmod{2^{\alpha-2}}.\end{gathered}\]
Clearly only one of the factors can be even, and that one must then be divisible by $2^{\alpha-2}$, that is,
\[\begin{gathered} v = 2^{\alpha-2} w \quad \text{or} \quad v = -1 + 2^{\alpha-2} w \\ x = 1 + 2^{\alpha-1} w \quad \text{or} \quad x = -1 + 2^{\alpha-1} w\end{gathered}\]
with an integer $w$. Every such $x$ really is also a solution of $x^2 \equiv 1 \pmod{2^\alpha}$. Among these numbers exactly four are incongruent modulo $2^\alpha$, namely those for $w = 0$ and $1$.

But since there are two basis classes in this group of order $h = 2^{\alpha-1}$, no class can have order greater than $\frac{h}{2}$. If there is a class of order $\frac{h}{2}$, it must also be a basis class of order $\frac{h}{2}$, and the other then has order 2. We show that the class represented by the number 5 modulo $2^\alpha$ has order $\frac{h}{2} = 2^{\alpha-2}$. To do this we show
\[\begin{aligned}{}& 5^{2^k} \not\equiv 1 \pmod{2^\alpha} \quad \text{for} \quad \alpha \geq 3 \quad \text{and} \quad k < \alpha - 2, \\ \text{but} \quad & 5^{2^{\alpha-2}} \equiv 1 \pmod{2^\alpha}.\end{aligned}\]
This is clearly equivalent to
\[5^{2^{\alpha-2}} = 1 + 2^\alpha u, \quad \text{where } u \text{ is odd} \qquad (\alpha \geq 3).\]
Since $25 = 1 + 8 \cdot 3$, the equation is correct for $\alpha = 3$. If it is correct in general for $\alpha$, then by squaring we get
\[5^{2^{\alpha-1}} = (1 + 2^\alpha u)^2 = 1 + 2^{\alpha+1} u + 2^{2\alpha} u^2 = 1 + 2^{\alpha+1} u(1 + 2^{\alpha-1} u),\]
so the assertion is also correct for $\alpha + 1$.

Let us note also that for composite moduli $n$ the group $\mathfrak{R}(n)$ is not cyclic in general. For if $p$ divides $\varphi(n)$, then by Theorem \Go{\Here-th-t-42}{42} the basis number $e(p)$ belonging to $p$ in $\mathfrak{R}(n)$ is the sum of the basis numbers $e_i(p)$ belonging to $p$ in $\mathfrak{R}(p_i^{\alpha_i})$, where $n = p_1^{\alpha_1} p_2^{\alpha_2} \ldots$ is the decomposition of $n$ into prime factors. But for odd primes $p_i$, 2 divides $\varphi(p_i^{\alpha_i})$, so $e_i(2) = 1$. So if two odd primes divide $n$, then $e(2)$ for $\mathfrak{R}(n)$ is $\geq 2$, and the group is not cyclic.

\setcounter{footnote}{0}\PaperStart{15}{§ 14. Power residues}
\SecTitle{\Pg{51}§~14.}{Power residues.}

With the help of the preceding theorems we can easily develop the foundations of the theory of power residues, that is, of the solvability of binomial congruences of the form
\FA{0-25}\[x^q \equiv a \pmod{n}. \tag{25}\]
Let us confine ourselves to the cases in which the following hypotheses hold:
\[\begin{aligned}{}& q \text{ is a positive prime,} \\ & n \text{ is odd and a prime power, } = p^\alpha. \\ & (a, n) = 1.\end{aligned}\]
The solutions $x$, if there are any, are then also coprime to the modulus $p^\alpha$, and the question of solvability of \FR{0-25}{(25)} in integers can be put in group-theoretic terms as follows:

Let a class $A$ be given in the residue class group mod. $p^\alpha$. How many elements $X$ are there in the group such that
\[X^q = A?\]
We distinguish two cases:

1. The prime $q$ does \emph{not} divide the group order $h = \varphi(p^\alpha)$. \emph{Then there is exactly one element $X$ of the required kind.} For choose integers $m, n$ such that $qm + hn = 1$, which is possible since $(q, h) = 1$. Since
\[\begin{gathered} X^h = 1, \quad \text{it follows from} \quad X^q = A \quad \text{that} \\ X = X^{qm+hn} = (X^q)^m = A^m.\end{gathered}\]
And this element really does satisfy $X^q = A$.

2. Let $q$ divide $h = \varphi(p^\alpha)$. By Theorem \Go{\Here-th-t-44}{44} there is an element $C$ (of order $h$) whose powers give all the elements of the group. We set
\[A = C^{a'}, \quad X = C^x\]
with integers $a', x$ that are completely determined mod. $h$. From
\[X^q = A, \quad C^{xq} = C^{a'}\]
we get by Theorem \Go{\Here-th-t-20}{20}
\[xq \equiv a' \pmod{h},\]
and conversely. But since $q/h$, this congruence is solvable in integers $x$ only if
\[q/a',\]
\Pg{52}and then it has exactly $q$ distinct solutions mod. $h$. That is, \emph{the equation $X^q = A$ has either no solutions or exactly $q$ distinct solutions $X$.} Since $C$ is a primitive class, the condition $q/a'$ is equivalent to
\[A^{\frac{h}{q}} = C^{a' \frac{h}{q}} = (C^h)^{\frac{a'}{q}} = 1.\]

Returning from the residue classes to the numbers themselves, we can state what we have proved as follows:

\AtKey{\Here-th-t-46}\emph{Theorem 46. The congruence}
\[x^q \equiv a \pmod{p^\alpha},\]
\emph{where $q, p$ are primes, $p \neq 2$, $(a, p) = 1$, has exactly one solution $x$ in integers if $q$ does not divide $\varphi(p^\alpha)$. But if $q$ divides $\varphi(p^\alpha)$, it has solutions only when the following condition holds, and then exactly $q$:}
\FA{0-26}\[a^{\frac{\varphi(p^\alpha)}{q}} \equiv 1 \pmod{p^\alpha}. \tag{26}\]
If the exponent is also coprime to the modulus, that is, $q \neq p$, condition \FR{0-26}{(26)} can be put in an even simpler form. From $q/\varphi(p^\alpha)$ but $q \neq p$ we get, since $q$ is prime,
\[q/p - 1, \qquad q' = \frac{p-1}{q} \quad \text{an integer},\]
and \FR{0-26}{(26)} reads
\FA{0-26a}\[a^{p^{\alpha-1} q'} \equiv 1 \pmod{p^\alpha}, \tag{26a}\]
so in particular, by Fermat's theorem,
\FA{0-27}\[a^{q'} \equiv 1 \pmod{p}. \tag{27}\]
But this congruence, which implies that $x^q \equiv a \pmod{p}$ is solvable, also implies \FR{0-26}{(26)} in the other direction. For the following implication holds for every prime $p$:
\[\begin{gathered} m \equiv n \pmod{p^r}, \qquad m = n + xp^r \text{ with an integer } x, \\ m^p = (n + xp^r)^p = n^p + \binom{p}{1} n^{p-1} xp^r\Sic{14} + \cdots \equiv n^p \pmod{p^{r+1}} \\ m^p \equiv n^p \pmod{p^{r+1}},\end{gathered}\]
since, as we used once before (\Go{\Here-p-49}{p. 49}), the binomial coefficients $\binom{p}{k}$ are divisible by $p$ for $k = 1, 2, \ldots p-1$. Thus \FR{0-27}{(27)} implies \FR{0-26}{(26)}.

So the condition for solvability of $x^q \equiv a \pmod{p^\alpha}$, when $q/p - 1$, is also given by \FR{0-27}{(27)}, which no longer depends on the exponent $\alpha$. Hence:

\AtKey{\Here-th-t-46a}\Pg{53}\emph{Theorem 46a. If $q$ is a prime factor of $p-1$, with $p$ an odd prime and $(a,p)=1$, then the congruence $x^q\equiv a\pmod{p^\alpha}$ is solvable if and only if it is solvable mod. $p$. The necessary and sufficient condition is}
\[a^{\frac{p-1}{q}}\equiv 1\pmod{p}.\]
\emph{The number of incongruent solutions mod. $p^\alpha$ is then $q$.}

The powers $2^\alpha$ as moduli need special treatment because of Theorem \Go{\Here-th-t-45}{45}.

\AtKey{\Here-th-t-47}\emph{Theorem 47. The congruence $x^q\equiv a\pmod{2^\alpha}$ always has exactly one solution for odd $q$ and $a$. For $q=2$ and odd $a$, $x^2\equiv a\pmod{2^\alpha}$ is solvable for $\alpha\geq 3$ if and only if it is solvable mod. $8$, that is, if $a\equiv 1\pmod{8}$, and in this case the number of incongruent solutions is $4$. The congruence $x^2\equiv a\pmod{4}$ has two solutions for $a\equiv 1\pmod{4}$ and otherwise, for odd $a$, no solution, and $x^2\equiv a\pmod{2}$ always has one solution.}

The first part ($q$ odd) is proved just as in 1) above. Since by Theorem \Go{\Here-th-t-45}{45} the classes mod. $2^\alpha(\alpha\geq 3)$ can be written in the form $B_1^{a_1}B_2^{a_2}$, where $B_1^2=B_2^{2^{\alpha-2}}=1$, we see, just as in 2) above, that a class $A=B_1^{a_1}B_2^{a_2}$ can be written in the form $X^2$ only if $a_1=0$ and $a_2$ is even. There are then as many classes $X$ with $X^2=B_2^{a_2}$ as there are classes with $X^2=1$, that is, $2^2=4$. A simple form of the condition for solvability of $x^2\equiv a\pmod{2^\alpha}$ for $\alpha\geq 3$ is $a\equiv 1\pmod{8}$, as we see in the following way.

If $x^2\equiv a\pmod{2^\alpha}$ $(\alpha\geq 3)$ is solvable (let $x=x_0$ be a solution), then the congruence is also solvable mod. $2^{\alpha+1}$. Indeed, choose the integer $z$ so that
\[(x_0+2^{\alpha-1}z)^2-a=x_0^2-a+2^\alpha x_0z+2^{2\alpha-2}z^2\equiv 0\pmod{2^{\alpha+1}}.\]
Since
\[2\alpha-2=\alpha+(\alpha-2)\geq\alpha+1,\]
this leads to the solvable congruence
\[\frac{x_0^2-a}{2^\alpha}+x_0z\equiv 0\pmod{2}.\]
Thus if $x^2\equiv a\pmod{8}$ is solvable, the congruence is also solvable mod. $2^\alpha$. But trying the residues shows that modulo $8$ it is solvable only for $a\equiv 1\pmod{8}$.

This at once gives us an overview of the solutions of
\FA{0-28}\[x^q\equiv a\pmod{n}\tag{28}\]
for composite $n$. Let $(a,n)=1$. For the congruence to be solvable mod. $n$, it must be solvable modulo every prime power dividing $n$. \Pg{54}If $n=p_1^{\alpha_1}p_2^{\alpha_2}\ldots p_r^{\alpha_r}$, where the $p_i$ are distinct primes, and $N_i$ is the number of distinct solutions mod. $p_i^{\alpha_i}$ of
\[z^q\equiv a\pmod{p_i^{\alpha_i}},\]
then the number of distinct solutions of \FR{0-28}{(28)} mod. $n$ is
\[N=N_1\cdot N_2\cdot\ldots N_r.\]
For if the $r$ numbers $z_1,\ldots z_r$ are solutions of $z_i^q\equiv a\pmod{p_i^{\alpha_i}}$, determine $x$\Sic{15} from
\[x\equiv z_i\pmod{p_i^{\alpha_i}}.\qquad(i=1,2\ldots r).\]
Then
\[x^q\equiv z_i^q\equiv a\pmod{p_i^{\alpha_i}},\quad\text{hence}\quad x^q\equiv a\pmod{n}.\]
The $z_i$ determine $x$ uniquely mod. $n$. Two distinct systems $z_i$ and $z_i'$ lead to the same $x$ mod. $n$ if and only if $z_i\equiv z_i'\pmod{p_i^{\alpha_i}}$ for $i = 1,2\ldots r$\Sic{16}. Conversely, every solution $x$ of \FR{0-28}{(28)} also gives a system of solutions of the $r$ individual congruences, namely $z_i=x$. So $N_1N_2\ldots N_r$ is the exact number of solutions of \FR{0-28}{(28)} mod. $n$.

\setcounter{footnote}{0}\PaperStart{16}{§ 15. Residue characters of numbers mod. n}
\SecTitle{§~15.}{Residue characters of numbers mod. $n$.}

To conclude these investigations, let us finally relate the numbers $a$, considered modulo $n$, to the concepts developed in \Go{\Here-11}{§ 10} for the characters of Abelian groups.

The elements of the group $\mathfrak{R}(n)$ are the distinct residue classes coprime to $n$ mod. $n$, and thus, as a finite Abelian group, they have a system of $h=\varphi(n)$ characters assigned to them. If $a$ is an integer in such a class $A$, we use each character $\chi(A)$ to define by
\[\chi(a)=\chi(A)\]
a number-theoretic function that is defined for every integer $a$ coprime to $n$ and has the following properties:

1. $\chi(a)=\chi(b)$ if $a\equiv b\pmod{n}$,

2. $\chi(a)\chi(b)=\chi(ab)$,

3. $\chi(a)$ is $\neq 0$ for all $a$ coprime to $n$. We complete this definition for the remaining integers by setting

4. $\chi(a)=0$ if $(a,n)>1$. \Pg{55}Even on this larger set of arguments, where $a$ is now allowed to run through all the integers, statements 1 through 3 still hold.

Any function $\chi(a)$ with properties 1 through 4 is called a \textbf{residue character of $a$ mod. $n$}. There are exactly $h=\varphi(n)$ distinct residue characters mod. $n$, and by Theorem \Go{\Here-th-t-31}{31} they satisfy
\FA{0-29}\[\sum\limits_{k\text{ mod. }n}\chi(k)=\left\{\begin{array}{l}0,\text{ if }\chi\text{ is not the principal character,}\\ \varphi(n),\text{ if }\chi\text{ is the principal character.}\end{array}\right\}.\tag{29}\]
We again call the character that is equal to $1$ for all $a$ coprime to $n$ the principal character, and the qualification $k$ mod. $n$ on $\sum$ means that the summation index $k$ is to run through a complete residue system mod. $n$. Similarly,
\FA{0-30}\[\sum\limits_{\chi}\chi(k)=\left\{\begin{array}{l}0,\text{ if }k\not\equiv 1\pmod{n},\\ \varphi(n),\text{ if }k\equiv 1\pmod{n}.\end{array}\right\}\tag{30}\]

Let us now use the residue characters mod. $n$ to state in another way the conditions developed above for the solvability of a congruence
\[x^q\equiv a\pmod{n}.\]
We will assume that
\[(q,n)=1,\quad q\text{ is a prime and }(a,n)=1.\]

So in the group $\mathfrak{R}(n)$ the class $A$ of $a$ is to be a $q$\textsuperscript{th} power. Now the $q$\textsuperscript{th} powers of all classes form a subgroup $\mathfrak{U}_q$ of $\mathfrak{R}(n)$. By Theorem \Go{\Here-th-t-29}{29} the factor group $\mathfrak{R}/\mathfrak{U}_q$ has order $q^e$, where $e=e(q)$ is the basis number belonging to $q$ in $\mathfrak{R}(n)$, and $e$ is also the number of basis elements in $\mathfrak{R}/\mathfrak{U}_q$. Thus by Theorem \Go{\Here-th-t-33}{33} there are exactly $e$ characters of $\mathfrak{R}(n)$ and hence also exactly $e$ residue characters mod. $n$,
\[\chi_1(a),\ \chi_2(a)\ldots\chi_e(a),\]
of such a kind that the $e$ equations $\chi_i(a)=1$ $(i=1,2\ldots e)$ are the necessary and sufficient conditions for the class $A$ of $a$ to be a $q$\textsuperscript{th} power. These $e$ characters are independent of one another in the sense that there are always numbers $a$ for which these $e$ characters are arbitrarily given $q$\textsuperscript{th} roots of unity.

Up to this point we used only the fact that $\mathfrak{R}(n)$ is a finite Abelian group. Its finer structure comes into play only when we try to express $e$ as a function of $q$ and $n$. Now if $n$ is a prime power $p^\alpha$, then for odd $p$ we have $e(q)=0$ \Pg{56}if $q$ does not divide $\varphi(p^\alpha)$, and $e(q)=1$ if $q/\varphi(p^\alpha)$, since the group $\mathfrak{R}(p^\alpha)$ is cyclic. But if $n$ is composite, $n=p_1^{\alpha_1}\ldots p_r^{\alpha_r}$, and odd, then by Theorem \Go{\Here-th-t-42}{42}, $e(q)$ for $\mathfrak{R}(n)$ is the number of those $p_i$ for which $q/\varphi(p_i^{\alpha_i})$.

Any residue character $\chi(a)$ that equals $1$ for all $q$\textsuperscript{th} powers $a$ is called a $q$\textsuperscript{\emph{th}} \textbf{power character of $a$ mod. $n$}. By Theorem \Go{\Here-th-t-33}{33} every $q$\textsuperscript{th} power character can be expressed as a product of powers of the basis characters $\chi_1,\ldots\chi_e$.

The simplest case, which alone will concern us from now on, is the case $q=2$, where we are concerned with the classes that can be represented as squares, and the corresponding power characters are then called quadratic characters.

\setcounter{footnote}{0}\PaperStart{17}{§ 16. Quadratic residue characters mod. n}
\SecTitle{§~16.}{\Example{80}Quadratic residue characters mod. $n$.}

An integer $a$ coprime to $n$ is called a \textbf{quadratic residue mod. $n$}, or simply a residue mod. $n$, if the congruence
\[x^2\equiv a\pmod{n}\]
is solvable in integers $x$. Otherwise $a$ is called a \emph{\Example{67}non-residue mod. $n$.} By the \Go{\Here-16}{preceding section}, the conditions for solvability are that certain $e(2)$ residue characters mod. $n$ take the value $1$ at $a$. Each of these characters $\chi(a)$ is a 2\textsuperscript{nd} root of unity and so can take only the two values $\pm 1$.

First let $n=p$ be an odd prime. The corresponding value is $e(2)=1$, since $2$ always divides $p-1$ and the group $\mathfrak{R}(p)$ is cyclic. So among the $p-1$ characters mod. $n$ there is exactly one that is a second root of unity but is not always $=+1$, say $\chi(a)$, and $\chi(a)=+1$ is the condition for $a$ to be a quadratic residue mod. $p$. We set
\[\chi(a)=\left(\frac{a}{p}\right).\]
By definition, for every $a$ not divisible by $p$ it is equal to $\pm 1$. Thus:

1. $\left(\frac{a}{p}\right)=\left(\frac{a'}{p}\right)$ if $a\equiv a'\pmod{p}$,

2. $\left(\frac{ab}{p}\right)=\left(\frac{a}{p}\right)\left(\frac{b}{p}\right)$,

3. $\left(\frac{a^2}{p}\right)=1$,

4. $\left(\frac{a}{p}\right)$ is not equal to $1$ for \Pg{57}every $a$, where $a'$, $a$, $b$ are integers not divisible by $p$. \emph{It is by these properties alone that the symbol} $\left(\frac{a}{p}\right)$, for every $a$ coprime to $p$, \emph{is defined}; for by 1 and 2 it is a residue character mod. $p$; by 3 this character takes only the values $\pm 1$; by 4 it is not always $= +1$. Thus the residue classes $A$ for which it is 1 form a subgroup of $\mathfrak{R}(p)$ containing all the squares. Its index is therefore $\leq 2$ but $> 1$, hence exactly $= 2$. So $\left(\frac{a}{p}\right) = +1$ only for the quadratic residues $a$ mod. $p$ and is equal to $-1$ only for the non-residues mod. $p$.

If we recall that
\[\begin{gathered} a^{p-1} - 1 \equiv 0 \pmod{p} \\ \left(a^{\frac{p-1}{2}} + 1\right) \left(a^{\frac{p-1}{2}} - 1\right) \equiv 0 \pmod{p},\end{gathered}\]
then by Theorem \Go{\Here-th-t-46}{46}\emph{a}) we can define $\left(\frac{a}{p}\right)$ as the one of the two numbers $\pm 1$ for which
\FA{0-31}\[\left(\frac{a}{p}\right) \equiv a^{\frac{p-1}{2}} \pmod{p} \tag{31}\]
holds. This is how \emph{Legendre} introduced the \Example{99}residue symbol $\left(\frac{a}{p}\right)$ into arithmetic.

The number of quadratic residues mod. $p$ that are incongruent mod. $p$ is $\frac{p-1}{2}$, so the number of non-residues is $= p - 1 - \frac{p-1}{2} = \frac{p-1}{2}$; thus there are as many residues as non-residues mod. $p$.

By Theorem \Go{\Here-th-t-46a}{46a} the condition $\left(\frac{a}{p}\right) = +1$ is at the same time the condition that $a$ be a quadratic residue mod. $p^\alpha$. Mod. $p^\alpha$, too, the number of residues equals the number of non-residues mod. $p^\alpha$, namely $= \frac{\varphi(p^\alpha)}{2} = p^{\alpha-1} \frac{p-1}{2}$ $(\alpha > 1)$.

For a composite and, to begin with, odd $n = p_1^{\alpha_1} p_2^{\alpha_2} \ldots p_r^{\alpha_r}$, the condition that $a$ be a residue mod. $n$ is given by $e(2)$ equations for certain $e(2)$ characters mod. $n$. Here $e(2) = r$. The number of quadratic residues mod. $n$ is $\frac{\varphi(n)}{2^r}$, so for $r > 1$ it is \emph{not equal to the number of non-residues.} By what we showed at the end of \Go{\Here-15}{§ 14}, the conditions for $a$ to be a residue mod. $n$ are that $a$ be a residue modulo each prime $p_i$ dividing $n$, that is, that the $r$ equations
\Pg{58}\[\left(\frac{a}{p_i}\right) = 1 \qquad (i = 1, 2, \ldots r)\]
hold. For the modulus $2^\alpha$, as we know, the group $\mathfrak{R}(2^\alpha)$ is no longer cyclic when $\alpha \geq 3$, but has two basis classes. So the question whether $a$ is a quadratic residue mod. $2^\alpha$ or not cannot be decided by specifying \emph{one} residue character mod. $2^\alpha$; two are needed. \emph{For now we will not introduce a residue symbol mod. $2^\alpha$} and will come back to this only later, in \Go{\Here-47}{§ 46}.

On the other hand, we go on to define a symbol $\left(\frac{a}{n}\right)$ for odd composite $n$. Let
\[n = p_1^{\alpha_1} \ldots p_r^{\alpha_r}, \; n \text{ odd}.\]
We set
\[\left(\frac{a}{n}\right) = \left(\frac{a}{p_1}\right)^{\alpha_1} \left(\frac{a}{p_2}\right)^{\alpha_2} \ldots \left(\frac{a}{p_r}\right)^{\alpha_r},\]
provided the individual symbols on the right already have a meaning, that is, when $(a, n) = 1$. And finally let
\[\left(\frac{a}{n}\right) = 0, \text{ if } (a, n) > 1.\]
By definition this extended symbol also satisfies
\[\begin{aligned} \left(\frac{a}{n}\right) &= \left(\frac{a'}{n}\right), \text{ if } a \equiv a' \pmod{n}, \\ \left(\frac{ab}{n}\right) &= \left(\frac{a}{n}\right) \cdot \left(\frac{b}{n}\right)\end{aligned}\]
for arbitrary integers $a$, $a'$, $b$, whether they are coprime to $n$ or not. Thus this symbol, too, is a residue character mod. $n$. But let us recall once again that for composite $n$, \emph{nothing can be inferred from the value $\left(\frac{a}{n}\right)$ about whether $a$ is a quadratic residue mod. $n$ or not.} If $a$ is a residue mod. $n$, then $\left(\frac{a}{n}\right) = +1$, but not conversely.

Now Legendre, and before him Euler in special cases, made a remarkable discovery about this residue symbol, one with far-reaching consequences for the whole of arithmetic. Today we state it as the \emph{quadratic reciprocity law} in the following form:

\emph{For positive odd $a$, $n$ we have}
\[\left(\frac{a}{n}\right) = \left(\frac{n}{a}\right) (-1)^{\frac{a-1}{2} \cdot \frac{n-1}{2}}.\]
\emph{Moreover, the so-called \Example{16}supplementary theorems \Pg{59}hold:}
\[\begin{gathered} \left(\frac{-1}{n}\right) = (-1)^{\frac{n-1}{2}} \quad n \text{ odd}, > 0. \\ \left(\frac{2}{n}\right) = (-1)^{\frac{n^2-1}{8}} \quad n \text{ odd}.\end{gathered}\]
After \emph{Legendre} had been the first to publish an attempted proof, incomplete, to be sure, at an essential point, the nineteen-year-old \emph{Gauss} succeeded in giving the first proof (1796), which he published in 1801 in his classic work “Disquisitiones arithmeticae.” Since then a great many different proofs of the reciprocity law have been given; Bachmann's list has 45 entries, and eight proofs are due to Gauss alone.

Modern number theory can be dated from the discovery of the reciprocity law. In form it still belongs to the theory of rational numbers: it can be stated as a simple relation between rational numbers alone. In content, however, it points beyond the domain of rational numbers. Gauss himself already saw this. He first tried to carry the concepts of arithmetic over to the complex integers $a + b\sqrt{-1}$, where $a$, $b$ are rational integers, and here he succeeded in stating and proving a similar law for fourth-power residues. (It was probably this success in complex number theory that led him, in the other parts of analysis too, to put complex numbers in principle on a completely equal footing with real numbers; until then they had been used only with mistrust, and only occasionally.) He recognized that Legendre's reciprocity law is a special case of a more general and much broader law. That is why he and many other mathematicians kept looking for new, different proofs whose essential ideas could be carried over to other domains of numbers as well, in the hope of coming closer in this way to that more general law too. It was not until \emph{Kummer} introduced ideal prime factors that the final decisive step was taken. Then \emph{Dedekind} founded the general theory of ideals in algebraic number fields, and now at last \emph{Hilbert} and his pupil \emph{Furtwängler} have stated and proved the most general reciprocity law for $q$\textsuperscript{th} power residues, where $q$ is a prime.

The development of algebraic number theory has indeed shown that the content of the quadratic reciprocity \Pg{60}law can be understood only by passing to general algebraic numbers. A proof suited to the nature of the problem, too, is best given with these higher tools, whereas of the elementary proofs it has to be said that they are more like a verification after the fact.

So we will not present an elementary proof here at all. Instead, we set ourselves the task of carrying the concepts of rational number theory, especially that of the integer, over to other domains of numbers. In doing so we will also find new relations between rational integers alone; for example, the quadratic reciprocity law will present itself of its own accord as a by-product.

\KOpening{C4}{1}{\Pg{61}Chapter IV.}{Algebra of number fields.}{Chapter IV. Algebra of number fields}

\setcounter{footnote}{0}\PaperStart{18}{§ 17. Number fields. Polynomials in number fields. Irreducibility}
\SecTitle{§~17.}{Number fields. Polynomials in number fields. Irreducibility.}

\emph{Definition: A system of real or complex numbers is called a \textbf{number field} (or simply a \textbf{field}) if it contains more than one number and if, along with the numbers $\alpha$, $\beta$, it always contains $\alpha + \beta$, $\alpha - \beta$, $\alpha \cdot \beta$, and, provided $\beta \neq 0$, also $\frac{\alpha}{\beta}$.}

This means that within the system we can carry out all rational operations without restriction. So, following Kronecker, one also uses the term “\emph{\Example{83}domain of rationality}” in place of field. The additional condition that the system contain more than one number rules out the system consisting of the single element $0$, which satisfies the other conditions of the definition.

The concept of a field is related to that of a group. By definition the numbers of a field certainly form an infinite Abelian group under composition by addition. And the numbers of the field, excluding $0$, also form an Abelian group under composition by multiplication.

Examples of number fields are:

The system of all rational numbers.

The system of all real numbers.

The system of all (real and complex) numbers.

The system of all numbers of the form $R(\omega)$, where $R(x)$ runs through all rational functions of $x$ with rational numerical coefficients, while $\omega$ is a fixed number.

Since $\frac{\alpha}{\alpha} = 1$, every field contains the number $1$, and hence also $1 + 1 = 2$, $1 - 1 = 0$, and so on. So it contains all the integers and hence their quotients too, that is, all the rational numbers. The field of rational numbers, which we will denote by $k(1)$, is therefore called \Pg{62}the \emph{absolute domain of rationality}. It is contained in every number field.

This chapter will deal with the \emph{algebra of number fields}, while in the remaining chapters we will deal with the arithmetic of number fields, after introducing certain numbers of the field as “integers.”

Now let $k$ be an arbitrary number field. By a \emph{polynomial in $k$} we mean a polynomial all of whose coefficients are numbers in $k$. A quotient of two polynomials in $k$ is called a rational function in $k$. If $f(x)$ and $g(x)$ are polynomials, then, as is well known, provided $g(x)$ is of degree at least 1, there are two uniquely determined polynomials $q(x)$ and $r(x)$ such that
\FA{0-32}\[f(x) = q(x)g(x) + r(x), \tag{32}\]
with the degree of $r(x)$ less than that of $g(x)$. We call $r(x)$ the remainder of $f(x)$ mod. $g(x)$. The coefficients of $q(x)$, $r(x)$ are calculated from those of $f(x)$ and $g(x)$ by rational operations alone and so also belong to $k$ if $f(x)$ and $g(x)$ are polynomials in $k$. If $r(x)$ is equal to $0$, then $f(x)$ is said to be divisible by $g(x)$, or $g(x)$ to divide $f(x)$, in symbols
\[g(x)/f(x).\]
If in \FR{0-32}{(32)} the degree $m$ of $f(x)$ is less than the degree $n$ of $g(x)$, then $q = 0$ and $r(x) = f(x)$. But if $m \geq n$, then the degree of $q(x)$ is $m - n$, $q(x)$ is not $0$, and the degree of $r(x)$ is $< n$. Therefore, if each of two polynomials $f(x)$ and $g(x)$ is divisible by the other, they differ only by a constant factor. The trivial divisors of any polynomial $f(x)$ are the constants $c$, that is, the polynomials of the 0\textsuperscript{th} degree, and the polynomials $cf(x)$. A polynomial of the first degree $a(x - \alpha)$ has no divisors other than these trivial ones. By the fundamental theorem of algebra, every polynomial $f(x)$ of degree $n$ can be decomposed in exactly one way into factors of the first degree $x - \alpha$, so that
\[f(x) = c(x - \alpha_1)(x - \alpha_2) \ldots (x - \alpha_n),\]
where $c$ is a nonzero constant and $\alpha_1, \ldots \alpha_n$ are $n$ real or complex numbers, equal or distinct. So if we allow polynomials to have arbitrary coefficients, then in questions of divisibility the polynomials of the 0\textsuperscript{th} degree play the role of the units $\pm 1$ in number theory, and the polynomials of the first degree play the role of the primes.

\Pg{63}Things stand quite differently if we confine ourselves to polynomials in a particular number field $k$. \emph{We call a polynomial $f(x)$ in $k$ \textbf{irreducible in $\mathbf{k}$}, or indecomposable in $k$, if $f(x)$ cannot be written as the product of two polynomials in $k$, neither of which is a constant.}

Thus, for example, every polynomial of the first degree in $k$ is also irreducible in $k$. But since the fundamental theorem of algebra says nothing about whether the roots $\alpha$ of $f(x)$ also belong to $k$, polynomials of higher degree may still be irreducible in $k$. For example, $x^2 + 1$ is clearly irreducible in the field of real numbers. Here, however, we must leave aside the question of the precise nature of the polynomials irreducible in $k$ and content ourselves with their existence.

The most important fact about polynomials in $k$ is expressed in the following theorem:

\AtKey{\Here-th-t-48}\emph{Theorem 48. Any two nonvanishing polynomials $f_1(x)$ and $f_2(x)$ in $k$ have a uniquely determined \textbf{greatest common divisor} $d(x)$, that is, there is a polynomial $d(x)$ with leading coefficient $1$ such that}
\[d(x)/f_1(x),\ d(x)/f_2(x)\]
\emph{and every polynomial that divides both $f_1(x)$ and $f_2(x)$ also divides $d(x)$.}

\emph{Moreover, $d(x)$ can be written in the form}
\FA{0-33}\[d(x) = g_1(x)f_1(x) + g_2(x)f_2(x), \tag{33}\]
\emph{where $g_1(x)$ and $g_2(x)$ are polynomials in $k$, and so $d(x)$ too is a polynomial in $k$.}

The proof is familiar from the elements of algebra, but there no weight is placed on the nature of the numerical coefficients that occur. So we briefly give a proof here, along the lines of the proof of analogous facts in rational number theory (Theorems \Go{\Here-th-t-1}{1} and \Go{\Here-th-t-2}{2}): Among the polynomials
\[L(x) = u_1(x)f_1(x) + u_2(x)f_2(x),\]
where $u_1(x)$ and $u_2(x)$ run through all polynomials in $k$, consider one with leading coefficient $1$ and degree as small as possible. Let $d(x)$ be such a polynomial and let \FR{0-33}{(33)} hold. If $d(x)$ is of degree $0$, then it is $= 1$ and so divides $f_1(x)$ and $f_2(x)$. But even if it is of higher degree it must divide $f_1(x)$. For determine the remainder $r(x)$ of $f_1(x)$ mod. $d(x)$:
\Pg{64}\[\begin{gathered} f_1(x) = q(x)d(x) + r(x) \\ r(x) = f_1(x) - q(x)d(x) \\ r = f_1 - qd = f_1 - q(g_1f_1 + g_2f_2) = (1 - qg_1)f_1 - qg_2f_2.\end{gathered}\]
So this $r(x)$ is also one of the polynomials $L(x)$, while its degree (as a remainder mod. $d(x)$) is less than the degree of $d(x)$. It therefore cannot have a nonzero coefficient and is thus $= 0$, so $d(x)/f_1(x)$; we show $d(x)/f_2(x)$ in the same way. But by \FR{0-33}{(33)}, every common divisor of $f_1(x)$ and $f_2(x)$ also divides $d(x)$. If a polynomial $d_0(x)$ has the properties stated in the first part of the theorem, then we have $d(x)/d_0(x)$ as well as $d_0(x)/d(x)$. Hence $d_0(x)$ and $d(x)$ differ only by a constant factor; since their leading coefficients are $1$, we have $d_0(x) = d(x)$.

We write $(f_1(x), f_2(x)) = d(x)$ and call $f_1(x)$ and $f_2(x)$ \textbf{coprime} if $d = 1$. The greatest common divisor of two polynomials is completely determined by the polynomials alone, without reference to a particular field $k$, whereas in general a polynomial has the property of being indecomposable only relative to a field $k$.

From Theorem \Go{\Here-th-t-48}{48} we get at once:

\AtKey{\Here-th-t-49}\emph{Theorem 49. If a polynomial $f(x)$ irreducible in $k$ has a zero $x = \alpha$ in common with a polynomial $g(x)$ in $k$, then $f(x)$ is a divisor of $g(x)$, and so all the zeros of $f(x)$ are zeros of $g(x)$.}

For $(f(x), g(x))$ is divisible at least by $x - \alpha$, so it is not $= 1$. On the other hand, apart from the constants, $f(x)$ has no divisors in $k$ other than $c \cdot f(x)$. Hence $(f(x), g(x)) = cf(x)$, $f(x)/g(x)$.

In particular, an irreducible polynomial $f(x)$ in $k$ of degree $n$ has exactly $n$ distinct roots. Otherwise it would have a zero in common with its derivative $f'(x)$, which is also a polynomial in $k$, but of degree $n - 1$, and so it would have to divide $f'(x)$, which it cannot.

\setcounter{footnote}{0}\PaperStart{19}{§ 18. Algebraic numbers over k}
\SecTitle{§~18.}{Algebraic numbers over $\mathbf{k}$.}

Now let a number $\vartheta$ be a root of a polynomial $P(x)$ in $k$. Among all polynomials in $k$ with leading coefficient $1$ that have this root $\vartheta$, there is one of least degree. It is necessarily irreducible in $k$ --- otherwise $\vartheta$ would already be a root of a divisor of this polynomial --- and so by Theorem \Go{\Here-th-t-49}{49} it is completely determined by $\vartheta$ and $k$.\Sic{18}

\Pg{65}The degree $n$ of this polynomial is called the \textbf{degree of $\vartheta$ with respect to $k$}, or the relative degree of $\vartheta$. The $n$ roots of this polynomial, $\vartheta_1, \vartheta_2, \ldots \vartheta_n$ --- which are certainly distinct --- are called the \textbf{conjugates of $\vartheta$} with respect to $k$, or relative conjugates of $\vartheta$. Each such number $\vartheta$ is called an \textbf{algebraic number over $k$}. If $k = k(1)$ is the absolute domain of rationality, the reference to $k$ is dropped altogether from these names. In particular, a number $\vartheta$ is then called an \textbf{algebraic number} if it is a root of a polynomial with rational coefficients.

The numbers in $k$ itself are clearly numbers of relative degree 1. To go further we need from algebra the \emph{theorem on symmetric functions}, which we state in the following form:

Let $\alpha_1, \alpha_2, \ldots \alpha_n$ be $n$ independently varying quantities, and let their $n$ elementary symmetric functions, which are the coefficients of the polynomial in $x$, $(x - \alpha_1)(x - \alpha_2) \ldots (x - \alpha_n)$, be $f_1, f_2, \ldots f_n$. \emph{Then every polynomial $S(\alpha_1, \ldots \alpha_n)$ symmetric in $\alpha_1, \ldots \alpha_n$ can be written as a polynomial in $f_1, f_2, \ldots f_n$:}
\[S(\alpha_1, \ldots \alpha_n) = G(f_1, \ldots f_n).\]
\emph{The coefficients in $G$ can be calculated from those in $S$ using only addition, subtraction, and multiplication.}

Applying the theorem twice in succession, we get the following. Let $\beta_1, \ldots \beta_m$ be $m$ further independent variables with elementary symmetric functions $\varphi_1, \ldots \varphi_m$. If $S(\alpha_1, \ldots \alpha_n; \beta_1, \ldots \beta_m)$ denotes a polynomial in the $n + m$ arguments that is unchanged by any permutation of the $\alpha$ among themselves and of the $\beta$ among themselves, then $S$ can be written as a polynomial in $f_1, \ldots f_n$ and $\varphi_1, \ldots \varphi_m$:
\[S(\alpha_1, \ldots \alpha_n; \beta_1, \ldots \beta_m) = G(f_1, \ldots f_n, \varphi_1, \ldots \varphi_m).\]
The coefficients in $G$ can be calculated by addition, subtraction, and multiplication from those of $S$.

From this we see first:

\AtKey{\Here-th-t-50}\emph{Theorem 50. If $\alpha, \beta$ are algebraic numbers over $k$, then so are $\alpha + \beta$, $\alpha - \beta$, $\alpha \cdot \beta$, and, if $\beta \neq 0$,} $\frac{\alpha}{\beta}$.

If $\alpha_1, \ldots \alpha_n$ are the conjugates of $\alpha$ and $\beta_1, \ldots \beta_m$ those of $\beta$ with respect to $k$, then the elementary symmetric functions of the $\alpha$ as well as those of the $\beta$ are numbers in $k$. The \Pg{66}product
\[H(x) = \prod\limits_{k=1}^{m} \prod\limits_{i=1}^{n} (x - (\alpha_i + \beta_k))\]
is symmetric in the $\alpha$ and in the $\beta$, so by the fundamental theorem just stated it is a polynomial in $k$. Among its roots is $\alpha + \beta$, which is accordingly an algebraic number over $k$. The same follows for $\alpha - \beta$ and $\alpha \cdot \beta$.

For $\frac{\alpha}{\beta}$ the same argument fails, because the analogous product is not a polynomial in the $\beta$ and so the fundamental theorem does not apply. But if $\beta \neq 0$, set $x = \frac{1}{y}$ in the irreducible equation in $k$ for $\beta$,
\[x^m + c_{m-1} x^{m-1} + c_{m-2} x^{m-2} + \cdots c_1 x + c_0 = 0,\]
and multiply by $y^m$. The resulting polynomial in $y$ then has the root $\frac{1}{\beta}$, so this too is an algebraic number over $k$, and hence by what precedes so is the product $\alpha \frac{1}{\beta} = \frac{\alpha}{\beta}$.

\AtKey{\Here-th-t-51}\emph{Theorem 51. If $\omega$ is a root of a polynomial}
\[\varphi(x) = x^m + \alpha x^{m-1} + \beta x^{m-2} + \cdots + \lambda\]
\emph{whose coefficients are algebraic numbers over $k$, then $\omega$ too is an algebraic number over $k$.}

Let the $\alpha_i$ run through the conjugates of $\alpha$, the $\beta_k$ through those of $\beta$, and so on. Then the polynomial
\[F(x) = \prod\limits_{i, k, \ldots s} (x^m + \alpha_i x^{m-1} + \beta_k x^{m-2} + \cdots + \lambda_s),\]
being symmetric in the conjugates, has coefficients in $k$ by the theorem on symmetric functions. Since $F(\omega) = 0$, it follows that $\omega$ is an algebraic number over $k$.

\setcounter{footnote}{0}\PaperStart{20}{§ 19. Algebraic number fields over k}
\SecTitle{§~19.}{Algebraic number fields over $k$.}

Every algebraic number $\vartheta$ over $k$ clearly generates a \emph{field} consisting of all rational functions of $\vartheta$ with coefficients in $k$. We denote this field by $K(\vartheta; k)$ or, more simply, by $K(\vartheta)$, and say that it arises by \textbf{\Example{2}adjunction} of $\vartheta$ to $k$. Likewise, adjoining \emph{several algebraic numbers} $\alpha, \beta, \gamma \ldots$ over $k$ to $k$ gives a field $K(\alpha, \beta, \gamma \ldots; k)$ whose \Pg{67}numbers are the rational functions of $\alpha, \beta, \gamma \ldots$ with coefficients in $k$.

\AtKey{\Here-th-t-52}\emph{Theorem 52. Every field that arises by adjunction of several algebraic numbers over $k$ can also be generated by adjunction of a single algebraic number over $k$.}

Clearly it is enough to prove the theorem for the adjunction of two numbers. So let $\alpha_1, \ldots \alpha_n$ be the $n$ conjugates of a number $\alpha_1$ of relative degree $n$, and $\beta_1, \ldots \beta_m$ the $m$ conjugates of $\beta_1$ of relative degree $m$. We will show that for a suitable choice of $u$ and $v$ in $k$, the number $u\alpha_1 + v\beta_1 = \omega_{11}$ generates the field $K(\alpha_1, \beta_1; k)$. What we have to prove is this: $\alpha_1$ and $\beta_1$ themselves—and hence every number in $K(\alpha_1, \beta_1; k)$—can be expressed as a rational function of $\omega_{11}$ with coefficients in $k$.

For this purpose, let us choose $u, v$, say, as rational numbers such that the $n \cdot m$ numbers
\[\omega_{ik} = u\alpha_i + v\beta_k \qquad (i = 1, 2 \ldots n; k = 1, 2 \ldots m)\]
are all distinct. This is possible, for what we are asking is that for all pairs of indices $i, k$ and $i', k'$ we have
\[u(\alpha_i - \alpha_{i'}) + v(\beta_k - \beta_{k'}) \neq 0,\]
except when both $i = i'$ and $k = k'$. In these linear functions of $u, v$, the two coefficients never vanish at the same time, since the $\alpha_i$ are distinct from one another, as are the $\beta_k$. We therefore have to choose $\frac{u}{v}$ different from the finitely many numbers
\[-\frac{\beta_k - \beta_{k'}}{\alpha_i - \alpha_{i'}}, \quad i \neq i', k \neq k',\]
and choose $u \neq 0$, $v \neq 0$. Then the $\omega_{ik}$ are all distinct and are roots of the polynomial over $k$ given by
\[H(x) = \prod\limits_{i,k} (x - (u\alpha_i + v\beta_k)) = \sum\limits_{h=0}^{nm} c_h x^h.\]
We now want to construct a rational function of $x$ that takes the values $\beta_k$ at $x = \omega_{1k}$ $(k = 1, 2 \ldots m)$. With Lagrange's interpolation formula in mind, consider the expression
\[\sum\limits_{i=1}^{n} \sum\limits_{k=1}^{m} \beta_k \frac{H(x)}{x - \omega_{ik}} = \Phi(x).\]
This $\Phi(x)$ is a polynomial over $k$. For since $H(\omega_{ik}) = 0$, \Pg{68}the expression
\[\frac{H(x)}{x - \omega_{ik}} = \frac{H(x) - H(\omega_{ik})}{x - \omega_{ik}} = \sum\limits_{h=0}^{nm} c_h \frac{x^h - \omega_{ik}^h}{x - \omega_{ik}} = G(x, \omega_{ik})\]
is clearly a polynomial expression in $x$ and $\omega_{ik}$ with coefficients in $k$. Hence
\[\Phi(x) = \sum\limits_{i=1}^{n} \sum\limits_{k=1}^{m} \beta_k G(x, u\alpha_i + v\beta_k)\]
is a polynomial in $x$ whose coefficients are polynomial expressions in the $\alpha_i, \beta_k$ with coefficients in $k$, and these expressions are also formally symmetric in the quantities $\alpha_1, \ldots \alpha_n$ and in $\beta_1, \ldots \beta_m$. So the coefficients are numbers in $k$, and $\Phi(x)$ is a polynomial over $k$. If we set $x = \omega_{11}$, then $G(\omega_{11}, \omega_{ik})$ vanishes except when $i = 1$ and $k = 1$, since by construction $\omega_{11}$ is distinct from the other $\omega_{ik}$. It follows that
\[\beta_1 = \frac{\Phi(\omega_{11})}{G(\omega_{11}, \omega_{11})}.\]
In the same way we show that $\alpha_1$ too can be expressed in terms of $\omega_{11}$, and this proves that
\[K(\alpha_1, \beta_1; k) = K(\omega_{11}; k).\]

It is therefore enough to restrict ourselves to fields that arise by adjunction of a single algebraic number over $k$.

Now let $\vartheta$ be an algebraic number of degree $n$ over $k$. For the numbers in $K(\vartheta; k)$ we then have the following theorem.

\AtKey{\Here-th-t-53}\emph{Theorem 53. Every number in $K(\vartheta)$ is represented exactly once in the form}
\FA{0-34}\[\alpha = c_0 + c_1 \vartheta + c_2 \vartheta^2 + \cdots + c_{n-1} \vartheta^{n-1} \tag{34}\]
\emph{as $c_0, \ldots c_{n-1}$ run through all the numbers of the \Example{40}ground field $k$.}

For if $\alpha = \frac{P(\vartheta)}{Q(\vartheta)}$, $Q(\vartheta) \neq 0$, then $Q(x)$ does not have the root $\vartheta$ in common with the function $f(x)$ associated with $\vartheta$ and irreducible over $k$. Hence by Theorem \Go{\Here-th-t-49}{49} it is coprime to $f(x)$, so there are two polynomials $R(x)$ and $H(x)$ over $k$ such that
\[1 = Q(x) R(x) + f(x) H(x),\]
and for $x = \vartheta$, since $f(\vartheta) = 0$, we have
\[\begin{aligned} 1 &= Q(\vartheta) \ldotp R(\vartheta), \\ \alpha &= \frac{P(\vartheta)}{Q(\vartheta)} = P(\vartheta) \cdot R(\vartheta) = F(\vartheta),\end{aligned}\]
\Pg{69}where $F(x) = P(x)R(x)$ is again a polynomial over $k$. Finally, let $g(x)$ be the remainder of $F(x)$ mod. $f(x)$, which is also a polynomial over $k$, of degree $\leq n - 1$:
\[\begin{aligned} F(x) &= q(x)f(x) + g(x), \\ F(\vartheta) &= g(\vartheta).\end{aligned}\]
So $\alpha$ has indeed been brought into the form \FR{0-34}{(34)}. Now if there were two polynomials over $k$ of at most the $(n - 1)$\textsuperscript{th} degree, $g(x)$ and $g_1(x)$, such that $g(\vartheta) = g_1(\vartheta)$, then $g(x) - g_1(x)$ would be a polynomial over $k$ with root $\vartheta$ and degree $< n$. It would therefore be identically $0$; that is, $g(x)$ and $g_1(x)$ would have the same coefficients.

\AtKey{\Here-th-t-54}\emph{Theorem 54. Every number $g(\vartheta)$ of the field $K(\vartheta)$ is also an algebraic number over $k$ of at most the $n$\textsuperscript{th} degree. The \Example{92}relative conjugates of a number $\alpha = g(\vartheta)$ are the distinct numbers among the $g(\vartheta_i)$ $(i = 1, 2 \ldots n)$. Each conjugate of $\alpha$ occurs here equally often.}

For if $\vartheta_1, \ldots \vartheta_n$ are the conjugates of $\vartheta$ with respect to $k$, form the product
\[F(x) = \prod\limits_{i=1}^{n}(x - g(\vartheta_i)).\]
The coefficients of this polynomial are polynomial expressions in $\vartheta_1, \ldots \vartheta_n$, symmetric in $\vartheta_1, \ldots \vartheta_n$, with coefficients in $k$. Hence $F(x)$ is a polynomial over $k$, and so every number $g(\vartheta_i)$ is an algebraic number over $k$. Now if $\varphi(x)$ is a polynomial that has even one of the numbers $\alpha_i = g(\vartheta_i)$ among its roots, then all the $\alpha_i$ are roots of $\varphi(x)$. For the polynomial over $k$ given by $\varphi(g(y))$ has a root $y = \vartheta_i$ in common with $f(y)$, and hence by Theorem \Go{\Here-th-t-49}{49} it vanishes for all $y = \vartheta_1, \ldots \vartheta_n$. So $\varphi(x)$ vanishes for every $x = \alpha_1, \ldots \alpha_n$.

Now let $\psi(x)$ be the irreducible polynomial over $k$ with leading coefficient $1$ that has $\alpha_1$ as a root. Then $\psi(x)$ is a divisor of $F(x)$; let $\psi(x)^q$ be the highest power of $\psi$ that divides $F(x)$. If $\frac{F(x)}{\psi(x)^q}$ were not constant, then it would have a root $\alpha_i$ of $F$ as a root and hence would still be divisible by $\psi(x)$, contrary to the assumption about $q$. Thus for some integer $q$ we have
\[F(x) = \psi(x)^q.\]
That is, the $n$ numbers $\alpha_i = g(\vartheta_i)$ $(i = 1, 2 \ldots n)$ give all the conjugates of each $\alpha_i$, but give each conjugate $q$ times. It follows that $n$ is also the highest relative degree that a number $\alpha$ in $K(\vartheta)$ can have \Pg{70}with respect to $k$. This identifies $n$ as a number determined by the field $K(\vartheta)$ alone, independently of the choice of the \Example{18}generating number $\vartheta$. We therefore call $n$ the \textbf{relative degree of the field} $K(\vartheta)$ with respect to $k$. Thus the degree of every number in $K(\vartheta)$ is a divisor of the degree of the field.

We now modify the concept of conjugates in light of the theorem above by giving the following definition.

\emph{Definition: Let $n$ be the relative degree of $K(\vartheta)$ with respect to $k$, and let $\alpha = g(\vartheta)$ be a number in $K(\vartheta)$ of degree $\frac{n}{q}$. Then the system of $n$ numbers $\alpha_i = g(\vartheta_i)$ $(i = 1, 2 \ldots n)$ is called the system of \textbf{conjugates of $\alpha$ in the field $\mathbf{K}(\boldsymbol{\vartheta})$} with respect to $k$. These are the conjugates of $\alpha$ with respect to $k$, each listed $q$ times.}

The system of these conjugates as a whole thus depends only on $\alpha$, the ground field $k$, and the field $K$, and not on the choice of the generating $\vartheta$. Since from now on we will deal almost exclusively with this concept of conjugates, we will generally leave out the qualification “in the field $K(\vartheta)$ with respect to $k$” for simplicity.

Once we have put the conjugates of a generating number $\vartheta$ in a definite order by numbering them $\vartheta_1, \vartheta_2, \ldots \vartheta_n$, the $n$ conjugates of an arbitrary number $\alpha$ in $K(\vartheta)$ are also given a definite numbering. We express $\alpha$, by Theorem \Go{\Here-th-t-53}{53}, in the uniquely determined form $g(\vartheta)$, and then designate the number $g(\vartheta_i)$ as the conjugate $\alpha_i$. Let us assume that such a choice has been made. Then we have:

\AtKey{\Here-th-t-55}\emph{Theorem 55. Every rational equation $R(\alpha, \beta, \gamma \ldots) = 0$ between numbers $\alpha, \beta, \gamma \ldots$ in $K(\vartheta)$ with coefficients in $k$ remains true when $\alpha, \beta, \gamma \ldots$ are replaced by their conjugates with the same index.}

For $R$, as a rational function of $\alpha, \beta, \gamma \ldots$, is identically in $\alpha, \beta, \gamma \ldots$ the quotient of two polynomial expressions $P$ and $Q$:
\[R(\alpha, \beta, \gamma \ldots) = \frac{P(\alpha, \beta, \gamma \ldots)}{Q(\alpha, \beta, \gamma \ldots)}.\]

If we substitute for $\alpha, \beta, \gamma \ldots$ their expressions as polynomials in $\vartheta$,
\[\alpha = g(\vartheta), \quad \beta = h(\vartheta), \quad \gamma = r(\vartheta), \ldots,\]
then $Q$ becomes a polynomial in $\vartheta$ that does not vanish at the numerical value $\vartheta$, since it is, after all, equal to the number $Q(\alpha, \beta, \gamma, \ldots)$. Hence it does not vanish at any of the conjugates $\vartheta_1, \ldots \vartheta_n$ either. But for the numerical value of the numerator it follows from $R = 0$ that
\Pg{71}\[P(g(\vartheta), \quad h(\vartheta), \quad r(\vartheta) \ldots) = 0.\]
So this polynomial in $\vartheta$ must vanish at all the conjugates $\vartheta_i$, that is,
\[\left.\begin{aligned} P(\alpha_i, \beta_i, \gamma_i, \ldots) &= 0, \\ Q(\alpha_i, \beta_i, \gamma_i, \ldots) &\neq 0, \end{aligned}\right\} \qquad (i = 1, 2 \ldots n).\]
Thus for the $n$ numerical values we also have
\[R(\alpha_i, \beta_i, \gamma_i, \ldots) = 0, \qquad (i = 1, 2 \ldots n),\]
as we had to prove.

In particular, for any two numbers $\alpha, \beta$ in $K(\vartheta)$ we have
\[\alpha_i \pm \beta_i = (\alpha \pm \beta)_i, \quad \alpha_i \beta_i = (\alpha\beta)_i, \quad \frac{\alpha_i}{\beta_i} = \left(\frac{\alpha}{\beta}\right)_i.\]
For example, for $\alpha = g(\vartheta), \quad \beta = h(\vartheta)$, consider
\[g(\vartheta)h(\vartheta) = r(\vartheta),\]
where $g, h, r$ are polynomials of degree $\leq n - 1$. From this one equation for the numerical value $\vartheta$, the theorem above gives the $n$ equations
\[g(\vartheta_i) \cdot h(\vartheta_i) = r(\vartheta_i),\]
that is,
\[\alpha_i \cdot \beta_i = (\alpha\beta)_i \qquad (i = 1, 2 \ldots n).\]

\setcounter{footnote}{0}\PaperStart{21}{§ 20. Generating numbers of the field. Fundamental systems. Subfields of K(ϑ)}
\SecTitle{§~20.}{Generating numbers of the field. \Example{24}Fundamental systems. \Example{108}Subfields of $\mathbf{K}(\boldsymbol{\vartheta})$.}

\AtKey{\Here-th-t-56}\emph{Theorem 56. A number $\alpha$ in $K(\vartheta)$ already belongs to the ground field $k$ if and only if it is equal to its $n$ conjugates. A number $\alpha$ in $K(\vartheta)$ has degree $n$ with respect to $k$ if and only if it differs from all its conjugates. This last condition is also necessary and sufficient for the number $\alpha$ to generate the field $K(\vartheta)$.}

The first two assertions follow at once from Theorem \Go{\Here-th-t-54}{54} and the definition that follows it. Now if $\alpha$ in $K(\vartheta)$ is to generate the field $K(\vartheta)$, so that $K(\vartheta) = K(\alpha)$, then the degree of $\alpha$ must equal the degree of $K(\vartheta)$, that is, it must be $= n$. So the conjugates of $\alpha$ must all be distinct. But if the $\alpha_i = g(\vartheta_i)$ for $i = 1, 2 \ldots n$ are all distinct, then $\vartheta$ can also be expressed rationally in terms of $\alpha$, as we will see, and hence all the numbers in $K(\vartheta)$ are contained in $K(\alpha)$ as well.

To express $\vartheta$ in terms of $\alpha$, we reason as in the proof of Theorem \Go{\Here-th-t-52}{52} and conclude \Pg{72}that
\[H(x) = \prod\limits_{i=1}^{n}(x - \alpha_i) = \prod\limits_{i=1}^{n}(x - g(\vartheta_i))\]
is a polynomial over $k$. Likewise,
\[\frac{H(x)}{x - \alpha_i} = G(x, \alpha_i)\]
is a polynomial in the two quantities $x, \alpha_i$ with coefficients in $k$, and so
\[\Phi(x) = \sum\limits_{i=1}^{n} \vartheta_i \frac{H(x)}{x - \alpha_i} = \sum\limits_{i=1}^{n} \vartheta_i G(x, g(\vartheta_i)),\]
as a symmetric expression in $\vartheta_1, \ldots \vartheta_n$, is also a polynomial over $k$. For $x = \alpha_i$ it follows that
\[\vartheta_i = \frac{\Phi(\alpha_i)}{G(\alpha_i, \alpha_i)},\]
since by definition the denominator is certainly $\neq 0$.

Up to now we have expressed every number in $K(\vartheta)$ as a linear combination of $1, \vartheta, \vartheta^2, \ldots \vartheta^{n-1}$ with coefficients in $k$. But for very many purposes it is desirable to have more freedom in choosing these basic elements.

\emph{We call $n$ numbers $\omega^{(1)}, \omega^{(2)} \ldots \omega^{(n)}$ a \textbf{fundamental system} of $K(\vartheta)$ if every number $\alpha$ in $K(\vartheta)$ can be expressed in the form}
\[\alpha = \sum\limits_{i=1}^{n} x_i \omega^{(i)}\]
\emph{with coefficients $x_i$ in $k$.}

\AtKey{\Here-th-t-57}\emph{Theorem 57. For the $n$ numbers}
\FA{0-35}\[\omega^{(i)} = \sum\limits_{k=1}^{n} c_{ik} \vartheta^{k-1} \quad (c_{ik} \text{ numbers from } k) \tag{35}\]
\emph{to form a fundamental system of $K(\vartheta)$, the necessary and sufficient condition on the determinant is $\|c_{ik}\| \neq 0$.}

Clearly we need only ask when the numbers $1, \vartheta, \ldots \vartheta^{n-1}$ can be expressed in terms of the $\omega^{(i)}$ in the form
\FA{0-36}\[\vartheta^{p-1} = \sum\limits_{i=1}^{n} a_{pi} \omega^{(i)} \quad (p = 1, \ldots n) \quad (a_{pi} \text{ numbers in } k). \tag{36}\]
If, first, the determinant in \FR{0-35}{(35)} is $\neq 0$, we can solve the $n$ equations for the $n$ unknowns $1, \vartheta, \ldots \vartheta^{n-1}$ and get them as linear combinations of the $\omega^{(i)}$, with \Pg{73}coefficients that come from the $c_{ik}$ by rational operations and hence belong to $k$.

If, second, it is possible to express the $\vartheta^{k-1}$ in terms of the $\omega^{(i)}$ as in \FR{0-36}{(36)}, substitute the expressions \FR{0-35}{(35)} for the $\omega^{(i)}$ to get
\[\vartheta^{p-1} = \sum\limits_{i,k=1}^{n} a_{pi} c_{ik} \vartheta^{k-1}. \qquad (p = 1, \ldots n).\]
But there is no homogeneous linear relation between $1, \vartheta, \ldots \vartheta^{n-1}$ with coefficients in $k$ unless all the coefficients are $0$. So we have
\[\delta_{kp} = \sum\limits_{i=1}^{n} a_{ki} c_{ip} = \left\{ \begin{array}{l} 0, \text{ if } p \neq k, \\ 1, \text{ if } p = k.\end{array}\right.\]

Thus the determinant $\|\delta_{kp}\|$ is $= 1$; on the other hand, it is equal to the product $\|a_{ki}\| \cdot \|c_{ip}\|$. So the determinant of the $c_{ip}$ is $\neq 0$.

\AtKey{\Here-th-t-58}\emph{Theorem 58. The $n$ numbers $\omega^{(1)}, \ldots \omega^{(n)}$ in $K(\vartheta)$ form a fundamental system if and only if there is no linear relation}
\FA{0-37}\[\sum\limits_{i=1}^{n} u_i \omega^{(i)} = 0 \tag{37}\]
\emph{with coefficients $u_i$ in $k$ unless all $u_i = 0$.}

$n$ such numbers $\omega^{(i)}$ are called linearly independent.

For in the notation used above, \FR{0-37}{(37)} would give
\[0 = \sum\limits_{i=1}^{n} u_i \sum\limits_{k=1}^{n} c_{ik} \vartheta^{k-1},\]
and, as before, if the $u_i$ belong to $k$ and not all $u_i = 0$, we would have
\[\sum\limits_{i=1}^{n} u_i c_{ik} = 0, \qquad (k = 1, \ldots n),\]
so
\[\|c_{ik}\| = 0.\]
But if this determinant is $= 0$, so that the system is not a fundamental system, then, as is well known, the $n$ homogeneous equations for the $u_i$,
\[\sum\limits_{i=1}^{n} u_i c_{ik} = 0 \qquad (k = 1, \ldots n),\]
have solutions. And among the nonzero solutions \Pg{74}there are certainly some that come from the coefficients $c_{ik}$ by rational operations and so also belong to $k$. For these we then have
\[\sum\limits_{i=1}^{n} u_i \omega^{(i)} = 0.\]

The number $\alpha$ therefore also determines the coefficients in
\[\alpha = \sum\limits_{i=1}^{n} x_i \omega^{(i)}\]
uniquely if they are to belong to $k$.

Let the determinant formed from the $n$ numbers $\omega^{(i)}$ and their $n$ conjugates be denoted by
\[\|\omega_k^{(i)}\| = \Delta(\omega^{(1)}, \ldots \omega^{(n)}).\]
(Here the index $k$ indicates the row and $i$ the column of the determinant.) From \FR{0-35}{(35)} we get
\[\Delta(\omega^{(1)}, \ldots \omega^{(n)}) = \|c_{ik}\| \cdot \Delta(1, \vartheta, \ldots \vartheta^{n-1}).\]
By Theorem \Go{\Here-th-t-57}{57} this determinant is therefore $\neq 0$ for every fundamental system and only for a fundamental system, since by a familiar formula
\[\Delta(1, \vartheta, \ldots \vartheta^{n-1}) = \begin{vmatrix} 1 & \vartheta_1 & \vartheta_1^2 & \ldots & \vartheta_1^{n-1} \\ 1 & \vartheta_2 & \vartheta_2^2 & \ldots & \vartheta_2^{n-1} \\ \dots & \dots & \dots & \dots & \dots \\ 1 & \vartheta_n & \vartheta_n^2 & \ldots & \vartheta_n^{n-1} \end{vmatrix} = \prod\limits_{1 \leq i < k \leq n} (\vartheta_i - \vartheta_k), \text{ so } \neq 0.\]
This determinant is a polynomial in $\vartheta_1, \ldots \vartheta_n$ with coefficients in $k$ (even in $k(1)$). If any of the $\vartheta_i$ are interchanged, it changes at most by a factor of $\pm 1$. Its square is therefore symmetric in $\vartheta_1, \ldots \vartheta_n$ and hence is a number in the ground field $k$. The same holds for $\Delta^2(\omega_1, \ldots \omega_n)$. Clearly this number also does not depend on how the conjugates are numbered.

As in the second half of the proof of Theorem \Go{\Here-th-t-58}{58}, we see easily that between $(n + 1)$ quantities of the field $K$, say $\beta^{(1)}, \beta^{(2)}, \ldots \beta^{(n+1)}$, there is always a linear relation
\[\sum\limits_{i=1}^{n+1} u_i \beta^{(i)} = 0,\]
where the $u_i$ are numbers in the ground field $k$ that are not all $0$. \emph{The degree $n$ of $K$ can therefore also be defined as the maximum number of linearly independent elements in $K$.}

\Pg{75}Finally, let us consider the field $K(\vartheta)$ not with respect to $k$, but with respect to another field $K(\alpha)$, which is itself an algebraic field of, say, degree $m$ over $k$, generated by the number $\alpha$, which satisfies an $m$\textsuperscript{th}-degree equation irreducible over $k$. Let $\alpha$ also belong to $K(\vartheta)$. The field $K(\vartheta)$ is then an algebraic field over $K(\alpha)$ of degree $q \leq n$, since the generating number $\vartheta$ already satisfies an $n$\textsuperscript{th}-degree equation with coefficients in $k$, and so a fortiori with coefficients in $K(\alpha)$. We call $K(\alpha)$ a \textbf{subfield} of $K(\vartheta)$. If we take $K(\alpha)$ as the ground field, every quantity in $K(\vartheta)$ can be put uniquely in the form
\[\omega = \gamma_0 + \gamma_1 \vartheta + \cdots + \gamma_{q-1} \vartheta^{q-1},\]
where the quantities $\gamma$ are numbers in $K(\alpha)$. And so every number in $K(\alpha)$ can be expressed just as uniquely in the form
\[c_0 + c_1 \alpha + \cdots + c_{m-1} \alpha^{m-1},\]
where the $c$ belong to $k$. Hence every $\omega$ can be expressed uniquely as a linear combination of the $mq$ quantities $\alpha^i \vartheta^k (i = 0, 1 \ldots m - 1, k = 0, 1 \ldots q - 1)$ with coefficients in $k$. These $mq$ numbers therefore also form a fundamental system of $K(\vartheta)$ (with respect to the ground field $k$), so $mq = n$, $q = \frac{n}{m}$. This proves the following theorem:

\AtKey{\Here-th-t-59}\emph{Theorem 59. If $\alpha$ is a number of the $m$\textsuperscript{th} degree over $k$ and $\beta$ is a number of the $q$\textsuperscript{th} degree over $K(\alpha; k)$, then the field $K(\alpha, \beta; k)$ has degree $m \cdot q$ over $k$. Further, if $\vartheta_1, \ldots \vartheta_n$ $(n = mq)$ are the conjugates of a generating number of $K(\alpha, \beta; k)$ with respect to $k$, then these fall into $m$ rows of $q$ each. The $q$ numbers in each row are the conjugates with respect to $K(\alpha_i)$, where $\alpha_1, \ldots \alpha_m$ are the $m$ conjugates of $\alpha$ with respect to $k$.}

A field $K(\beta; k)$ that is identical with all the conjugate fields $K(\beta_i; k)$ $(i = 1, \ldots n)$ is called a \textbf{Galois extension} or a \textbf{\Example{68}\Example{69}normal field with respect to $\mathbf{k}$.} A number field $K(\alpha; k)$ is always contained as a subfield in a Galois extension. For by the proof of Theorem \Go{\Here-th-t-52}{52}, the field that arises by adjunction of all the relative conjugates $\alpha_1, \ldots \alpha_n$ is clearly a Galois extension with respect to $k$.

Later we will deal exclusively with numbers that are algebraic with respect to $k(1)$ and are therefore called algebraic (without further qualification). About the other kinds of numbers we will mention only this:

\Pg{76}Numbers that are not algebraic are called \emph{transcendental}. \emph{Liouville} (1851)\footnote{\emph{Liouville}, Sur des classes très étendues de quantités dont la valeur n'est ni algébrique, ni même réductible à des irrationnelles algébriques. Journal de Mathématiques pures et appliquées. Sér I. T. 16 (1851).} first proved that transcendental numbers exist, giving at the same time a method of constructing as many such numbers as we like. Later \emph{Georg Cantor}\footnote{\emph{Cantor}, Über eine Eigenschaft des Inbegriffes aller reellen algebraischen Zahlen. Crelles Journal f. d. reine u. angew. Mathem. vol. 77 (1874).} (1874) gave a quite different proof, which shows that the set of transcendental numbers even has a greater “cardinality” than the set of algebraic numbers. So far it has rarely been possible to decide whether one particular given number is transcendental or not. General methods for it are not known. For the number $e$, \emph{Hermite}\footnote{\emph{Hermite}, Sur la fonction exponentielle. Comptes rendus T. 77 (1873).} (1873) proved transcendence; for $\pi$, \emph{Lindemann}\footnote{\emph{Lindemann}, Über die Zahl $\pi$. Mathem. Annalen vol. 20 (1882).} (1882) did so. The proofs were later greatly simplified by \emph{Hilbert}, \emph{Hurwitz}, and \emph{Gordan}\footnote{All three papers can be found in Mathem. Ann. vol. 43 (1893)\Sic{20}.}.

\KOpening{C5}{1}{\Pg{77}Chapter V.}{General arithmetic of algebraic number fields.}{Chapter V. General arithmetic of algebraic number fields}

\setcounter{footnote}{0}\PaperStart{22}{§ 21. Definition of algebraic integers. Divisibility. Units}
\SecTitle{§~21.}{Definition of \Example{28}algebraic integers. Divisibility. Units.}

The concepts developed in the preceding chapter for a ground field $k$ are now to be understood with respect to the absolute domain of rationality $k = k(1)$. To lay the foundations for an arithmetic of algebraic numbers, we first need a definition of an algebraic integer. It is reasonable to demand the following of any concept of integer:

1. If $\alpha, \beta$ are algebraic integers, then so are $\alpha + \beta$, $\alpha - \beta$, $\alpha \cdot \beta$.

2. If an algebraic integer is rational, then it is to be an ordinary integer.

3. If $\alpha$ is an algebraic integer, then its conjugates (with respect to $k(1)$) are to be algebraic integers too.

By condition 1, every polynomial expression in algebraic integers with rational integer coefficients would be an algebraic integer. In particular, by condition 3 all the elementary symmetric functions of an algebraic integer and its conjugates would then also be algebraic integers. On the other hand, they are rational, so by condition 2 they would be rational integers. Thus the coefficients of the irreducible equation over $k(1)$ for $\alpha$ with leading coefficient 1 would have to be rational integers if $\alpha$ were an algebraic integer. Accordingly, we define:

\emph{Definition: An algebraic number $\alpha$ of degree $n$ is called an \textbf{algebraic integer} if all the coefficients in the irreducible equation over $k(1)$ for $\alpha$ with leading coefficient 1 are rational integers.}

From now on, by “integer” we always mean “algebraic integer.”

\Pg{78}For these integers, conditions 2 and 3 are clearly satisfied.

\AtKey{\Here-th-t-60}\emph{Theorem 60. If $\alpha$ satisfies any equation at all with rational integer coefficients and leading coefficient 1, then $\alpha$ is an integer.}

Let $\varphi(x) = x^N + a_1 x^{N-1} + \cdots + a_N$ with rational integers $a$, and let $\varphi(\alpha) = 0$. Further, let
\[f(x) = c_0 x^n + c_1 x^{n-1} + \cdots + c_n\]
be the irreducible polynomial over $k(1)$ that has $\alpha$ as a root, and take the $c_i$ to be rational integers, already chosen to be coprime, with $c_0 > 0$. By Theorem \Go{\Here-th-t-49}{49} we have $f(x)/\varphi(x)$. Hence
\[\frac{\varphi(x)}{f(x)} = \frac{b' g(x)}{b}\]
is a polynomial with rational coefficients, in which, by a suitable choice of the positive rational integers $b$ and $b'$, we can take $g(x)$ to be integral with coprime coefficients. But from
\[b \varphi(x) = b' f(x) g(x)\]
it follows that $b = b'$, since $f(x) \cdot g(x)$, as the product of two primitive polynomials, is again primitive by Theorem \Go{\Here-th-t-13a}{13a}, and $\varphi(x)$ is primitive too. Comparing leading coefficients in $\varphi(x) = f(x) \cdot g(x)$, we find that $c_0$ must divide the leading coefficient of $\varphi$, which is 1. Thus $c_0 = 1$, as we had to prove.

To show that an algebraic number is an integer, we will generally use this theorem, which, unlike the definition, does not require us to show that a polynomial is irreducible.

\AtKey{\Here-th-t-61}\emph{Theorem 61. The sum, difference, and product of two integers are again integers; hence every polynomial in integers with integer coefficients is again an integer.}

For if $\alpha_1, \ldots \alpha_n$ are the conjugates of an integer $\alpha$, and likewise $\beta_1, \ldots \beta_m$ are the conjugates of an integer $\beta$, then
\[F(x) = \prod\limits_{i=1}^{n} \prod\limits_{k=1}^{m} (x - (\alpha_i + \beta_k))\]
is a polynomial in $x$ whose coefficients are symmetric in $\alpha_1, \ldots \alpha_n$ and symmetric in $\beta_1, \ldots \beta_m$. But by hypothesis the elementary symmetric functions of the $\alpha$ and of the $\beta$ are rational integers. So by the fundamental theorem on symmetric functions, $F(x)$ is an integral polynomial over $k(1)$, \Pg{79}and hence its roots $\alpha + \beta$ are integers. The assertions about $\alpha - \beta$, $\alpha \cdot \beta$ are proved in the same way.

By much the same reasoning as above and in Theorem \Go{\Here-th-t-51}{51}, we get:

\AtKey{\Here-th-t-62}\emph{Theorem 62. If $\omega$ is a root of an equation}
\[x^m + \alpha x^{m-1} + \beta x^{m-2} + \cdots + \lambda = 0,\]
\emph{where $\alpha, \beta \ldots \lambda$ are integers, then $\omega$ is also an integer.}

Thus, for example, the $m$\textsuperscript{th} root of an integer is again an integer.

\AtKey{\Here-th-t-63}\emph{Theorem 63. Every algebraic number $\alpha$ can be made into an integer by multiplying it by a suitable rational integer $(\neq 0)$.}

For if
\[c_0 x^n + c_1 x^{n-1} + \cdots + c_{n-1} x + c_n = 0\]
is an equation for $\alpha$ with rational integer coefficients and $c_0 \neq 0$, then multiplying by $c_0^{n-1}$ gives an integral equation for $y = c_0 x$ with leading coefficient 1 and root $c_0 \alpha$.

The concept of an integer gives us at once the definition of divisibility:

An integer $\alpha$ is called \textbf{divisible} by the integer $\beta (\neq 0)$ if $\frac{\alpha}{\beta}$ is an integer; in symbols, $\beta/\alpha$.

If $\beta/\alpha$ and $\beta/\gamma$, then $\beta/\lambda\alpha + \mu\gamma$ for arbitrary integers $\lambda, \mu$. For
\[\frac{\lambda\alpha + \mu\gamma}{\beta} = \lambda \frac{\alpha}{\beta} + \mu \frac{\gamma}{\beta}\]
is an integer by Theorem \Go{\Here-th-t-61}{61}.

\emph{An integer $\varepsilon$ is called a \textbf{unit} if $\frac{1}{\varepsilon}$ is also an integer.}

If $\varepsilon$ divides 1, then $\varepsilon$ also divides $1 \cdot \alpha = \alpha$, that is, it divides every integer $\alpha$. The conjugates of every unit (with respect to $k(1)$) are again units, and every divisor of a unit and every product of units is also a unit.

If two integers $\alpha, \beta$ differ only by a factor that is a unit, then $\alpha$ and $\beta$ are called \textbf{associated.}

\emph{For the integer $\varepsilon$ to be a unit, it is necessary and sufficient that the product of all the conjugates of $\varepsilon$ be $\pm 1$.}

For this product $\varepsilon_1 \cdot \varepsilon_2 \ldots \varepsilon_n$, being an elementary symmetric function, is a rational integer $a$, and, being a product of units, is also a unit; that is, $a/1$, so $a = \pm 1$. But \Pg{80}if $\varepsilon_1 \cdot \varepsilon_2 \ldots \varepsilon_n = \pm 1$, then $\frac{1}{\varepsilon_1} = \pm \varepsilon_2 \ldots \varepsilon_n$ is an integer, so $\varepsilon_1$ is a unit.

All roots of unity are clearly units, and they have absolute value 1. But there are infinitely many other units, for example $2 \pm \sqrt{3}$, for
\[\frac{1}{2 + \sqrt{3}} = 2 - \sqrt{3}, \quad \frac{1}{2 - \sqrt{3}} = 2 + \sqrt{3}\]
are clearly integers. The number $\varepsilon = 2 - \sqrt{3}$ is $< 1$ and $> 0$, so there are arbitrarily small numbers among the powers $\varepsilon, \varepsilon^2, \varepsilon^3, \ldots$. Thus the multiples of these numbers $N\varepsilon^k \left(\begin{array}{c} N = \pm 1, \pm 2, \ldots \\ k = 1, 2 \ldots \end{array}\right)$ are clearly everywhere dense in the set of real numbers, and they are all, moreover, integers in the field $K(\sqrt{3})$. The fact that, when the real algebraic integers are ordered by size, there is \emph{no next integer} for a given one means that many methods of proof we have learned in rational number theory cannot be carried over to the algebraic numbers.

Every integer $\alpha (\neq 0)$ has infinitely many “trivial” divisors, namely $\varepsilon$, $\varepsilon\alpha$, where $\varepsilon$ runs through all the units. But even if we set these trivial decompositions aside, $\alpha$ can still be decomposed into integer factors, for example
\[\alpha = \sqrt{\alpha} \cdot \sqrt{\alpha},\]
neither of which is a unit if $\alpha$ is not a unit. Thus in the domain of all algebraic integers there are no irreducible numbers, and certainly no analogue of the rational primes.

To get irreducible numbers, we must first restrict the domain of numbers we allow so that we work only with the numbers of a particular number field of the $n$\textsuperscript{th} degree.

\setcounter{footnote}{0}\PaperStart{23}{§ 22. The integers of a field as an Abelian group. Basis and discriminant of the field}
\SecTitle{§~22.}{The integers of a field as an Abelian group. Basis and discriminant of the field.}

We start our further investigation from a particular algebraic number field $K(\vartheta)$, generated by the algebraic number $\vartheta$ of the $n$\textsuperscript{th} degree. We put no restriction on $K$ by also assuming that $\vartheta$ is an integer, since we can always turn $\vartheta$ into an integer by multiplying it \Pg{81}by a rational integer. We fix a numbering of the conjugates of $\vartheta$. By \Go{\Here-20}{§ 19}, this also fixes a numbering of the conjugates of every number in $K$. \emph{From now on, conjugates will be denoted by superscripts.}

Further, for every number $\alpha$ of the field $K$ we set
\[\begin{aligned}{}&\textbf{Norm}\text{ of }\alpha = N(\alpha) = \alpha^{(1)} \cdot \alpha^{(2)} \cdot \ldots \cdot \alpha^{(n)}, \text{ so } N(\alpha \cdot \beta) = N(\alpha) \cdot N(\beta). \\ &\textbf{Trace}\text{ of }\alpha = S(\alpha) = \alpha^{(1)} + \alpha^{(2)} + \cdots + \alpha^{(n)}, \text{ so } S(\alpha + \beta) = S(\alpha) + S(\beta).\end{aligned}\]
These are rational numbers, and rational integers if $\alpha$ is an integer. We have $N(\alpha) = 0$ only for $\alpha = 0$.

\AtKey{\Here-th-t-64}\emph{Theorem 64. Under composition by addition, the integers of $K$ form a (pure) infinite Abelian group. This group has $n$ basis elements. Thus there are $n$ integers $\omega_1, \ldots \omega_n$ in $K$ such that every integer in $K$ is obtained exactly once as, in}
\[\alpha = x_1 \omega_1 + x_2 \omega_2 + \cdots + x_n \omega_n,\]
\emph{the $x_i$ run through all rational integers. The numbers $\omega$ are called a \textbf{\Example{5}basis of the field.}}

The first part follows immediately from Theorem \Go{\Here-th-t-61}{61}. To prove the second part, we first examine how the integers $\varrho$ of the field are expressed in the form
\[\varrho = c_0 + c_1 \vartheta + \cdots + c_{n-1} \vartheta^{n-1}\]
with rational $c$. These $c$ are determined uniquely by the $n$ conjugate equations
\[\varrho^{(i)} = c_0 + c_1 \vartheta^{(i)} + \cdots c_{n-1} \vartheta^{(i)\,n-1} \qquad (i = 1, 2, \ldots n),\]
since the determinant $\Delta(1, \vartheta, \vartheta^2, \ldots \vartheta^{n-1}) \neq 0$. Solving the equations gives $\Delta \cdot c_k$ as a determinant whose only entries are the $\varrho^{(i)}$ and powers of the $\vartheta^{(i)}$. In any case, this determinant is an algebraic integer $\Alpha_k$, since $\varrho$ and $\vartheta$ are. But from
\[c_k = \frac{\Alpha_k}{\Delta} = \frac{\Alpha_k \Delta}{\Delta^2}\]
we see that $\Alpha_k \Delta = \Delta^2 c_k$ is a rational integer. It is an integer because $\Alpha_k$ and $\Delta$ are, and it is rational because $\Delta^2$ and $c_k$ are. Hence $c_k$ is a rational number,
\[c_k = \frac{x_k}{D},\]
\Pg{82}where $x_k$ is a rational integer and the denominator $D = |\Delta^2|$ does not depend on $\varrho$. Thus the system of all numbers
\[\alpha = x_0 \cdot \frac{1}{D} + x_1 \frac{\vartheta}{D} + x_2 \frac{\vartheta^2}{D} + \cdots + x_{n-1} \frac{\vartheta^{n-1}}{D},\]
as the $x_i$ run through all rational integers, contains every integer of the field, and perhaps some numbers that are not integers. In any event, this system is itself a (pure) infinite Abelian group (under composition by addition) with a basis of $n$ elements, namely $\frac{1}{D}, \frac{\vartheta}{D}, \ldots \frac{\vartheta^{n-1}}{D}$. By Theorem \Go{\Here-th-t-34}{34}, the subgroup of integers of the field contained in it therefore also has a basis. This subgroup is of finite index by Theorem \Go{\Here-th-t-40}{40}, for $D \cdot \alpha$ (that is, in the language of group theory, the $D$\textsuperscript{th} power of each element) is clearly an integer and belongs to the subgroup. Hence by Theorem \Go{\Here-th-t-35}{35} the basis of the integers of the field likewise consists of $n$ elements, say $\omega_1, \ldots \omega_n$. By Theorem \Go{\Here-th-t-38}{38}, two different systems of basis elements, say $\alpha_i$ and $\omega_i$, are related by a relation
\[\alpha_i = \sum\limits_{k=1}^{n} c_{ik} \omega_k \qquad (i = 1, 2 \ldots n)\]
with rational integers $c_{ik}$ whose determinant is $\pm 1$. Hence $\Delta^2(\omega_1, \ldots \omega_n)$ is independent of the choice of basis and is completely determined by the field itself. Since the $\omega_i$ can in any case be used to express $1, \vartheta, \ldots \vartheta^{n-1}$ as linear combinations, they form a fundamental system, so $\Delta^2 \neq 0$.

\emph{Definition. The number $\Delta^2(\omega_1, \ldots \omega_n)$, which is independent of the choice of basis $\omega_1, \ldots \omega_n$, is called the \textbf{discriminant of the field} and is denoted by $d$. It is a nonzero rational integer.}

We also see without difficulty that $|\Delta^2(\alpha_1, \ldots \alpha_n)|$ for a fundamental system of integers $\alpha_i$ is always $\geq |d|$, and that we have $= |d|$ if and only if the fundamental system forms a basis of the field. This is why a basis of the field is also called a \emph{\Example{64}minimal basis}.

It is natural to introduce the concept of a module at this point. \emph{By a \textbf{module} (of integers) in the field $K$ we mean a system of integers in $K$ that, whenever it contains $\alpha$ and $\beta$, also contains $\alpha + \beta$ and $\alpha - \beta$, and that contains a number different from $0$.}

Thus under composition by addition the numbers of a module form a (pure) infinite Abelian group, which is a subgroup \Pg{83}of the group of all integers of the field. By Theorem \Go{\Here-th-t-34}{34} it therefore also has a basis of $k$ elements, where $0 < k \leq n$. We call such modules $k$-membered modules. We will deal only with $n$-membered modules. Clearly these are characterized by containing $n$ linearly independent numbers.

\setcounter{footnote}{0}\PaperStart{24}{§ 23. Decomposition of integers into factors in K(√-5). Greatest common divisors that do not belong to the field}
\SecTitle{§~23.}{Decomposition of integers into factors in $K(\sqrt{-5})$. Greatest common divisors that do not belong to the field.}

We now turn our attention to the multiplicative decomposition of the integers of a field. An integer $\alpha$ is called \emph{irreducible in $K$} if it cannot be expressed as the product of two integers in $K$, neither of which is a unit. The property of being irreducible, then, is not one a number has in itself, but one it has only with respect to a particular field. Every rational prime is irreducible in $k(1)$, but, for example, $3$ can be decomposed as $\sqrt{3} \cdot \sqrt{3}$ in the field $K(\sqrt{3})$.

Are there irreducible numbers also in algebraic fields of degree greater than 1, and can every integer of such a field be expressed as a product of them in (essentially) just one way?

We will see from a few numerical examples that decomposition is \emph{not} always unique, and we will try to find out why.

For this purpose we consider the number field $K(\sqrt{-5})$. The generating number $\vartheta = \sqrt{-5}$ is a root of $x^2 + 5 = 0$ and, since it is not real, certainly satisfies no equation of lower degree over $k(1)$. So it is of degree 2. Thus all numbers in $K(\sqrt{-5})$ have the form
\[\alpha = r_1 + r_2 \sqrt{-5},\]
with rational $r_1, r_2$. The conjugate of $\alpha$ will be denoted by $\alpha'$. We have
\[\alpha' = r_1 - r_2 \sqrt{-5}, \quad \text{so} \quad (\alpha')' = \alpha.\]
The integers in $K(\sqrt{-5})$ are the numbers $m + n\sqrt{-5}$ with rational integers $m, n$. For $\alpha$ to be an integer, it is, after all, necessary and sufficient that $\alpha + \alpha'$ and $\alpha \cdot \alpha'$ be (rational) integers; that is,
\[2r_1 \quad \text{and} \quad r_1^2 + 5r_2^2\]
must be integers.

\Pg{84}It follows that $r_1$ and $r_2$ can have denominator at most $2$. We set $r_1 = \frac{g_1}{2}$, $r_2 = \frac{g_2}{2}$. The requirement, then, is
\[\frac{g_1^2 + 5g_2^2}{4} \quad \text{an integer, that is} \quad g_1^2 + 5g_2^2 \equiv 0 \pmod{4}.\]
All squares are $\equiv 0$ or $1 \pmod{4}$, so $g_1$ and $g_2$ must be even, and hence $r_1, r_2$ must themselves be integers.

In the field $K(\sqrt{-5})$ there are no units other than $\pm 1$. This is because a unit $\varepsilon = m + n\sqrt{-5}$ must satisfy
\[\pm 1 = N(\varepsilon) = \varepsilon \cdot \varepsilon' = m^2 + 5n^2.\]
If $n \neq 0$, then the quantity satisfies $m^2 + 5n^2 \geq 5$, so we must have $n = 0$, $m = \pm 1$.

The following integers are irreducible in $K(\sqrt{-5})$:
\[\begin{aligned} \alpha &= 1 + 2\sqrt{-5}, \\ \alpha' &= 1 - 2\sqrt{-5}, \\ \beta &= 3, \\ \varrho &= 7.\end{aligned}\]
If $\beta = 3$ could be decomposed as $\gamma \cdot \delta$ and $\gamma, \delta$ were not units, we would have
\[9 = N(3) = N(\gamma) \cdot N(\delta).\]
But the only decomposition of $9$ into positive rational integer factors, none of them $= 1$, is $3 \cdot 3$. Thus we would have
\[N(\gamma) = N(\delta) = 3,\]
and hence for $\gamma = x + y\sqrt{-5}$ with rational integers $x, y$ we would have
\[x^2 + 5y^2 = 3, \quad x^2 \leq 3, \quad 5y^2 \leq 3,\]
which is clearly impossible. So $\beta = 3$ is irreducible, and in the same way we see that $\varrho = 7$ is irreducible. Finally, if $\alpha$ could be decomposed as $\gamma \cdot \delta$ with $N(\gamma) \neq 1$ and $N(\delta) \neq 1$, then we would have
\[N(\gamma) \cdot N(\delta) = N(\alpha) = 21,\]
so either $N(\gamma) = 3$, $N(\delta) = 7$, or the other way around. But we have just shown that there can be no integer $\gamma$ with $N(\gamma) = 3$. Thus $\alpha$, and hence its conjugate $\alpha'$ as well, is irreducible.

\emph{We have thus expressed the number $21$ in two essentially different ways as a product of irreducible numbers in $K(\sqrt{-5})$:}
\[21 = \alpha \cdot \alpha' = 3 \cdot 7.\]
\Pg{85}To understand how the irreducible number 3 can divide the product $\alpha \cdot \alpha'$ without dividing either factor $\alpha$ or $\alpha'$, notice that the two numbers $\alpha$ and 3, which are irreducible in $K(\sqrt{-5})$, have no factor in $K(\sqrt{-5})$ in common (apart from $\pm 1$), but do have a common divisor (not a unit) that belongs to another field. For the squares
\[\begin{aligned} \alpha^2 &= -19 + 4\sqrt{-5} \\ \beta^2 &= 9\end{aligned}\]
are divisible by the integer
\[\lambda = 2 + \sqrt{-5},\]
which is not a unit:
\[\begin{aligned} \alpha^2 &= (2 + \sqrt{-5})(-2 + 3\sqrt{-5}) \\ \beta^2 &= (2 + \sqrt{-5})(2 - \sqrt{-5}).\end{aligned}\]
Thus $\frac{\alpha^2}{\lambda}$, $\frac{\beta^2}{\lambda}$ are integers, and hence by Theorem \Go{\Here-th-t-62}{62} so are the square roots
\[\frac{\alpha}{\sqrt{\lambda}}, \frac{\beta}{\sqrt{\lambda}}.\]
Likewise,
\[\begin{aligned} \alpha'^2 &= (-2 + \sqrt{-5})(2 + 3\sqrt{-5}) \\ \varrho^2 &= 7^2 = (2 + 3\sqrt{-5})(2 - 3\sqrt{-5})\end{aligned}\]
are divisible by
\[\varkappa = 2 + 3\sqrt{-5},\]
so
\[\frac{\alpha'}{\sqrt{\varkappa}}, \frac{\varrho}{\sqrt{\varkappa}}\]
are integers. Further, the number $\sqrt{\lambda}$ (which does not belong to the field $K(\sqrt{-5})$) has exactly the properties of a greatest common divisor of $\alpha$ and $\beta$: every integer $\omega$—whether in $K(\sqrt{-5})$ or not—that divides $\alpha$ and $\beta$ also divides $\sqrt{\lambda}$, and every integer that divides $\sqrt{\lambda}$ is also a divisor of $\alpha$ and $\beta$. The latter is clear, an immediate consequence of the definition of divisibility. To prove the first assertion, we use the fact that the number $\sqrt{\lambda}$ can be expressed in the form
\FA{0-38}\[\Alpha \cdot \alpha + \Beta \cdot \beta = \sqrt{\lambda} \tag{38}\]
with integers $\Alpha$, $\Beta$ (not, of course, in $K(\sqrt{-5})$), \Pg{86}for example
\[\Alpha = -\frac{2\alpha}{\sqrt{\lambda}}, \quad \Beta = -\frac{(4 - \sqrt{-5})\beta}{\sqrt{\lambda}}.\]
Thus if $\omega/\alpha$ and $\omega/\beta$, then indeed \FR{0-38}{(38)} gives $\omega/\sqrt{\lambda}$.

The two decompositions
\[\alpha \cdot \alpha' = \beta \cdot \varrho\]
into irreducible factors in $K(\sqrt{-5})$ come about because
\[\begin{aligned} \alpha &= \sqrt{\lambda} \cdot \sqrt{-\varkappa'}, & \beta &= \sqrt{\lambda} \cdot \sqrt{\lambda'}, \\ \alpha' &= \sqrt{\lambda'} \cdot \sqrt{-\varkappa}, & \varrho &= \sqrt{\varkappa} \cdot \sqrt{\varkappa'},\end{aligned}\]
and because in the product
\[21 = \sqrt{\lambda} \cdot \sqrt{\lambda'} \cdot \sqrt{-\varkappa} \cdot \sqrt{-\varkappa'}\]
the four factors outside the field can be grouped in several ways to give numbers in $K$, although no two of the factors have a common divisor.

We state the two most important results as follows:

I. Two numbers that are irreducible in $K(\sqrt{-5})$ and do not differ merely by unit factors can have a common divisor, which in that case does not belong to the field.

II. The set of all integers in $K(\sqrt{-5})$ divisible by an irreducible number $\alpha$ in $K$ need not coincide with the set of all integers in $K(\sqrt{-5})$ divisible by a divisor of $\alpha$ (outside $K$) that is not a unit.

For example, $\alpha$ is irreducible, $\sqrt{\lambda}$ is a divisor of $\alpha$, and the number $\beta = 3$ is divisible by $\sqrt{\lambda}$ but not by $\alpha$, although it belongs to the field $K(\sqrt{-5})$.

Neither can happen in the field $k(1)$. For here two irreducible numbers that do not differ merely by a unit factor are always two essentially different, hence coprime, primes, say $p$, $q$, from which we can always form 1:
\[1 = px + qy,\]
with rational integers $x$, $y$. It follows that all common divisors of $p$ and $q$ must divide 1 and hence are units.

Further, if $p$ is again a prime and $\varphi$ is any integer (possibly not rational) that divides $p$ but is not a unit, then the set of all rational integers divisible by $\varphi$ is a module, and hence \Pg{87}by Theorem \Go{\Here-th-t-2}{2} it is exactly the set of all multiples of a rational integer $n$. The number $p$ must divide $n$, since otherwise we could form 1 from $n$ and $p$, and then $\varphi$ would divide 1. So $n = \pm p$, that is, \emph{every rational number divisible by $\varphi$ is divisible by $p$, provided $\varphi$ is not a unit and is a divisor of $p$, with $p$ a prime.}

We have thus come to see that in algebraic fields of higher degree the irreducible numbers are not the ultimate building blocks from which all the numbers of the field can be put together: they do not have the property of primes we have just stated.

The task now is to extend the domain of numbers so as to take into account numbers that, like $\sqrt{\lambda}$, $\sqrt{\varkappa}$ above, occur as g.c.d.s of numbers of the field without themselves belonging to the field. We do not, in fact, need to take account of the particular individuals $\sqrt{\lambda}$, $\sqrt{\varkappa}$ themselves. For in our investigation within $K$, we need not distinguish two algebraic numbers with the property that every number in $K$ divisible by one is always divisible by the other as well.

Thus we will simply try to characterize a number $\Alpha$ outside the field $K$ by giving the set of all numbers of the field divisible by $\Alpha$.

Such a system of integers has the following property: if $\alpha$, $\beta$ belong to it, then $\lambda\alpha + \mu\beta$ also belongs to it whenever $\lambda$, $\mu$ are arbitrary integers of the field. Now a result that comes much later in our account of the theory is that the converse holds too. If a set of integers in $K$ has that property, then there is an algebraic integer $\Alpha$—perhaps not in the field $K$—such that the set consists of all the numbers of the field divisible by $\Alpha$. Such a set can therefore be viewed as the image of an integer and is called, after Dedekind, an \emph{ideal}. \emph{Kummer}, who had earlier been the first to investigate these matters in the case of \Example{62}\Example{63}cyclotomic fields and is to be regarded as the founder of ideal theory, called numbers $\Alpha$ that occur as g.c.d.s of numbers of the field without belonging to the field \emph{\Example{50}ideal numbers of the field.}

In the theory of ideals set out below, we must always keep in mind, as will be clear from this preview of the results, that ideals serve only to characterize a certain number outside the field \Pg{88}by operations within the field. In the domain extended by ideals, we will then find again the concept of a prime number and the fact of unique decomposition into prime elements, just as in rational number theory.

\setcounter{footnote}{0}\PaperStart{25}{§ 24. Definition and basic properties of ideals}
\SecTitle{§~24.}{Definition and basic properties of ideals.}

\emph{Definition: A system $S$ of integers of the field $K$ is called an \textbf{ideal in $\mathbf{K}$} (or simply an ideal) if, whenever it contains $\alpha$ and $\beta$, every combination $\lambda\alpha + \mu\beta$ with arbitrary integer coefficients $\lambda$, $\mu$ in $K$ also belongs to $S$.}\footnote{From \Go{\Here-32}{§ 31} on we use a somewhat more general definition of an ideal that also takes nonintegral numbers into account.}

So the property of being an ideal does not belong to a system $S$ absolutely, but only with respect to a particular field $K$. From now on ideals will be denoted by Fraktur letters $\mathfrak{a}, \mathfrak{b}, \mathfrak{c} \ldots$. Let the ideal consisting of the single number 0 be denoted by $(0)$; it is exceptional in several respects. Two ideals $\mathfrak{a}$, $\mathfrak{b}$ are called equal ($\mathfrak{a} = \mathfrak{b}$) if they contain exactly the same numbers. Examples of ideals are:

I. The set of numbers $S$ represented by a particular linear form $\xi_1\alpha_1 + \cdots + \xi_r\alpha_r$ with integers $\alpha_1, \ldots \alpha_r$ in $K$, as $\xi_1, \ldots \xi_r$ run through all the integers in $K$. We call this set of numbers the \emph{range of values} of the form. \emph{We denote this ideal by} $(\alpha_1, \ldots \alpha_r)$.

II. The set of integers in $K$ that are divisible by a particular integer $\Alpha$, whether or not $\Alpha$ belongs to the field.

As we have already said, one of the final results of our theory will be that every ideal falls under both I and II (\Go{\Here-34}{§ 33}). For now we show:

\AtKey{\Here-th-t-65}\emph{Theorem 65. Every ideal $\mathfrak{a}$ can be written in the form $(\alpha_1, \ldots \alpha_r)$ for a suitable choice of integers $\alpha$ in $K$. Moreover, we can even take $r \leq n$.}

Under composition by addition, the numbers of an ideal $\mathfrak{a}$ other than $(0)$ (the case $\mathfrak{a} = (0)$ is trivial) clearly form an infinite Abelian group again, a subgroup of the group of all integers in $K$. Thus, by Theorem \Go{\Here-th-t-34}{34}, the ideal $\mathfrak{a}$ has a basis with $\leq n$ elements. On the other hand, by Theorem \Go{\Here-th-t-37}{37} the number of basis elements equals the number of independent numbers in $\mathfrak{a}$ and hence is $= n$, \Pg{89}since, after all, if $\alpha \neq 0$ belongs to $\mathfrak{a}$, then the $n$ independent numbers $\alpha, \vartheta\alpha, \vartheta^2\alpha, \ldots \vartheta^{n-1}\alpha$ must also belong to $\mathfrak{a}$. Thus in each ideal $\mathfrak{a} \neq (0)$ there are exactly $n$ numbers $\alpha_1, \ldots \alpha_n$ such that
\[\alpha = x_1\alpha_1 + \cdots + x_n\alpha_n\]
represents every number of the ideal exactly once as $x_1, \ldots x_n$ run through all rational integers. Such a system $\alpha_1, \ldots \alpha_n$ is called a \textbf{basis of the ideal.} By the definition, the numbers in $\mathfrak{a}$ then also form the range of values of the form
\[\xi_1\alpha_1 + \cdots + \xi_n\alpha_n, \quad \text{so} \quad \mathfrak{a} = (\alpha_1, \ldots \alpha_n).\]
We have $(\alpha_1, \ldots \alpha_r) = (\beta_1, \ldots \beta_s)$ if and only if each $\alpha$ can be expressed linearly in terms of the $\beta$ and each $\beta$ linearly in terms of the $\alpha$, with integer coefficients in $K$. In particular, then,
\FA{0-39}\[\mathfrak{a} = (\alpha_1, \ldots \alpha_r) = (\alpha_1, \ldots \alpha_r, \omega) = (\alpha_1 - \lambda\omega, \alpha_2, \ldots \alpha_r, \omega), \tag{39}\]
if $\omega$ is an arbitrary number in $\mathfrak{a}$ and $\lambda$ is an integer in $K$.

\emph{An ideal $\mathfrak{a}$ is called a \textbf{principal ideal} if there is an integer $\alpha$ such that $\mathfrak{a} = (\alpha)$. We have $(\alpha) = (\beta)$ if and only if $\alpha$ and $\beta$ are associated, that is, differ only by a unit factor.}

In the field $k(1)$ every ideal, being a module if it is $\neq (0)$, is a principal ideal by Theorem \Go{\Here-th-t-2}{2}. In the field $K(\sqrt{-5})$, on the other hand, the \Go{\Here-24}{preceding section} shows that the ideal $(1 + 2\sqrt{-5}, 3)$ is not a principal ideal. It consists of all numbers in $K$ divisible by $\sqrt{\lambda}$.

If
\[(\alpha_1, \ldots \alpha_r) = (\Alpha_1, \ldots \Alpha_s) \quad \text{and} \quad (\beta_1, \ldots \beta_p) = (\Beta_1, \ldots \Beta_q),\]
then
\[(\alpha_1\beta_1, \ldots \alpha_i\beta_k, \ldots \alpha_r\beta_p) = (\Alpha_1\Beta_1, \ldots \Alpha_l\Beta_m, \ldots \Alpha_s\Beta_q).\]

For
\[\begin{gathered} \alpha_i = \sum\limits_{l} \lambda_{il}\Alpha_l, \quad \beta_k = \sum\limits_{m} \mu_{km}\Beta_m, \\ \alpha_i\beta_k = \sum\limits_{l, m} \lambda_{il}\mu_{km}\Alpha_l\Beta_m,\end{gathered}\]
with integers $\lambda$, $\mu$, and conversely each $\Alpha_l\Beta_m$ is a combination of the $\alpha_i\beta_k$.

\emph{By the \textbf{product $\mathfrak{ab}$} of two ideals $\mathfrak{a} = (\alpha_1, \ldots \alpha_r)$ and $\mathfrak{b} = (\beta_1, \ldots \beta_p)$ we mean the ideal thus uniquely defined by $\mathfrak{a}$, $\mathfrak{b}$:}
\[\mathfrak{ab} = (\alpha_1\beta_1, \ldots \alpha_i\beta_k, \ldots \alpha_r\beta_p).\]
\Pg{90}It follows immediately from this definition that multiplication of ideals is commutative and associative:
\[\mathfrak{ab} = \mathfrak{ba}, \quad \mathfrak{a}(\mathfrak{bc}) = (\mathfrak{ab})\mathfrak{c}.\]

We set $\mathfrak{a} = \mathfrak{a}^1$ and, for every positive rational integer $m$, $\mathfrak{a}^{m+1} = \mathfrak{a}^m \cdot \mathfrak{a}$, so that, as with ordinary powers, $\mathfrak{a}^{p+q} = \mathfrak{a}^p \cdot \mathfrak{a}^q$.

We call an ideal $\mathfrak{a}$ \textbf{divisible} by an ideal $\mathfrak{c}$, or call $\mathfrak{c}$ a divisor of $\mathfrak{a}$, if $\mathfrak{c} \neq (0)$ and there is an ideal $\mathfrak{b}$ such that $\mathfrak{a} = \mathfrak{bc}$. In symbols, $\mathfrak{c}/\mathfrak{a}$.

The connection between divisibility of numbers and divisibility of ideals is given by the following fact: \emph{The principal ideal $(\alpha)$ is divisible by the principal ideal $(\gamma) \neq (0)$ if and only if the number $\alpha$ is divisible by the number $\gamma$.}

For from $(\alpha) = (\gamma)(\beta_1, \ldots \beta_r) = (\gamma\beta_1, \ldots \gamma\beta_r)$ we get $\alpha = \sum\limits_{i} \lambda_i\gamma\beta_i = \gamma\sum\limits_{i} \lambda_i\beta_i$ with integers $\lambda_i$, so $\gamma/\alpha$. Conversely, if $\gamma/\alpha$, so that with an integer $\beta$ we have $\alpha = \gamma\beta$, then also $(\alpha) = (\gamma) \cdot (\beta)$, and $(\gamma)/(\alpha)$.

The unit ideal $(1)$ consists of all the integers of the field. If an ideal contains the number $1$, then it contains all the integers and so is $= (1)$. For every ideal $\mathfrak{a} \neq (0)$ we have
\[\mathfrak{a} = \mathfrak{a} \cdot (1), \; \mathfrak{a}/\mathfrak{a}, \; (1)/\mathfrak{a}, \; \mathfrak{a}/(0).\]
Every ideal $\mathfrak{a}$ has the “trivial” divisors $\mathfrak{a}$ and $(1)$.

\emph{Definition: An ideal $\mathfrak{p}$ is called a \textbf{\Example{77}prime ideal} if it is different from $(1)$ and has no divisors other than $\mathfrak{p}$ and $(1)$.}

For now we leave open whether there are any prime ideals.

Now, for laying the foundations of ideal theory and for calculating with ideals, it is of fundamental importance that divisibility of ideals can be reduced to divisibility of numbers, not just the other way around. This is possible by the following theorem:

\AtKey{\Here-th-t-66}\emph{Theorem 66. For every ideal $\mathfrak{a}$ there is an ideal $\mathfrak{b}$ different from $(0)$ such that $\mathfrak{ab}$ is a principal ideal.}

The different ways of laying the foundations of ideal theory differ in how they prove this theorem. Here we will use a method of Hurwitz's that Steinitz has recently greatly simplified. It rests on a generalization of Gauss's theorem to polynomials with algebraic integers as coefficients:

\AtKey{\Here-th-t-67}\emph{Theorem 67. Let}
\[A(x) = \alpha_p x^p + \alpha_{p-1} x^{p-1} + \cdots + \alpha_0, \; B(x) = \beta_r x^r + \beta_{r-1} x^{r-1} + \cdots + \beta_0\]
\Pg{91}\emph{be polynomials with integer coefficients, $\alpha_p$, $\beta_r \neq 0$. If an integer $\delta$ then divides all the coefficients $\gamma$ of}
\[C(x) = A(x) \cdot B(x) = \gamma_s x^s + \gamma_{s-1} x^{s-1} + \cdots + \gamma_0,\]
\emph{it also divides all the products $\alpha_i\beta_k$.}

To prove this assertion, we need the following two lemmas:

\emph{Lemma} a). If
\[f(x) = \delta_m x^m + \delta_{m-1} x^{m-1} + \cdots + \delta_1 x + \delta_0 \qquad (\delta_m \neq 0)\]
is a polynomial with integer coefficients and $\varrho$ is a root, then $\frac{f(x)}{x - \varrho}$ also has integer coefficients.

First, $\delta_m\varrho$ is certainly an integer, as we see at once from Theorem \Go{\Here-th-t-62}{62} by reasoning much as in the proof of Theorem \Go{\Here-th-t-63}{63}.

The lemma also holds for $m = 1$, where $\varrho = -\frac{\delta_0}{\delta_1}$, $\frac{f(x)}{x - \varrho} = \delta_1$.

Assume it has already been proved for all polynomials of degree $\leq m - 1$. Since
\[\varphi(x) = f(x) - \delta_m x^{m-1}(x - \varrho)\]
is clearly an integral polynomial of degree $\leq m - 1$ with root $\varrho$, it follows that
\[\frac{\varphi(x)}{x - \varrho} = \frac{f(x)}{x - \varrho} - \delta_m x^{m-1}\]
is integral, and hence so is $\frac{f(x)}{x - \varrho}$. This proves Lemma a) by complete induction.

\emph{Lemma} b). If, in the notation above,
\[f(x) = \delta_m(x - \varrho_1)(x - \varrho_2) \cdots (x - \varrho_m),\]
then $\delta_m\varrho_1 \cdot \varrho_2 \ldots \varrho_k$ is also an integer for every $k$ with $1 \leq k \leq m$.

For by applying Lemma a) several times we find that
\[\frac{f(x)}{(x - \varrho_{k+1})(x - \varrho_{k+2}) \ldots (x - \varrho_m)} = \delta_m(x - \varrho_1) \ldots (x - \varrho_k)\]
is an integral polynomial whose constant term is $\pm \delta_m\varrho_1 \ldots \varrho_k$.

We now come to the proof of Theorem \Go{\Here-th-t-67}{67}. Let the decomposition into linear factors be given by
\[\begin{aligned} A(x) &= \alpha_p(x - \varrho_1)(x - \varrho_2) \ldots (x - \varrho_p), \\ B(x) &= \beta_r(x - \sigma_1)(x - \sigma_2) \ldots (x - \sigma_r).\end{aligned}\]
\Pg{92}By hypothesis
\[\frac{C(x)}{\delta} = \frac{\alpha_p\beta_r}{\delta}(x - \varrho_1) \ldots (x - \sigma_r)\]
has integer coefficients, so by Lemma b) every product
\FA{0-40}\[\frac{\alpha_p\beta_r}{\delta} \cdot \varrho_{n_1}\varrho_{n_2} \ldots \varrho_{n_i} \cdot \sigma_{m_1} \ldots \sigma_{m_k} \tag{40}\]
is an integer, where $n_1, \ldots n_i$ and likewise $m_1, \ldots m_k$ are arbitrary distinct indices in each list ($i \leq p$, $k \leq r$). But since $\frac{\alpha_i}{\alpha_p}$ and $\frac{\beta_k}{\beta_r}$ are elementary symmetric functions of the $\varrho$ and the $\sigma$, the number $\frac{\alpha_i\beta_k}{\delta}$ is a sum of terms of the form \FR{0-40}{(40)}, and hence is an integer, as we had to prove.

Now at last we can prove Theorem \Go{\Here-th-t-66}{66} on ideals. Let $\mathfrak{a} = (\alpha_1, \ldots \alpha_r)$. We form the integral polynomial
\[g(x) = \alpha_1 x + \alpha_2 x^2 + \cdots + \alpha_r x^r\]
and the conjugate polynomials
\[g^{(i)}(x) = \alpha_1^{(i)} x + \alpha_2^{(i)} x^2 + \cdots + \alpha_r^{(i)} x^r, \qquad (i = 1, 2 \ldots n),\]
among which the original polynomial $g(x)$ occurs, say, for $i = 1$. The product
\[F(x) = \prod\limits_{i=1}^{n} g^{(i)}(x) = \sum\limits_{p} c_p x^p,\]
being a symmetric expression in the conjugates, is a polynomial with rational integer coefficients $c_p$. Now $F(x)$ is divisible by $g(x)$, and the quotient
\[h(x) = \frac{F(x)}{g(x)} = \prod\limits_{i=2}^{n} g^{(i)}(x)\]
is thus a polynomial with coefficients in $K$ that are, moreover, integers, say
\[h(x) = \beta_1 x + \beta_2 x^2 + \cdots + \beta_m x^m,\]
with integers $\beta$ in $K$. If we denote by $N$ the g.c.d. of the rational integers $c_p$, so that $\frac{F(x)}{N}$ is a primitive polynomial, and set
\[\mathfrak{b} = (\beta_1, \ldots \beta_m),\]
then we claim that
\[\mathfrak{ab} = (N).\]
\Pg{93}Now $\mathfrak{a}\mathfrak{b} = (\ldots \alpha_i\beta_k \ldots)$. By Theorem \Go{\Here-th-t-67}{67}, $N$ divides all the $\alpha_i\beta_k$, since it divides every coefficient of $g(x) \cdot h(x)$. Thus in
\[\alpha_i\beta_k = \lambda_{ik}N,\]
$\lambda_{ik}$ is an integer, so all the $\alpha_i\beta_k$, and hence all numbers of $\mathfrak{a}\mathfrak{b}$, belong to $(N)$. But second, $N$ is the g.c.d. of all the coefficients $c_p$ of $h(x) \cdot g(x)$, so there are rational integers $x_p$ such that
\[N = c_1x_1 + c_2x_2 + \cdots.\]
Each $c$ is a sum of products $\alpha_i\beta_k$, so $N$ can be expressed in the form
\[N = \sum\limits_{i,k} \mu_{ik}\alpha_i\beta_k\]
with integer (indeed, rational integer) $\mu_{ik}$. Thus $N$ and all the numbers of $(N)$ belong to $\mathfrak{a}\mathfrak{b}$, that is, $(N) = \mathfrak{a}\mathfrak{b}$.

From the last theorem we now see that division of ideals is unique:

\AtKey{\Here-th-t-68}\emph{Theorem 68. If $\mathfrak{a}\mathfrak{b} = \mathfrak{a}\mathfrak{c}$, then $\mathfrak{b} = \mathfrak{c}$ provided $\mathfrak{a} \neq 0$.}

For choose an ideal $\mathfrak{m}$ such that $\mathfrak{a}\mathfrak{m} = (\alpha)\Sic{22}$ is a principal ideal. Then
\[\mathfrak{a}\mathfrak{m}\mathfrak{b} = \mathfrak{a}\mathfrak{m}\mathfrak{c}, \qquad (\alpha)\mathfrak{b} = (\alpha)\mathfrak{c}.\]
The latter equation says that $\alpha \times$ each number in $\mathfrak{b}$ is of the form $\alpha \times$ a number in $\mathfrak{c}$; that is, every number in $\mathfrak{b}$ belongs to $\mathfrak{c}$. The converse is true as well, so $\mathfrak{b} = \mathfrak{c}$.

And now we get a new definition of divisibility:

\AtKey{\Here-th-t-69}\emph{Theorem 69. An ideal $\mathfrak{c} = (\gamma_1, \ldots \gamma_r)$ is a divisor of $\mathfrak{a} = (\alpha_1, \ldots \alpha_m)$ if and only if every number in $\mathfrak{a}$ belongs to $\mathfrak{c}$.}

If $\mathfrak{c}/\mathfrak{a}$, then there is an ideal $\mathfrak{b} = (\beta_1, \ldots \beta_p)$ for which $\mathfrak{b} \neq (0)$ and
\[(\alpha_1, \ldots \alpha_m) = (\beta_1, \ldots \beta_p) \cdot (\gamma_1, \ldots \gamma_r) = (\ldots \beta_i\gamma_k \ldots).\]
So every number $\alpha$ of $\mathfrak{a}$ can be expressed in the form
\[\alpha = \sum\limits_{i,k} \lambda_{ik}\beta_i\gamma_k = \sum\limits_{k=1}^{r} \gamma_k \left( \sum\limits_{i=1}^{p} \lambda_{ik}\beta_i \right)\]
with integers $\lambda_{ik}$, and hence belongs to $\mathfrak{c}$.

Conversely, if every number in $\mathfrak{a}$ is also a number in $\mathfrak{c}$, so that for every choice of integers $\lambda_{ik}$ there are integers $\mu_{pk}$ for which
\[\sum\limits_{i} \lambda_{ik}\alpha_i = \sum\limits_{p} \mu_{pk}\gamma_p,\]
then for every $\mathfrak{d} = (\delta_1, \ldots \delta_s)$ we also have
\[\sum\limits_{k} \sum\limits_{i} \lambda_{ik}\alpha_i\delta_k = \sum\limits_{k} \sum\limits_{p} \mu_{pk}\gamma_p\delta_k.\]
\Pg{94}That is, every number in $\mathfrak{a}\mathfrak{d}$ belongs to $\mathfrak{c}\mathfrak{d}$ as well. Now choose $\mathfrak{d}$ so that $\mathfrak{c}\mathfrak{d} = (\delta)$ is a principal ideal $(\delta \neq 0)$. If $\mathfrak{a}\mathfrak{d} = (\varrho_1, \varrho_2, \ldots)$, then every $\varrho_i$ is a number in $(\delta)$ and so is of the form $\lambda_i\delta$ with an integer $\lambda$. Hence
\[\begin{aligned} (\varrho_1, \varrho_2, \ldots) &= (\delta)(\lambda_1, \lambda_2, \ldots), \\ \mathfrak{a}\mathfrak{d} &= \mathfrak{c}\mathfrak{d} \cdot (\lambda_1, \lambda_2, \ldots), \\ \mathfrak{a} &= \mathfrak{c} \cdot (\lambda_1, \lambda_2, \ldots), \quad \text{that is, } \mathfrak{c}/\mathfrak{a}.\end{aligned}\]

As immediate consequences of this theorem we single out the following:

Let $\mathfrak{a}$ be an ideal that is not $= (0)$.

The integer $\alpha$ occurs in $\mathfrak{a}$ if and only if $\mathfrak{a}/(\alpha)$. If $\mathfrak{a}/(\alpha)$ and $\mathfrak{a}/(\beta)$, then also $\mathfrak{a}/(\lambda\alpha + \mu\beta)$ for all integers $\lambda, \mu$.

From $\mathfrak{a}\mathfrak{b} = (1)$ it follows that $\mathfrak{a} = (1)$ and $\mathfrak{b} = (1)$.

If each of two ideals is a divisor of the other, they are equal.

\setcounter{footnote}{0}\PaperStart{26}{§ 25. Fundamental theorem of ideal theory}
\SecTitle{§~25.}{\Example{23}Fundamental theorem of ideal theory.}

\AtKey{\Here-th-t-70}\emph{Theorem 70. For two ideals $\mathfrak{a} = (\alpha_1, \ldots \alpha_r)$, $\mathfrak{b} = (\beta_1, \ldots \beta_s)$,} which \emph{are not both $= (0)$, there is a uniquely determined greatest common divisor $\mathfrak{d} = (\mathfrak{a}, \mathfrak{b})$ with the following properties: $\mathfrak{d}$ is a divisor of $\mathfrak{a}$ and of $\mathfrak{b}$. And if $\mathfrak{d}_1/\mathfrak{a}$ and $\mathfrak{d}_1/\mathfrak{b}$, then $\mathfrak{d}_1$ is a divisor of $\mathfrak{d}$. In fact, $\mathfrak{d} = (\alpha_1, \ldots \alpha_r, \beta_1, \ldots \beta_s)$.}

We show that $\mathfrak{d} = (\alpha_1, \ldots \alpha_r, \beta_1, \ldots \beta_s)$ has the asserted divisibility properties. Since clearly every sum “number in $\mathfrak{a}$ $+$ number in $\mathfrak{b}$” belongs to $\mathfrak{d}$, all the numbers in $\mathfrak{a}$ and all the numbers in $\mathfrak{b}$ belong to $\mathfrak{d}$. Hence by Theorem \Go{\Here-th-t-69}{69} we have $\mathfrak{d}/\mathfrak{b}$.

Further, if $\mathfrak{d}_1/\mathfrak{a}$ and $\mathfrak{d}_1/\mathfrak{b}$, then all the numbers in $\mathfrak{a}$ and $\mathfrak{b}$, and hence every sum “number in $\mathfrak{a}$ $+$ number in $\mathfrak{b}$,” belong to $\mathfrak{d}_1$. That is, every number in $\mathfrak{d}$ belongs to $\mathfrak{d}_1$, so again $\mathfrak{d}_1/\mathfrak{d}$.

If an ideal $\mathfrak{d}_2$ also has these properties, then $\mathfrak{d}_2/\mathfrak{d}$ and $\mathfrak{d}/\mathfrak{d}_2$, so $\mathfrak{d} = \mathfrak{d}_2$. These properties therefore determine $\mathfrak{d}$ uniquely.

So we see that \emph{an ideal $\mathfrak{a} = (\alpha_1, \ldots \alpha_r)$ can be viewed as the g.c.d. of the principal ideals $(\alpha_1), (\alpha_2), \ldots (\alpha_r)$.}

The expression for $\mathfrak{d}$ gives at once
\FA{0-41}\[\mathfrak{c} \cdot (\mathfrak{a}, \mathfrak{b}) = (\mathfrak{c}\mathfrak{a}, \mathfrak{c}\mathfrak{b}). \tag{41}\]
And from this follows one part of the fundamental theorem:

\AtKey{\Here-th-t-71}\emph{Theorem 71. If for a prime ideal $\mathfrak{p}$ we have $\mathfrak{p}/\mathfrak{a}\mathfrak{b}$, then $\mathfrak{p}$ divides either $\mathfrak{a}$ or $\mathfrak{b}$ or both.}

\Pg{95}For if $\mathfrak{p}$ does not divide the factor $\mathfrak{b}$, then we must have
\[(\mathfrak{p}, \mathfrak{b}) = (1),\]
since $\mathfrak{p}$, being a prime ideal, has no divisors other than $(1)$ and $\mathfrak{p}$. By \FR{0-41}{(41)} it follows that
\[\mathfrak{a} = \mathfrak{a}(1) = \mathfrak{a}(\mathfrak{p}, \mathfrak{b}) = (\mathfrak{a}\mathfrak{p}, \mathfrak{a}\mathfrak{b}),\]
and since $\mathfrak{p}/\mathfrak{a}\mathfrak{b}$, $\mathfrak{p}$ must divide $\mathfrak{a}$.

It follows, as in rational number theory (Theorem \Go{\Here-th-t-5}{5}), that a representation of an ideal as a product of prime ideals, if possible at all, is possible in only one way, apart of course from the order of the factors.

All that remains, then, is to prove that a decomposition into prime ideal factors is always possible. To do this we need to show two things:

a) Every ideal $\mathfrak{a}$ other than $(0)$ has only finitely many divisors.

b) Every divisor of $\mathfrak{a}(\mathfrak{a} \neq (0))$ other than $\mathfrak{a}$ has fewer divisors than $\mathfrak{a}$.

To prove a), recall that any ideal $\mathfrak{a}$ that is not $= (0)$ divides certain principal ideals $(\alpha)$. Since every divisor of $\mathfrak{a}$ is also a divisor of $(\alpha)$, it is enough to show that the number of divisors of each principal ideal $(\alpha)$ is finite. Here we may take $\alpha$ to be a rational integer, since $\alpha/N(\alpha)$, so $(\alpha)/(N(\alpha))$, and $N(\alpha) = N$ is such a number.

By Theorem \Go{\Here-th-t-69}{69} an ideal $(N)$ is divisible only by ideals $\mathfrak{a}$ that contain $N$. Now let $\mathfrak{a} = (\alpha_1, \ldots \alpha_r)$ be a divisor of $(N)$, so that $N$ occurs in $\mathfrak{a}$. It is enough to assume $r \leq n$, since we can, for example, choose a basis of $\mathfrak{a}$ for the $\alpha$. Now
\[(\alpha_1, \ldots \alpha_r) = (\alpha_1, \ldots \alpha_r, N) = (\alpha_1 - N\lambda_1, \alpha_2 - N\lambda_2, \ldots \alpha_r - N\lambda_r, N)\]
for arbitrary integers $\lambda_i$. We show that the $\lambda_i$ can be chosen so that the numbers $\alpha_i - N\lambda_i$ belong to a certain finite range of values. Let $\omega_1, \ldots \omega_n$ be a basis of the field. For every integer $\alpha = x_1\omega_1 + \cdots + x_n\omega_n$ we can clearly choose an integer $\lambda = u_1\omega_1 + \cdots + u_n\omega_n$ ($x_i$ and $u_i$ rational integers) so that in
\[\alpha - N\lambda = (x_1 - Nu_1)\omega_1 + \cdots + (x_n - Nu_n)\omega_n\]
the $n$ rational integers $x_i - Nu_i$ lie in the interval $0 \ldots N - 1$. There are only $|N|^n$ distinct numbers among the numbers we will for the moment call “reduced mod. $N$.” Now we choose the $\lambda_i$ so that all the numbers $\alpha_i - \lambda_iN$ are \Pg{96}reduced mod. $N$. The at most $n$ numbers $\alpha_i - \lambda_iN$ then belong to a finite set of numbers determined by $N$ alone. So they can give rise to only finitely many distinct ideals $\mathfrak{a}$, that is, $(N)$ has only finitely many divisors. This proves lemma a). To prove lemma b), let $\mathfrak{c}$ be a divisor of $\mathfrak{a}$ that is not $= \mathfrak{a}$, so $\mathfrak{a} = \mathfrak{b}\mathfrak{c}$, where $\mathfrak{b} \neq (1)$, $\mathfrak{c} \neq \mathfrak{a}$. Then $\mathfrak{c}$ certainly does not have $\mathfrak{a}$ as a divisor, and hence has at least one fewer divisor than $\mathfrak{a}$.

Among the finitely many, say $m$, divisors of $\mathfrak{a}$ that are $\neq (1)$, there must now be at least one prime ideal, provided $\mathfrak{a}$ is not itself $= (1)$. For the divisor or divisors with the fewest divisors are clearly prime ideals, precisely by lemma b). Hence we can split off a prime ideal $\mathfrak{p}_1$ from $\mathfrak{a}$, giving $\mathfrak{a} = \mathfrak{p}_1\mathfrak{a}_1$, where $\mathfrak{a}_1$ has at most $m - 1$ divisors $\neq (1)$. We can split off another prime ideal $\mathfrak{p}_2$ from $\mathfrak{a}_1$ unless $\mathfrak{a}_1 = (1)$, giving $\mathfrak{a} = \mathfrak{p}_1\mathfrak{p}_2\mathfrak{a}_2$, where $\mathfrak{a}_2$ has at most $m - 2$ divisors $\neq (1)$, and so on. Since $\mathfrak{a}_1, \mathfrak{a}_2, \ldots$ have steadily decreasing numbers of divisors, the process must end after finitely many steps, and that happens only when $\mathfrak{a}_k = (1)$. Then $\mathfrak{a} = \mathfrak{p}_1\mathfrak{p}_2 \ldots \mathfrak{p}_k$ has been expressed as a product of prime ideals, and we have proved:

\AtKey{\Here-th-t-72}\emph{Theorem 72.} \textbf{(Fundamental theorem of ideal theory):} \emph{Every ideal in $K$ other than $(0)$ and $(1)$ can be expressed as a product of prime ideals in one and only one way (apart from the order).}

\setcounter{footnote}{0}\PaperStart{27}{§ 26. First applications of the fundamental theorem}
\SecTitle{§~26.}{First applications of the fundamental theorem.}

We see at once, for example, that this theorem about ideals can be used to study divisibility of numbers, because it gives us an entirely new way to decide whether or not an integer $\alpha$ is divisible by an integer $\beta$. By \Go{\Here-25}{§ 24} we have to see whether $(\alpha)$ is divisible by $(\beta)$. Now we decompose both ideals into their distinct prime factors:
\[\left. \begin{aligned} (\alpha) &= \mathfrak{p}_1^{a_1}\mathfrak{p}_2^{a_2} \ldots \mathfrak{p}_k^{a_k} \\ (\beta) &= \mathfrak{p}_1^{b_1}\mathfrak{p}_2^{b_2} \ldots \mathfrak{p}_k^{b_k} \end{aligned} \right\} \qquad (a_i, b_i \geq 0).\]
By the fundamental theorem, $\beta$ divides $\alpha$ if and only if $a_i - b_i \geq 0$ for $i = 1, 2 \ldots k$.

\AtKey{\Here-th-t-73}\emph{Theorem 73. There are infinitely many prime ideals in every field.}

For every rational prime $p$ defines an ideal $(p)$, and if $p, q$ are distinct positive primes, then in the sense of our \Pg{97}ideal theory $(p, q) = (1)$, since the number 1 occurs in $(p, q)$ in the form $px + qy$. Hence no prime ideal ever divides both $(p)$ and $(q)$, so there are at least as many prime ideals as there are positive primes $p$.

We now simplify our language by \emph{dropping the parentheses in the notation for principal ideals $(\alpha)$} when there is no risk of misunderstanding. The only thing to keep in mind, though, is that equality of the ideals $\alpha$ and $\beta$ implies only this: $\alpha = \beta \times \text{unit}$. Likewise, in all statements about divisibility of an $(\alpha)$, we replace the ideal by the number $\alpha$. Thus to say that $\alpha$ is divisible by $\mathfrak{a}$ means that $(\alpha)$ is divisible by $\mathfrak{a}$. The statement $\beta/\alpha$ already has a meaning, but as we saw earlier it does indeed agree with $(\beta)/(\alpha)$. The greatest common divisor of $\alpha_1, \ldots \alpha_r$ is thus the ideal $\mathfrak{a} = (\alpha_1, \ldots \alpha_r)$. If this is $= (1)$, we call the numbers $\alpha_1, \ldots \alpha_r$ \textbf{coprime.} For them to be coprime, it is necessary and sufficient that $\mathfrak{a}$ contain the number 1, that is, that there be integers $\lambda_i$ in $K$ such that
\[\lambda_1 \alpha_1 + \lambda_2 \alpha_2 + \cdots + \lambda_r \alpha_r = 1.\]
From $\mathfrak{a}/\alpha$ and $\mathfrak{a}/\beta$ it follows that $\mathfrak{a}/\lambda\alpha + \mu\beta$ for any integers $\lambda, \mu$ in $K$.

\AtKey{\Here-th-t-74}\emph{Theorem 74. If $\mathfrak{a}, \mathfrak{b}$ are ideals different from $(0)$, then there is always a number $\omega$ for which}
\[(\omega, \mathfrak{a}\mathfrak{b}) = \mathfrak{a}.\]

Such an $\omega$ then clearly has a decomposition $\omega = \mathfrak{a}\mathfrak{c}$, where $(\mathfrak{c}, \mathfrak{b}) = 1$. So the theorem says that every $\mathfrak{a}$ can be made into a principal ideal by multiplying it by an $\mathfrak{c}$ coprime to the given $\mathfrak{b}$.

For the proof, let $\mathfrak{p}_1, \ldots \mathfrak{p}_r$ be all the distinct prime ideals dividing $\mathfrak{a}\mathfrak{b}$, and let $\mathfrak{a} = \mathfrak{p}_1^{a_1} \ldots \mathfrak{p}_r^{a_r} (a_i \geq 0)$. We define the $r$ ideals $\mathfrak{d}_1, \ldots \mathfrak{d}_r$ by
\[\mathfrak{p}_i^{a_i+1} \mathfrak{d}_i = \mathfrak{a}\mathfrak{p}_1 \ldots \mathfrak{p}_r, \qquad (i = 1, \ldots r),\]
so that $\mathfrak{d}_i$ is coprime to $\mathfrak{p}_i$ but contains all the other prime ideals $\mathfrak{p}$ to a higher power than $\mathfrak{a}$ does. Since these $\mathfrak{d}$ are coprime taken together, there are numbers $\delta_i$ in $\mathfrak{d}_i$ such that
\[\delta_1 + \delta_2 + \cdots + \delta_r = 1.\]
Here $\delta_i$ is divisible by $\mathfrak{d}_i$, hence by all $\mathfrak{p}_k (k \neq i)$, and consequently is certainly not divisible by $\mathfrak{p}_i$, since 1 is not.

We now choose $r$ numbers $\alpha_i$ so that $\mathfrak{p}_i^{a_i}/\alpha_i$ but $\mathfrak{p}_i^{a_i+1}$ does not divide $\alpha_i$. This is clearly always possible, since all we need is for $\alpha_i$ \Pg{98}to be a number in $\mathfrak{p}_i^{a_i}$ that does not occur in $\mathfrak{p}_i^{a_i+1}$. Then the number
\[\omega = \alpha_1 \delta_1 + \alpha_2 \delta_2 + \cdots + \alpha_r \delta_r\]
has the property asserted in Theorem \Go{\Here-th-t-74}{74}. For each of the prime ideals $\mathfrak{p}_i$ occurs in $r - 1$ summands with at least the power $\mathfrak{p}_i^{a_i+1}$, but in the $i$\textsuperscript{th} summand with exactly the power $\mathfrak{p}_i^{a_i}$. Hence $\omega$ is divisible by exactly the $a_i$\textsuperscript{th} power of $\mathfrak{p}_i$, and by no higher power.

If we choose $\mathfrak{a}\mathfrak{b}$ itself here to be a principal ideal $\beta$ divisible by $\mathfrak{a}$, we get:

\AtKey{\Here-th-t-75}\emph{Theorem 75. Every ideal $\mathfrak{a}$ can be expressed as the greatest common divisor of two numbers of the field: $\mathfrak{a} = (\omega, \beta)$.}

\setcounter{footnote}{0}\PaperStart{28}{§ 27. Congruences and residue classes modulo ideals. The group of residue classes under addition and under multiplication}
\SecTitle{§~27.}{Congruences and residue classes modulo ideals. The group of residue classes under addition and under multiplication.}

We now carry over the concept of congruence from rational number theory to ideal theory. The methods of proof we used earlier need only minor changes, so we will keep the proofs very brief.

\emph{For two integers $\alpha, \beta$ and an ideal $\mathfrak{a}$, which in this section is always assumed to be different from $0$, let}
\[\alpha \equiv \beta \pmod{\mathfrak{a}} \quad (\alpha \text{ congruent to } \beta \text{ modulo } \mathfrak{a})\]
\emph{mean:}
\[\mathfrak{a}/\alpha - \beta.\]

If $\mathfrak{a}$ does not divide $\alpha - \beta$, we write $\alpha \not\equiv \beta \pmod{\mathfrak{a}}$.

These congruences obey the same rules of calculation from \Go{\Here-3}{§ 2} as congruences in the rational number field, and in the cases where $\alpha, \beta, \mathfrak{a}$ are rational numbers they mean exactly the same thing as before.

All numbers congruent to one another mod. $\mathfrak{a}$ form a residue class mod. $\mathfrak{a}$.

\AtKey{\Here-th-t-76}\emph{Theorem 76. The number of residue classes mod. $\mathfrak{a}$ is finite. If their number is denoted by $N(\mathfrak{a})$ and $\alpha_1, \ldots \alpha_n$ is a basis of $\mathfrak{a}$, then $N(\mathfrak{a}) = \left|\frac{\Delta(\alpha_1, \ldots \alpha_n)}{\sqrt{d}}\right|$. For a principal ideal $\mathfrak{a} = \alpha$} we have $N(\mathfrak{a}) = |N(\alpha)|$.

For the numbers in $\mathfrak{a}$ form a subgroup of the group $\mathfrak{G}$ of all integers of the field. The distinct cosets determined by $\mathfrak{a}$ in $\mathfrak{G}$ clearly form the distinct residue classes mod. $\mathfrak{a}$. The number of distinct residue classes mod. $\mathfrak{a}$ is thus the index of $\mathfrak{a}$ in $\mathfrak{G}$. \emph{This index is \Pg{99}finite.} For if $\alpha$ is any number $\neq 0$ in $\mathfrak{a}$, then the positive rational integer $a = |N(\alpha)|$ also belongs to $\mathfrak{a}$, since $\alpha/N(\alpha)$, and consequently so does the product $a \times$ any integer of the field. In group-theoretic language, then, the $a$\textsuperscript{th} power of every element of $\mathfrak{G}$ under composition belongs to $\mathfrak{a}$. Thus by Theorem \Go{\Here-th-t-40}{40} the index of $\mathfrak{a}$ is finite; let it be called $N(\mathfrak{a})$ (the \textbf{norm} of $\mathfrak{a}$). If $\alpha_1, \ldots \alpha_n$ is a basis of $\mathfrak{a}$ and $\omega_1, \ldots \omega_n$ a basis of $\mathfrak{G}$, we have a system of equations
\[\alpha_i = \sum\limits_{k=1}^{n} c_{ik} \omega_k \qquad (i = 1, 2 \ldots n)\]
with rational integers $c_{ik}$, and by Theorem \Go{\Here-th-t-39}{39} the absolute value of the determinant $\|c_{ik}\|$ is equal to the index $N(\mathfrak{a})$. On the other hand, passing to the conjugates gives
\[\Delta(\alpha_1, \ldots \alpha_n) = \|c_{ik}\| \cdot \Delta(\omega_1, \ldots \omega_n),\]
and since
\[\Delta^2(\omega_1, \ldots \omega_n) = d \neq 0,\]
we have
\[N(\mathfrak{a}) = \left|\frac{\Delta(\alpha_1, \ldots \alpha_n)}{\sqrt{d}}\right|.\]
For a principal ideal $(\alpha)$ we clearly get a basis of the form $\alpha\omega_1, \ldots \alpha\omega_n$, and with it $\Delta(\alpha\omega_1, \ldots \alpha\omega_n) = N(\alpha)\Delta(\omega_1, \ldots \omega_n)$, $N(\mathfrak{a}) = |N(\alpha)|$.

\AtKey{\Here-th-t-78}\emph{Theorem 78. For given integers $\alpha, \beta$, the congruence}
\[\alpha\xi \equiv \beta \pmod{\mathfrak{a}}\]
\emph{has a solution in an integer $\xi$ of $K$ if and only if $(\alpha, \mathfrak{a})/\beta$. If $(\alpha, \mathfrak{a}) = 1$, the solution is completely determined mod. $\mathfrak{a}$.}

Suppose first that $(\alpha, \mathfrak{a}) = 1$ and let $\xi$ run through a system of $N(\mathfrak{a})$ incongruent numbers mod. $\mathfrak{a}$. Then $\alpha\xi$ also runs through all the residue classes mod. $\mathfrak{a}$, for $\alpha\xi_1 \equiv \alpha\xi_2 \pmod{\mathfrak{a}}$ implies $\mathfrak{a}/\alpha(\xi_1 - \xi_2)$; but since $(\alpha, \mathfrak{a}) = 1$, by the fundamental theorem we must have $\mathfrak{a}/\xi_1 - \xi_2$, that is, $\xi_1 \equiv \xi_2 \pmod{\mathfrak{a}}$. Thus among the numbers $\alpha\xi$ there are also numbers in the residue class of $\beta$. For the same reason, the solution is clearly determined uniquely mod. $\mathfrak{a}$.

Now suppose that $(\alpha, \mathfrak{a}) = \mathfrak{d}$ and that there is an integer $\xi_0$ with $\alpha\xi_0 \equiv \beta \pmod{\mathfrak{a}}$. Then $\alpha\xi_0 = \beta + \varrho$\Sic{23}, where $\mathfrak{a}/\varrho$, hence $\mathfrak{d}/\varrho$, and so $\mathfrak{d}/\alpha\xi_0 - \varrho$, that is, $\mathfrak{d}/\beta$.

Conversely, if
\[\mathfrak{d}/\beta, \quad \beta = \mathfrak{d}\mathfrak{b},\]
\Pg{100}set $\alpha = \mathfrak{d}\mathfrak{a}_1$, $\mathfrak{a} = \mathfrak{d}\mathfrak{a}_2$, so that $(\mathfrak{a}_1, \mathfrak{a}_2) = 1$, and choose a number $\mu = \mathfrak{m}\mathfrak{a}_1$ such that $(\mu, \mathfrak{a}_1\mathfrak{d}\mathfrak{a}_2) = \mathfrak{a}_1$, and hence $(\mathfrak{m}, \mathfrak{d}\mathfrak{a}_2) = 1$. This is possible by Theorem \Go{\Here-th-t-74}{74}. Then $\mathfrak{d}\mathfrak{a}_1/\mathfrak{m}\mathfrak{a}_1\mathfrak{d}\mathfrak{b}$, so $\alpha/\mu\beta$, and the congruence
\[\mu\xi \equiv \frac{\mu\beta}{\alpha} \pmod{\mathfrak{a}_2}\]
can be solved for $\xi$ by what we have just proved, since $(\mu, \mathfrak{a}_2) = (\mathfrak{m}\mathfrak{a}_1, \mathfrak{a}_2) = 1$ because $(\mathfrak{m}, \mathfrak{a}_2) = 1$ and $(\mathfrak{a}_1, \mathfrak{a}_2) = 1$. From
\[\mathfrak{a}_2/\mu\xi - \frac{\mu\beta}{\alpha} \quad \text{it follows that} \quad \alpha\mathfrak{a}_2/(\alpha\mu\xi - \mu\beta),\]
that is,
\[\begin{gathered} \mathfrak{d}\mathfrak{a}_1\mathfrak{a}_2/(\mu)(\alpha\xi - \beta), \quad \mathfrak{d}\mathfrak{a}_1\mathfrak{a}_2/\mathfrak{m}\mathfrak{a}_1(\alpha\xi - \beta) \\ \mathfrak{d}\mathfrak{a}_2/\mathfrak{m}(\alpha\xi - \beta), \quad \mathfrak{d}\mathfrak{a}_2/\alpha\xi - \beta\end{gathered}\]
(since $(\mathfrak{m}, \mathfrak{d}\mathfrak{a}_2) = 1$), that is, $\alpha\xi \equiv \beta \pmod{\mathfrak{a}}$.

Two numbers congruent modulo $\mathfrak{a}$ have the same g.c.d. with $\mathfrak{a}$, so this is a property of the whole residue class. \emph{Let $\varphi(\mathfrak{a})$ denote the number of residue classes coprime to $\mathfrak{a}$.}

\AtKey{\Here-th-t-79}\emph{Theorem 79. For two ideals $\mathfrak{a}, \mathfrak{b}$ we always have $N(\mathfrak{a}\mathfrak{b}) = N(\mathfrak{a}) \cdot N(\mathfrak{b})$.}

Let $\alpha$ be a number divisible by $\mathfrak{a}$ such that $(\alpha, \mathfrak{a}\mathfrak{b}) = \mathfrak{a}$. If we let $\xi_i (i = 1, 2 \ldots N(\mathfrak{b}))$ run through a complete residue system mod. $\mathfrak{b}$ and $\eta_k (k = 1, 2 \ldots N(\mathfrak{a}))$ through a complete residue system mod. $\mathfrak{a}$, then no two of the numbers $\alpha\xi_i + \eta_k$ are congruent to one another mod. $\mathfrak{a}\mathfrak{b}$. On the other hand, every integer $\varrho$ is congruent to one of these numbers $\alpha\xi_i + \eta_k$ mod. $\mathfrak{a}\mathfrak{b}$. For we choose $\eta_k$ so that
\[\eta_k \equiv \varrho \pmod{\mathfrak{a}},\]
and then $\xi$ so that
\[\alpha\xi \equiv \varrho - \eta_k \pmod{\mathfrak{a}\mathfrak{b}}.\]
Since $(\alpha, \mathfrak{a}\mathfrak{b}) = \mathfrak{a}$ and $\mathfrak{a}/\varrho - \eta_k$, this congruence is solvable by Theorem \Go{\Here-th-t-78}{78} and determines $\xi$ mod. $\mathfrak{b}$, so $\xi$ can be chosen equal to one of the $\xi_i$. Thus the $N(\mathfrak{a}) \cdot N(\mathfrak{b})$ numbers $\alpha\xi_i + \eta_k$ form a complete residue system mod. $\mathfrak{a}\mathfrak{b}$, and their number must therefore also be $N(\mathfrak{a}\mathfrak{b})$.

\AtKey{\Here-th-t-80}\emph{Theorem 80. If $(\mathfrak{a}, \mathfrak{b}) = 1$, then $\varphi(\mathfrak{a}\mathfrak{b}) = \varphi(\mathfrak{a}) \cdot \varphi(\mathfrak{b})$, and in general}
\[\varphi(\mathfrak{a}) = N(\mathfrak{a}) \prod\limits_{\mathfrak{p}/\mathfrak{a}} \left(1 - \frac{1}{N(\mathfrak{p})}\right),\]
\emph{where $\mathfrak{p}$ runs through the distinct prime divisors of $\mathfrak{a}$.}

For choose $\alpha$ so that $(\alpha, \mathfrak{a}\mathfrak{b}) = \mathfrak{a}$ and $\beta$ so that $(\beta, \mathfrak{a}\mathfrak{b}) = \mathfrak{b}$. We then get a complete residue system mod. $\mathfrak{a}\mathfrak{b}$ if in $\alpha\xi + \beta\eta$ \Pg{101}we let $\xi$ run through a complete residue system mod. $\mathfrak{b}$ and $\eta$ through one mod. $\mathfrak{a}$. These numbers are coprime to $\mathfrak{a}\mathfrak{b}$ if and only if $(\xi, \mathfrak{b}) = 1$ and $(\eta, \mathfrak{a}) = 1$.

For a power $\mathfrak{p}^a$ of a prime ideal $\mathfrak{p}$, the numbers not coprime to $\mathfrak{p}^a$ are those that are divisible by $\mathfrak{p}$. Among them there are $N(\mathfrak{p}^{a-1}) = N(\mathfrak{p})^{a-1}$ mutually incongruent modulo $\mathfrak{p}^a$, so
\[\varphi(\mathfrak{p}^a) = N(\mathfrak{p})^a - N(\mathfrak{p})^{a-1} = N(\mathfrak{p}^a)\left(1 - \frac{1}{N(\mathfrak{p})}\right).\]

\AtKey{\Here-th-t-81}\emph{Theorem 81. The norm of a prime ideal $\mathfrak{p}$ is a power of a certain rational prime $p$, $N(\mathfrak{p}) = p^f$. We call $f$ the degree of $\mathfrak{p}$. Every ideal $(p)$, where $p$ is a rational prime, decomposes into at most $n$ factors.}

For every prime ideal $\mathfrak{p}$ divides certain rational numbers and consequently certain rational primes $p$ as well. Suppose, for example, that $\mathfrak{p}/p$, $p = \mathfrak{p} \cdot \mathfrak{a}$. Then $N(p) = N(\mathfrak{p}) \cdot N(\mathfrak{a})$, and consequently the rational integer $N(\mathfrak{p})$ divides $N(p) = p^n$, so $N(\mathfrak{p}) = p^f$ and $f \leq n$. If we decompose $(p)$ into its prime ideal factors, $p = \mathfrak{p}_1 \cdot \mathfrak{p}_2 \ldots \mathfrak{p}_r$, then the positive rational integers $N(\mathfrak{p}_1), \ldots N(\mathfrak{p}_r)$ have product $N(p) = p^n$, while none is $= 1$, so their number must be $r \leq n$.

In this way we get one of the few statements that connect the degree of a field with other properties of its numbers: If a rational prime $p$ is known to decompose into $k$ ideal factors in a number field, then the degree of the field is at least $= k$.

We prove the following as we did Theorem \Go{\Here-th-t-12}{12} on rational primes:

\AtKey{\Here-th-t-82}\emph{Theorem 82. A congruence modulo a prime ideal $\mathfrak{p}$}
\[x^m + \alpha_1 x^{m-1} + \cdots + \alpha_{m-1} x + \alpha_m \equiv 0 \pmod{\mathfrak{p}}\]
\emph{with integral coefficients $\alpha$ has at most $m$ solutions $x$ that are mutually incongruent modulo $\mathfrak{p}$.}

The system of the $N(\mathfrak{a})$ residue classes mod. $\mathfrak{a}$ again forms an Abelian group under composition by \emph{addition}: through their sum $\alpha + \beta$, two integers $\alpha$ and $\beta$ determine a further residue class mod. $\mathfrak{a}$ fixed by the classes of $\alpha$ and $\beta$ alone. \emph{Let $\mathfrak{G}(\mathfrak{a})$ denote the Abelian group of order $N(\mathfrak{a})$ defined in this way.} Theorem \Go{\Here-th-t-21}{21}\Sic{24} of group theory $(A^h = E)$ says here that for all $\alpha$ we have
\[\alpha \cdot N(\mathfrak{a}) \equiv 0 \pmod{\mathfrak{a}},\]
\Pg{102}since the unit element is represented by the residue class of $0$. In particular, for $\alpha = 1$ it follows that
\FA{0-42}\[N(\mathfrak{a}) \equiv 0 \pmod{\mathfrak{a}}. \tag{42}\]
In general the group $\mathfrak{G}(\mathfrak{a})$ is \emph{not cyclic}, in contrast to what happens in the field $K(1)$. For example, let $\mathfrak{a} = (a)$, where $a$ is a positive rational integer. Since a number $x_1\omega_1 + \cdots + x_n\omega_n$ ($x_i$ rational integers, the $\omega_i$ a basis of the field) is divisible by $a$ if and only if all the $x_i$ are divisible by $a$, we get all the residue classes mod. $a$ exactly once in the form $x_1\omega_1 + \cdots + x_n\omega_n$, where $0 \leq x_i < a$. Hence for every prime $p$ dividing $a$ there are exactly $n$ \emph{basis classes} whose order is a power of $p$. The following also holds for a prime ideal $\mathfrak{p}$:

\AtKey{\Here-th-t-83}\emph{Theorem 83. Under composition by addition, the group of residue classes mod. $\mathfrak{p}$ is an Abelian group $\mathfrak{G}(\mathfrak{p})$ of order $N(\mathfrak{p}) = p^f$, and the number of basis elements is equal to the degree $f$ of the prime ideal $\mathfrak{p}$.}

For the number of residue classes whose numbers $\alpha$ satisfy the condition
\[p\alpha \equiv 0 \pmod{\mathfrak{p}}\]
is, since $\mathfrak{p}/p$, equal to the number of all residue classes, that is, $p^f$, so by Theorem \Go{\Here-th-t-27}{27} $f$ is equal to the number of basis elements. Accordingly there are exactly $f$ integers $\omega_1, \ldots \omega_f$ such that we get all the residue classes mod. $\mathfrak{p}$ exactly once from the representatives $x_1\omega_1 + \cdots + x_f\omega_f$, where the rational integers $x_i$ satisfy the inequalities $0 \leq x_i < p$.

\emph{So the group $\mathfrak{G}(\mathfrak{p})$ is cyclic for prime ideals of degree 1 and only for those.} The prime ideals of degree 1, of which, as we will see in \Go{\Here-44}{§ 43}, there are always infinitely many, play a decisive role in the study of number fields.

The system of residue classes mod. $\mathfrak{a}$ coprime to $\mathfrak{a}$ again forms a finite Abelian group under \emph{composition by multiplication}: through their product $\alpha \cdot \beta$, two numbers $\alpha, \beta$ coprime to $\mathfrak{a}$ determine a residue class mod. $\mathfrak{a}$ completely determined by the classes of $\alpha$ and $\beta$ alone and of course also coprime to $\mathfrak{a}$. So, just as before, we have

\AtKey{\Here-th-t-84}\emph{Theorem 84. The residue classes mod. $\mathfrak{a}$ coprime to $\mathfrak{a}$ form an Abelian group of order $\varphi(\mathfrak{a})$ under composition by multiplication; let $\mathfrak{R}(\mathfrak{a})$ denote this group. For every prime ideal $\mathfrak{p}$, $\mathfrak{R}(\mathfrak{p})$ is a cyclic group.}

A number $\varrho$ whose powers give all the classes of $\mathfrak{R}(\mathfrak{p})$ is called a \textbf{primitive root} mod. $\mathfrak{p}$.

\Pg{103}In particular, for a prime ideal $\mathfrak{p}$ and every integer $\alpha$ of the field we have the \emph{generalization of Fermat's theorem}:
\FA{0-43}\[\alpha^{N(\mathfrak{p})} \equiv \alpha \pmod{\mathfrak{p}}. \tag{43}\]

We \emph{cannot}, on the other hand, conclude that all the groups $\mathfrak{R}(\mathfrak{p}^a)$ are cyclic as well.

The residue classes in $\mathfrak{R}(\mathfrak{p})$ that can be represented by a rational number clearly form a subgroup of $\mathfrak{R}(\mathfrak{p})$; they are the classes of $1, 2, \ldots p - 1$ if $N(\mathfrak{p}) = p^f$. These are distinct mod. $\mathfrak{p}$ too, for a rational integer $a$ not divisible by $p$ is coprime to $p$ in $k(1)$, and so gives the number $1$ in the form $ax + py$. Hence $(a)$ and $(p)$ are coprime in $K$ as well, and so finally $(a, \mathfrak{p}) = 1$ and $a$ is not divisible by $\mathfrak{p}$. For every class $A$ in this subgroup, which thus consists of $p - 1$ elements, $A^{p-1}$ is the unit class. Since the whole group $\mathfrak{R}(\mathfrak{p})$ is cyclic, there are no more than $p - 1$ classes $C$ for which $C^{p-1} = 1$. So the subgroup of rational residue classes in $\mathfrak{R}(\mathfrak{p})$ is identical to the group of classes whose $(p - 1)$\textsuperscript{th} power is the unit class. This gives

\AtKey{\Here-th-t-85}\emph{Theorem 85. For a number $\alpha$ to be congruent to a rational number} mod. $\mathfrak{p}$, \emph{it is necessary and sufficient that $\alpha^p \equiv \alpha \pmod{\mathfrak{p}}$.}

\setcounter{footnote}{0}\PaperStart{29}{§ 28. Polynomials with algebraic integers as coefficients}
\SecTitle{§~28.}{Polynomials with algebraic integers as coefficients.}

To close these elementary considerations about congruences, we briefly take up congruences between functions as well. They play a decisive role in the foundation Kronecker gave to ideal theory, and even today certain facts of ideal theory are easiest to prove with these tools.

\emph{In this section, by a polynomial we mean a rational integral function of an arbitrary number of variables $x_1, \ldots x_m$ in which the coefficients of the various products of powers are all integers of $K$.}

A polynomial $P(x_1, \ldots x_m)$ is said to be $\equiv 0 \pmod{\mathfrak{a}}$ if all its coefficients are divisible by $\mathfrak{a}$. Two polynomials $P$ and $Q$ are further said to be congruent to each other mod. $\mathfrak{a}$ if the polynomial $P - Q \equiv 0 \pmod{\mathfrak{a}}$. For polynomials that reduce to constants, this agrees with the definition of congruence between numbers.

\AtKey{\Here-th-t-86}\emph{Theorem 86. If $\mathfrak{p}$ is a prime ideal and the product of two polynomials $P$ and $Q$ satisfies}
\Pg{104}\[P(x_1 \ldots x_m) \cdot Q(x_1 \ldots x_m) \equiv 0 \pmod{\mathfrak{p}},\]
\emph{then at least one of the polynomials is $\equiv 0 \pmod{\mathfrak{p}}$.}

The theorem holds for polynomials in $0$ variables, that is, for constants. We show that it holds in general by passing from $m$ to $m + 1$. Suppose it has already been proved for all polynomials whose number of variables is $\leq m$. Every polynomial in $m + 1$ variables can be put in the form
\[P(x_0, \ldots x_m) = \sum\limits_{k} x_0^k P_k(x_1, \ldots x_m),\]
where the $P_k$ are polynomials in $x_1, \ldots x_m$. $P \equiv 0 \pmod{\mathfrak{p}}$ clearly means that all the $P_k \equiv 0 \pmod{\mathfrak{p}}$. Without loss of generality we may replace $P$ and $Q$ by polynomials congruent to them mod. $\mathfrak{p}$ in which the terms with the highest powers of $x_0$ are not congruent to zero, unless all the terms are congruent to zero. If these highest terms are $x_0^p P_p(x_1 \ldots x_m)$ and $x_0^q Q_q(x_1 \ldots x_m)$, respectively, then the highest term of $P \cdot Q$ in $x_0$ is the product $x_0^{p+q} P_p \cdot Q_q$, and so from
\[P(x_0, \ldots x_m) \cdot Q(x_0, \ldots x_m) \equiv 0 \pmod{\mathfrak{p}}\]
it follows that
\[P_p(x_1, \ldots x_m) \cdot Q_q(x_1, \ldots x_m) \equiv 0 \pmod{\mathfrak{p}}.\]
But since these are polynomials in $m$ variables, at least one of the factors must be $\equiv 0 \pmod{\mathfrak{p}}$. That is, either in $P(x_0, \ldots x_m)$ or in $Q(x_0, \ldots x_m)$ there is no term that is not $\equiv 0 \pmod{\mathfrak{p}}$; in other words, one of the two polynomials $P, Q$ must be $\equiv 0 \pmod{\mathfrak{p}}$.

This gives a further result: Let $\mathfrak{p}^a$ and $\mathfrak{p}^b$ be the highest powers of a prime ideal $\mathfrak{p}$ that divide all the coefficients of the polynomials $A(x_1, \ldots x_m)$ and $B(x_1, \ldots x_m)$, respectively. Then $\mathfrak{p}^{a+b}$ is the highest power of $\mathfrak{p}$ that divides all the coefficients of the product $A(x_1, \ldots x_m) \cdot B(x_1, \ldots x_m)$.

To prove this, choose, say, integers $\alpha_1, \alpha_2$ from $K$ so that $\frac{\alpha_1}{\alpha_2} A(x_1, \ldots x_m)$ is a polynomial whose coefficients are not all divisible by $\mathfrak{p}$. For this purpose choose
\[\alpha_2 = \mathfrak{a}\mathfrak{p}^a, \quad \alpha_1 = \mathfrak{a} \cdot \mathfrak{m}, \quad \text{where} \quad (\mathfrak{a}, \mathfrak{p}) = (\mathfrak{m}, \mathfrak{p}) = 1.\]
Similarly choose integers $\beta_1$ and $\beta_2$ so that $\frac{\beta_1}{\beta_2} B(x_1, \ldots x_m)$ \Pg{105}also has integral coefficients not all divisible by $\mathfrak{p}$. By Theorem \Go{\Here-th-t-86}{86}\Sic{26} the product
\[\frac{\alpha_1}{\alpha_2} \cdot \frac{\beta_1}{\beta_2} A(x_1, \ldots) \cdot B(x_1, \ldots) = C(x_1, \ldots x_m)\]
is then a polynomial that is not $\equiv 0 \pmod{\mathfrak{p}}$, while $A \cdot B = \frac{\alpha_2 \beta_2}{\alpha_1 \beta_1} C$ also has integral coefficients. So because of the numerical factor $\frac{\alpha_2 \beta_2}{\alpha_1 \beta_1}$, $\mathfrak{p}^{a+b}$ is exactly the highest power of $\mathfrak{p}$ dividing $A \cdot B$.

If we now take the \textbf{\Example{54}content of a polynomial,} $J(P)$, to mean the ideal equal to the g.c.d. of the coefficients of $P$, then what we have proved gives:

\AtKey{\Here-th-t-87}\emph{Theorem 87. The content of the product of two polynomials is equal to the product of the contents of the two factors.}

This gives us a substantial strengthening of Kronecker's Theorem \Go{\Here-th-t-67}{67}, and the generalization of Gauss's Theorem \Go{\Here-th-t-13}{13} to several variables and arbitrary algebraic number fields.

If in a valid congruence for a polynomial mod. $\mathfrak{a}$ we replace the variables $x_1 \ldots$ by integers of the field $K$ to which the ideal $\mathfrak{a}$ belongs, we clearly get a valid congruence between integers in $K$ mod. $\mathfrak{a}$.

Finally, from
\FA{0-43b}\[\alpha^{N(\mathfrak{p})} \equiv \alpha \pmod{\mathfrak{p}} \tag{43}\]
for every integer $\alpha$ it follows for every polynomial $P(x_1, \ldots x_m)$ that
\FA{0-44}\[P(x_1, \ldots x_m)^{N(\mathfrak{p})} \equiv P(x_1^{N(\mathfrak{p})}, x_2^{N(\mathfrak{p})}, \ldots x_m^{N(\mathfrak{p})}) \pmod{\mathfrak{p}}. \tag{44}\]
By \FR{0-43b}{(43)} this theorem clearly holds for a polynomial consisting of just one term. Suppose it has already been proved for polynomials with at most $k$ terms. Now if $G$ is such a polynomial and $\alpha$ is any integer of $K$, then for every positive rational prime $p$ we have
\[(G(x_1, \ldots x_m) + \alpha x_1^{a_1} \ldots x_m^{a_m})^p \equiv G^p + \alpha^p x_1^{p a_1} \ldots x_m^{p a_m} \pmod{p},\]
since, by the properties of the binomial coefficients $\binom{p}{i}$, the difference between the two sides has only coefficients divisible by $p$. Raising this congruence to a power repeatedly gives, for every positive rational integer $f$,
\[(G + \alpha x_1^{a_1}\Sic{27} \ldots x_m^{a_m})^{p^f} \equiv G^{p^f} + \alpha^{p^f} x_1^{p^f a_1} \ldots x_m^{p^f a_m} \pmod{p}.\]
If the prime ideal $\mathfrak{p}$ divides $(p)$, this congruence is \Pg{106}also valid mod. $\mathfrak{p}$. If in addition $N(\mathfrak{p}) = p^f$, then by the assumption on $G$ the assertion \FR{0-44}{(44)} holds also for the polynomial of at most $(k + 1)$ terms that stands in parentheses here, so \FR{0-44}{(44)} holds in general.

\setcounter{footnote}{0}\PaperStart{30}{§ 29. First type of decomposition laws for rational primes: Decomposition in a quadratic number field}
\SecTitle{§~29.}{First type of \Example{118}decomposition laws for rational primes: Decomposition in a quadratic number field.}

Now that we have established the connection between the rational primes and the prime ideals of an algebraic number field in \Go{\Here-28}{§ 27}, the question of the precise nature of this connection naturally arises. There are three points at issue:

1. How many distinct prime ideals of a particular number field divide a given rational prime $p$?

2. What degree do these prime ideals have?

3. To what power do they divide $p$?

First we mention a very general result on point 3, due to Dedekind:

\emph{The primes that divide the discriminant of the field have this characteristic property: they and only they are divisible by a power of a prime ideal higher than the first. (Cf. \Go{\Here-37}{§§ 36}, \Go{\Here-39}{38}.)}

By contrast, we know extraordinarily little about the answers to 1 and 2. So far we can give a general and exhaustive statement about the number and degree of the prime ideals dividing a given $p$ only for a very special kind of algebraic number field; these fields are completely characterized by a certain property of their “\Example{26}Galois group,” as defined in algebra.\footnote{These are the fields whose generating numbers can be expressed by nested radical signs. The corresponding equations are the so-called algebraically solvable equations with rational coefficients.} Here we meet \emph{two formally quite different types of decomposition laws}, which we will now get to know. For all other fields we have as yet no idea at all, not even a rough one, of what the decomposition laws that hold in them are like.

Before examining the two known kinds, we make a general remark about \emph{Galois extensions}:

Every ideal $\mathfrak{a} = (\alpha_1, \ldots \alpha_r)$ of a field determines a list \Pg{107}of $n$ ideals $\mathfrak{a}^{(i)}$ $(i = 1, \ldots n)$, which arise from $\mathfrak{a}$ by replacing all the numbers in $\mathfrak{a}$ by their conjugates with the same superscript $i$; clearly $\mathfrak{a}^{(i)} = (\alpha_1^{(i)}, \ldots \alpha_r^{(i)})$. These $n$ ideals are the \emph{conjugate ideals} of $\mathfrak{a}$. By Theorem \Go{\Here-th-t-55}{55}, every valid congruence remains valid if we replace all the numbers and ideals in it by their conjugates.

In a Galois extension (\Go{\Here-21}{§ 20}, end), however, we can multiply the conjugate ideals together, since they belong to the same field. Here we have

\AtKey{\Here-th-t-88}\emph{Theorem 88. For every ideal $\mathfrak{a}$ of a Galois extension, we have the principal ideal $(N(\mathfrak{a})) = \mathfrak{a}^{(1)} \cdot \mathfrak{a}^{(2)} \ldots \mathfrak{a}^{(n)}$} (cf. Theorem \Go{\Here-th-t-107}{107}).

For the proof, we introduce a variable $x$ and, with $\mathfrak{a} = (\alpha_1, \ldots \alpha_r)$, form the polynomial $P(x) = \alpha_1 x + \alpha_2 x^2 + \cdots + \alpha_r x^r$, whose coefficient g.c.d. is $= \mathfrak{a}$. The product of the conjugate polynomials
\[f(x) = \prod\limits_{i=1}^{n} (\alpha_1^{(i)} x + \cdots + \alpha_r^{(i)} x^r)\]
is then a polynomial with rational integer coefficients, with g.c.d. $= a$, say, where $a$ is a rational integer. Since $1$ can thus be formed as a linear combination of the coefficients of $\frac{1}{a} f(x)$, the ideal $(a)$ is also the g.c.d. of the coefficients of $f(x)$ as ideals in the number field under consideration. Thus by Theorem \Go{\Here-th-t-87}{87} we have
\[\mathfrak{a}^{(1)} \cdot \mathfrak{a}^{(2)} \ldots \mathfrak{a}^{(n)} = (a).\]
Now conjugate ideals clearly have the same norm. Applying Theorem \Go{\Here-th-t-79}{79}\Sic{29}, we have for every $i$
\[\begin{gathered} N(\mathfrak{a}^{(1)}) \ldots N(\mathfrak{a}^{(n)}) = N(\mathfrak{a}^{(i)})^n = N((a)) = |a|^n \\ N(\mathfrak{a}^{(i)}) = \pm a, \; (N(\mathfrak{a}^{(i)})) = (a) = \mathfrak{a}^{(1)} \ldots \mathfrak{a}^{(n)},\end{gathered}\]
which proves the assertion. This relation justifies the name norm for the number of incongruent numbers mod. $\mathfrak{a}$.

In particular, for a prime ideal of degree $f$ we have
\[p^f = N(\mathfrak{p}) = \mathfrak{p}^{(1)} \ldots \mathfrak{p}^{(n)}.\]

Thus no prime ideals other than the conjugate ones divide $p$, and if $p$ is not divisible by the square of any prime ideal, then among the $\mathfrak{p}^{(1)}, \ldots, \mathfrak{p}^{(n)}$ the equal ones must occur in groups of $f$. So $p$ is the product of the $k = \frac{n}{f}$ distinct ideals among the $n$ conjugate prime ideals $\mathfrak{p}^{(i)}$.

\Pg{108}\emph{Thus if a rational prime $p$ in a Galois extension is a product of $k$ distinct prime ideals, they are conjugate to one another and have the same degree $f = \frac{n}{k}$, which is therefore a divisor of $n$.}

We now turn to the \emph{quadratic number field}, which without loss of generality we can assume to be generated by a root of the equation $x^2 - D = 0$, where $D$ is a (positive or negative) rational integer divisible by no rational square other than $1$. This field $K(\sqrt{D})$ is a Galois extension; its numbers can be put uniquely in the form
\[\alpha = x + y \sqrt{D},\]
where $x, y$ are rational. Here let $\sqrt{D}$ be one of the two values of the root, fixed arbitrarily. Let $\alpha'$ denote the conjugate of $\alpha$,
\[\alpha' = x - y \sqrt{D}, \quad (\alpha')' = \alpha.\]
For $\alpha$ to be integral, it is necessary and sufficient that
\[\alpha + \alpha' \quad \text{and} \quad \alpha \alpha'\]
be integers.

If $2x$ and $x^2 - D y^2$ are integers, then, since $D$ was assumed squarefree, $y$ as well as $x$ can have a denominator of at most $2$. If we set $x = \frac{u}{2}$, $y = \frac{v}{2}$ with rational integers $u, v$, then we must have
\[u^2 - D v^2 \equiv 0 \pmod{4}.\]
If $D \equiv 2$ or $3 \pmod{4}$, then clearly, since a square can be congruent only to $0$ or $1$ mod. $4$, $u, v$ are both even, so $x, y$ are integers. But if $D \equiv 1 \pmod{4}$, it follows that $u \equiv v \pmod{2}$. So we have an integer $\alpha$ in the following cases:

a) for $D \equiv 2, 3 \pmod{4}$: $\alpha = x + y \sqrt{D}$; $x, y$ both integers;

a basis of $K(\sqrt{D})$ is $1, \sqrt{D}$; discriminant $d = 4D$,

b) for $D \equiv 1 \pmod{4}$: $\alpha = g + v \frac{1 + \sqrt{D}}{2}$; $g = \frac{u - v}{2}$ and $v$ integers;

a basis of $K(\sqrt{D})$ is $1, \frac{1 + \sqrt{D}}{2}$; discriminant $d = D$. In every case, then, if $d$ is the discriminant,
\[1, \frac{d + \sqrt{d}}{2} \quad \text{form a basis}.\]

\Pg{109}For these two numbers are integers, and their discriminant is equal to $d$. We now prove the decomposition theorem:

\AtKey{\Here-th-t-89}\emph{Theorem 89. Let $p$ be a rational prime not dividing $d$. Then $p$ decomposes in the field $K(\sqrt{d})$ into two distinct prime ideals $\mathfrak{p}, \mathfrak{p}'$ if the congruence}
\FA{0-45}\[x^2 \equiv d \pmod{4p} \tag{45}\]
\emph{can be solved in rational integers $x$. If it cannot be solved, then $p$ is a prime ideal in $K(\sqrt{d})$.}

For if the prime $p$ not dividing $d$ decomposes in the field $K(\sqrt{d})$, it can decompose only into two prime factors $\mathfrak{p}, \mathfrak{p}'$, which are then of degree 1. By Theorem \Go{\Here-th-t-85}{85}, every integer of $K$ is congruent to a rational number mod. $\mathfrak{p}$, so there is a rational integer $r$ such that
\[r \equiv \frac{d + \sqrt{d}}{2} \pmod{\mathfrak{p}}.\]
From this it follows that
\[\begin{gathered} 2r - d \equiv \sqrt{d} \pmod{2\mathfrak{p}}, \\ (2r - d)^2 \equiv d \pmod{4\mathfrak{p}}.\end{gathered}\]
But this congruence between rational numbers then holds mod. $4p$ as well. So $x = 2r - d$ is a solution of \FR{0-45}{(45)}. The ideal
\[\mathfrak{a} = \left(p, r - \frac{d + \sqrt{d}}{2}\right)\]
is clearly divisible by $\mathfrak{p}$, and
\[\begin{aligned} \mathfrak{a} \cdot \mathfrak{a}' &= \left(p^2, p\left(r - \frac{d + \sqrt{d}}{2}\right), p\left(r - \frac{d - \sqrt{d}}{2}\right), \frac{(2r - d)^2 - d}{4}\right) \\ &= (p)\left(p, r - \frac{d - \sqrt{d}}{2}, r - \frac{d + \sqrt{d}}{2}, \frac{(2r - d)^2 - d}{4p}\right).\end{aligned}\]
But the last ideal factor is $= (1)$, for this ideal contains $p$ and the difference of the second and third numbers, that is, $\sqrt{d}$, so it contains both of the coprime numbers $p, d$. This gives, finally,
\[\mathfrak{p} = \left(p, r - \frac{d + \sqrt{d}}{2}\right); \mathfrak{p}' = \left(p, r - \frac{d - \sqrt{d}}{2}\right).\]
Furthermore, these two prime ideals are distinct, hence coprime, since $(\mathfrak{p}, \mathfrak{p}')$ contains both of the coprime numbers $p, d$.

Conversely, if $x$ is a solution of \FR{0-45}{(45)}, then the number
\[\omega = \frac{x + \sqrt{d}}{2}\]
\Pg{110}is clearly an integer, while $\frac{\omega}{p}$ is not integral, since $\left(\frac{\omega - \omega'}{p}\right)^2 = \frac{d}{p^2}$ is not integral. Since $p$ therefore divides neither $\omega$ nor $\omega'$ but does divide the product $\omega\omega'$, it cannot be a prime ideal. So it decomposes in $K(\sqrt{d})$ into two prime factors, which by the above are distinct.

If, further, $q$ is an odd prime factor of $d$, we find for the ideal
\[\begin{gathered} \mathfrak{q} = \left(q, \frac{d + \sqrt{d}}{2}\right) = \left(q, \frac{-d + \sqrt{d}}{2} + d\right) = \left(q, \frac{d - \sqrt{d}}{2}\right) = \mathfrak{q}' \\ \mathfrak{q}^2 = \mathfrak{q} \cdot \mathfrak{q}' = q\left(q, \frac{d + \sqrt{d}}{2}, \frac{d - \sqrt{d}}{2}, \frac{d(d - 1)}{4q}\right).\end{gathered}\]
But by the definition of the discriminant $d$, $\frac{d(d - 1)}{4q}$ is certainly not divisible by $q$, that is, it is coprime to $q$. Thus $\mathfrak{q}^2 = q$ and $\mathfrak{q}$ is the only prime ideal dividing $q$.

Finally, if $d$ is even, 2 too is the square of a prime ideal, namely the square of $\mathfrak{q} = (2, \sqrt{D})$ for $D \equiv 2 \pmod{4}$ or of $\mathfrak{q} = (2, 1 + \sqrt{D})$ if $D \equiv 3 \pmod{4}$.

If we now bear in mind that by \Go{\Here-15}{§ 14}, and because $d \equiv 0$ or $1 \pmod{4}$, for an odd prime $p$ the solvability of \FR{0-45}{(45)} is equivalent to the solvability of $y^2 \equiv d \pmod{p}$, we can also state these theorems as follows:

\AtKey{\Here-th-t-90}\emph{Theorem 90. If $p$ is an odd prime, then in the quadratic field of discriminant $d$ we have the following decomposition:}

\emph{$p$ decomposes into two distinct factors of degree 1 if $\left(\frac{d}{p}\right) = +1$;}

\emph{$p$ decomposes into two equal factors of degree 1 if $\left(\frac{d}{p}\right) = 0$;}

\emph{$p$ is itself a prime ideal (of degree 2) if $\left(\frac{d}{p}\right) = -1$.} \emph{The prime 2 decomposes into two distinct factors if $d$ is odd and a quadratic residue mod. 8; 2 is itself a prime ideal if $d$ is odd and is a non-residue mod. 8; if $d$ is even, 2 becomes a square.}

\setcounter{footnote}{0}\PaperStart{31}{§ 30. Second type of decomposition laws for rational primes: Decomposition in the field K(e²πi/m)}
\SecTitle{§~30.}{Second type of decomposition laws for rational primes: Decomposition in the field $K\left(e^{\frac{2\pi i}{m}}\right)$.}

We now study the fields of the $m$\textsuperscript{th} roots of unity, where $m$ is a rational integer $> 2$. The $m$\textsuperscript{th} roots of unity \Pg{111}are the $m$ roots of $x^m - 1 = 0$, so they are algebraic integers. The \emph{primitive $m$\textsuperscript{th} roots of unity} are the $\varphi(m)$ numbers $e^{\frac{2\pi i a}{m}}$, where $(a, m) = 1$; they are not also roots of unity of lower order. If we form
\[g(x) = \prod\limits_{k=1}^{m-1}(x^k - 1),\]
then a root of $g(x)$ is also a root of $f(x) = x^m - 1$ if and only if it is a nonprimitive $m$\textsuperscript{th} root of unity. Consequently
\[F(x) = \frac{x^m - 1}{d(x)}, \quad \text{where} \quad d(x) = (f(x), g(x)),\]
is a polynomial with rational integer coefficients whose roots are precisely the $\varphi(m)$ primitive $m$\textsuperscript{th} roots of unity. Finally, since among the primitive $m$\textsuperscript{th} roots of unity each is a power of every other, the \emph{field $K\left(e^{\frac{2\pi i}{m}}\right)$ is a \Example{27}Galois number field,} with degree $h \leq \varphi(m)$. (We do not need in this section that the degree is exactly $= \varphi(m)$, and hence that $F(x)$ is irreducible. This will come out as a by-product in \Go{\Here-44}{§ 43}.)

We put $\zeta = e^{\frac{2\pi i}{m}}$ and recall that, by the proof of Theorem \Go{\Here-th-t-64}{64}, all integers of $k(\zeta)$ can be represented uniquely in the form
\[\omega \equiv r_0 + r_1\zeta + \cdots + r_{h-1}\Sic{30}\zeta^{h-1},\]
where the $r_i$ are rational numbers whose denominators divide a fixed integer $D$, the discriminant of $F(x)$.

Now let $p$ be a rational prime not dividing $D$, and choose $D'$ so that $D'D \equiv 1 \pmod{p}$. We then see that in every residue class mod. $p$ in $k(\zeta)$ there are numbers for which $r_0, r_1, \ldots$ are all \emph{rational integers}, for every integer $\omega$ satisfies
\[\omega \equiv DD'\omega \pmod{p},\]
and by the above the $DD'r_i$ are rational integers. This means we need not first construct a basis of the field to study $p$.

\emph{Lemma}: If the prime $p$ does not divide $D \cdot m$, then for every integer $\omega$ of the field $K(\zeta)$ we have
\[\omega^{p^f} \equiv \omega \pmod{p}.\]
Here $f$ is the smallest positive exponent such that $p^f \equiv 1 \pmod{m}$.

\Pg{112}For the proof, suppose $\omega$ has been chosen in its residue class so that
\[\omega = a_0 + a_1\zeta + \cdots + a_{h-1}\zeta^{h-1}\]
with \emph{rational integers} $a_i$. Then for the integral polynomial in $k(1)$
\[Q(x) = a_0 + a_1x + \cdots + a_{h-1}x^{h-1}\]
we infer from \FR{0-44}{(44)} the congruence between functions
\[Q(x)^p \equiv Q(x^p) \pmod{p}, \quad \text{in general} \quad Q(x)^{p^f} \equiv Q(x^{p^f}) \pmod{p}.\]
This congruence between functions becomes a valid congruence between numbers if we replace $x$ by the algebraic integer $\zeta$, and that proves the lemma.

\AtKey{\Here-th-t-91}\emph{Theorem 91. If the prime $p$ does not divide $D \cdot m$, then in $K(\zeta)$ it is not divisible by the square of a prime ideal.}

For if, say, $\mathfrak{p}^2/p$, choose an integer $\omega$ divisible by $\mathfrak{p}$ but not by $\mathfrak{p}^2$. The lemma gives
\[\omega^{p^f} \equiv \omega \pmod{\mathfrak{p}^2},\]
that is, because $p^f \geq 2$ and hence $\omega^{p^f} \equiv 0 \pmod{\mathfrak{p}^2}$,
\[\omega \equiv 0 \pmod{\mathfrak{p}^2},\]
contrary to the assumption.

\AtKey{\Here-th-t-92}\emph{Theorem 92. If the prime $p$ does not divide $D \cdot m$ and $f$ is the smallest positive exponent such that $p^f \equiv 1 \pmod{m}$, then $p$ decomposes in the field $K(\zeta)$ into exactly $e = \frac{h}{f}$ distinct prime factors. Each has degree $f$.}

For let $\mathfrak{p}$ be a prime factor of $p$ of degree $f_1$. Then by \FR{0-43b}{(43)} we have, for every integer $\omega$ in $K(\zeta)$,
\FA{0-46}\[\omega^{p^{f_1}} \equiv \omega \pmod{\mathfrak{p}}, \tag{46}\]
and $f_1$ is the smallest value for which this congruence holds for every integer $\omega$. So by the lemma $f_1 \leq f$. On the other hand, \FR{0-46}{(46)} for $\omega = \zeta$ gives
\[\zeta^{p^{f_1}} \equiv \zeta \pmod{\mathfrak{p}}.\]
Here we must have $p^{f_1} \equiv 1 \pmod{m}$, for otherwise $\zeta^{p^{f_1}}$ would be a primitive $m$\textsuperscript{th} root of unity distinct from $\zeta$, and $\zeta^{p^{f_1}} - \zeta$ would then be a factor of the discriminant $D$ of $F(x)$, and $\mathfrak{p}$ a divisor of $D$, contrary to the hypothesis.

But from $p^{f_1} \equiv 1 \pmod{m}$ and $f_1 \leq f$ we get, by the definition of $f$, the equation $f_1 = f$.

\Pg{113}Since by Theorem \Go{\Here-th-t-91}{91} the conjugate prime ideals divide $p$ only to the first power, the remark in \Go{\Here-30}{§ 29} shows that $p$ decomposes into exactly $\frac{h}{f}$ factors. This proves everything.

Thus the field $K(\zeta)$ is closely related to the group of residue classes mod. $m$ in the field $k(1)$. \emph{Primes that belong to the same residue class mod. $m$ decompose in $K(\zeta)$ in exactly the same way} --- apart from finitely many exceptions. Later, in \Go{\Here-44}{§ 43}, we will also show that the field $K(\zeta)$ has degree $\varphi(m)$, the same as the order of the group $\mathfrak{R}(m)$ in $k(1)$. Finally, we mention without proof that the so-called Galois group of $K(\zeta)$ is isomorphic to the group $\mathfrak{R}(m)$.

For these reasons $K(\zeta)$ is called a \textbf{class field,} belonging to the division of the rational numbers into residue classes mod. $m$.

Now, as the theory of cyclotomy tells us, $K(\zeta)$ contains one or more quadratic fields, and every quadratic field, in turn, is contained in some $K(\zeta)$. It then turns out that from the decomposition laws in $K(\zeta)$ we can deduce those in each subfield, and so for quadratic fields we get a quite different decomposition law from the one we found in the \Go{\Here-30}{preceding section}. Comparing the two then gives the proof of the \emph{quadratic reciprocity law} mentioned in \Go{\Here-17}{§ 16}.\footnote{The idea behind this most transparent proof of the quadratic reciprocity law is due to \emph{Kronecker}. Cf., for example, the account of this proof in \emph{Hilbert's} Bericht über die Theorie der algebraischen Zahlkörper, § 122. This book does not give the proof. The field $K(\sqrt{-3})$ of the third roots of unity, in which both forms of the decomposition law hold, shows in principle what the connection is.}

\setcounter{footnote}{0}\PaperStart{32}{§ 31. Fractional ideals}
\SecTitle{§~31.}{\Example{34}Fractional ideals.}

We now introduce fractional ideals, systems of numbers that may also contain nonintegral numbers of the field and that, when they contain only integers, agree with the ideals we have had so far.

\emph{From now on, a system $S$ of integral or fractional numbers of the field is called an ideal if}

1. \emph{along with $\alpha$ and $\beta$, the number $\lambda\alpha + \mu\beta$ belongs to $S$ for arbitrary integers $\lambda, \mu$ of $K$,}

2. \emph{there is a fixed integer $\nu$ different from $0$ such that the product $\nu \times$ any number in $S$ is integral.}

\Pg{114}Ideals that contain only integers will be called \textbf{integral ideals}, and the others \textbf{fractional ideals.} Two ideals are called equal if they contain exactly the same numbers.

\AtKey{\Here-th-t-93}\emph{Theorem 93. Every ideal $\mathfrak{g}$ is the range of values of a linear form}
\[\xi_1\varrho_1 + \cdots + \xi_r\varrho_r,\]
\emph{where $\varrho_1, \ldots \varrho_r$ are certain integral or fractional numbers in $\mathfrak{g}$\Sic{31}, while the $\xi_i$ run through all integers of $K$. We write $\mathfrak{g} = (\varrho_1, \ldots \varrho_r)$.}

Let $\nu$ be chosen for $\mathfrak{g}$ as in 2. All the products of $\nu$ with the numbers in $\mathfrak{g}$ clearly form an integral ideal $\mathfrak{a} = (\alpha_1, \ldots \alpha_r)$, and then $\mathfrak{g} = \left(\frac{\alpha_1}{\nu}, \ldots \frac{\alpha_r}{\nu}\right)$.

If $\alpha_1, \ldots \alpha_n$ is a basis of the integral ideal $\mathfrak{a}$, then $\frac{\alpha_1}{\nu}, \ldots \frac{\alpha_n}{\nu}$\Sic{33} is clearly a basis of $\mathfrak{g}$ if we again view $\mathfrak{g}$ as an infinite Abelian group.

We define the product of two ideals $\mathfrak{g} = (\gamma_1, \ldots \gamma_r)$, $\mathfrak{r} = (\varrho_1, \ldots \varrho_s)$ as for integral ideals:
\[\mathfrak{g} \cdot \mathfrak{r} = (\ldots, \gamma_i\varrho_k, \ldots),\]
and this multiplication is again commutative and associative. Every ideal $\mathfrak{g} \neq (0)$ can be made into an integral ideal by multiplying it by a suitable integral ideal $(\nu)$, and consequently it can also be made into a principal ideal $(\omega)$ by multiplying it by a suitable integral ideal.

\emph{From $\mathfrak{g}\mathfrak{x} = \mathfrak{g}\mathfrak{y}$ it follows that $\mathfrak{x} = \mathfrak{y}$, if $\mathfrak{g} \neq (0)$.}

The proof is the same, word for word, as for Theorem \Go{\Here-th-t-68}{68}.

\emph{If $\mathfrak{g}_1, \mathfrak{g}_2$ are arbitrary ideals, $\mathfrak{g}_1 \neq (0)$, then there is exactly one $\mathfrak{x}$ such that}
\[\mathfrak{g}_1\mathfrak{x} = \mathfrak{g}_2.\]
\emph{We write $\mathfrak{x} = \frac{\mathfrak{g}_2}{\mathfrak{g}_1}$ and call $\mathfrak{x}$ the \textbf{quotient} of $\mathfrak{g}_2$ and $\mathfrak{g}_1$; it is thus to have a meaning only for $\mathfrak{g}_1 \neq (0)$.}

For choose $\mathfrak{a} \neq (0)$ so that $\mathfrak{a}\mathfrak{g}_1 = (\omega)$ is a principal ideal, so $\omega \neq 0$, and set, if $\mathfrak{a}\mathfrak{g}_2 = (\varrho_1, \ldots \varrho_r)$,
\[\mathfrak{x} = \left(\frac{\varrho_1}{\omega}, \ldots \frac{\varrho_r}{\omega}\right).\]
Then we do in fact have $\mathfrak{a}\mathfrak{g}_2 = (\omega)\mathfrak{x} = \mathfrak{a}\mathfrak{g}_1\mathfrak{x}$, $\mathfrak{g}_2 = \mathfrak{g}_1\mathfrak{x}$, and by what precedes $\mathfrak{x}$ is uniquely determined.

The equation $\frac{\mathfrak{a}}{\mathfrak{b}} = \frac{\mathfrak{c}}{\mathfrak{d}}$ is therefore completely equivalent to $\mathfrak{a}\mathfrak{d} = \mathfrak{b}\mathfrak{c}$. In particular, for every ideal $\mathfrak{m} \neq (0)$ \Pg{115}we have
\[\frac{\mathfrak{a}}{\mathfrak{b}} = \frac{\mathfrak{a}\mathfrak{m}}{\mathfrak{b}\mathfrak{m}}, \quad \frac{\mathfrak{a}}{(1)} = \mathfrak{a}, \quad \frac{\mathfrak{m}}{\mathfrak{m}} = (1).\]
Every ideal can therefore be represented as a quotient of coprime integral ideals, which, as with numbers, we call the numerator and denominator ideals. In particular, every fractional principal ideal $\omega$ can also be represented as a quotient of integral ideals, and, again dropping the parentheses, we express this by an equation
\[\omega = \frac{\mathfrak{a}}{\mathfrak{b}}.\]

For fractional ideals too, we will speak of \textbf{divisibility}, taking “$\mathfrak{a}/\mathfrak{b}$” or “$\mathfrak{a}$ divides $\mathfrak{b}$” to mean that $\frac{\mathfrak{b}}{\mathfrak{a}}$ is an integral ideal. If $\mathfrak{a}$ and $\mathfrak{b}$ are integral ideals, this definition agrees with the earlier definition of divisibility.

A number $\omega$ accordingly belongs to an ideal $\mathfrak{g}$ if and only if $(\omega)$ is divisible by $\mathfrak{g}$, that is, if $\omega$ has a decomposition
\[(\omega) = \mathfrak{m} \cdot \mathfrak{g}\]
with an integral ideal $\mathfrak{m}$.

So the number $1$ belongs to all and only those ideals that are the reciprocal of an integral ideal $\mathfrak{a}$, that is, equal to $\frac{(1)}{\mathfrak{a}}$.

If an ideal $\mathfrak{g}$ is represented as a quotient of two coprime integral ideals $\mathfrak{a}$ and $\mathfrak{b}$, we define the \textbf{norm of $\mathfrak{g}$:}
\[N(\mathfrak{g}) = \frac{N(\mathfrak{a})}{N(\mathfrak{b})}, \quad \text{if} \quad \mathfrak{g} = \frac{\mathfrak{a}}{\mathfrak{b}}.\]
This equation remains valid when $\mathfrak{a}, \mathfrak{b}$ are not coprime, or even when they are fractional ideals. And again
\[N(\mathfrak{g}_1 \cdot \mathfrak{g}_2) = N(\mathfrak{g}_1) \cdot N(\mathfrak{g}_2).\]
The relation between basis and norm is again as follows:

\emph{If $\alpha_1, \ldots \alpha_n$ is a basis of $\mathfrak{g}$, then}
\FA{0-47}\[N(\mathfrak{g}) = \left|\frac{\Delta(\alpha_1, \ldots \alpha_n)}{\sqrt{d}}\right|. \tag{47}\]
For let the integer $\nu \neq 0$ be chosen so that $\nu\mathfrak{g}$ is an integral ideal $\mathfrak{b}$ with basis $\beta_1, \ldots \beta_n$. Then $\frac{\beta_1}{\nu}, \ldots \frac{\beta_n}{\nu}$ is a basis of $\mathfrak{g}$, and
\[N(\mathfrak{g}) = \frac{N(\mathfrak{b})}{|N(\nu)|} =\Sic{34} \left|\frac{\Delta(\beta_1, \ldots \beta_n)}{|N(\nu)|\sqrt{d}}\right| = \left|\frac{\Delta\left(\frac{\beta_1}{\nu}, \ldots \frac{\beta_n}{\nu}\right)}{\sqrt{d}}\right|.\]

\setcounter{footnote}{0}\PaperStart{33}{§ 32. Minkowski's theorem on linear forms}
\SecTitle{\Pg{116}§~32.}{Minkowski's theorem on linear forms.}

In the further development of the theory of algebraic numbers, the concept of size now again plays an essential role. Up to now, by contrast, everything rested on the concept of divisibility and on formal algebraic processes. Here the most important tool is a theorem on solving linear inequalities in rational integers, which goes back to \emph{Dirichlet} and was then considerably extended and sharpened by \emph{Minkowski}. This theorem and its proof are quite independent of the preceding theories. It reads as follows:

\AtKey{\Here-th-t-94}\emph{Theorem 94. Let there be given $n$ homogeneous linear expressions}
\[L_p(x) = \sum\limits_{q=1}^{n} a_{pq}x_q \qquad (p = 1, 2 \ldots n)\]
\emph{with real coefficients $a_{pq}$ whose determinant $D = |a_{pq}|$ is nonzero, and $n$ positive quantities $\varkappa_1, \ldots \varkappa_n$ for which}
\[\varkappa_1 \cdot \varkappa_2 \ldots \varkappa_n \geq |D|.\]
\emph{Then there are always $n$ rational integers $x_1, \ldots x_n$, not all equal to $0$, such that}
\FA{0-48}\[|L_p(x)| \leq \varkappa_p. \qquad (p = 1, \ldots n). \tag{48}\]

Following Minkowski's approach from the geometry of numbers, we begin the proof by asking the question the other way round: What follows about the quantities $\varkappa$ if the $n$ inequalities \FR{0-48}{(48)} have no solution in rational integers $x_q \neq 0$? We show that in that case we must have $\varkappa_1 \cdot \varkappa_2 \ldots \varkappa_n < |D|$.

For this purpose we consider, in $n$-dimensional space with Cartesian coordinates $x_1, \ldots x_n$, the parallelotope
\[|L_p(x)| \leq \frac{\varkappa_p}{2} \qquad (p = 1, 2 \ldots n),\]
and imagine translating it successively so that its center, that is, the point $0, \ldots 0$, comes to lie on every lattice point $g_1, \ldots g_n$, where the $g_i$ run through all rational integers. This gives the infinitely many parallelotopes $\Pi_{g_1, \ldots g_n}$
\[|L_p(x - g)| \leq \frac{\varkappa_p}{2}. \qquad (p = 1, \ldots n).\]
No two of them have a point in common if \FR{0-48}{(48)} has \Pg{117}no solution. For if a point $(x)$ belongs to both parallelotopes $\Pi_{g_1, \ldots g_n}$ and $\Pi_{g_1', \ldots g_n'}$, then from
\[-\frac{\varkappa_p}{2} \leq L_p(x - g) \leq \frac{\varkappa_p}{2}\]
and
\[-\frac{\varkappa_p}{2} \leq L_p(x - g') \leq \frac{\varkappa_p}{2}\]
we get by subtraction
\[|L_p(g - g')| \leq \varkappa_p;\]
that is, \FR{0-48}{(48)} would have the solution $x_q = g_q - g_q'$.

It follows that the sum of the volumes of all $\Pi$ contained in a given square $|x_q| \leq L$ $(q = 1, 2 \ldots n)$ must be less than the volume $(2L)^n$ of that square, which gives the assertion at once. To see this, first let $c$ be a number such that the coordinates of all points of the original figure $\Pi_{0 \ldots 0}$ are all $\leq c$ in absolute value. Then at any rate all the $\Pi_{g_1, \ldots g_n}$ for which
\[|g_q| \leq L \qquad (q = 1, \ldots n)\]
lie in the square $|x_q| \leq L + c$. For from $|L_p(x - g)| \leq \frac{\varkappa_p}{2}$ and $|g_q| \leq L$ it follows that $|x_q| = |x_q - g_q + g_q| \leq |x_q - g_q| + |g_q| \leq c + L$. So if $L$ is a positive rational integer, there are $(2L + 1)^n$ such $\Pi_{g_1 \ldots g_n}$, and their total volume is
\[(2L + 1)^n J < (2L + 2c)^n,\]
where $J$ is the volume of a single $\Pi$. Dividing by $L^n$ and passing to $\lim L = \infty$ gives
\[J \leq 1.\]
On the other hand,
\[J = \underset{|L_p(x)| \leq \frac{\varkappa_p}{2}}{\int \cdots \int} dx_1 \ldots dx_n = \frac{1}{|D|} \underset{|y_p| \leq \frac{\varkappa_p}{2}}{\int \cdots \int} dy_1 \ldots dy_n = \frac{\varkappa_1 \varkappa_2 \ldots \varkappa_n}{|D|}.\]
So if the inequalities have no solution in integers other than $0, \ldots 0$, then $\varkappa_1 \ldots \varkappa_n \leq |D|$. But this assertion must have the sign $<$. For if the inequalities have no solution for the values $\varkappa_1, \ldots \varkappa_n$, then by continuity they have no solution for larger values of the $\varkappa$ sufficiently close to these. Their product must therefore still be $\leq |D|$, so the product of the original $\varkappa$ must be $< |D|$.

But this proves that if the product of the $\varkappa$ is equal to $|D|$ or greater, the inequalities \FR{0-48}{(48)} must have a solution in integers.

\Pg{118}Later we will take the $L_p(x)$ to be the conjugates of a linear form, so we must allow complex coefficients as well. For this case a slight reformulation of the preceding theorem gives

\AtKey{\Here-th-t-95}\emph{Theorem 95. Let $n$ linear forms $L_p(x) = \sum\limits_{q=1}^{n} a_{pq} x_q$ $(p = 1, \ldots n)$ with real or complex coefficients be given, with determinant $D \neq 0$. But if one of the forms is not real, the $L_p(x)$ must always include its complex conjugate. Finally, let $\varkappa_1, \ldots \varkappa_n$ be positive quantities such that $\varkappa_\alpha = \varkappa_\beta$ whenever the forms $L_\alpha(x)$ and $L_\beta(x)$ are complex conjugates. Then there are rational integers $x_q$, not all zero, such that}
\[|L_p(x)| \leq \varkappa_p \qquad (p = 1, \ldots n)\]
\emph{if}
\[\varkappa_1 \cdot \varkappa_2 \ldots \varkappa_n \geq |D|.\]

For the proof, we replace the system $L_p(x)$ by the system of real forms $L'(x)$ that we get by taking the real and imaginary parts of the $L_p(x)$ separately. We take $L_p'(x) = L_p(x)$ if $L_p(x)$ is a real form. If instead $L_\alpha(x)$ and $L_\beta(x)$ are complex conjugates, and say $\alpha < \beta$, we set
\[L_\alpha'(x) = \frac{L_\alpha(x) + L_\beta(x)}{2}, \quad L_\beta'(x) = \frac{L_\alpha(x) - L_\beta(x)}{2i}\]
and at the same time define
\[\varkappa_\alpha' = \varkappa_\beta' = \frac{\varkappa_\alpha}{\sqrt{2}},\]
but
\[\varkappa_p' = \varkappa_p\]
in the first case.

Now the real system of forms $L'$ clearly has a determinant $D'$ with
\[|D'| = 2^{-r_2} |D|,\]
where $r_2$ denotes the number of pairs of complex conjugate forms among the $L_p(x)$. Since, then, $\varkappa_1' \ldots \varkappa_n' \geq |D'|$, there are rational integers $x_q$, not all $0$, such that
\[|L_p'(x)| \leq \varkappa_p' \qquad (p = 1, \ldots n).\]
Now for a nonreal form $L_\alpha(x)$ we have
\[|L_\alpha(x)|^2 = L_\alpha'^2(x) + L_\beta'^2(x) \leq \varkappa_\alpha'^2 + \varkappa_\beta'^2 = \varkappa_\alpha^2,\]
from which the theorem follows.

\setcounter{footnote}{0}\PaperStart{34}{§ 33. Ideal classes and the class group. Ideal numbers}
\SecTitle{\Pg{119}§~33.}{\Example{52}Ideal classes and the class group. Ideal numbers.}

We can now take up the problem we posed at the beginning of ideal theory in \Go{\Here-24}{§ 23}: can all ideals always be represented in the way described there by numbers that may belong to other fields? To do this we introduce a notion of equivalence, and with it a division of all ideals of $K$ into classes, by the following

\emph{Definition: Two integral or fractional ideals $\mathfrak{a}, \mathfrak{b}$ are called \textbf{equivalent,} in symbols}
\[\mathfrak{a} \sim \mathfrak{b},\]
\emph{if they differ only by a principal ideal factor, that is, if there is an (integral or fractional) principal ideal $(\omega) \neq (0)$ such that}
\[\mathfrak{a} = \omega \cdot \mathfrak{b}.\]

This notion of equivalence has the following properties:

1. $\mathfrak{a} \sim \mathfrak{a}$.

2. From $\mathfrak{a} \sim \mathfrak{b}$ it follows that $\mathfrak{b} \sim \mathfrak{a}$.

3. From $\mathfrak{a} \sim \mathfrak{b}$ and $\mathfrak{b} \sim \mathfrak{c}$ it follows that $\mathfrak{a} \sim \mathfrak{c}$.

4. From $\mathfrak{a} \sim \mathfrak{b}$ it follows that $\mathfrak{a}\mathfrak{c} \sim \mathfrak{b}\mathfrak{c}$, and if $\mathfrak{c} \neq (0)$, the converse also holds.

All ideals equivalent to a fixed $\mathfrak{a}$ together form an \textbf{ideal class.} In particular, all principal ideals $(\neq 0)$ are equivalent to one another. They form the \textbf{\Example{45}principal class.}

By 4 we can at once make these classes into an Abelian group. For if $\mathfrak{a}, \mathfrak{b}$ are any ideals from the classes $A, B$, respectively, then by 4 the product $\mathfrak{a} \cdot \mathfrak{b}$ belongs to a class determined by $A, B$ alone, independent of the choice of $\mathfrak{a}$ and $\mathfrak{b}$ within their classes. We denote the class of $\mathfrak{a}\mathfrak{b}$ by $AB$ and have thus defined a composition of ideal classes under which they form a (finite or infinite) Abelian group, the \textbf{class group of the field $\boldsymbol{K}$.} The unit element here is the principal class.

Passing from ideals to ideal classes corresponds exactly to passing from numbers to residue classes for a modulus. For all the integral and fractional ideals of $K$ that are $\neq (0)$ clearly form an infinite Abelian group under composition by ordinary multiplication. (In the sense of \Go{\Here-12}{§ 11} it has a basis of infinitely many elements, namely all the prime ideals.) This group $\mathfrak{M}$ contains as a subgroup the group of all principal ideals $(\neq 0)$, which we denote by $\mathfrak{H}$. \Pg{120}\emph{And the class group defined above is clearly the factor group $\mathfrak{M}/\mathfrak{H}$.} Its elements, after all, are the distinct “rows” or cosets, each consisting of all the ideals that differ only by an element of $\mathfrak{H}$, that is, by a principal ideal as a factor.

It is one of the main problems of higher arithmetic to study the finer structure of this class group. It plays an essential part in almost every statement about the numbers in $K$. Yet for general fields we still know extremely little about it. We state the most important general fact in the following theorem:

\AtKey{\Here-th-t-96}\emph{Theorem 96. In each ideal class of $K$ there is an integral ideal whose norm is $\leq |\sqrt{d}|$. The number of ideal classes of $K$ is therefore finite.}

For let $\mathfrak{a}$ be an integral ideal in the class $B^{-1}$, where $B$ is any given class. If $\alpha_1, \ldots \alpha_n$ is a basis of $\mathfrak{a}$, then by Theorem \Go{\Here-th-t-95}{95} there are rational integers $x_1, \ldots x_n$, not all zero, such that
\[|\omega^{(i)}| = \left|\sum\limits_{k=1}^{n} \alpha_k^{(i)} x_k\right| \leq |\sqrt[n]{\Delta}| \qquad (i = 1, \ldots n),\]
where $\Delta = \Delta(\alpha_1, \ldots \alpha_n) = N(\mathfrak{a})\sqrt{d}$ is the determinant of the $\alpha_k^{(i)}$. Thus for the product of these conjugates $\omega^{(i)}$ we have
\FA{0-49}\[|N(\omega)| \leq |\Delta| = N(\mathfrak{a}) |\sqrt{d}|. \tag{49}\]
Now by definition $\omega$ is a nonzero integer divisible by $\mathfrak{a}$, so it has a decomposition
\[\omega = \mathfrak{a} \cdot \mathfrak{b},\]
where $\mathfrak{b}$ is a certain integral ideal different from $0$ that clearly lies in the class reciprocal to $B^{-1}$, namely $B$, since after all $\mathfrak{a}\mathfrak{b} \sim (1)$. Then \FR{0-49}{(49)} gives
\FA{0-50}\[|N(\mathfrak{b})| \leq |\sqrt{d}|, \tag{50}\]
which proves the first part.

Now there are only finitely many integral ideals whose norm has a given value $z$, for by \FR{0-42}{(42)} in \Go{\Here-28}{§ 27} they must be divisors of the ideal $(z)$. Consequently there are also only finitely many integral ideals whose norm lies below a given bound, since norms are rational integers. So there are only \Pg{121}finitely many integral ideals $\mathfrak{b}$ satisfying \FR{0-50}{(50)}, and hence the number of distinct ideal classes in $K$ is finite.

From now on, let $\mathbf{h}$ denote this \textbf{class number}. As an immediate consequence of the finiteness of $h$, Theorem \Go{\Here-th-t-21}{21} gives:

\AtKey{\Here-th-t-97}\emph{Theorem 97. The $h$\textsuperscript{th} power of every ideal in $K$ is a principal ideal.}

And with this we can at last prove the assertion made in \Go{\Here-25}{§ 24}:

\AtKey{\Here-th-t-98}\emph{Theorem 98. For each ideal $\mathfrak{a}$ of $K$ there is a number $\Alpha$, which in general does not belong to the field $K$, such that the numbers in $\mathfrak{a}$ are identical to those numbers of the field $K$ that are divisible by $\Alpha$.}

For by Theorem \Go{\Here-th-t-97}{97}, $\mathfrak{a}^h$ is equal to a principal ideal $(\omega)$. The number $\Alpha = \sqrt[h]{\omega}$ then has the asserted property. For if $\alpha$ is a number in $\mathfrak{a}$, then $\alpha^h$ belongs to $\mathfrak{a}^h$, so $\frac{\alpha^h}{\omega}$ is integral, and hence so is $\frac{\alpha}{\sqrt[h]{\omega}} = \frac{\alpha}{\Alpha}$.

Conversely, if $\alpha$ is a number of the field such that $\frac{\alpha}{\Alpha}$ is integral, then $\frac{\alpha^h}{\omega}$ is integral, that is, $\frac{\alpha^h}{\mathfrak{a}^h}$ is an integral ideal. By the fundamental theorem $\frac{\alpha}{\mathfrak{a}}$ is therefore also an integral ideal, that is, $\alpha$ belongs to $\mathfrak{a}$.

Now because the ideal classes form a group, the numbers $\Alpha$ needed to represent all ideals of the field $K$ can be chosen so that they all lie in one field of relative degree $h$ over $K$, as follows:

As a finite Abelian group, the class group has a basis if $h > 1$, say the classes $B_1, \ldots B_m$ of orders $c_1, \ldots c_m$, respectively.\Sic{36} If we choose an ideal $\mathfrak{b}_q (q = 1, \ldots m)$ from each of these classes, then by the definition of a basis every ideal $\mathfrak{a}$ of the field is equivalent to exactly one product of powers
\FA{0-51}\[\mathfrak{b}_1^{x_1} \ldots \mathfrak{b}_m^{x_m}. \qquad (0 \leq x_q < c_q;\ q = 1, \ldots m). \tag{51}\]
That is, we get all ideals $\mathfrak{g}$ (integral and fractional) exactly once if in
\FA{0-52}\[\mathfrak{g} = \varrho \mathfrak{b}_1^{x_1} \ldots \mathfrak{b}_m^{x_m} \tag{52}\]
we let the number $\varrho$ run through all mutually nonassociated numbers of the field and the $x_q$ through all rational integers subject to \FR{0-51}{(51)}. So if by Theorem \Go{\Here-th-t-98}{98} we find for each $\mathfrak{b}_q$ the number $\Beta_q$, where
\[\Beta_q = \sqrt[c_q]{\beta_q}, \qquad \mathfrak{b}_q^{c_q} = (\beta_q),\]
\Pg{122}then to each $\mathfrak{g}$ of the form \FR{0-52}{(52)} there is clearly assigned the number
\FA{0-53}\[\Gamma = \varrho \Beta_1^{x_1} \ldots \Beta_m^{x_m} \tag{53}\]
in such a way that the numbers in $\mathfrak{g}$ are identical to those numbers of the field that are divisible by this $\Gamma$. If we let $\varrho$ in this expression \FR{0-53}{(53)} run through all numbers of the field, including the associated ones, we get what is called a \textbf{\Example{101}system of ideal numbers for $\mathbf{K}$}. It splits into $h$ classes of ideal numbers, corresponding to the ideal classes. Each class contains the numbers \FR{0-53}{(53)} with the same system of exponents $x_q$, and the set of all numbers of the same class (including 0) is closed under addition and subtraction, while the set of all ideal numbers that are $\neq 0$ is closed under multiplication and division. In this system every ideal of $K$ can be represented by an actual number in the sense of Theorem \Go{\Here-th-t-98}{98}.

This representation has acquired particular importance for more recent investigations in analytic number theory. Let us add explicitly that the number field $K(\Beta_1, \ldots \Beta_m)$, which has relative degree $h$ with respect to $K$, is in general \emph{not} identical to the so-called \Example{47}Hilbert class field of $K$.

\setcounter{footnote}{0}\PaperStart{35}{§ 34. Units. Upper bound for the number of fundamental units}
\SecTitle{§~34.}{Units. Upper bound for the number of fundamental units.}

In this section and the next we will get a complete picture of the units in a field $K$ by proving \emph{Dirichlet}'s fundamental theorem, which we state below. The existence, in general, of infinitely many units in $K$ is, besides the need to introduce the concept of an ideal, the second essential feature distinguishing the higher algebraic number fields from the field of rational numbers.

First, the set of all units of the field $K$ clearly forms an Abelian group under composition by multiplication. Let $\mathfrak{E}$ be this group of all units in $K$. It contains as a subgroup the group $\mathfrak{W}$ of all roots of unity in $K$, which has at least two elements, namely $\pm 1$.

\emph{Lemma} a): There are at most finitely many integers in $K$ whose absolute values, together with those of all their conjugates, do not exceed a given constant. If all conjugates of an integer in $K$ have absolute value 1, it is a root of unity.

\Pg{123}For if, for an integer $\alpha$ in $K$, we have the inequalities $|\alpha^{(i)}| \leq C$ for $i = 1, 2 \ldots n$, then we at once get an upper bound on the absolute values of the elementary symmetric functions of the $\alpha^{(i)}$ that depends only on $C$ and $n$. But these functions take rational integer values and are the coefficients of the $n$\textsuperscript{th}-degree equation with roots $\alpha^{(i)}$. So there are only finitely many possibilities for these coefficients, and hence only finitely many equations of the $n$\textsuperscript{th} degree whose roots are integers and at the same time all $\leq C$.

If, further, $\alpha$ is an integer in $K$ and $|\alpha^{(i)}| = 1$ for $i = 1, \ldots n$, the same holds for all the infinitely many powers $\alpha^q (q = 1, 2 \ldots)$. By what we just proved they cannot all be distinct, so some power $\alpha^q = 1$, and $\alpha$ is therefore a root of unity.

\AtKey{\Here-th-t-99}\emph{Theorem 99. The group $\mathfrak{W}$ of all roots of unity in $K$ is finite, and is in fact a cyclic group of order $w \geq 2$.}

For since all roots of unity together with all their conjugates have absolute value 1, the first assertion follows from the lemma. Furthermore, if $p$ is a prime dividing the order of $\mathfrak{W}$, then the number of solutions of $x^p = 1$ is equal to $p^1$, so by Theorem \Go{\Here-th-t-28}{28} the basis number belonging to $p$ in $\mathfrak{W}$ is 1, and the group is therefore cyclic.

To go further, we introduce a particular numbering of the conjugate fields $K^{(p)}$. Let $\vartheta$ be a generating number of the field $K$, and suppose that of the $n$ conjugates
\[\vartheta^{(1)}, \vartheta^{(2)} \ldots \vartheta^{(r_1)} \text{ are real},\]
and that the remaining $2r_2$ of the $\vartheta^{(p)}$ are not real, with
\[\vartheta^{(p + r_2)} \text{ is the complex conjugate of } \vartheta^{(p)} \text{ for } p = r_1 + 1, \ldots r_1 + r_2.\]
By \Go{\Here-20}{§ 19} this numbering carries over to the conjugates of all numbers in $K$, so for every number $\alpha$ of $K$ we have
\FA{0-54}\[\begin{aligned}{}&\alpha^{(1)}, \ldots \alpha^{(r_1)} \text{ are real} \\ &|\alpha^{(p + r_2)}| = |\alpha^{(p)}| \quad \text{for} \quad p = r_1 + 1, \ldots r_1 + r_2.\end{aligned} \tag{54}\]
Finally, we define
\[\begin{aligned} e_p &= 1 \quad \text{for} \quad p = 1, 2 \ldots r_1, \\ e_p &= 2 \quad \text{for} \quad p = r_1 + 1, \ldots n,\end{aligned}\]
so
\[\sum\limits_{p=1}^{r_1 + r_2} e_p = n.\]

\Pg{124}Our aim now is to prove the following fundamental theorem of Dirichlet:

\AtKey{\Here-th-t-100}\emph{Theorem 100. The group $\mathfrak{E}$ of all units in $K$ has a finite basis. More precisely, it consists of exactly $r = r_1 + r_2 - 1$ elements of infinite order, while the remaining basis elements are roots of unity.}

This means, then:

\emph{There are $r + 1$ units $\zeta, \eta_1, \eta_2, \ldots \eta_r$, with $\zeta$ a $w$\textsuperscript{th} root of unity, such that in the form}
\[\varepsilon = \zeta^a \eta_1^{a_1} \ldots \eta_r^{a_r}\]
\emph{we get every unit of the field exactly once if $a_1, \ldots a_r$ run through all rational integers, while $a$ runs only through the values $0, 1, 2 \ldots w - 1$.} $r$ such units $\eta_1, \ldots \eta_r$ are called \textbf{fundamental units} of the field.

To prepare for the proof, which will occupy us in this section and the next, recall that $k$ units $\varepsilon_1 \ldots \varepsilon_k$ of infinite order (that is, ones that do not belong to $\mathfrak{W}$) are called independent in the sense of group theory if a relation
\FA{0-55}\[\varepsilon_1^{a_1} \varepsilon_2^{a_2} \ldots \varepsilon_k^{a_k}\Sic{37} = 1 \tag{55}\]
with rational integers $a$ holds only if all $a_1 = \cdots = a_n = 0$. But whenever a relation \FR{0-55}{(55)} holds, the analogous ones for each conjugate always hold too, and hence so do
\[|\varepsilon_1^{(i)}|^{a_1} |\varepsilon_2^{(i)}|^{a_2} \ldots |\varepsilon_k^{(i)}|^{a_k} = 1 \qquad (i = 1, 2 \ldots, n),\]
or
\FA{0-56}\[\sum\limits_{m=1}^{k} a_m \log |\varepsilon_m^{(i)}| = 0. \tag{56}\]
(The real values of the logarithms are meant here.) Conversely, if these relations \FR{0-56}{(56)} hold with rational integers $a$ for all $i = 1, 2 \ldots n$, then by Lemma a) it follows at once that $\varepsilon_1, \ldots \varepsilon_k$ cannot be independent, since in that case the number
\[\varepsilon_1^{a_1} \ldots \varepsilon_k^{a_k}\]
is an integer in $K$ that, together with all its conjugates, has absolute value 1. It is therefore a $w$\textsuperscript{th} root of unity, and its $w$\textsuperscript{th} power is $= 1$.

But the $r$ equations
\FA{0-57}\[\sum\limits_{m=1}^{k} \gamma_m \log |\varepsilon_m^{(i)}| = 0 \quad \text{for} \quad i = 1, 2, \ldots r_1 + r_2 - 1 \tag{57}\]
\Pg{125}(with any $\gamma$) already imply that these equations also hold for the remaining indices $i = r_1 + r_2, \ldots n$. For since $\varepsilon_m$ is a unit, we have
\[\sum\limits_{p=1}^{r_1+r_2} e_p \log |\varepsilon_m^{(p)}| = 0 \qquad (m = 1, 2, \ldots k),\]
and therefore
\[e_{r_1+r_2} \sum\limits_{m=1}^{k} \gamma_m \log |\varepsilon_m^{(r_1+r_2)}| = -\sum\limits_{p=1}^{r_1+r_2-1} e_p \sum\limits_{m=1}^{k} \gamma_m \log |\varepsilon_m^{(p)}| = 0.\]
So \FR{0-57}{(57)} also holds for $i = r_1 + r_2$, and hence by \FR{0-54}{(54)} for $i = 1, 2, \ldots n$. Thus the $k$ units $\varepsilon_1, \ldots \varepsilon_k$ are independent if and only if the $r$ homogeneous linear equations in $k$ unknowns $\gamma_1, \ldots \gamma_k$
\FA{0-58}\[\sum\limits_{m=1}^{k} \gamma_m \log |\varepsilon_m^{(i)}| = 0 \qquad (i = 1, 2, \ldots r) \tag{58}\]
have no solutions in rational integers $\gamma$ other than $\gamma_m = 0$.

And now we get an upper bound for the number $k$ of independent units from the following

\emph{Lemma} b): If the $r$ relations \FR{0-58}{(58)} hold for the $k$ units $\varepsilon_1 \ldots \varepsilon_k$ with some \emph{real} $\gamma_m$ not all zero, then $r$ such relations always hold with \emph{rational} integers $\gamma_m$ not all zero.

Clearly it is enough to prove this for units none of which is a root of unity. Now suppose, for instance, that $q$ is chosen so that for the units $\varepsilon_1, \varepsilon_2, \ldots \varepsilon_{q-1}$ the $r$ equations
\[\sum\limits_{m=1}^{q-1} \alpha_m \log |\varepsilon_m^{(i)}| = 0 \qquad (i = 1, \ldots r)\]
hold only with $\alpha_1 = \cdots = \alpha_{q-1}\Sic{39} = 0$, while for the $q$ units $\varepsilon_1, \ldots \varepsilon_q$ such a system
\FA{0-59}\[\sum\limits_{m=1}^{q} \beta_m \log |\varepsilon_m^{(i)}| = 0 \qquad (i = 1, 2, \ldots r) \tag{59}\]
holds with real $\beta_1, \ldots \beta_q$ not all zero. Then $2 \leq q \leq k$, and by the assumption on $q$ we must have $\beta_q \neq 0$, and the $q - 1$ quotients $\frac{\beta_1}{\beta_q}, \ldots \frac{\beta_{q-1}}{\beta_q}$ in \FR{0-59}{(59)} are uniquely determined. Lemma b) will be proved if we show that these $q - 1$ quotients $\frac{\beta_m}{\beta_q}$ $(m = 1, 2 \ldots q - 1)$ are rational numbers.

\Pg{126}If we set
\[\frac{\beta_m}{\beta_q} = -\alpha_m, \qquad (m = 1, 2, \ldots q - 1),\]
we are dealing with the $n$ equations
\FA{0-60}\[\log |\varepsilon_q^{(i)}| = \sum\limits_{m=1}^{q-1} \alpha_m \log |\varepsilon_m^{(i)}|. \qquad (i = 1, 2, \ldots n). \tag{60}\]
Let us now consider all units $\eta$ whose logarithms can be written with real $\varrho_m$ in the form
\FA{0-61}\[\log |\eta^{(i)}| = \sum\limits_{m=1}^{q-1} \varrho_m \log |\varepsilon_m^{(i)}| \qquad (i = 1, 2, \ldots n). \tag{61}\]
When this representation is possible at all, the $\varrho_m$ are uniquely determined by $\eta$ (because of the assumption on $q$). Among the systems $\varrho_1, \ldots \varrho_{q-1}$ that arise here, only finitely many have all entries of absolute value $< 1$, for the corresponding $\eta$ satisfy
\[\left| \log |\eta^{(i)}| \right| \leq \sum\limits_{m=1}^{q-1} \left| \log |\varepsilon_m^{(i)}| \right| \qquad (i = 1, 2, \ldots n),\]
and by Lemma a) only finitely many integers of the field can have this property. Let $H$, say, be the number of distinct systems $\varrho$ with $|\varrho_i| \leq 1$. On the other hand, the set of all systems $(\varrho_1, \ldots \varrho_{q-1})$ appearing in \FR{0-61}{(61)} has the following property: whenever $(\varrho_1, \ldots \varrho_{q-1})$ is in the set, so is the system
\[(N\varrho_1 - n_1, \quad N\varrho_2 - n_2, \ldots N\varrho_{q-1} - n_{q-1}),\]
where $N, n_1, n_2, \ldots n_{q-1}$ are arbitrary rational integers. Now for each $N$ we can choose $n_1, \ldots n_{q-1}$ so that for all entries we have $|N\varrho_i - n_i| \leq \frac{1}{2}$, and for different $N$ the numbers $N\varrho_1 - n_1$ always have different values if $\varrho_1$ is irrational. This gives infinitely many systems $(\varrho_1, \ldots \varrho_{q-1})$ with all $|\varrho_i| < 1$, contrary to what we proved above. So neither $\varrho_1$ nor $\varrho_2, \ldots \varrho_{q-1}$ can be irrational, and all the $\alpha_m$ in \FR{0-60}{(60)} are rational, which proves the lemma.

At the same time, for any denominators that occur in the $\varrho_m$, we see that there is a fixed rational integer $M \neq 0$ depending only on $\varepsilon_1, \ldots \varepsilon_{q-1}$, and not on $\eta$ in \FR{0-61}{(61)}, such that
\[M\varrho_m \text{ is a rational integer}.\]
\Pg{127}For if $\varrho_1$ has the reduced form $\frac{a}{b}$, say, with rational integers $a, b$ $(b > 0)$, then among the numbers $|N\varrho_1 - n_1|$ there are exactly $b$ distinct ones, namely $0, \frac{1}{b}, \ldots \frac{b-1}{b}$, which are $< 1$. Hence $b$ is no greater than the number $H$ defined above of all systems $(\varrho_1, \ldots \varrho_{q-1})$ with all $|\varrho_i| < 1$, so $H!\varrho_1$ is an integer, and we can therefore take $M = H!$. This proves the following:

\emph{Lemma} c): If $\varepsilon_1, \ldots \varepsilon_k$ are units for which the $r$ equations
\[\sum\limits_{m=1}^{k} \gamma_m \log |\varepsilon_m^{(i)}| = 0 \qquad (i = 1, 2 \ldots, r)\]
with real $\gamma_m$ hold only for $\gamma_m = 0$, then there is a fixed rational integer $M \neq 0$ such that the $n$ expressions
\[\sum\limits_{m=1}^{k} \varrho_m \log |\varepsilon_m^{(i)}|\]
can respectively be $= \log |\eta^{(i)}|$ (for $i = 1, 2 \ldots, n$), with $\eta$ a unit in $K$, only if $M\varrho_m$ is a rational integer.

From these two lemmas b) and c) it follows immediately that the number $k$ of independent units of infinite order is at most $r$. For if $k > r$, the $r$ homogeneous linear equations \FR{0-58}{(58)} in the $k$ unknowns $\gamma_1, \ldots \gamma_k$ certainly have a solution in real values not all zero, since the coefficients are real.

Further, c) gives:

\emph{Lemma} d). The group $\mathfrak{E}$ of all units has a finite basis, and the number $k$ of basis elements of infinite order is $\leq r$.

For suppose $\varepsilon_1, \ldots \varepsilon_k$ are $k$ independent units of infinite order and there are no $k + 1$ independent units of infinite order. Then by b) and c), for a certain positive rational integer $M$ and for every unit $\eta$ in $K$, there is a system of equations
\[\log |\eta^{(i)}| = \sum\limits_{m=1}^{k} \frac{g_m}{M} \log |\varepsilon_m^{(i)}| \qquad (i = 1, 2, \ldots n)\]
with rational integers $g_m$. From this, by Lemma a), it follows that
\[\eta^M = \varepsilon_1^{g_1} \varepsilon_2^{g_2} \ldots \varepsilon_k^{g_k} \zeta,\]
\Pg{128}where $\zeta$ is a root of unity in $K$, that is, a $w$\textsuperscript{th} root of unity. Hence for a rational integer $x$ we have
\[\eta = \varepsilon_1^{\frac{g_1}{M}} \cdot \varepsilon_2^{\frac{g_2}{M}} \ldots \varepsilon_k^{\frac{g_k}{M}} \zeta_0^x, \quad \text{where} \quad \zeta_0 = e^{\frac{2\pi i}{Mw}}.\]
We now consider\footnote{We recall here the analogous argument in \Go{\Here-23}{§ 22} when we proved that a basis of the field exists.} all products of powers of the $k + 1$ numbers
\[\Eta_1 = \varepsilon_1^{\frac{1}{M}}, \ldots \Eta_k = \varepsilon_k^{\frac{1}{M}}, \Eta_{k+1} = \zeta_0,\]
with arbitrarily chosen but fixed values of the roots. This set of numbers forms a (mixed) Abelian group with basis $\Eta_1, \ldots \Eta_{k+1}$. By the preceding argument it contains the group $\mathfrak{E}$ of all units of $K$ as a subgroup, and indeed as a subgroup of finite index, since the $M$\textsuperscript{th} power of each element belongs to $\mathfrak{E}$. Thus by Theorem \Go{\Here-th-t-34}{34} $\mathfrak{E}$ too has a finite basis, and the number of basis elements of infinite order in $\mathfrak{E}$ is $\leq k$. But the products of powers of these basis elements of infinite order must include the $w$\textsuperscript{th} powers of all units, so in particular $\varepsilon_1^w, \ldots \varepsilon_k^w$, which are $k$ independent units. Hence the number of these basis elements is exactly $= k$, and this proves Lemma d).

\setcounter{footnote}{0}\PaperStart{36}{§ 35. Dirichlet's theorem on the exact number of fundamental units}
\SecTitle{§~35.}{Dirichlet's theorem on the exact number of fundamental units.}

To finish the proof of Dirichlet's Theorem \Go{\Here-th-t-100}{100}, it remains to show that the number $k$, which we found to be $\leq r$, is exactly equal to $r = r_1 + r_2 - 1$.

Since $n = r_1 + 2r_2$, we have $r = \frac{n + r_1}{2} - 1$, so $r = 0$ only if $n + r_1 = 2$, that is, $n = 2$, $r_1 = 0$ or $n = 1$, $r_1 = 1$. These are the case of an imaginary quadratic field and the trivial case of the rational number field.

\emph{Lemma} a): If $r = 0$, the group $\mathfrak{E}$ is identical to the finite group $\mathfrak{W}$ of roots of unity in $K$.

For in the imaginary quadratic field it follows at once from $N(\varepsilon) = \pm 1$ that $\varepsilon^{(1)} \cdot \varepsilon^{(2)} = +1$, and since $|\varepsilon^{(1)}| = |\varepsilon^{(2)}|$, this unit together with its conjugates has absolute value 1, so it is a root of unity.

\Pg{129}\emph{Lemma} b): If $r > 0$, then for every system of real numbers $c_1, \ldots c_r$ not all zero there is a unit $\varepsilon$ such that
\[L(\varepsilon) = c_1 \log |\varepsilon^{(1)}| + c_2 \log |\varepsilon^{(2)}| + \cdots + c_r \log |\varepsilon^{(r)}| \neq 0.\]
This second essential step in Dirichlet's argument rests on Minkowski's Theorem \Go{\Here-th-t-95}{95}.

For if $\varkappa_1, \ldots \varkappa_n$ are $n$ positive quantities such that
\[\begin{gathered} \varkappa_1 \cdot \varkappa_2 \ldots \varkappa_n = |\sqrt{d}|, \\ \varkappa_{p+r_2} = \varkappa_p \quad \text{for} \quad p = r_1 + 1, \ldots r_1 + r_2,\end{gathered}\]
then by Theorem \Go{\Here-th-t-95}{95} there is a nonzero integer $\alpha$ in $K$ (whose norm therefore has absolute value at least 1) such that
\[\begin{gathered} |\alpha^{(i)}| \leq \varkappa_i \quad \text{for} \quad i = 1, 2 \ldots n, \\ 1 \leq |N(\alpha)| \leq |\sqrt{d}|.\end{gathered}\]
It follows that
\[|\alpha^{(i)}| \geq \frac{1}{|\alpha^{(1)}| \cdot |\alpha^{(2)}| \cdots |\alpha^{(i-1)}| \cdot |\alpha^{(i+1)}| \cdots |\alpha^{(n)}|} \geq \frac{\varkappa_i}{\varkappa_1 \cdots \varkappa_n} = \frac{\varkappa_i}{|\sqrt{d}|}.\]
(Incidentally, from this we can conclude that $|d| > 1$, since if $|d| = 1$ equality would have to hold throughout these inequalities.) For this number the expression is bounded as follows:
\[\begin{gathered} L(\alpha) = \sum\limits_{m=1}^{r} c_m \log |\alpha^{(m)}| \\ \left| L(\alpha) - \sum\limits_{m=1}^{r} c_m \log \varkappa_m \right| \leq \sum\limits_{m=1}^{r} |c_m| \log |\sqrt{d}| < A,\end{gathered}\]
where $A$ is chosen independently of $\alpha$ and the $\varkappa$. The $r$ quantities $\varkappa_1, \ldots \varkappa_r$ can be chosen as arbitrary positive numbers, so we can find a sequence of systems $\varkappa_1^{(h)}, \ldots \varkappa_r^{(h)}$ ($h = 1, 2, \ldots$ in inf.) such that
\[\sum\limits_{m=1}^{r} c_m \log \varkappa_m^{(h)} = 2Ah \qquad (h = 1, 2 \ldots),\]
and for the corresponding $\alpha_h$ we have
\[\begin{gathered} |L(\alpha_h) - 2Ah| < A \\ A(2h - 1) < L(\alpha_h) < A(2h + 1),\end{gathered}\]
hence
\FA{0-62}\[L(\alpha_1) < L(\alpha_2) < L(\alpha_3) \ldots \text{ in inf.}, \tag{62}\]
while at the same time
\[|N(\alpha_h)| \leq |\sqrt{d}|.\]
These infinitely many principal ideals $(\alpha_h)$, whose norms are no greater than $|\sqrt{d}|$, cannot all be distinct. So there must be \Pg{130}at least two different indices $h$ and $m$ such that
\[(\alpha_h) = (\alpha_m), \quad \text{hence} \quad \alpha_m = \varepsilon \alpha_h,\]
where $\varepsilon$ is a unit in $K$\Sic{40}. For this unit, then, by \FR{0-62}{(62)} we have
\[\begin{gathered} L(\alpha_h) \neq L(\alpha_m) = L(\varepsilon \alpha_h) \\ L(\varepsilon) = L(\varepsilon \alpha_h) - L(\alpha_h) \neq 0,\end{gathered}\]
which proves Lemma b). From this we get

\emph{Lemma} c): If $r > 0$, the number $k$ of independent units of the field is exactly $= r$.

For by b) there is a unit $\varepsilon_1$ such that
\[\log |\varepsilon_1^{(1)}| \neq 0.\]
If now $r > 1$, there is likewise a unit $\varepsilon_2$ such that
\[\begin{vmatrix} \log |\varepsilon_1^{(1)}|, & \log |\varepsilon_2^{(1)}| \\ \log |\varepsilon_1^{(2)}|, & \log |\varepsilon_2^{(2)}| \end{vmatrix} \neq 0,\]
and so on. So from b) we infer the existence of $r$ units $\varepsilon_1, \ldots \varepsilon_r$ satisfying the determinant condition
\[\begin{vmatrix} \log |\varepsilon_1^{(1)}|, & \ldots, & \log |\varepsilon_r^{(1)}| \\ \log |\varepsilon_1^{(2)}|, & \ldots, & \log |\varepsilon_r^{(2)}| \\ \dots & \dots & \dots \\ \log |\varepsilon_1^{(r)}|, & \ldots, & \log |\varepsilon_r^{(r)}| \end{vmatrix} \neq 0.\]
Since this determinant does not vanish, it follows both that none of these units is a root of unity and that the $r$ homogeneous linear equations in $\gamma_1, \ldots \gamma_r$
\[\sum\limits_{m=1}^{r} \gamma_m \log |\varepsilon_m^{(i)}| = 0 \qquad (i = 1, 2 \ldots, r)\]
have the unique solution $\gamma_1 = \gamma_2 = \ldots = \gamma_r\Sic{41} = 0$. Thus by the theorems of the \Go{\Here-35}{preceding section} the number $k$ of independent units of infinite order is exactly $= r$. In combination with Lemma d) of that section, this proves Dirichlet's unit theorem, Theorem \Go{\Here-th-t-100}{100}.

By Theorem \Go{\Here-th-t-38}{38}, \Go{\Here-12}{§ 11}, we see at once that between two systems of fundamental units in $K$, $\eta_1, \ldots \eta_r$ and $\varepsilon_1, \ldots \varepsilon_r$, there are equations of the form
\[\eta_m = \zeta_m \varepsilon_1^{a_{m1}} \cdot \varepsilon_2^{a_{m2}} \ldots \varepsilon_r^{a_{mr}} \qquad (m = 1, 2 \ldots, r),\]
where the $\zeta_m$ are roots of unity, while the $a_{mk}$ are \Pg{131}rational integers with determinant $\pm 1$. Thus for every system of fundamental units of $K$ the absolute value of the determinant
\[\begin{vmatrix} \log |\eta_1^{(1)}|, & \ldots & \log |\eta_r^{(1)}| \\ \dots & \dots & \dots \\ \log |\eta_1^{(r)}|, & \ldots & \log |\eta_r^{(r)}| \end{vmatrix}\]
has the same value, different from $0$, so it is a constant of the field.

We call the absolute value $R$ of the determinant
\[\begin{vmatrix} e_1 \log |\eta_1^{(1)}|, & \ldots & e_1 \log |\eta_r^{(1)}| \\ \dots & \dots & \dots \\ e_r \log |\eta_1^{(r)}|, & \ldots & e_r \log |\eta_r^{(r)}| \end{vmatrix} = \pm R\]
the \textbf{\Example{86}regulator $\mathbf{R}$} of the field $K$.

\setcounter{footnote}{0}\PaperStart{37}{§ 36. Different and discriminant}
\SecTitle{§~36.}{Different and discriminant.}

In this section we examine the deeper properties of the discriminant $d$ of the field $K$. So far $d$ has been defined rather formally as the determinant of a basis of the field. We now try to find a definition based on the intrinsic properties of $d$, which will then have the further advantage that it can be carried over to \Example{93}relative fields (\Go{\Here-39}{§ 38}).

We first define the \textbf{different of the number $\alpha^{(p)}$ in $\mathbf{K}^{(p)}$} to be the number
\[\delta(\alpha^{(p)}) = \prod\limits_{h \neq p} (\alpha^{(p)} - \alpha^{(h)}).\]
If $F(x)$ is the polynomial of the $n$\textsuperscript{th} degree with rational coefficients and leading coefficient 1 that has the $n$ quantities $\alpha^{(1)}, \ldots \alpha^{(n)}$ as roots, then clearly
\FA{0-63}\[\delta(\alpha) = F'(\alpha). \tag{63}\]
Thus $\delta(\alpha^{(p)})$ is a number in $K^{(p)}$, and by Theorem \Go{\Here-th-t-54}{54} it vanishes if and only if $\alpha$ is a number of lower than the $n$\textsuperscript{th} degree. For the discriminant of the number $\alpha$ we then find the value
\[d(\alpha) = \prod\limits_{n \geq i > k \geq 1} (\alpha^{(i)} - \alpha^{(k)})^2 = (-1)^{\frac{n(n-1)}{2}} N(\delta(\alpha)).\]

Now let $\mathfrak{a}(\neq 0)$ be an arbitrary ideal in $K$, with basis $\alpha_1, \ldots \alpha_n$.

\AtKey{\Here-th-t-101}\emph{Theorem 101: The set of numbers $\lambda$ in $K$ for which the trace satisfies}
\FA{0-64}\[S(\lambda \alpha) = \sum\limits_{p=1}^{n} \lambda^{(p)} \alpha^{(p)} = \text{an integer} \tag{64}\]
\Pg{132}\emph{for every number $\alpha$ in $\mathfrak{a}$ forms an ideal $\mathfrak{m}$. The product $\mathfrak{m}\mathfrak{a}$ is an ideal independent of $\mathfrak{a}$, determined by the field $K$ alone, and is the reciprocal of an integral \textbf{ideal $\mathfrak{d}$}. A basis of $\mathfrak{m}$ is given by the $n$ numbers $\beta_1, \ldots \beta_n$, which, together with their conjugates, are determined by the equations}
\FA{0-65}\[S(\beta_i \alpha_k) = e_{ik} \qquad (i, k = 1, 2 \ldots n). \tag{65}\]
\emph{Here $e_{ik} = 1$ if $i = k$, and otherwise $e_{ik} = 0$.}

\emph{Proof}: First, the numbers $\lambda$ with property \FR{0-64}{(64)} cannot have arbitrarily large ideal denominators. For the hypothesis is equivalent to the $n$ equations
\[S(\lambda \alpha_k) = g_k \qquad (k = 1, 2 \ldots n),\]
where the $g_k$ are rational integers, and from these $n$ linear equations for $\lambda^{(1)}, \ldots \lambda^{(n)}$ we get each of them as a quotient of two determinants. The denominator is the fixed determinant of the $\alpha_k^{(i)}$, equal to $N(\mathfrak{a})\sqrt{d}$, and the numerator is an integral polynomial in the $\alpha_k^{(i)}$. Hence there is an integer $\omega$ depending only on the $\alpha$ such that $\omega \lambda$ is an integer. If, further, $\lambda_1, \lambda_2$ belong to that set of $\lambda$, then for any integers $\xi_1, \xi_2$ the common value in
\[S((\lambda_1 \xi_1 + \lambda_2 \xi_2)\alpha) = S(\lambda_1 \xi_1 \alpha) + S(\lambda_2 \xi_2 \alpha)\]
is also an integer, since $\xi_1 \alpha$, $\xi_2 \alpha$ also belong to the ideal $\mathfrak{a}$. So $\lambda_1 \xi_1 + \lambda_2 \xi_2$ also belongs to the set of $\lambda$. By \Go{\Here-32}{§ 31} this set is therefore an ideal that depends on $\mathfrak{a}$, and we may call it $\mathfrak{m} = \mathfrak{m}(\mathfrak{a})$. Now $\mathfrak{a}\mathfrak{m}(\mathfrak{a}) = \mathfrak{m}(1)$, so the product is independent of $\mathfrak{a}$. For if $\lambda$ belongs to $\mathfrak{m}(\mathfrak{a})$, then for every integer $\xi$ the trace $S(\lambda \alpha_k \xi)$ is an integer, that is, $\lambda \alpha_k$ belongs to $\mathfrak{m}(1)$. Conversely, if $\mu$ belongs to $\mathfrak{m}(1)$ and $\varrho_1, \ldots \varrho_n$ is a basis of $\frac{1}{\mathfrak{a}}$, then $\alpha \varrho_k$ is an integer and so $S(\mu \varrho_k \alpha)$ is an integer. That is, the products of $\mu$ with every number in $\frac{1}{\mathfrak{a}}$ belong to $\mathfrak{m}(\mathfrak{a})$, so $\mu$ belongs to $\mathfrak{a}\mathfrak{m}(\mathfrak{a})$.

Further, $\mathfrak{m}(1)$ is the reciprocal of an integral ideal $\mathfrak{d}$, since the number 1 clearly belongs to $\mathfrak{m}(1)$. Hence
\[\mathfrak{m} = \mathfrak{m}(\mathfrak{a}) = \frac{1}{\mathfrak{a}\mathfrak{d}},\]
where $\mathfrak{d}$ is an integral ideal independent of $\mathfrak{a}$.

Finally, if we define the $n^2$ numbers $\beta_i^{(p)}$ by the equations
\FA{0-65b}\[\sum\limits_{p=1}^{n} \beta_i^{(p)} \alpha_k^{(p)} = e_{ik} \qquad (i, k = 1, 2 \ldots n), \tag{65}\]
which \Pg{133}have a unique solution, and put
\[S(\lambda\alpha_k) = g_k \qquad (k = 1, 2 \ldots n)\]
for a $\lambda$ satisfying \FR{0-64}{(64)}, then we also have
\[S(\lambda_0\alpha_k) = g_k \quad \text{for} \quad \lambda_0 = g_1\beta_1 + \cdots + g_n\beta_n;\]
hence
\[\lambda = \lambda_0 = g_1\beta_1 + \cdots + g_n\beta_n,\]
and $\beta_1, \ldots \beta_n$ form a basis of $\mathfrak{m}(\mathfrak{a})$, provided they are numbers in $K$. We see this last point either immediately from the determinant expressions for the solutions of \FR{0-65b}{(65)}, or by multiplying by $\alpha_i^{(q)}$ and summing over $i$: from \FR{0-65b}{(65)} we get the equivalent system of equations
\[\sum\limits_{p} \alpha_k^{(p)} \sum\limits_{i} \beta_i^{(p)} \alpha_i^{(q)} = \sum\limits_{i} e_{ik} \alpha_i^{(q)} = \alpha_k^{(q)} = \sum\limits_{p} e_{pq} \alpha_k^{(p)},\]
and from this
\[\sum\limits_{i} \beta_i^{(p)} \alpha_i^{(q)} = e_{pq}, \; \sum\limits_{i} \beta_i^{(p)} \sum\limits_{q} \alpha_i^{(q)} \alpha_k^{(q)} = \sum\limits_{q} e_{pq} \alpha_k^{(q)},\]
or
\[\sum\limits_{i=1}^{n} \beta_i^{(p)} S(\alpha_i\alpha_k) = \alpha_k^{(p)}.\]
Since the coefficients on the left are now rational, the $\beta_i^{(p)}$ are numbers in $K^{(p)}$. This proves Theorem \Go{\Here-th-t-101}{101}.

For later applications (\Go{\Here-C8}{Chap. VIII}) we also state separately

\AtKey{\Here-th-t-102}\emph{Theorem 102. If $\alpha_1, \ldots \alpha_n$ are basis numbers of the ideal $\mathfrak{a}$, then the $n$ lists of numbers $\beta_1^{(p)}, \ldots \beta_n^{(p)}$ $(p = 1, \ldots n)$ defined by \FR{0-65b}{(65)} are conjugate lists of numbers from $K$, and $\beta_1, \ldots \beta_n$ form a basis of $\frac{1}{\mathfrak{a}\mathfrak{d}}$.}

Since, further, we now have
\[\Delta^2(\beta_1, \ldots \beta_n) = \frac{1}{\Delta^2(\alpha_1, \ldots \alpha_n)} = \frac{1}{d N^2(\mathfrak{a})}\]
and, by \FR{0-47}{(47)},
\[\Delta^2(\beta_1, \ldots \beta_n) = N^2(\mathfrak{m}) \, d = \frac{d}{N^2(\mathfrak{a}\mathfrak{d})},\]
we have

\AtKey{\Here-th-t-103}\emph{Theorem 103. $N(\mathfrak{d}) = |d|$.}

The ideal $\mathfrak{d}$ defined by Theorem \Go{\Here-th-t-101}{101} is called the \textbf{different} or the \textbf{\Example{39}fundamental ideal of the field.}

To uncover the fundamental connection between this \Example{61}different of the field and the differents of the numbers in $K$, we must study the set of all numbers in $K$ that can be written in the form
\Pg{134}\[G(\vartheta) = a_0 + a_1\vartheta + a_2\vartheta^2 + \cdots + a_{n-1}\vartheta^{n-1}\]
with rational integers $a_i$. Let $\vartheta$ be an integer that generates the field $K$. The set of numbers $G(\vartheta)$ with rational integers $a_i$ is called a \textbf{\Example{117}number ring} \emph{or \Example{55}domain of integrity} and is denoted by $\mathbf{R(\vartheta)}$. First, the numbers of this ring certainly form a module with the $n$ basis elements $1, \vartheta, \vartheta^2, \ldots \vartheta^{n-1}$; second, they are also closed under multiplication.

\emph{Lemma} a): Every number $\alpha$ of the field for which $\mathfrak{d}\alpha$ is integral can be written in the form
\[\alpha = \frac{\varrho}{F'(\vartheta)},\]
where $\varrho$ is a number of the ring $R(\vartheta)$ and $F'(\vartheta)$, as in \FR{0-63}{(63)}, is the different of $\vartheta$.

To prove this, we consider the polynomial in $x$
\FA{0-66}\[G(x) = \sum\limits_{i=1}^{n} \alpha^{(i)} \frac{F(x)}{x - \vartheta^{(i)}}, \tag{66}\]
where
\[F(x) = \prod\limits_{i=1}^{n} (x - \vartheta^{(i)}) = c_0 + c_1 x + \cdots + c_{n-1} x^{n-1} + c_n x^n.\]
$G(x)$ is a polynomial with rational integer coefficients, for
\[\frac{F(x)}{x - \vartheta} = \frac{F(x) - F(\vartheta)}{x - \vartheta} = \sum\limits_{h=1}^{n} c_h \sum\limits_{0 \leq r \leq h-1} x^r \vartheta^{h-r-1}\]
and therefore
\[G(x) = \sum\limits_{h=1}^{n} c_h \sum\limits_{0 \leq r \leq h-1} x^r S(\alpha\vartheta^{h-r-1}).\]
But since $\alpha\mathfrak{d}$ is integral by hypothesis, the traces that occur here are rational integers by Theorem \Go{\Here-th-t-101}{101}. Setting $x = \vartheta$ in \FR{0-66}{(66)} gives
\[\alpha = \frac{G(\vartheta)}{F'(\vartheta)},\]
where $G(\vartheta)$ is indeed a number of the ring.

It follows that $F'(\vartheta) \cdot \alpha$ is an integer if $\mathfrak{d}\alpha$ is integral. So $F'(\vartheta)$ has the decomposition
\FA{0-67}\[F'(\vartheta) = \mathfrak{d}\mathfrak{f}, \tag{67}\]
where $\mathfrak{f}$ is an integral ideal.

\emph{Lemma} b): For every number $\varrho$ that belongs to the ring $R(\vartheta)$ we have
\[S\left(\frac{\varrho}{F'(\vartheta)}\right) = \text{an integer}.\]

\Pg{135}Clearly this assertion need be proved only for $\varrho = 1, \vartheta, \ldots \vartheta^{n-1}$, in which case it follows directly from what are called Euler's formulas:
\[\sum\limits_{i=1}^{n} \frac{\vartheta^{(i)k}}{F'(\vartheta^{(i)})} = \left\{ \begin{aligned}{}&0 \text{ for } k = 0, 1, 2 \ldots n - 2 \\ &1 \text{ for } k = n - 1.\end{aligned}\right.\]
As we mention for completeness, these follow from Lagrange's interpolation formula
\[\sum\limits_{i=1}^{n} \frac{\vartheta^{(i)k+1}}{F'(\vartheta^{(i)})} \frac{F(x)}{x - \vartheta^{(i)}} = \left\{ \begin{aligned}{}&x^{k+1} \text{ for } k = 0, 1, \ldots n - 2 \\ &x^n - F(x) \text{ for } k = n - 1\end{aligned}\right.\]
by setting $x = 0$ (or by dividing by $F(x)$ and then expanding in powers of $\frac{1}{x}$).

\AtKey{\Here-th-t-104}\emph{Theorem 104. All numbers of the ideal $\mathfrak{f} = \frac{F'(\vartheta)}{\mathfrak{d}}$ belong to the ring $R(\vartheta)$, and if all numbers of an ideal $\mathfrak{a}$ belong to the ring $R(\vartheta)$, then $\mathfrak{a}$ is divisible by $\mathfrak{f}$.}

For if $\omega \equiv 0 \pmod{\mathfrak{f}}$, then $\alpha = \frac{\omega}{F'(\vartheta)}$ is a number with denominator $\mathfrak{d}$, so by Lemma a) $\alpha F'(\vartheta)$ must be a number of the ring. This proves the first part of our theorem.

Conversely, if all the numbers of $\mathfrak{a}$ are numbers of the ring, then by Lemma b) $S\left(\frac{\alpha}{F'(\vartheta)}\right)$ is an integer as $\alpha$ runs through all the numbers of $\mathfrak{a}$. Hence by Theorem \Go{\Here-th-t-101}{101}, $\frac{1}{F'(\vartheta)}$ is a number of the ideal $\mathfrak{m}(\mathfrak{a}) = \frac{1}{\mathfrak{a}\mathfrak{d}}$, so
\[F'(\vartheta) = \mathfrak{d}\mathfrak{f} \quad \text{divides } \mathfrak{a}\mathfrak{d}; \; \mathfrak{f}/\mathfrak{a},\]
as we wished to prove.

This theorem thus gives a new definition of $\mathfrak{f}$: $\mathfrak{f}$ \emph{is the g.c.d. of all ideals in $K$ that contain only numbers of the ring.} $\mathfrak{f}$ is called the \textbf{\Example{21}conductor of the ring.}

\emph{Lemma} c): Given any prime ideal $\mathfrak{p}$, there are always rings $R(\vartheta)$ in $K$ whose conductor $\mathfrak{f}$ is not divisible by $\mathfrak{p}$.

For if $\omega$ is an integer divisible by $\mathfrak{p}$ but not by $\mathfrak{p}^2$, then the expression
\FA{0-68}\[\gamma_0 + \gamma_1\omega + \gamma_2\omega^2 + \cdots + \gamma_h\omega^h \tag{68}\]
clearly represents all residue classes mod. $\mathfrak{p}^{h+1}$ when $\gamma_0, \ldots \gamma_h$ each run independently through a complete residue system mod. $\mathfrak{p}$. Now let $\vartheta$ be a primitive root mod. $\mathfrak{p}$ such that the number $\omega$ divisible by $\mathfrak{p}$ satisfies
\[\omega = \vartheta^{N(\mathfrak{p})} - \vartheta \not\equiv 0 \pmod{\mathfrak{p}^2}.\]
\Pg{136}(If $\vartheta$ does not have this last property, then $\vartheta + \pi$ certainly does, if $\pi$ is a number divisible by $\mathfrak{p}$ but not by $\mathfrak{p}^2$.) By varying the representative mod. $\mathfrak{p}^2$ we can also arrange that $\vartheta$ differs from all its conjugates and that, in addition,
\FA{0-69}\[\vartheta \equiv 0 \pmod{\mathfrak{a}}, \quad \text{where } p = \mathfrak{p}^e\mathfrak{a}, \; (\mathfrak{a}, \mathfrak{p}) = 1, \tag{69}\]
with $p$ the rational prime divisible by $\mathfrak{p}$.

Now if we let the $\gamma_i$ in \FR{0-68}{(68)} run through the $N(\mathfrak{p})$ numbers
\[0, \vartheta, \vartheta^2 \ldots \vartheta^{N(\mathfrak{p})-1}\]
that are incongruent modulo $\mathfrak{p}$, we see that every residue class mod. $\mathfrak{p}^h$ can be represented by a number of the ring $R(\vartheta)$. But then, if \FR{0-69}{(69)} holds, the conductor $\mathfrak{f}$ of this ring cannot be divisible by $\mathfrak{p}$. For let
\[N(\mathfrak{d}\mathfrak{f}) = p^k a, \quad \text{where} \quad (a, p) = 1.\]
By what we have just shown, for every integer $\omega$ there is first of all a number $\varrho$ of the ring such that
\[\pi = \omega - \varrho \equiv 0 \pmod{\mathfrak{p}^{ek}}.\]
Now $\pi a \vartheta^k$ is divisible by $F'(\vartheta) = \mathfrak{d}\mathfrak{f}$, as the decomposition
\[\frac{\pi a \vartheta^k}{F'(\vartheta)} = \frac{\pi \vartheta^k N(\mathfrak{d}\mathfrak{f})}{\mathfrak{d}\mathfrak{f} \cdot p^k} = \frac{N(\mathfrak{d}\mathfrak{f})}{\mathfrak{d}\mathfrak{f}} \cdot \frac{\pi}{\mathfrak{p}^{ek}} \frac{\vartheta^k}{\mathfrak{a}^k}\]
shows when we take \FR{0-69}{(69)} into account. So by Lemma a) this number can be written in the form
\[\frac{\pi a \vartheta^k}{F'(\vartheta)} = \frac{\varrho_1}{F'(\vartheta)}, \quad \text{so} \quad \pi = \frac{\varrho_1}{a \vartheta^k},\]
where $\varrho_1$ is a number of $R(\vartheta)$. But then
\[a\vartheta^k\omega = a\vartheta^k(\varrho + \pi) = a\vartheta^k\varrho + \varrho_1\]
is also a number of the ring. So the ideal $a\vartheta^k$ (which is not divisible by $\mathfrak{p}$) contains only numbers of the ring and is therefore divisible by $\mathfrak{f}$ by Theorem \Go{\Here-th-t-104}{104}. Hence $\mathfrak{f}$ is not divisible by $\mathfrak{p}$ either. From this the main theorem of this theory follows at once:

\AtKey{\Here-th-t-105}\emph{Theorem 105. The greatest common divisor of the differents $\delta(\vartheta)$ of all integers $\vartheta$ in $K$ is equal to the different $\mathfrak{d}$ of the field.}

It is a remarkable fact that, in contrast to the different, the discriminant $d$ of the field is indeed a common divisor of the discriminants $d(\vartheta)$ of all integers $\vartheta$ in $K$, but need not be their greatest common divisor.\footnote{\emph{R. Dedekind}, Über den Zusammenhang zwischen der Theorie der Ideale und der Theorie der höheren Kongruenzen — and: Über die Diskriminanten endlicher Körper, Abh. d. K. Ges. d. Wiss. zu Göttingen 1878 and 1882, as well as the later papers by \emph{Hensel} in Crelle's Journal, vol. 105 (1889) and vol. 113 (1894).}

\setcounter{footnote}{0}\PaperStart{38}{§ 37. Relative fields. Relations between ideals in different fields}
\SecTitle{\Pg{137}§~37.}{Relative fields. Relations between ideals in different fields.}

We now turn to the question of how the concepts developed above change when we consider the field $K$ not relative to $k(1)$ but relative to an arbitrary algebraic number field $k$ that is a subfield of $K$. Of course, the ideal theory developed so far holds in $k$ as it does in $K$. Can we now establish a relation between the ideals of $K$ and those of $k$?

We agree to use capital letters for elements (numbers or ideals) of $K$, while lowercase letters always denote elements of $k$. Let $K$ have relative degree $m$ with respect to $k$ (cf. \Go{\Here-21}{§ 20}, Theorem \Go{\Here-th-t-59}{59}), while the degrees of $K$ and $k$ with respect to the rational number field are $N$ and $n$, respectively. Then
\[N = n \cdot m.\]

Further, $q$ arbitrary numbers $\alpha_1, \ldots \alpha_q$ in $k$ define an ideal in $K$ and an ideal in $k$, namely the two ideals denoted by $(\alpha_1, \ldots \alpha_q)$, which we may distinguish by writing
\FA{0-70}\[\mathfrak{a} = (\alpha_1, \ldots \alpha_q)_k \quad \text{and} \quad \mathfrak{A} = (\alpha_1, \ldots \alpha_q)_K. \tag{70}\]
Now if a number $\beta$ belongs to $\mathfrak{a}$, it of course also belongs to $\mathfrak{A}$. Here the converse holds as well:

\emph{Lemma} a): If $\beta$ belongs to $\mathfrak{A}$ and \FR{0-70}{(70)} holds, then it also belongs to $\mathfrak{a}$.

For if there is an equation
\[\beta = \sum\limits_{h} \Gamma_h \alpha_h\]
with integers $\Gamma_h$ in $K$, the relative conjugate equations
\[\beta = \sum\limits_{h} \Gamma_h^{(i)} \alpha_h; \qquad (i = 1, 2 \ldots m)\]
also hold, and by multiplying we get
\[\beta^m = \prod\limits_{i=1}^{m} (\sum\limits_{h} \Gamma_h^{(i)} \alpha_h).\]
Now for indeterminates $x_1, \ldots x_q$ the expression
\FA{0-71}\[\prod\limits_{i=1}^{m} (\sum\limits_{h=1}^{q} \Gamma_h^{(i)} x_h) = \sum\limits_{n_1, \ldots n_q} \gamma_{n_1 n_2 \cdots n_q} x_1^{n_1} x_2^{n_2} \ldots x_q^{n_q} \tag{71}\]
is clearly a homogeneous polynomial in $x_1, \ldots x_q$ of degree $m$:
\[n_1 + n_2 + \cdots + n_q = m.\]
\Pg{138}Its coefficients $\gamma$, being symmetric integral expressions in the $\Gamma_h^{(i)}$, are integers in $k$. Thus for $x_h = \alpha_h$ $(h = 1, 2 \ldots q)$, \FR{0-71}{(71)} is a number in the ideal $\mathfrak{a}^m$. Hence $\frac{\beta^m}{\mathfrak{a}^m}$ is integral, and so is $\frac{\beta}{\mathfrak{a}}$; that is, $\beta$ belongs to $\mathfrak{a}$.

So if we have a further pair of ideals corresponding as in \FR{0-70}{(70)},
\[\mathfrak{b} = (\beta_1, \ldots \beta_s)_k \quad \text{and} \quad \mathfrak{B} = (\beta_1, \ldots \beta_s)_K,\]
then we have

\emph{Lemma} b): If $\mathfrak{a} = \mathfrak{b}$, then $\mathfrak{A} = \mathfrak{B}$, and conversely.

The first half is clear. But if $\mathfrak{A} = \mathfrak{B}$, then every $\beta$ belongs to $\mathfrak{A}$ and so by Lemma a) to $\mathfrak{a}$ as well. Likewise every $\alpha$ belongs to $\mathfrak{B}$ and so also to $\mathfrak{b}$. Hence $\mathfrak{a} = \mathfrak{b}$.

Now assign an ideal $\mathfrak{A}$ in $K$ to each ideal $\mathfrak{a}$ in $k$ by the following rule: put $\mathfrak{a} = (\alpha_1, \ldots \alpha_q)_k$ and define $\mathfrak{A} = (\alpha_1, \ldots \alpha_q)_K$. By Lemma b), this rule gives an ideal $\mathfrak{A}$ completely determined by $\mathfrak{a}$ (regardless of how $\mathfrak{a}$ is represented), and we clearly get in this way every ideal in $K$ that can be represented as the g.c.d. of numbers from the ground field. But then by Lemma b) this correspondence, written
\FA{0-72}\[\mathfrak{a} \rightleftarrows \mathfrak{A}, \tag{72}\]
is also one-to-one. Hence we have

\AtKey{\Here-th-t-106}\emph{Theorem 106: Formula \FR{0-72}{(72)} establishes a one-to-one correspondence between all ideals in $k$ on the one hand and all ideals in $K$ that can be represented as the g.c.d. of numbers from $k$ on the other, such that, for an arbitrary number $\alpha$ in $k$, the two statements}
\[\text{“}\alpha \text{ \emph{belongs to} } \mathfrak{a}\text{”} \quad \text{\emph{and}} \quad \text{“}\alpha \text{ \emph{belongs to} } \mathfrak{A}\text{”}\]
\emph{are always true only together, provided \FR{0-72}{(72)} holds. Moreover, we also have}
\[\mathfrak{a}\mathfrak{b} \rightleftarrows \mathfrak{A}\mathfrak{B}, \quad \text{\emph{if}} \quad \mathfrak{a} \rightleftarrows \mathfrak{A} \quad \text{\emph{and}} \quad \mathfrak{b} \rightleftarrows \mathfrak{B}.\]

\emph{Definition: We therefore call two ideals linked by \FR{0-72}{(72)} equal, and say that the ideal $\mathfrak{A}$ in $K$ lies in the field $k$.}

Since the relation “$=$” between ideals in different fields has not yet been defined, this definition does not conflict with any earlier conventions. By Theorem \Go{\Here-th-t-106}{106} the following rules hold:

\Pg{139}1. From $\mathfrak{a} = \mathfrak{A}$ and $\mathfrak{a} = \mathfrak{b}$ it follows that $\mathfrak{b} = \mathfrak{A}$.

2. From $\mathfrak{a} = \mathfrak{A}$ and $\mathfrak{b} = \mathfrak{A}$ it follows that $\mathfrak{a} = \mathfrak{b}$.

3. From $\mathfrak{a} = \mathfrak{A}$ and $\mathfrak{A} = \mathfrak{B}$ it follows that $\mathfrak{a} = \mathfrak{B}$.

4. From $\mathfrak{a} = \mathfrak{A}$ and $\mathfrak{b} = \mathfrak{B}$ it follows that $\mathfrak{a}\mathfrak{b} = \mathfrak{A}\mathfrak{B}$.

5. From $\mathfrak{a}^p = \mathfrak{A}^p$ it follows that $\mathfrak{a} = \mathfrak{A}$ ($p$ a rational integer).

What these statements mean is that the relation “$=$” between ideals in different fields generalizes the relation already defined between ideals in the same field, which we also denote by “$=$”.

The definition above thus decides whether two symbols
\[(\alpha_1, \ldots, \alpha_q) \text{ in } k, \quad (\Alpha_1, \ldots, \Alpha_s) \text{ in } K\]
are to be called equal or not. Here $K$ is understood to be an \Example{73}extension field of $k$. But under some circumstances the two symbols may already make sense in a subfield $K'$ of $K$, and we now want to see whether we can infer equality in one field from equality in the other.

This is indeed the case. For if $K'$ is an extension field of $k$ but a subfield of $K$, and if the $\Alpha$ already belong to $K'$, then from
\FA{0-73}\[(\alpha_1, \ldots, \alpha_q)_{K'} = (\Alpha_1, \ldots, \Alpha_s)_{K'} \tag{73}\]
we clearly get at once
\[(\alpha_1, \ldots, \alpha_q)_K = (\Alpha_1, \ldots, \Alpha_s)_K.\]
Conversely, if this last equation holds, then by the second part of Lemma b), applied to the extension field $K$ of $K'$, equation \FR{0-73}{(73)} also holds in $K'$.

Thus the symbol $(\alpha_1, \ldots, \alpha_q)$ defines the same ideal in every field in which it makes sense at all. And we can now decide whether two ideals $\mathfrak{a}_1$, $\mathfrak{a}_2$, defined as the g.c.d. of numbers from two arbitrary fields $k_1$, $k_2$, respectively, are equal or not. Pass to any field $K$ containing both $k_1$ and $k_2$, and see whether the two greatest common divisors are equal in $K$, in the sense of our very first definition of equality of ideals (\Go{\Here-25}{§ 24}). The result is the same in all fields $K$. In the notation $\mathfrak{a} = (\alpha_1, \ldots \alpha_q)$ we therefore need not refer to any particular field. By rule 4) the product of two ideals $\mathfrak{a}$, $\mathfrak{b}$ is also an ideal completely \Pg{140}determined by $\mathfrak{a}$, $\mathfrak{b}$ alone; the same holds for the quotient and the g.c.d.

In particular, the statement “The algebraic integers $\alpha_1, \ldots, \alpha_q$ are coprime (have g.c.d. $(1)$)” is thus independent of any reference to a particular number field, and is equivalent to the statement: There are algebraic integers $\lambda_1, \ldots, \lambda_q$ such that
\[\lambda_1 \alpha_1 + \cdots + \lambda_q \alpha_q = 1.\]
It is then a remarkable fact, following immediately from our conventions, that if there are any integers $\lambda$ at all with this property, they can always be chosen from the number field generated by $\alpha_1, \ldots, \alpha_q$.

But we should emphasize that an ideal $\mathfrak{a}$ singles out certain number fields, in that $\mathfrak{a}$ does not in general lie in every number field in the sense of the definition above. For example,
\[\mathfrak{a} = (5, \sqrt{10}) = (\sqrt{5}),\]
because the square is $(5)$. Thus $\mathfrak{a}$ belongs, for example, to both quadratic number fields $k(\sqrt{10})$ and $k(\sqrt{5})$, but not to the field $k(1)$.

An ideal is prime only with respect to a particular field in which it lies.

If we now put these concepts together with the theorems on ideal numbers in \Go{\Here-34}{§ 33}, we get the following. If $\mathfrak{a}$ is an ideal in $k$ and $\mathfrak{a}^h$ is equal to the principal ideal $(\omega)$ in $k$, then by our present conventions the equation
\[\mathfrak{a} = (\sqrt[h]{\omega})\]
makes sense, and it is a true equation. Further, if the number $\Alpha$ in the system of ideal numbers for $k$ is assigned to the ideal $\mathfrak{a}$, then again $\mathfrak{a} = (\Alpha)$. All the ideal numbers belong to a field of relative degree $h$ over $k$, and this fact can then also be expressed as follows: If $h$ is the class number of $k$, there is a relative field of relative degree $h$ over $k$ in which all ideals of $k$ become principal ideals. This requirement, incidentally, does not determine the relative field uniquely. Nor need its class number be 1.

\setcounter{footnote}{0}\PaperStart{39}{§ 38. Relative norms of numbers and ideals. Relative different and relative discriminant}
\SecTitle{\Pg{141}§~38.}{\Example{94}Relative norms of numbers and ideals. \Example{90}Relative different and relative discriminant.}

If $\Alpha$ is any number in $K$ and its relative conjugates with respect to $k$ are $\Alpha^{(i)}$ $(i = 1, \ldots m)$, then
\[\begin{aligned} S_k(\Alpha) &= \Alpha^{(1)} + \Alpha^{(2)} + \cdots + \Alpha^{(m)} \\ N_k(\Alpha) &= \Alpha^{(1)} \cdot \Alpha^{(2)} \cdots \Alpha^{(m)}\end{aligned}\]
are called the \textbf{relative trace} and \textbf{relative norm} of $\Alpha$ (with respect to $k$). They are numbers in $k$. If $S$ and $s$ denote the traces in $K$ and in $k$ with respect to $k(1)$, and likewise $N$ and $n$ the norms in $K$ and $k$, then by Theorem \Go{\Here-th-t-59}{59} we have
\FA{0-74}\[S(\Alpha) = s(S_k(\Alpha)); \quad N(\Alpha) = n(N_k(\Alpha)). \tag{74}\]
The number
\[\delta_k(\Alpha^{(q)}) = \prod\limits_{i=1,\, i \neq q}^{m} (\Alpha^{(q)} - \Alpha^{(i)})\]
is called the \textbf{relative different} of $\Alpha^{(q)}$ in the field $K^{(q)}$ with respect to $k$; it is a number in the field $K^{(q)}$. If
\[\Phi(x) = \prod\limits_{i=1}^{m} (x - \Alpha^{(i)}) = x^m + \alpha_1 x^{m-1} + \cdots + \alpha_{m-1} x + \alpha_m\]
(where the $\alpha_r$ are clearly numbers in $k$), then
\[\delta_k(\Alpha) = \Phi'(\Alpha).\]
The product
\[\begin{aligned} d_k(\Alpha) &= \prod\limits_{1 \leq i < q \leq m} (\Alpha^{(i)} - \Alpha^{(q)})^2 = (-1)^{\frac{m(m-1)}{2}} \prod\limits_{i=1}^{m} \Phi'(\Alpha^{(i)}) \\ &= (-1)^{\frac{m(m-1)}{2}} N_k(\delta_k(\Alpha))\end{aligned}\]
is called the \textbf{relative discriminant} of $\Alpha$; it is a number in $k$.

If $\mathfrak{A}$ is an ideal in $K$, its relative conjugate ideal $\mathfrak{A}^{(i)}$ is formed by replacing every number $\Alpha$ of $\mathfrak{A}$ by $\Alpha^{(i)}$. Clearly, for two ideals $\mathfrak{A}, \mathfrak{B}$ we have
\[(\mathfrak{A} \cdot \mathfrak{B})^{(i)} = \mathfrak{A}^{(i)} \cdot \mathfrak{B}^{(i)}.\]

\emph{Definition:} The \textbf{relative norm of $\mathfrak{A}$} with respect to $k$ is the ideal
\[N_k(\mathfrak{A}) = \mathfrak{A}^{(1)} \cdot \mathfrak{A}^{(2)} \cdots \mathfrak{A}^{(m)}.\]
Here $N_k(\mathfrak{A}\mathfrak{B}) = N_k(\mathfrak{A}) \cdot N_k(\mathfrak{B})$.

\AtKey{\Here-th-t-107}\emph{Theorem 107. The ideal $N_k(\mathfrak{A})$ is an ideal in $k$. If $k$ is the rational number field, then $N_k(\mathfrak{A}) = (N(\mathfrak{A}))$.}

\Pg{142}For let us first take an integral ideal $\mathfrak{A} = (\Alpha_1, \ldots, \Alpha_s)$, where the $\Alpha$ are numbers in $K$. Then by \Go{\Here-29}{§ 28}, for any variables $u_1, \ldots u_s$, the content of the conjugate polynomials
\[F^{(i)}(u) = \Alpha_1^{(i)} u_1 + \cdots + \Alpha_s^{(i)} u_s\]
is equal to $\mathfrak{A}^{(i)}$. Hence by Theorem \Go{\Here-th-t-87}{87},
\[\mathfrak{A}^{(1)} \cdots \mathfrak{A}^{(m)} = I(F^{(1)}) \cdots I(F^{(m)}) = I(F^{(1)} \cdots F^{(m)}).\]
But the polynomial
\[Q(u) = F^{(1)} \cdot F^{(2)} \cdots F^{(m)}\]
is clearly a polynomial over $k$, so $I(Q)$ is an ideal in $k$. This proves the first half of Theorem \Go{\Here-th-t-107}{107} once we recall that every ideal can be written as the quotient of two integral ideals and that by definition
\[N_k\left(\frac{\mathfrak{A}}{\mathfrak{B}}\right) = \frac{N_k(\mathfrak{A})}{N_k(\mathfrak{B})}.\]
To prove the second part of Theorem \Go{\Here-th-t-107}{107}, let $h$ be the class number of $K$, say. Then $\mathfrak{A}^h = (\Alpha)$, where $\Alpha$ is a certain number in $K$, and
\[N_k(\mathfrak{A})^h = N_k(\mathfrak{A}^h) = N((\Alpha)) = (N(\Alpha)).\]
Since
\[\pm N(\Alpha) = N(\mathfrak{A}^h) = N(\mathfrak{A})^h = a^h, \quad \text{where} \quad a = N(\mathfrak{A}),\]
we therefore have
\[N_k(\mathfrak{A})^h = (a)^h, \quad N_k(\mathfrak{A}) = (a).\]
So Theorem \Go{\Here-th-t-88}{88} of \Go{\Here-30}{§ 29}, which was proved there only for Galois number fields, is now seen to hold for every number field, and at the same time the name “norm of $\mathfrak{A}$” for the number of residue classes mod. $\mathfrak{A}$ has been justified.

\AtKey{\Here-th-t-108}\emph{Theorem 108. For each prime ideal $\mathfrak{P}$ of $K$ there is exactly one prime ideal $\mathfrak{p}$ in $k$ divisible by $\mathfrak{P}$. Then}
\[N_k(\mathfrak{P}) = \mathfrak{p}^{f_1},\]
\emph{where $f_1$ is a natural number $\leq m$. $f_1$ is called the \textbf{relative degree of $\mathfrak{P}$ with respect to $k$.} $\mathfrak{p}$ decomposes in $K$ into at most $m$ factors.}

For by Theorem \Go{\Here-th-t-107}{107}, $N_k(\mathfrak{P})$ is an ideal in $k$ that by definition is divisible by $\mathfrak{P}$. If we decompose $N_k(\mathfrak{P})$ into its prime factors in $k$, then by the fundamental theorem $\mathfrak{P}$ must divide at least one of these prime ideals in $k$. If $\mathfrak{P}$ divided two distinct prime ideals $\mathfrak{p}_1, \mathfrak{p}_2$ in $k$, it would also have to be a divisor of $(\mathfrak{p}_1, \mathfrak{p}_2) = 1$, which cannot be the case. So there is \Pg{143}exactly one prime ideal $\mathfrak{p}$ in $k$ divisible by $\mathfrak{P}$. If, say, the decomposition of $\mathfrak{p}$ into prime ideals in $K$ is
\[\mathfrak{p} = \mathfrak{P}_1 \cdot \mathfrak{P}_2 \cdots \mathfrak{P}_v,\]
then for the relative norm we have
\[N_k(\mathfrak{P}_1) \cdot N_k(\mathfrak{P}_2) \cdots N_k(\mathfrak{P}_v) = N_k(\mathfrak{p}) = \mathfrak{p}^m.\]
By the preceding theorem every factor on the left is an ideal in $k$, and by this equation it must clearly be a power of $\mathfrak{p}$:
\[N_k(\mathfrak{P}_i) = \mathfrak{p}^{f_i} \quad \text{and} \quad f_1 + f_2 + \cdots f_v = m; \quad \text{so} \quad f_i \leq m \quad \text{and} \quad v \leq m.\]

\AtKey{\Here-th-t-109}\emph{Theorem 109. If $N$ denotes the norm in $K$ and $n$ the norm in $k$, then for every ideal $\mathfrak{A}$ in $K$ we have}
\[N(\mathfrak{A}) = n(N_k(\mathfrak{A})).\]

For every number $\Alpha$ in $K$, this assertion follows directly from \FR{0-74}{(74)}. Theorem \Go{\Here-th-t-107}{107}, or just considering the principal ideal $\mathfrak{A}^h$, shows that it also holds for every ideal in $K$.

\AtKey{\Here-th-t-110}\emph{Theorem 110. If the relative degree of the prime ideal $\mathfrak{P}$ is $1$, then every number in $K$ is congruent modulo $\mathfrak{P}$ to a number in $k$.}

For by Theorem \Go{\Here-th-t-108}{108}, $N(\mathfrak{P}) = n(\mathfrak{p})^{f_1}$. So for $f_1 = 1$ the number of residue classes mod. $\mathfrak{P}$ in $K$ is equal to the number of residue classes mod. $\mathfrak{p}$ in $k$. But if a number $\alpha$ in $k$ is divisible by $\mathfrak{P}$, then $(\alpha, \mathfrak{p})$ is divisible at least by $\mathfrak{P}$, hence $\neq (1)$ and, as an ideal in $k$, necessarily $= \mathfrak{p}$. Thus a system of numbers in $k$ incongruent mod. $\mathfrak{p}$ is also incongruent mod. $\mathfrak{P}$, and consequently there are $n(\mathfrak{p}) = N(\mathfrak{P})$ numbers in $k$ that are incongruent modulo $\mathfrak{P}$.

Let us make a special note of the following fact: If a number $\Alpha$ in $K$ is \emph{equal to its relative conjugates}, then by Theorem \Go{\Here-th-t-56}{56} it is a number in $k$. \emph{But the corresponding statement for ideals is not true.} For example, in $K(\sqrt{5})$ the ideal $(\sqrt{5})$ equals its conjugate with respect to $k(1)$ but is not an ideal in $k(1)$.

Finally, the concepts of \Go{\Here-37}{§ 36} can be carried over to relative fields and lead to a definition of the relative discriminant.

\emph{Definition:} The set of numbers $\Delta$ in $K$ for which the relative trace satisfies
\[S_k(\Delta\Alpha) = \text{an integer}\]
for every integer $\Alpha$ in $K$ consists of the numbers of a certain ideal $\mathfrak{M}$ in $K$. Then
\[\frac{1}{\mathfrak{M}} = \mathfrak{D}_k\]
\Pg{144}is an integral ideal and is called the \textbf{relative different of $K$ with respect to $k$.}

The proof runs parallel to that of Theorem \Go{\Here-th-t-101}{101}.

\AtKey{\Here-th-t-111}\emph{Theorem 111. If $\mathfrak{D}, \mathfrak{d}$ are the differents of $K$ and $k$, then for the relative different $\mathfrak{D}_k$ we have the relation}
\FA{0-75}\[\mathfrak{D} = \mathfrak{D}_k \cdot \mathfrak{d}. \tag{75}\]

\emph{Proof}: Let $\Delta$ be a number in $K$ such that $\Delta\mathfrak{D}_k\mathfrak{d}$ is integral. Then for every integer $\Alpha$ the definition of $\mathfrak{D}_k$ gives
\FA{0-76}\[\mathfrak{d} S_k(\Delta\Alpha) \text{ is integral}, \tag{76}\]
since for every number $\xi$ in $k$ divisible by $\mathfrak{d}$ the common value in
\[S_k(\Delta\Alpha\xi) = \xi S_k(\Delta\Alpha)\]
is an integer. By \FR{0-76}{(76)} and the definition of $\mathfrak{d}$, $s(S_k(\Delta\Alpha))$ is an integer. So $S(\Delta\Alpha)$ is an integer, and hence
\[\mathfrak{D}\Delta \text{ is integral}, \quad \text{if} \quad \mathfrak{D}_k \cdot \mathfrak{d}\Delta \text{ is integral}.\]
Conversely, if $\mathfrak{D}\Delta$ is integral, then for every integer $\Alpha$ in $K$ and every integer $\xi$ in $k$, $S(\Delta\Alpha\xi)$ is also an integer, so
\[s(S_k(\Delta\Alpha\xi)) = s(\xi S_k(\Delta\Alpha)) \text{ is integral};\]
hence
\[\mathfrak{d} S_k(\Delta\Alpha) \text{ is integral}, \quad \text{that is,} \quad S_k(\varrho\Delta\Alpha) \text{ is integral}\]
for any number $\varrho$ of $\mathfrak{d}$ in $k$. Therefore $\varrho\Delta\mathfrak{D}_k$ is integral, and so we have shown that $\mathfrak{D}_k\mathfrak{d}\Delta$ is also integral if $\mathfrak{D}\Delta$ is integral, which proves Theorem \Go{\Here-th-t-111}{111}.

The importance of the relative different, already apparent from this simple equation \FR{0-75}{(75)}, will become clearer still when we prove the following fact, which can also serve as a definition of $\mathfrak{D}_k$:

\AtKey{\Here-th-t-112}\emph{Theorem 112. The relative different of $K$ is the g.c.d. of all the relative differents with respect to $k$ of integers of $K$.}

To prove this theorem we proceed in almost exactly the same way as in the proof of Theorem \Go{\Here-th-t-105}{105} in \Go{\Here-37}{§ 36}:

If $\Theta$ is an integer that generates the field $K$, we mean by the \textbf{relative ring} $R_k(\Theta)$ the set of all numbers
\[\alpha_0 + \alpha_1 \Theta + \cdots + \alpha_{m-1} \Theta^{m-1},\]
where $\alpha_0, \ldots \alpha_{m-1}$ run through all the integers of $k$. If $\Phi(x)$ is the irreducible polynomial over $k$ with leading coefficient 1 that has $\Theta$ as a root, then the following lemmas hold, with proofs as in \Go{\Here-37}{§ 36}:

\Pg{145}\emph{Lemma} a): If $\Alpha$ is a number in $K$ such that $\Alpha\mathfrak{D}_k$ is integral, then $\Alpha$ can be written in the form
\[\Alpha = \frac{\Beta}{\Phi'(\Theta)},\]
where $\Beta$ is a number in $R_k(\Theta)$. So $\Phi'(\Theta)$ is divisible by $\mathfrak{D}_k$.

\emph{Lemma} b): For every number $\Beta$ in $R_k(\Theta)$ we have
\[S_k\left(\frac{\Beta}{\Phi'(\Theta)}\right) \text{ is integral}.\]

\AtKey{\Here-th-t-113}\emph{Theorem 113. The g.c.d. of all ideals in $K$ that contain only numbers from $R_k(\Theta)$ is $\mathfrak{F}$, where $\mathfrak{F}\mathfrak{D}_k = \Phi'(\Theta)$.}

\emph{Lemma} c): For every prime ideal $\mathfrak{P}$ in $K$ there are relative rings $R_k(\Theta)$ for which $\mathfrak{P}$ does not divide $\mathfrak{F} = \Phi'(\Theta)\mathfrak{D}_k^{-1}$.

For let $\mathfrak{p}$ be the prime ideal in $k$ divisible by $\mathfrak{P}$, so that
\[\mathfrak{p} = \mathfrak{P}^e\mathfrak{A}, \quad \text{where} \quad (\mathfrak{A}, \mathfrak{P}) = 1.\]
By $\Alpha$ we mean a primitive root mod. $\mathfrak{P}$ such that every integer in $K$ is congruent modulo every power of $\mathfrak{P}$ to a number in $R_k(\Alpha)$, and such that
\[\Alpha \equiv 0 \pmod{\mathfrak{A}}.\]
Finally, let $\beta$ be a number in $k$ divisible by $\Phi'(\Alpha) = \mathfrak{D}_k\mathfrak{F}$, and let $\mathfrak{p}^b$ be the highest power of $\mathfrak{p}$ dividing $\beta$. A suitable power of $\beta$, say $\alpha = \beta^h$, can then be factored into two numbers in $k$:
\[\begin{aligned} \alpha &= \pi \cdot \mu, \quad \text{where} \quad \pi = \mathfrak{p}^{hb},\ (\mu, \mathfrak{p}) = 1. \\ \alpha &\equiv 0 \pmod{\mathfrak{F}\mathfrak{D}_k}.\end{aligned}\]
Now given an arbitrary integer $\Delta$ in $K$, find a number $\Gamma$ in $R_k(\Alpha)$ such that
\[\Delta \equiv \Gamma \pmod{\mathfrak{P}^{ehb}}.\]
The number $\Beta\mu\Alpha^{hb} = (\Delta - \Gamma)\mu\Alpha^{hb}$ is then divisible by $\mathfrak{D}_k\mathfrak{F} = \Phi'(\Alpha)$, because
\[\frac{\Beta\mu\Alpha^{hb}}{\Phi'(\Alpha)} = \frac{\pi\mu}{\mathfrak{D}_k\mathfrak{F}} \frac{\Beta\Alpha^{hb}}{\pi} = \frac{\alpha}{\mathfrak{D}_k\mathfrak{F}} \cdot \frac{\Beta\Alpha^{hb}}{\mathfrak{P}^{ehb}\mathfrak{A}^{hb}} \text{ is integral}.\]
Applying Lemma a), we therefore get for every $\Delta$ a representation
\[\Delta\mu\Alpha^{hb} = \text{a number in } R_k(\Alpha),\]
which by Theorem \Go{\Here-th-t-113}{113} shows that $\mu\Alpha^{hb}$ is an ideal divisible by $\mathfrak{F}$, and so $\mathfrak{F}$ is certainly relatively prime to $\mathfrak{P}$.

This also proves Theorem \Go{\Here-th-t-112}{112}.

\Pg{146}We then define the \textbf{relative discriminant of $K$ with respect to $k$} to be the relative norm of the relative different of $K$. By Theorem \Go{\Here-th-t-103}{103}, the discriminant ideal so defined with respect to $k(1)$ also agrees with the ideal $(d)$, where $d$ is the discriminant of $K$. But we must distinguish the discriminant of a field, which is one particular number $d$, from the relative discriminant of the same field with respect to $k(1)$, which is an ideal, namely $(d)$.

We close our study of differents by proving one last theorem, which for the ground field $k = k(1)$ takes up our general question at the beginning of \Go{\Here-30}{§ 29}:

\AtKey{\Here-th-t-114}\emph{Theorem 114: If a power higher than the first of a prime ideal $\mathfrak{P}$ of $K$ divides a prime ideal $\mathfrak{p}$ of $k$, then $\mathfrak{P}$ is a factor of the relative different of $K$ with respect to $k$. So there can be only finitely many such prime ideals $\mathfrak{P}$.}

For the proof, let the decomposition of $\mathfrak{p}$ in $K$ be, say,
\[\mathfrak{p} = \mathfrak{P}^e\mathfrak{A}, \quad \text{where} \quad (\mathfrak{A}, \mathfrak{P}) = 1,\ e \geq 2.\]
For every integer $\Alpha$ in $K$ we now have, by the properties of the binomial coefficients $\binom{p}{n}$ that we have often used,
\FA{0-77}\[S_k(\Alpha)^p \equiv S_k(\Alpha^p) \pmod{p}, \quad \text{hence also} \quad \text{mod. } \mathfrak{p}, \tag{77}\]
where $p$ is the rational prime divisible by $\mathfrak{p}$. Now if we choose
\[\Alpha \equiv 0 \pmod{\mathfrak{P}^{e-1}\mathfrak{A}},\]
then since $e \geq 2$ we have
\FA{0-78}\[\Alpha^p \equiv 0 \pmod{\mathfrak{p}},\ S_k(\Alpha^p) \equiv 0 \pmod{\mathfrak{p}}. \tag{78}\]
Hence by \FR{0-77}{(77)} it follows from \FR{0-78}{(78)} that
\FA{0-79}\[S_k(\Alpha) \equiv 0 \pmod{\mathfrak{p}}, \quad \text{if} \quad \Alpha \equiv 0 \pmod{\mathfrak{P}^{e-1}\mathfrak{A}}. \tag{79}\]
Now let $\alpha$ be a number in $k$ that is not an integer and has ideal denominator $\mathfrak{p}$,
\[\alpha = \frac{\mathfrak{a}}{\mathfrak{p}},\ (\mathfrak{a}, \mathfrak{p}) = 1.\]
Then by \FR{0-79}{(79)}
\[\alpha S_k(\Alpha) = S_k(\alpha\Alpha) \text{ is integral}\]
as $\Alpha$ runs through all the numbers of $\mathfrak{P}^{e-1}\mathfrak{A}$, that is, as $\alpha\Alpha$ runs through all the numbers of $\frac{\mathfrak{a}}{\mathfrak{P}}$. So by definition $\mathfrak{P}$ divides the relative different $\mathfrak{D}_k$.

The converse of Theorem \Go{\Here-th-t-114}{114} is also true, but harder to prove. Here we deal only with the special case in which $K$ is a relative Galois extension.

\AtKey{\Here-th-t-115}\Pg{147}\emph{Theorem 115. Let $K$ be identical with all its relative conjugate fields with respect to $k$ (that is, let $K$ be a relative Galois extension). Then the only prime ideals of $K$ that divide the relative different $\mathfrak{D}_k$ of $K$ are those that divide a prime ideal of $k$ to a power higher than the first.}

For if $\mathfrak{p}$ is a prime ideal in $k$ and $\mathfrak{P}$ is a prime divisor of $\mathfrak{p}$ in $K$ whose square does not divide $\mathfrak{p}$, then the relative conjugate prime ideals $\mathfrak{P}^{(i)}$ also divide $\mathfrak{p}$ to exactly the first power. The relative norm $\mathfrak{p}^f$ of $\mathfrak{P}$ is the product of all the $\mathfrak{P}^{(i)}$, and so these coincide in groups of $f$: there are exactly $\frac{m}{f}$ distinct ideals among the $\mathfrak{P}^{(i)}$. Let $\mathfrak{P}^{(1)}, \ldots \mathfrak{P}^{(f)}$, say, be those identical with $\mathfrak{P}$.

To prove Theorem \Go{\Here-th-t-115}{115}, it is then enough by Theorem \Go{\Here-th-t-112}{112} to give a number $\Alpha$ in $K$ whose relative different is not divisible by this $\mathfrak{P}$. We choose $\Alpha$ to be a primitive root mod. $\mathfrak{P}$ that is divisible by $\mathfrak{p} \cdot \mathfrak{P}^{-1}$. Now by the above, $\mathfrak{P}^{(f+1)}, \ldots \mathfrak{P}^{(m)}$ are different from $\mathfrak{P}$, so
\[\frac{\mathfrak{p}}{\mathfrak{P}^{(i)}} \text{ is divisible by } \mathfrak{P} \text{ for } i = f + 1, \ldots, m.\]
Hence
\[\Alpha^{(i)} \equiv 0 \pmod{\mathfrak{P}} \text{ for } i = f + 1, \ldots, m.\]
If on the other hand we put
\[\Phi(x) = \prod\limits_{r=1}^{m}(x - \Alpha^{(r)}),\]
a polynomial over $k$, then by \FR{0-44}{(44)} we have
\[\Phi(x)^{n(\mathfrak{p})} \equiv \Phi(x^{n(\mathfrak{p})}) \pmod{\mathfrak{p}}.\]
Thus $\Phi(x) \equiv 0 \pmod{\mathfrak{P}}$ has, at any rate, the roots $0, \Alpha, \Alpha^{n(\mathfrak{p})}, \ldots, \Alpha^{n(\mathfrak{p})^{f-1}}$. Since $\Alpha$ is a primitive root mod. $\mathfrak{P}$, these $f + 1$ numbers are certainly distinct mod. $\mathfrak{P}$. By the decomposition of $\Phi(x)$ into factors, at least $f + 1$ of the numbers $\Alpha^{(1)}, \ldots \Alpha^{(m)}$ must therefore be distinct mod. $\mathfrak{P}$. And since the last $m - f$ are congruent to zero mod. $\mathfrak{P}$, the numbers $\Alpha^{(1)}, \ldots \Alpha^{(f)}$ are distinct mod. $\mathfrak{P}$, and consequently the relative different
\[\delta_k(\Alpha^{(1)}) = (\Alpha^{(1)} - \Alpha^{(2)}) \ldots (\Alpha^{(1)} - \Alpha^{(m)})\]
is not divisible by $\mathfrak{P}$. This proves our theorem.

\setcounter{footnote}{0}\PaperStart{40}{§ 39. Decomposition laws in the relative fields K(ˡ√μ)}
\SecTitle{\Pg{148}§~39.}{Decomposition laws in the relative fields $K(\sqrt[l]{\mu})$.}

As our most important example, we will study here the decomposition laws for the prime ideals of a ground field $k$ in a relative field $K$ formed by adjoining an $l$\textsuperscript{th} root of a number $\mu$ in $k$. We make the following

\emph{Hypotheses}: Let $l$ be a positive rational prime (2 included). And let the field $k$ contain the $l$\textsuperscript{th} root of unity $\zeta = e^{\frac{2\pi i}{l}}$.

\emph{Lemma}: The numbers $1 - \zeta^{a}\Sic{43}(a \not\equiv 0 \pmod{l})$ are all associated with one another. The ideal equation
\FA{0-80}\[(l) = (1 - \zeta)^{l-1} \tag{80}\]
holds. For let $a, a_1$ be rational integers coprime to $l$, and choose the positive rational integer $b$ so that
\[ab \equiv a_1 \pmod{l}, \quad \text{so} \quad \zeta^{a_1} = \zeta^{ab}.\]
Then
\[\frac{1 - \zeta^{a_1}}{1 - \zeta^a} = \frac{1 - \zeta^{ab}}{1 - \zeta^a} = 1 + \zeta^a + \zeta^{2a} + \cdots + \zeta^{(b-1)a},\]
which is consequently an integer. The same follows in the same way for the reciprocal quotient, which must therefore be a unit.

Further, the polynomial satisfies
\[1 + x + x^2 + \cdots + x^{l-1} = \frac{x^l - 1}{x - 1} = (x - \zeta)(x - \zeta^2) \cdots (x - \zeta^{l-1}),\]
and for $x = 1$ this gives
\[l = (1 - \zeta)(1 - \zeta^2) \cdots (1 - \zeta^{l-1}),\]
from which the ideal equation \FR{0-80}{(80)} follows by what we have just shown.

Incidentally, this lemma also shows that the field $k(\zeta)$ has degree exactly $l - 1$. For by \Go{\Here-31}{§ 30} its degree is at most $\varphi(l) = l - 1$; on the other hand, by \FR{0-80}{(80)} the prime $l$ becomes the $(l - 1)$\textsuperscript{th} power of an ideal in it. So by Theorem \Go{\Here-th-t-81}{81} its degree is at least $l - 1$, and hence exactly $l - 1$. Moreover, it follows that $1 - \zeta$ is a prime ideal in $k(\zeta)$.

\AtKey{\Here-th-t-116}\emph{Theorem 116. If $\mu$ is a number in $k$ that is not the $l$\textsuperscript{th} power of a number in $k$, then the field $K(\sqrt[l]{\mu}; k)$ has relative degree $l$ with respect to $k$. It is identical with its relative conjugate fields.}

The number $\Mu = \sqrt[l]{\mu}$ (with an arbitrary choice of root) satisfies the equation $x^l - \mu = 0$, whose roots are the $l$ numbers
\[\zeta^a\Mu \qquad (a = 0, 1, \ldots l - 1).\]
\Pg{149}All the relative conjugates of $\Mu$ must be among them. Let these be the $m$ $(m \leq l)$ numbers $\zeta^{a_1}\Mu, \ldots \zeta^{a_m}\Mu$. Their product, as the relative norm of $\Mu$, is a number in $k$. Thus $\Mu^m$ belongs to $k$, but so does $\Mu^l = \mu$. Now if $m < l$, then $m$ is coprime to $l$, since $l$ is prime. Hence $\Mu$ itself can be written as a product of powers of $\Mu^l$ and $\Mu^m$ and is therefore a number in $k$, so that the relative degree is then $m = 1$. Thus the only possibilities are $m = 1$ or $m = l$, which proves the theorem.

From now on we assume that the relative degree of $K(\sqrt[l]{\mu}; k)$ is $l$. The numbers $\Mu_1 = \sqrt[l]{\mu_1}$ and $\Mu_2 = \sqrt[l]{\mu_2}$ clearly generate the same relative field if there is an equation
\[\mu_1^a \mu_2^b = \alpha^l,\]
where $\alpha$ is a number in $k$ and $a$ and $b$ are rational integers not divisible by $l$. Every number in $K$ can be written in exactly one way in the form
\[\Alpha = \alpha_0 + \alpha_1 \Mu + \cdots + \alpha_{l-1} \Mu^{l-1},\]
where $\alpha_0, \ldots \alpha_{l-1}$ are numbers in $k$. The relative conjugates of $\Alpha$ are found by replacing $\Mu$ in turn by $\zeta\Mu, \zeta^2\Mu, \ldots \zeta^{l-1}\Mu$. In general, let $s\Alpha$ denote the relative conjugate that results when $\Mu$ is replaced by $\zeta\Mu$:
\[\begin{aligned} s\Alpha &= \alpha_0 + \alpha_1(\zeta\Mu) + \alpha_2(\zeta\Mu)^2 + \cdots + \alpha_{l-1}(\zeta\Mu)^{l-1} \\ s\Mu &= \zeta\Mu;\end{aligned}\]
and for every rational integer $n (n \geq 1)$ put
\[s^1\Alpha = s\Alpha,\ s^n\Alpha = s(s^{n-1}\Alpha), \quad \text{so} \quad s^n\Mu = \zeta^n\Mu,\]
so that we always have
\[s^l\Alpha = s^{2l}\Alpha = \cdots = s^{ml}\Alpha = \Alpha\]
for every positive rational integer $m$. These $l$ “substitutions” $s, s^2, \ldots s^l$ then clearly form a cyclic group of order $l$, with $s^l$ playing the role of the unit element. The negative powers of $s$ are then defined as in \Go{\Here-6}{§ 5}:
\[s^0\Alpha = \Alpha,\ s^{-1}\Alpha = s^{l-1}\Alpha,\ s^{-n}\Alpha = s^{n(l-1)}\Alpha. \qquad (n > 0).\]
It follows at once from Theorem \Go{\Here-th-t-55}{55}: \emph{Every rational equation between numbers $\Alpha_1, \Alpha_2, \ldots$ in $K$ with coefficients in $k$ remains true when all the $\Alpha_1, \Alpha_2, \ldots$ are simultaneously replaced by $s\Alpha_1, s\Alpha_2, \ldots$, and hence also when they are replaced by $s^m\Alpha_1, s^m\Alpha_2, \ldots$.}

In view of this fact, the cyclic group $(s, s^2, \ldots s^{l-1}, s^l)$ is called the Galois group of the field $K$ \Pg{150}with respect to $k$, and $K$ is called a \emph{\Example{97}relatively cyclic field} with respect to $k$.

Since the relative degree $l$ is prime, by Theorem \Go{\Here-th-t-54}{54} a number $\Alpha$ in $K$ is either different from all the numbers $s\Alpha, s^2\Alpha, \ldots s^{l-1}\Alpha$ or equal to all of them.

We also use the substitution symbols $s^m$ for ideals: let $s^m\mathfrak{A}$ denote the conjugate of $\mathfrak{A}$ that results when all the numbers $\Alpha$ of $\mathfrak{A}$ are replaced by $s^m\Alpha$.

\AtKey{\Here-th-t-117}\emph{Theorem 117. The only possibilities for the behavior of a prime ideal $\mathfrak{p}$ of $k$ on passing to $K$ are the following:}

\emph{$\mathfrak{p}$ remains a prime ideal in $K$ as well,}

\emph{or $\mathfrak{p}$ becomes the $l$\textsuperscript{th} power of a prime ideal in $K$,}

\emph{or $\mathfrak{p}$ becomes the product of $l$ distinct prime ideals in $K$.}

For let $\mathfrak{P}$ be a prime ideal in $K$ that divides $\mathfrak{p}$. Then by Theorem \Go{\Here-th-t-107}{107} the relative norm of $\mathfrak{P}$ is
\[\mathfrak{P} \cdot s\mathfrak{P} \cdots s^{l-1}\mathfrak{P} = \mathfrak{p}^{f_1},\]
where $f_1$ is the relative degree of $\mathfrak{P}$. So no prime ideals other than the $s^m\mathfrak{P}$ divide $\mathfrak{p}$. Now either $\mathfrak{P}$ is equal to \emph{one} $s^m\mathfrak{P} (m \not\equiv 0 \pmod{l})$ and hence to all $s^m\mathfrak{P}$, in which case for some rational integer $a$ we have
\[\mathfrak{p} = \mathfrak{P}^a,\]
and taking relative norms gives $\mathfrak{p}^l = \mathfrak{p}^{f_1 a}$, $l = f_1 a$. So either $a = 1$ and $\mathfrak{p}$ remains a prime ideal in $K$, or $a = l$ and $\mathfrak{p}$ becomes the $l$\textsuperscript{th} power of a prime ideal $\mathfrak{P}$. Or, in the second case, $\mathfrak{P}$ is different from all its relative conjugate ideals, and so there is a decomposition
\[\mathfrak{p} = \mathfrak{P}^a \cdot (s\mathfrak{P})^{a_1} \cdots (s^{l-1}\mathfrak{P})^{a_{l-1}}.\]
Applying the substitutions $s, s^2, \ldots s^{l-1}$ to this gives
\[a = a_1 = \cdots = a_{l-1}\]
and
\[\begin{gathered} \mathfrak{p} = (\mathfrak{P} \cdot s\mathfrak{P} \cdots s^{l-1}\mathfrak{P})^a = \mathfrak{p}^{f_1 a} \\ 1 = f_1 a, \quad a = f_1 = 1.\end{gathered}\]
In this case $\mathfrak{p}$ is the product of the $l$ distinct conjugate ideals $\mathfrak{P}, \ldots s^{l-1}\mathfrak{P}$, all of relative degree 1.

\AtKey{\Here-th-t-118}\emph{Theorem 118. Let the exact power of the prime ideal $\mathfrak{p}$ dividing the number $\mu$ be $\mathfrak{p}^a$. If $a$ is not divisible by $l$, then $\mathfrak{p}$ becomes the $l$\textsuperscript{th} power of a prime ideal in $K$: $\mathfrak{p} = \mathfrak{P}^l$. But if $a = 0$ and $\mathfrak{p}$ does not divide $l$, then $\mathfrak{p}$ becomes the product of $l$ distinct prime ideals in $K$ if the congruence}
\Pg{151}\[\mu \equiv \xi^l \pmod{\mathfrak{p}}\]
\emph{can be solved by an integer $\xi$ in $k$, whereas $\mathfrak{p}$ remains a prime ideal in $K$ if the congruence has no solution.}

\emph{Proof}: I. If $a$ is not divisible by $l$, we may assume $a = 1$. For if we choose $\beta$ to be an integer in $k$ divisible by $\mathfrak{p}$ but not by $\mathfrak{p}^2$, then, since $(a, l) = 1$, we can choose rational integers $x, y$ so that $\mu^* = \mu^x \beta^{ly}$ is divisible by $\mathfrak{p}$ but not by $\mathfrak{p}^2$, while $\sqrt[l]{\mu^*}$ generates the same relative field as $\sqrt[l]{\mu}$. And for this $\mu^*$ the new exponent is $a = 1$, which is what we will therefore assume already for $\mu$. Now for the ideal
\[\mathfrak{P} = (\mathfrak{p}, \sqrt[l]{\mu})\]
the $l$\textsuperscript{th} power is $\mathfrak{P}^l = (\mathfrak{p}^l, \mu) = \mathfrak{p}$. Hence by Theorem \Go{\Here-th-t-108}{108}, $\mathfrak{P}$ is a prime ideal in $K$.

II. Let $a$ be divisible by $l$. Then again we replace $\mu$ by a $\mu^* = \mu\beta^{-a} = \mu\left(\beta^{-\frac{a}{l}}\right)^l\Sic{44}$ that generates the same field $K = K(\sqrt[l]{\mu^*})$ and for which the corresponding exponent is $a = 0$.

II 1. So let $\mathfrak{p}$ divide neither $l$ nor $\mu$, and let there be a $\xi$ in $k$ such that
\[\mu \equiv \xi^l \pmod{\mathfrak{p}}.\]
Thus $\mathfrak{p}$ divides the product
\FA{0-81}\[\mu - \xi^l = (\Mu - \xi)(s\Mu - \xi) \cdots (s^{l-1}\Mu - \xi); \tag{81}\]
but it divides none of the factors, for as an ideal in $k$ it would then divide all the (relative conjugate) factors, and hence also the difference of two of them, that is,
\[\mathfrak{p}/\zeta^a\Mu - \zeta^b\Mu, \quad \mathfrak{p}/(\zeta^a - \zeta^b)\Mu.\]
But since $\mathfrak{p}$ is coprime to $\Mu$, it would have to divide $\zeta^a - \zeta^b$, that is, by the lemma, it would have to divide $l$, contrary to the hypothesis. So $\mathfrak{p}$ is not a prime ideal in $K$, and
\[\mathfrak{P} = (\mathfrak{p}, \Mu - \xi)\]
is a divisor of $\mathfrak{p}$ different from 1 and distinct from its relative conjugates. Its relative norm is clearly $\mathfrak{p}$.

II 2. Let $\mathfrak{p}$ divide neither $l$ nor $\mu$, and let $\mathfrak{p}$ decompose into $l$ distinct factors in $K$:
\[\mathfrak{p} = \mathfrak{P} \cdot s\mathfrak{P} \cdots s^{l-1}\mathfrak{P}.\]
Thus $\mathfrak{P}$ has relative degree 1. By Theorem \Go{\Here-th-t-110}{110}, every \Pg{152}number in $K$ is therefore congruent modulo $\mathfrak{P}$ to a number in $k$, so there is a $\xi$ in $k$ such that
\[\Mu \equiv \xi \pmod{\mathfrak{P}};\]
the relative norm of $\Mu - \xi$, that is, $\mu - \xi^l$, is therefore divisible by the relative norm of $\mathfrak{P}$, that is,
\[\mu \equiv \xi^l \pmod{\mathfrak{p}}.\]
This proves Theorem \Go{\Here-th-t-118}{118}\Sic{45}.

So just as the decomposition of a prime $p$ in the quadratic field $K(\sqrt{d})$ is connected with quadratic residues in $k(1)$, here in general we see the connection between the decomposition of $\mathfrak{p}$ on passing to $K(\sqrt[l]{\mu}; k)$ and the $l$\textsuperscript{th} power residues in the field $k$.

The decomposition of the factors of $l$ is given by the following theorem:

\AtKey{\Here-th-t-119}\emph{Theorem 119: Let $\mathfrak{l}$ be a prime factor of $1 - \zeta$ that divides it to exactly the $a$\textsuperscript{th} power: $1 - \zeta = \mathfrak{l}^a \mathfrak{l}_1$; let $\mathfrak{l}$ not divide $\mu$. Then $\mathfrak{l}$ decomposes into $l$ distinct factors in $K(\sqrt[l]{\mu}; k)$ if the congruence}
\FA{0-82}\[\mu \equiv \xi^l \pmod{\mathfrak{l}^{al+1}} \tag{82}\]
\emph{can be solved by a number $\xi$ in $k$. It remains a prime ideal in $K$ as well if the congruence}
\FA{0-83}\[\mu \equiv \xi^l \pmod{\mathfrak{l}^{al}} \tag{83}\]
\emph{has a solution but \FR{0-82}{(82)} does not. Finally, $\mathfrak{l}$ becomes the $l$\textsuperscript{th} power of a prime ideal in $K$ if this congruence \FR{0-83}{(83)} has no solution either.}

We show I: That \FR{0-82}{(82)} has a solution is the same as saying that $\mathfrak{l}$ decomposes into factors in $K$ that are all distinct. For from $\mathfrak{l} = \mathfrak{L} \cdot s\mathfrak{L} \ldots s^{l-1}\mathfrak{L}$, where the conjugates are distinct from one another, it follows, just as in the proof of Theorem \Go{\Here-th-t-110}{110}, that modulo every power of $\mathfrak{L}$ every integer of $K$ is congruent to one in $k$. So for any $b$ there is a $\xi$ in $k$ such that
\[\Mu - \xi \equiv 0 \; (\mathfrak{L}^b).\]
The relative norm of this number $\Mu - \xi$ is thus divisible by $N_k(\mathfrak{L})^b = \mathfrak{l}^b$, so $\mu \equiv \xi^l \pmod{\mathfrak{l}^b}$ can be solved for $\xi$ for every positive rational integer $b$. Conversely, let $\mu \equiv \xi^l \pmod{\mathfrak{l}^{al+1}}$. By $\varrho$ we mean a number in $k$ that is not an integer and can be written as the quotient
\[\varrho = \frac{\mathfrak{r}}{\mathfrak{l}^a}, \quad (\mathfrak{r}, \mathfrak{l}) = 1\]
\Pg{153}with an integral numerator ideal coprime to $\mathfrak{l}$. First of all, then,
\[\Alpha = \varrho(\Mu - \xi) \text{ is an integer}.\]
For it is a root of the polynomial
\[\begin{aligned} f(x) = (x + \varrho\xi)^l - \varrho^l\mu = x^l &+ \binom{l}{1}\varrho\xi x^{l-1} + \binom{l}{2}\varrho^2\xi^2 x^{l-2} \\ &+ \cdots + \binom{l}{l-1}\varrho^{l-1}\xi^{l-1}x + \varrho^l(\xi^l - \mu).\end{aligned}\]
The binomial coefficients are divisible by $l$ and hence, by hypothesis and \FR{0-80}{(80)}, by $\mathfrak{l}^{a(l-1)}$, so that $\varrho^{l-1}\mathfrak{l}^{a(l-1)}\Sic{46}$ is integral, and the constant term is integral by \FR{0-82}{(82)}. If we put $\mathfrak{L} = (\mathfrak{l}, \Alpha)$, then this ideal is not $1$, since after all $N_k(\Alpha) = \varrho^l(\xi^l - \mu)$ is divisible by $\mathfrak{l}$. Further, $\mathfrak{L}$ is relatively prime to all its conjugates, because $(\mathfrak{L}, s\mathfrak{L})$ contains the number
\[\Alpha - s\Alpha = \varrho\Mu(1 - \zeta),\]
which is clearly relatively prime to $\mathfrak{l}$. So $\mathfrak{l}$ has in $K$ a divisor distinct from all its conjugates, and by Theorem \Go{\Here-th-t-117}{117} it therefore decomposes into $l$ distinct factors.

II. If $\mu \equiv \xi^l(\mathfrak{l}^{al})$ can be solved, we see in the same way that $\Alpha = \varrho(\Mu - \xi)$ is again an integer in $K$ whose relative different is relatively prime to $\mathfrak{l}$. Hence by Theorem \Go{\Here-th-t-114}{114}, $\mathfrak{l}$ cannot be the $l$\textsuperscript{th} power of a prime ideal in $K$. And if \FR{0-82}{(82)} has no solution, then by I it does not decompose into $l$ distinct factors, so by Theorem \Go{\Here-th-t-117}{117} it must remain a prime ideal in $K$ as well.

III. Let $\mu \equiv \xi^l(\mathfrak{l}^{al})$ have no solution, and let $u$ be \emph{the highest exponent} for which $\mu \equiv \xi^l \pmod{\mathfrak{l}^u}$ can be solved. Here certainly $u \geq 1$, because by Fermat's theorem every number is congruent modulo $\mathfrak{l}$ to an $l$\textsuperscript{th} power. Further, $u$ is not divisible by $l$. For if
\[\mu \equiv \xi^l \pmod{\mathfrak{l}^{bl}}, \quad 0 < b \leq a - 1\]
can be solved, then the congruence can also be solved modulo $\mathfrak{l}^{bl+1}$\Sic{47}. For if $\lambda$ is an integer in $k$ such that
\[\lambda \text{ is divisible by } \mathfrak{l}^b, \text{ but not by } \mathfrak{l}^{b+1},\]
then for every integer $\omega$, if $b \leq a - 1$, we have
\[(\xi + \lambda\omega)^l \equiv \xi^l + \lambda^l\omega^l \pmod{\mathfrak{l}^{bl+1}},\]
and since $\omega^l$ represents every residue class modulo $\mathfrak{l}$, we can choose $\omega$ so that
\[\mu - (\xi + \lambda\omega)^l \equiv 0 \; (\mathfrak{l}^{bl+1}).\]
\Pg{154}Since $u < al$, it follows that $u$ is not divisible by $l$. Let $u = bl + v$ $(0 < v \leq l - 1)$, with $u < al$, and take
\[\varrho \text{ to be a number with ideal denominator } \mathfrak{l}^b;\]
then we see as above that $\Alpha = \varrho(\Mu - \xi)$ is an integer that is not divisible by $\mathfrak{l}$ if $\mu \equiv \xi^l \pmod{\mathfrak{l}^u}$, but $N_k(\Alpha)$ is divisible by $\mathfrak{l}^v$. So $\mathfrak{L} = (\mathfrak{l}, \Alpha)$ is an ideal in $K$ distinct from $\mathfrak{l}$ and $(1)$. Hence $\mathfrak{l}$ is not a prime ideal in $K$, and since case I does not apply, by Theorem \Go{\Here-th-t-117}{117} $\mathfrak{l}$ can only be the $l$\textsuperscript{th} power of a prime ideal in $K$.

From Theorems \Go{\Here-th-t-118}{118} and \Go{\Here-th-t-119}{119} we also get at once

\AtKey{\Here-th-t-120}\emph{Theorem 120. The relative discriminant of $K(\sqrt[l]{\mu}; k)$ with respect to $k$ is equal to $1$ if and only if $\mu$ is the $l$\textsuperscript{th} power of an ideal in $k$ and at the same time, provided $\mu$ is then chosen coprime to $l$, the congruence $\mu \equiv \xi^l \pmod{(1 - \zeta)^l\Sic{49}}$ can be solved by a number $\xi$ in $k$.}

As we mentioned on \Go{\Here-p-129}{p. 129}, the discriminant of a field can never be equal to $\pm 1$. Now it is a fact fundamental to all of arithmetic that the relative discriminant with respect to number fields other than $k(1)$ can very well be 1. This discovery is due to \emph{Kronecker}. Hilbert recognized the importance of these fields for arithmetic in general and based the theory of the higher reciprocity laws on them. For the theorem\footnote{On these questions cf. §§ 54--58 in Hilbert's Zahlbericht, and \emph{Hilbert's} fundamental paper “über die Theorie der relativ Abelschen Zahlkörper” (Acta mathematica, vol. 26 (1902) and Göttinger Nachrichten 1898). \emph{Furtwängler} then worked out Hilbert's initial ideas and brought some of them to completion in a long series of papers (the two most important: “Allgemeiner Existenzbeweis für den Klassenkörper eines beliebigen algebraischen Zahlkörpers” Math. Ann. vol. 63 (1906) and “Die Reziprozitätsgesetze für Potenzreste mit Primzahlexponenten in algebraischen Zahlkörpern” I, II, III. Math. Ann. vols. 67, 72, 74 (1909/13).)} says that a field $K(\sqrt[l]{\mu}; k)$ with relative discriminant $1$ exists if and only if the number of ideal classes\footnote{In the case $l = 2$ we must take as our basis a narrower concept of class. (Cf. the last section of this book.)} in $k$ is divisible by $l$. Such a relative field $K$ is called a \textbf{Hilbert class field} of $k$.

\KOpening{C6}{1}{\Pg{155}Chapter VI.}{Introduction of transcendental tools into the arithmetic of number fields.}{Chapter VI. Introduction of transcendental tools into the arithmetic of number fields}

\setcounter{footnote}{0}\PaperStart{41}{§ 40. The density of the ideals in a class}
\SecTitle{§~40.}{The \Example{8}density of the ideals in a class.}

In 1840, in his groundbreaking paper “Recherches sur diverses applications de l'analyse infinitésimale à la théorie des nombres” (Crelle's Journal, vol. 19; Werke, vol. I, p. 411), \emph{Dirichlet} showed how a powerful tool, the analysis of continuous variables, can be used to solve purely arithmetical problems. These methods have become increasingly important for the arithmetic of number fields. Even today, the class number problem and the problem of the distribution of the prime ideals are accessible only to these transcendental methods and still completely resist a purely arithmetical treatment.

This chapter deals with the two problems just mentioned and their solution by Dirichlet's methods.

The fundamental fact that Dirichlet discovered\footnote{\emph{Dirichlet} developed his results only for quadratic fields, and even there not for ideals but for quadratic forms (cf. \Go{\Here-54}{§ 53}). \emph{Dedekind} carried the reasoning over to general algebraic number fields.} is that we can speak of a “density” of the ideals in a particular ideal class of the field $K$, and that this density is the same for all ideal classes of $K$. More precisely, we have the following theorem:

\AtKey{\Here-th-t-121}\emph{Theorem 121. Let $A$ be an arbitrary ideal class of $K$, and let $Z(t; A)$ denote the number of integral ideals in the class $A$ whose norm is $\leq t$. Then the limit}
\[\lim\limits_{t=\infty} \frac{Z(t; A)}{t} = \varkappa\]
\Pg{156}\emph{exists, and $\varkappa$ is the number independent of $A$ and determined by the field alone given by}
\[\varkappa = \frac{2^{r_1+r_2}\pi^{r_2}R}{w\left|\sqrt{d}\right|}.\]
(The notation is that of \Go{\Here-35}{§§ 34} and \Go{\Here-36}{35}.)

\emph{Proof}: Let $\mathfrak{a}$ be an integral ideal in the class $A^{-1}$ reciprocal to $A$, so that every ideal in $A$ becomes a principal ideal on multiplication by $\mathfrak{a}$. Thus for each integral ideal $\mathfrak{b}$ in $A$ there is exactly one principal ideal $(\omega)$ divisible by $\mathfrak{a}$ such that
\[\mathfrak{a}\mathfrak{b} = \omega.\]
Hence $Z(t; A)$ is the number of non-associated integers $\omega$ of the field divisible by $\mathfrak{a}$ whose norms, in absolute value, are $\leq t \cdot N(\mathfrak{a})$.

We now try to single out just one individual from each system of associated numbers by means of inequalities. For this purpose let $\varepsilon_1, \varepsilon_2 \ldots \varepsilon_r$ be, as in \Go{\Here-36}{§ 35}, a system of $r$ fundamental units. For each nonzero number $\omega$ of the field there is then a uniquely determined system of real numbers $c_1, c_2, \ldots c_r$ such that for the first $r$ conjugates we have
\FA{0-84}\[\log\left|\frac{\omega^{(p)}}{\sqrt[n]{N(\omega)}}\right| = c_1\log|\varepsilon_1^{(p)}| + \cdots + c_r\log|\varepsilon_r^{(p)}|. \qquad (p = 1, 2 \ldots r). \tag{84}\]
Let the $c$ be called the exponents of $\omega$. If again $e_p = 1$ when $K^{(p)}$ is real, and $e_p = 2$ otherwise, then because
\[\sum\limits_{p=1}^{r+1} e_p\log\left|\frac{\omega^{(p)}}{\sqrt[n]{N(\omega)}}\right| = 0 \quad \text{and} \quad \sum\limits_{p=1}^{r+1} e_p\log|\varepsilon_k^{(p)}| = 0,\]
equation \FR{0-84}{(84)} holds for $p = r + 1$ as well, and hence for all the conjugates. Now since by Theorem \Go{\Here-th-t-100}{100} every unit has the form
\[\zeta\varepsilon_1^{m_1}\varepsilon_2^{m_2} \ldots \varepsilon_r^{m_r},\]
where $\zeta$ is one of the $w$ roots of unity in the field $K$, while the $m_i$ are rational integers, the system of numbers associated with $\omega$ has exponents
\[c_1 + m_1, \; c_2 + m_2, \ldots c_r + m_r.\]
Hence for every $\omega$ there is an associated number whose exponents $c_i$ satisfy the conditions
\[0 \leq c_i < 1 \qquad (i = 1, 2 \ldots r).\]
And among the numbers associated with $\omega$ there are then exactly $w$ distinct numbers of this kind. It follows that $w \cdot Z(t; A)$ is equal \Pg{157}to the number of integers $\omega$ of the field that are divisible by $\mathfrak{a}$ and satisfy the conditions
\FA{0-85}\[|N(\omega)| = |\omega^{(1)} \cdot \omega^{(2)} \cdots \omega^{(n)}| \leq N(\mathfrak{a}) \cdot t \tag{85}\]
\FA{0-86}\[\log \left| \frac{\omega^{(p)}}{\sqrt[n]{N(\omega)}} \right| = \sum\limits_{q=1}^{r} c_q \log |\varepsilon_q^{(p)}|; \quad 0 \leq c_q < 1. \qquad (p = 1, \ldots n). \tag{86}\]
But for $\omega$ to be divisible by $\mathfrak{a}$, it is necessary and sufficient that
\FA{0-87}\[\omega^{(p)} = \sum\limits_{k=1}^{n} x_k \alpha_k^{(p)} \qquad (p = 1, 2 \ldots n) \tag{87}\]
hold with rational integers $x_1, \ldots x_n$, with $\alpha_1, \ldots \alpha_n$ denoting a fixed basis of the ideal $\mathfrak{a}$. Thus $w \cdot Z(t; A)$ is the number of rational integers $x_1, \ldots x_n$ that satisfy the three conditions \FR{0-85}{(85)}, \FR{0-86}{(86)}, \FR{0-87}{(87)}, with not all $x_i = 0$.

If we now choose arbitrary real values for the $x_i$, then by the equations \FR{0-86}{(86)} the corresponding $\omega^{(p)}$ determine real numbers $c_q$ uniquely, provided all $\omega^{(p)} \neq 0$. So if we interpret $x_1, \ldots x_n$ as rectangular Cartesian coordinates of a point in $n$-dimensional space, and for the moment consider only points that do not lie on any of the lower-dimensional linear manifolds $\omega^{(p)} = 0$, then in the rest of the space the inequalities \FR{0-85}{(85)}, \FR{0-86}{(86)} clearly define a bounded region $B_t$. For after all,
\[|\omega^{(p)}| = |\sqrt[n]{N(\omega)}| \, e^{\sum\limits_{q=1}^{r} c_q \log |\varepsilon_q^{(p)}|} \leq \sqrt[n]{t N(\mathfrak{a})} \, e^{rM}, \qquad (p = 1, 2 \ldots n),\]
where $M$ denotes the largest of the absolute values of $\log |\varepsilon_q^{(p)}|$. We now complete the region $B_t$ to a closed and still bounded region $B_t^*$ by adjoining to $B_t$ the finitely many portions of the linear manifolds $\omega^{(p)} = 0$ that also satisfy the conditions
\[\left\{ \begin{aligned}{}&|\omega^{(p)}| \leq e^{rM} \sqrt[n]{t N(\mathfrak{a})}; \qquad (p = 1, 2 \ldots n) \\ &\text{at least one } \omega^{(p)} = 0.\end{aligned}\right.\]
The number of lattice points $x_1, \ldots x_n$ (that is, points with rational integer coordinates) that belong to this closed region $B_t^*$ is $w Z(t; A)$ increased by 1 (for the origin). \emph{The number of lattice points, however, is asymptotically equal to the volume of this region.} For if we set $x_k = y_k \sqrt[n]{t}$, then the region $B_t^*$ \Pg{158}in the space of the $x$ becomes the region $B_1^*$ in the space of the $y$. The lattice points $x$ correspond to those points $y$ whose coordinates have the form $\frac{\text{rational integer}}{\sqrt[n]{t}}$. So the $y$-space is covered by a grid of cubes with edge length $\frac{1}{\sqrt[n]{t}}$, and by the definition of volume, or of the multiple integral, we have
\[\lim\limits_{\mathrm{t} = \infty} \frac{w Z(t; A)}{t} = \int\limits_{(B_1^*)} \cdots \int dy_1 \cdots dy_n = J.\]
Here $B_1^*$ is the region described by the following inequalities. Put
\[\omega^{(p)} = \sum\limits_{k=1}^{n} y_k \alpha_k^{(p)}, \qquad (p = 1, 2 \ldots n).\]
Then we require
\[0 < |\omega^{(1)} \cdot \omega^{(2)} \cdots \omega^{(n)}| \leq N(\mathfrak{a})\]
\[\log \left| \frac{\omega^{(p)}}{\sqrt[n]{N(\omega)}} \right| = \sum\limits_{q=1}^{r} c_q \log |\varepsilon_q^{(p)}| \quad \text{with} \quad 0 \leq c_q < 1, \qquad (p, q = 1, 2 \ldots r)\]
or
\[|\omega^{(p)}| \leq e^{rM} \sqrt[n]{N(\mathfrak{a})} \text{ and at least one } \omega^{(p)} = 0.\]
Since this last addition defines only manifolds of lower dimension, this part of the region makes no contribution to the $n$-fold integral, and these conditions can be dropped.

To evaluate the integral $J$ we take the real and imaginary parts of the $\omega^{(p)}$ as variables in place of the $y$.

We put
\[\begin{aligned} z_p &= \omega^{(p)} \quad \text{for} \quad p = 1, 2 \ldots r_1, \\ z_p + i z_{p+r_2} &= \omega^{(p)} \quad \text{for} \quad p = r_1 + 1, \ldots r_1 + r_2,\end{aligned}\]
so that for the Jacobian determinant we have, as in Theorem \Go{\Here-th-t-95}{95},
\[\left| \frac{\partial (z_1, \ldots z_n)}{\partial (y_1, \ldots y_n)} \right| = 2^{-r_2} N(\mathfrak{a}) |\sqrt{d}|.\]
If we next introduce polar coordinates for $z_p$ and $z_{p+r_2}$,
\[\begin{aligned} z_p &= \varrho_p \cos \varphi_{p-r_1} \, (\varrho_p > 0, \; 0 \leq \varphi_{p-r_1} < 2\pi, \; p = r_1 + 1, \ldots r_1 + r_2), \\ z_{p+r_2} &= \varrho_p \sin \varphi_{p-r_1},\end{aligned}\]
and for symmetry put
\[z_p = \varrho_p, \quad p = 1, 2 \ldots r_1,\]
\Pg{159}then
\[\left| \frac{\partial (z_1, \ldots z_n)}{\partial (\varrho_1, \ldots \varrho_{r+1}, \varphi_1, \varphi_2 \ldots \varphi_{r_2})} \right| = \varrho_{r_1+1} \cdots \varrho_{r_1+r_2},\]
and in the new variables the region $B_1^*$ is given by
\[0 < \prod\limits_{p=1}^{r+1} |\varrho_p|^{e_p} \leq N(\mathfrak{a})\]
\[\log |\varrho_p| = \frac{1}{n} \log \prod\limits_{k=1}^{r+1} |\varrho_k|^{e_k} + \sum\limits_{q=1}^{r} c_q \log |\varepsilon_q^{(p)}|, \quad 0 \leq c_q < 1\]
\[\varrho_p > 0 \quad \text{and} \quad 0 \leq \varphi_{p-r_1} < 2\pi \quad \text{for} \quad p = r_1 + 1, \ldots r_1 + r_2.\]
We can carry out the integration in the $\varphi$ variables. Moreover, we need integrate only over the part of the region with $\varrho_1 > 0, \ldots \varrho_{r_1} > 0$ if we put the factor $2^{r_1}$ in front of the integral. And so we get
\[\begin{aligned} J &= \frac{2^{r_1+2r_2}\Sic{50} \pi^{r_2}}{N(\mathfrak{a}) |\sqrt{d}|} \int \cdots \int \varrho_{r_1+1} \cdot \varrho_{r_1+2} \cdots \varrho_{r_1+r_2} \, d\varrho_1 \, d\varrho_2 \ldots d\varrho_{r+1} \\ &= \frac{2^{r_1+r_2} \pi^{r_2}}{N(\mathfrak{a}) |\sqrt{d}|} \int \cdots \int dv_1 \, dv_2 \ldots dv_{r+1}\end{aligned}\]
on introducing $v_k = \varrho_k^{e_k}$, and the conditions on the $v$ are
\[0 < v_1 \cdot v_2 \ldots v_{r+1} \leq N(\mathfrak{a}), \quad v_p > 0\]
\[\log v_p = \frac{e_p}{n} \log (v_1 \ldots v_{r+1}) + e_p \sum\limits_{q=1}^{r} c_q \log |\varepsilon_q^{(p)}|. \quad 0 \leq c_q < 1.\]
Finally, in place of the $v$ we introduce the new variables $c_1, \ldots c_r$ and
\[u = v_1 \cdot v_2 \ldots v_{r+1},\]
so that
\[\log v_p = \frac{e_p}{n} \log u + e_p \sum\limits_{q=1}^{r} c_q \log |\varepsilon_q^{(p)}|\]
\[\frac{\partial (v_1, \ldots v_{r+1})}{\partial (u, c_1, \ldots c_r)} = \frac{v_1 \cdot v_2 \ldots v_{r+1}}{u} \begin{vmatrix} e_1 \log |\varepsilon_1^{(1)}| & \ldots & e_1 \log |\varepsilon_r^{(1)}| \\ \dots & \dots & \dots \\ e_r \log |\varepsilon_1^{(r)}| & \ldots & e_r \log |\varepsilon_r^{(r)}| \end{vmatrix} = \pm R.\]
In the end we get
\[J = \frac{2^{r_1+r_2} \pi^{r_2}}{N(\mathfrak{a}) |\sqrt{d}|} R \int\limits_{u=0}^{N(\mathfrak{a})} du \int\limits_{0 \leq c_q < 1} \ldots \int dc_1 \, dc_2 \ldots dc_r = \frac{2^{r_1+r_2} \pi^{r_2} R}{|\sqrt{d}|},\]
which proves Theorem \Go{\Here-th-t-121}{121}.

\setcounter{footnote}{0}\PaperStart{42}{§ 41. The density of the ideals and the class number}
\SecTitle{\Pg{160}§~41.}{The density of the ideals and the class number.}

If we write down the limit equation just proved for each individual ideal class and then sum over all the classes, we get at once the connection found by Dirichlet and Dedekind between the density of the integral ideals of the field and its class number, namely

\AtKey{\Here-th-t-122}\emph{Theorem 122. Let $Z(t)$ denote the number of all integral ideals of the field whose norm is $\leq t$. Then}
\FA{0-88}\[\lim\limits_{\mathrm{t} = \infty} \frac{Z(t)}{t} = h \cdot \varkappa, \tag{88}\]
\emph{where $h$ is the class number of the field.}

The number $Z(t)$, whose definition no longer involves the concept of a class, can now be calculated in another way, namely from the decomposition of the rational primes in the field. This brings the class number into connection with the decomposition laws, and in certain cases we can now derive from this a simple and very remarkable expression for the class number that no other method has yet yielded.

For if $F(m)$ denotes the number of integral ideals of the field whose norm is equal to the positive number $m$, then clearly
\[Z(t) = \sum\limits_{m=1}^{t} F(m).\]
Here $\sum\limits_{m=1}^{t}$ means that the summation index $m$ runs through all rational integers for which $1 \leq m \leq t$. Now for two rational integers $a, b$ we also have
\FA{0-89}\[F(ab) = F(a) \cdot F(b), \quad \text{if} \quad (a, b) = 1. \tag{89}\]
For two integral ideals $\mathfrak{a}$, $\mathfrak{b}$ with $N(\mathfrak{a}) = a$, $N(\mathfrak{b}) = b$ give an ideal $\mathfrak{c} = \mathfrak{a} \cdot \mathfrak{b}$ with $N(\mathfrak{c}) = ab$. Conversely, if $\mathfrak{c}$ is an integral ideal of norm $ab$, put
\FA{0-90}\[(\mathfrak{c}, a) = \mathfrak{a}_1, \quad (\mathfrak{c}, b) = \mathfrak{b}_1; \tag{90}\]
multiplying gives
\[\mathfrak{a}_1 \cdot \mathfrak{b}_1 = (\mathfrak{c}^2, \mathfrak{c}a, \mathfrak{c}b, ab) = \mathfrak{c} \left( \mathfrak{c}, a, b, \frac{ab}{\mathfrak{c}} \right) = \mathfrak{c}.\]
Passing to the conjugates, we see from \FR{0-90}{(90)} that $N(\mathfrak{a}_1)$ is a divisor of $a^n$ and hence coprime to $b$, and that $N(\mathfrak{b}_1)$ is coprime to $a$, \Pg{161}while for their product we have $N(\mathfrak{a}_1) \cdot N(\mathfrak{b}_1) = ab$. Hence $N(\mathfrak{a}_1) = a$, $N(\mathfrak{b}_1) = b$, and $\mathfrak{c}$ has thus been decomposed into two factors whose norms are $a$ and $b$, respectively. This proves assertion \FR{0-89}{(89)}.

In general, then, this formula reduces the calculation of $F(m)$ to that of $F(p^k)$, where $p^k$ is a prime power.

Finding $F(p^k)$, and hence $F(m)$, by calculation is now made considerably easier by introducing a new function that turns the limiting process \FR{0-88}{(88)} into one better suited to calculation. This function is the \emph{Dirichlet–Dedekind zeta function.}

\setcounter{footnote}{0}\PaperStart{43}{§ 42. The Dedekind zeta function}
\SecTitle{§~42.}{The Dedekind zeta function.}

A \Example{11}Dirichlet series is a series of the form
\[\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s};\]
here $a_1, a_2, \ldots$ is a given sequence of numbers, $s$ is a variable for which we consider only real values in what follows, and the symbol $n^s$ denotes the positive value of the power. The $a_n$ are called the coefficients of the series. If the series converges, it represents a function of $s$.

\emph{Lemma} a): The series $\sum\limits_{n=1}^{\infty} \frac{1}{n^s}$ converges for $s > 1$ and there represents a continuous function, the so-called Riemann zeta function $\zeta(s)$. Further,
\[\lim_{s=1} (s - 1)\zeta(s) = 1.\]

For from the definition of the definite integral we have
\[\int\limits_{n}^{n+1} \frac{dx}{x^s} < \frac{1}{n^s} < \int\limits_{n-1}^{n} \frac{dx}{x^s}. \qquad (n > 1).\]
The series therefore converges for $s > 1$ and so, as a series with only positive continuous terms, represents a continuous function $\zeta(s)$. And we have
\[\begin{gathered} \int\limits_{1}^{\infty} \frac{dx}{x^s} < \zeta(s) < \int\limits_{1}^{\infty} \frac{dx}{x^s} + 1 \\ 1 < (s - 1)\zeta(s) < s,\end{gathered}\]
from which the limit equation follows as well.

\Pg{162}\emph{Lemma} b): Put
\[S(m) = a_1 + a_2 + \cdots + a_m, \quad \text{so} \quad a_n = S(n) - S(n - 1).\]
If there is then a number $\sigma(> 0)$ for which the quotient satisfies
\FA{0-91}\[\left|\frac{S(m)}{m^\sigma}\right| < A, \qquad (m = 1, 2, \ldots), \tag{91}\]
where $A$ is a constant independent of $m$, then the series $\sum\limits_{n=1}^{\infty} \frac{a_n}{n^s}$ converges for $s > \sigma$ and is a continuous function of $s$ there.

For all positive integers $m$, $h$ we have
\[\begin{aligned} \sum\limits_{n=m}^{m+h} \frac{a_n}{n^s} &= \sum\limits_{n=m}^{m+h} \frac{S(n) - S(n - 1)}{n^s} = \frac{S(m + h)}{(m + h)^s} - \frac{S(m - 1)}{m^s} \\ &+ \sum\limits_{n=m}^{m+h-1} S(n) \left(\frac{1}{n^s} - \frac{1}{(n + 1)^s}\right).\end{aligned}\]
By
\[\frac{1}{n^s} - \frac{1}{(n + 1)^s} = s \int\limits_{n}^{n+1} \frac{dx}{x^{s+1}}\]
and \FR{0-91}{(91)} it follows for $s > \sigma$ that
\[\left|\sum\limits_{n=m}^{m+h} \frac{a_n}{n^s}\right| < \frac{2A}{m^{s-\sigma}} + As \int\limits_{m}^{\infty} \frac{dx}{x^{s-\sigma+1}} = \frac{2A}{m^{s-\sigma}} + \frac{As}{s - \sigma} \frac{1}{m^{s-\sigma}}.\]
Hence the series converges for $s > \sigma$, uniformly on every interval $\sigma + \delta \leq s \leq \sigma + \delta'$ (where $\delta' > \delta > 0$), so it represents a continuous function of $s$ there.

\emph{Lemma} c): If, with the notation above,
\[\lim_{m=\infty} \frac{S(m)}{m} = c,\]
then on approaching $s = 1$ (from $s > 1$) we have
\[\lim_{s=1} (s - 1) \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s} = c.\]

By b), the series converges for $s > 1$. If we put
\[S(n) = cn + \varepsilon_n n,\]
where by hypothesis $\lim\limits_{n=\infty} \varepsilon_n = 0$, \Pg{163}and
\[\varphi(s) = \sum\limits_{n=1}^{\infty} \frac{a_n}{n^s},\]
then as above we get, for $s > 1$,
\[|\varphi(s) - c\zeta(s)| = s \left|\sum\limits_{n=1}^{\infty} n\varepsilon_n \int\limits_{n}^{n+1} \frac{dx}{x^{s+1}}\right| < s \sum\limits_{n=1}^{\infty} |\varepsilon_n| \int\limits_{n}^{n+1} \frac{dx}{x^s}.\]
Now for an arbitrary $\delta > 0$ choose an integer $N$ so that $|\varepsilon_n| < \delta$ for $n \geq N$, and also choose $C$ so that $|\varepsilon_n| < C$ for all $n$. Then
\[\begin{gathered} |(s - 1)\varphi(s) - c(s - 1)\zeta(s)| < Cs(s - 1) \sum\limits_{n=1}^{N-1} \int\limits_{n}^{n+1} \frac{dx}{x} \\ + \delta s(s - 1) \sum\limits_{N}^{\infty} \int\limits_{n}^{n+1} \frac{dx}{x^s} < Cs(s - 1) \log N + \delta s(s - 1) \int\limits_{N}^{\infty} \frac{dx}{x^s}.\end{gathered}\]
Since the last expression tends to $\delta$ as $s$ tends to 1, we must have
\[\lim_{s=1} \{(s - 1)\varphi(s) - c(s - 1)\zeta(s)\} = 0,\]
which, in view of a), proves our Lemma c).

We now assign to every algebraic number field $k$ a function of a continuous variable $s$, the so-called \textbf{zeta function of $\mathbf{k}$,} introduced by Dirichlet for quadratic fields and by Dedekind for arbitrary $k$, namely
\FA{0-92}\[\zeta_k(s) = \sum\limits_{\mathfrak{a}} \frac{1}{N(\mathfrak{a})^s}. \tag{92}\]
Here $\mathfrak{a}$ runs once through all nonzero integral ideals of $k$. In the notation $F(n)$ of the \Go{\Here-42}{preceding section}, the series can also be written as
\[\zeta_k(s) = \sum\limits_{n=1}^{\infty} \frac{F(n)}{n^s},\]
and from the limit theorem \Go{\Here-th-t-122}{122} and Lemmas b) and c) we get

\AtKey{\Here-th-t-123}\emph{Theorem 123. $\zeta_k(s)$ is defined by the series \FR{0-92}{(92)}, which converges for $s > 1$, and is there a continuous function of $s$. On approaching $s = 1$ we have}
\[\lim_{s=1} (s - 1)\zeta_k(s) = h \cdot \varkappa.\]

\Pg{164}This formula now gives us a way to compute $h$ if we express the function $\zeta_k(s)$ in a substantially different way by means of the prime ideals of $k$.

\AtKey{\Here-th-t-124}\emph{Theorem 124. For $s > 1$ we have the equation}
\FA{0-93}\[\zeta_k(s) = \prod\limits_{\mathfrak{p}} \frac{1}{1 - \frac{1}{N(\mathfrak{p})^s}}; \tag{93}\]
\emph{here $\mathfrak{p}$ runs through all the distinct prime ideals of $k$.}

First, this product converges because $\sum\limits_{\mathfrak{p}} \frac{1}{N(\mathfrak{p})^s}$ converges as part of the series for $\zeta_k(s)$. For each individual factor we get a convergent series of positive terms
\FA{0-94}\[\frac{1}{1 - N(\mathfrak{p})^{-s}} = 1 + \frac{1}{N(\mathfrak{p})^s} + \frac{1}{N(\mathfrak{p}^2)^s} + \cdots. \tag{94}\]
If we multiply these expressions purely formally for all $\mathfrak{p}$, we get a series with terms
\[\frac{1}{N(\mathfrak{p}_1^{a_1} \mathfrak{p}_2^{a_2} \ldots \mathfrak{p}_r^{a_r})^s},\]
where every product of powers of prime ideals occurs exactly once under the norm sign. But by the fundamental theorem we get every integral ideal of $k$ exactly once in this form, that is, precisely all the terms of the convergent series $\zeta_k(s)$ occur, each once. Now since, for $s > 1$, both the series for each factor and the product converge absolutely, the formal agreement of the terms implies that the series also have the same value, that is, that \FR{0-93}{(93)} holds.

\AtKey{\Here-th-t-125}\emph{Theorem 125. As Dedekind showed, finding the class number $h$ is reduced to finding the prime ideals of the field by the equation}
\FA{0-95}\[h \cdot \varkappa = \lim_{s=1} (s - 1) \prod\limits_{\mathfrak{p}} \frac{1}{1 - \frac{1}{N(\mathfrak{p})^s}}. \tag{95}\]

As we have already mentioned, this fundamental formula is thus only another way of writing equation \FR{0-88}{(88)}, but it is more convenient as a starting point for the calculations to follow.

In those fields where the decomposition of the rational primes $p$ into prime ideals is known, we can derive a usable expression for the class number from it (cf. \Go{\Here-52}{§ 51}, where the calculation is carried out for quadratic fields). But we can now also go the other way and draw conclusions \Pg{165}about the prime ideals from Theorems \Go{\Here-th-t-123}{123} and \Go{\Here-th-t-124}{124}, using only the fact that $h \cdot \varkappa$ is certainly nonzero. This will be the subject of the next section.

\setcounter{footnote}{0}\PaperStart{44}{§ 43. The distribution of prime ideals of degree one, in particular of rational primes in arithmetic progressions}
\SecTitle{§~43.}{The distribution of prime ideals of degree one, in particular of rational primes in arithmetic progressions.}

For we see at once from Theorem \Go{\Here-th-t-123}{123} that the Dedekind zeta function $\zeta_k(s)$ becomes infinite to first order as we approach $s = 1$, in such a way that
\FA{0-96}\[\log \zeta_k(s) = \log \frac{1}{s-1} + g(s), \tag{96}\]
where $g(s)$ is a function that remains bounded as we approach $s = 1$. But from the product representation \FR{0-93}{(93)} we then get

\AtKey{\Here-th-t-126}\emph{Theorem 126. If $\mathfrak{p}_1$ runs only over the distinct prime ideals of degree one in $k$, then for $s > 1$ we have}
\FA{0-97}\[\sum\limits_{\mathfrak{p}_1} \frac{1}{N(\mathfrak{p}_1)^s} = \log \frac{1}{s-1} + g_1(s), \tag{97}\]
\emph{where $g_1(s)$ again remains bounded as we approach $s = 1$. So there are infinitely many prime ideals of degree one in $k$.}

\emph{Proof}: Let $\mathfrak{p}_f$ run over the distinct prime ideals of degree $f$ for $f = 1, 2 \ldots n$. (Of course, $\mathfrak{p}_f$ need not exist for every $f$.) Now since at most $n$ distinct prime ideals of $k$ divide any given rational prime $p$, we certainly have, for $s > 1$,
\[1 \leq \prod\limits_{\mathfrak{p}_f} \frac{1}{1 - \frac{1}{N(\mathfrak{p}_f)^s}} \leq \prod\limits_{p} \frac{1}{\left(1 - \frac{1}{p^{fs}}\right)^n} = \zeta(fs)^n.\]

So for $f \geq 2$ the product over $\mathfrak{p}_f$ stays between two fixed positive bounds as $s$ tends to 1. Thus it is the prime ideals $\mathfrak{p}_1$ alone that make $\zeta_k(s)$ become infinite. More precisely, on taking logarithms we have
\FA{0-98}\[\log \zeta_k(s) = - \sum\limits_{\mathfrak{p}_1} \log \left(1 - \frac{1}{N(\mathfrak{p}_1)^s}\right) + f(s), \tag{98}\]
where $f(s)$ again remains bounded. But since $N(\mathfrak{p}_1) \geq 2$, we have for $s \geq 1$
\[\begin{gathered} - \log \left(1 - \frac{1}{N(\mathfrak{p}_1)^s}\right) = \frac{1}{N(\mathfrak{p}_1)^s} + \varphi(\mathfrak{p}_1, s), \\ 0 \leq \varphi(\mathfrak{p}_1, s) = \frac{1}{2} \frac{1}{N(\mathfrak{p}_1)^{2s}} + \frac{1}{3} \frac{1}{N(\mathfrak{p}_1)^{3s}} + \cdots \\ < \frac{1}{N(\mathfrak{p}_1)^{2s}} \left(1 + \frac{1}{2^s} + \frac{1}{4^s} + \cdots\right) < \frac{2}{N(\mathfrak{p}_1)^{2s}},\end{gathered}\]
\Pg{166}and so for the sum over $\mathfrak{p}_1$ we have
\[0 \leq \sum\limits_{\mathfrak{p}_1} \varphi(\mathfrak{p}_1, s) \leq 2 \sum\limits_{\mathfrak{p}_1} \frac{1}{N(\mathfrak{p}_1)^{2s}} \leq 2n \sum\limits_{p} \frac{1}{p^{2s}} \leq 2n \sum\limits_{p} \frac{1}{p^2};\]
that is, it is bounded for $s \geq 1$. Together with \FR{0-98}{(98)} this shows that
\[\log \zeta_k(s) - \sum\limits_{\mathfrak{p}_1} \frac{1}{N(\mathfrak{p}_1)^s}\]
remains bounded as $s$ tends to 1, and so \FR{0-96}{(96)} gives the assertion \FR{0-97}{(97)}. Thus the sum over $\mathfrak{p}_1$ grows arbitrarily large as we approach $s = 1$, and must therefore consist of infinitely many terms.

This general theorem, which holds for every algebraic number field, now lets us prove some very important facts of rational arithmetic about the distribution of primes.

For let us take as $k$ the \Example{60}field of the $m$\textsuperscript{th} roots of unity. By Theorem \Go{\Here-th-t-92}{92} the norms of the prime ideals of degree one in this field are exactly the rational primes $p$ with the congruence property $p \equiv 1 \pmod{m}$, apart from finitely many exceptions. So Theorem \Go{\Here-th-t-126}{126} gives

\AtKey{\Here-th-t-127}\emph{Theorem 127. There are infinitely many positive rational primes with the property $p \equiv 1 \pmod{m}$.}

If $n_0$ is the degree of the field of the $m$\textsuperscript{th} roots of unity (which by \Go{\Here-31}{§ 30} is no greater than $\varphi(m)$), then exactly $n_0$ distinct prime ideals of $k$ divide such a $p$, so equation \FR{0-97}{(97)} here reads
\FA{0-99}\[n_0 \sum\limits_{p \equiv 1 (m)} \frac{1}{p^s} = \log \frac{1}{s-1} + g_1(s). \tag{99}\]

Dirichlet showed how, by relatively simple formal reasoning, we can learn from this about the existence of primes in other residue classes mod. $m$ as well. For this we introduce the residue characters $\chi(a)$ modulo $m$, as defined in \Go{\Here-16}{§ 15}.

\AtKey{\Here-th-t-128}\emph{Theorem 128. If $\chi(n)$ denotes a residue character of $n$} mod. \emph{$m$, then the Dirichlet series}
\[L(s, \chi) = \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s}\]
\emph{converges absolutely for $s > 1$, and as long as $s > 1$ we also have the product \Pg{167}representation}
\FA{0-100}\[L(s, \chi) = \prod\limits_{p} \frac{1}{1 - \frac{\chi(p)}{p^s}}, \tag{100}\]
\emph{in which $p$ runs over all positive rational primes. If, moreover, $\chi$ is not the principal character, the infinite series for $L(s, \chi)$ converges even for $s > 0$.}

To begin with, absolute convergence of the series and the product for $s > 1$ follows at once from the fact that the coefficients $\chi(n)$ are no greater than 1 in absolute value, since $\chi(n)$ is either a root of unity or, if $(n, m) > 1$, zero. Then, by the rule
\[\chi(ab) = \chi(a)\chi(b)\]
for any two positive integers $a, b$, we get for an individual factor of the infinite product
\[\frac{1}{1 - \frac{\chi(p)}{p^s}} = 1 + \frac{\chi(p)}{p^s} + \frac{\chi(p^2)}{p^{2s}} + \cdots,\]
and from this, by multiplying, we get \FR{0-100}{(100)} by absolute convergence, just as in the proof of Theorem \Go{\Here-th-t-124}{124} above.

Finally, if $\chi$ is not the principal character $\chi_1$ mod. $m$, then by the fundamental property of characters $\sum\limits_{n} \chi(n) = 0$ when $n$ runs over any complete residue system mod. $m$. So if $x = y \cdot m + r$ is an integer, where $y, r$ are integers and $0 \leq r < m$, we have
\[\left| \sum\limits_{n=1}^{x} \chi(n) \right| = \left| \sum\limits_{n=1}^{ym} \chi(n) + \sum\limits_{n=0}^{r} \chi(n) \right| = \left| \sum\limits_{n=0}^{r} \chi(n) \right| \leq m.\]
Thus the sum remains bounded as $x$ tends to infinity, and by Lemma b) of the \Go{\Here-43}{preceding section} the Dirichlet series converges for $s > 0$. It follows in particular that the functions $L(s, \chi)$ are still continuous at the point $s = 1$ if $\chi$ is not the principal character.

\AtKey{\Here-th-t-129}\emph{Theorem 129. For every character $\chi$} mod. \emph{$m$ we have, if $s > 1$,}
\[\log L(s, \chi) = \sum\limits_{p} \frac{\chi(p)}{p^s} + g(s, \chi),\]
\emph{where $g(s, \chi)$ remains bounded as we approach $s = 1$.}

For if we define the function log for $s > 0$ by the convergent series
\[\log \frac{1}{1 - \frac{\chi(p)}{p^s}} = \frac{\chi(p)}{p^s} + \frac{1}{2} \frac{\chi(p^2)}{p^{2s}} + \frac{1}{3} \frac{\chi(p^3)}{p^{3s}} + \cdots = \frac{\chi(p)}{p^s} + \frac{f(s, p)}{p^{2s}},\]
where \Pg{168}clearly
\[|f(s, p)| \leq 1 \quad \text{for} \quad p \geq 2, \quad s \geq 1,\]
then for $s > 1$ the sum of these expressions over all positive primes $p$ also converges, and so it gives one of the infinitely many values of $\log L(s, \chi)$. It is for this value that Theorem \Go{\Here-th-t-129}{129} holds.

Moreover, for the principal character $\chi = \chi_1$ we have more precisely
\FA{0-101}\[\log L(s, \chi_1) = \log \frac{1}{s-1} + H(s), \tag{101}\]
where $H(s)$ remains finite for $s \geq 1$.

For if we take the field $k(1)$ for $k$ in \FR{0-97}{(97)}, we find that
\[\sum\limits_{p} \frac{1}{p^s} - \log \frac{1}{s-1}\]
remains finite for $s \rightarrow 1$. On the other hand, $\chi_1(p)$ is in general $= 1$ and has a different value $(= 0)$ only for the finitely many primes $p$ that divide $m$. This does indeed prove \FR{0-101}{(101)}.

To pass now to sums taken only over the primes of a single residue class mod. $m$, let $a$ be any rational integer coprime to $m$, and let $b$ be a rational integer such that
\[ab \equiv 1 \pmod{m}.\]
Then, as long as $s > 1$, if $\sum\limits_{\chi}$ denotes a sum over all characters $\chi$ mod. $m$, we have
\[\sum\limits_{\chi} \chi(b) \log L(s, \chi) = \sum\limits_{\chi} \chi(b) \sum\limits_{p} \frac{\chi(p)}{p^s} + \sum\limits_{\chi} \chi(b) g(s, \chi).\]
The last sum, which we denote by $f(s)$, certainly remains finite as $s$ tends to 1. But in the double sum we have
\[\sum\limits_{\chi} \chi(b)\chi(p) = \sum\limits_{\chi} \chi(bp) = \left\{ \begin{array}{cll} 0, & \text{if} & bp \not\equiv 1 \pmod{m}, \\ \varphi(m), & \text{if} & bp \equiv 1 \pmod{m},\end{array}\right.\]
so we get
\FA{0-102}\[\sum\limits_{\chi} \chi(b) \log L(s, \chi) = \varphi(m) \sum\limits_{p \equiv a \pmod{m}} \frac{1}{p^s} + f(s), \tag{102}\]
where the sum is now to be taken only over the positive primes $p$ that are $\equiv a \pmod{m}$.

Finally, let $s$ tend to the critical value 1 here. On the left, the term formed with \Pg{169}the principal character $\chi = \chi_1$ then tends to positive infinity by \FR{0-101}{(101)}; \emph{so if the other summands remain finite, the whole left side of} \FR{0-102}{(102)} \emph{also grows beyond all bounds,} and consequently the sum on the right must contain infinitely many terms. Thus there are infinitely many $p$ that are $\equiv a \pmod{m}$.

So what remains, as the essential point of Dirichlet's reasoning, is to prove the following assertion:

If $\chi$ is not the principal character, the quantities $\log L(s, \chi)$ remain finite as we approach $s = 1$.

Now by the last part of Theorem \Go{\Here-th-t-128}{128} these $L(s, \chi)$ are continuous functions of $s$ for $s > 0$, so this assertion is equivalent to

\AtKey{\Here-th-t-130}\emph{Theorem 130. If $\chi$ is not the principal character, then}
\[L(1, \chi) = \lim\limits_{s=1} L(s, \chi) \neq 0.\]

This nonvanishing of the $L$-series is now an immediate consequence of the fact that $\zeta_k(s)$ becomes infinite to first order at $s = 1$. For from \FR{0-102}{(102)} with $a = b = 1$ we get
\[\sum\limits_{\chi} \log L(s, \chi) = \varphi(m) \sum\limits_{p \equiv 1 \pmod{m}} \frac{1}{p^s} + G(s),\]
and then, using \FR{0-99}{(99)},
\FA{0-103}\[\sum\limits_{\chi} \log L(s, \chi) = \frac{\varphi(m)}{n_0} \log \frac{1}{s-1} + G_1(s), \tag{103}\]
with $G(s)$ and $G_1(s)$ remaining finite. On the left the term corresponding to the principal character $\chi_1$ now tends to infinity by \FR{0-101}{(101)}, so for the part that remains we get
\[\begin{gathered} \sum\limits_{\chi \neq \chi_1} \log L(s, \chi) = \left(\frac{\varphi(m)}{n_0} - 1\right) \log \frac{1}{s-1} + G_2(s), \\ \prod\limits_{\chi \neq \chi_1} L(s, \chi) = \left(\frac{1}{s-1}\right)^{\frac{\varphi(m)}{n_0} - 1} e^{G_2(s)}.\end{gathered}\]
As we have already said, $\varphi(m) \geq n_0$; now the right side tends to infinity as we approach $s = 1$ if $\varphi(m) > n_0$, whereas the product on the left certainly remains finite, since each factor does. So it follows \emph{first} that $\varphi(m) = n_0$; \emph{second}, the whole right side is then
\[e^{G_2(s)},\]
and as an exponential expression it certainly does not tend \Pg{170}to 0. So neither does the left side, and since each factor on the left has a finite limit, Theorem \Go{\Here-th-t-130}{130} does indeed hold.

This proves Dirichlet's famous assertion, as we showed above:

\AtKey{\Here-th-t-131}\emph{Theorem 131. If $(a, m) = 1$, there are infinitely many positive primes $p$ for which $p \equiv a \pmod{m}$. That is, $p = mx + a$, for $x = 1, 2, 3, \ldots$} in inf., \emph{represents a prime infinitely often.}

As a by-product the proof gives the equation
\[\varphi(m) = n_0;\]
that is, the decomposition laws also give the exact degree of the field of the $m$\textsuperscript{th} roots of unity. This proves that the algebraic equation set up in \Go{\Here-31}{§ 30} for $\zeta = e^{\frac{2\pi i}{m}}$ is irreducible in the field of rational numbers.

If we go once more through the chain of reasoning that led us to the proof of Theorem \Go{\Here-th-t-131}{131}, the hardest point turns out to be showing that $L(1, \chi) \neq 0$. We proved this by equation \FR{0-103}{(103)}, using the fact that the function $\zeta_k(s)$ becomes infinite to first order at $s = 1$. This in turn rests on the theorems of \Go{\Here-41}{§ 40} on the density of the ideals; to prove them we needed the whole theory of units. It is important that in place of these number-theoretic tools we can also use a more exact knowledge of the complex-analytic properties of the $L(s, \chi)$, with the same success. A few remarks will give an idea of how this is done:

First, by Lemma b, \Go{\Here-43}{§ 42}, we can prove that $L(s, \chi)$ is differentiable at $s = 1$ (by differentiating the series term by term). So if $L(1, \chi) = 0$, the function vanishes at $s = 1$ to at least first order, because then
\[\lim\limits_{s=1} \frac{L(s, \chi)}{s-1} = \lim\limits_{s=1} \frac{L(s, \chi) - L(1, \chi)}{s-1} = \left.\frac{dL(s, \chi)}{ds}\right|_{s=1}\]
exists. On the other hand, the product of all $\varphi(m)$ series is, for $s > 1$, a convergent series with all its terms positive. For if $p$ is an element of order $f$ in the group of residue classes mod. $m$, then by Theorem \Go{\Here-th-t-32}{32} the $\varphi(m)$ numbers $\chi(p)$ are all the $f$\textsuperscript{th} roots of unity, each occurring equally often. So
\[\prod\limits_{\chi} \left(1 - \frac{\chi(p)}{p^s}\right) = \left(1 - \frac{1}{p^{fs}}\right)^e, \quad \left(e = \frac{\varphi(m)}{f}\right),\]
\Pg{171}and it follows that $\prod\limits_{\chi} L(s, \chi)$ is a series with positive coefficients and is in fact $> 1$ for all $s > 1$. Now, except for inessential factors, the series $L(s, \chi_1)$ for the principal character agrees with $\zeta(s)$, so it becomes infinite to first order at $s = 1$. And since the other $L(s, \chi)$ either vanish to at least first order or at any rate have a finite limit, at most a single factor $L(1, \chi)$ can be zero. And the $\chi$ for which this happens must be a real character (so it takes only the values $\pm 1, 0$, that is, it is a quadratic character mod. $m$). For if $\chi$ is not a real character, the complex conjugate function $\bar{\chi}$ is also a character mod. $m$, but is distinct from $\chi$. Then if $L(1, \chi)$ vanishes, so does the complex conjugate quantity $L(1, \bar{\chi})$, which, as we just saw, cannot happen. So it remains only to show that $L(1, \chi) \neq 0$ for all quadratic characters $\chi$.

Now \emph{Mertens}\footnote{\emph{Mertens,} Über das Nichtverschwinden Dirichletscher Reihen mit reellen Gliedern. Sitzungsber. d. Akad. d. Wiss. in Wien, math.-naturw. Klasse, vol. 104 (1895).} proved this assertion by directly estimating the real terms of the series. This gives a proof of Dirichlet's theorem independent of the theory of fields.

Dirichlet himself used the quadratic reciprocity law, which shows that the series $L(s, \chi)$ for the real characters occur as factors in the zeta functions of certain quadratic number fields and for this reason cannot be zero at $s = 1$. So unlike the proof we gave above, his does not need the arithmetic of cyclotomic fields, only that of quadratic fields.

The last group consists of \emph{proofs using complex analysis alone;} these can be generalized the furthest. In them the functions $L(s, \chi)$ are studied as analytic functions of the complex variable $s$. One shows that the $L(s, \chi)$ are regular analytic functions of $s$ for all finite values of $s$, except for $L(s, \chi_1)$, which has a pole of order one at $s = 1$ and nowhere else. If one of the $L$-series were zero at $s = 1$, the product of them all would have to be a regular function of $s$ everywhere in the finite plane. The contradiction is that, by a general theorem of complex analysis, such a Dirichlet \Pg{172}series with positive coefficients must have at least one singularity at a finite point.\footnote{See for example \emph{E. Landau}, Handbuch der Lehre von der Verteilung der Primzahlen (Leipzig 1909) vol. I, § 121; or \emph{Hecke,} Über die $L$-Funktionen und den Dirichletschen Primzahlsatz für einen beliebigen Zahlkörper (Nachr. v. d. K. Ges. d. Wissensch. zu Göttingen 1917).}

The idea behind Dirichlet's method of introducing group characters can be generalized a long way. Instead of dividing the rational numbers in $k(1)$ into residue classes mod. $m$, we can also start from the numbers of any field $k$, divided in some other way into classes that form an Abelian group.\footnote{A general approach along these lines is due to \emph{H. Weber,} Über Zahlengruppen in algebraischen Körpern I. II. III. Math. Ann. 48. 49. 50 (1897/98).} Finally, Theorem \Go{\Here-th-t-126}{126} can also be applied directly to other fields in place of $k\left(e^{\frac{2\pi i}{m}}\right)$, including relative fields. And each time, knowing the decomposition law lets us prove that there are infinitely many primes or prime ideals of the ground field with certain properties. For quadratic fields these approaches will be developed further in the next chapter (\Go{\Here-49}{§ 48}).

\KOpening{C7}{1}{\Pg{173}Chapter VII.}{The quadratic number field.}{Chapter VII. The quadratic number field}

\setcounter{footnote}{0}\PaperStart{45}{§ 44. Review. The system of ideal classes}
\SecTitle{§~44.}{Review. The system of ideal classes.}

In this chapter we will look more closely at the quadratic number field, which we already treated as an example in \Go{\Here-30}{§ 29}. First let us go over what we proved there once more:

Let $D$ be a positive or negative rational integer, different from 1 and not divisible by any rational square other than 1. Then the number $\sqrt{D}$ generates the most general quadratic field. Its discriminant is
\[\begin{aligned}{}&d = D, \quad \text{if} \quad D \equiv 1 \pmod{4} \\ &d = 4D, \quad \text{if} \quad D \equiv 2 \quad \text{or} \quad 3 \pmod{4}.\end{aligned}\]
In either case a basis is $1, \frac{d + \sqrt{d}}{2}$. Every integer in these fields has the form $\alpha = \frac{x + y\sqrt{d}}{2}$ with rational integers $x, y$. An odd positive prime $p$ splits into two distinct or equal prime factors or remains unsplit, according as the quadratic residue symbol $\left(\frac{d}{p}\right)$ has the value 1, 0, or $-1$.

We now define the \textbf{quadratic residue symbol with denominator 2,} but only for numerators $d$ that are discriminants of quadratic fields:

If $d$ is even, let $\left(\frac{d}{2}\right) = 0$.

If $d$ is odd, let $\left(\frac{d}{2}\right) = +1$ if $d$ is a quadratic residue mod. 8, and $\left(\frac{d}{2}\right) = -1$ if $d$ is a quadratic non-residue mod. 8.

The decomposition law for the number 2 in $k(\sqrt{d})$ then has the same form as the one given above for odd $p$.

In a \emph{real} quadratic field the number of fundamental units is 1 by Theorem \Go{\Here-th-t-100}{100}. Since the only real roots \Pg{174}of unity are $\pm 1$, the units of the field are all the numbers $\pm \varepsilon^n$ $(n = 0, \pm 1, \pm 2, \ldots)$, where $\varepsilon$ is a fundamental unit. It is clearly determined uniquely by the additional condition $\varepsilon > 1$. We clearly find all the units $\eta = \frac{x + y\sqrt{d}}{2}$ by solving the equation $N(\eta) = \pm 1$, that is,
\FA{0-104}\[x^2 - dy^2 = \pm 4, \tag{104}\]
in rational integers $x, y$. This is what is called \emph{\Example{74}Pell's equation.}

In an \emph{imaginary} quadratic field every unit $\eta$ is a root of unity. For $d < 0$ the equation above (where of course the upper sign must hold) has solutions other than the trivial solution $y = 0$, $x = \pm 2$\Sic{51}, that is, $\eta = \pm 1$, only for $d \geq -4$: for $d = -4$ the two further solutions $x = 0$, $y = \pm 1$, and for $d = -3$ four further solutions $x = \pm 1$, $y = \pm 1$. Thus the number $w$ of roots of unity is 6 in $k(\sqrt{-3})$, the field of the third roots of unity, 4 in $k(\sqrt{-1})$, and 2 in all other quadratic fields.

We now try to use the general theory to find a way of deciding whether two given ideals $\mathfrak{a}$, $\mathfrak{b}$ of a quadratic field are equivalent or not. This will let us give a complete system of inequivalent ideals and thus compute the class number as well.

Since $N(\mathfrak{b}) = \mathfrak{b}\mathfrak{b}'$ is a rational principal ideal, the equivalence $\mathfrak{a} \sim \mathfrak{b}$ means the same as $\mathfrak{a}\mathfrak{b}' \sim 1$; so we have to decide whether a given ideal is principal. Now suppose, for example, that the integral ideal $\mathfrak{a}$ is given as the g.c.d. $(\alpha, \beta)$ of two principal ideals. Then $\mathfrak{a}$ is the content of the form $\alpha u + \beta v$, so $\mathfrak{a}\mathfrak{a}' = N(\mathfrak{a})$ is the content of $(\alpha u + \beta v)(\alpha' u + \beta' v) = \alpha\alpha' u^2 + uv(\alpha'\beta + \alpha\beta') + \beta\beta' v^2$; that is, $N(\mathfrak{a})$ is the g.c.d. of the rational numbers $\alpha\alpha'$, $\alpha'\beta + \alpha\beta'$, $\beta\beta'$. If this comes out to the positive rational number $n$, the next question is whether $\pm n$ is the norm of an integer of the field, and then whether, if $N(\omega) = \pm n$, the equation $(\omega) = (\alpha, \beta)$ holds. This in turn is the case if and only if $\frac{\alpha}{\omega}$ and $\frac{\beta}{\omega}$ are integers, for then by construction the ideal $\left(\frac{\alpha}{\omega}, \frac{\beta}{\omega}\right)$ is an integral ideal of norm 1, and so is itself $= (1)$.

The only difficulty left, then, is to find all the distinct integral principal ideals $(\omega)$ with a given norm. This \Pg{175}comes down to finding all rational integers $x, y$ for which, with $\omega = \frac{x + y\sqrt{d}}{2}$, we have
\FA{0-105}\[x^2 - dy^2 = \pm 4n. \tag{105}\]
For imaginary quadratic fields all the solutions $x, y$ are easily found by finitely many trials. For since $d < 0$, we only have to try those pairs of rational integers $x, y$ for which
\[|x| \leq 2\sqrt{n}, \quad |\sqrt{d}|\,|y| \leq 2\sqrt{n};\]
that is, we work out for which rational integers $y$ with $0 \leq y \leq 2\left|\sqrt{\frac{n}{d}}\right|$ the expression $\sqrt{4n + dy^2}$ is a rational number.

For $d > 0$, in a real quadratic field, to find the solutions of \FR{0-105}{(105)} we need to know a unit other than $\pm 1$ (not necessarily the fundamental unit). For example, if
\[\eta = \frac{u + v\sqrt{d}}{2} \qquad (v > 0)\]
is a unit in $k(\sqrt{d})$ with $\eta > 1$, then among the numbers $\alpha = \omega\eta^n$ $(n = 0, \pm 1, \pm 2, \ldots)$ associated to a given $\omega$ we can certainly find one such that, say (cf. equation \FR{0-86}{86}),
\[1 \leq \left|\frac{\alpha}{\alpha'}\right| < \eta^2.\]
So for our purpose we need look only for those solutions of \FR{0-105}{(105)} for which these inequalities also hold for $\omega = \frac{x + y\sqrt{d}}{2}$. We can also write them in the form
\[|\omega'| \leq |\omega| < |\omega'|\eta^2 \quad \text{or} \quad |\omega|\eta^{-2} < |\omega'| \leq |\omega|,\]
or, since $|\omega\omega'| = n$, as
\FA{0-106}\[\begin{aligned} \sqrt{n} \leq |\omega| &< \eta\sqrt{n} \\ \eta^{-1}\sqrt{n} < |\omega'| &\leq \sqrt{n}.\end{aligned} \tag{106}\]
If we also assume $\omega > 0$, then with the upper sign in \FR{0-105}{(105)} we also have $\omega' > 0$, and adding in \FR{0-106}{(106)} gives
\FA{0-107}\[(\eta^{-1} + 1)\sqrt{n} < x < (\eta + 1)\sqrt{n}; \tag{107}\]
with the lower sign, on the other hand,
\FA{0-108}\[(\eta^{-1} + 1)\sqrt{n} < y\sqrt{d} < (\eta + 1)\sqrt{n}. \tag{108}\]
\Pg{176}In either case, only finitely many values $x, y$ have to be tested to see whether they satisfy equation \FR{0-105}{(105)}. We can then tell by simple division whether any of the numbers $\omega = \frac{x + y\sqrt{d}}{2}$ found in this way are associated.

There are several ways of finding a unit $\eta$. The proof of Dirichlet's unit theorem (Lemma b) in \Go{\Here-36}{§ 35}) gives a procedure at once. It amounts essentially to the continued fraction expansion of $\sqrt{d}$. The result on the class number in \Go{\Here-53}{§ 52} will give us another expression for a unit in $k(\sqrt{d})$, built up from $d$-th roots of unity.

At any rate, we now have a way of deciding by finitely many rational operations whether two given ideals of a quadratic field are equivalent.

To find the class number this way, recall that by Theorem \Go{\Here-th-t-96}{96} every class contains an integral ideal whose norm is $\leq |\sqrt{d}|$. So first list all the integral ideals whose norm satisfies this condition. The decomposition laws (\Go{\Here-30}{§ 29}) give us the prime ideals first, and from these we find all such ideals by multiplication. The number of inequivalent ideals among these finitely many ideals is then the class number. It helps to see how things stand in a few numerical examples:

1. $k(\sqrt{-1})$, $k(\sqrt{-3})$, $k(\sqrt{\pm 2})$ have class number $\mathbf{h = 1}$. For the integers immediately below $|\sqrt{d}|$ are $1, 1, 2$, respectively. So in each class of the first two fields there is an integral ideal with norm $\leq 1$; this must be the ideal $(1)$, and so is principal. In $k(\sqrt{\pm 2})$ we also have to examine the ideals of norm 2. Here 2 is the square of a prime ideal $\mathfrak{p}$, which is clearly $= (\sqrt{\pm 2})$ and hence principal.

2. In $k(\sqrt{7})$ we have $d = 28$, so we have to find the ideals with norms 2, 3, 4, 5. Here the primes 2, 3, 5 decompose into prime ideals as follows:
\[2 = \mathfrak{p}_2^2, \quad 3 = \mathfrak{p}_3 \cdot \mathfrak{p}_3', \quad 5 \text{ is itself a prime ideal}.\]
So there is only one ideal of norm 4, namely $\mathfrak{p}_2^2 = 2$, a principal ideal. Besides the principal class, then, only the classes represented by $\mathfrak{p}_2$, $\mathfrak{p}_3$, $\mathfrak{p}_3'$ can occur. By trial we \Pg{177}find
\[2 = 3^2 - 7 \cdot 1^2, \text{ that is, } \mathfrak{p}_2 = (3 + \sqrt{7}), \text{ so } \mathfrak{p}_2 \sim 1.\]
Since also $\mathfrak{p}_2 = \mathfrak{p}_2'$, the numbers $3 + \sqrt{7}$ and $3 - \sqrt{7}$ must be associated, so the quotient
\[\eta = \frac{3 + \sqrt{7}}{3 - \sqrt{7}} = \frac{(3 + \sqrt{7})^2}{2} = 8 + 3\sqrt{7}\]
is a unit. If $\mathfrak{p}_3$ were a principal ideal $(a + b\sqrt{7})$, we would have to have
\[\pm 3 = a^2 - 7b^2, \quad \text{so} \quad \pm 3 \equiv a^2 \pmod{7}.\]
So only the lower sign can hold, since $+3$ is a non-residue $\;\mathrm{mod}\;7$. By \FR{0-108}{(108)}, then, for $b$ we need try only the values $b$ with
\[(9 - 3\sqrt{7})\sqrt{3} < b\sqrt{28} < (9 + 3\sqrt{7})\sqrt{3},\]
that is,
\[0 < b < \left(\sqrt{\frac{81}{28}} + \frac{3}{2}\right)\sqrt{3} < 3 + \sqrt{\frac{27}{4}}, \quad 0 < b \leq 5.\]
Already $b = 1$ gives
\[a = \sqrt{-3 + 7 \cdot 1^2} = 2,\]
so $\mathfrak{p}_3 = (2 + \sqrt{7})$ is a principal ideal. So here too $\mathbf{h = 1}$.

3. In $k(\sqrt{-5})$ the class number is different from 1, by the calculations in \Go{\Here-24}{§ 23}. For there we showed that the ideal $\mathfrak{p}_3 = (3, 4 + \sqrt{-5})$ is not principal, though $\mathfrak{p}_3^2 = (2 + \sqrt{-5})$ is. As above, since $d = -20$ we must examine the ideals of norms 2, 3, 4. We have $2 = \mathfrak{p}_2^2$; here $\mathfrak{p}_2$ is not principal, since 2 is not of the form $a^2 + 5b^2$. The only ideal of norm 4 is the principal ideal $\mathfrak{p}_2^2 = 2$. Finally, since $\mathfrak{p}_3 \cdot \mathfrak{p}_3' = 3$, and $\mathfrak{p}_3^2 \sim 1$, we have $\mathfrak{p}_3' \sim \mathfrak{p}_3$, and besides the principal class we have the ideal classes represented by $\mathfrak{p}_2$, $\mathfrak{p}_3$. If $\mathfrak{p}_2$ were not equivalent to $\mathfrak{p}_3$, we would have exactly three distinct classes, and since they form a group the third power of $\mathfrak{p}_2$ would have to be principal. But since $\mathfrak{p}_2^2 \sim 1$, this would already imply $\mathfrak{p}_2 \sim 1$, which is not the case. So $\mathfrak{p}_2 \sim \mathfrak{p}_3$, and hence $\mathbf{h = 2}$.

4. In $k(\sqrt{-23})$ we have $d = -23$; the norms at issue are 2, 3, 4. We have
\[\begin{aligned} \left(\frac{-23}{2}\right) &= +1, \quad 2 = \mathfrak{p}_2 \cdot \mathfrak{p}_2' \\ \left(\frac{-23}{3}\right) &= +1, \quad 3 = \mathfrak{p}_3 \cdot \mathfrak{p}_3'.\end{aligned}\]
So the ideals of norms 2, 3, 4 are
\FA{0-109}\[\mathfrak{p}_2, \mathfrak{p}_2', \mathfrak{p}_3, \mathfrak{p}_3', \mathfrak{p}_2^2, \mathfrak{p}_2'^2, \mathfrak{p}_2\mathfrak{p}_2'. \tag{109}\]
\Pg{178}The last of these is principal. For $\mathfrak{p}_2 \sim \mathfrak{p}_3$ to hold, we would need $\mathfrak{p}_2\mathfrak{p}_3' \sim 1$; since $N(\mathfrak{p}_2\mathfrak{p}_3') = 6$, we must therefore see whether 6 is the norm of a number. It is:
\[6 = \frac{x^2 + 23y^2}{4}, \text{ only for } x = \pm 1, y = \pm 1.\]
So there are exactly two principal ideals of norm 6, and they are conjugate; hence either $\mathfrak{p}_2\mathfrak{p}_3'$ or $\mathfrak{p}_2\mathfrak{p}_3$ is a principal ideal. Let us choose the notation for the conjugates so that $\mathfrak{p}_2\mathfrak{p}_3' \sim 1$. From \FR{0-109}{(109)}, then, we have at most
\[1, \mathfrak{p}_2, \mathfrak{p}_2', \mathfrak{p}_2^2, \mathfrak{p}_2'^2\]
left as inequivalent ideals. The ideal $\mathfrak{p}_2$ is equivalent neither to $\mathfrak{p}_2'$ nor to $\mathfrak{p}_2^2$, but we do have
\[\mathfrak{p}_2 \sim \mathfrak{p}_2'^2, \text{ which means } \mathfrak{p}_2^3 \sim 1.\]
For $N(\mathfrak{p}_2^3) = 8$, and 8 is the norm of the integer $\frac{3 + \sqrt{-23}}{2}$, which is clearly divisible by no rational number except $\pm 1$. But the only ideals of norm 8 without a rational divisor are $\mathfrak{p}_2^3$ and $\mathfrak{p}_2'^3$, so one of them, and hence the other too, is principal.

So we find $\mathbf{h = 3}$, with the three classes represented by
\[\mathfrak{p}_2, \mathfrak{p}_2^2, \mathfrak{p}_2^3 \sim 1.\]

\setcounter{footnote}{0}\PaperStart{46}{§ 45. The narrow notion of equivalence. The structure of the class group}
\SecTitle{§~45.}{The narrow notion of equivalence. The structure of the class group.}

In studying quadratic fields it is useful to introduce a slightly modified notion of equivalence.

\emph{Definition}: We call two ideals $\mathfrak{a}, \mathfrak{b} (\neq 0)$ of a quadratic field $k$ \textbf{equivalent in the narrow sense} if there is a number $\lambda$ in $k$ such that
\[\mathfrak{a} = \lambda\mathfrak{b} \quad \text{and} \quad N(\lambda) > 0.\]
We write
\[\mathfrak{a} \approx \mathfrak{b}\]
and put $\mathfrak{a}$ and $\mathfrak{b}$ in the same \textbf{narrow ideal class.}

In the familiar way, these classes can be made into an Abelian group. Let $\mathfrak{M}$ be the group of all nonzero ideals, $\mathfrak{H}_0$ the group of all principal ideals $(\mu)$ with $N(\mu) > 0$, and $\mathfrak{H}$ the group of all principal ideals $(\neq 0)$, with multiplication of ideals as the composition. The narrow \Pg{179}ideal classes are then the rows or cosets into which $\mathfrak{M}$ is decomposed with respect to $\mathfrak{H}_0$; the factor group $\mathfrak{M}/\mathfrak{H}_0$ is the group of narrow ideal classes. The unit element here is the system of ideals in $\mathfrak{H}_0$. The class group in the sense we have used up to now is the factor group $\mathfrak{M}/\mathfrak{H}$.

From $\mathfrak{a} \approx \mathfrak{b}$ it follows that $\mathfrak{a} \sim \mathfrak{b}$; so the new division into classes refines the old one. Conversely, if $\mathfrak{a} \sim \mathfrak{b}$, then clearly either $\mathfrak{a} \approx \mathfrak{b}$ or $\mathfrak{a} \approx \mathfrak{b}\sqrt{d}$. Thus a class in the wide sense splits into at most two classes in the narrow sense. So the class number $h_0$ in the narrow sense is also finite and $\leq 2h$.

Since the ideal equation $\mathfrak{a} = \mu\mathfrak{b}$ determines the number $\mu$ only up to a unit factor, the two notions of equivalence are identical if every complete set of associated numbers includes some with positive norm. That is, $\mathbf{h_0 = h}$ if $k$ is imaginary, or if $k$ is real and its fundamental unit has norm $-1$.

In the remaining case, when $k$ is real and every unit in $k$ has norm $+1$, clearly $\mathfrak{a}$ and $\mathfrak{a}\sqrt{d}$ are not equivalent in the narrow sense, and then $\mathbf{h_0 = 2h}$.

The main task now would be to study the structure of this class group. But at present only the very small part expressed in the following theorem has been settled:

\AtKey{\Here-th-t-132}\emph{Theorem 132. The basis number belonging to 2 for the narrow class group is $e_0(2) = t - 1$, where $t$ denotes the number of distinct primes that divide the discriminant $d$ of $k$.}

For the proof, by Theorem \Go{\Here-th-t-27}{27}\Sic{53} we have to show that there are exactly $2^{t-1}$ classes in $k$ whose square is the narrow principal class. To do this, recall that by the decomposition laws mentioned above, the $t$ distinct prime ideals $\mathfrak{q}_1, \ldots, \mathfrak{q}_t$ that divide $d$ have the property that their squares are rational principal ideals, and hence $\approx 1$. First we show that every ideal $\mathfrak{a}$ with $\mathfrak{a}^2 \approx 1$ is necessarily equivalent to a product of powers of these $\mathfrak{q}$. From $\mathfrak{a}^2 \approx 1$ and $\mathfrak{a}\mathfrak{a}' \approx 1$ it follows that
\[\frac{\mathfrak{a}}{\mathfrak{a}'} \approx 1, \quad \frac{\mathfrak{a}}{\mathfrak{a}'} = \omega,\]
where $\omega$ is a number of positive norm, which, if it is real, we may also take to be $> 0$. It is the quotient of two conjugate \emph{ideals}, so $N(\omega) = 1$. Hence it is also the quotient of two conjugate \emph{numbers}, namely
\[\omega = \frac{1 + \omega}{1 + \omega'}.\]
\Pg{180}The ideal
\[\frac{\mathfrak{a}}{1 + \omega} = \frac{\mathfrak{a}'}{1 + \omega'}\]
equals its conjugate, so by the decomposition laws
\[\frac{\mathfrak{a}}{1 + \omega} = r \cdot \mathfrak{q}_1^{a_1} \cdots \mathfrak{q}_t^{a_t},\]
where $r$ is a rational number and the $a_i$ are 0 or 1. But this means, as asserted, that
\[\mathfrak{a} \approx \mathfrak{q}_1^{a_1} \ldots \mathfrak{q}_t^{a_t}.\]
For $N(1 + \omega) = \omega(1 + \omega')^2$ is $> 0$.

Integral ideals in $k(\sqrt{d})$ that equal their conjugates but contain no rational factor except $\pm 1$ are called \textbf{\Example{4}ambiguous ideals.} Ideal classes that equal their conjugates are called \textbf{\Example{3}ambiguous classes.} And the proof above shows that every ambiguous class contains an ambiguous ideal.

We still have to show that among the $t$ ambiguous classes $Q_1, \ldots, Q_t$ defined by $\mathfrak{q}_1, \ldots, \mathfrak{q}_t$, respectively, exactly $t - 1$ are independent (in the sense of group theory). Suppose there is a relation
\FA{0-110}\[Q_1^{a_1} \ldots Q_t^{a_t} = 1 \tag{110}\]
other than the trivial one in which all the $a_i$ are even. Then there is a number $\alpha$ such that
\FA{0-111}\[\alpha = \mathfrak{q}_1^{a_1} \cdots \mathfrak{q}_t^{a_t}, \; N(\alpha) > 0. \tag{111}\]
Here $(\alpha) = (\alpha')$, and $\alpha = \eta\alpha'$, where $\eta$ is a unit with $N(\eta) = +1$. We now distinguish three cases:

a) $d < 0$. We take $d < -4$ from the start, since for $d = -3$ or $-4$ our Theorem \Go{\Here-th-t-132}{132} is already seen to hold because $h = 1$ and $t = 1$. The only units in $k$ are then $\pm 1$, so
\FA{0-112}\[\alpha = \pm \alpha', \quad \alpha = r(\sqrt{d})^n, \qquad (n = 0 \text{ or } 1), \tag{112}\]
where $r$ is a rational number. For $n = 0$ all the exponents $a$ in \FR{0-111}{(111)} are even; for $n = 1$ at least one $a$ is odd, since $d$ is not a square.

b) $d > 0$ and the norm of the fundamental unit $\varepsilon$ is $-1$. Here $\eta > 0$, since $N(\alpha) > 0$, so $\eta = \varepsilon^{2n}$ for a rational integer $n$. Since
\[\varepsilon^2 = -\frac{\varepsilon}{\varepsilon'} = \frac{\varepsilon\sqrt{d}}{-\varepsilon'\sqrt{d}},\]
we \Pg{181}have
\FA{0-113}\[\frac{\alpha}{(\varepsilon\sqrt{d})^n} = \frac{\alpha'}{(-\varepsilon'\sqrt{d})^n}, \quad \alpha = r(\varepsilon\sqrt{d})^n, \tag{113}\]
with $r$ rational. Again an even $n$ gives a system of exponents $a$ that are all even, while for odd $n$ at least one $a$ is odd.

c) $d > 0$ and the norm of the fundamental unit $\varepsilon$ ($\varepsilon > 0$) is $+1$. Here
\FA{0-114}\[\eta = \varepsilon^n, \quad \varepsilon = \frac{1+\varepsilon}{1+\varepsilon'}, \quad \eta = \frac{(1+\varepsilon)^n}{(1+\varepsilon')^n}, \quad \alpha = r(1+\varepsilon)^n. \tag{114}\]
The ideal $(1+\varepsilon)$ equals its conjugate but is certainly not a rational principal ideal. For if, with $r_1$ rational, we had
\[1+\varepsilon = r_1\varepsilon^k,\]
then
\[\varepsilon = \frac{1+\varepsilon}{1+\varepsilon'} = \varepsilon^{2k}, \quad \varepsilon^{2k-1} = 1,\]
which is not the case. Thus $(1+\varepsilon)$ has a decomposition
\[(1+\varepsilon) = \text{rational ideal} \times \mathfrak{q}_1^{b_1} \cdots \mathfrak{q}_t^{b_t},\]
where at least one of the exponents $b_i$ is odd.

So in each case we find that if there is a decomposition \FR{0-111}{(111)} for $\alpha$ in which the exponents $a_i$ are not all even, $\alpha$ must be of one of the three forms \FR{0-112}{(112)}, \FR{0-113}{(113)}, \FR{0-114}{(114)}, with $n$ odd. Hence the exponents $a_i$ in \FR{0-110}{(110)} are uniquely determined modulo 2. So there is \emph{at most one} nontrivial relation among the $t$ classes $Q_1, \ldots Q_t$. Conversely, there \emph{really is one} such relation, as we see from the decomposition of the principal ideal (in the narrow sense) $\sqrt{d}$, $\varepsilon\sqrt{d}$, or $1+\varepsilon$ in cases a), b), c), respectively, in which at least one of the exponents $a_1, \ldots a_t$ is odd.

This says that among the classes $Q$ there are exactly $t-1$ independent classes, which proves Theorem \Go{\Here-th-t-132}{132}.

Let us also state two important consequences of this separately:

\AtKey{\Here-th-t-133}\emph{Theorem 133. If the discriminant $d$ of $k(\sqrt{d})$ is divisible by only a single prime $(t = 1)$, then $h_0$ and hence also $h$ are odd, and therefore, if $d > 0$, the norm of the fundamental unit is $= -1$.}

\AtKey{\Here-th-t-134}\emph{Theorem 134. If $d$ is the product of two positive primes $q_1, q_2$ that are $\equiv 3 \pmod{4}$, then in $k(\sqrt{q_1 q_2})$ either $q_1$ or $q_2$ is the norm of a principal ideal in the narrow sense.}

\Pg{182}First, in such a field the norm of every unit is $= +1$. For from $N(\alpha) = -1$ with $\alpha = \frac{x+y\sqrt{q_1 q_2}}{2}$ it would follow that
\[-4 \equiv x^2 \pmod{q_1 q_2};\]
so $-1$ would be a quadratic residue $\;\mathrm{mod}\;q_1$. But according to equation \FR{0-31}{(31)} in \Go{\Here-17}{§ 16} the residue symbol is instead
\[\left(\frac{-1}{q_1}\right) = (-1)^{\frac{q_1-1}{2}} = -1.\]

Furthermore, from the proof on \Go{\Here-p-181}{p. 181} it follows that in $k(\sqrt{q_1 q_2})$ there is an equivalence
\FA{0-115}\[\mathfrak{q}_1^{a_1}\mathfrak{q}_2^{a_2} \approx 1, \tag{115}\]
where $a_1, a_2$ are not both even. Now if both were odd, we would have $\mathfrak{q}_1\mathfrak{q}_2 = (\sqrt{q_1 q_2}) \approx 1$, and so there would be a unit $\eta$ such that $N(\eta\sqrt{q_1 q_2}) > 0$, that is, $N(\eta) = -1$, which, as we just showed, is impossible. So in \FR{0-115}{(115)} we can take one exponent $= 1$ and the other $= 0$, which proves Theorem \Go{\Here-th-t-134}{134}.

Since $h_0 = 2h$ must hold in this field, Theorem \Go{\Here-th-t-132}{132} still leaves open the possibility that $h$ might be odd. This is indeed the case, as one can see without difficulty from a proof like the one for Theorem \Go{\Here-th-t-132}{132}.

\setcounter{footnote}{0}\PaperStart{47}{§ 46. The quadratic reciprocity law. A new formulation of the decomposition laws in quadratic fields}
\SecTitle{§~46.}{The quadratic reciprocity law. A new formulation of the decomposition laws in quadratic fields.}

\AtKey{\Here-th-t-135}\emph{Theorem 135. If $p$ and $q$ are odd positive primes, the following relations hold:}
\[\begin{gathered} \text{I. } \left(\frac{-1}{p}\right) = (-1)^{\frac{p-1}{2}}, \qquad \text{II. } \left(\frac{p}{q}\right) = \left(\frac{q}{p}\right)(-1)^{\frac{p-1}{2}\cdot\frac{q-1}{2}}, \\ \text{III. } \left(\frac{2}{p}\right) = (-1)^{\frac{p^2-1}{8}}.\end{gathered}\]

We get the first formula directly from the definition of the residue symbol in equation \FR{0-31}{(31)} in \Go{\Here-17}{§ 16}. But we can also reason from the theory of fields as follows, in a slightly more roundabout way, but along the lines of the later proofs of II and III. If $\left(\frac{-1}{p}\right) = +1$, then $p$ splits in $k(\sqrt{-1})$, and since $h_0 = 1$, $p$ is the norm \Pg{183}of a principal ideal, so\Sic{55} $p = a^2+b^2$. Since every square is $\equiv 0$ or $1 \pmod{4}$, we have $p \equiv 1 \pmod{4}$. Conversely, if $p \equiv 1 \pmod{4}$, then in $k(\sqrt{p})$, by the second part of Theorem \Go{\Here-th-t-133}{133}, the number $-1$ is the norm of an integer $\varepsilon = \frac{a+b\sqrt{p}}{2}$, so $-4 \equiv a^2 \pmod{p}$; that is, $-1$ is a quadratic residue $\;\mathrm{mod}\;p$, which proves I.

In proving II we distinguish three cases:

1. Let $p \equiv q \equiv 1 \pmod{4}$. We show that $\left(\frac{p}{q}\right)$ and $\left(\frac{q}{p}\right)$ take the value $+1$ together and consequently take the value $-1$ together as well, so they are equal, as the assertion requires in this case.

For if $\left(\frac{q}{p}\right) = +1$, the prime $p$ splits in $k(\sqrt{q})$ into two distinct factors $\mathfrak{p}, \mathfrak{p}'$. Furthermore we can put
\[\mathfrak{p}^{h_0} = \alpha = \frac{x+y\sqrt{q}}{2},\]
where $\alpha$ is a number of positive norm, so
\[p^{h_0} = \frac{x^2-qy^2}{4}, \quad 4p^{h_0} \equiv x^2 \pmod{q}.\]
Thus $p^{h_0}$ is a quadratic residue $\;\mathrm{mod.}\;q$, and since by Theorem \Go{\Here-th-t-133}{133} $h_0$ is odd, $p$ itself is a residue $\;\mathrm{mod.}\;q$, that is, $\left(\frac{p}{q}\right) = +1$. Since the hypotheses are symmetric in $p, q$, formula II is proved in this case.

2. Let $q \equiv 1 \pmod{4}$, $p \equiv 3 \pmod{4}$. As above, from $\left(\frac{q}{p}\right) = +1$ it also follows that $\left(\frac{p}{q}\right) = +1$, and so by I we also have $\left(\frac{-p}{q}\right) = \left(\frac{-1}{q}\right)\left(\frac{p}{q}\right) = +1$.

Conversely, if $\left(\frac{-p}{q}\right) = +1$, by using the field $k(\sqrt{-p})$ we conclude in the same way that $\left(\frac{q}{p}\right) = +1$ also. So we always have
\[\left(\frac{-p}{q}\right) = \left(\frac{q}{p}\right), \text{ that is,\Sic{56} } \left(\frac{p}{q}\right) = \left(\frac{q}{p}\right),\]
in agreement with II.

3. Finally, if $p \equiv q \equiv 3 \pmod{4}$, we can still conclude in just the same way that
\[\text{From } \left(\frac{-p}{q}\right) = +1 \text{ it follows that } \left(\frac{-q}{p}\right) = -1,\]
but the converse cannot be proved this way. For that we pass to the field $k(\sqrt{pq})$, where by Theorem \Go{\Here-th-t-134}{134} either $p$ \Pg{184}or $q$ is the norm of an integer $\frac{x+y\sqrt{pq}}{2}$. Suppose, for example, that
\[4p = x^2 - pqy^2.\]
Clearly $x$ must then be divisible by $p$: $x = pu$, so
\[4 = pu^2 - qy^2.\]
From this equation we read off that
\[\left(\frac{p}{q}\right) = +1 \text{ and } \left(\frac{-q}{p}\right) = +1, \text{ that is, } \left(\frac{q}{p}\right) = -1;\]
thus $\left(\frac{p}{q}\right)$ and $\left(\frac{q}{p}\right)$ are always different from one another, and so II holds here too.

Finally, to prove the last formula, III, assume that $\left(\frac{2}{p}\right) = +1$; then $p$ splits in $k(\sqrt{2})$, and since $h = h_0 = 1$ here, $p$ is the norm of an integer:
\[p = x^2 - 2y^2.\]
It follows that $p \equiv x^2 \pmod{8}$ if $y$ is even, and
\[p \equiv x^2 - 2 \pmod{8}, \text{ if } y \text{ is odd},\]
that is, since $x$ is odd, $p \equiv \pm 1 \pmod{8}$.

Conversely, if $p \equiv \pm 1 \pmod{8}$, pass to the field $k(\sqrt{\pm p})$, where by Theorem \Go{\Here-th-t-133}{133} $h_0$ is odd. By the decomposition theorem, 2 splits into distinct factors in this field, so 2 is a quadratic residue $\;\mathrm{mod.}\;p$.

This proves that
\[\left(\frac{2}{p}\right) = +1 \text{ if and only if } p \equiv \pm 1 \pmod{8}.\]
But this is equivalent to III.

We now \emph{generalize} the formulas to the case where the two numbers $p, q$ are \emph{composite} positive odd numbers. We already defined the symbol introduced by Legendre, whose “denominator” is a prime, for composite denominators at the end of \Go{\Here-17}{§ 16}\Sic{58}. It is remarkable that the same reciprocity formulas hold for this “Jacobi symbol” too.

For the proof, let $a, b$ be any odd integers. Since
\[(a-1)(b-1) \equiv 0 \pmod{4},\]
we \Pg{185}have
\[ab - 1 \equiv a - 1 + b - 1 \pmod{4},\]
\FA{0-116}\[\frac{ab-1}{2} \equiv \frac{a-1}{2} + \frac{b-1}{2} \pmod{2}. \tag{116}\]
Likewise, from
\[(a^2 - 1)(b^2 - 1) \equiv 0 \pmod{16}\]
we get
\FA{0-117}\[\frac{a^2b^2-1}{8} \equiv \frac{a^2-1}{8} + \frac{b^2-1}{8} \pmod{2}. \tag{117}\]
By repeating this argument for $r$ odd integers $p_1, \ldots p_r$ we get
\[\frac{p_1 \cdot p_2 \ldots \cdot p_r - 1}{2} \equiv \sum\limits_{i=1}^{r} \frac{p_i-1}{2} \pmod{2},\]
\[\frac{(p_1 \cdot p_2 \ldots \cdot p_r)^2 - 1}{8} \equiv \sum\limits_{i=1}^{r} \frac{p_i^2-1}{8} \pmod{2}.\]
Now let the positive odd numbers $P$, $Q$ be decomposed into their prime factors, respectively
\[P = p_1 \cdot p_2 \ldots p_r, \quad Q = q_1 \cdot q_2 \ldots q_s.\]
Then by the definition in \Go{\Here-17}{§ 16}\Sic{59} and by \FR{0-116}{(116)} and \FR{0-117}{(117)} we have
\FA{0-118}\[\left(\frac{-1}{P}\right) = \left(\frac{-1}{p_1}\right) \cdot \left(\frac{-1}{p_2}\right) \cdots \left(\frac{-1}{p_r}\right) = (-1)^{\sum\limits_{i=1}^{r} \frac{p_i-1}{2}} = (-1)^{\frac{P-1}{2}}, \tag{118}\]
\FA{0-119}\[\left(\frac{2}{P}\right) = (-1)^{\sum\limits_{i=1}^{r} \frac{p_i^2-1}{8}} = (-1)^{\frac{P^2-1}{8}}, \tag{119}\]
and finally
\[\left(\frac{P}{Q}\right) =\Sic{60} \prod\limits_{\substack{i=1 \ldots r \\ k=1 \ldots s}} \left(\frac{p_i}{q_k}\right) = (-1)^{\left(\sum\limits_{i=1}^{r} \frac{p_i-1}{2}\right)\left(\sum\limits_{k=1}^{s} \frac{q_k-1}{2}\right)} \prod\limits_{\substack{i=1, \ldots r \\ k=1, \ldots s}} \left(\frac{q_k}{p_i}\right),\]
\FA{0-120}\[\left(\frac{P}{Q}\right) = \left(\frac{Q}{P}\right) (-1)^{\frac{P-1}{2} \cdot \frac{Q-1}{2}}. \tag{120}\]
Lastly, we extend the definition to \textbf{negative denominators,} stipulating that
\FA{0-121}\[\left(\frac{a}{n}\right) = \left(\frac{a}{-n}\right). \tag{121}\]
Then, to state the reciprocity laws for negative numbers, for real $a$ we use the symbol “\textbf{sgn} $\mathbf{a}$” (read “signum $a$”):
\Pg{186}\[\operatorname{sgn} a = \left\{ \begin{aligned}{}&+1, \text{ if } a > 0 \\ &-1, \text{ if } a < 0,\end{aligned}\right.\]
\[|a| = a \cdot \operatorname{sgn} a.\]
With it we see at once from \FR{0-116}{(116)} that for odd $P$
\[\left(\frac{-1}{P}\right) = (-1)^{\frac{|P|-1}{2}} = (-1)^{\frac{P-1}{2} + \frac{\operatorname{sgn} P-1}{2}}.\]
Hence for odd $P$, $Q$ we have
\[\left(\frac{P}{Q}\right) = \left(\frac{\operatorname{sgn} P}{Q}\right) \cdot \left(\frac{|P|}{Q}\right) = (-1)^{\frac{\operatorname{sgn} P-1}{2} \cdot \frac{Q-1}{2} + \frac{\operatorname{sgn} P-1}{2} \frac{\operatorname{sgn} Q-1}{2}} \left(\frac{|P|}{Q}\right).\]
And by \FR{0-120}{(120)} we have
\[\begin{aligned} \left(\frac{|P|}{Q}\right) &= \left(\frac{|P|}{|Q|}\right) = \left(\frac{|Q|}{|P|}\right) (-1)^{\frac{|P|-1}{2} \cdot \frac{|Q|-1}{2}} \\ &= \left(\frac{Q}{P}\right) (-1)^{\frac{\operatorname{sgn} Q-1}{2} \cdot \frac{|P|-1}{2} + \frac{|P|-1}{2} \cdot \frac{|Q|-1}{2}}.\end{aligned}\]
From these formulas we finally get

\AtKey{\Here-th-t-136}\emph{Theorem 136.} \textbf{(General quadratic reciprocity law):} \emph{If $P$, $Q$ are odd rational integers, then}
\[\left(\frac{-1}{P}\right) = (-1)^{\frac{P-1}{2} + \frac{\operatorname{sgn} P-1}{2}},\]
\[\left(\frac{2}{P}\right) = (-1)^{\frac{P^2-1}{8}},\]
\[\left(\frac{P}{Q}\right) = \left(\frac{Q}{P}\right) \cdot (-1)^{\frac{P-1}{2} \cdot \frac{Q-1}{2} + \frac{\operatorname{sgn} P-1}{2} \cdot \frac{\operatorname{sgn} Q-1}{2}}.\]

Finally we generalize the definition of the \textbf{residue symbol to even denominators,} but now restrict the numerators. By Theorem \Go{\Here-th-t-45}{45}, the residue class group mod. $8$ and modulo higher powers of $2$ is no longer cyclic but has two basis classes. Every odd number is $\equiv (-1)^a \cdot 5^b \pmod{2^k}$ $(k \geq 3)$, where the exponent $a$ is uniquely determined mod. $2$ and the exponent $b$ mod. $2^{k-2}$. The numbers with $a \equiv 0 \pmod{2}$ form a cyclic subgroup of $\mathfrak{R}(2^k)$; these are the numbers that are $\equiv 1 \pmod{4}$. Among the classes of this subgroup, those that are squares can then be singled out by a single character. Accordingly we define

\emph{Definition}: If $a$ is a rational integer and is $\equiv 0$ or $1 \pmod{4}$, we \Pg{187}set
\FA{0-122}\[\left(\frac{a}{2}\right) = \left(\frac{a}{-2}\right) = \left\{ \begin{aligned} 0, &\text{ if } a \equiv 0 \pmod{4} \\ +1, &\text{ if } a \equiv 1 \pmod{8} \\ -1, &\text{ if } a \equiv 5 \pmod{8}.\end{aligned}\right. \tag{122}\]
By Theorem \Go{\Here-th-t-136}{136}, $\left(\frac{a}{2}\right) = \left(\frac{2}{a}\right)$ when the first symbol makes sense. For two such numbers $a$, $a'$ we also have
\[\left(\frac{a}{2}\right) = \left(\frac{a'}{2}\right), \text{ if } a \equiv a' \pmod{8},\]
\[\left(\frac{a \cdot a'}{2}\right) = \left(\frac{a}{2}\right) \cdot \left(\frac{a'}{2}\right).\]
Finally, if $a \equiv 0$ or $1 \pmod{4}$, we set, for arbitrary denominators,
\FA{0-123}\[\left(\frac{a}{2}\right)^c = \left(\frac{a}{2^c}\right), \left(\frac{a}{mn}\right) = \left(\frac{a}{m}\right) \cdot \left(\frac{a}{n}\right). \tag{123}\]
Definition \FR{0-122}{(122)} agrees with the convention in \Go{\Here-45}{§ 44}, since every discriminant $d$ of a field is $\equiv 0$ or $1 \pmod{4}$.

\AtKey{\Here-th-t-137}\emph{Theorem 137. If $d$ is the discriminant of a quadratic field and $n$, $m$ are positive integers, then}
\FA{0-124}\[\left(\frac{d}{n}\right) = \left(\frac{d}{m}\right), \text{ if } n \equiv m \pmod{d}, \tag{124}\]
\FA{0-125}\[\left(\frac{d}{n}\right) = \left(\frac{d}{m}\right) \cdot \operatorname{sgn} d, \text{ if } n \equiv -m \pmod{d}. \tag{125}\]

{\itshape So $\left(\frac{d}{n}\right)$ is, for positive $n$, a residue character mod. $d$.\par}

For the proof we have to separate off the highest powers of $2$ dividing $d$, $n$, $m$. Let
\[d = 2^a d', \quad n = 2^b n', \quad m = 2^c m'\]
with odd $d'$, $n'$, $m'$.

Case 1: $a > 0$. The case $b > 0$ is trivial here, since then by hypothesis we must also have $c > 0$, and both symbols in \FR{0-124}{(124)}, \FR{0-125}{(125)} have value zero. So let $b = c = 0$. By Theorem \Go{\Here-th-t-136}{136} we then have
\FA{0-126}\[\left(\frac{2^a d'}{n}\right) = \left(\frac{2}{n}\right)^a \cdot \left(\frac{d'}{n}\right) = (-1)^{a \cdot \frac{n^2-1}{8}} \left(\frac{n}{d'}\right) (-1)^{\frac{n-1}{2} \cdot \frac{d'-1}{2}}, \tag{126}\]
and similarly for $m$. Since $d$ is divisible by at least $4$, the first factors for $n$ and $m$ agree. The same is true of the other two factors if $n \equiv m \pmod{d}$; but if $n \equiv -m \pmod{d}$, they differ in product by precisely the factor $\operatorname{sgn} d'$.

\Pg{188}Case 2. $a = 0$, so $d \equiv 1 \pmod{4}$.
\FA{0-127}\[\left(\frac{d}{2^b n'}\right) = \left(\frac{d}{2}\right)^b \left(\frac{d}{n'}\right) = \left(\frac{2}{d}\right)^b \left(\frac{n'}{d}\right) = \left(\frac{n}{d}\right). \tag{127}\]
We can read off the assertion at once from this.

This theorem shows that although the decomposition law for the quadratic field, as proved in \Go{\Here-30}{§ 29}, is formally of quite a different type from the one for cyclotomic fields, in substance it is very much like it. For Theorem \Go{\Here-th-t-137}{137} shows: \emph{If two positive primes belong to the same residue class mod. $d$, they decompose in exactly the same way in $k(\sqrt{d})$.} \textbf{So $\mathbf{k}(\sqrt{\mathbf{d}})$ too is a class field} corresponding to a division of the rational numbers into classes mod. $d$. If we put the numbers $n$ for which $\left(\frac{d}{n}\right)$ has the same nonzero value into the same “kind,” the positive integers coprime to $d$ fall into two different kinds. By Theorem \Go{\Here-th-t-137}{137} all primitive numbers congruent to $a$ mod. $d$ are of the same kind as $a$. Thus each kind consists of $\frac{1}{2}\varphi(d)$ particular residue classes mod. $d$ coprime to $d$. If, say, $a_1, a_2, \ldots a_m$ $(m = \frac{1}{2}\varphi(d))$ are the numbers incongruent mod. $d$ that are of the same kind as 1 (they include all quadratic residues mod. $d$), then the decomposition law reads:

Let $p$ be a positive prime coprime to $d$, and let $f$ be the least positive exponent for which $p^f$ is congruent to one of the numbers $a_1, \ldots a_m$ modulo $d$. Then $p$ decomposes in $k(\sqrt{d})$ into $\frac{2}{f}$ distinct prime ideals. All of these have degree $f$.

If, in particular, the discriminant $d$ is an odd prime, $d = (-1)^{\frac{q-1}{2}} q$, then by formula \FR{0-127}{(127)}\Sic{61} above $\left(\frac{d}{n}\right) = \left(\frac{n}{q}\right)$, and further
\[\left(\frac{n}{q}\right) \equiv n^{\frac{q-1}{2}} \pmod{q}.\]
So the exponent $f$ we just spoke of is the least positive exponent for $p$ for which
\[p^{f \cdot \frac{q-1}{2}} \equiv 1 \pmod{q}.\]

\setcounter{footnote}{0}\PaperStart{48}{§ 47. Norm residues. The group of norms of numbers}
\SecTitle{\Pg{189}§~47.}{\Example{71}Norm residues. The group of \Example{116}norms of numbers.}

The quadratic field $k(\sqrt{d})$ defines a certain group of residue classes among the rational numbers for every modulus $n$. Let $n$ be a rational integer. In the group $\mathfrak{R}(n)$ of residue classes mod. $n$ coprime to $n$, we consider those residue classes that can be represented by norms of integers in $k(\sqrt{d})$. These clearly form a subgroup of $\mathfrak{R}(n)$, which we call the group of \textbf{norm residues mod. $n$} (for the field $k(\sqrt{d})$) and denote by $\mathfrak{N}(n)$. In particular, an integer $a$ coprime to $n$ is called a norm residue mod. $n$ if there is an integer $\alpha$ in $k$ such that
\[a \equiv N(\alpha) \pmod{n};\]
otherwise $a$ is called a \textbf{\Example{70}norm non-residue} mod. $n$. (So the $a$ not coprime to $n$ are left out of this distinction altogether.)

It turns out that in general $\mathfrak{N}(p)$ and $\mathfrak{R}(p)$ are identical. The two groups are different only when the prime $p$ divides the discriminant $d$.

\AtKey{\Here-th-t-138}\emph{Theorem 138. If the odd prime $p$ does not divide the discriminant $d$, every rational integer coprime to $p$ is a norm residue mod. $p$ for $k(\sqrt{d})$.}

In the proof we distinguish two cases:

1. In $k(\sqrt{d})$ the prime $p$ splits into two distinct factors of degree one, $\mathfrak{p}$ and $\mathfrak{p}'$. Then there is a number $\pi$ in $k(\sqrt{d})$ divisible by $\mathfrak{p}$ but not by $\mathfrak{p}'$, and for every integer $\alpha$ we have
\[N(\pi'\alpha + \pi) \equiv \pi'^2\alpha \pmod{\mathfrak{p}}.\]
It follows that the rational numbers $N(\pi'\alpha + \pi)$ run through a complete residue system mod. $\mathfrak{p}$, and so also mod. $p$, when $\alpha$ runs through a complete residue system mod. $\mathfrak{p}$.

2. $p$ remains unsplit in $k(\sqrt{d})$, so it is a prime ideal of degree two. Let $\varrho$ be a primitive root mod. $p$ in $k(\sqrt{d})$. Then
\FA{0-128}\[\varrho^p \equiv \varrho' \pmod{p} \quad \text{and hence} \quad N(\varrho) \equiv \varrho^{p+1} \pmod{p}. \tag{128}\]
For if the quadratic function $f(x) = x^2 + ax + b$ with rational integer coefficients has roots $\varrho$, $\varrho'$, the congruence between \Pg{190}functions
\[f(x)^p \equiv f(x^p) \pmod{p}\]
shows that
\[0 \equiv f(\varrho^p) \equiv (\varrho^p - \varrho)(\varrho^p - \varrho') \pmod{p},\]
from which \FR{0-128}{(128)} follows. So for $a = 1, 2, \ldots p - 1$ the residue classes of
\[N(\varrho^a) \equiv \varrho^{a(p+1)} \pmod{p}\]
are all distinct, since two powers of $\varrho$ give the same residue class only if their exponents are congruent mod. $(N(p) - 1)$, that is, mod. $(p^2 - 1)$. Thus the $N(\varrho^a)$ give all rational residue classes mod. $p$ coprime to $p$.

\AtKey{\Here-th-t-139}\emph{Theorem 139. If the odd prime $q$ divides the discriminant $d$ of $k(\sqrt{d})$, exactly half the classes of $\mathfrak{R}(q)$ are norm residues mod. $q$: they are the classes of $\mathfrak{R}(q)$ that can be written as the square of a class.}

For if $\mathfrak{q}$ is the prime ideal of $k(\sqrt{d})$ dividing $q$, every integer $\alpha$ in $k$ is congruent to a rational number mod. $\mathfrak{q}$, say $r$; but from $\alpha \equiv r \pmod{\mathfrak{q}}$ we get, since $\mathfrak{q} = \mathfrak{q}'$, both $\alpha' \equiv r \pmod{\mathfrak{q}}$ and
\[N(\alpha) \equiv r^2 \pmod{\mathfrak{q}}, \text{ hence also mod. } q;\]
that is, if $(r, q) = 1$, then
\[\left(\frac{N(\alpha)}{q}\right) = +1.\]
Conversely, if the condition $\left(\frac{a}{q}\right) = +1$ is satisfied, there is a rational integer $x$ with $a \equiv x^2 \pmod{q}$, and since $a \equiv N(x) \pmod{q}$, $a$ is a norm residue. For arbitrary composite moduli $m$, $n$ we also have:

\emph{Lemma}: Let $(m, n) = 1$. If, for $a$, there are two integers $\alpha$ and $\beta$ in $k(\sqrt{d})$ with
\[a \equiv N(\alpha) \pmod{m} \quad \text{and} \quad a \equiv N(\beta) \pmod{n},\]
then there is also an integer $\gamma$ in $k(\sqrt{d})$ for which
\[a \equiv N(\gamma) \pmod{mn}.\]

For if we choose positive exponents $b$, $c$ so that
\[m^b \equiv 1 \pmod{n} \quad \text{and} \quad n^c \equiv 1 \pmod{m}\]
(say $b = \varphi(n)$ and $c = \varphi(m)$), then
\[\gamma = n^c\alpha + m^b\beta\]
has the asserted property.

\Pg{191}As for the prime 2, we consider the group $\mathfrak{R}(2^a)$ for $a = 2$ or 3.

\AtKey{\Here-th-t-140}\emph{Theorem 140: If the discriminant $d$ of $k(\sqrt{d})$ is odd, every odd number is a norm residue mod. $8$. But if $d$ is even, exactly half of all the pairwise incongruent odd numbers mod. $8$ are norm residues mod. $8$.}

For the proof, we try the residue classes mod. $8$ in $k(\sqrt{d})$. With $\alpha = x + y\sqrt{d}$, for odd $d$ we find in the two cases
\[\begin{aligned} x &= 0, 1, 2, 1 \\ y &= 1, 0, 1, 2 \\ N(\alpha) &\equiv 3, 1, 7, 5 \pmod{8}, \text{ if } d \equiv 5 \pmod{8} \\ N(\alpha) &\equiv 7, 1, 3, 5 \pmod{8}, \text{ if } d \equiv 1 \pmod{8},\end{aligned}\]
which proves the first assertion.

We find the second part of the theorem in the same way. For even $d$, exactly the following residue classes mod. $8$ occur as norm residues mod. $8$:
\FA{0-129}\[\begin{aligned} N(\alpha) &\equiv 1 \text{ or } 5 \pmod{8}, \text{ if } \frac{d}{4} \equiv 3 \pmod{4} \\ N(\alpha) &\equiv 1 \text{ or } -1 \pmod{8}, \text{ if } \frac{d}{4} \equiv 2 \pmod{8} \\ N(\alpha) &\equiv 1 \text{ or } 3 \pmod{8}, \text{ if } \frac{d}{4} \equiv 6 \pmod{8}.\end{aligned} \tag{129}\]
Notice that for $\frac{d}{4} \equiv 3 \pmod{4}$ the only norm residues mod. $4$ lie in the residue class $1$ mod. $4$, so $\mathfrak{N}(4)$ too differs from $\mathfrak{R}(4)$.

Let us now use the concepts of general group theory from \Go{\Here-11}{§ 10} to put what we have found in a clearer form. Only the norm residues modulo divisors of $d$ will be of interest. Let $q_1, q_2, \ldots q_t$ be the $t$ distinct positive primes dividing $d$, except that \textbf{if $d$ is even, the number $q_t$ denotes the highest power of 2 dividing $d$.} For every $i = 1, \ldots t$, the group $\mathfrak{N}(q_i)$ of norm residues in $k(\sqrt{d})$ is then a subgroup of index 2 in $\mathfrak{R}(q_i)$. By Theorem \Go{\Here-th-t-33}{33}, the condition that a class in $\mathfrak{R}(q_i)$ belong to the subgroup is therefore expressed by a uniquely determined character $\chi_i$ of the group $\mathfrak{R}(q_i)$ taking the value 1 on that class. We can write down this character $\chi_i(n)$ at once, using a representative of the class \Pg{192}as the argument $n$, as we usually do with residue classes. For by Theorem \Go{\Here-th-t-139}{139},
\FA{0-130}\[\chi_i(n) = \left(\frac{n}{q_i}\right), \text{ if } q_i \text{ is odd}. \tag{130}\]
The group $\mathfrak{R}(8)$ has two basis classes, each of order 2. It therefore has three distinct subgroups of index 2, and as table \FR{0-129}{(129)} shows, each of these also occurs as $\mathfrak{N}(8)$. The three quadratic characters mod. $8$ distinct from 1 are
\[(-1)^{\frac{n-1}{2}}, (-1)^{\frac{n^2-1}{8}}, (-1)^{\frac{n-1}{2}+\frac{n^2-1}{8}},\]
so for even $d$ we find for the last character
\FA{0-131}\[\begin{aligned} \chi_t(n) &= (-1)^{\frac{n-1}{2}}, \text{ if } \frac{d}{4} \equiv 3 \pmod{4}, \\ &= (-1)^{\frac{n^2-1}{8}}, \text{ if } \frac{d}{4} \equiv 2 \pmod{8}, \\ &= (-1)^{\frac{n-1}{2}+\frac{n^2-1}{8}}, \text{ if } \frac{d}{4} \equiv 6 \pmod{8},\end{aligned} \tag{131}\]
that is,
\FA{0-132}\[\chi_t(n) = (-1)^{a\frac{n^2-1}{8}+\frac{d'-1}{2}\frac{n-1}{2}}, \text{ if } d = 2^a d', d' \text{ odd}. \tag{132}\]
Using the lemma, we therefore get at once

\AtKey{\Here-th-t-141}\emph{Theorem 141. The group $\mathfrak{N}(d)$ of norm residues mod. $d$ for a quadratic field of discriminant $d$ has index $2^t$ in $\mathfrak{R}(d)$, where $t$ denotes the number of distinct prime factors of $d$. For a number $n$ to be a norm residue mod. $d$, it is necessary and sufficient that the $t$ residue characters $\chi_i(n)$ $(i = 1, \ldots t)$ defined by \FR{0-130}{(130)} and \FR{0-132}{(132)} have the value $+1$.}

To make the literature easier to read, let us mention that \emph{Hilbert} defined the concept of a norm residue mod. $p$ even for numbers $n$ that are not coprime to $p$, and gave the definition a different form in the other cases as well:

Definition of the \textbf{Hilbert \Example{72}norm residue symbol}: Let $n$, $m$ be rational integers, with $m$ not a square, and let $p$ be a prime (including 2). If, then, modulo every power $p^e$ the number $n$ is congruent to the norm of an integer in $k(\sqrt{m})$, we set
\[\left(\frac{n, m}{p}\right) = +1\]
and call $n$ a norm residue of the field $k(\sqrt{m})$ mod. $p$. \Pg{193}In every other case the symbol is $-1$, and $n$ is called a norm non-residue mod. $p$.

If $n$ is not divisible by $p$ and $p$ divides the discriminant of $k(\sqrt{m})$, then
\[\begin{aligned} \left(\frac{n,\ d}{q_i}\right) &= \chi_i(n) \qquad (q_i \text{ odd}) \\ \left(\frac{n,\ d}{2}\right) &= \chi_t(n). \qquad (d \text{ even}).\end{aligned}\]
If, on the other hand, $p$ does not divide $nd$, we find $\left(\frac{n,\ d}{p}\right) = +1$.

\setcounter{footnote}{0}\PaperStart{49}{§ 48. The group of norms of ideals and the group of genera. Determining the number of genera}
\SecTitle{§~48.}{The group of \Example{53}norms of ideals and the \Example{41}group of genera. Determining the number of genera.}

Just as we studied the norms of numbers, we can now study the norms of ideals of $k$. The residue classes mod. $d$ that can be represented by the norms, taken positive, of integral ideals coprime to $d$ in $k(\sqrt{d})$ clearly form a subgroup of $\mathfrak{R}(d)$. We call it the \textbf{group of norms of ideals mod. $\boldsymbol{d}$,} and denote it by $\mathfrak{I}(d)$. The group $\mathfrak{N}(d)$ is a subgroup of $\mathfrak{I}(d)$. For if a class mod. $d$ can be represented by the norm $N(\alpha)$ of a number, then $N(\alpha + dx)$ belongs to the same class for rational integer $x$, and for sufficiently large $x$ it is clearly positive, and so is the norm of the principal ideal $(\alpha + dx)$.

Since we already know the structure of $\mathfrak{N}(d)$ from Theorem \Go{\Here-th-t-141}{141}, we only have to study the factor group $\mathfrak{I}/\mathfrak{N}$. Since $\mathfrak{N}$ has order $\frac{\varphi(d)}{2^t}$, the order of $\mathfrak{I}(d)$ is a multiple of that number and on the other hand a divisor of the order $\varphi(d)$ of $\mathfrak{R}(d)$. So the order of $\mathfrak{I}/\mathfrak{N}$ is $2^u$, with an integer exponent satisfying $u \leq t$. One main result will be the equation $u = t - 1$, and the other will be to see how this group is connected to the group of ideal classes and to Theorem \Go{\Here-th-t-132}{132}\Sic{62}.

We form the factor group $\mathfrak{I}/\mathfrak{N}$ by treating as the same those norms of ideals that differ mod. $d$ only by a factor that is the norm of a number of $k$. This gives us a division of the ideals that it is convenient to define as follows:

We put two integral ideals $\mathfrak{a}$, $\mathfrak{b}$ in $k$ coprime to $d$ in the same \textbf{\Example{36}genus} if there is an integer $\alpha$ in $k$ such that
\[|N(\mathfrak{a})| \equiv N(\alpha)\,|N(\mathfrak{b})| \pmod{d}.\]

\Pg{194}In the familiar way, we combine the genera in $k$ into the Abelian \textbf{group of genera}: we define the product of the genera $G_1$, $G_2$ as the genus containing the ideal product $\mathfrak{a}_1 \cdot \mathfrak{a}_2$ when $\mathfrak{a}_1$, $\mathfrak{a}_2$ are ideals from $G_1$, $G_2$, respectively. The group of genera is clearly isomorphic to the group $\mathfrak{I}/\mathfrak{N}$. We call the unit element of this group the \textbf{\Example{44}principal genus;} it is the one that contains the ideal 1, and so the principal ideals in the narrow sense. Ideals that are equivalent in the narrow sense clearly belong to the same genus if they are coprime to $d$, so each genus consists of a certain number of narrow ideal classes. Since the classes belonging to the principal genus—let their number be $f$—clearly form a subgroup of the narrow class group, $f$ is a divisor of $h_0$, and every genus contains exactly $f$ classes. So if $g$ denotes the number of distinct genera, we have
\[h_0 = g \cdot f.\]

The square of every genus is the principal genus. For if $\mathfrak{a}$ is any ideal and we set $a = |N(\mathfrak{a})|$, then
\[|N(\mathfrak{a}^2)| = N(a).\]
Hence the order $g$ of the group of genera must be a power of 2, $g = 2^u$, as we already found above for the group $\mathfrak{I}/\mathfrak{N}$. But we can say something more precise at once about $u$ if we recall that, by Theorem \Go{\Here-th-t-132}{132}\Sic{63} and Theorem \Go{\Here-th-t-29}{29} on groups, the number of distinct classes that can be written as squares is exactly $\frac{h_0}{2^{t-1}}$. Thus
\FA{0-133}\[f \geq \frac{h_0}{2^{t-1}}, \quad g = \frac{h_0}{f} \leq 2^{t-1}, \quad u \leq t - 1. \tag{133}\]

To prove the equation $u = t - 1$, let us try to construct the group characters for the group of genera. We get some at once from the $t$ functions $\chi_i(n)$ of the \Go{\Here-48}{preceding section}. For every norm residue $n$ mod. $d$ the $\chi_i(n)$ have value 1. Now if for each integral ideal $\mathfrak{a}$ in $k(\sqrt{d})$ coprime to $d$ we define the $t$ functions
\FA{0-134}\[\gamma_i(\mathfrak{a}) = \chi_i(|N(\mathfrak{a})|) \qquad (i = 1, \cdots t), \tag{134}\]
then each $\gamma_i(\mathfrak{a})$ has the same value for ideals of the same genus. Moreover, $\gamma_i(\mathfrak{a}\mathfrak{b}) = \gamma_i(\mathfrak{a}) \cdot \gamma_i(\mathfrak{b})$, so it follows that:

\AtKey{\Here-th-t-142}\emph{Theorem 142. The $t$ functions \FR{0-134}{(134)} $\gamma_i(\mathfrak{a})$ are group characters as functions of the genus represented by $\mathfrak{a}$.}

\Pg{195}By \Go{\Here-11}{§ 10} the group of characters of an Abelian group is isomorphic to the group itself. Now the group of genera has $u$ independent elements and no more, since it has order $2^u$ and every element has order at most 2. Hence there are also exactly $u$ independent characters. So there must be at least $t - u$ relations among the $t$ characters $\gamma_i(\mathfrak{a})$. That is, since $t - u \geq 1$\Sic{64}:

\AtKey{\Here-th-t-143}\emph{Theorem 143. There is at least one relation valid for all ideals $\mathfrak{a}$ of the field coprime to $d$,}
\[\prod\limits_{i=1}^{t} \gamma_i^{c_i}(\mathfrak{a}) = 1,\]
\emph{where the rational integers $c_i$ are independent of $\mathfrak{a}$ and are not all divisible by 2.}

So for $t = 1$ the equation
\[\gamma_1(\mathfrak{a}) = \chi_1(|N(\mathfrak{a})|) = 1\]
must hold. This is in fact precisely one part of the quadratic reciprocity law, which has not been used so far in \Go{\Here-48}{§§ 47} and \Go{\Here-49}{48}. We see that proving this equation comes down essentially to the fact that $h_0$ is odd for fields with $t = 1$, just as in our proof in \Go{\Here-47}{§ 46}.

Conversely, we now want to deduce the equation
\FA{0-135}\[\prod\limits_{i=1}^{t} \gamma_i(\mathfrak{a}) = 1 \tag{135}\]
from the quadratic reciprocity law. For this, we show that for every positive integer $n$ coprime to $d$ the equation
\FA{0-136}\[\prod\limits_{i=1}^{t} \chi_i(n) = \left(\frac{d}{n}\right) \tag{136}\]
holds. For if $d$ is odd, then
\[\prod\limits_{i=1}^{t} \chi_i(n) = \prod\limits_{i=1}^{t} \left(\frac{n}{q_i}\right) = \left(\frac{n}{q_1 \ldots q_t}\right) = \left(\frac{n}{d}\right),\]
and by \FR{0-127}{(127)} this equals the reversed symbol. But if $q_t = 2^a (a > 0)$ and $d = 2^a d'$, then
\[\prod\limits_{i=1}^{t-1} \chi_i(n) = \left(\frac{n}{d'}\right), \quad \chi_t(n) = (-1)^{a \frac{n^2-1}{8} + \frac{d'-1}{2} \frac{n-1}{2}},\]
and \FR{0-136}{(136)} follows from \FR{0-126}{(126)} in this case too.

\Pg{196}From this the relation \FR{0-135}{(135)} among the characters follows at once for prime ideals of degree one. For with such an $\mathfrak{a} = \mathfrak{p}$, the decomposition theorems give $\left(\frac{d}{N(\mathfrak{p})}\right) = +1$. But if $\mathfrak{a}$ is a prime ideal of degree two, $N(\mathfrak{a})$ is a rational square, so $\gamma_i(\mathfrak{a}) = 1$ for every one of the characters. And if \FR{0-135}{(135)} holds for every prime ideal not dividing $d$, then it holds for every $\mathfrak{a}$ with $(\mathfrak{a}, d) = 1$ as well.

The most convenient way to prove that the number of genera $g$ is exactly $= 2^{t-1}$ is to use transcendental methods to show that the only relation among the $t$ characters $\gamma_i(\mathfrak{a})$ is \FR{0-135}{(135)}. There are then $t - 1$ independent characters $\gamma_i(\mathfrak{a})$ of the group of genera, whose order is thus at least $2^{t-1}$, and hence by \FR{0-133}{(133)} exactly $2^{t-1}$.

\AtKey{\Here-th-t-144}\emph{Theorem 144. Let $e_1, e_2, \ldots e_t$ be $t$ numbers $\pm 1$ with product 1,}
\[e_1 \cdot e_2 \cdots e_t = 1.\]
\emph{Then there are infinitely many prime ideals of degree one $\mathfrak{p}$ in $k(\sqrt{d})$ whose characters satisfy}
\[\gamma_i(\mathfrak{p}) = e_i \quad (i = 1, 2, \cdots t).\]

If we set $N(\mathfrak{p}) = p$, the assertion clearly says that there are infinitely many rational primes $p$ satisfying the conditions
\[\chi_i(p) = e_i \quad (i = 1, \cdots t) \quad \text{and} \quad \left(\frac{d}{p}\right) = +1.\]
By \FR{0-136}{(136)}, since $e_1 \cdot e_2 \cdots e_t = +1$, the last condition follows from the first $t$ conditions, so we need keep only those in view.

Since each $\chi_i(n)$ is a residue character mod. $q_i$, the individual equation
\[\chi_i(n) = e_i\]
requires that $n$ belong to certain residue classes mod. $q_i$, and there are always such rational integers $n$. For all $t$ equations to hold at once, $n$ must belong to certain residue classes for each of the $t$ moduli $q_i$. By Theorem \Go{\Here-th-t-15}{15} this means that $n$ belongs to certain residue classes mod. $q_1 \cdot q_2 \cdots q_t$, that is, mod. $d$ (which of course are coprime to $d$). Now in every residue class mod. $d$ coprime to $d$ there are also infinitely many positive rational primes by Theorem \Go{\Here-th-t-131}{131}, and this proves our assertion.

In \Go{\Here-44}{§ 43} we proved the existence of these primes using the theory of the cyclotomic field of the $|d|$-th roots of unity. It is important that the existence of infinitely many $p$ \Pg{197}with $\chi_i(p) = e_i$ can also be deduced from the theory of quadratic fields alone (still using transcendental methods), as we will show in \Go{\Here-50}{§ 49}.

From Theorem \Go{\Here-th-t-144}{144}, as we have already shown, it follows that $g = 2^{t-1}$, and hence that $f = \frac{h_0}{2^{t-1}}$. That is, the number of classes in the principal genus is equal to the number of ideal classes that can be represented as squares of classes. This proves:

\AtKey{\Here-th-t-145}\emph{Theorem 145. \textbf{Fundamental theorem on genera:} In the quadratic field of discriminant $d$ the number of genera is $2^{t-1}$. Any $t - 1$ of the functions}
\[\gamma_i(\mathfrak{a}) = \chi_i(|N(\mathfrak{a})|) \qquad (i = 1, \cdots t)\]
\emph{form a complete system of independent characters of the group of genera. For an ideal class to be a square, it is necessary and sufficient that it belong to the principal genus.}

Gauss first found this theorem and gave a purely arithmetical proof of it. Such a proof is also given in Hilbert's report.

From the last part of the theorem above we also conclude: for an ideal $\mathfrak{a}$ coprime to $d$ to be equivalent to the square of an ideal, it is necessary and sufficient that $|N(\mathfrak{a})|$ be a norm residue mod. $d$; that is, that the congruence
\[|N(\mathfrak{a})| \equiv x^2 \pmod{d}\]
be solvable in rational integers $x$. In that case the norm $|N(\mathfrak{a})|$ of the ideal is also the norm of an integral or fractional number of the field. For from $\mathfrak{a} \approx \mathfrak{b}^2$ it follows that there is a number $\alpha$ of the field with
\[\begin{gathered} \mathfrak{a} = \alpha \cdot \mathfrak{b}^2, \quad N(\alpha) > 0, \quad \text{so} \\ |N(\mathfrak{a})| = N(\alpha) \cdot |N(\mathfrak{b}^2)| = N(\alpha) \cdot N(\mathfrak{b})^2 = N(\alpha b), \quad \text{where} \quad b = |N(\mathfrak{b})|.\end{gathered}\]

\setcounter{footnote}{0}\PaperStart{50}{§ 49. The zeta function of k(√d) and the existence of primes with prescribed quadratic residue characters}
\SecTitle{§~49.}{The zeta function of $k(\sqrt{d})$ and the existence of primes with prescribed quadratic residue characters.}

To express the zeta function $\zeta_k(s)$ of $k(\sqrt{d})$ in terms of simpler functions, we look in the infinite product
\[\zeta_k(s) = \prod\limits_{\mathfrak{p}} \frac{1}{1 - N(\mathfrak{p})^{-s}}\]
at the factors that come from the prime ideals $\mathfrak{p}$ dividing \Pg{198}a given rational prime $p$. The decomposition laws show at once that this partial product is
\[\prod\limits_{\mathfrak{p} | p} (1 - N(\mathfrak{p})^{-s}) = (1 - p^{-s}) \left(1 - \left(\frac{d}{p}\right) p^{-s}\right).\]
So $\zeta_k(s)$ is the following product, also convergent for $s > 1$:
\[\zeta_k(s) = \prod\limits_{p} \frac{1}{1 - p^{-s}} \cdot \prod\limits_{p} \frac{1}{1 - \left(\frac{d}{p}\right) p^{-s}},\]
where $p$ runs over all positive primes. Hence
\FA{0-137}\[\begin{aligned} \zeta_k(s) &= \zeta(s) \cdot L(s) \\ L(s) &= \prod\limits_{p} \frac{1}{1 - \left(\frac{d}{p}\right) p^{-s}}.\end{aligned} \tag{137}\]
If we put this expression for $\zeta_k(s)$ into the class number formula \FR{0-95}{(95)}, we get
\FA{0-138}\[h \cdot \varkappa = \lim\limits_{s=1} L(s). \tag{138}\]
From this we conclude that as we approach $s = 1$, $L(s)$ tends to a finite nonzero limit. And we now want to use this fact, much as in \Go{\Here-44}{§ 43}, to draw conclusions about the distribution of the symbols $\left(\frac{d}{p}\right)$. From \FR{0-138}{(138)} it follows that
\FA{0-139}\[\lim\limits_{s=1} \log L(s) \quad \text{is finite}. \tag{139}\]
Just as for $L(s, \chi)$ in \Go{\Here-44}{§ 43}, we find
\[\begin{aligned} \log L(s) &= -\sum\limits_{p} \log \left(1 - \left(\frac{d}{p}\right) p^{-s}\right) = \sum\limits_{p} \sum\limits_{m=1}^{\infty} \frac{1}{m p^{ms}} \left(\frac{d}{p}\right)^m \\ &= \sum\limits_{p} \left(\frac{d}{p}\right) \frac{1}{p^s} + H(s),\end{aligned}\]
where $H(s)$ is a Dirichlet series that converges for $s > \frac{1}{2}$, so it has a limit for $s \to 1$. By \FR{0-139}{(139)} we therefore have
\FA{0-140}\[\lim\limits_{s=1} \sum\limits_{p} \left(\frac{d}{p}\right) \frac{1}{p^s} \text{ is finite}. \tag{140}\]
This assertion clearly remains true if we leave out any finite set of $p$ from the sum, and therefore also if we replace $d$ in it by an integer that differs from $d$ by a rational square factor. In other words,

\AtKey{\Here-th-t-146}\Pg{199}\emph{Theorem 146. If $a$ is any positive or negative rational integer that is not a square, the function}
\[L(s;\ a) = \sum\limits_{p>2} \left(\frac{a}{p}\right) \frac{1}{p^s}\]
\emph{has a finite limit for $s \to 1$.}

A formal argument like the one in \Go{\Here-44}{§ 43} then leads us from this to

\AtKey{\Here-th-t-147}\emph{Theorem 147. Let $a_1, a_2, \ldots a_r$ be any rational integers such that a product of powers}
\[a_1^{u_1} a_2^{u_2} \ldots a_r^{u_r}\]
\emph{is a rational square only if all the $u$ are even. Further, let $c_1, c_2, \ldots c_r$ be arbitrary values $\pm 1$. Then there are infinitely many primes $p$ that satisfy the conditions}
\FA{0-141}\[\left(\frac{a_i}{p}\right) = c_i \quad \text{for } i = 1, 2, \cdots r. \tag{141}\]

For the sake of symmetry in the proof, we put
\[L(s;\ 1) = \sum\limits_{p>2} \frac{1}{p^s}\]
(a function which, by \Go{\Here-44}{§ 43}, grows beyond all bounds for $s \to 1$) and form the sum of $2^r$ terms ($s > 1$)
\FA{0-142}\[\sum\limits_{u_1, \ldots, u_r} c_1^{u_1} c_2^{u_2} \cdots c_r^{u_r} L(s;\ a_1^{u_1} \cdot a_2^{u_2} \cdots a_r^{u_r}) = \varphi(s), \tag{142}\]
where each $u_i$ takes the values 0, 1. The definition of the $L$ functions gives
\FA{0-143}\[\varphi(s) = \sum\limits_{p>2} \left(1 + c_1 \left(\frac{a_1}{p}\right)\right) \left(1 + c_2 \left(\frac{a_2}{p}\right)\right) \cdots \left(1 + c_r \left(\frac{a_r}{p}\right)\right) \frac{1}{p^s}. \tag{143}\]
In this sum over $p$, clearly the only terms $p^{-s}$ with a nonzero factor (namely the factor $2^r$) are those for which $p$ satisfies conditions \FR{0-141}{(141)} of the assertion, apart from the finitely many $p$ dividing the $a$. Now
\[\lim\limits_{s=1} \varphi(s) = \infty,\]
since in the sum \FR{0-142}{(142)} $L(s, 1)$ grows beyond all bounds, while by our hypothesis and Theorem \Go{\Here-th-t-146}{146} all the other $L(s;\ a)$ remain finite. Hence \FR{0-143}{(143)} too must have infinitely many nonzero terms, which proves our theorem.

\Pg{200}In particular, for $r = 1$ we get:

\emph{In every quadratic field there are infinitely many prime ideals of degree one and infinitely many of degree two.}

Using the notation of the \Go{\Here-49}{preceding section}, take $a_i = \pm q_i$ and $r = t$ so that each $a_i$ is itself the discriminant of a field and the product $a_1 \cdot a_2 \ldots a_t$ is exactly $= d$. Then by formula \FR{0-136}{(136)} applied to each field $k(\sqrt{a_i})$ separately,
\[\chi_i(p) = \left(\frac{a_i}{p}\right), \qquad (i = 1, \cdots, t),\]
and this proves Theorem \Go{\Here-th-t-144}{144} of the \Go{\Here-49}{preceding section} without Dirichlet's theorem on primes, that is, without the theory of cyclotomic fields.

\setcounter{footnote}{0}\PaperStart{51}{§ 50. Determining the class number of k(√d) without using the zeta function}
\SecTitle{§~50.}{Determining the class number of $k(\sqrt{d})$ without using the zeta function.}

We now turn to finding the number $h$ of ideal classes (in the wide sense) by the methods of \Go{\Here-C6}{Chapter VI}. First we will find it as in \Go{\Here-42}{§ 41}, from the density of the ideals alone, without using $\zeta_k(s)$; then we will use the formally more elegant method of Theorem \Go{\Here-th-t-125}{125} with the help of $\zeta_k(s)$.

For the first method we have to find the function $F(n)$, the number of integral ideals of the field with norm $n$. By \FR{0-89}{(89)} we have for coprime $a, b : F(ab) = F(a) \cdot F(b)$.

\emph{Lemma}: For each power $p^k$ of the prime $p$ we have
\FA{0-144}\[F(p^k) = \sum\limits_{i=0}^{k} \left(\frac{d}{p^i}\right) = 1 + \sum\limits_{i=1}^{k} \left(\frac{d}{p}\right)^i. \tag{144}\]

Case a): $\left(\frac{d}{p}\right) = -1$. If $N(\mathfrak{a}) = p^k$, then $\mathfrak{a} = p^u$ for a positive rational integer $u$, so $2u = k$, that is,
\[F(p^k) = \left\{ \begin{aligned}{}&1, \text{ if } k \text{ is even} \\ &0, \text{ if } k \text{ is odd},\end{aligned}\right.\]
in agreement with assertion \FR{0-144}{(144)}.

Case b): $\left(\frac{d}{p}\right) = 0$. The prime $p$ is the square of a prime ideal $\mathfrak{p}$, and from $N(\mathfrak{a}) = p^k$ it follows that $\mathfrak{a} = \mathfrak{p}^u$, $u = k$, $F(p^k) = 1$.

\Pg{201}Case c): $\left(\frac{d}{p}\right) = +1$. Here $p$ is the product of two distinct prime ideals $\mathfrak{p}$, $\mathfrak{p}'$, and from $N(\mathfrak{a}) = p^k$ it follows that $\mathfrak{a} = \mathfrak{p}^u \cdot \mathfrak{p}'^{u'}$ with $u + u' = k$. Then the $k + 1$ pairs of numbers $u$, $k - u$ for $u = 0, 1, \cdots, k$ give exactly $k + 1$ distinct ideals $\mathfrak{a}$, and we have
\[F(p^k) = k + 1,\]
as the lemma asserts.

\AtKey{\Here-th-t-148}\emph{Theorem 148. For every natural number $n$ we have}
\[F(n) = \sum\limits_{m \mid n} \left(\frac{d}{m}\right),\]
\emph{where $m$ runs over all the distinct positive divisors of $n$.}

For if we decompose $n$ into its distinct prime factors
\[n = p_1^{k_1} \cdot p_2^{k_2} \cdots p_r^{k_r},\]
then we have
\[\begin{aligned} F(n) &= F(p_1^{k_1}) \cdot F(p_2^{k_2}) \cdots F(p_r^{k_r}) = \prod\limits_{i=1}^{r} \sum\limits_{c_i=0}^{k_i} \left(\frac{d}{p_i^{c_i}}\right) \\ F(n) &= \sum\limits_{\substack{c_1 = 0 \ldots k_1 \\ c_2 = 0 \ldots k_2 \\ \ldots}} \left(\frac{d}{p_1^{c_1} p_2^{c_2} \ldots p_r^{c_r}}\right) = \sum\limits_{m \mid n} \left(\frac{d}{m}\right).\end{aligned}\]

From now on we set
\[\left(\frac{d}{n}\right) = \chi(n), \qquad (n > 0)\]
as a reminder of the fact already proved in Theorem \Go{\Here-th-t-137}{137} that $\left(\frac{d}{n}\right)$, \emph{for positive} $n$, is a residue character mod. $d$.

We now put the expression we found for $F(n)$ into the limit formula \FR{0-88}{(88)} of \Go{\Here-42}{§ 41} and get
\[h \cdot \varkappa = \lim\limits_{x=\infty} \frac{\sum\limits_{n \leq x} F(n)}{x} = \lim\limits_{x=\infty} \frac{1}{x} \sum\limits_{n \leq x} \sum\limits_{m \mid n} \chi(m).\]
In the finite double sum we set (with $m'$ integral)
\[n = m \cdot m', \quad \sum\limits_{n \leq x} F(n) = \sum\limits_{\substack{m, m' > 0 \\ m \cdot m' \leq x}} \chi(m),\]
so that $m, m'$ run through all natural numbers whose product is $\leq x$. So $m'$ has to run through the integers with the property
\[1 \leq m' \leq \frac{x}{m};\]
\Pg{202}there are $\left[\frac{x}{m}\right]$ of these, where $[u]$ denotes the greatest natural number $\leq u$. This gives
\[\sum\limits_{1 \leq n \leq x} F(n) = \sum\limits_{1 \leq m \leq x} \chi(m) \left[\frac{x}{m}\right] = x \sum\limits_{1 \leq m \leq x} \frac{\chi(m)}{m} + \sum\limits_{1 \leq m \leq x} \chi(m)\Sic{65} \left(\left[\frac{x}{m}\right] - \frac{x}{m}\right).\]
After division by $x$, the first sum has the limit, for $x \to \infty$,
\[\sum\limits_{m=1}^{\infty} \frac{\chi(m)}{m},\]
since by Theorem \Go{\Here-th-t-128}{128} this series converges as the series $L(s, \chi)$ for $s = 1$. So
\[h \cdot \varkappa = \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n} + \lim\limits_{x=\infty} \frac{1}{x} \sum\limits_{1 \leq n \leq x} \chi(n) \left(\left[\frac{x}{n}\right] - \frac{x}{n}\right).\]

But this last limit is 0 by the following general theorem on limits\footnote{For this theorem cf. \emph{E. Landau}, Über einige neuere Grenzwertsätze. Rendiconti del Circolo Matematico di Palermo 34 (1912).}:

Let a sequence of coefficients $a_1, a_2, \ldots$ be such that
\[\lim\limits_{x=\infty} \frac{1}{x} \sum\limits_{n \leq x} a_n = 0 \quad \text{and} \quad \sum\limits_{n \leq x} |a_n| \leq x \text{ for all } x > 0;\]
then
\[\lim\limits_{x=\infty} \frac{1}{x} \sum\limits_{n \leq x} a_n \left(\left[\frac{x}{n}\right] - \frac{x}{n}\right) = 0.\]
The hypotheses hold for $a_n = \chi(n)$ by the proof of Theorem \Go{\Here-th-t-128}{128}. This gives
\FA{0-145}\[h \cdot \varkappa = \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n}. \tag{145}\]

In the next section we will prove this equation more briefly with the zeta function, and then study the sum further.

\setcounter{footnote}{0}\PaperStart{52}{§ 51. Finding the class number with the zeta function}
\SecTitle{§~51.}{Finding the class number with the zeta function.}

In \Go{\Here-50}{§ 49} we already expressed $\zeta_k(s)$ as $\zeta(s) \cdot L(s)$, where
\FA{0-137b}\[L(s) = \prod\limits_{p} \frac{1}{1 - \chi(p) p^{-s}}, \tag{137}\]
and concluded that
\FA{0-138b}\[h \cdot \varkappa = \lim\limits_{s=1} L(s). \tag{138}\]

\Pg{203}Now $\chi(n)$ is a residue character mod. $d$ for natural numbers $n$, so the function defined by \FR{0-137b}{(137)} is identical with one of the functions $L(s, \chi)$ of \Go{\Here-44}{§ 43}, and we have
\[L(s) = \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n^s},\]
from which Theorem \Go{\Here-th-t-128}{128} gives the further equation
\FA{0-145b}\[h \cdot \varkappa = L(1) = \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n}. \tag{145}\]
This is the equation we have just found in \Go{\Here-51}{§ 50} without using the zeta function. If we compare the two proofs of this formula, we see that expressing $\zeta_k(s)$ as $\zeta(s) \, L(s)$ on the basis of the decomposition laws amounts to the same thing as finding $F(n)$ by Theorem \Go{\Here-th-t-148}{148}.

Now for the quadratic field of discriminant $d$ we have
\[\begin{aligned} \varkappa &= \frac{2 \log \varepsilon}{|\sqrt{d}|}, \quad \text{if } d > 0,\ \varepsilon \text{ the fundamental unit with } \varepsilon > 1 \\ \varkappa &= \frac{2\pi}{w |\sqrt{d}|}, \quad \text{if } d < 0;\ (w = 2 \text{ for } d < -4).\end{aligned}\]

For positive $d$, \FR{0-145b}{(145)} therefore gives the remarkable

\AtKey{\Here-th-t-149}\emph{Theorem 149. The expression}
\[\varepsilon^{2h} = e^{\sqrt{d} \sum\limits_{n=1}^{\infty} \left(\frac{d}{n}\right) \frac{1}{n}}\]
\emph{represents, for $d > 0$, a unit of infinite order in $k(\sqrt{d})$. And}
\[\varepsilon^{2h} + \varepsilon'^{2h} = \varepsilon^{2h} + \varepsilon^{-2h} = e^{\sqrt{d} L(1)} + e^{-\sqrt{d} L(1)} = A\]
\emph{is a rational integer such that this unit is the larger of the two roots of the equation}
\[x^2 - Ax + 1 = 0.\]

So the rational integer $A$ can also be computed numerically by estimating the remainder of the convergent series $L(1)$. We thus have \emph{a transcendental method for finding a unit in real quadratic fields}.

But in every case the series $L(1)$ can be summed in a very transparent form, giving in particular a surprisingly simple expression for $h$ in an imaginary quadratic field.

\Pg{204}Since $\chi(n)$, for $n > 0$, is a periodic function of the integer argument $n$ with period $|d|$, it is natural to try to expand $\chi(n)$ in a kind of finite Fourier series. So we seek to determine the $|d|$ quantities $c_n (n = 0, 1, \cdots, |d| - 1)$ so that
\FA{0-146}\[\chi(a) = \sum\limits_{n=0}^{|d|-1} c_n \zeta^{an} \qquad \left(\zeta = e^{\frac{2\pi i}{|d|}}\right) \tag{146}\]
for
\[a = 0, 1, \cdots, |d| - 1.\]
These $|d|$ linear equations for the $c_n$ certainly have a unique solution, since the determinant of the coefficients $\zeta^{an}$ is certainly different from 0. To compute them, it is convenient to define $\chi(n)$ and $c_n$ for arbitrary rational integers $n$, including \emph{negative} ones, by setting
\[\chi(n) = \chi(m) \quad \text{and } c_n = c_m, \quad \text{if } n \equiv m \pmod{d},\]
which makes equation \FR{0-146}{(146)} valid for every rational integer $a$.

(For negative $n$, this does not always agree with the meaning $\chi(n) = \left(\frac{d}{n}\right)$, since by our earlier convention $\left(\frac{d}{n}\right) = \left(\frac{d}{-n}\right)$.)

By Theorem \Go{\Here-th-t-137}{137} we have
\FA{0-147}\[\chi(n) = \chi(-n) \cdot \operatorname{sgn} d, \tag{147}\]
and from this follows an analogous property of $c_n$. For if we put
\[\chi(-a) = \sum\limits_{n} c_n \zeta^{-an},\]
with $n$ running through any complete residue system mod. $d$, then $-n$ does the same, so we get
\[\begin{aligned} \chi(-a) &= \sum\limits_{n} c_{-n} \zeta^{an} \\ \chi(a) &= \sum\limits_{n} c_{-n} \operatorname{sgn} d \, \zeta^{an}.\end{aligned}\]
Since \FR{0-146}{(146)} uniquely determines the $c_n$, we therefore have
\FA{0-147a}\[c_{-n} = c_n \cdot \operatorname{sgn} d. \tag{147a}\]
We will find the $c_n$ later, but we can already put $L(1)$ in a substantially different form:
\[L(1) = \sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n}\Sic{66} = \sum\limits_{n=1}^{\infty} \frac{1}{n} \sum\limits_{q=0}^{|d|-1} c_q \zeta^{qn}.\]

\Pg{205}Now, as is well known, for $\zeta^q \neq 1$, $|\zeta| = 1$, we have
\[-\log(1-\zeta^q) = \sum\limits_{n=1}^{\infty} \frac{\zeta^{qn}}{n}.\]
In particular, this series converges for $q \not\equiv 0 \pmod{d}$, so we must have $c_0 = 0$, since $\sum\limits_{n=1}^{\infty} \frac{1}{n}$ diverges while the full series $L(1)$ converges. So we write
\[L(1) = \sum\limits_{q=1}^{|d|-1} c_q \sum\limits_{n=1}^{\infty} \frac{\zeta^{qn}}{n}.\]
If we pair the terms with $q$ and $|d| - q$ and use \FR{0-147a}{(147a)}, we get
\[L(1) = \frac{1}{2} \sum\limits_{q=1}^{|d|-1} c_q \sum\limits_{n=1}^{\infty} \frac{\zeta^{qn} + \operatorname{sgn} d \cdot \zeta^{-qn}}{n},\]
and thus two substantially different expressions for $d > 0$ and $d < 0$:

\textbf{1.} $d < 0$.
\[L(1) = i \sum\limits_{q=1}^{|d|-1} c_q \sum\limits_{n=1}^{\infty} \frac{\sin \frac{2\pi qn}{|d|}}{n}.\]
But as is well known,
\[\sum\limits_{n=1}^{\infty} \frac{\sin 2\pi nx}{n} = \pi \left(\frac{1}{2} - x\right) \quad \text{for } 0 < x < 1.\]
Hence
\[L(1) = \frac{\pi i}{2} \sum\limits_{q} c_q - \pi i \sum\limits_{q=1}^{|d|-1} c_q \frac{q}{|d|}.\]

By \FR{0-146}{(146)}, with $a = 0$, the first sum is 0, so
\FA{0-148}\[\begin{gathered} L(1) = -\frac{\pi i}{|d|} \sum\limits_{n=1}^{|d|-1} n c_n \\ h = \frac{-wi}{2|\sqrt{d}|} \sum\limits_{n=1}^{|d|-1} n c_n.\end{gathered} \tag{148}\]

\textbf{2.} $d > 0$.
\Pg{206}\[\begin{aligned} L(1) &= \frac{1}{2} \sum\limits_{q=1}^{d-1} c_q \sum\limits_{n=1}^{\infty} \frac{\zeta^{qn} + \zeta^{-qn}}{n} = -\sum\limits_{q=1}^{d-1} c_q \mathfrak{R} \log(1-\zeta^q) \\ &= -\sum\limits_{q=1}^{d-1} c_q \log|1-\zeta^q| = -\sum\limits_{q=1}^{d-1} c_q \log\left|e^{\frac{\pi iq}{d}} - e^{-\frac{\pi iq}{d}}\right|,\footnotemark{}\end{aligned}\postdisplaypenalty10000 \]\footnotetext{$\mathfrak{R} u$ denotes the real part of $u$.} where in the last expression the symbol log denotes the real value.
\FA{0-149}\[h = \frac{-|\sqrt{d}|}{2\log\varepsilon} \sum\limits_{n=1}^{d-1} c_n \log\sin\frac{\pi n}{d}. \tag{149}\]
In both final formulas for $h$ we still have to compute the $c_n$ from the linear equations \FR{0-146}{(146)}, and we will do that now.

\setcounter{footnote}{0}\PaperStart{53}{§ 52. Gauss sums and the final formula for the class number}
\SecTitle{§~52.}{\Example{33}Gauss sums and the final formula for the class number.}

From the defining equations we at once find the $c_n$ by multiplying by $\zeta^{-am}$ and summing over $a$ mod. $d$:
\[\begin{gathered} \sum\limits_{a=0}^{|d|-1} \chi(a)\zeta^{-am} = \sum\limits_{n=0}^{|d|-1} c_n \sum\limits_{a=0}^{|d|-1} \zeta^{a(n-m)} = c_m \cdot |d| \\ c_n = \frac{1}{|d|} \sum\limits_{a=0}^{|d|-1} \chi(a)\zeta^{-an} = \frac{\chi(-1)}{|d|} \sum\limits_{a} \chi(-a)\zeta^{-an} = \frac{1}{d} \sum\limits_{a=0}^{|d|-1} \chi(a)\zeta^{an}.\end{gathered}\]
These last sums are called \emph{Gauss sums}. Gauss was the first to study them and to find their value, the main difficulty being to determine a sign. In this section we will establish only their simplest properties and leave a closer study until the next chapter, where we will treat the analogue of Gauss sums in arbitrary algebraic number fields.

\emph{In this section, for an arbitrary discriminant $d$ of a quadratic field and a rational integer $n$, we set}
\FA{0-150}\[G(n, d) = \sum\limits_{a\;\mathrm{mod.}\;d} \chi(a) e^{\frac{2\pi ian}{|d|}}, \tag{150}\]
where
\[\chi(-a) = \chi(a) \cdot \operatorname{sgn} d\]
and for positive $a$
\[\chi(a) = \left(\frac{d}{a}\right).\]
\Pg{207}From the definition it follows that
\[G(n_1, d) = G(n_2, d), \text{ if } n_1 \equiv n_2 \pmod{d}.\]

We show next that $G(n, d)$ can be reduced to $G(n, q)$, where $q$ is a discriminant divisible by only one prime. To do this, using the notation of \Go{\Here-48}{§ 47}, we put, if $t > 1$,
\[d = (\pm q_1) \cdot (\pm q_2) \cdots (\pm q_t),\]
where the signs are chosen so that each $\pm q$ is itself a discriminant. We also define the residue character
\FA{0-151}\[\left. \begin{aligned} \chi_r(n) &= \left(\frac{\pm q_r}{n}\right) \\ \chi_r(-n) &= \chi_r(n) \operatorname{sgn}(\pm q_r), \end{aligned} \right\} \qquad (r = 1, \cdots t),\ n > 0, \tag{151}\]
so that the Gauss sum $G(n, \pm q_r)$ can be formed using $\chi_r(n)$. Finally we choose a particular residue system $a$ mod. $d$, namely
\[a = a_1 \frac{|d|}{q_1} + \cdots a_t \frac{|d|}{q_t},\]
where each $a_r$ runs through a complete residue system mod. $q_r$. Here we have
\[\begin{aligned} \chi(n) &= \chi_1(n) \cdot \chi_2(n) \cdots \chi_t(n) \\ \chi_r(a) &= \chi_r(a_r) \cdot \chi_r\left(\frac{|d|}{q_r}\right) \\ G(n, d) &= \sum\limits_{a_1, \cdots a_t} \chi_1(a_1)\Sic{67} \cdots \chi_t(a_t) e^{2\pi in\left(\frac{a_1}{q_1} + \cdots + \frac{a_t}{q_t}\right)} \cdot C\end{aligned}\]
with
\FA{0-152}\[C = \prod\limits_{r=1}^{t} \chi_r\left(\frac{|d|}{q_r}\right). \tag{152}\]
So
\FA{0-153}\[G(n, d) = C \prod\limits_{r=1}^{t} G(n, \pm q_r), \quad C = \pm 1. \tag{153}\]
From this equation we see that
\FA{0-154}\[G(n, d) = 0, \text{ if } (n, d) \neq 1. \tag{154}\]
For if $n$ and $d$ have an odd prime $q_r$ as a common factor, then for this $q_r$ we have
\[G(n, \pm q_r) = G(0, \pm q_r) = \sum\limits_{a\;\mathrm{mod.}\;q_r} \chi_r(a) = 0\]
by Theorem \Go{\Here-th-t-31}{31}, since $\chi_r$ is a character mod. $q_r$. But if $n$ and $d$ \Pg{208}have the factor 2 in common, then the last factor in the product \FR{0-153}{(153)} is $G(n, -4)$ or $G(n, \pm 8)$. This too is 0 for even $n$, as direct calculation shows.

As a third property of $G$ we find, for rational integers $c$, $n$, that
\FA{0-155}\[G(cn, d) = \chi(c) G(n, d), \text{ if } (c, d) = 1. \tag{155}\]
For
\[\chi(c) G(cn; d) = \sum\limits_{a\;\mathrm{mod.}\;d} \chi(ac) e^{\frac{2\pi inac}{|d|}} = G(n, d),\]
since when $a$ runs through a complete residue system mod. $d$, so does $ac$. The assertion then follows from $\chi^2(c) = 1$.

\AtKey{\Here-th-t-150}\emph{Theorem 150. For every rational integer $n$ we have}
\[\begin{aligned} G(n, d) &= \chi(n) G(1, d), \\ c_n &= \chi(n) \cdot \frac{G(1, d)}{d}.\end{aligned}\]

For if $n$ and $d$ are not coprime, both sides of the first equation are 0 by \FR{0-154}{(154)}. But if $(n, d) = 1$, choose $c$ in \FR{0-155}{(155)} so that $cn \equiv 1 \pmod{d}$, and hence $\chi(c) = \chi(n)$.

So to determine $c_n$ completely all that remains is to find $G(1, d)$, which is independent of $n$.

\AtKey{\Here-th-t-151}\emph{Theorem 151. We have $G^2(1, d) = d$.}

By \FR{0-153}{(153)} we need prove the assertion only for those $d$ that are divisible by a single prime. For $d = -4$ or $\pm 8$ it follows by direct calculation. But for $|d| =$ an odd prime $q$, we find
\[\begin{aligned} G^2(1, \pm q) &= \sum\limits_{a, b} \chi(a)\chi(b)\zeta^{a+b} = \sum\limits_{a=1}^{q-1} \chi(a) \sum\limits_{b=1}^{q-1} \chi(ab)\zeta^{a+ab} \\ &= \sum\limits_{b=1}^{q-1} \chi(b) \sum\limits_{a=1}^{q-1} \zeta^{(b+1)a}.\end{aligned}\]
Now
\[1 + \zeta^n + \zeta^{2n} + \cdots + \zeta^{(q-1)n} = \left\{ \begin{aligned}{}&0, \text{ if } (n, q) = 1 \\ &q, \text{ if } n \equiv 0 \pmod{q}.\end{aligned}\right.\]
So
\[\begin{aligned} G^2(1, \pm q) &= -\sum\limits_{b \not\equiv -1 \pmod{q}} \chi(b) + (q-1)\chi(-1) \\ &= q\chi(-1) - \sum\limits_{b\;\mathrm{mod.}\;d} \chi(b) = \pm q.\end{aligned}\]

\Pg{209}The problem now is to say which of the two values of $\sqrt{d}$ is the number $G(1, d)$, defined by transcendental means, namely by the exponential function. This is the famous \emph{problem of determining the sign of Gauss sums}, which we will settle in the next chapter.

\AtKey{\Here-th-t-152}\emph{Theorem 152. The class number $h$ of the quadratic field of discriminant $d$ has the value}
\[\begin{aligned}{}&1.\quad h = -\frac{\varrho}{|d|} \sum\limits_{n=1}^{|d|-1} n \left(\frac{d}{n}\right), &\quad &\varrho = \frac{-iG(1, d)}{|\sqrt{d}|} = \pm 1 \text{ for } d < -4. \\ &2.\quad h = \frac{\varrho}{2\log\varepsilon} \log \frac{\prod\limits_{a} \sin\frac{\pi a}{d}}{\prod\limits_{b} \sin\frac{\pi b}{d}}, &\quad &\varrho = \frac{G(1, d)}{|\sqrt{d}|} = \pm 1 \text{ for } d > 0.\end{aligned}\]
In the second expression $a$, $b$ run through those numbers $1, 2, \cdots d-1$ for which
\[\text{respectively } \left(\frac{d}{a}\right) = -1, \quad \left(\frac{d}{b}\right) = +1.\]
The final result will be that $\varrho = +1$ always (\Go{\Here-59}{§ 58}). The formula for the class number of imaginary fields then becomes remarkably simple and in its structure seems to belong entirely to elementary arithmetic. Nevertheless nobody has yet succeeded in proving this formula in a purely arithmetical way, without Dirichlet's transcendental tools. So far one cannot even show in any other way that the expression for $h$ is always positive. \emph{At present we can only accept this formula as a fact of calculation, one that we still do not understand at all.}

The same is true of the second formula. From it we see in particular that the quotient $\frac{\prod\limits_{a}}{\prod\limits_{b}}$ is a unit of the field $k(\sqrt{d})$. This fact can also be proved quite easily from the theory of the field of the $2d$-th roots of unity, to which the number clearly belongs. But that this unit is $> 1$ and that it is related to the class number as above has likewise not yet been proved by purely arithmetical means.

\setcounter{footnote}{0}\PaperStart{54}{§ 53. The connection between ideals in k(√d) and binary quadratic forms}
\SecTitle{\Pg{210}§~53.}{The connection between ideals in $k(\sqrt{d})$ and \Example{7}binary quadratic forms.}

To close this chapter, we will present the connection between the modern theory of the quadratic field and the classical theory of binary quadratic forms founded by Gauss.

By a binary \textbf{quadratic form} in the variables $x$, $y$ we mean an expression
\[F(x, y) = Ax^2 + Bxy + Cy^2,\]
in which $A$, $B$, $C$, the coefficients of the form, are quantities independent of $x$ and $y$ and are not all to be 0.

Such a form can clearly always be written as the product of two homogeneous linear functions of $x$, $y$:
\FA{0-156}\[F(x, y) = (\alpha x + \beta y)(\alpha' x + \beta' y). \tag{156}\]
The four quantities $\alpha$, $\beta$, $\alpha'$, $\beta'$ are of course not uniquely determined by $A$, $B$, $C$. If $A \neq 0$, for example, we have
\[F(x, y) = \left(\sqrt{A}x + \frac{B + \sqrt{B^2 - 4AC}}{2\sqrt{A}} y\right)\left(\sqrt{A}x + \frac{B - \sqrt{B^2 - 4AC}}{2\sqrt{A}} y\right).\]
Comparing coefficients at once confirms that
\FA{0-157}\[D = B^2 - 4AC = (\alpha\beta' - \alpha'\beta)^2 = \begin{vmatrix} \alpha & \beta \\ \alpha' & \beta' \end{vmatrix}^2. \tag{157}\]
This expression is called the \textbf{discriminant} (or determinant) of the form.

If we apply a homogeneous linear transformation
\FA{0-158}\[x = ax_1 + by_1, \quad y = cx_1 + dy_1\Sic{68} \tag{158}\]
to the variables $x$, $y$, then $F(x, y)$ clearly becomes a quadratic form in $x_1$, $y_1$\Sic{69}. Using the expression \FR{0-156}{(156)}, we have
\[\begin{aligned} F(ax_1 + by_1, cx_1 + dy_1) = ((\alpha a + \beta c)x_1 + (\alpha b + \beta d)y_1)((\alpha' a + \beta' c)x_1 \\ + (\alpha' b + \beta' d)y_1) = A_1x_1^2 + B_1x_1y_1 + C_1y_1^2 = F_1(x_1, y_1).\end{aligned}\]
The precise relation between $A$, $B$, $C$ and $A_1$, $B_1$, $C_1$ does not concern us; for the discriminant alone we note \Pg{211}that
\FA{0-159}\[\begin{gathered} D_1 = B_1^2 - 4A_1C_1 = \begin{vmatrix} \alpha a + \beta c, & \alpha b + \beta d \\ \alpha' a + \beta' c, & \alpha' b + \beta' d \end{vmatrix}^2 = \begin{vmatrix} \alpha & \beta \\ \alpha' & \beta' \end{vmatrix}^2 \cdot \begin{vmatrix} a & b \\ c & d \end{vmatrix}^2 \\ D_1 = D(ad - bc)^2.\end{gathered} \tag{159}\]
If the determinant of the transformation, $ad - bc$, is different from $0$, we can also go back from $F_1(x_1, y_1)$ to the original form $F(x, y)$ by a suitable transformation of $x_1$, $y_1$. For from \FR{0-158}{(158)} it follows that
\FA{0-160}\[x_1 = \frac{dx - by}{ad - bc}, \quad y_1 = \frac{-cx + ay}{ad - bc}. \tag{160}\]
This transformation is called \textbf{reciprocal} to the transformation \FR{0-158}{(158)}. Its determinant is $\frac{1}{ad - bc}$.

We now consider only transformations whose coefficients $a$, $b$, $c$, $d$ are rational integers with determinant $ad - bc = +1$, the so-called \textbf{\Example{107}unimodular integral transformations.} The reciprocal of such a transformation, as the formulas above show, has the same property.

\emph{Definition}: If a unimodular integral transformation takes a form $F(x, y)$ to the form $F_1(x_1, y_1)$, we call $F$ \textbf{equivalent} to $F_1$, in symbols
\[F \sim F_1.\]

From what we have just said, $F_1 \sim F$ also holds, since the reciprocal transformation takes $F_1$ to $F$. The equivalence relation is therefore symmetric in $F$ and $F_1$. We also always have $F \sim F$.

\emph{Lemma} $a$): If for three quadratic forms $F$, $F_1$, $F_2$ we have
\[F_1 \sim F \quad \text{and} \quad F_1 \sim F_2,\]
then we also have
\[F \sim F_2.\]

Indeed, if there are two unimodular transformations with integral coefficients $a$, $b$, $c$, $\partial$ and $a_1$, $b_1$, $c_1$, $\partial_1$, respectively, for which
\[\begin{aligned} F(ax + by, \quad cx + \partial y) &= F_1(x, y) \text{ and} \\ F_1(a_1x + b_1y, \quad c_1x + \partial_1y) &= F_2(x, y),\end{aligned}\]
then in the first equation put
\[x = a_1x_1 + b_1y_1, \quad y = c_1x_1 + \partial_1y_1\]
\Pg{212}and afterward drop the subscript 1 from the variables $x_1$, $y_1$, since it does not matter what we call them. Combining this with the second equation then gives
\[F((aa_1 + bc_1)x + (ab_1 + b\partial_1)y, (ca_1 + \partial c_1)x + (cb_1 + \partial\partial_1)y) = F_2(x, y).\]
The arguments of $F$ come from $x$, $y$ by a homogeneous integral linear transformation, and the determinant of its coefficients is
\[\begin{vmatrix} aa_1 + bc_1, & ab_1 + b\partial_1 \\ ca_1 + \partial c_1, & cb_1 + \partial\partial_1 \end{vmatrix} = (a\partial - bc)(a_1\partial_1 - b_1c_1) = 1.\]
That is, $F \sim F_2$. So the equivalence relation is transitive.

By a \emph{class of equivalent forms} we mean the set of all forms equivalent to a given form, say $F$, and we call $F$ a representative of the class. By \FR{0-159}{(159)} all forms in a class have the same discriminant.

From now on we restrict ourselves to \emph{real forms}, that is, forms with real coefficients. If $F$ is a real form, the same holds for all forms equivalent to $F$.

\AtKey{\Here-th-t-153}\emph{Theorem 153. If $D$ is the discriminant of $F$ and $D > 0$, then $F(x, y)$ can take both positive and negative values for suitable real $x$, $y$. If $D < 0$, then either the value satisfies $F \geq 0$ for all real $x$, $y$, or for all real $x$, $y$ we have $F(x, y) \leq 0$; and $F(x, y) = 0$ is possible only for $x = y = 0$.}

For the proof we consider the decomposition
\[A \cdot F(x, y) = \left(Ax + \frac{B}{2} y\right)^2 - \frac{D}{4} y^2.\]
Now if $D = B^2 - 4AC < 0$, we must have $A \neq 0$, and the equation gives
\[AF(x, y) \geq 0,\]
with equality only when $y = 0$ and $Ax + \frac{B}{2} y = 0$, that is, $x = y = 0$. So $F(x, y)$ always has the sign of $A$ when $x^2 + y^2 \neq 0$.

If, on the other hand, $D > 0$, suppose first that $A \neq 0$. Then
\[\begin{gathered} A \cdot F(1, 0) = A^2 > 0 \\ A \cdot F(B, -2A) = -DA^2 < 0,\end{gathered}\]
so $F$ can have either sign, and clearly can also be zero for real $x$, $y$ without both $x$, $y$ vanishing.

\Pg{213}If $D > 0$ and $A = 0$, the equation
\[F(x, y)\Sic{70} = y(Bx + Cy)\]
shows that the assertion holds.

The form $F$ is called \textbf{indefinite} if $D > 0$, and \textbf{definite} if $D < 0$. In the latter case it is called \textbf{positive definite} or \textbf{negative definite} according as $F(x, y) \geq 0$ or $F(x, y) \leq 0$\Sic{71}.

From now on we consider only integral forms, that is, forms with rational integers as coefficients. Their discriminant $D$ is clearly $\equiv 0$ or $1 \pmod{4}$.

Now let $d$ be the discriminant of the quadratic field $k(\sqrt{d})$. We want to develop a method \emph{for assigning to each ideal class of $k(\sqrt{d})$ (in the narrow sense) a class of equivalent forms of discriminant $d$.}

For this purpose let $\mathfrak{a}$ be any integral ideal in a given class of $k(\sqrt{d})$. We take
\FA{0-161}\[\begin{gathered} \alpha_1, \alpha_2 \text{ a basis of } \mathfrak{a}, \text{ for which} \\ \alpha_1 \alpha_2' - \alpha_2 \alpha_1' = N(\mathfrak{a}) \sqrt{d} \quad \text{is positive or positive imaginary}.\end{gathered} \tag{161}\]

To the ideal $\mathfrak{a}$ we assign the form
\[F(x, y) = \frac{(\alpha_1 x + \alpha_2 y)(\alpha_1' x + \alpha_2' y)}{|N(\mathfrak{a})|}.\]

The form clearly has rational integers as coefficients, since by Theorem \Go{\Here-th-t-87}{87} the coefficient divisor of the numerator is the product $\mathfrak{a} \cdot \mathfrak{a}' = N(\mathfrak{a})$. And by equation \FR{0-157}{(157)} its discriminant is
\[D = \frac{(\alpha_1 \alpha_2' - \alpha_2 \alpha_1')^2}{N(\mathfrak{a})^2} = d.\]

If a form $F(x, y)$ is derived in this way from the ideal $\mathfrak{a}$, we say that \textbf{$\mathbf{F}$ belongs to $\mathbf{\mathfrak{a}}$} and write $F(x, y) \to \mathfrak{a}$.

When $d < 0$ this clearly gives only positive definite forms, since the first coefficient is
\[A = \frac{\alpha_1 \alpha_1'}{|N(\mathfrak{a})|} = \frac{|N(\alpha_1)|}{|N(\mathfrak{a})|} > 0.\]

\emph{Lemma} \emph{b}): For each indefinite ($d > 0$) or positive definite ($d < 0$) integral form $F$ of discriminant $d$ there is an ideal $\mathfrak{a}$ such that $F \to \mathfrak{a}$.

To begin with, the form $F(x, y) = Ax^2 + Bxy + Cy^2$, where $B^2 - 4AC = d$, is a primitive polynomial. For if $p$ divides $A$, $B$, $C$, \Pg{214}then $\frac{d}{p^2}$ must also be a discriminant, and for discriminants of fields this holds only for $p = \pm 1$. We now consider the ideal
\[\mathfrak{m} = \left(A, \frac{B - \sqrt{d}}{2}\right),\]
where $\sqrt{d}$ denotes the positive or positive imaginary value. By Theorem \Go{\Here-th-t-87}{87}, $N(\mathfrak{m}) = \mathfrak{m} \cdot \mathfrak{m}'$ is the content of the form
\[\begin{gathered} \left(Ax + \frac{B - \sqrt{d}}{2} y\right)\left(Ax + \frac{B + \sqrt{d}}{2} y\right) = A \cdot F(x, y), \\ N(\mathfrak{m}) = |A|.\end{gathered}\]
Consequently the two numbers $A$ and $\frac{B - \sqrt{d}}{2}$ in $\mathfrak{m}$ are a basis of $\mathfrak{m}$, since the square of their determinant has the value $N^2(\mathfrak{m})d$. Likewise, this makes
\[\alpha_1 = \lambda A, \; \alpha_2 = \lambda \frac{B - \sqrt{d}}{2} \text{ a basis of } \lambda \mathfrak{m}\]
if $\lambda$ is a number in $k(\lambda \neq 0)$. By
\[\alpha_1 \alpha_2' - \alpha_2 \alpha_1' = \lambda \lambda' A \sqrt{d},\]
this basis also has property \FR{0-161}{(161)} if
\[\lambda \lambda' A > 0.\]
So we choose

1. if $d < 0$: $\lambda = 1$ (since by hypothesis $A > 0$ here);

2. if $d > 0$ and $A > 0$, again $\lambda = 1$;

3. if $d > 0$ and $A < 0$, however, $\lambda = \sqrt{d}$. In each case we then have
\[\lambda \lambda' A = |N(\lambda \mathfrak{m})|,\]
so $F \to \lambda \mathfrak{m}$.

\AtKey{\Here-th-t-154}\emph{Theorem 154. Equivalent forms belong to equivalent ideals (in the narrow sense), and conversely.}

From the basis $\alpha_1$, $\alpha_2$ of $\mathfrak{a}$ and the basis $\beta_1$, $\beta_2$ of $\mathfrak{b}$, let us form, respectively,
\FA{0-162}\[\begin{aligned} F(x, y) &= \frac{(\alpha_1 x + \alpha_2 y)(\alpha_1' x + \alpha_2' y)}{|N(\mathfrak{a})|} \\ G(x, y) &= \frac{(\beta_1 x + \beta_2 y)(\beta_1' x + \beta_2' y)}{|N(\mathfrak{b})|}.\end{aligned} \tag{162}\]
Both bases thus have property \FR{0-161}{(161)}.

\Pg{215}Now if $F \sim G$, there are rational integers $a$, $b$, $c$, $\partial$, with $a\partial - bc = 1$, such that
\FA{0-163}\[\begin{gathered} F(ax + by, cx + \partial y) = G(x, y), \\ \frac{((a\alpha_1 + c\alpha_2)x\Sic{72} + (b\alpha_1 + \partial\alpha_2)y) \cdot ((a\alpha_1' + c\alpha_2')x + (b\alpha_1' + \partial\alpha_2')y)}{|N(\mathfrak{a})|} \\ = \frac{(\beta_1 x + \beta_2 y)(\beta_1' x + \beta_2' y)}{|N(\mathfrak{b})|}.\end{gathered} \tag{163}\]
Since the quotients $-\frac{\beta_2}{\beta_1}$ and $-\frac{\beta_2'}{\beta_1'}$ are uniquely determined (up to their order) as the zeros of $G(x, 1)$, we have
\[\frac{a\alpha_1 + c\alpha_2}{b\alpha_1 + \partial\alpha_2} = \frac{\beta_1}{\beta_2} \text{ or } \frac{\beta_1'}{\beta_2'}.\]
So there is a $\lambda$ such that
\[\begin{aligned} a\alpha_1 + c\alpha_2 &= \lambda\beta_1 \\ b\alpha_1 + \partial\alpha_2 &= \lambda\beta_2 \end{aligned} \quad \text{or} \quad \begin{aligned}{}&= \lambda\beta_1' \\ &= \lambda\beta_2'.\end{aligned}\]
In both cases, by \FR{0-163}{(163)},
\[\lambda\lambda' = \frac{|N(\mathfrak{a})|}{|N(\mathfrak{b})|} > 0.\]
Consequently only the first of these cases is possible, since in the second we would have
\[(a\partial - bc)(\alpha_1\alpha_2' - \alpha_2\alpha_1') = -\lambda\lambda'(\beta_1\beta_2' - \beta_2\beta_1'),\]
contrary to hypothesis \FR{0-161}{(161)}.

Since $a\partial - bc = 1$, $\lambda\beta_1$, $\lambda\beta_2$ are also a basis of $\mathfrak{a}$, so
\[\begin{gathered} \mathfrak{a} = \lambda(\beta_1, \beta_2) = \lambda \cdot \mathfrak{b} \\ \mathfrak{a} \approx \mathfrak{b}.\end{gathered}\]

Conversely, suppose $\mathfrak{a} \approx \mathfrak{b}$ and let $\lambda$ be a number of positive norm such that $\mathfrak{a} = \lambda\mathfrak{b}$. Then $\lambda\beta_1$, $\lambda\beta_2$ must be a basis of $\mathfrak{a}$ and thus come from $\alpha_1$, $\alpha_2$ by an integral transformation of determinant $\pm 1$. So there are rational integers $a, b, c, \partial$ such that
\[a\alpha_1 + c\alpha_2 = \lambda\beta_1, \quad b\alpha_1 + \partial\alpha_2 = \lambda\beta_2.\]
From property \FR{0-161}{(161)} of the two pairs and from $N(\lambda) > 0$ we get $a\partial - bc = +1$ and
\[\lambda\lambda' = \frac{|N(\mathfrak{a})|}{|N(\mathfrak{b})|},\]
and from this equation \FR{0-163}{(163)}, that is, $F \sim G$.

\Pg{216}The fact stated in Theorem \Go{\Here-th-t-154}{154} thus puts the $h_0$ ideal classes of $k(\sqrt{d})$ in one-to-one correspondence with the \Example{20}classes of forms of discriminant $d$ (with the positive definite forms only when $d < 0$). \emph{The number of inequivalent integral forms of discriminant $d$ is therefore finite and is equal to $h_0$, or, when $d < 0$, to $2h_0$,} if we count both positive and negative definite classes of forms. For example, every positive form of discriminant $-4$ is therefore equivalent to $x^2 + y^2$, since $k(\sqrt{-4})$ has class number 1.

A large part of ideal theory can then be translated into the language of the theory of forms, and conversely. The converse is of particular interest for the classical theory of \Example{84}reduced forms, which makes it possible to use inequalities to set up a complete system of inequivalent forms and thus gives a much more convenient way to list all the ideal classes than the one in \Go{\Here-45}{§ 44}.\footnote{This reduction theory also occurs in the theory of elliptic modular functions, which in general are closely related to quadratic number fields. Cf., for example, \emph{Klein-Fricke}, Vorl. üb. d. Theorie d. ellipt. Modulfunktionen, Leipzig 1890/92, vol. I, pp. 243--269, vol. II, pp. 161--203, and \emph{H. Weber,} Elliptische Funktionen und algebraische Zahlen (= Lehrbuch d. Algebra. vol. III), 2nd ed., Braunschweig 1908.}

The theory of units (of norm $+1$) reappears in the theory of forms in the following guise: Find all the unimodular integral transformations that take a given form to itself. Indeed, for every unit $\varepsilon$ with $N(\varepsilon) = +1$, whenever $\alpha_1$, $\alpha_2$ are a basis of $\mathfrak{a}$, so are $\varepsilon\alpha_1$, $\varepsilon\alpha_2$. Hence we have a relation
\[\varepsilon\alpha_1 = a\alpha_1 + c\alpha_2, \quad \varepsilon\alpha_2 = b\alpha_1 + \partial\alpha_2,\]
where $a$, $b$, $c$, $\partial$ are rational integers with determinant $\pm 1$. If $F$ again has the meaning given in \FR{0-162}{(162)}, then clearly
\[F(ax + by, cx + \partial y) = F(x, y).\]

The theory of forms goes on to ask which numbers can be represented by $F(x, y)$ when $x$, $y$ run through all pairs of rational integers. This clearly comes down to asking which numbers occur as norms of integral ideals in a given ideal class.

\Pg{217}The difficult theory of the composition of classes of forms can be expressed very simply in the language of ideal theory: the composition of forms is defined directly by the composition of ideal classes.

The study of forms whose discriminant is $Q^2 d$, where $Q$ denotes a rational integer, is reduced to the number ring in $k(\sqrt{d})$ with conductor $Q$ (\Go{\Here-37}{§ 36}). Of the numbers that occur in an ideal, we then consider only those belonging to this ring. This gives the concepts of a ring ideal and a ring ideal class, which is then assigned to a class of forms of discriminant $Q^2 d$.

\KOpening{C8}{1}{\Pg{218}Chapter VIII.}{The quadratic reciprocity law in arbitrary number fields.}{Chapter VIII. The quadratic reciprocity law in arbitrary number fields}

\setcounter{footnote}{0}\PaperStart{55}{§ 54. Quadratic residue characters and Gauss sums in arbitrary number fields}
\SecTitle{§~54.}{Quadratic residue characters and Gauss sums in arbitrary number fields.}

We first met Gauss sums when finding the class number of quadratic fields. Expressions of this kind arise in many other problems, and Gauss was the first to recognize their great significance in arithmetic. He noticed the connection between these sums and the quadratic reciprocity law and showed how finding the value of the sums leads to a proof of the reciprocity law. We now know quite a number of methods for evaluating these sums. Among them, a transcendental method due to \emph{Cauchy} is of particular interest because it can be generalized.

In 1919 the author set up the concept of the Gauss sum for an arbitrary algebraic number field.\footnote{Generalizations in another direction are the so-called Lagrange resolvents in the theory of cyclotomy.} Cauchy's method for finding the value can then be carried over, giving a transcendental proof of the quadratic reciprocity law in every algebraic field. We will present that proof in what follows.

We start from an algebraic number field $k$ of degree $n$. First we will carry over to $k$ the concepts and theorems of \Go{\Here-17}{§ 16} on quadratic residue characters. We can be \Pg{219}very brief, since we have already become sufficiently familiar with the general group-theoretic concepts behind them.

An integer or an integral ideal in $k$ is called \textbf{odd} if it is coprime to 2.

\emph{Definition:} Let $\mathfrak{p}$ be an odd prime ideal in $k$, and let $\alpha$ be any integer in $k$ not divisible by $\mathfrak{p}$. We call $\alpha$ a \textbf{quadratic residue mod. $\mathfrak{p}$} and put
\[\left(\frac{\alpha}{\mathfrak{p}}\right) = +1\]
if there is an integer $\xi$ in $k$ such that $\alpha \equiv \xi^2 \pmod{\mathfrak{p}}$. Otherwise we call $\alpha$ a \textbf{quadratic non-residue mod. $\mathfrak{p}$} and put
\[\left(\frac{\alpha}{\mathfrak{p}}\right) = -1.\]
Finally we put
\[\left(\frac{\alpha}{\mathfrak{p}}\right) = 0, \text{ if } \alpha \equiv 0 \pmod{\mathfrak{p}}.\]

By Theorem \Go{\Here-th-t-84}{84}, just as in \Go{\Here-17}{§ 16}, for every integer $\alpha$ the symbol $\left(\frac{\alpha}{\mathfrak{p}}\right)$ denotes that one of the three numbers $0, 1, -1$ for which
\FA{0-164}\[\alpha^{\frac{N(\mathfrak{p})-1}{2}} \equiv \left(\frac{\alpha}{\mathfrak{p}}\right) \pmod{\mathfrak{p}}. \tag{164}\]
When we deal with residue symbols in different number fields, we distinguish them by attaching the designation of the field as a subscript.

For integers $\alpha, \beta$ we again have
\[\begin{aligned}{}&\left(\frac{\alpha}{\mathfrak{p}}\right) = \left(\frac{\beta}{\mathfrak{p}}\right), \text{ if } \alpha \equiv \beta \pmod{\mathfrak{p}} \\ &\left(\frac{\alpha \cdot \beta}{\mathfrak{p}}\right) = \left(\frac{\alpha}{\mathfrak{p}}\right) \left(\frac{\beta}{\mathfrak{p}}\right).\end{aligned}\]
Now let $\mathfrak{n}$ be \emph{an integral odd ideal}, decomposed into its prime ideal factors:
\[\mathfrak{n} = \mathfrak{p}_1 \cdot \mathfrak{p}_2 \ldots \mathfrak{p}_r.\]
We then define, for any integer $\alpha$ (in $k$),
\FA{0-165}\[\left(\frac{\alpha}{\mathfrak{n}}\right) = \left(\frac{\alpha}{\mathfrak{p}_1}\right) \cdot \left(\frac{\alpha}{\mathfrak{p}_2}\right) \cdots \left(\frac{\alpha}{\mathfrak{p}_r}\right). \tag{165}\]
So this symbol is zero if $\alpha$ is not coprime to $\mathfrak{n}$, and $\pm 1$ otherwise. Again the rules of calculation for integers $\alpha, \beta$ \Pg{220}are
\[\begin{aligned}{}&\left(\frac{\alpha}{\mathfrak{n}}\right) = \left(\frac{\beta}{\mathfrak{n}}\right), \text{ if } \alpha \equiv \beta \pmod{\mathfrak{n}} \\ &\left(\frac{\alpha \beta}{\mathfrak{n}}\right) = \left(\frac{\alpha}{\mathfrak{n}}\right) \cdot \left(\frac{\beta}{\mathfrak{n}}\right).\end{aligned}\]
When $k$ is the rational number field, the two definitions \FR{0-164}{(164)} and \FR{0-165}{(165)} coincide with the earlier ones in \Go{\Here-17}{§ 16}.

We now assign a sum to each nonzero number $\omega$ of $k$, integral or fractional, as follows:

Let $\mathfrak{d}$ denote the different of $k$, and let $\mathfrak{d}\omega$ be expressed as the quotient of two coprime integral ideals $\mathfrak{b}$ and $\mathfrak{a}$:
\[\omega = \frac{\mathfrak{b}}{\mathfrak{a}\mathfrak{d}}; \; (\mathfrak{a}, \mathfrak{b}) = 1.\]
By Theorem \Go{\Here-th-t-101}{101}, the trace $S(\nu\omega)$ is a rational integer for every integer $\nu$ divisible by $\mathfrak{a}$. Therefore, for an integer $\nu$, the number
\[e^{2\pi i S(\nu\omega)}\]
depends only on the residue class to which $\nu$ belongs mod. $\mathfrak{a}$. If we now form the sum
\FA{0-166}\[C(\omega) = \sum\limits_{\mu \text{ mod. } \mathfrak{a}} e^{2\pi i S(\mu^2 \omega)}, \tag{166}\]
where $\mu$ runs through any complete residue system mod. $\mathfrak{a}$, we get a number that depends only on $\omega$ and not on the particular choice of residue system. We call such a sum a \textbf{Gauss sum in $k$} belonging to the denominator $\mathfrak{a}$. We agree that an addition to the $\sum$ sign such as “$\mu$ mod. $\mathfrak{a}$” will mean that the summation letter $\mu$ is to run through a complete residue system mod. $\mathfrak{a}$, subject to any further conditions that may be specified.

In the rational number field these $C(\omega)$ differ in form from the Gauss sums defined in \Go{\Here-53}{§ 52}; but as we will see in a moment, those sums can be reduced to the $C(\omega)$. — If the denominator is $\mathfrak{a} = 1$, then clearly $C(\omega) = 1$.

When it makes the formulas clearer, we write
\[e^x = \exp x.\]

\emph{Lemma} a): Let $\mathfrak{d}\omega$ have denominator $\mathfrak{a}$. Then, if $\mathfrak{a} \neq 1$,
\[\sum\limits_{\mu \text{ mod. } \mathfrak{a}} e^{2\pi i S(\mu\omega)} = 0.\]

For as $\mu$ runs through a complete residue system mod. $\mathfrak{a}$, so does $\mu + \alpha$ if $\alpha$ is an integer. So if we denote the value of the sum above by $A$, we \Pg{221}have
\FA{0-167}\[A = A \cdot e^{2\pi i S(\alpha\omega)}. \tag{167}\]
The exponential factor cannot be 1 for every integer $\alpha$, since then $S(\alpha\omega)$ would always be a rational integer, and by Theorem \Go{\Here-th-t-101}{101} $\mathfrak{d}\omega$ would have to be integral, contrary to the hypothesis. Hence \FR{0-167}{(167)} gives $A = 0$.

If $\varkappa_1$, $\varkappa_2$, $\alpha$ are integers coprime to the denominator $\mathfrak{a}$ of $\mathfrak{d}\omega$, then
\FA{0-168}\[C(\varkappa_1\omega) = C(\varkappa_2\omega), \text{ if } \varkappa_1 \equiv \varkappa_2\alpha^2 \pmod{\mathfrak{a}}. \tag{168}\]
For $\mu\alpha$ runs through a complete residue system mod. $\mathfrak{a}$ along with $\mu$, so $C(\varkappa_2\omega) = C(\varkappa_2\alpha^2\omega)$. But for an integer $\mu$,
\[S(\mu^2\varkappa_1\omega) - S(\mu^2\varkappa_2\alpha^2\omega) = S(\mu^2(\varkappa_1 - \varkappa_2\alpha^2)\omega)\]
is a rational integer by hypothesis, so
\[C(\varkappa_2\alpha^2\omega) = C(\varkappa_1\omega).\]

We show next that the Gauss sums belonging to the denominator $\mathfrak{a}$ can be reduced to those belonging to the denominators $\mathfrak{a}_1$ and $\mathfrak{a}_2$ if $\mathfrak{a} = \mathfrak{a}_1 \cdot \mathfrak{a}_2$ and the integral ideals $\mathfrak{a}_1$ and $\mathfrak{a}_2$ are coprime.

To do this, let $\mathfrak{c}_1$, $\mathfrak{c}_2$ be integral auxiliary ideals such that
\[\mathfrak{a}_1\mathfrak{c}_1 = \alpha_1, \; \mathfrak{a}_2\mathfrak{c}_2 = \alpha_2\]
are integers and $(\mathfrak{a}, \mathfrak{c}_1\mathfrak{c}_2) = 1$. In \FR{0-166}{(166)} we put
\[\omega = \frac{\beta}{\alpha_1\alpha_2}, \text{ where } \beta = \frac{\mathfrak{b}\mathfrak{c}_1\mathfrak{c}_2}{\mathfrak{d}}.\]
We get a complete residue system mod. $\mathfrak{a}$ in the form
\[\mu = \varrho_1\alpha_2 + \varrho_2\alpha_1,\]
where $\varrho_1$, $\varrho_2$ run through complete residue systems mod. $\mathfrak{a}_1$ and mod. $\mathfrak{a}_2$, respectively. Then
\[e^{2\pi i S(\mu^2\omega)} = e^{2\pi i S\left(\frac{\varrho_1^2\alpha_2\beta}{\alpha_1}\right) + 2\pi i S\left(\frac{\varrho_2^2\alpha_1\beta}{\alpha_2}\right)}.\]
Hence
\FA{0-169}\[C(\omega) = C\left(\frac{\beta}{\alpha_1\alpha_2}\right) = C\left(\frac{\alpha_2\beta}{\alpha_1}\right) \cdot C\left(\frac{\alpha_1\beta}{\alpha_2}\right). \tag{169}\]
By \FR{0-169}{(169)}, computing $C(\omega)$ thus reduces to computing a Gauss sum whose denominator is a power of a prime ideal.

For odd denominators the reduction can be carried still further, all the way to prime ideal denominators.

Suppose, then, that the denominator $\mathfrak{a} = \mathfrak{p}^a$ is a power of an odd prime ideal $\mathfrak{p}$ and that $a \geq 2$. Let $\mathfrak{c}$ again denote an integral auxiliary ideal not divisible by $\mathfrak{p}$, such that $\mathfrak{p}\mathfrak{c} = \alpha$\Sic{73} is a number, \Pg{222}so that
\[\omega = \frac{\beta}{\alpha^a}, \text{ where } \beta = \frac{\mathfrak{b}\mathfrak{c}^a}{\mathfrak{d}}.\]
Then we have the recursion formula
\FA{0-170}\[C\left(\frac{\beta}{\alpha^a}\right) = N(\mathfrak{p})\, C\left(\frac{\beta}{\alpha^{a-2}}\right). \tag{170}\]
The sum on the right clearly belongs to the denominator $\mathfrak{p}^{a-2}$.

To prove this, we take a complete residue system mod. $\mathfrak{p}^a$ in the form
\[\mu + \varrho\alpha^{a-1},\]
where
\[\mu \text{ mod. } \mathfrak{p}^{a-1}, \; \varrho \text{ mod. } \mathfrak{p}\]
each run through a complete residue system. Then
\[\begin{aligned} C\left(\frac{\beta}{\alpha^a}\right) &= \sum\limits_{\mu \text{ mod. } \mathfrak{p}^{a-1}} \sum\limits_{\varrho \text{ mod } \mathfrak{p}} \exp\left\{2\pi i S\left(\frac{(\mu + \varrho\alpha^{a-1})^2\beta}{\alpha^a}\right)\right\} \\ &= \sum\limits_{\mu \text{ mod. } \mathfrak{p}^{a-1}} \exp\left\{2\pi i S\left(\frac{\mu^2\beta}{\alpha^a}\right)\right\} \sum\limits_{\varrho \text{ mod. } \mathfrak{p}} \exp\left\{2\pi i S\left(\frac{2\mu\varrho}{\alpha}\beta\right)\right\}.\end{aligned}\]
By Lemma a), the sum over $\varrho$ is zero if $2\mu$, that is, since $\mathfrak{p}$ is odd, if $\mu$ is not divisible by $\mathfrak{p}$. Otherwise it is $N(\mathfrak{p})$, since each term is 1. Therefore
\[C\left(\frac{\beta}{\alpha^a}\right) = N(\mathfrak{p}) \sum\limits_{\substack{\mu \text{ mod. } \mathfrak{p}^{a-1} \\ \mu \equiv 0 \text{ (mod } \mathfrak{p})}} \exp\left\{2\pi i S\left(\frac{\mu^2\beta}{\alpha^a}\right)\right\}.\]
So $\mu$ is to run through all the numbers $\nu\alpha$ with $\nu$ running through a complete residue system mod. $\mathfrak{p}^{a-2}$. This gives the asserted equation \FR{0-170}{(170)}.

Repeatedly applying this formula when $a$ is even brings us to the sum $C(\beta)$, which belongs to the denominator 1 and is therefore 1. Hence we get

\emph{Lemma} b): If the denominator of $\frac{\mathfrak{d}\beta}{\alpha^a}$ is $\mathfrak{p}^a$, where $\mathfrak{p}$ is an odd prime ideal that divides $\alpha$ to exactly the first power, then
\[\begin{aligned} C\left(\frac{\beta}{\alpha^a}\right) &= N(\mathfrak{p})^{\frac{a}{2}}, \text{ if } a \text{ is even;} \\ C\left(\frac{\beta}{\alpha^a}\right) &= N(\mathfrak{p})^{\frac{a-1}{2}} C\left(\frac{\beta}{\alpha}\right), \text{ if } a \text{ is odd}.\end{aligned}\]

A similar reduction is possible for prime ideals $\mathfrak{p}$ that divide 2. But we will have no use for it in the later applications.

\AtKey{\Here-th-t-155}\Pg{223}\emph{Theorem 155: Let the denominator $\mathfrak{a}$ of $\mathfrak{d}\omega$ be an odd ideal. Then for every integer $\varkappa$ coprime to $\mathfrak{a}$ we have}
\[C(\varkappa\omega) = \left(\frac{\varkappa}{\mathfrak{a}}\right) C(\omega).\]

The theorem holds first of all if $\mathfrak{a}$ is a prime ideal $\mathfrak{p}$. For then Lemma a) gives
\[\sum\limits_{\mu \text{ mod. } \mathfrak{p}} \left(\frac{\mu}{\mathfrak{p}}\right) e^{2\pi i S(\mu\omega)} = \sum\limits_{\mu \text{ mod. } \mathfrak{p}} \left(\left(\frac{\mu}{\mathfrak{p}}\right) + 1\right) e^{2\pi i S(\mu\omega)}.\]
In this second sum, apart from the term corresponding to the residue class $\mu = 0$, the only nonzero terms are those for which $\mu$ is a quadratic residue mod. $\mathfrak{p}$. So its value is
\[1 + 2 \sum\limits_{\mu^2} e^{2\pi i S(\mu^2\omega)},\]
where $\mu^2$ now runs only through the distinct quadratic residues, excluding 0. This is just the sum $C(\omega)$, since every square except 0 occurs in it exactly twice. Thus
\FA{0-171}\[C(\omega) = \sum\limits_{\mu \text{ mod. } \mathfrak{p}} \left(\frac{\mu}{\mathfrak{p}}\right) e^{2\pi i S(\mu\omega)}. \tag{171}\]
Replacing $\mu$ here by $\mu\varkappa$, which leaves the value of the sum unchanged, gives the asserted equation.

By Lemma b), the assertion then also holds if the denominator $\mathfrak{a}$ is a prime ideal power $\mathfrak{p}^a$. For when $a$ is even, $\left(\frac{\varkappa}{\mathfrak{p}^a}\right) = \left(\frac{\varkappa}{\mathfrak{p}}\right)^a = 1$, and the Gauss sum does indeed have the same value for $\omega$ and $\varkappa\omega$. But when $a$ is odd, the result just proved gives the additional factor $\left(\frac{\varkappa}{\mathfrak{p}}\right) = \left(\frac{\varkappa}{\mathfrak{p}^a}\right)$.

Finally, \FR{0-169}{(169)} at once shows that our theorem holds for arbitrary odd denominators.

From \FR{0-171}{(171)} we see that the sums $G(1, d)$ defined in \Go{\Here-53}{§ 52} for the rational number field are indeed closely related to the Gauss sums $C(\omega)$, and that finding $C(\omega)$ also gives us $G(1, d)$.

Finally, we also conclude from \FR{0-169}{(169)} and Lemma b):

\AtKey{\Here-th-t-156}\emph{Theorem 156. If the Gauss sum $C(\omega)$ belongs to the denominator $\mathfrak{a}$ and $\mathfrak{a}$ is the square of an odd ideal, then}
\[C(\omega) = \left|\sqrt{N(\mathfrak{a})}\right|.\]

\setcounter{footnote}{0}\PaperStart{56}{§ 55. Theta functions and their Fourier expansion}
\SecTitle{\Pg{224}§~55.}{Theta functions and their Fourier expansion.}

The analytic tool that will lead us to the values of the Gauss sums is the theta function of $n$ variables. The two concepts are related as follows:

Take the simplest case, the ground field $k = k(1)$. We then study the function of $\tau$ defined by the series
\[\vartheta(\tau) = \sum\limits_{m = -\infty}^{+\infty} e^{-\pi\tau m^2}.\]
This series (a so-called simple theta series) converges as long as the real part of $\tau$ is positive. The imaginary axis turns out to be a singular line of the analytic function $\vartheta(\tau)$. Now we examine how $\vartheta(\tau)$ behaves as we approach a singular point $\tau = 2i \cdot r$, where $r$ is a rational number. It turns out that $\vartheta(\tau)$ becomes infinite and that
\[\lim\limits_{\tau = 0} \sqrt{\tau}\, \vartheta(\tau + 2ir)\]
exists. Apart from inessential numerical factors, this limit is the Gauss sum $C(-r)$ defined in the \Go{\Here-55}{preceding section}. But the behavior of $\vartheta(\tau)$ can be found in a second way. There is a “\Example{106}transformation formula” for $\vartheta(\tau)$:
\[\vartheta\left(\frac{1}{\tau}\right) = \sqrt{\tau}\, \vartheta(\tau).\]
This connects the behavior of $\vartheta(\tau)$ at the point $\tau = 2ir$ with the behavior of $\vartheta(\tau')$ at the point
\[\tau' = \frac{1}{2ir} = -\frac{2i}{4r}.\]
As we said above, the latter is related to the Gauss sum $C\left(\frac{1}{4r}\right)$. Comparing the two results gives a relation between $C(r)$ and $C\left(-\frac{1}{4r}\right)$, from which we can find $C(r)$ and from which, with the help of the formulas in the \Go{\Here-55}{preceding section}, the reciprocity law follows.

If the field $k$ has degree $n$ and is real along with all its conjugate fields $k^{(p)}$, the $n$-fold series
\[\sum\limits_{\mu} e^{-\pi(t_1\mu^{(1)2} + t_2\mu^{(2)2} + \cdots + t_n\mu^{(n)2})}\]
\Pg{225}takes the place of the simple theta series. Here $t_1, \ldots t_n$ are variables with positive real parts, and the sum is taken over all integers $\mu$ of $k$. In this series we put $t_p = w + 2i\omega^{(p)}$, where $\omega$ is a number in $k$, and let the positive quantity $w$ tend to zero.

Finally, if $k$ is a general algebraic number field whose conjugates $k^{(1)}, \ldots k^{(r_1)}$ are real and the rest nonreal, we again have an $n$-fold series to study. But one and the same function of $t_1, \ldots t_n$ is then not enough to find all the sums $C(\omega)$; instead we need the functions depending on $\omega$
\[\sum\limits_{\mu} \exp \left\{ -\pi \sum\limits_{p=1}^{n} t_p |\mu^{(p)}|^2 + 2\pi i \sum\limits_{p=1}^{n} \omega^{(p)} \mu^{(p)2} \right\}\]
near the point $t_1 = t_2 \cdots = t_n = 0$. Here again $\mu$ runs through all the integers of $k$.

Even this sketch of the proof shows what it has in common with the transcendental methods of \Go{\Here-C6}{Chap. VI}. It is the fact that \textbf{a closer knowledge of how an analytic function behaves near its singular points is a source of arithmetical theorems}.

The occurrence of the absolute values of the $\mu^{(p)}$ in each term makes the necessary formulas more complicated to derive in the most general case. So to make the main idea of the proof easier to grasp, in the next section we will first discuss the formally simpler case in which all the conjugate fields of $k$ are real.

Here we first develop the chain of ideas that in all cases leads to the definition and construction of the theta series and their transformation formula.

By a \textbf{quadratic form in the $n$ variables} $x_1, \ldots x_n$ we mean an expression
\[Q(x_1, \ldots x_n) = \sum\limits_{i. k=1}^{n} a_{ik} x_i x_k = a_{11} x_1^2 + 2 a_{12} x_1 x_2 + \cdots,\]
in which the coefficients $a_{ik}$ are real or complex quantities independent of $x_1, \ldots x_n$ and have the symmetry property $a_{ik} = a_{ki}$.

A quadratic form with real coefficients is called \textbf{positive definite} if for all real $x_1, \ldots x_n$ we have
\[Q(x_1, \ldots x_n) \geq 0\]
\Pg{226}and equality holds only for $x_1 = x_2 \cdots = x_n = 0$. A positive definite form in $x_1, \ldots x_n$ is, for example, $x_1^2 + x_2^2 + \cdots + x_n^2$.

\emph{Lemma} a): For every positive definite form $Q(x_1, \ldots x_n)$ there is a positive quantity $c$ such that for all real $x_1, \ldots x_n$
\FA{0-172}\[Q(x_1, \ldots x_n) \geq c(x_1^2 + x_2^2 + \cdots + x_n^2). \tag{172}\]

For by hypothesis $Q(y_1, \ldots y_n) > 0$ at every point of the $n$-dimensional sphere $y_1^2 + y_2^2 + \cdots + y_n^2 = 1$. Consequently the continuous function $Q$ has a positive minimum $c$ on the surface of this sphere, that is,
\[Q(y_1, \ldots y_n) \geq c, \text{ if } y_1^2 + \cdots + y_n^2 = 1.\]
So if for arbitrary real $x$ not all $0$ we put
\[y_i = \frac{x_i}{\sqrt{x_1^2 + \cdots + x_n^2}} \qquad (i = 1, 2, \ldots n),\]
the assertion \FR{0-172}{(172)} follows.

\AtKey{\Here-th-t-157}\emph{Theorem 157. Let $Q(x_1, \ldots x_n) = \sum\limits_{i, k=1}^{n} a_{ik} x_i x_k$ be a quadratic form with real or complex coefficients such that the real part of $Q$ is positive definite. Let $u_1, \ldots u_n$ be real variables. Then}
\FA{0-173}\[\sum\limits_{m_1, \cdots, m_n = -\infty}^{+\infty} e^{-\pi Q(m_1 + u_1, \cdots, m_n + u_n)} \tag{173}\]
\emph{is an absolutely convergent series and so represents a function $T(u_1, \ldots u_n)$. This function is continuous together with all its derivatives with respect to the $u$, and moreover has period $1$ in each of the variables $u$.}

The series \FR{0-173}{(173)} is called an \textbf{$n$-fold theta series.}

For the proof, let $Q_0$ denote the real part of $Q$. By Lemma a) there is a positive $c$ such that
\[Q_0(m_1 + u_1, \cdots, m_n + u_n) \geq c\left((m_1 + u_1)^2 + \cdots + (m_n + u_n)^2\right).\]
Further,
\[\left| e^{-\pi Q} \right| = e^{-\pi Q_0} \leq e^{-\pi c \sum\limits_{i=1}^{n} (m_i + u_i)^2}.\]
If we now restrict the real $u_i$ to a region $|u_i| \leq \frac{C}{2}$, then, with $K$ a suitable constant, we get
\[\left| e^{-\pi Q} \right| \leq e^{-\pi c \sum\limits_{i=1}^{n} (m_i^2 - C|m_i|) + K}.\]
\Pg{227}But for every $\varepsilon > 0$ the inequality
\[|m_1| + \cdots + |m_n| \leq \sqrt{n(m_1^2 + \cdots + m_n^2)} \leq \varepsilon \sqrt{n}(m_1^2 + \cdots + m_n^2)\]
holds provided
\FA{0-174}\[m_1^2 + \cdots + m_n^2 > \frac{1}{\varepsilon^2}, \tag{174}\]
so we have the estimate
\[\left| e^{-\pi Q} \right| \leq \exp\left\{ -\pi c \left(1 - \varepsilon C \sqrt{n}\right)(m_1^2 + \cdots + m_n^2) + K \right\}.\]
If we take $\varepsilon$ small enough, then $a = c(1 - \varepsilon C \sqrt{n}) > 0$, and the terms of the given series are therefore smaller in absolute value (with at most finitely many exceptions that do not satisfy \FR{0-174}{(174)}) than the corresponding terms of the clearly convergent series with constant terms
\[\sum\limits_{m_1, \ldots, m_n} e^{-\pi a (m_1^2 + \cdots + m_n^2) + K}.\]
The series of absolute values of \FR{0-173}{(173)} thus converges uniformly, so the sum is a continuous function of $u_1, \ldots u_n$. This function $T(u_1, \ldots u_n)$ has period $1$ in each variable. For example, $T(u_1 + 1, u_2, \ldots, u_n)$ becomes the series for $T(u_1, \ldots u_n)$ if we replace the summation letter $m_1$ by $m_1 - 1$.

In the same way we see that the series formed from $T$ by differentiating term by term once or several times with respect to the $u$ converge uniformly. By
\[\begin{aligned} Q(m_1 + u_1, \ldots, m_n + u_n) = {} & Q(m_1, \ldots m_n) + 2 \sum\limits_{i, k=1}^{n} a_{ik} m_i u_k \\ & + Q(u_1, \cdots, u_n),\end{aligned}\]
we need only examine the termwise differentiation of
\[\sum\limits_{m_1, \ldots, m_n} \exp\left\{ -\pi Q(m_1, \ldots, m_n) - 2\pi \sum\limits_{i, k=1}^{n} a_{ik} m_i u_k \right\}.\]
Differentiating introduces into each term factors that are products of powers of $m_1, \ldots m_n$ or linear combinations of such products. But since $|m| < e^{|m|}$, we have
\[\left| m_1^{c_1} \cdots m_n^{c_n} \right| < e^{c_1 |m_1| + \cdots + c_n |m_n|} \qquad (c_i \geq 0),\]
and reasoning as above then shows that the differentiated series converge uniformly. This completes the proof.

We now get the transformation formula for theta series mentioned at the beginning of this section by expressing \Pg{228}the periodicity of the function $T$ through its expansion in a Fourier series. To do this we use the following fact from analysis:

{\itshape Let $\varphi(u_1, \ldots u_n)$ be a function (real or complex) of the real variables $u$, periodic in each argument with period $1$. Suppose further that all partial derivatives of $\varphi$ through the $2n$\textsuperscript{th} order are continuous. Then $\varphi$ can be expanded in an absolutely convergent Fourier series:
\[\varphi(u_1, \ldots u_n) = \sum\limits_{m_1, \ldots, m_n} a(m_1, \ldots m_n) e^{-2\pi i (m_1 u_1 + \cdots + m_n u_n)},\]
with coefficients
\[a(m_1, \ldots m_n) = \int\limits_{0}^{1} \cdots \int\limits_{0}^{1} e^{2\pi i (m_1 u_1 + \cdots + m_n u_n)} \varphi(u_1, \ldots u_n) du_1 du_2 \ldots du_n.\]
\par}

For $n = 1$ this theorem is usually proved in textbooks on analysis. It is then easy to prove it in general by passing from $n$ to $n + 1$.

If we take $\varphi$ here to be the theta series, which of course satisfies the hypotheses, we get the coefficients
\[a(m_1, \ldots m_n) = \mathop{\int \cdots \int}\limits_{0}^{1} e^{2\pi i (m_1 u_1 + \cdots + m_n u_n)} \sum\limits_{k_1, \ldots, k_n = -\infty}^{+\infty} e^{-\pi Q(k_1 + u_1, \cdots, k_n + u_n)} dU,\]
where we have written $dU = du_1 du_2 \cdots du_n$ for short. Here we interchange summation and integration, which uniform convergence allows, and then in each term introduce $u_1 - k_1, \cdots, u_n - k_n$ as new variables of integration. The $k_1, \ldots, k_n$ then disappear from the integrand and appear instead in the limits, giving
\[a(m_1, \ldots m_n) = \sum\limits_{k_1, \cdots, k_n} \int\limits_{-k_1}^{-k_1 + 1} \cdots \int\limits_{-k_n}^{-k_n + 1} e^{2\pi i (m_1 u_1 + \cdots + m_n u_n) - \pi Q(u_1, \cdots, u_n)} dU.\]
All these integrals join up into a single integral over the whole infinite space. This proves

\AtKey{\Here-th-t-158}\emph{Theorem 158. The $n$-fold theta series}
\[T(u_1, \ldots u_n) = \sum\limits_{m_1, \cdots, m_n = -\infty}^{+\infty} e^{-\pi Q(m_1 + u_1, \cdots, m_n + u_n)}\]
\emph{can be written \Pg{229}as}
\[T(u_1, \ldots u_n) = \sum\limits_{m_1, \cdots, m_n = -\infty}^{+\infty} a((m)) e^{-2\pi i (m_1 u_1 + \cdots + m_n u_n)},\]
\emph{where}
\[\begin{aligned} a((m)) &= a(m_1, \ldots m_n) \\ &= \int\limits_{-\infty}^{+\infty} \cdots \int e^{-\pi Q(u_1, \cdots, u_n) + 2\pi i (m_1 u_1 + \cdots + m_n u_n)} du_1\, du_2 \ldots du_n.\end{aligned}\]

We will now put specially chosen forms in place of $Q$ and evaluate the integrals.

\setcounter{footnote}{0}\PaperStart{57}{§ 56. Reciprocity between Gauss sums in totally real fields}
\SecTitle{§~56.}{Reciprocity between Gauss sums in \Example{105}totally real fields.}

In this section we assume that the algebraic number field $k$ in which we study the Gauss sums of \Go{\Here-55}{§ 54} is \textbf{totally real}, that is, all its conjugate fields $k^{(p)}$ are real. Further, let $\mathfrak{a}$ denote an ideal in $k (\neq 0)$ with basis $\alpha_1, \ldots \alpha_n$. We take $t_1, \ldots t_n$ to be $n$ real variables, positive for now, and choose as the quadratic form $Q$ of Theorem \Go{\Here-th-t-158}{158}
\[Q(x_1, \ldots x_n) = \sum\limits_{p=1}^{n} t_p (\alpha_1^{(p)} x_1 + \cdots + \alpha_n^{(p)} x_n)^2,\]
which is clearly positive. The corresponding theta series is
\FA{0-175}\[\vartheta(t, z; \mathfrak{a}) = \sum\limits_{\mu \text{ in } \mathfrak{a}} \exp\left\{ -\pi \sum\limits_{p=1}^{n} t_p (\mu^{(p)} + z_p)^2 \right\}, \tag{175}\]
where
\FA{0-176}\[z_p = \sum\limits_{q=1}^{n} \alpha_q^{(p)} u_q \qquad (p = 1, \cdots n). \tag{176}\]

In \FR{0-175}{(175)}, $\mu$ runs through all the numbers in $\mathfrak{a}$ exactly once. The Fourier coefficients $a(m_1, \ldots m_n)$ of Theorem \Go{\Here-th-t-158}{158} have the values
\[a(m_1, \ldots m_n) = \int\limits_{-\infty}^{+\infty} \cdots \int \exp\left\{ -\pi \sum\limits_{p=1}^{n} t_p z_p^2 + 2\pi i \sum\limits_{p=1}^{n} m_p u_p \right\} dU,\]
where the $z_p$ are again related to the variables of integration $u_p$ by \FR{0-176}{(176)}.

In this integral we now introduce the $z_p$ as variables of integration. The inverse of the equations \FR{0-176}{(176)} is
\[u_k = \sum\limits_{p=1}^{n} \beta_k^{(p)} z_p \qquad (k = 1, \ldots n),\]
\Pg{230}where, by Theorem \Go{\Here-th-t-102}{102}, the numbers $\beta_1, \ldots \beta_n$ form a basis of the ideal $\frac{1}{\mathfrak{a}\mathfrak{d}}$ in $k$. Then
\FA{0-177}\[\sum\limits_{k=1}^{n} m_k u_k = \sum\limits_{p=1}^{n} \lambda^{(p)} z_p, \quad \text{where} \tag{177}\]
\[\lambda = \sum\limits_{k=1}^{n} \beta_k m_k \text{ a number in } \frac{1}{\mathfrak{a}\mathfrak{d}}.\]
\[a((m)) = \frac{1}{|N(\mathfrak{a})\sqrt{d}|} \int\limits_{-\infty}^{+\infty} \cdots \int \exp\left\{ -\pi \sum\limits_{p=1}^{n} t_p z_p^2 + 2\pi i \sum\limits_{p=1}^{n} \lambda^{(p)} z_p \right\} dz_1 \cdots dz_n.\]
Now for positive $t$ and real $\lambda$ we have
\FA{0-178}\[\int\limits_{-\infty}^{+\infty} e^{-\pi t z^2 + 2\pi i \lambda z} dz = e^{-\frac{\pi \lambda^2}{t}} \int\limits_{-\infty}^{+\infty} e^{-\pi t \left(z - \frac{i\lambda}{t}\right)^2} dz = \frac{e^{-\frac{\pi \lambda^2}{t}}}{\sqrt{t}}, \tag{178}\]
where $\sqrt{t}$ denotes the positive value. The coefficient $a$ is thus a product of $n$ such integrals, and from the theorem of the \Go{\Here-56}{preceding section} we finally get:

\AtKey{\Here-th-t-159}\emph{Theorem 159. The theta series defined by \FR{0-175}{(175)} can also be written as}
\FA{0-179}\[\vartheta(t, z; \mathfrak{a}) = \frac{1}{N(\mathfrak{a}) |\sqrt{d}| \sqrt{t_1 \cdot t_2 \cdots t_n}} \sum\limits_{\lambda \text{ in } \frac{1}{\mathfrak{a}\mathfrak{d}}} \exp\left\{ -\pi \sum\limits_{p=1}^{n} \frac{\lambda^{(p)2}}{t_p} - 2\pi i \sum\limits_{p=1}^{n} \lambda^{(p)} z_p \right\}. \tag{179}\]
\emph{On the right, $\lambda$ runs through all the numbers of the ideal $\frac{1}{\mathfrak{a}\mathfrak{d}}$ in $k$.}

We see at once that this equation also holds for nonreal $t$, provided the real part of every $t_p$ is positive. For then the real part of $\frac{1}{t_p}$ is positive as well, and by uniform convergence in $t$ the series on both sides represent analytic functions of $t_1, \ldots t_n$ regular for $\mathfrak{R}(t_p) > 0$ $(p = 1, \ldots n)$. So the formula above holds also for arbitrary $t$ in the right half-plane if we take $\sqrt{t_p}$ to mean the analytic function, single-valued there, that is positive for positive $t$, and whose argument therefore lies between $-\frac{\pi}{4}$ and $+\frac{\pi}{4}$, and if we put
\[\sqrt{t_1 \cdots t_n} = \sqrt{t_1} \cdot \sqrt{t_2} \cdots \sqrt{t_n}.\]

\Pg{231}Taking $z_1 = \cdots = z_n = 0$ and writing $\mathfrak{f}$ in place of $\mathfrak{a}$, we conclude from Theorem \Go{\Here-th-t-159}{159}:

\AtKey{\Here-th-t-160}\emph{Theorem 160. For the function of $t_1, \ldots, t_n$}
\[\vartheta(t; \mathfrak{f}) = \vartheta(t, 0; \mathfrak{f}) = \sum\limits_{\mu \text{ in } \mathfrak{f}} \exp\left\{ -\pi \sum\limits_{p=1}^{n} t_p \mu^{(p)2} \right\}\]
\emph{we have the transformation formula}
\FA{0-180}\[\vartheta(t; \mathfrak{f}) = \frac{1}{N(\mathfrak{f}) |\sqrt{d}| \sqrt{t_1 \cdots t_n}} \vartheta\left(\frac{1}{t}; \frac{1}{\mathfrak{f}\mathfrak{d}}\right). \tag{180}\]

We also see from Theorem \Go{\Here-th-t-159}{159}:

\emph{Lemma} a): We have
\[\lim\limits_{t=0} \sqrt{t_1 \cdots t_n}\, \vartheta(t, z; \mathfrak{a}) = \frac{1}{N(\mathfrak{a})\sqrt{d}}, \text{ independently of } z\]
if the complex variables $t_1, \ldots t_n$ tend to zero simultaneously in such a way that the real parts of $\frac{1}{t_p}$ grow to positive infinity.

For if we denote the smallest of the $n$ numbers $\mathfrak{R}\left(\frac{1}{t_p}\right)$ by $r$, then
\[\left| \exp\left\{ -\pi \sum\limits_{p=1}^{n} \frac{1}{t_p} \lambda^{(p)2} \right\} \right| \leq \exp\left\{ -\pi r \sum\limits_{p=1}^{n} \lambda^{(p)2} \right\} \leq e^{-\pi r c (m_1^2 + \cdots + m_n^2)},\]
where $c$ is a positive constant chosen as in \FR{0-172}{(172)} and independent of the $t_p$. So the absolute value of the sum on the right of \FR{0-179}{(179)}, excluding the term $m_1 = \cdots = m_n = 0$, is
\[\leq \left( \sum\limits_{m=-\infty}^{+\infty} e^{-\pi r c m^2} \right)^n - 1 < \left( 1 + 2 \sum\limits_{m=1}^{\infty} e^{-\pi r c m} \right)^n - 1 = \left( 1 + \frac{2 e^{-\pi r c}}{1 - e^{-\pi r c}} \right)^n - 1,\]
and Lemma a) follows on taking $\lim r = \infty$.

Formula \FR{0-180}{(180)} will now give us the relation we seek between two Gauss sums in $k$ if we take $\mathfrak{f} = 1$ in it. Let $\omega$ be a nonzero number in $k$, and let $\mathfrak{d}\omega$ have denominator $\mathfrak{a}$ and numerator $\mathfrak{b}$:
\[\omega = \frac{\mathfrak{b}}{\mathfrak{a}\mathfrak{d}},\ (\mathfrak{a}, \mathfrak{b}) = 1.\]
In \FR{0-180}{(180)} we put
\[t_p = x - 2i\omega^{(p)}, \quad \mathfrak{f} = 1,\]
where $x$ is a positive quantity.

\Pg{232}Now we use Lemma a) to find how the two sides of \FR{0-180}{(180)} behave as $x$ approaches $0$.

First,
\[\begin{aligned} \vartheta(x - 2i\omega; 1) &= \sum\limits_{\mu} \exp\left\{ -\pi \sum\limits_{p=1}^{n} (x - 2i\omega^{(p)}) \mu^{(p)2} \right\} \\ &= \sum\limits_{\varrho \;\mathrm{mod}\; \mathfrak{a}} e^{2\pi i S(\omega \varrho^2)} \sum\limits_{\nu \text{ in } \mathfrak{a}} \exp\left\{ -\pi \sum\limits_{p=1}^{n} x (\nu^{(p)} + \varrho^{(p)})^2 \right\}.\end{aligned}\]
For $\mu = \nu + \varrho$ runs through all the integers of the field when $\varrho$ runs through a complete residue system $\;\mathrm{mod}\;\mathfrak{a}$ and $\nu$ runs through all the numbers in $\mathfrak{a}$. The inner sum over $\nu$ is again a theta series, so
\[\vartheta(x - 2i\omega; 1) = \sum\limits_{\varrho \;\mathrm{mod}\; \mathfrak{a}} e^{2\pi i S(\varrho^2 \omega)} \vartheta(x, \varrho; \mathfrak{a}).\]
And by Lemma a) we finally get
\FA{0-181}\[\lim\limits_{x=0} x^{\frac{n}{2}} \vartheta(x - 2i\omega; 1) = \frac{C(\omega)}{N(\mathfrak{a}) |\sqrt{d}|}, \tag{181}\]
where $C(\omega)$ denotes the Gauss sum of \Go{\Here-55}{§ 54}.

In the same way we find how the right side of \FR{0-180}{(180)} behaves at $x = 0$. We have
\[\frac{1}{t_p} = \frac{i}{2\omega^{(p)}} + \tau_p, \text{ where } \tau_p = \frac{-ix}{2\omega^{(p)} (x - 2i\omega^{(p)})},\]
so the real part of $\frac{1}{\tau_p}$ is
\[\mathfrak{R}\left(\frac{1}{\tau_p}\right) = \frac{4\omega^{(p)2}}{x};\]
it therefore grows without bound as $x \rightarrow 0$. Further, let $\mathfrak{c}$ denote an integral auxiliary ideal such that
\[\mathfrak{c}\mathfrak{d} \text{ is a principal ideal, } \mathfrak{c}\mathfrak{d} = \delta \text{ and } (\mathfrak{c}, 2\mathfrak{b}) = 1.\]
The numbers in $\frac{1}{\mathfrak{d}}$ then come in the form $\frac{\mu}{\delta}$, where $\mu$ runs through all the numbers in $\mathfrak{c}$. This gives
\[\vartheta\left(\frac{1}{t}; \frac{1}{\mathfrak{d}}\right) = \sum\limits_{\mu \text{ in } \mathfrak{c}} \exp\left\{ -\pi \sum\limits_{p=1}^{n} \left(\tau_p + \frac{i}{2\omega^{(p)}}\right) \frac{\mu^{(p)2}}{\delta^{(p)2}} \right\}.\]

Now let
\FA{0-182}\[\mathfrak{b}_1 \text{ be the denominator of: } \frac{\mathfrak{d}\mathfrak{c}^2}{4\omega\delta^2} = \frac{\mathfrak{a}}{4\mathfrak{b}}. \tag{182}\]
\Pg{233}In this sum put $\mu = \nu + \varrho$, with $\varrho$ running through a complete residue system $\;\mathrm{mod}\;\mathfrak{b}_1$ divisible by $\mathfrak{c}$, and $\nu$ through all the numbers of $\mathfrak{b}_1\mathfrak{c}$. We get
\[\begin{aligned} \vartheta\left(\frac{1}{t}; \frac{1}{\mathfrak{d}}\right) &= \sum\limits_{\substack{\varrho \;\mathrm{mod}\; \mathfrak{b}_1 \\ \varrho \equiv 0 (\mathfrak{c})}} e^{-2\pi i S\left(\frac{\varrho^2}{4\omega\delta^2}\right)} \sum\limits_{\nu \text{ in } \mathfrak{b}_1\mathfrak{c}} \exp\left\{-\pi \sum\limits_{p=1}^{n} \frac{\tau_p}{\delta^{(p)2}} (\nu^{(p)} + \varrho^{(p)})^2\right\} \\ &= \sum\limits_{\substack{\varrho \;\mathrm{mod}\; \mathfrak{b}_1 \\ \varrho \equiv 0 (\mathfrak{c})}} e^{-2\pi i S\left(\frac{\varrho^2}{4\omega\delta^2}\right)} \vartheta\left(\frac{\tau}{\delta^2}, \varrho; \mathfrak{b}_1\mathfrak{c}\right).\end{aligned}\]
By Lemma a), then, as $x$, and thus $\tau_p$, tends to zero,
\[\lim_{x=0} \sqrt{\frac{\tau_1 \cdots \tau_n}{N(\delta)^2}} \vartheta\left(\frac{1}{t}; \frac{1}{\mathfrak{d}}\right) = \frac{A}{N(\mathfrak{b}_1\mathfrak{c})|\sqrt{d}|},\]
where we have written for short
\FA{0-183}\[A = \sum\limits_{\substack{\varrho \;\mathrm{mod}\; \mathfrak{b}_1 \\ \varrho \equiv 0 (\mathfrak{c})}} e^{-2\pi i S\left(\frac{\varrho^2}{4\omega\delta^2}\right)}. \tag{183}\]
By our convention on the meaning of the square root signs,
\[\lim_{x=0} \frac{1}{\left|x^{\frac{n}{2}}\right|} \sqrt{\frac{\tau_1 \cdots \tau_n}{N(\delta)^2}} = \frac{1}{|N(2\omega\delta)|},\]
so we can also write
\FA{0-184}\[\lim_{x=0} x^{\frac{n}{2}} \vartheta\left(\frac{1}{t}; \frac{1}{\mathfrak{d}}\right) = \frac{|N(2\omega\delta)|}{|N(\mathfrak{b}_1\mathfrak{c})\sqrt{d}|} \cdot A. \tag{184}\]

Finally, in the transformation formula \FR{0-180}{(180)}, with $\mathfrak{f} = 1$, we multiply by $x^{\frac{n}{2}}$, let $x$ tend to zero, and take into account that in the denominator
\[\lim_{x=0} \sqrt{(x - 2i\omega^{(1)}) \cdots (x - 2i\omega^{(n)})} = |\sqrt{N(2\omega)}| e^{-\frac{\pi i}{4}(\operatorname{sgn}\omega^{(1)} + \operatorname{sgn}\omega^{(2)} + \cdots \operatorname{sgn}\omega^{(n)})}.\]
Then \FR{0-181}{(181)}, \FR{0-184}{(184)}, and $|d| = N(\mathfrak{d})$ give
\[\begin{gathered} \frac{C(\omega)}{N(\mathfrak{a})} = |\sqrt{d}| \cdot \left|\frac{\sqrt{N(2\omega)}}{N(\mathfrak{b}_1)}\right| A \cdot e^{\frac{\pi i}{4} S(\operatorname{sgn}\omega)} \\ \frac{C(\omega)}{|\sqrt{N(\mathfrak{a})}|} = \left|\frac{\sqrt{N(2\mathfrak{b})}}{N(\mathfrak{b}_1)}\right| e^{\frac{\pi i}{4} S(\operatorname{sgn}\omega)} A. \quad \left(S(\operatorname{sgn}\omega) = \sum\limits_{p=1}^{n} \operatorname{sgn}\omega^{(p)}\right).\end{gathered}\]
Now the quantity $A$ is also a Gauss sum, belonging to the denominator $\mathfrak{b}_1$. For if $\alpha$ is an integer divisible by $\mathfrak{c}$ \Pg{234}such that $\frac{\alpha}{\mathfrak{c}}$ is relatively prime to $\mathfrak{b}_1$, we can replace $\varrho$ in \FR{0-183}{(183)} by $\varrho\alpha$ and then let $\varrho$ run through a complete residue system $\;\mathrm{mod}\;\mathfrak{b}_1$. We see from this that
\[A = C\left(-\frac{1}{4\omega} \frac{\alpha^2}{\delta^2}\right).\]
So, finally, setting $\frac{\alpha}{\delta} = \gamma$, we get

\AtKey{\Here-th-t-161}\emph{Theorem 161. Between Gauss sums we have the reciprocity relation}
\[\frac{C(\omega)}{|\sqrt{N(\mathfrak{a})}|} = \left|\frac{\sqrt{N(2\mathfrak{b})}}{N(\mathfrak{b}_1)}\right| e^{\frac{\pi i}{4} S(\operatorname{sgn}\omega)} C\left(-\frac{1}{4\omega}\gamma^2\right).\]
\emph{Here $\mathfrak{a}$ denotes the denominator of $\mathfrak{d}\omega$ and $\mathfrak{b}$ the numerator of $\mathfrak{d}\omega$; further, $\mathfrak{b}_1$ is the denominator of $\frac{\mathfrak{a}}{4\mathfrak{b}}$, and $\gamma$ is any number of the field such that $\mathfrak{d}\gamma$ is integral and relatively prime to $\mathfrak{b}_1$.}

The proof we have just seen is more transparent if it is first carried out in the special case where the different $\mathfrak{d}$ of the field is a principal ideal, since there is then no need to introduce an auxiliary ideal $\mathfrak{c}$.

\setcounter{footnote}{0}\PaperStart{58}{§ 57. Reciprocity between Gauss sums in arbitrary algebraic number fields}
\SecTitle{§~57.}{Reciprocity between Gauss sums in arbitrary algebraic number fields.}

Now let the number field $k$ of degree $n$ be arbitrary, and let its conjugates be numbered as in \Go{\Here-35}{§ 34}, so that for every number $\mu$ in $k$
\[\begin{array}{l} \mu^{(p)} \text{ is real for } p = 1, 2 \cdots r_1 \\ \mu^{(p)} \text{ is the complex conjugate of } \mu^{(p+r_2)} \text{ for } p = r_1 + 1, \cdots r_1 + r_2.\end{array}\]
We now consider the function belonging to an arbitrary ideal $\mathfrak{a}$ ($\neq 0$) of $k$:
\FA{0-185}\[\vartheta(t, z, \omega; \mathfrak{a}) = \sum\limits_{\mu \text{ in } \mathfrak{a}} \exp\left\{-\pi \sum\limits_{p=1}^{n} [t_p |\mu^{(p)} + z_p|^2 - 2i\omega^{(p)}(\mu^{(p)} + z_p)^2]\right\}, \tag{185}\]
where $\mu$ runs through all the numbers of $\mathfrak{a}$ and the symbols have the following meanings:
\[\begin{array}{l} t_p > 0 \text{ for all } p = 1, \ldots n, \\ t_{p+r_2} = t_p \text{ for } p = r_1 + 1, \ldots r_1 + r_2, \\ z_p, \omega^{(p)} \text{ are real for } p = 1, 2, \ldots r_1, \\ \left.\begin{array}{l} z_{p+r_2} \\ \omega^{(p+r_2)} \end{array}\right\} \text{ are the complex conjugates of } \left\{\begin{array}{l} z_p \\ \omega^{(p)} \end{array}\right. \text{ for } p = r_1 + 1, \ldots r_1 + r_2.\end{array}\]
\Pg{235}Let $\alpha_1, \cdots \alpha_n$ again denote a basis of $\mathfrak{a}$, and put
\FA{0-186}\[z_p = \sum\limits_{k=1}^{n} \alpha_k^{(p)} u_k, \quad \mu^{(p)} = \sum\limits_{k=1}^{n} \alpha_k^{(p)} m_k, \tag{186}\]
where the $u_1, \ldots u_n$ are real and the $m_1, \ldots m_n$ are rational integers. We see that the exponent in \FR{0-185}{(185)} is a quadratic form in $m_1 + u_1, \ldots m_n + u_n$ whose real part is positive definite. So the series converges and Theorem \Go{\Here-th-t-158}{158} applies to it.

The Fourier coefficient here has the value
\FA{0-187}\[a((m)) = \mathop{\int \cdots \int}\limits_{-\infty}^{+\infty} \exp\left\{-\pi \sum\limits_{p=1}^{n} [t_p |z_p|^2 - 2i\omega^{(p)} z_p^2 - 2i m_p u_p]\right\} dU, \tag{187}\]
where the $z_1, \ldots z_n$ are again related to the variables of integration $u_1, \ldots u_n$ by \FR{0-186}{(186)}. If we express the $u$ in terms of the $z$, then by Theorem \Go{\Here-th-t-102}{102} the exponent, as in the analogous formula of the \Go{\Here-57}{preceding section}, takes the form
\[-\pi \sum\limits_{p=1}^{n} [t_p |z_p|^2 - 2i\omega^{(p)} z_p^2 - 2i\lambda^{(p)} z_p],\]
where
\[\lambda = \sum\limits_{k=1}^{n} \beta_k m_k \text{ is a number in } \frac{1}{\mathfrak{a}\mathfrak{d}} \text{,}\]
and the $\beta$ form a basis of $\frac{1}{\mathfrak{a}\mathfrak{d}}$ defined by
\[\sum\limits_{p=1}^{n} \beta_q^{(p)} \alpha_k^{(p)} = \left\{\begin{array}{l} 0 \text{ for } q \neq k \\ 1 \text{ for } q = k.\end{array}\right.\]
In place of the $u$ we now introduce the real and imaginary parts of the $z$ as real variables of integration. We put
\[\left.\begin{aligned} z_p &= x_p + iy_p \\ z_{p+r_2} &= x_p - iy_p \end{aligned}\right\} \quad p = r_1 + 1, \ldots r_1 + r_2\]
and
\[z_p = x_p \qquad p = 1, \ldots r_1.\]
The Jacobian determinant of $u_1, \ldots u_n$ with respect to the $x$, $y$ has, as we already used in \Go{\Here-41}{§ 40}, absolute value
\FA{0-188}\[\frac{2^{r_2}}{|N(\mathfrak{a})\sqrt{d}|}, \tag{188}\]
\Pg{236}and the exponent takes the form
\[\begin{aligned}{}&-\pi \sum\limits_{p=1}^{r_1} (t_p - 2i\omega^{(p)}) x_p^2 \\ &-\pi \sum\limits_{p=r_1+1}^{r_1+r_2}\Sic{74} [2t_p(x_p^2 + y_p^2) - 2i(\omega^{(p)}(x_p + iy_p)^2 + \bar{\omega}^{(p)}(x_p - iy_p)^2)] \\ &+ 2\pi i \sum\limits_{p=1}^{r_1} \lambda^{(p)} x_p + 2\pi i \sum\limits_{p=r_1+1}^{r_1+r_2} [\lambda^{(p)}(x_p + iy_p) + \bar{\lambda}^{(p)}(x_p - iy_p)].\end{aligned}\]

(The bar again denotes the complex conjugate.) Under this substitution the integral \FR{0-187}{(187)} becomes a product of $r_1$ single integrals, one in each of the variables $x_1, \ldots x_{r_1}$, and a product of $r_2$ double integrals in the $r_2$ pairs $x_p$, $y_p$.

For $p = 1, \ldots r_1$ we get
\FA{0-189}\[\int\limits_{-\infty}^{+\infty} \exp\{-\pi(t_p - 2i\omega^{(p)})x^2 + 2\pi i\lambda^{(p)}x\}\,dx = \frac{1}{\sqrt{t_p - 2i\omega^{(p)}}} e^{-\pi \frac{\lambda^{(p)2}}{t_p - 2i\omega^{(p)}}}. \tag{189}\]
The square root is to be taken with positive real part.

The double integrals have the following form:
\[\begin{aligned} J = \iint\limits_{-\infty}^{+\infty} &\exp\{-2\pi t(x^2 + y^2) + 2\pi i(\omega(x + iy)^2 + \bar{\omega}(x - iy)^2 \\ &+ \lambda(x + iy) + \bar{\lambda}(x - iy))\}\,dx\,dy.\end{aligned}\]
If $\omega = 0$ here, then just as before we find the value
\[J = \frac{e^{-\frac{2\pi}{t}|\lambda|^2}}{2t}, \text{ if } \omega = 0.\]
But if $\omega \neq 0$, we put the quadratic form in $x$, $y$ into the form of a sum of squares by introducing the real variables $u$, $v$:
\[\begin{aligned} \sqrt{\omega}(x + iy) &= u + iv \\ \sqrt{\bar{\omega}}(x - iy) &= u - iv.\end{aligned}\]
We fix either choice of $\sqrt{\omega}$, but take $\sqrt{\bar{\omega}}$ to be its complex conjugate. For the Jacobian determinant we get
\[\frac{\partial(x, y)}{\partial(u, v)} = \frac{1}{\sqrt{\omega}\sqrt{\bar{\omega}}} = \frac{1}{|\omega|},\]
and the exponent in the integrand is \Pg{237}now
\[\begin{aligned}{}&-2\pi t\,\frac{u^2+v^2}{|\omega|}+4\pi i(u^2-v^2)+2\pi i\left(\frac{\lambda}{\sqrt{\omega}}(u+iv)+\frac{\bar{\lambda}}{\sqrt{\bar{\omega}}}(u-iv)\right)\\ &=\left(-\frac{2\pi t}{|\bar{\omega}|}+4\pi i\right)u^2+2\pi i\left(\frac{\lambda}{\sqrt{\omega}}+\frac{\bar{\lambda}}{\sqrt{\bar{\omega}}}\right)u\\ &+\left(-\frac{2\pi t}{|\omega|}-4\pi i\right)v^2+2\pi i\left(\frac{i\lambda}{\sqrt{\omega}}-\frac{i\bar{\lambda}}{\sqrt{\bar{\omega}}}\right)v.\end{aligned}\]
This expresses $J$ as a product of two single integrals, and we find
\FA{0-190}\[J=\frac{1}{2\sqrt{t^2+4|\omega|^2}}\exp\left\{-\frac{2\pi t}{t^2+4|\omega|^2}|\lambda|^2-\frac{2\pi i}{t^2+4|\omega|^2}(\lambda^2\bar{\omega}+\bar{\lambda}^2\omega)\right\}, \tag{190}\]
a formula that clearly still holds for $\omega=0$.

If we take $\lambda$ and $\omega$ to be real in this expression, the exponent is just twice the exponent on the right in \FR{0-189}{(189)}.

So finally the value of $a(m_1,\ldots m_n)$ is
\[a(m_1,\ldots,m_n)=\frac{1}{N(\mathfrak{a})\,|\sqrt{d}|\,W(t,\omega)}\exp\left\{-\pi\sum\limits_{p=1}^{n}\tau_p|\lambda^{(p)}|^2+2\pi i\sum\limits_{p=1}^{n}\lambda^{(p)\,2}\varkappa^{(p)}\right\}\]
\FA{0-191}\[\left.\begin{aligned} \tau_p&=\frac{t_p}{t_p^2+4|\omega^{(p)}|^2}\\ \varkappa^{(p)}&=\frac{-\bar{\omega}^{(p)}}{t_p^2+4|\omega^{(p)}|^2}\\ W(t,\omega)&=\prod\limits_{p=1}^{r_1}\sqrt{t_p-2i\omega^{(p)}}\cdot\prod\limits_{p=r_1+1}^{r_1+r_2}\sqrt{t_p^2+4|\omega^{(p)}|^2}\\ \lambda^{(p)}&=\sum\limits_{q=1}^{n}\beta_q^{(p)}m_q \end{aligned}\right\}. \tag{191}\]
The square roots are to be taken with positive real part.

Taking $z_1,\ldots z_n$, and thus also $u_1,\ldots u_n$, to be zero in \FR{0-185}{(185)}, we first get the following transformation formula from Theorem \Go{\Here-th-t-158}{158}:

\AtKey{\Here-th-t-162}\emph{Theorem 162. For the function defined by \FR{0-185}{(185)} we have the transformation formula}
\FA{0-192}\[\vartheta(t,0,\omega;\mathfrak{f})=\frac{1}{N(\mathfrak{f})\,|\sqrt{d}|\,W(t,\omega)}\,\vartheta\left(\tau,0,\varkappa;\frac{1}{\mathfrak{f}\mathfrak{d}}\right), \tag{192}\]
\emph{where the relation between $t$, $\omega$ and $\tau$, $\varkappa$ is given by \FR{0-191}{(191)}.}

To find how the two theta series here behave as we approach $t_1=t_2\cdots=t_n=0$, we must \Pg{238}know how $\vartheta(t,z,\omega;\mathfrak{f})$ behaves at this point. This is determined by

\emph{Lemma} a): Let $\sigma_1(t_1)$, $\sigma_2(t_2),\ldots\sigma_n(t_n)$ be functions of $t_1,\ldots t_n$, respectively, such that $\sigma_{p+r_2}=\bar{\sigma}_p$ for $p=r_1+1,\ldots r_1+r_2$, and $\sigma_p$ is real for $p=1,2\ldots r_1$. Then as $t_1,\ldots t_n$ tend to 0 simultaneously, we have
\[\lim\limits_{t=0}\sqrt{t_1t_2\ldots t_n}\,\vartheta(t,z,t\cdot\sigma;\mathfrak{f})=\frac{1}{N(\mathfrak{f})\,|\sqrt{d}|},\]
independently, then, of the $z$, provided
\[\lim\limits_{t_p=0}\sigma_p(t_p)=0.\]

To prove this, we need only apply Theorem \Go{\Here-th-t-158}{158} to the series and substitute the value of the coefficients $a$ found above. Indeed, if we use the number $\lambda$ instead of $m_1,\ldots,m_n$ to label each term, we have
\FA{0-193}\[\vartheta(t,z,t\cdot\sigma;\mathfrak{f})=M\sum\limits_{\lambda\text{ in }\frac{1}{\mathfrak{f}\mathfrak{d}}}b(\lambda)e^{2\pi i\sum\limits_{p=1}^{n}\lambda^{(p)}z_p} \tag{193}\]
with the values
\[\begin{aligned} M&=\frac{1}{N(\mathfrak{f})\,|\sqrt{d}|\,W(t,t\sigma)}\\ b(\lambda)&=\exp\left\{-\pi\sum\limits_{p=1}^{n}\frac{|\lambda^{(p)}|^2}{t_p(1+4|\sigma_p|^2)}-2\pi i\sum\limits_{p=1}^{n}\frac{\lambda^{(p)\,2}\bar{\sigma}_p}{t_p(1+4|\sigma_p|^2)}\right\}.\end{aligned}\]
Now
\[\lim\limits_{t=0}\sqrt{t_1\ldots t_n}\cdot M=\frac{1}{N(\mathfrak{f})\,|\sqrt{d}|}\lim\limits_{t=0}\frac{\sqrt{t_1\ldots t_n}}{W(t,t\sigma)}=\frac{1}{N(\mathfrak{f})\,|\sqrt{d}|},\]
and moving the term with $\lambda=0$ in \FR{0-193}{(193)} to the other side gives the inequality
\[|\vartheta(t,\ldots)-M|\leq |M|\Sic{76}\sum\limits_{\substack{\lambda\text{ in }\frac{1}{\mathfrak{f}\mathfrak{d}}\\ \lambda\neq 0}}\exp\left\{-\pi\sum\limits_{p=1}^{n}\frac{|\lambda^{(p)}|^2}{t_p(1+4|\sigma_p|^2)}\right\},\]
from which the assertion of Lemma a) can be read off just as in the \Go{\Here-57}{preceding section}.

Now we reach the Gauss sum by taking $\omega$ in \FR{0-192}{(192)} to be a nonzero number of $k$ and putting $\mathfrak{f}=1$:
\Pg{239}\[\omega=\frac{\mathfrak{b}}{\mathfrak{a}\mathfrak{d}},\quad(\mathfrak{a},\mathfrak{b})=1.\]
We have
\[\vartheta(t,0,\omega;1)=\sum\limits_{\varrho\text{ mod. }\mathfrak{a}}e^{2\pi iS(\varrho^2\omega)}\vartheta(t,\varrho,0;\mathfrak{a}).\]
So by Lemma a)
\FA{0-194}\[\lim\limits_{t=0}\sqrt{t_1\ldots t_n}\,\vartheta(t,0,\omega;1)=\frac{C(\omega)}{N(\mathfrak{a})\,|\sqrt{d}|}. \tag{194}\]
To examine the right side of \FR{0-192}{(192)}, we introduce an integral auxiliary ideal $\mathfrak{c}$ such that
\[\mathfrak{c}\cdot\mathfrak{d}=\delta\text{ is a number in }k,\quad(\mathfrak{c},4\mathfrak{b})=1.\]
Let also
\[\mathfrak{b}_1\text{ be the denominator of }\frac{\mathfrak{a}}{4\mathfrak{b}}.\]
Then again it follows directly from the definition of the theta series that
\[\vartheta\left(\tau,0,\varkappa;\frac{1}{\mathfrak{d}}\right)=\vartheta\left(\frac{\tau}{|\delta^2|},0,\frac{\varkappa}{\delta^2};\mathfrak{c}\right)=\sum\limits_{\substack{\varrho\text{ mod. }\mathfrak{b}_1\\ \varrho\equiv 0\,(\mathfrak{c})}}\vartheta\left(\frac{\tau}{|\delta|^2},\varrho,\frac{\varkappa}{\delta^2};\mathfrak{b}_1\mathfrak{c}\right).\]
Now by \FR{0-191}{(191)}
\[\begin{aligned}{}&\varkappa^{(p)}=\frac{-\bar{\omega}^{(p)}}{t_p^2+4|\omega^{(p)}|^2}=-\frac{1}{4\omega^{(p)}}+\frac{t_p^2}{4\omega^{(p)}(t_p^2+4|\omega^{(p)}|^2)}\\ &\varkappa^{(p)}=-\frac{1}{4\omega^{(p)}}+\tau_p\sigma_p,\text{ where }\sigma_p=\frac{t_p}{4\omega^{(p)}},\\ &\begin{aligned} \vartheta\left(\frac{\tau}{|\delta|^2},\varrho,\frac{\varkappa}{\delta^2};\mathfrak{b}_1\mathfrak{c}\right)&=\vartheta\left(\frac{\tau}{|\delta|^2},\varrho,\frac{-1}{4\omega\delta^2}+\frac{\tau\sigma}{\delta^2};\mathfrak{b}_1\mathfrak{c}\right)\\ &=e^{2\pi iS\left(\frac{-\varrho^2}{4\omega\delta^2}\right)}\vartheta\left(\frac{\tau}{|\delta|^2},\varrho,\frac{\tau\sigma}{\delta^2};\mathfrak{b}_1\mathfrak{c}\right).\end{aligned}\end{aligned}\]
Lemma a) applies again to this last theta series if we let the $t$, and thus the $\tau$, tend to 0. We get
\FA{0-195}\[\lim\limits_{t=0}\sqrt{\frac{\tau_1\ldots\tau_n}{N(\delta)^2}}\,\vartheta\left(\tau,0,\varkappa;\frac{1}{\mathfrak{d}}\right)=\frac{1}{N(\mathfrak{b}_1\mathfrak{c})\,|\sqrt{d}|}\sum\limits_{\substack{\varrho\text{ mod. }\mathfrak{b}_1\\ \varrho\equiv 0\,(\mathfrak{c})}}e^{-2\pi iS\left(\frac{\varrho^2}{4\omega\delta^2}\right)}. \tag{195}\]
As we proved at the end of the \Go{\Here-57}{preceding section}, the last sum is again $C\left(\frac{-\gamma^2}{4\omega}\right)$, where $\gamma$ is any number of $k$ for which
\FA{0-196}\[\mathfrak{d}\gamma\text{ is integral and coprime to }\mathfrak{b}_1\text{}. \tag{196}\]
Equation \FR{0-195}{(195)} can then be written
\FA{0-197}\[\lim\limits_{t=0}\sqrt{t_1\ldots t_n}\,\vartheta\left(\tau,0,\varkappa;\frac{1}{\mathfrak{d}}\right)=\left|\frac{N(2\omega)}{N(\mathfrak{b}_1)}\sqrt{d}\right|C\left(\frac{-\gamma^2}{4\omega}\right). \tag{197}\]
\Pg{240}Finally, in the transformation formula \FR{0-192}{(192)}, we multiply by $\sqrt{t_1\ldots t_n}$, let all the $t$ tend to zero, and take into account that
\[\lim\limits_{t=0}W(t,\omega)=|\sqrt{N(2\omega)}|\,e^{-\frac{\pi i}{4}S(\operatorname{sgn}\omega)},\]
where
\FA{0-198}\[S(\operatorname{sgn}\omega)=\operatorname{sgn}\omega^{(1)}+\cdots+\operatorname{sgn}\omega^{(r_1)},\ (=0,\text{ if }r_1=0). \tag{198}\]
Then from \FR{0-194}{(194)} and \FR{0-197}{(197)} we get:

\AtKey{\Here-th-t-163}\emph{Theorem 163. For Gauss sums in $k$ we have the reciprocity relation}
\FA{0-199}\[\frac{C(\omega)}{|\sqrt{N(\mathfrak{a})}|}=\left|\frac{\sqrt{N(2\mathfrak{b})}}{N(\mathfrak{b}_1)}\right|e^{\frac{\pi i}{4}S(\operatorname{sgn}\omega)}\,C\left(\frac{-\gamma^2}{4\omega}\right). \tag{199}\]
\emph{Here $\mathfrak{a}$, $\mathfrak{b}$ are coprime integral ideals, $\omega=\frac{\mathfrak{b}}{\mathfrak{a}\mathfrak{d}}$, $\mathfrak{b}_1$ is the denominator of $\frac{\mathfrak{a}}{4\mathfrak{b}}$, and $\gamma$ and $S(\operatorname{sgn}\omega)$ are defined by \FR{0-196}{(196)} and \FR{0-198}{(198)}.}

This equation has the same form as the one at the end of the \Go{\Here-57}{preceding section}, where it was proved only for totally real fields.\footnote{Without using theta functions, but using only Cauchy's integral theorem, \emph{L. J. Mordell} (1920) proved this reciprocity formula for quadratic fields: On the reciprocity formula for the Gauß’s sums in the quadratic field, Proc. of the London Mathem. Society, Ser. 2. Vol. 20 (4). A related formula can already be found in \emph{A. Krazer}, Zur Theorie der mehrfachen Gaußschen Summen, Weber-Festschrift (1912).}

\setcounter{footnote}{0}\PaperStart{59}{§ 58. Determining the sign of Gauss sums in the rational number field}
\SecTitle{§~58.}{Determining the sign of Gauss sums in the rational number field.}

Formula \FR{0-199}{(199)} now already lets us find the values of the Gauss sums. In this section we will do so for the rational number field and thus settle the question raised at the end of \Go{\Here-53}{§ 52}, in Theorem \Go{\Here-th-t-152}{152}.

The different of $k(1)$ is 1.

So if $a$, $b$ are coprime rational integers, then
\[C\left(\frac{b}{a}\right)=\sum\limits_{n\text{ mod. }a}e^{2\pi i\frac{n^2b}{a}}.\]
For odd $a$, the reciprocity formula of Theorem \Go{\Here-th-t-163}{163} \Pg{241}gives
\[\begin{gathered} \frac{C\left(\frac{1}{a}\right)}{|\sqrt{a}|} = \frac{e^{\frac{\pi i}{4}\operatorname{sgn} a}}{2|\sqrt{2}|}\, C\left(\frac{-a}{4}\right) = \frac{e^{\frac{\pi i}{4}\operatorname{sgn} a}}{2\sqrt{2}} \sum\limits_{n\;\mathrm{mod.}\;4}\Sic{77} e^{-2\pi i\frac{n^2 a}{4}} \\ C\left(\frac{-a}{4}\right) = 2\left(1 + e^{-\frac{\pi i}{2}a}\right) = 2(1 + (-i)^a) = 2(1 - i^a) \\ e^{\frac{\pi i}{4}\operatorname{sgn} a} = \frac{\sqrt{2}}{2}(1 + i \operatorname{sgn} a) \\ \frac{C\left(\frac{1}{a}\right)}{|\sqrt{a}|} = \frac{1}{2}(1 + i \operatorname{sgn} a)(1 - i^a) = \left\{ \begin{aligned}{}&1, \text{ if } a > 0, a \equiv 1(4) \\ &i, \text{ if } a > 0, a \equiv 3(4) \end{aligned} \right. \\ C\left(\frac{1}{a}\right) = \sqrt{(-1)^{\frac{a-1}{2}} a}, \quad \text{for} \quad a > 0,\end{gathered}\]
where the square root is to be taken positive or positive imaginary. On the other hand, for primes $a$ we have by \FR{0-171}{(171)}, \Go{\Here-p-223}{p. 223},
\[C\left(\frac{1}{|a|}\right) = \sum\limits_{n\;\mathrm{mod.}\;a} \left(\frac{n}{a}\right) e^{2\pi i\frac{n}{|a|}}.\]
But for an odd discriminant $a = d$, by \FR{0-127}{(127)},
\[\left(\frac{n}{a}\right) = \left(\frac{a}{n}\right) \quad \text{for} \quad n > 0.\]
So for odd prime discriminants $a$ we have
\[\sum\limits_{n=1}^{|a|-1} \left(\frac{a}{n}\right) e^{2\pi i\frac{n}{|a|}} = \Sic{78}\sqrt{(-1)^{\frac{|a|-1}{2}} |a|} = \sqrt{a},\]
where the square root is to be taken positive or positive imaginary.

Thus for odd discriminants $d$ of fields, the Gauss sum $G(1, d)$ of \Go{\Here-53}{§ 52}, equation \FR{0-150}{(150)}, satisfies
\FA{0-200}\[G(1, d) = \sqrt{d}, \quad \text{if } d \text{ is an odd prime}, \tag{200}\]
with $\sqrt{d}$ a positive or positive imaginary quantity.

Now if $d_1, d_2$ are two odd coprime discriminants, then by \Go{\Here-53}{§ 52}
\[\begin{gathered} G(1, d_1 d_2) = \sum\limits_{n\;\mathrm{mod.}\;d_1 d_2} \left(\frac{n}{d_1}\right) \left(\frac{n}{d_2}\right) e^{2\pi i\frac{n}{|d_1 d_2|}} \\ = \left(\frac{|d_2|}{d_1}\right) \left(\frac{|d_1|}{d_2}\right) G(1, d_1) G(1, d_2) = (-1)^{\frac{\operatorname{sgn} d_1 - 1}{2} \frac{\operatorname{sgn} d_2 - 1}{2}} G(1, d_1) G(1, d_2).\end{gathered}\]
It follows that if \FR{0-200}{(200)} holds for two odd coprime discriminants $d_1, d_2$, it holds for their product too. So \FR{0-200}{(200)} holds for every odd discriminant.

\Pg{242}Finally, $G(1, -4)$ and $G(1, \pm 8)$ still have to be computed. We find
\FA{0-201}\[G(1, -4) = 2i, \quad G(1, 8) = 2|\sqrt{2}|, \quad G(1, -8) = 2i|\sqrt{2}|. \tag{201}\]
Lastly, if $u$ is an odd discriminant and $q$ a discriminant with no odd prime factor, then again by \FR{0-152}{(152)} and \FR{0-153}{(153)} in \Go{\Here-53}{§ 52}
\[\begin{aligned} G(1, qu) &= \left(\frac{q}{u}\right) \left(\frac{u}{q}\right) G(1, q)\, G(1, u) \\ &= (-1)^{\frac{\operatorname{sgn} q - 1}{2} \cdot \frac{\operatorname{sgn} u - 1}{2}} G(1, q)\, G(1, u),\end{aligned}\]
from which, with the values \FR{0-201}{(201)}, we finally get:

\AtKey{\Here-th-t-164}\emph{Theorem 164. The Gauss sums $G(1, d)$ for the discriminant $d$ of a quadratic number field have the value}
\[G(1, d) = \sqrt{d}, \text{ \emph{with a positive or a positive imaginary root, respectively}}.\]
So, as already stated there, the numerical factor $\varrho$ in the class number formula of Theorem \Go{\Here-th-t-152}{152} has the value $+1$.

\setcounter{footnote}{0}\PaperStart{60}{§ 59. The quadratic reciprocity law and the first part of the supplementary theorems}
\SecTitle{§~59.}{The quadratic reciprocity law and the first part of the supplementary theorems.}

We now turn to deriving the quadratic reciprocity law for an arbitrary algebraic number field from \FR{0-199}{(199)}. We first define:

An integer in $k$ is called \textbf{primary} if it is odd and congruent to the square of a number of $k$ modulo 4.

A number $\alpha$ in $k$ is called \textbf{\Example{104}totally positive} if among its conjugates the $r_1$ numbers $\alpha^{(1)}, \ldots \alpha^{(r_1)}$ are positive.

So if all the conjugate fields of $k$ are nonreal ($r_1 = 0$), every number in $k$ is called totally positive. We must also bear in mind that the statement “$\alpha$ is totally positive” has meaning only with respect to a given field containing $\alpha$. For example, $-1$ is not totally positive in $k(1)$, but it is in the field $k(i)$.

To explain the simple idea behind our proof, we now \emph{make the simplifying assumption first} that the different $\mathfrak{d}$ of the field $k$ is a principal ideal (in the widest sense), that is, that there is a number $\delta$ in $k$ such that
\[(\delta) = \mathfrak{d}.\]

Now let $\alpha, \beta$ be two odd coprime integers. In \FR{0-199}{(199)} \Pg{243}we put
\[\omega = \frac{1}{\alpha\beta\delta}, \quad \gamma = \frac{1}{\delta}, \quad \mathfrak{a} = \alpha\beta, \quad \mathfrak{b} = 1, \quad \mathfrak{b}_1 = 4\]
\[\frac{C\left(\frac{1}{\alpha\beta\delta}\right)}{|\sqrt{N(\alpha\beta)}|} = \frac{e^{\frac{\pi i}{4} S(\operatorname{sgn} \alpha\beta\delta)}}{|\sqrt{N(8)}|} \, C\left(\frac{-\alpha\beta}{4\delta}\right).\]
Moreover, by \FR{0-169}{(169)} and Theorem \Go{\Here-th-t-155}{155},
\[C\left(\frac{1}{\alpha\beta\delta}\right) = \left(\frac{\alpha}{\beta}\right) \left(\frac{\beta}{\alpha}\right) C\left(\frac{1}{\alpha\delta}\right) C\left(\frac{1}{\beta\delta}\right).\]
Now assume (as we will later prove in general) that all Gauss sums with odd denominator and all those with denominator 4 are nonzero. We can then apply the reciprocity formula to each of the three sums and get
\FA{0-202}\[\left(\frac{\alpha}{\beta}\right) \cdot \left(\frac{\beta}{\alpha}\right) = e^{\frac{\pi i}{4} S(\operatorname{sgn} \alpha\beta\delta - \operatorname{sgn} \alpha\delta - \operatorname{sgn} \beta\delta)} \, \frac{C\left(\frac{-\alpha\beta}{4\delta}\right) \sqrt{N(8)}}{C\left(\frac{-\alpha}{4\delta}\right) C\left(\frac{-\beta}{4\delta}\right)}. \tag{202}\]

Now if at least one of the two numbers $\alpha, \beta$, say $\alpha$, is primary, then by \FR{0-168}{(168)}
\[C\left(\frac{-\alpha}{4\delta}\right) = C\left(\frac{-1}{4\delta}\right), \quad C\left(\frac{-\alpha\beta}{4\delta}\right) = C\left(\frac{-\beta}{4\delta}\right),\]
and from \FR{0-202}{(202)} for $\alpha\beta = 1$ it follows that
\[\frac{C\left(\frac{-1}{4\delta}\right)}{\sqrt{N(8)}} = e^{-\frac{\pi i}{4} S(\operatorname{sgn} \delta)}.\]
So we get
\[\left(\frac{\alpha}{\beta}\right) \cdot \left(\frac{\beta}{\alpha}\right) = e^{\frac{\pi i}{4} S(\operatorname{sgn} \alpha\beta\delta - \operatorname{sgn} \alpha\delta - \operatorname{sgn} \beta\delta + \operatorname{sgn} \delta)}.\]
But for real $\alpha, \beta, \delta$ we have
\[\operatorname{sgn} \alpha\beta\delta - \operatorname{sgn} \alpha\delta - \operatorname{sgn} \beta\delta + \operatorname{sgn} \delta = (\operatorname{sgn} \alpha - 1)(\operatorname{sgn} \beta - 1) \cdot \operatorname{sgn} \delta \equiv 0 \pmod{4},\]
hence
\[\left(\frac{\alpha}{\beta}\right) \cdot \left(\frac{\beta}{\alpha}\right) = (-1)^{\sum\limits_{p=1}^{r_1} \frac{\operatorname{sgn} \alpha^{(p)} - 1}{2} \cdot \frac{\operatorname{sgn} \beta^{(p)} - 1}{2}}.\]
And this is the \emph{quadratic reciprocity law} for two odd coprime numbers, at least one of which is primary.

We now drop every special assumption about the field $k$. \emph{The general case in which the different of $k$ is not \Pg{244}a principal} \emph{ideal} is formally more complicated because we have to bring additional auxiliary ideals into the proof.

\emph{Lemma} a): All Gauss sums belonging to odd denominators are nonzero.

For if $C(\omega)$ is a sum belonging to the odd denominator $\mathfrak{a}$, all sums with denominator $\mathfrak{a}$ can be written in the form $C(\varkappa\omega)$, where $\varkappa$ runs through a reduced residue system $\;\mathrm{mod}\;\mathfrak{a}$. For if $C(\omega_1)$ also belongs to the denominator $\mathfrak{a}$, we can choose the integer $\varkappa$ so that $\mathfrak{d}(\varkappa\omega - \omega_1)$ is an integral ideal, and for this choice \FR{0-168}{(168)} gives $C(\varkappa\omega) = C(\omega_1)$. But by Theorem \Go{\Here-th-t-155}{155}, $C(\varkappa\omega)$ differs from $C(\omega)$ only by the factor $\pm 1$. So it is enough to show that a single Gauss sum belonging to the denominator $\mathfrak{a}$ is nonzero.

Choose an odd integral ideal $\mathfrak{c}$ coprime to $\mathfrak{a}$ such that
\[\mathfrak{a}\mathfrak{c}\mathfrak{d} = \varkappa \quad \text{an integer in } k.\]
By \FR{0-169}{(169)} the sum $C\left(\frac{1}{4\varkappa}\right)$ can be written as a product of three Gauss sums belonging to the denominators 4, $\mathfrak{a}$, $\mathfrak{c}$, respectively. So to prove our lemma it is enough to show that $C\left(\frac{1}{4\varkappa}\right) \neq 0$. But this follows from \FR{0-199}{(199)} for $\omega = \frac{1}{4\varkappa}$, since the sum on the right belongs to the denominator 1 and hence is $= 1$.

\emph{Lemma} b): Every Gauss sum belonging to the denominator 4 is $\neq 0$.

For let $\mathfrak{a}$ be an odd ideal such that $\mathfrak{a}\mathfrak{d}$ is a number $\varkappa$. Then for every odd integer $\mu$, Lemma a) gives $C\left(\frac{1}{\mu\varkappa}\right) \neq 0$, so by \FR{0-199}{(199)} we also have
\[C\left(\frac{-\gamma^2\varkappa\mu}{4}\right) \neq 0.\]
Now if $\varphi$ is any number of the field such that $\mathfrak{d}\varphi$ has denominator 4, there is an odd integer $\mu$ for which
\[\mathfrak{d}\left(\varphi + \frac{\gamma^2\varkappa\mu}{4}\right) \quad \text{is an integral ideal;}\]
and since
\[C(\varphi) = C\left(\frac{-\gamma^2\varkappa\mu}{4}\right),\]
we also have $C(\varphi) \neq 0$.

Now let $\alpha, \beta$ be odd coprime integers in $k$. \Pg{245}Let
\[\omega = \frac{\mathfrak{b}}{\mathfrak{d}}, \text{ where } \mathfrak{b} \text{ is integral, odd, and coprime to } \alpha\beta \text{}.\]
By \FR{0-169}{(169)} and Theorem \Go{\Here-th-t-155}{155},
\[C\left(\frac{\omega}{\alpha \cdot \beta}\right) = C\left(\frac{\beta\omega}{\alpha}\right) \cdot C\left(\frac{\alpha\omega}{\beta}\right) = \left(\frac{\alpha}{\beta}\right) \left(\frac{\beta}{\alpha}\right) C\left(\frac{\omega}{\alpha}\right) C\left(\frac{\omega}{\beta}\right)\]
\FA{0-203}\[\left(\frac{\alpha}{\beta}\right) \cdot \left(\frac{\beta}{\alpha}\right) = \frac{C\left(\frac{\omega}{\alpha}\right) C\left(\frac{\omega}{\beta}\right)}{C\left(\frac{\omega}{\alpha\beta}\right)}. \tag{203}\]
Now apply Theorem \Go{\Here-th-t-163}{163} to each of these three sums. We have $\mathfrak{b}_1 = 4\mathfrak{b}$ and
\[\frac{C\left(\frac{\omega}{\alpha}\right) \cdot C\left(\frac{\omega}{\beta}\right)}{C\left(\frac{\omega}{\alpha\beta}\right)} = \frac{1}{|\sqrt{N(8\mathfrak{b})}|} \, \frac{C\left(\frac{-\gamma^2\alpha}{4\omega}\right) C\left(\frac{-\gamma^2\beta}{4\omega}\right)}{C\left(\frac{-\gamma^2\alpha\beta}{4\omega}\right)} \cdot e^{\frac{\pi i}{4} S(\operatorname{sgn} \omega\alpha + \operatorname{sgn} \omega\beta - \operatorname{sgn} \omega\alpha\beta)}.\]
Here we again express $\sqrt{N(8\mathfrak{b})}$ as a Gauss sum by taking $\alpha = \beta = 1$ in this equation, which makes the left side 1. Substituting gives
\FA{0-204}\[\frac{C\left(\frac{\omega}{\alpha}\right) C\left(\frac{\omega}{\beta}\right)}{C\left(\frac{\omega}{\alpha\beta}\right)} = v(\alpha, \beta) \frac{C\left(\frac{-\gamma^2\alpha}{4\omega}\right) C\left(\frac{-\gamma^2\beta}{4\omega}\right)}{C\left(\frac{-\gamma^2\alpha\beta}{4\omega}\right) C\left(\frac{-\gamma^2}{4\omega}\right)}, \tag{204}\]
where
\[v(\alpha, \beta) = e^{\frac{\pi i}{4} S(\operatorname{sgn} \omega\alpha + \operatorname{sgn} \omega\beta - \operatorname{sgn} \omega\alpha\beta - \operatorname{sgn} \omega)}\]
is now entirely independent of $\omega$, since for real $\omega, \alpha, \beta$ the expression
\[\operatorname{sgn} \omega\alpha + \operatorname{sgn} \omega\beta - \operatorname{sgn} \omega\alpha\beta - \operatorname{sgn} \omega = -\operatorname{sgn} \omega (\operatorname{sgn} \alpha - 1)(\operatorname{sgn} \beta - 1)\]
is divisible by 4 and consequently
\FA{0-205}\[v(\alpha, \beta) = (-1)^{\sum\limits_{p=1}^{r_1} \frac{\operatorname{sgn} \alpha^{(p)} - 1}{2} \, \frac{\operatorname{sgn} \beta^{(p)} - 1}{2}}. \tag{205}\]
We make the dependence of the right side of \FR{0-204}{(204)} on the auxiliary $\omega$ clearer by splitting each Gauss sum of denominator $4\mathfrak{b}$ into two, of denominators 4 and $\mathfrak{b}$. To do this, express $\gamma$ as the quotient of integral ideals, say
\[\gamma = \frac{\mathfrak{c}}{\mathfrak{d}}, \quad \text{where } (\mathfrak{c}, 4\mathfrak{b}) = 1,\]
and choose an integral auxiliary ideal $\mathfrak{m}$ such \Pg{246}that
\[\mathfrak{b}\mathfrak{m} = \mu \text{ is odd; put} \quad \mu\frac{\gamma^2}{\omega} = \frac{\mathfrak{m}\mathfrak{c}^2}{\mathfrak{d}} = \varkappa.\]
Then by \FR{0-169}{(169)} and Theorem \Go{\Here-th-t-155}{155},
\[C\left(\frac{-\gamma^2\alpha}{4\omega}\right) = C\left(\frac{-\varkappa\alpha}{4\mu}\right) = C\left(\frac{-\varkappa\mu\alpha}{4}\right) \cdot C\left(\frac{-4\varkappa\alpha}{\mu}\right) = \left(\frac{\alpha}{\mathfrak{b}}\right) C\left(\frac{-\varkappa\mu\alpha}{4}\right) C\left(-\frac{4\varkappa}{\mu}\right),\]
and we get three further equations by replacing $\alpha$ here by $1, \beta, \alpha\beta$. Further, $\varkappa\mu = \omega\sigma^2$, where $\sigma = \mathfrak{m}\mathfrak{c}$ is an integer. So in the sums of denominator 4 we may replace $\varkappa\mu$ by $\omega$. Thus from \FR{0-203}{(203)} and \FR{0-204}{(204)} we finally get
\FA{0-206}\[\left(\frac{\alpha}{\beta}\right) \cdot \left(\frac{\beta}{\alpha}\right) = v(\alpha, \beta) \cdot \frac{C\left(\frac{-\omega\alpha}{4}\right) C\left(\frac{-\omega\beta}{4}\right)}{C\left(\frac{-\omega}{4}\right) \cdot C\left(\frac{-\omega\alpha\beta}{4}\right)}, \tag{206}\]
where $\omega$ is now any number of the field for which $\mathfrak{d}\omega$ is integral and odd.

If we assume here that at least one of the two numbers $\alpha, \beta$ is primary, say $\alpha$, then by \FR{0-168}{(168)}
\[C\left(\frac{-\omega\alpha\beta}{4}\right) = C\left(\frac{-\omega\beta}{4}\right); \quad C\left(\frac{-\omega\alpha}{4}\right) = C\left(\frac{-\omega}{4}\right),\]
and from this we get

\AtKey{\Here-th-t-165}\emph{Theorem 165. \textbf{(Quadratic Reciprocity Law):} For two odd coprime integers $\alpha, \beta$, at least one of which is primary, we have}
\[\left(\frac{\alpha}{\beta}\right) \cdot \left(\frac{\beta}{\alpha}\right) = (-1)^{\sum\limits_{p=1}^{r_1} \frac{\operatorname{sgn} \alpha^{(p)} - 1}{2} \cdot \frac{\operatorname{sgn} \beta^{(p)} - 1}{2}}.\]

The unit on the right is certainly $+1$ if at least one of the two numbers $\alpha, \beta$ is totally positive.

From this we can draw a conclusion about the residue characters of certain distinguished numbers. Let $\beta$ be a unit or the square of an odd ideal. In either case, by definition $\left(\frac{\alpha}{\beta}\right) = +1$ for every odd $\alpha$ coprime to it. If we now choose $\alpha$ so that
\[\alpha = \mathfrak{a}\mathfrak{c}^2 \quad \text{and } \alpha \text{ is totally positive and primary},\]
then by Theorem \Go{\Here-th-t-165}{165}\Sic{80}
\[\left(\frac{\beta}{\mathfrak{a}}\right) = \left(\frac{\beta}{\alpha}\right) = \left(\frac{\alpha}{\beta}\right) = +1,\]
that is,

\AtKey{\Here-th-t-166}\Pg{247}\emph{Theorem 166. Every odd ideal $\mathfrak{a}$ that can be made into a totally positive primary number by multiplying it by the square of an ideal has the property}
\[\left(\frac{\varepsilon}{\mathfrak{a}}\right) = +1\]
\emph{for all units and squares of ideals $\varepsilon$ that are coprime to $\mathfrak{a}$.}

We will not prove the converse of this theorem until the next section.

Equation \FR{0-206}{(206)} also gives the value of $\left(\frac{\alpha}{\beta}\right)\left(\frac{\beta}{\alpha}\right)$ in every case where $\alpha$, $\beta$ are odd nonprimary numbers. If, with $\omega$ fixed, we put
\[r(\alpha) = \frac{C\left(\frac{\omega}{4}\alpha\right)}{C\left(\frac{\omega}{4}\right)},\]
then
\[r(\alpha_1) = r(\alpha_2), \quad \text{if } \alpha_1 \equiv \alpha_2 \xi^2 \pmod{4}\]
for some odd $\xi$; and \FR{0-206}{(206)} becomes
\FA{0-207}\[\left(\frac{\alpha}{\beta}\right) \cdot \left(\frac{\beta}{\alpha}\right) = v(\alpha, \beta) \frac{r(\alpha) r(\beta)}{r(\alpha\beta)}, \tag{207}\]
valid for all odd coprime $\alpha$, $\beta$.

The second supplementary theorem concerns the case in which one of the numbers $\alpha$, $\beta$ is no longer odd.

Let the integer $\lambda$ be decomposed into two ideal factors $\mathfrak{l} \cdot \mathfrak{r}$ such that $\mathfrak{r}$ is odd, while $\mathfrak{l}$ has no odd prime factor:
\[\lambda = \mathfrak{l}\mathfrak{r}, \quad (2, \mathfrak{r}) = 1.\]
Let $\alpha$ be an odd number coprime to $\lambda$, and let $\omega = \frac{\mathfrak{b}}{\mathfrak{d}}$, $(\mathfrak{b}, 2\alpha\lambda) = 1$. From the equation
\[C\left(\frac{\lambda\omega}{\alpha}\right) = \left(\frac{\lambda}{\alpha}\right) C\left(\frac{\omega}{\alpha}\right),\]
which holds by Theorem \Go{\Here-th-t-155}{155}, we conclude, using reciprocity \FR{0-199}{(199)}, that
\FA{0-208}\[\left(\frac{\lambda}{\alpha}\right) = \frac{C\left(\frac{\lambda\omega}{\alpha}\right)}{C\left(\frac{\omega}{\alpha}\right)} = \frac{C\left(\frac{-\gamma^2\alpha}{4\omega\lambda}\right)}{C\left(\frac{-\gamma^2\alpha}{4\omega}\right)} \cdot \frac{e^{\frac{\pi i}{4} S(\operatorname{sgn} \lambda\omega\alpha - \operatorname{sgn} \omega\alpha)}}{|\sqrt{N(\lambda)}|}, \tag{208}\]
and in particular for $\alpha = 1$ \Pg{248}that
\FA{0-209}\[1 = \frac{C\left(\frac{-\gamma^2}{4\omega\lambda}\right)}{C\left(\frac{-\gamma^2}{4\omega}\right)} \frac{e^{\frac{\pi i}{4} S(\operatorname{sgn} \lambda\omega - \operatorname{sgn} \omega)}}{|\sqrt{N(\lambda)}|}. \tag{209}\]
Now, as in the preceding proof, since $4\lambda$ and $\mathfrak{b}$ are coprime, we have
\[\begin{aligned} C\left(\frac{-\gamma^2\alpha}{4\omega\lambda}\right) &= C\left(\frac{-\varkappa\mu\alpha}{4\lambda}\right) C\left(\frac{-4\lambda\varkappa\alpha}{\mu}\right) = \left(\frac{\alpha}{\mathfrak{b}}\right) C\left(\frac{-4\lambda\varkappa}{\mu}\right) C\left(\frac{-\varkappa\mu\alpha}{4\lambda}\right), \\ C\left(\frac{-\gamma^2\alpha}{4\omega}\right) &= \phantom{C\left(\frac{-\varkappa\mu\alpha}{4\lambda}\right) C\left(\frac{-4\lambda\varkappa\alpha}{\mu}\right) = {}} \left(\frac{\alpha}{\mathfrak{b}}\right) C\left(\frac{-4\varkappa}{\mu}\right) \; C\left(\frac{-\varkappa\mu\alpha}{4}\right),\end{aligned}\]
and again, taking $\alpha = 1$ and dividing, we get
\[\frac{C\left(\frac{-\gamma^2}{4\omega\lambda}\right)}{C\left(\frac{-\gamma^2}{4\omega}\right)} = \frac{C\left(\frac{-4\lambda\varkappa}{\mu}\right)}{C\left(\frac{-4\varkappa}{\mu}\right)} \cdot \frac{C\left(\frac{-\varkappa\mu}{4\lambda}\right)}{C\left(\frac{-\varkappa\mu}{4}\right)}\]
\FA{0-210}\[\frac{C\left(\frac{-\gamma^2\alpha}{4\omega\lambda}\right)}{C\left(\frac{-\gamma^2\alpha}{4\omega}\right)} = \frac{C\left(\frac{-\gamma^2}{4\omega\lambda}\right)}{C\left(\frac{-\gamma^2}{4\omega}\right)} \cdot \frac{C\left(\frac{-\varkappa\mu\alpha}{4\lambda}\right) C\left(\frac{-\varkappa\mu}{4}\right)}{C\left(\frac{-\varkappa\mu}{4\lambda}\right) C\left(\frac{-\varkappa\mu\alpha}{4}\right)}, \tag{210}\]
where finally we can replace $\varkappa\mu$ by $\omega$. Dividing \FR{0-210}{(210)} by \FR{0-209}{(209)} and using \FR{0-208}{(208)}, we find
\FA{0-211}\[\left(\frac{\lambda}{\alpha}\right) = v(\alpha, \lambda) \cdot \frac{C\left(\frac{-\omega\alpha}{4\lambda}\right) C\left(\frac{-\omega}{4}\right)}{C\left(\frac{-\omega}{4\lambda}\right) C\left(\frac{-\omega\alpha}{4}\right)}. \tag{211}\]
But by \FR{0-169}{(169)} the Gauss sums with denominator $4\lambda = 4\mathfrak{l}\mathfrak{r}$ can again be reduced to sums with denominators $4\mathfrak{l}$ and $\mathfrak{r}$. Now choose auxiliary ideals $\mathfrak{m}$, $\mathfrak{n}$ that are odd and relatively prime to $\mathfrak{r}\alpha$ and for which
\[\lambda_1 = \mathfrak{l}\mathfrak{m}, \quad \varrho = \mathfrak{r}\mathfrak{n}, \quad \sigma = \frac{\lambda_1\varrho}{\lambda} = \mathfrak{m}\mathfrak{n}.\]
Then
\[\begin{gathered} C\left(\frac{-\omega\alpha}{4\lambda}\right) = C\left(\frac{-\omega\sigma\alpha}{4\lambda_1\varrho}\right) = C\left(\frac{-\omega\sigma\varrho\alpha}{4\lambda_1}\right) \cdot C\left(\frac{-4\lambda_1\omega\sigma\alpha}{\varrho}\right) \\ = \left(\frac{\alpha}{\mathfrak{r}}\right) C\left(\frac{-\omega\sigma\varrho\alpha}{4\lambda_1}\right) C\left(\frac{-4\lambda_1\omega\sigma}{\varrho}\right) = \left(\frac{\alpha}{\mathfrak{r}}\right) C\left(\frac{-\omega\varrho^2\alpha}{4\lambda}\right) C\left(\frac{-4\lambda_1\omega\sigma}{\varrho}\right).\end{gathered}\]
Finally, taking $\alpha = 1$ here and putting the results into \FR{0-211}{(211)}, we get
\[\left(\frac{\lambda}{\alpha}\right)\left(\frac{\alpha}{\mathfrak{r}}\right) = v(\alpha, \lambda) \cdot \frac{C\left(\frac{-\omega\varrho^2\alpha}{4\lambda}\right) C\left(\frac{-\omega}{4}\right)}{C\left(\frac{-\omega\varrho^2}{4\lambda}\right) C\left(\frac{-\omega\alpha}{4}\right)}.\]
\Pg{249}Here $\varrho$ is any odd number divisible by $\mathfrak{r}$. These last sums now depend only on the behavior of $\alpha$ mod. $4\mathfrak{l}$. If in particular we choose $\alpha$ to be a quadratic residue mod. $4\mathfrak{l}$, we get

\AtKey{\Here-th-t-167}\emph{Theorem 167. Let $\mathfrak{l}$ be an integral ideal with no odd prime factor and let $\lambda$ be an integer with decomposition $\lambda = \mathfrak{l}\mathfrak{r}$, where $\mathfrak{r}$ is an odd integral ideal. Then}
\[\left(\frac{\lambda}{\alpha}\right)\left(\frac{\alpha}{\mathfrak{r}}\right) = (-1)^{\sum\limits_{p=1}^{r_1} \frac{\operatorname{sgn} \alpha^{(p)} - 1}{2} \frac{\operatorname{sgn} \lambda^{(p)} - 1}{2}}\]
\emph{if the odd number $\alpha$ is a quadratic residue mod. $4\mathfrak{l}$ and coprime to $\lambda$.}

\setcounter{footnote}{0}\PaperStart{61}{§ 60. Relatively quadratic fields and applications to the theory of quadratic residues}
\SecTitle{§~60.}{\Example{96}Relatively quadratic fields and applications to the theory of quadratic residues.}

We now consider the field $K = K(\sqrt{\mu}, k)$ generated over $k$ by the square root of a number $\mu$ in $k$. The theorems of \Go{\Here-40}{§ 39} hold for it with $l = 2$. It is convenient to introduce a residue character that differs a little from the quadratic residue symbol.

Definition: For an arbitrary prime ideal $\mathfrak{p}$ in $k$, set
\[Q(\mu, \mathfrak{p}) = \left\{ \begin{array}{rl} 1, & \text{if } \mathfrak{p} \text{ in } K(\sqrt{\mu}, k) \text{ splits into two distinct factors,} \\ -1, & \text{if } \mathfrak{p} \text{ in } K(\sqrt{\mu}, k) \text{ remains undecomposed,} \\ 0, & \text{if } \mathfrak{p} \text{ in } K(\sqrt{\mu}, k) \text{ becomes the square of a prime ideal}.\end{array}\right.\]
By the results of \Go{\Here-40}{§ 39}, this defines $Q(\mu, \mathfrak{p})$ for every prime ideal when $\mu$ belongs to $k$ but $\sqrt{\mu}$ does not. Moreover,
\FA{0-212}\[Q(\mu, \mathfrak{p}) = \left(\frac{\mu}{\mathfrak{p}}\right), \text{ if } \mathfrak{p} \text{ is odd and does not divide } \mu \text{}. \tag{212}\]
\[Q(\mu\alpha^2, \mathfrak{p}) = Q(\mu, \mathfrak{p}) \text{ for every } \alpha \neq 0 \text{ in } k.\]

Further, for arbitrary integral ideals $\mathfrak{a}(\neq 0)$ in $k$ we set
\FA{0-213}\[Q(\mu, \mathfrak{a}) = Q(\mu, \mathfrak{p}_1)^{a_1} \cdot Q(\mu, \mathfrak{p}_2)^{a_2} \cdots Q(\mu, \mathfrak{p}_m)^{a_m} \tag{213}\]
if $\mathfrak{a}$ has decomposition
\[\mathfrak{a} = \mathfrak{p}_1^{a_1} \ldots \mathfrak{p}_m^{a_m},\]
and for every square $\mu^2$ in $k$ we set
\[Q(\mu^2, \mathfrak{a}) = 1.\]
\Pg{250}So for two integral ideals $\mathfrak{a}$, $\mathfrak{b}$ in $k$ we have
\[Q(\mu, \mathfrak{a}\mathfrak{b}) = Q(\mu, \mathfrak{a}) \cdot Q(\mu, \mathfrak{b}).\]
Finally, for odd $\mathfrak{a}$ coprime to the integers $\mu$ and $\nu$ we have
\[Q(\mu\nu, \mathfrak{a}) = Q(\mu, \mathfrak{a}) \cdot Q(\nu, \mathfrak{a}).\]
In the rational number field this symbol would be superfluous, since there we can always assume that the numbers $\mu$ have been freed of unnecessary square factors. But in other fields, if the class number is even, $\mu$ can still have additional square factors that cannot be avoided.

Using the symbol $Q$ we can express the zeta function of $K$ in terms of that of $k$ and a further series, as we did for the quadratic field in \Go{\Here-50}{§ 49}. For if $\mathfrak{P}$ denotes a prime ideal of $K$, then in the notation of Theorem \Go{\Here-th-t-108}{108} its relative norm with respect to $k$ is given by
\[N_k(\mathfrak{P}) = \mathfrak{p} \quad \text{or} \quad \mathfrak{p}^2, \quad \text{and} \quad N(\mathfrak{P}) = n(\mathfrak{p}) \quad \text{or} \quad n(\mathfrak{p}^2),\]
where $\mathfrak{p}$ is the prime ideal in $k$ divisible by $\mathfrak{P}$. In the infinite product
\[\zeta_K(s) = \prod\limits_{\mathfrak{P}} \frac{1}{1 - N(\mathfrak{P})^{-s}}\]
we select the factors coming from all prime divisors $\mathfrak{P}$ of a fixed $\mathfrak{p}$. For these we have just
\[\prod\limits_{\mathfrak{P}|\mathfrak{p}} (1 - N(\mathfrak{P})^{-s}) = (1 - n(\mathfrak{p})^{-s})(1 - Q(\mu, \mathfrak{p}) n(\mathfrak{p})^{-s}),\]
and hence
\[\begin{gathered} \zeta_K(s) = \zeta_k(s) Z(s) \\ Z(s) = \prod\limits_{\mathfrak{p}} \frac{1}{1 - Q(\mu, \mathfrak{p}) \cdot n(\mathfrak{p})^{-s}} = \sum\limits_{\mathfrak{a}} \frac{Q(\mu, \mathfrak{a})}{n(\mathfrak{a})^s}.\end{gathered}\]

Since by the class number formula of Theorem \Go{\Here-th-t-123}{123}
\[\lim\limits_{s=1} \frac{\zeta_K(s)}{\zeta_k(s)}\]
is a finite, nonzero number, we conclude:

\AtKey{\Here-th-t-168}\emph{Theorem 168.}
\[\lim\limits_{s=1} \log Z(s) \text{ \emph{is finite}}.\]

And from this fact we get the analogue of Theorem \Go{\Here-th-t-147}{147}:

\AtKey{\Here-th-t-169}\Pg{251}\emph{Theorem 169. Let $\mu_1, \mu_2, \ldots \mu_m$ be integers in $k$ such that a product of powers $\mu_1^{x_1} \ldots \mu_m^{x_m}$ is the square of a number in $k$ only if all the exponents $x_1, \ldots, x_m$ are even. Let $c_1, c_2, \ldots, c_m$ be arbitrary values $\pm 1$. Then there are infinitely many prime ideals $\mathfrak{p}$ in $k$ satisfying the $m$ conditions}
\[\left(\frac{\mu_1}{\mathfrak{p}}\right) = c_1, \quad \ldots \quad \left(\frac{\mu_m}{\mathfrak{p}}\right) = c_m.\]

By hypothesis, the square root of each of the $2^m - 1$ products of powers $\mu = \mu_1^{x_1} \ldots \mu_m^{x_m}$ ($x_i = 0$ or $1$, not all $x_i = 0$) defines a relatively quadratic field $K(\sqrt{\mu}, k)$. Now clearly, as in \Go{\Here-50}{§ 49}, for $s > 1$ we have
\[\log \prod\limits_{\mathfrak{p}} \left(1 - \frac{Q(\mu, \mathfrak{p})}{n(\mathfrak{p})^s}\right) = - \sum\limits_{\mathfrak{p}} \frac{Q(\mu, \mathfrak{p})}{n(\mathfrak{p})^s} + \varphi(\mu, s),\]
where $\varphi(\mu, s)$ tends to a finite limit as $s$ approaches $1$. Hence, by Theorem \Go{\Here-th-t-168}{168}, the first sum on the right has the same property. It follows that
\[L(s, \mu) = \sideset{}{'}\sum\limits_{\mathfrak{p}} \left(\frac{\mu}{\mathfrak{p}}\right) \frac{1}{n(\mathfrak{p})^s} \text{ stays finite,}\]
since by \FR{0-212}{(212)} this sum differs from that one in only finitely many terms. Here the prime on the $\sum$ sign is to mean that $\mathfrak{p}$ runs only through the odd prime ideals that do not divide $\mu_1, \mu_2, \ldots, \mu_m$. On the other hand, since $\zeta_k(s)$ becomes infinite as $s \to 1$, we have again
\[L(s, 1) = \sideset{}{'}\sum\limits_{\mathfrak{p}} \frac{1}{n(\mathfrak{p})^s} \to \infty.\]
So in the equation
\[\begin{aligned}{}&\sum\limits_{x_1, \ldots, x_m = 0, 1} c_1^{x_1} \ldots c_m^{x_m} L(s, \mu_1^{x_1} \cdot \mu_2^{x_2} \ldots \mu_m^{x_m}) \\ &= \sideset{}{'}\sum\limits_{\mathfrak{p}} \left(1 + c_1 \left(\frac{\mu_1}{\mathfrak{p}}\right)\right) \cdots \left(1 + c_m \left(\frac{\mu_m}{\mathfrak{p}}\right)\right) \frac{1}{n(\mathfrak{p})^s}\end{aligned}\]
the left side grows without bound as $s \to 1$, since only a single term becomes infinite. But on the right only those terms remain whose $\mathfrak{p}$ satisfy the requirements of our assertion. Consequently there must be infinitely many such $\mathfrak{p}$.

\Pg{252}This existence theorem is the most important tool in proving the converses of Theorems \Go{\Here-th-t-166}{166} and \Go{\Here-th-t-167}{167}, which we will now do.

\setcounter{footnote}{0}\PaperStart{62}{§ 61. Number groups and ideal groups. Singular primary numbers}
\SecTitle{§~61.}{\Example{114}Number groups and \Example{51}ideal groups. \Example{100}Singular primary numbers.}

In what follows we deal with factor groups of Abelian groups that are determined by the squares of their elements. If $\mathfrak{G}$ is an Abelian group and $\mathfrak{U}_2$ the subgroup of squares of all the elements of $\mathfrak{G}$, we will call each of the rows or cosets defined by $\mathfrak{U}_2$ a \textbf{\Example{110}family} of elements of $\mathfrak{G}$. By \Go{\Here-10}{§ 9} the factor group $\mathfrak{G}/\mathfrak{U}_2$ is the group of families. The unit element in the factor group is the \textbf{\Example{46}principal family,} that is, the system of elements of $\mathfrak{U}_2$. The square of every family is the principal family; and if $\mathfrak{G}$ is finite there are exactly $2^e$ distinct families, where $e$ is the basis number of $\mathfrak{G}$ belonging to $2$. The number of independent families, that is, of independent elements of $\mathfrak{G}/\mathfrak{U}_2$, is then $e$.

We now list a number of important groups and families, and constants related to them:

1. The units of $k$ form a group under composition by multiplication. The number of distinct \textbf{families of units} is $2^m$, where $m = \frac{n + r_1}{2}$. For there are $r_1 + r_2 - 1 = m - 1$ fundamental units, and in addition there is a root of unity in $k$ whose square root does not lie in $k$.

2. All the nonzero numbers of $k$ form a group under composition by multiplication. A family of numbers is thus the system of all numbers $\alpha\xi^2$, where $\alpha$ is fixed and $\xi$ runs through all the numbers of $k$. All numbers in the same family have the same \Example{112}sequence of signs, by which we mean, for a number $\omega$ in $k$, the $r_1$ values $\pm 1 : \operatorname{sgn} \omega^{(1)}, \ldots, \operatorname{sgn} \omega^{(r_1)}$. (For $r_1 = 0$ we mean by this the number $+ 1$.) Within the group of all families of numbers, the group of \textbf{totally positive families of numbers} is a subgroup of index $2^{r_1}$. For if $r_1 > 0$, there are clearly numbers $\omega$ in $k$ with any prescribed sequence of signs. Indeed, if $\vartheta$ is a generating number of $k$, the $r_1$ expressions $a_0 + a_1 \vartheta^{(i)} + \cdots + a_{r_1 - 1} \vartheta^{(i) r_1 - 1}$ ($i = 1, \ldots r_1$) take any prescribed set of real values for real $a$, and thus give every combination of signs for rational $a$.

\Pg{253}3. In the group of ideal classes of $k$ there are exactly $\mathbf{2}^e$ \textbf{distinct families of classes,} where $e$ denotes the basis number of the class group belonging to $2$.

4. Those families of numbers whose numbers are squares of ideals in $k$ form a subgroup of the group of all families of numbers. Its order is $2^{m+e}$. For by 3 there are $e$ ideals $\mathfrak{a}_1, \ldots, \mathfrak{a}_e$ that define $e$ independent families of classes and whose squares are principal ideals, say $\mathfrak{a}_i^2 = \alpha_i$ ($i = 1, 2, \ldots, e$). The $e$ numbers $\alpha_1, \ldots, \alpha_e$ define $e$ independent families of numbers. If $\omega$ is a number that is the square of an ideal $\mathfrak{c}$ in $k$, then $\mathfrak{c}$ is equivalent to a product of powers of $\mathfrak{a}_1, \ldots, \mathfrak{a}_e$. Hence, after multiplication by a suitable unit, $\omega$ differs from a product of powers of $\alpha_1, \ldots, \alpha_e$ by a square factor. We call a number in $k$ \textbf{singular} if it is the square of an ideal in $k$. Thus there are $\mathbf{m + e}$ \textbf{independent singular families of numbers.} They are represented by $\alpha_1, \ldots \alpha_e$ and $m$ units from the $m$ independent families.

5. Let $p$ denote the number of independent singular families of numbers that consist of totally positive numbers. So there are $\mathbf{2}^p$ \textbf{singular, totally positive families of numbers.} The numbers in the $2^{m+e}$ singular families of numbers therefore have only $2^{m+e-p}$ distinct sequences of signs.

6. We count two nonzero ideals $\mathfrak{a}$, $\mathfrak{b}$ as belonging to the same \textbf{\Example{14}narrow ideal class}, and call $\mathfrak{a}$ and $\mathfrak{b}$ \textbf{equivalent in the narrow sense,} if $\frac{\mathfrak{a}}{\mathfrak{b}}$ can be set equal to a totally positive number of the field. We again write $\mathfrak{a} \approx \mathfrak{b}$. The narrow classes again form an Abelian group, the narrow class group. The narrow classes containing principal ideals in the wide sense form a subgroup of index $h$. The principal ideals clearly define at most $2^{r_1}$ distinct narrow classes. The narrow class group therefore has order at most $2^{r_1} h$. Let $e_0$ denote the basis number of this narrow class group belonging to $2$. We denote by $\mathfrak{J}_0$ \textbf{the group of narrow families of ideal classes.} Its order is thus $2^{e_0}$. Finding the order of $\mathfrak{J}_0$ in a second way gives the equation
\FA{0-214}\[e_0 = p + r_1 - m. \tag{214}\]
For let $\mathfrak{H}$ denote the subgroup of $\mathfrak{J}_0$ whose families of classes can be represented by principal ideals \Pg{254}(in the wide sense). Then by the general theorems on groups the order of $\mathfrak{J}_0$ equals the order of the factor group $\mathfrak{J}_0/\mathfrak{H}$ multiplied by the order of $\mathfrak{H}$. Now the factor group $\mathfrak{J}_0/\mathfrak{H}$ has order $2^e$. For if $\mathfrak{b}_1, \mathfrak{b}_2, \ldots \mathfrak{b}_e$ are representatives of the $e$ independent families of classes (in the wide sense), the $2^e$ products of powers $\mathfrak{b} = \mathfrak{b}_1^{x_1} \ldots \mathfrak{b}_e^{x_e}$ ($x_i = 0$ or $1$) define exactly $2^e$ distinct cosets in $\mathfrak{J}_0$ with respect to $\mathfrak{H}$. On the other hand, for each ideal $\mathfrak{a}$ there is one of the products $\mathfrak{b}$ and a square of an ideal $\mathfrak{c}^2$ such that $\mathfrak{a} \sim \mathfrak{b}\mathfrak{c}^2$, so that for some number $\alpha$ we have $\mathfrak{a} = \alpha\mathfrak{b}\mathfrak{c}^2$. The family to which $\mathfrak{a}$ belongs therefore differs from the family to which $\mathfrak{b}$ belongs by the family of $\alpha$, that is, by a family from the group $\mathfrak{H}$. So the order of $\mathfrak{J}_0/\mathfrak{H}$ is $2^e$.

Now a principal ideal $(\gamma)$ belongs to the unit element of $\mathfrak{J}_0$ if and only if $(\gamma)$ is equivalent in the narrow sense to a square of an ideal, that is, if $\gamma$ equals a totally positive number multiplied by a singular number, or in other words, if $\gamma$ can be made totally positive by multiplying it by a singular number. By 5, exactly $2^{m+e-p}$ of the $2^{r_1}$ sequences of signs possible for $\gamma$ are realized by singular numbers, so the principal ideals define exactly $2^{r_1-(m+e-p)}$ distinct narrow families of ideal classes. This is therefore the order of $\mathfrak{H}$. This proves \FR{0-214}{(214)}.

7. Among the odd residue classes mod. $4$ there are exactly $\mathbf{2}^n$ \textbf{distinct families of residue classes mod. 4}. For $\xi^2 \equiv 1 \pmod{4}$ implies $\xi \equiv 1 \pmod{2}$, $\xi = 1 + 2\omega$ with $\omega$ an integer. Among these numbers there are $N(2) = 2^n$ incongruent mod. $4$.

8. We count two numbers $\alpha$, $\beta$ as belonging to the same \textbf{\Example{15}narrow residue class mod.} $\mathfrak{a}$ if $\alpha \equiv \beta \pmod{\mathfrak{a}}$ and $\frac{\alpha}{\beta}$ is totally positive. But in each residue class mod. $\mathfrak{a}$ there are clearly numbers $\alpha$ whose $r_1$ conjugates have the same signs as those of any given integer $\omega$. For $\alpha + x |N(\mathfrak{a})| \omega$ belongs to the same residue class mod. $\mathfrak{a}$ as $\alpha$ for every rational integer $x$, and for all sufficiently large $x$ it has the desired signs. So each residue class mod. $\mathfrak{a}$ splits into exactly $2^{r_1}$ narrow residue classes mod. $\mathfrak{a}$. In particular, there are therefore $\mathbf{2}^{n+r_1}$ \textbf{distinct narrow families of residue classes mod. 4.}

9. Let $\mathfrak{l}$ be a prime factor of $2$. Among the odd residue classes mod. $4\mathfrak{l}$ there are $\mathbf{2}^{n+1}$ \textbf{distinct families of residue classes mod.} $\mathbf{4}\mathfrak{l}$. For $\xi^2 \equiv 1 \pmod{4\mathfrak{l}}$ implies $\xi = 1 + 2\omega$ with $\omega$ an integer, and the condition $\omega(\omega + 1) \equiv 0 \pmod{\mathfrak{l}}$ on $\omega$. So $\omega \equiv 0$ or $1$ \Pg{255}$\pmod{\mathfrak{l}}$, which gives exactly $2N(2) = 2^{n+1}$ numbers $\xi$ incongruent modulo $4\mathfrak{l}$. Correspondingly, there are $2^{n+r_1+1}$ distinct narrow families of residue classes mod. $4\mathfrak{l}$.

10. The numbers of chief interest are the singular numbers that are also primary without being squares. Such numbers are called \textbf{singular primary numbers}. By Theorem \Go{\Here-th-t-120}{120} the singular primary numbers $\omega$ give those fields $K(\sqrt{\omega}, k)$ that have relative discriminant $1$ with respect to $k$. Suppose there are $q$ \textbf{independent families of singular primary numbers}. Then by 4 we have $q \leq m + e$. So the $2^{m+e}$ distinct singular families of numbers define $2^{m+e-q}$ distinct families of residue classes mod. $4$, since exactly $2^q$ of these families of numbers are primary, that is, belong to the principal family of residue classes mod. $4$.

11. Similarly, let $q_0$ denote \textbf{the number of independent families of singular primary numbers that are totally positive.} So the $2^{m+e}$ distinct singular families of numbers define only $2^{m+e-q_0}$ distinct narrow families of residue classes mod. $4$, since the singular families of numbers define the same narrow family of residue classes mod. $4$ in groups of $2^{q_0}$.

12. Finally, Theorem \Go{\Here-th-t-166}{166} leads us to a new division of all odd ideals into classes modulo $4$. Two odd integral ideals are counted as belonging to the same \textbf{“ideal class mod. $\mathbf{4}$”} if there is a square of an ideal $\mathfrak{c}^2$ in $k$ such that $\mathfrak{a} \sim \mathfrak{b}\mathfrak{c}^2$, and the integers $\alpha, \beta$ can be chosen so that $\alpha\mathfrak{a} = \beta\mathfrak{b}\mathfrak{c}^2$ and $\alpha \equiv \beta \equiv 1 \pmod{4}$. The composition of these classes defined by multiplication of ideals gives the \textbf{“class group mod. $\mathbf{4}$”;} we denote it by $\mathfrak{B}$.

To find the order of $\mathfrak{B}$, we introduce the subgroup $\mathfrak{H}$ of those classes of $\mathfrak{B}$ that can be represented by odd integral principal ideals. By the general theorems on groups, the order of $\mathfrak{B}$ is then the order of $\mathfrak{H}$ multiplied by the order of the factor group $\mathfrak{B}/\mathfrak{H}$. Now this factor group has order $2^e$. For if $\mathfrak{b}_1, \ldots, \mathfrak{b}_e$ are odd representatives of the $e$ independent families of ideal classes, the $2^e$ products of powers $\mathfrak{b}_1^{x_1} \ldots \mathfrak{b}_e^{x_e} = \mathfrak{b}$ ($x_i = 0$ or $1$) define exactly $2^e$ distinct cosets in $\mathfrak{B}$ with respect to $\mathfrak{H}$. And for each odd ideal $\mathfrak{a}$ there is one of these products $\mathfrak{b}$ and a square of an odd ideal $\mathfrak{c}^2$ such that $\mathfrak{a} \sim \mathfrak{b}\mathfrak{c}^2$, so that for odd numbers $\alpha, \beta$ we have $\alpha\mathfrak{a} = \beta\mathfrak{b}\mathfrak{c}^2$. By multiplying both sides by the same number we can arrange \Pg{256}that $\alpha \equiv 1 \pmod{4}$, so $\mathfrak{a}$ and $\beta\mathfrak{b}$ belong to the same ideal class mod. $4$. But $\beta\mathfrak{b}$ and $\mathfrak{b}$ differ only by an ideal from $\mathfrak{H}$, so every coset in $\mathfrak{B}$ is also represented by one of the $\mathfrak{b}$. Thus $\mathfrak{B}/\mathfrak{H}$ really does have order $2^e$.

To find the order of $\mathfrak{H}$, we note that two odd integers $\gamma_1, \gamma_2$ certainly define principal ideals $(\gamma_1)$ and $(\gamma_2)$ in the same ideal class mod. $4$ if $\gamma_1$ and $\gamma_2$ belong to the same family of residue classes mod. $4$. The ideal class mod. $4$ to which the ideal $(1)$ belongs consists of all the odd ideals $(\gamma)$ for which $\gamma$ is congruent to a singular number mod. $4$. But by 10 the singular numbers define exactly $2^{m+e-q}$ distinct families of residue classes mod. $4$. Consequently the $2^n$ families of residue classes mod. $4$ belong in groups of $2^{m+e-q}$ to the same ideal class mod. $4$. The order of $\mathfrak{H}$ is therefore $2^{n-(m+e-q)}$. This shows that
\[\textbf{the order of } \mathfrak{B} \textbf{ is } \mathbf{2}^{n-m+q} = \mathbf{2}^{m-r_1+q}.\]

13. If $r_1 > 0$, we define in the same way the group $\mathfrak{B}_0$ of \textbf{“narrow ideal classes mod. $\mathbf{4}$”.} We count two odd ideals $\mathfrak{a}, \mathfrak{b}$ as belonging to the same narrow ideal class mod. $4$ if there is a square of an ideal $\mathfrak{c}^2$ such that $\mathfrak{a} \sim \mathfrak{b}\mathfrak{c}^2$, and the numbers $\alpha, \beta$ can be chosen so that $\alpha\mathfrak{a} = \beta\mathfrak{b}\mathfrak{c}^2$, $\alpha \equiv \beta \equiv 1 \pmod{4}$, and $\alpha$ and $\beta$ are moreover totally positive.

The order of $\mathfrak{B}_0$ is found much as that of $\mathfrak{B}$ was. If $\mathfrak{H}_0$ is the subgroup of $\mathfrak{B}_0$ represented by the odd principal ideals, then the order of $\mathfrak{B}_0/\mathfrak{H}_0$ is again $2^e$. But by 11 the order of $\mathfrak{H}_0$ is $2^{n+r_1-(m+e-q_0)}$, because among the $2^{n+r_1}$ narrow families of residue classes mod. $4$, groups of $2^{m+e-q_0}$ differ from one another by a singular family of numbers.

Hence
\[\textbf{the order of } \mathfrak{B}_0 \textbf{ is } \mathbf{2}^{n+r_1-m+q_0} = \mathbf{2}^{m+q_0}.\]

\setcounter{footnote}{0}\PaperStart{63}{§ 62. The existence of singular primary numbers and the supplementary theorems to the reciprocity law}
\SecTitle{§~62.}{The existence of singular primary numbers and the supplementary theorems to the reciprocity law.}

We now find $q$ and $q_0$ by a very simple count.

\emph{Lemma} a). We have $q_0 \leq e$ and $q \leq e_0$.

Indeed, let $q_0$ independent totally positive singular primary numbers $\omega_1, \omega_2, \ldots \omega_{q_0}$ be given, and consider the $q_0$ functions
\Pg{257}\[\chi_i(\mathfrak{a}) = Q(\omega_i, \mathfrak{a}), \quad i = 1, \ldots q_0\]
of the odd ideal $\mathfrak{a}$. They depend only on the family of ideal classes to which $\mathfrak{a}$ belongs. For if $\mathfrak{a} \sim \mathfrak{b}\mathfrak{c}^2$ with $\mathfrak{a}, \mathfrak{b}, \mathfrak{c}$ odd, and the odd numbers $\alpha, \beta$ are chosen so that $\alpha\mathfrak{a} = \beta\mathfrak{b}\mathfrak{c}^2$, then, assuming $\omega_i$ coprime to $\alpha\mathfrak{a}$, we have
\[\chi_i(\alpha\mathfrak{a}) = \chi_i(\beta\mathfrak{b}\mathfrak{c}^2) = \left(\frac{\omega_i}{\alpha\mathfrak{a}}\right) = \left(\frac{\omega_i}{\beta\mathfrak{b}\mathfrak{c}^2}\right) = \left(\frac{\omega_i}{\beta\mathfrak{b}}\right).\]
But for every integer $\gamma$ coprime to $2\omega_i$, the reciprocity law gives
\[\left(\frac{\omega_i}{\gamma}\right) = \left(\frac{\gamma}{\omega_i}\right),\]
since $\omega_i$ is primary and totally positive. The last symbol is $+1$, however, because $\omega_i$ is singular. So it follows that indeed
\[\chi_i(\mathfrak{a}) = \left(\frac{\omega_i}{\mathfrak{a}}\right) = \left(\frac{\omega_i}{\mathfrak{b}}\right) = \chi_i(\mathfrak{b}), \quad \text{if} \quad \mathfrak{a} \sim \mathfrak{b}\mathfrak{c}^2.\]
Further, since $\chi_i(\mathfrak{a}_1 \cdot \mathfrak{a}_2) = \chi_i(\mathfrak{a}_1) \cdot \chi_i(\mathfrak{a}_2)$, the $q_0$ functions $\chi_i(\mathfrak{a})$ are, by \Go{\Here-11}{§ 10}, group characters of the group of families of ideal classes. By Theorem \Go{\Here-th-t-169}{169} they are also independent characters. On the other hand, by Theorem \Go{\Here-th-t-33}{33} the group of families of ideal classes, having order $2^e$, has exactly $e$ independent characters, so $q_0 \leq e$.

In the same way, taking equivalence in the narrow sense as our basis, we prove the relation $q \leq e_0$.

\emph{Lemma} b): Let $\varepsilon_1, \ldots \varepsilon_{m+e}$ be $m + e$ independent singular numbers. Then the $m + e$ functions
\[Q(\varepsilon_i, \mathfrak{a}) \qquad (i = 1, 2, \ldots m + e)\]
of the odd ideal $\mathfrak{a}$ form a system of independent group characters of the group $\mathfrak{B}_0$.

That these functions are group characters of $\mathfrak{B}_0$ again follows from Theorem \Go{\Here-th-t-165}{165}. That they are independent follows from Theorem \Go{\Here-th-t-169}{169}.

By the general theorems on groups of \Go{\Here-11}{§ 10}, we therefore have
\[m + e \leq m + q_0,\]
because by 13 the order of $\mathfrak{B}_0$ is $2^{m + q_0}$\Sic{83}. So $q_0 \geq e$, and by Lemma a) we thus have $q_0 = e$. This proves the following two theorems:

\AtKey{\Here-th-t-170}\emph{Theorem 170. There are exactly $e$ independent singular primary numbers, say $\omega_1, \ldots \omega_e$, that are totally positive. Here $e$ is the basis number belonging to $2$ of the group of wide ideal classes of the field. The $e$ characters $Q(\omega_i, \mathfrak{a})$ form the complete system of characters of the group of families of classes.}

\AtKey{\Here-th-t-171}\Pg{258}\emph{Theorem 171. For an odd ideal $\mathfrak{a}$ to be made into a totally positive and primary number of the field by multiplying it by the square of an ideal, it is necessary and sufficient that the conditions}
\[Q(\varepsilon, \mathfrak{a}) = +1\]
\emph{hold for every singular number $\varepsilon$.}

In the same way, by considering the group $\mathfrak{B}$ instead of $\mathfrak{B}_0$, we get:

\emph{Lemma} c): Let $\varepsilon_1, \ldots \varepsilon_p$ be the $p = e_0 + m - r_1$ independent totally positive singular numbers. Then the $p$ functions $Q(\varepsilon_i, \mathfrak{a})$ $(i = 1, \ldots p)$ for odd $\mathfrak{a}$ form a system of independent group characters of the group $\mathfrak{B}$.

From this, since $\mathfrak{B}$ has order $2^{m-r_1+q}$, we again get
\[\begin{gathered} m - r_1 + q \geq p = m - r_1 + e_0 \\ e_0 \leq q,\end{gathered}\]
so $e_0 = q$ by Lemma a), and therefore $\mathfrak{B}$ has order $2^p$. This proves:

\AtKey{\Here-th-t-172}\emph{Theorem 172. There are exactly $e_0$ independent singular primary numbers, say $\omega_1, \ldots \omega_{e_0}$. Here $e_0$ is the basis number belonging to $2$ of the group of narrow ideal classes of the field. The $e_0$ characters $Q(\omega_i, \mathfrak{a})$ for odd $\mathfrak{a}$ form the complete system of characters of the group of narrow families of classes.}

\AtKey{\Here-th-t-173}\emph{Theorem 173. For an odd ideal $\mathfrak{a}$ to be made into a primary number of the field by multiplying it by the square of an ideal, it is necessary and sufficient that the conditions}
\[Q(\varepsilon, \mathfrak{a}) = +1\]
\emph{hold for every totally positive singular number $\varepsilon$.}

Theorems \Go{\Here-th-t-171}{171} and \Go{\Here-th-t-173}{173} are usually called the \textbf{first supplementary theorem}.

In much the same way we reach the converse of Theorem \Go{\Here-th-t-167}{167}, which concerns the residue character for moduli that are not odd. We call an odd integer $\alpha$ \textbf{\Example{49}hyperprimary with respect to $\mathfrak{l}$}, where $\mathfrak{l}$ denotes a prime factor of $2$, if $\alpha \equiv \xi^2 \pmod{4\mathfrak{l}}$ is satisfied by a number $\xi$ in $k$. So the numbers hyperprimary with respect to $\mathfrak{l}$ define the principal family of residue classes mod. $4\mathfrak{l}$. By No. 9 of the \Go{\Here-62}{preceding section} there are $2^{n+1}$ distinct families mod. $4\mathfrak{l}$, but only $2^n$ distinct families mod. $4$, so each family mod. $4$ contains exactly two distinct families mod. $4\mathfrak{l}$. Thus the primary numbers define exactly two distinct families \Pg{259}of residue classes mod. $4\mathfrak{l}$. Let them be denoted by $R_1$ and $R_2$, with $R_1$ chosen as the principal family mod. $4\mathfrak{l}$.

\AtKey{\Here-th-t-174}\emph{Theorem 174. If the prime ideal $\mathfrak{l}$ dividing 2 belongs to the principal family of classes in the narrow sense, then all $e_0$ independent singular primary numbers are also hyperprimary with respect to $\mathfrak{l}$. Otherwise only $e_0 - 1$ independent singular primary numbers are also hyperprimary with respect to $\mathfrak{l}$.}

\emph{Proof}: Choose the odd ideal $\mathfrak{c}$ so that $\mathfrak{l}\mathfrak{c}^2 = \lambda$ is a totally positive number, which is possible in the first of the cases in Theorem \Go{\Here-th-t-174}{174}. By Theorem \Go{\Here-th-t-167}{167}, for every odd number $\alpha$, assumed for now to be coprime to $\mathfrak{l}\mathfrak{c}$, we have
\[\left(\frac{\lambda}{\alpha}\right) = \left(\frac{\lambda}{\alpha}\right)\left(\frac{\alpha}{\mathfrak{c}^2}\right) = + 1\]
if $\alpha$ belongs to the family $R_1$. Now consider the function $\left(\frac{\lambda}{\alpha}\right) = Q(\lambda, \alpha)$ only for primary numbers $\alpha$. Then $Q(\lambda, \alpha_1) = Q(\lambda, \alpha_2)$ if $\alpha_1$ and $\alpha_2$ belong to the same family $R_1$ or $R_2$, and further $Q(\lambda, \alpha_1 \alpha_2) = Q(\lambda, \alpha_1) \cdot Q(\lambda, \alpha_2)$. So $Q(\lambda, \alpha)$ is a group character of the group of order two formed by the elements $R_1$, $R_2$, where $R_2^2 = R_1$. But this character is not the principal character. For by Theorem \Go{\Here-th-t-169}{169} there are infinitely many prime ideals $\mathfrak{p}$ for which $\left(\frac{\lambda}{\mathfrak{p}}\right) = - 1$, while the characters $Q(\varepsilon, \mathfrak{p})$ are $+ 1$ for each of the $p$ independent totally positive squares of ideals $\varepsilon$. By Theorem \Go{\Here-th-t-173}{173} we can then make $\mathfrak{p}$ into a primary number by multiplying it by a suitable $\mathfrak{m}^2$, say $\alpha = \mathfrak{p}\mathfrak{m}^2$. Then $Q(\lambda, \alpha) = \left(\frac{\lambda}{\mathfrak{p}}\right) = - 1$. Consequently $Q(\lambda, \alpha)$ is the unique nonprincipal group character of the group $(R_1, R_2)$. So it is $= 1$ if and only if the primary number $\alpha$ belongs to $R_1$, that is, if $\alpha$ is also hyperprimary with respect to $\mathfrak{l}$. Now for every singular primary number $\omega$ we have $Q(\lambda, \omega) = + 1$, so all odd singular primary numbers are also hyperprimary with respect to $\mathfrak{l}$.

Second, if $\mathfrak{l}$ does not belong to the narrow principal family of classes, choose an odd ideal $\mathfrak{r}$ so that $\lambda = \mathfrak{l} \cdot \mathfrak{r}$ is a totally positive number. Since $\mathfrak{r}$ does not belong to the narrow principal family of classes either, Theorem \Go{\Here-th-t-172}{172} tells us that among the $e_0$ singular primary numbers there are exactly $e_0 - 1$ independent ones, say $\omega_2, \ldots \omega_{e_0}$, such that $Q(\omega_i, \mathfrak{r}) = + 1$ for $i = 2, 3, \ldots e_0$, and one independent of them, $\omega_1$, for which $Q(\omega_1, \mathfrak{r}) = - 1$. This $\omega_1$ is certainly not hyperprimary with respect to $\mathfrak{l}$, for otherwise Theorem \Go{\Here-th-t-167}{167} would \Pg{260}give
\[\left(\frac{\omega_1}{\mathfrak{r}}\right) = \left(\frac{\lambda}{\omega_1}\right) \cdot \left(\frac{\omega_1}{\mathfrak{r}}\right) = + 1,\]
while by the definition of $\omega_1$ the product is $- 1$. So $\omega_1$ belongs to the family $R_2$ mod. $4\mathfrak{l}$. Hence every primary number belongs to the family of $\omega_1$ or $\omega_1^2$ mod. $4\mathfrak{l}$. Now if the odd numbers $\alpha$ and $\beta$ belong to the same family mod. $4\mathfrak{l}$, then, on setting $\chi(\alpha) = \left(\frac{\lambda}{\alpha}\right)\left(\frac{\alpha}{\mathfrak{r}}\right)$, we have
\[\chi(\alpha) \cdot \chi(\beta) = \chi(\alpha\beta) = 1, \quad \text{because } \alpha\beta \text{ is hyperprimary mod. } \mathfrak{l},\]
that is,
\[\chi(\alpha) = \chi(\beta).\]
So none of the numbers $\omega_2, \ldots, \omega_{e_0}$ can belong to the family $R_2$ represented by $\omega_1$, for otherwise we would have $\chi(\omega_2) = - 1$, whereas by the definition of $\omega_2$ it is 1. Hence $\omega_2, \ldots, \omega_{e_0}$ are hyperprimary with respect to $\mathfrak{l}$, and $\omega_1$ is not. This proves Theorem \Go{\Here-th-t-174}{174}.

\AtKey{\Here-th-t-175}\emph{Theorem 175. Let $\lambda = \mathfrak{l} \cdot \mathfrak{r}$ be a totally positive number, $\mathfrak{r}$ an odd ideal, and $\mathfrak{l}$ a prime factor of 2. For a primary integer $\alpha$ coprime to $\lambda$ to be hyperprimary with respect to $\mathfrak{l}$, it is necessary and sufficient that}
\[\chi(\alpha) = \left(\frac{\lambda}{\alpha}\right)\left(\frac{\alpha}{\mathfrak{r}}\right) = + 1.\]

Theorem \Go{\Here-th-t-167}{167} says that the condition is necessary. The proof of the preceding theorem shows it is sufficient as follows. First suppose $\mathfrak{l}$ is equivalent in the narrow sense to a square of an ideal. Then we can find integers $\beta$, $\varrho$, $\lambda_0$\Sic{85}, with $\beta$ odd and coprime to $\alpha\mathfrak{r}$, such that
\[\lambda\beta^2 = \lambda_0\varrho, \quad \lambda_0 = \mathfrak{l} \cdot \mathfrak{r}_1^2, \quad \varrho = \mathfrak{r}\mathfrak{r}_1^2, \quad \lambda_0, \varrho \text{ are totally positive}.\]
Then
\[\chi(\alpha) = \left(\frac{\lambda\beta^2}{\alpha}\right)\left(\frac{\alpha}{\mathfrak{r}}\right) = \left(\frac{\lambda_0\varrho}{\alpha}\right)\left(\frac{\alpha}{\mathfrak{r}}\right) = \left(\frac{\lambda_0}{\alpha}\right)\left(\frac{\alpha}{\varrho}\right)\left(\frac{\alpha}{\mathfrak{r}}\right) = \left(\frac{\lambda_0}{\alpha}\right),\]
and $\left(\frac{\lambda_0}{\alpha}\right) = + 1$ is the necessary and sufficient condition, as was shown above, for the primary number $\alpha$ to be hyperprimary as well.

But if $\mathfrak{l}$ does not lie in the narrow principal family of classes, there is a singular primary number\Sic{86} $\omega_1$ for which $\left(\frac{\omega_1}{\mathfrak{r}}\right) = - 1$; and $1$, $\omega_1$ also represent the two distinct families of residue classes mod. $4\mathfrak{l}$ that arise from primary numbers. If $\alpha$ and $\omega_1^a$ ($a = 0$ or $1$) belong to the same family mod. $4\mathfrak{l}$, then by Theorem \Go{\Here-th-t-167}{167}\Sic{87}, $\chi(\alpha) = \chi(\omega_1^a) = (- 1)^a$, so $\chi(\alpha) = + 1$ if $\alpha$ is hyperprimary with respect to $\mathfrak{l}$, and $- 1$ otherwise.

Theorem \Go{\Here-th-t-175}{175} is called the \textbf{second supplementary theorem}.

\setcounter{footnote}{0}\PaperStart{64}{§ 63. A property of the different of a field. The Hilbert class fields of relative degree 2}
\SecTitle{\Pg{261}§~63.}{A property of the different of a field. The Hilbert class fields of relative degree 2.}

To close, we will give two applications of the reciprocity law. The first concerns the ideal class to which the different $\mathfrak{d}$ of the field belongs.

\AtKey{\Here-th-t-176}\emph{Theorem 176. The different $\mathfrak{d}$ of the field $k$ is always equivalent to the square of an ideal in $k$.}

If we choose an integer $\omega$ in $k$ divisible by $\mathfrak{d}$ with decomposition
\[\omega = \mathfrak{a}\mathfrak{d}, \qquad \mathfrak{a} \text{ odd},\]
then by Theorem \Go{\Here-th-t-170}{170} all we need to prove is that for every totally positive singular primary number $\varepsilon$ the residue symbol $\left(\frac{\varepsilon}{\mathfrak{a}}\right) = + 1$ when $(\varepsilon, \mathfrak{a}) = 1$.

For this we go back to formula \FR{0-199}{(199)} for Gauss sums and use Theorem \Go{\Here-th-t-156}{156}, which gives the value of a sum belonging to a square denominator. The sum $C\left(\frac{\varepsilon}{4\omega}\right)$, with $(\varepsilon, \mathfrak{a}) = 1$, belongs to the denominator $4\mathfrak{a}$. By \FR{0-169}{(169)} we split it into a sum of denominator $4$ and one of denominator $\mathfrak{a}$ by introducing an odd auxiliary ideal $\mathfrak{c}$ such that
\[\mathfrak{a}\mathfrak{c} = \text{a number } \alpha, \quad \gamma = \frac{\alpha}{\omega} = \frac{\mathfrak{c}}{\mathfrak{d}}.\]
Then by \FR{0-169}{(169)}
\[C\left(\frac{\varepsilon}{4\omega}\right) = C\left(\frac{\varepsilon\gamma}{4\alpha}\right) = C\left(\frac{4\varepsilon\gamma}{\alpha}\right) C\left(\frac{\alpha\varepsilon\gamma}{4}\right),\]
and if $\varepsilon$ is primary, the right side is
\[= \left(\frac{\varepsilon}{\mathfrak{a}}\right) C\left(\frac{\gamma}{\alpha}\right) C\left(\frac{\alpha\gamma}{4}\right).\]
In particular, for $\varepsilon = 1$ we get
\[C\left(\frac{1}{4\omega}\right) = C\left(\frac{\gamma}{\alpha}\right) C\left(\frac{\alpha\gamma}{4}\right),\]
and consequently
\FA{0-215}\[\left(\frac{\varepsilon}{\mathfrak{a}}\right) = \frac{C\left(\frac{\varepsilon}{4\omega}\right)}{C\left(\frac{1}{4\omega}\right)}. \tag{215}\]
We now apply the reciprocity formula \FR{0-199}{(199)} to the last sums. \Pg{262}This turns them into sums of denominator $\varepsilon$, which can be evaluated directly by Theorem \Go{\Here-th-t-156}{156}.

We get
\[\frac{C\left(\frac{\varepsilon}{4\omega}\right)}{\left|\sqrt{N(4\mathfrak{a})}\right|} = \left|\sqrt{N\left(\frac{2}{\varepsilon}\right)}\right| e^{\frac{\pi i}{4} S(\operatorname{sgn} \omega\varepsilon)} C\left(\frac{- \gamma^2\omega}{\varepsilon}\right).\]
Likewise,
\[\frac{C\left(\frac{1}{4\omega}\right)}{\left|\sqrt{N(4\mathfrak{a})}\right|} = \left|\sqrt{N(2)}\right| e^{\frac{\pi i}{4} S(\operatorname{sgn} \omega)},\]
so from \FR{0-215}{(215)} we get
\[\left(\frac{\varepsilon}{\mathfrak{a}}\right) = e^{\frac{\pi i}{4} S(\operatorname{sgn} \omega\varepsilon - \operatorname{sgn} \omega)} \cdot \frac{C\left(\frac{- \gamma^2\omega}{\varepsilon}\right)}{\left|\sqrt{N(\varepsilon)}\right|},\]
valid for every primary number $\varepsilon$ coprime to $\mathfrak{a}$. If we now assume that $\varepsilon$ is also a singular number, Theorem \Go{\Here-th-t-156}{156} gives the value $\left|\sqrt{N(\varepsilon)}\right|$ for the sum $C\left(\frac{- \gamma^2\omega}{\varepsilon}\right)$, and consequently
\[\left(\frac{\varepsilon}{\mathfrak{a}}\right) = e^{\frac{\pi i}{4} S(\operatorname{sgn} \omega\varepsilon - \operatorname{sgn} \omega)}, \quad \text{if } \omega = \mathfrak{a}\mathfrak{d}, \mathfrak{a} \text{ odd}\]
and $\varepsilon$ is a singular primary number, $(\varepsilon, \mathfrak{a}) = 1$.

Finally, if $\varepsilon$ is also totally positive, it follows that $\left(\frac{\varepsilon}{\mathfrak{a}}\right) = + 1$, and from this, by Theorem \Go{\Here-th-t-170}{170}, that $\mathfrak{a}$, and hence the different $\mathfrak{d}$, belongs to the principal family of classes.

Since the differents of relative fields combine as in Theorem \Go{\Here-th-t-111}{111}, what we have just proved also gives:

The relative different $\mathfrak{D}_k$ of a field $K$ with respect to a subfield $k$ is always equivalent to a square of an ideal in $K$.

Further, since the relative norm of $\mathfrak{D}_k$ is the relative discriminant of $K$ with respect to $k$, the latter is also equivalent to a square in $k$. And this proves:

\AtKey{\Here-th-t-177}\emph{Theorem 177. If the ideal $\mathfrak{d}_k$ in $k$ is the relative discriminant of a field with respect to $k$, then $\mathfrak{d}_k$ is equivalent to a square in $k$.}

As a second application of the reciprocity laws, we will study the Hilbert class fields of $k$ of relative degree 2. Following Hilbert, we call a field \textbf{\Example{109}unramified} with respect to $k$ if its relative discriminant is 1. The unramified fields that arise by adjoining to $k$ the square root of a number in $k$ can be specified. For by Theorem \Go{\Here-th-t-120}{120} they arise by adjoining the square root of a singular primary \Pg{263}number in $k$. But by Theorem \Go{\Here-th-t-172}{172} the number of distinct families of singular primary numbers in $k$ is $2^{e_0} - 1$ (squares, of course, do not count as singular primary numbers). So we have

\AtKey{\Here-th-t-178}\emph{Theorem 178. Relative to $k$ there are exactly $2^{e_0} - 1$ distinct unramified fields of relative degree 2.}

These fields are thus related to the ideal classes of $k$. If the narrow class number in $k$ is odd, there are no unramified fields of relative degree 2 at all.

The connection with the ideal classes comes out more clearly in the statement of the decomposition laws.

\AtKey{\Here-th-t-179}\emph{Theorem 179. Let $\omega$ be a singular primary number. Then in the group of the $h_0$ narrow ideal classes there is a subgroup $\mathfrak{G}(\omega)$ of order $\frac{h_0}{2}$ such that a prime ideal $\mathfrak{p}$ splits in the field $K(\sqrt{\omega}, k)$ if and only if $\mathfrak{p}$ belongs to $\mathfrak{G}(\omega)$.}

For by Theorem \Go{\Here-th-t-172}{172} the set of all odd ideals $\mathfrak{r}$ for which $Q(\omega, \mathfrak{r}) = +1$ defines a subgroup of order $2^{e_0-1}$ in the group of narrow families of classes. Since each family of classes consists of $\frac{h_0}{2^{e_0}}$ narrow classes, the odd ideals $\mathfrak{r}$ with $Q(\omega, \mathfrak{r}) = +1$ are precisely the odd ideals that lie in the $\frac{h_0}{2}$ narrow classes of this group $\mathfrak{G}(\omega)$.

But this also holds for the prime ideals $\mathfrak{l}$ dividing 2. For by Theorem \Go{\Here-th-t-119}{119} the decomposition symbol $Q(\omega, \mathfrak{l})$ defined in \Go{\Here-61}{§ 60} is $= +1$ if the odd number $\omega$ is congruent to the square of a number of $k$ mod. $\mathfrak{l}^{2c+1}$, where $\mathfrak{l}^c$ is the highest power of $\mathfrak{l}$ dividing 2. Otherwise, for odd $\omega$, we have $Q(\omega, \mathfrak{l}) = -1$. Now $\omega$ is primary, and $\mathfrak{l}^{2c+1}$ and $\frac{4}{\mathfrak{l}^{2c}}$ are coprime, so $Q(\omega, \mathfrak{l})$ $= +1$ if and only if $\omega$ is a quadratic residue mod. $4\mathfrak{l}$. But by Theorem \Go{\Here-th-t-175}{175} this is indeed determined solely by the ideal class to which $\mathfrak{l}$ belongs. For if $\lambda = \mathfrak{l} \cdot \mathfrak{r}$ is totally positive and $\mathfrak{r}$ is odd, then $\omega$ is hyperprimary with respect to $\mathfrak{l}$ if and only if $\left(\frac{\omega}{\mathfrak{r}}\right) = +1$.

Because of this close connection with the ideal classes, the fields $K(\sqrt{\omega}, k)$ are called \textbf{class fields} of $k$.

In the way we have developed the theory of the relatively quadratic field, the reciprocity law comes first and the existence \Pg{264}of the class fields follows from it. In the classical treatments by \emph{Hilbert} and \emph{Furtwängler} (which also study higher power residues), the reasoning runs the other way. First the existence of the class fields is proved by another, incidentally very complicated, route. Then their connection with the ideal classes is discussed, and from this the reciprocity law is derived. The so-called \emph{Eisenstein} reciprocity law has so far been an indispensable tool in this approach. This is the route we have to take in all cases involving fields of relative degree higher than 2. No one has yet discovered transcendental functions that, like the theta functions of our theory, give a reciprocity relation between the sums that take the place of Gauss sums for higher power residues. A new and very fruitful approach, related to Hilbert's, is taken by \emph{Takagi}\footnote{Über eine Theorie des relativ-Abelschen Zahlkörpers, Journal of the College of Science, Imperial University of Tokyo, Vol. XLI (1920).}, who also succeeds by this means in getting a complete view of all relative fields of $k$ that are “relatively Abelian,” that is, that stand in the same relation to $k$ as the cyclotomic fields do to $k(1)$.

\setcounter{footnote}{0}\PaperStart{65}{Chronological table}
\FrontTitle{\Pg{265}Chronological table.}

\begin{KNames}
Euclid (around 300 BC)

Diophantus (around AD 300)

Fermat (1601--1665)

Euler (1707--1783)

Lagrange (1736--1813)

Legendre (1752--1833)

Fourier (1768--1830)

Gauss (1777--1855)

Cauchy (1789--1857)

Abel (1802--1829)

Jacobi (1804--1851)

Dirichlet (1805--1859)

Liouville (1809--1882)

Kummer (1810--1893)

Galois (1811--1832)

Hermite (1822--1901)

Eisenstein (1823--1852)

Kronecker (1823--1891)

Riemann (1826--1866)

Dedekind (1831--1916)

Bachmann (1837--1920)

Gordan (1837--1912)

H. Weber (1842--1913)

G. Cantor (1845--1918)

Hurwitz (1859--1919)

Minkowski (1864--1909).
\end{KNames}

\setcounter{footnote}{0}\PaperStart{66}{References}
\FrontTitle{\Pg{266}References.}

The reader will find further accounts of the theories presented in this book in the following books:

\begin{KBooks}
P. Bachmann, Allgemeine Arithmetik der Zahlkörper ($=$ Zahlentheorie, vol. V). Leipzig 1905.

--- Die analytische Zahlentheorie ($=$ Zahlentheorie, vol. II). Leipzig 1894.

--- Grundlehren der neueren Zahlentheorie, 2nd ed. Berlin-Leipzig 1921.

--- Die Lehre von der Kreisteilung und ihre Beziehungen zur Zahlentheorie. Leipzig 1872.

P. G. Lejeune-Dirichlet, Vorlesungen über Zahlentheorie. Edited and supplemented by R. Dedekind, 4th ed. Braunschweig 1894.

R. Fueter, Synthetische Zahlentheorie. Leipzig 1917.

--- Die Klassenkörper der komplexen Multiplikation und ihr Einfluß auf die Entwickelung der Zahlentheorie. (Report with a detailed bibliography.) Jahresbericht der Deutschen Mathematiker-Vereinigung, vol. 20 (1911).

K. Hensel, Zahlentheorie. Leipzig 1913.

D. Hilbert, Bericht über die Theorie der algebraischen Zahlkörper. Jahresbericht der Deutschen Mathematiker-Vereinigung, vol. 4 (1897). Here there is a detailed list that includes the older literature as well.

L. Kronecker, Vorlesungen über Zahlentheorie. Edited by K. Hensel. Vol. 1. Leipzig 1913.

E. Landau, Handbuch der Lehre von der Verteilung der Primzahlen, vols. 1, 2. Leipzig 1910.

--- Einführung in die elementare und analytische Theorie der algebraischen Zahlen und der Ideale. Leipzig 1918.

H. Minkowski, Diophantische Approximationen. Eine Einführung in die Zahlentheorie. Leipzig 1907.

H. Weber, Lehrbuch der Algebra, vols. 1--3, 2nd ed. Braunschweig 1899/1908. (Vol. 3 under the title: Elliptische Funktionen und algebraische Zahlen.)
\end{KBooks}

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{German–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{German--English glossary}
\noindent Each entry links to an example in both texts. The two numbers on the right are pages of this reader. Below the terms stand works that use the word; the \Go{sources}{list of these works} follows the notation guide.\par
\medskip
\TermHeading
\TermRow{1}{Abelsche Gruppe}{Abelian group}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{2}{Adjunktion}{adjunction}{\Go{ref-3}{Mathews}}
\TermRow{3}{ambige Klasse}{ambiguous class}{\Go{ref-9}{Mathews 1911}, \Go{ref-2}{Smith}}
\TermRow{4}{ambiges Ideal}{ambiguous ideal}{in common use}
\TermRow{5}{Basis des Körpers}{basis of the field}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{6}{Basiselement}{basis element}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{7}{binäre quadratische Form}{binary quadratic form}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{8}{Dichtigkeit der Ideale}{density of the ideals}{in common use}
\TermRow{9}{die zu $p$ gehörige Basiszahl}{the basis number belonging to $p$}{our rendering; no established English word was found}
\TermRow{10}{Differente}{different}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{11}{Dirichletsche Reihe}{Dirichlet series}{\Go{ref-6}{Hardy--Riesz}, \Go{ref-7}{Titchmarsh}}
\TermRow{12}{Einheitselement}{unit element}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{13}{Einheitswurzel}{root of unity}{\Go{ref-9}{Mathews 1911}, \Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{14}{engere Idealklasse}{narrow ideal class}{in common use}
\TermRow{15}{engere Restklasse}{narrow residue class}{our rendering; no established English word was found}
\TermRow{16}{Ergänzungssatz}{supplementary theorem}{\Go{ref-2}{Smith}}
\TermRow{17}{erzeugendes Element}{generating element}{in common use}
\TermRow{18}{erzeugende Zahl}{generating number}{in common use}
\TermRow{19}{Faktorgruppe}{factor group}{\Go{ref-10}{Neukirch}}
\TermRow{20}{Formenklasse}{class of forms}{in common use}
\TermRow{21}{Führer des Ringes}{conductor of the ring}{\Go{ref-10}{Neukirch}}
\TermRow{22}{Fundamentalsatz der Arithmetik}{fundamental theorem of arithmetic}{in common use}
\TermRow{23}{Fundamentalsatz der Idealtheorie}{fundamental theorem of ideal theory}{in common use}
\TermRow{24}{Fundamentalsystem}{fundamental system}{in common use}
\TermRow{25}{Funktionenkongruenz}{congruence between functions}{our rendering; no established English word was found}
\TermRow{26}{Galoissche Gruppe}{Galois group}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{27}{Galoisscher Zahlkörper}{Galois number field}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{28}{ganze algebraische Zahl}{algebraic integer}{\Go{ref-8}{Encyclopedia of Mathematics}, \Go{ref-9}{Mathews 1911}}
\TermRow{29}{ganze rationale Funktion}{polynomial}{where he explains the word “Polynom”, the English has the older name “rational integral function”}
\TermRow{30}{ganze rationale Zahl}{rational integer}{\Go{ref-1}{Reid}, \Go{ref-9}{Mathews 1911}}
\TermRow{31}{ganze Zahl}{integer}{\Go{ref-1}{Reid}, \Go{ref-9}{Mathews 1911}}
\TermRow{32}{ganzzahliges Polynom}{integral polynomial}{in common use}
\TermRow{33}{Gaußsche Summe}{Gauss sum}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{34}{gebrochenes Ideal}{fractional ideal}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{35}{gemischte Gruppe}{mixed group}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{36}{Geschlecht}{genus}{\Go{ref-3}{Mathews}, \Go{ref-9}{Mathews 1911}}
\TermRow{37}{Grad einer Gruppe}{order of a group}{\Go{ref-8}{Encyclopedia of Mathematics}; he says “degree”; the English word for the number of elements is “order”}
\TermRow{38}{Grad eines Elementes}{order of an element}{\Go{ref-8}{Encyclopedia of Mathematics}; he says “degree”}
\TermRow{39}{Grundideal des Körpers}{fundamental ideal of the field}{our rendering; no established English word was found; the different}
\TermRow{40}{Grundkörper}{ground field}{\Go{ref-10}{Neukirch}}
\TermRow{41}{Gruppe der Geschlechter}{group of genera}{in common use}
\TermRow{42}{Gruppencharakter}{group character}{in common use}
\TermRow{43}{Hauptcharakter}{principal character}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{44}{Hauptgeschlecht}{principal genus}{\Go{ref-9}{Mathews 1911}, \Go{ref-2}{Smith}}
\TermRow{45}{Hauptklasse}{principal class}{\Go{ref-9}{Mathews 1911}}
\TermRow{46}{Hauptverband}{principal family}{our rendering; no established English word was found}
\TermRow{47}{Hilbertscher Klassenkörper}{Hilbert class field}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{48}{höhere Reziprozitätsgesetze}{higher reciprocity laws}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{49}{hyperprimär}{hyperprimary}{our rendering; no established English word was found}
\TermRow{50}{ideale Zahl}{ideal number}{\Go{ref-1}{Reid}, \Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{51}{Idealgruppe}{ideal group}{our rendering; no established English word was found}
\TermRow{52}{Idealklasse}{ideal class}{\Go{ref-9}{Mathews 1911}, \Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{53}{Idealnorm}{norm of an ideal}{\Go{ref-1}{Reid}}
\TermRow{54}{Inhalt eines Polynoms}{content of a polynomial}{in common use}
\TermRow{55}{Integritätsbereich}{domain of integrity}{now: integral domain}
\TermRow{56}{Klassengruppe}{class group}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{57}{Klassenkörper}{class field}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{58}{Klassenzahl}{class number}{\Go{ref-9}{Mathews 1911}, \Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{59}{Komposition}{composition}{\Go{ref-3}{Mathews}, \Go{ref-9}{Mathews 1911}}
\TermRow{60}{Körper der $m$-ten Einheitswurzeln}{field of the $m$-th roots of unity}{in common use}
\TermRow{61}{Körperdifferente}{different of the field}{in common use}
\TermRow{62}{Kreisteilung}{cyclotomy}{\Go{ref-9}{Mathews 1911}}
\TermRow{63}{Kreisteilungskörper}{cyclotomic field}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{64}{Minimalbasis}{minimal basis}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{65}{Modul}{module}{a system of numbers closed under addition and subtraction; in a congruence it is the modulus}
\TermRow{66}{Nebengruppe}{coset}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{67}{Nichtrest}{non-residue}{\Go{ref-9}{Mathews 1911}, \Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{68}{Norm}{norm}{\Go{ref-1}{Reid}, \Go{ref-9}{Mathews 1911}}
\TermRow{69}{Normalkörper}{normal field}{\Go{ref-9}{Mathews 1911}}
\TermRow{70}{Normennichtrest}{norm non-residue}{in common use}
\TermRow{71}{Normenrest}{norm residue}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{72}{Normenrestsymbol}{norm residue symbol}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{73}{Oberkörper}{extension field}{\Go{ref-10}{Neukirch}}
\TermRow{74}{Pellsche Gleichung}{Pell's equation}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{75}{Polynom}{polynomial}{\Go{ref-1}{Reid}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{76}{Potenzrest}{power residue}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{77}{Primideal}{prime ideal}{\Go{ref-1}{Reid}, \Go{ref-9}{Mathews 1911}}
\TermRow{78}{Primitivzahl}{primitive root}{\Go{ref-1}{Reid}, \Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{79}{Primzahlpotenz}{prime power}{\Go{ref-10}{Neukirch}}
\TermRow{80}{quadratischer Restcharakter}{quadratic residue character}{in common use}
\TermRow{81}{quadratisches Reziprozitätsgesetz}{quadratic reciprocity law}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{82}{rationale Zahlentheorie}{rational number theory}{in common use}
\TermRow{83}{Rationalitätsbereich}{domain of rationality}{Kronecker's word; now: ground field}
\TermRow{84}{reduzierte Form}{reduced form}{\Go{ref-9}{Mathews 1911}, \Go{ref-3}{Mathews}}
\TermRow{85}{reduziertes Restsystem}{reduced residue system}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{86}{Regulator}{regulator}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{87}{Reihe}{row}{our rendering; no established English word was found; his first word for a coset}
\TermRow{88}{reine Gruppe}{pure group}{our rendering; no established English word was found; an infinite Abelian group without elements of finite order; now: torsion-free}
\TermRow{89}{relativ-Abelsch}{relatively Abelian}{in common use}
\TermRow{90}{Relativdifferente}{relative different}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{91}{Relativdiskriminante}{relative discriminant}{in common use}
\TermRow{92}{relativkonjugiert}{relative conjugate}{in common use}
\TermRow{93}{Relativkörper}{relative field}{in common use}
\TermRow{94}{Relativnorm}{relative norm}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{95}{relativ prim}{relatively prime}{\Go{ref-7}{Titchmarsh}, \Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{96}{relativquadratisch}{relatively quadratic}{in common use}
\TermRow{97}{relativzyklisch}{relatively cyclic}{in common use}
\TermRow{98}{Restklasse}{residue class}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{99}{Restsymbol}{residue symbol}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{100}{singuläre Primärzahl}{singular primary number}{our rendering; no established English word was found}
\TermRow{101}{System idealer Zahlen}{system of ideal numbers}{in common use}
\TermRow{102}{teilerfremd}{coprime}{\Go{ref-9}{Mathews 1911}, \Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{103}{Thetafunktion}{theta function}{\Go{ref-5}{Whittaker--Watson}, \Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{104}{total positiv}{totally positive}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{105}{total reell}{totally real}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{106}{Transformationsformel}{transformation formula}{\Go{ref-10}{Neukirch}}
\TermRow{107}{unimodular}{unimodular}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{108}{Unterkörper}{subfield}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{109}{unverzweigt}{unramified}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{110}{Verband}{family}{our rendering; no established English word was found; the numbers, units or classes that differ only by the square of a factor}
\TermRow{111}{vollständiges Restsystem}{complete residue system}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{112}{Vorzeichenfolge}{sequence of signs}{in common use}
\TermRow{113}{Wertevorrat einer Form}{range of values of a form}{in common use}
\TermRow{114}{Zahlgruppe}{number group}{our rendering; no established English word was found}
\TermRow{115}{Zahlkörper}{number field}{\Go{ref-8}{Encyclopedia of Mathematics}, \Go{ref-4}{Dickson}}
\TermRow{116}{Zahlnorm}{norm of a number}{our rendering; no established English word was found}
\TermRow{117}{Zahlring}{number ring}{in common use}
\TermRow{118}{Zerlegungsgesetz}{decomposition law}{\Go{ref-8}{Encyclopedia of Mathematics}}
\TermRow{119}{Zerlegung, Zerfällung}{decomposition}{in common use}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both texts keep Hecke's notation. The entries below explain the signs that recur, and those that are now written in another way. The links on the right open the printed page on which a sign is introduced.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right, as in the print, and run through the whole book. A number in parentheses in the text, as in “from (35) it follows”, leads to the formula. References to sections and to the numbered theorems are links too. The numbering of the theorems is that of the print, which has no Theorem~77. Definitions, theorems and lemmas are in italics, and the words they explain in bold type, as in the print. The footnotes are numbered through each section. A small circle marks a \Go{misprints}{misprint}. In the English it appears only where the misprint can be seen there.\par
\Subhead{Rational numbers and groups}
\Sym{2}{\(b/a\)}{\(b\) divides \(a\). In a displayed fraction the stroke is that of division, as usual. The sign serves for numbers, polynomials (p.~62) and ideals.}
\Sym{2}{\((a, b)\)}{The greatest common divisor, in German “gr. gem. T.”.}
\Sym{7}{\(a \equiv b \pmod{n},\ a \not\equiv b\)}{Congruent and incongruent.}
\Sym{10}{\(\varphi(n)\)}{Euler's function. \(\varphi(\mathfrak{a})\), p.~100, is the same for an ideal.}
\Sym{20}{\(E\)}{The unit element of a group; also written 1.}
\Sym{32}{\(\mathfrak{G}/\mathfrak{U}\)}{The factor group.}
\Sym{57}{\(\left(\frac{a}{p}\right),\ \left(\frac{a}{n}\right)\)}{The quadratic residue symbol. It is 0 when the numbers have a common factor. The symbol \(\left(\frac{\alpha}{\mathfrak{p}}\right)\) for ideals follows on p.~219.}
\Sym{185}{\(\operatorname{sgn} a\)}{\(+1\) for positive, \(-1\) for negative \(a\).}
\Subhead{Number fields}
\Sym{74}{\(\|\omega_k^{(i)}\|\)}{A determinant; \(k\) counts the rows and \(i\) the columns.}
\Sym{81}{\(\alpha^{(1)}, \ldots \alpha^{(n)}\)}{The conjugates of \(\alpha\).}
\Sym{81}{\(N(\alpha),\ S(\alpha)\)}{Norm and trace. \(S\) is from the German “Spur”.}
\Sym{82}{\(d\)}{The discriminant of the field.}
\Sym{88}{\(\mathfrak{a}, \mathfrak{b}, \mathfrak{c}, \ldots\)}{Ideals. \((\alpha_1, \ldots \alpha_r)\) is the ideal of the numbers \(\xi_1\alpha_1 + \cdots + \xi_r\alpha_r\).}
\Sym{97}{\(\alpha\)}{From here on also the principal ideal \((\alpha)\), without the parentheses.}
\Sym{98}{\(N(\mathfrak{a})\)}{The number of the residue classes mod \(\mathfrak{a}\).}
\Sym{119}{\(\mathfrak{a} \sim \mathfrak{b}\)}{The two ideals are equivalent.}
\Sym{179}{\(h,\ h_0\)}{The number of the classes in the wide and in the narrow sense.}
\Sym{131}{\(R\)}{The regulator.}
\Sym{133}{\(\mathfrak{d}\)}{The different of the field; its norm is \(|d|\). Before this page the letter is an ordinary name of an ideal.}
\Sym{138}{\(\mathfrak{a} \rightleftarrows \mathfrak{A}\)}{The ideal \(\mathfrak{a}\) of the ground field and the ideal \(\mathfrak{A}\) of the larger field belong to each other. Later the sign of equality is used.}
\Sym{141}{\(N_k(\Alpha),\ S_k(\Alpha)\)}{Relative norm and relative trace with respect to \(k\).}
\Sym{143}{\(\mathfrak{D}_k\)}{The relative different.}
\Sym{192}{\(\left(\frac{n, m}{p}\right)\)}{Hilbert's norm residue symbol: \(+1\) when \(n\) is a norm residue of the field \(k(\sqrt{m})\) mod \(p\), otherwise \(-1\).}
\Sym{249}{\(Q(\mu, \mathfrak{a})\)}{The quadratic residue symbol freed from the square factors of \(\mu\).}
\Subhead{Analysis}
\Sym{155}{\(Z(t; A)\)}{The number of the integral ideals of the class \(A\) with norm \(\leq t\).}
\Sym{163}{\(\zeta_k(s)\)}{Dedekind's zeta function of the field \(k\).}
\Sym{160}{\(F(m)\)}{The number of the integral ideals with norm \(m\).}
\Sym{166}{\(L(s, \chi)\)}{Dirichlet's series for the residue character \(\chi\).}
\Sym{220}{\(C(\omega)\)}{The Gauss sum of the number \(\omega\) of the field.}
\Sym{224}{\(\vartheta(\tau)\)}{The theta function \(\sum e^{-\pi\tau m^2}\).}
\noindent\small In a limit he writes \(s = 1\) or \(m = \infty\) where one now writes \(s \to 1\) and \(m \to \infty\).\normalsize\par

\clearpage\Drop{sources}{0}{Works cited in the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Works cited in the glossary}
\noindent The numbers after each work lead back to the glossary entries that name it.\par\medskip
\GRef{1}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}. New York: Macmillan, 1910.}{\Go{g-30}{30}, \Go{g-31}{31}, \Go{g-50}{50}, \Go{g-53}{53}, \Go{g-68}{68}, \Go{g-75}{75}, \Go{g-77}{77}, \Go{g-78}{78}}
\GRef{2}{Henry John Stephen Smith, \emph{Report on the Theory of Numbers} (1859--1865), in his \emph{Collected Mathematical Papers}, vol.~I. Oxford: Clarendon Press, 1894.}{\Go{g-3}{3}, \Go{g-16}{16}, \Go{g-44}{44}}
\GRef{3}{George Ballard Mathews, \emph{Theory of Numbers}, Part~I. Cambridge: Deighton, Bell, 1892.}{\Go{g-2}{2}, \Go{g-36}{36}, \Go{g-59}{59}, \Go{g-84}{84}}
\GRef{4}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, vol.~I. Washington: Carnegie Institution, 1919.}{\Go{g-115}{115}}
\GRef{5}{Edmund Taylor Whittaker and George Neville Watson, \emph{A Course of Modern Analysis}, third edition. Cambridge: University Press, 1920.}{\Go{g-75}{75}, \Go{g-103}{103}}
\GRef{6}{Godfrey Harold Hardy and Marcel Riesz, \emph{The General Theory of Dirichlet's Series}. Cambridge: University Press, 1915.}{\Go{g-11}{11}}
\GRef{7}{Edward Charles Titchmarsh, \emph{The Zeta-Function of Riemann}. Cambridge: University Press, 1930.}{\Go{g-11}{11}, \Go{g-95}{95}}
\GRef{8}{\emph{Encyclopedia of Mathematics}. Springer and European Mathematical Society; consulted in December 2026.\enspace\href{https://encyclopediaofmath.org}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-7}{7}, \Go{g-10}{10}, \Go{g-12}{12}, \Go{g-13}{13}, \Go{g-26}{26}, \Go{g-27}{27}, \Go{g-28}{28}, \Go{g-33}{33}, \Go{g-34}{34}, \Go{g-35}{35}, \Go{g-37}{37}, \Go{g-38}{38}, \Go{g-43}{43}, \Go{g-47}{47}, \Go{g-48}{48}, \Go{g-50}{50}, \Go{g-52}{52}, \Go{g-56}{56}, \Go{g-57}{57}, \Go{g-58}{58}, \Go{g-63}{63}, \Go{g-64}{64}, \Go{g-66}{66}, \Go{g-67}{67}, \Go{g-71}{71}, \Go{g-72}{72}, \Go{g-74}{74}, \Go{g-76}{76}, \Go{g-78}{78}, \Go{g-81}{81}, \Go{g-85}{85}, \Go{g-86}{86}, \Go{g-90}{90}, \Go{g-94}{94}, \Go{g-95}{95}, \Go{g-98}{98}, \Go{g-99}{99}, \Go{g-102}{102}, \Go{g-103}{103}, \Go{g-104}{104}, \Go{g-105}{105}, \Go{g-107}{107}, \Go{g-108}{108}, \Go{g-109}{109}, \Go{g-111}{111}, \Go{g-115}{115}, \Go{g-118}{118}}
\GRef{9}{George Ballard Mathews, “Number”, in \emph{The Encyclopædia Britannica}, eleventh edition, vol.~XIX. Cambridge: University Press, 1911.\enspace\href{https://en.wikisource.org/wiki/1911_Encyclop\%C3\%A6dia_Britannica/Number}{\sffamily\footnotesize [Online]}}{\Go{g-3}{3}, \Go{g-13}{13}, \Go{g-28}{28}, \Go{g-30}{30}, \Go{g-31}{31}, \Go{g-36}{36}, \Go{g-44}{44}, \Go{g-45}{45}, \Go{g-52}{52}, \Go{g-58}{58}, \Go{g-59}{59}, \Go{g-62}{62}, \Go{g-67}{67}, \Go{g-68}{68}, \Go{g-69}{69}, \Go{g-77}{77}, \Go{g-84}{84}, \Go{g-102}{102}}
\GRef{10}{Jürgen Neukirch, \emph{Algebraic Number Theory}, translated by Norbert Schappacher. Berlin: Springer, 1999.}{\Go{g-19}{19}, \Go{g-21}{21}, \Go{g-40}{40}, \Go{g-73}{73}, \Go{g-79}{79}, \Go{g-106}{106}}
\clearpage\Drop{misprints}{0}{Misprints of the print}\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Misprints of the print}
\noindent The German text follows the print, misprints included. A small circle in the text marks a misprint and leads to this list, which gives the page of the print, its reading and the reading that is meant. The English translation has the corrected reading.\par\par\medskip
\MisHead
\Mis{1}{III}{nichts Neues was}{nichts Neues; was}{}
\Mis{2}{3}{$\cdots (a_i, a_{i+1})$}{$\cdots = (a_i, a_{i+1})$}{}
\Mis{3}{9}{$\left(\frac{A_i}{a_i}, a_i\right)$}{$\left(\frac{A}{a_i}, a_i\right)$}{}
\Mis{4}{23}{nach Satz 1}{nach Satz 2}{}
\Mis{5}{32}{$\mathfrak{G}/\mathfrak{R}_p$}{$\mathfrak{G}/\mathfrak{U}_p$}{}
\Mis{6}{38}{$T^{y_1}$}{$T_1^{y_1}$}{}
\Mis{7}{40}{Element aus $U$}{Element aus $\mathfrak{U}$}{}
\Mis{8}{44}{Index von $U$}{Index von $\mathfrak{U}$}{}
\Mis{9}{47}{zu $\mathfrak{R}(n_2)$ Sind}{zu $\mathfrak{R}(n_2)$. Sind}{}
\Mis{10}{48}{Nach Satz 27}{Nach Satz 28}{}
\Mis{11}{48}{$q,g^2,g^3$}{$g,g^2,g^3$}{}
\Mis{12}{49}{teilbar. d. h.}{teilbar, d. h.}{}
\Mis{13}{49}{$h = \varphi(2^\alpha) = 2^{\alpha-1}$,}{$h = \varphi(2^\alpha) = 2^{\alpha-1}$.}{}
\Mis{14}{52}{$\binom{p}{1} xp^r$}{$\binom{p}{1} n^{p-1} xp^r$}{}
\Mis{15}{54}{bestimme man $z$}{bestimme man $x$}{}
\Mis{16}{54}{für $i\equiv 1,2\ldots r$}{für $i = 1,2\ldots r$}{}
\Mis{17}{59}{Endeckung}{Entdeckung}{}
\Mis{18}{64}{und $k$ bestimmt}{und $k$ bestimmt.}{}
\Mis{19}{67}{als rationale Funktion}{als rationale Funktion von}{}
\Mis{20}{76}{(1892)}{(1893)}{}
\Mis{21}{83}{Einheit ist Die}{Einheit ist. Die}{}
\Mis{22}{93}{$(\delta)$}{$(\alpha)$}{}
\Mis{23}{99}{$\alpha\xi = \beta + \varrho$}{$\alpha\xi_0 = \beta + \varrho$}{}
\Mis{24}{101}{Satz 19 der}{Satz 21 der}{}
\Mis{25}{102}{ist wegen}{erfüllen, ist wegen}{the verb is missing}
\Mis{26}{105}{Grund von Satz 85}{Grund von Satz 86}{}
\Mis{27}{105}{$x_1^{\alpha_1}$}{$x_1^{a_1}$}{}
\Mis{28}{107}{aus dem Koeffizienten}{aus den Koeffizienten}{}
\Mis{29}{107}{unter Anwendung von}{unter Anwendung von Satz 79}{the number is missing in the print}
\Mis{30}{111}{$\cdots r_{h-1}$}{$\cdots + r_{h-1}$}{}
\Mis{31}{114}{Zahlen aus $g$}{Zahlen aus $\mathfrak{g}$}{}
\Mis{32}{114}{eine ganzes}{ein ganzes}{}
\Mis{33}{114}{$\frac{\alpha_r}{\nu}$}{$\frac{\alpha_n}{\nu}$}{}
\Mis{34}{115}{${|N(\nu)} =$}{${|N(\nu)|} =$}{}
\Mis{35}{117}{Behauptung folgt Um}{Behauptung folgt. Um}{}
\Mis{36}{121}{$c_m$ Wählen}{$c_m$. Wählen}{}
\Mis{37}{124}{$\varepsilon_k^{\alpha_k}$}{$\varepsilon_k^{a_k}$}{}
\Mis{38}{124}{$a_n = 0$}{$a_k = 0$}{}
\Mis{39}{125}{$\cdots \alpha_{q-1}$}{$\cdots = \alpha_{q-1}$}{}
\Mis{40}{130}{Einheit in $k$}{Einheit in $K$}{}
\Mis{41}{130}{$\gamma_2 \ldots = \gamma_r$}{$\gamma_2 = \ldots = \gamma_r$}{}
\Mis{42}{137}{von den Dimension}{von der Dimension}{}
\Mis{43}{148}{$\zeta^{\alpha}$}{$\zeta^{a}$}{}
\Mis{44}{151}{$\left(\beta^{-\frac{a}{l}}\right)$}{$\left(\beta^{-\frac{a}{l}}\right)^l$}{}
\Mis{45}{152}{Satz 117}{Satz 118}{}
\Mis{46}{153}{$\varrho^{l-1}l^{a(l-1)}$}{$\varrho^{l-1}\mathfrak{l}^{a(l-1)}$}{}
\Mis{47}{153}{Modul $l^{bl+1}$}{Modul $\mathfrak{l}^{bl+1}$}{}
\Mis{48}{154}{nicht}{nicht durch}{}
\Mis{49}{154}{$(1 - \xi)^l$}{$(1 - \zeta)^l$}{}
\Mis{50}{159}{$J = \frac{2^{r_1+r_2} \cdots}{\cdots}$}{$J = \frac{2^{r_1+2r_2} \cdots}{\cdots}$}{the next line is right}
\Mis{51}{174}{$x = \pm 1$}{$x = \pm 2$}{}
\Mis{52}{179}{hierbe das}{hierbei das}{}
\Mis{53}{179}{nach Satz 28}{nach Satz 27}{}
\Mis{54}{182}{ein Äquivalenz}{eine Äquivalenz}{}
\Mis{55}{183}{ideals, $x$ also}{ideals, also}{}
\Mis{56}{183}{d. h,}{d. h.}{}
\Mis{57}{184}{d. h,}{d. h.}{}
\Mis{58}{184}{Ende von § 31}{Ende von § 16}{}
\Mis{59}{185}{Definition in § 31}{Definition in § 16}{}
\Mis{60}{185}{$\left(\frac{P}{Q}\right) \cdot \left(\frac{Q}{P}\right) =$}{$\left(\frac{P}{Q}\right) =$}{one factor too many}
\Mis{61}{188}{Formel (126)}{Formel (127)}{}
\Mis{62}{193}{Satz 133}{Satz 132}{}
\Mis{63}{194}{Satz 133}{Satz 132}{}
\Mis{64}{195}{$\phantom{t} - u \geq 1$}{$t - u \geq 1$}{the letter has dropped out}
\Mis{65}{202}{$\sum\limits_{1 \leq n \leq x} \chi(m)$}{$\sum\limits_{1 \leq m \leq x} \chi(m)$}{}
\Mis{66}{204}{$\sum\limits_{m=1}^{\infty} \frac{\chi(n)}{n}$}{$\sum\limits_{n=1}^{\infty} \frac{\chi(n)}{n}$}{}
\Mis{67}{207}{$\chi_r(a_1)$}{$\chi_1(a_1)$}{}
\Mis{68}{210}{$x = ax_1' + by_1', \quad y = cx_1' + dy_1'$}{$x = ax_1 + by_1, \quad y = cx_1 + dy_1$}{so in the next formula}
\Mis{69}{210}{$x'$, $y'$}{$x_1$, $y_1$}{}
\Mis{70}{213}{$F(xy)$}{$F(x, y)$}{}
\Mis{71}{213}{$F(x, y) \leq 0$ oder $F(x, y) \geq 0$}{$F(x, y) \geq 0$ oder $F(x, y) \leq 0$}{the two signs are exchanged}
\Mis{72}{215}{$(a\alpha_1 + c\alpha_2)x \cdots$}{$((a\alpha_1 + c\alpha_2)x \cdots$}{}
\Mis{73}{221}{$\mathfrak{a}\mathfrak{c} = \alpha$}{$\mathfrak{p}\mathfrak{c} = \alpha$}{}
\Mis{74}{236}{$^{r_1-r_2}$}{$^{r_1+r_2}$}{}
\Mis{75}{238}{einzusetzen Es}{einzusetzen. Es}{}
\Mis{76}{238}{$\leq M\sum$}{$\leq |M|\sum$}{$M$ is complex}
\Mis{77}{241}{$\sum\limits_{a\;\mathrm{mod.}\;4}$}{$\sum\limits_{n\;\mathrm{mod.}\;4}$}{}
\Mis{78}{241}{$(\operatorname{sgn} a)^{\frac{|a|-1}{2}} \sqrt{\cdots}$}{$\sqrt{\cdots}$}{wrong sign for $a = -3$}
\Mis{79}{243}{über denen Körper}{über den Körper}{}
\Mis{80}{246}{Satz 164}{Satz 165}{}
\Mis{81}{248}{zurückführen Dann}{zurückführen. Dann}{}
\Mis{82}{257}{Idealklassenverbände Nach}{Idealklassenverbände. Nach}{}
\Mis{83}{257}{$m + q_0$ nach 13.}{$2^{m + q_0}$ nach 13.}{}
\Mis{84}{260}{Primfaktor von 2 Damit}{Primfaktor von 2. Damit}{}
\Mis{85}{260}{$\lambda$ so finden}{$\lambda_0$ so finden}{$\lambda$ is given}
\Mis{86}{260}{singuläre Primzahl}{singuläre Primärzahl}{}
\Mis{87}{260}{Satz 166}{Satz 167}{}
\Mis{88}{266}{Zahlentheorie Herausgegeben}{Zahlentheorie. Herausgegeben}{}
\clearpage\Drop{edition}{0}{Text, sources and credits}\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Text, sources and credits}
\noindent This edition contains the whole of Erich Hecke's \emph{Vorlesungen über die Theorie der algebraischen Zahlen}, published in Leipzig by the Akademische Verlagsgesellschaft in 1923, with the preface and, at the end, the chronological table and the references. The title page names Hecke as full professor at the University of Hamburg. The table of contents is replaced by the \Go{list-1}{contents} of this reader. The published English translation of 1981 was not consulted.

\Subhead{Reading the text}
\noindent The contents give the page of each section in both languages. The letters at the head of a page open the same section in the other language. The numbers in the outer margin are the page numbers of the print. Each opens the corresponding page in the other language. References to formulas, sections and numbered theorems are links.\par

\Subhead{The printed text}
\noindent The German text was transcribed from \href{https://archive.org/details/vorlesungenber00heckuoft}{the scan of the copy in the University of Toronto}. Every page was read twice, independently, by two models, and a program compared the two readings. The kinds of difference were looked at again on enlarged pictures of the print: every place of a rare kind, samples of a frequent one. A program also compared all signs of inequality with the pictures, and the doubtful ones were looked at. At the end 64 pages of the four books that were prepared together, the front matter and pages taken at random, were read a third time beside the print. That reading found all 64 changes that had been made on purpose and, in the text itself, no wrong word, letter or sign, only six stressed words that were not marked. A program then measured how every word is set, to find others. In this book there were none. Doubtful places were also looked at in the copy of the \href{https://goobi.tib.eu/viewer/image/1004755244/1/}{TIB in Hannover}. Misprints that were noticed are kept and \Go{misprints}{listed}, each after a look at a second copy of the book; there are certainly more. The spelling is that of the print. Names of persons, which the print sets in spaced letters, stand in ordinary type here.\par\smallskip
\noindent The English text is an AI translation of the whole book. The displayed formulas were carried over from the German by a program, which also compared the formulas inside the sentences with the original. All of the English was read beside the German.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent In December 2026 Anthropic Claude Opus 5.6 at effort low made the first reading of the print and Claude Haiku 5.5 at effort high the second (Message Batches API). Claude Opus 5.6 at effort low judged the places where they differed, and at effort max looked at the open ones on the scan, typed the front matter and corrected the text. OpenAI GPT-6.2 Sol at reasoning effort max translated the book (Batch API), with a description of Hecke's way of writing. Claude Opus 5.6 at effort high read the English beside the German and found 281 of 300 changes that had been made on purpose in the four books. The same model at the same setting read the pages for the third time. Claude Opus 5.6 at effort max wrote the text on Hecke's way of writing, judged the findings, corrected the translation and made the glossary, the notation guide and the reader.\par\smallskip
\noindent Erich Hecke died in 1947, and the book appeared in 1923. It is in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, the translation, the corrections, the editing and the typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary keep their own terms.\par\endgroup

\end{document}